\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introproposition}[introtheorem]{Proposition}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\NN}{\mathbb N}
\newcommand{\proofat}[1]{\hfil\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}}

\title[Averaged reflection and weak Campana sums]{Averaged reflection and weak Campana sums\\with a powerful entry}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\dedicatory{Research manuscript}
\date{December 23, 2026}
\subjclass[2020]{Primary 11D75, 11G50, Secondary 11R18, 11Y50}
\keywords{Campana point, powerful number, spectral height, Witt vectors, filtered volume, Diophantine inequality}
\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Averaged reflection and weak Campana sums with a powerful entry},pdfsubject={Conditional Diophantine estimates and finite verification}}

\allowdisplaybreaks[2]
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}

\begin{document}
\begin{abstract}
We study the rank-two spectral height inequality with algebraic flags and independent orders. Using the filtered volume and local results of OpenAI, we characterize when the signed comparison is uniform over compatible metrics. Before evaluation, each line must carry at most half the total mass. When this condition fails, we give a correction with sharp slope. For a common order profile we prove an averaged reflection inequality and compute its real contribution on two reciprocal fibres.

For distinct positive integers $A,C$ put $M=\max(A,C)$. The spectral comparison and a finite calculation give $|A-C|>M^{3/50}$ if $A$ is fourth-full and $C$ six-full, and $|A-C|>M^{3/40}$ if both are five-full. These inequalities allow common factors. For coprime inputs, signed searches exclude positive powerful outputs below $M=2^{83}$ and $M=2^{87}$, respectively. We give the search domains and separate the two arithmetic tests from the comparison needed for the additional ratio restriction.

Under the specified local, spectral and computational hypotheses we exclude the primitive signatures $(2,4,8)$, $(2,4,7)$ and $(2,5,6)$. The signatures $(2,4,6)$ and $(2,5,5)$ remain open. A signed application of the counted Witt comparison gives effective height bounds for both independently of reflection. Under the additional hypotheses we obtain $\log_2 M<148.75$ in the second case. For coprime bases and exponents at least four with sum at least ten, the only possible positive powerful output under the stated hypotheses is an odd fourth power minus an odd sixth power. It would be nonsquare with a prime divisor of order exactly two.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Write $v_p(n)$ for the order of a prime $p$ in a positive integer $n$ and set
\[
 \mu(1)=+\infty,\qquad \mu(n)=\min_{p\mid n}v_p(n)\quad(n>1).
\]
An integer with $\mu(n)\ge k$ is $k$-full. The case $k=2$ gives the powerful integers. A simple prime divisor has order one. Given $2\le k\le\ell$, a primitive weak sum of signature $(2,k,\ell)$ consists of positive coprime $A,C$ with $\mu(A)\ge k$, $\mu(C)\ge\ell$ and a powerful member $J>0$ of
\[
                    \{A+C,\;|A-C|\}.
\]
All three entries are then pairwise coprime. We use the integral model over $\mathbb Q$ with no omitted prime. The signs account for every placement of the three terms.

Browning and Verzobio study the counting problem for these Campana points \cite{BV}. Here the aim is to determine whether a given signature occurs at all. For example, $1+8=9$ permits every $(2,3,\ell)$ because the unit may carry the largest threshold. The primitive identities
\[
                 3^4-2^5=7^2,\qquad 11^4+3^5=122^2
\]
also give $(2,4,5)$ in two different placements. Lowering a multiplicity preserves a witness. Thus the two cells $(2,4,6)$ and $(2,5,5)$ decide the proposed boundary, by the monotonicity argument in Section~\ref{sec:boundary}. Both cells remain open.

A prior restriction explains why the powerful entry matters. By a result of OpenAI \cite[Corollary~7.3]{Beal9}, a primitive sum of three cube-full integers has two distinct entries each divisible by some prime $p\ge5$ to order exactly three. If $A$ and $C$ are fourth-full, neither can supply that order. Hence every powerful output in either open cell must have $\mu(J)=2$ under this separate result. Deciding whether $J$ can be a square requires further information.

Our analytic starting point is the absolute spectral height comparison of OpenAI \cite{ASH9}. At infinity a real marked line reverses a sign in the reflection kernel. A common profile prevents the independent choice of a favourable sign at each frequency. We fix the auxiliary field, count the conjugate lines with multiplicity and use Davenport's M\"obius estimate \cite{dav13} for the scalar terms. The arithmetic part uses the covers studied by Hotta \cite{Hotta9}, the paired local measurements of DeLise \cite{prior17:delise} and the independent orders used by justin \cite{prior17:justin}. The latter two works already address the conditional classification at distance one. The neighbour consequence below is included to explain the role of the unit.

Section~\ref{sec:input} specifies how each arithmetic conclusion depends on the spectral comparison and the integer searches. Proposition~\ref{domains} supplies the initial ranges. Its proof separates the signed searches from the comparison needed to exclude a short difference at five. In the exact fourth- and sixth-power case, Lemma~\ref{ex13:even} replaces three filtered lists by an exhaustive test of two odd factors. For $(2,4,7)$ the sum uses reflection, whereas the difference can be tested on a larger list without it. For $(2,5,6)$ the decisive distinction is which of the two full integers is larger. Finally, the gap estimates use a product transformation and an independent finite search.

\subsection{Main results}
With $dB(u)=du/u$ and $dR(u)=du/u^2$, let $a$ be a compactly supported nonnegative integer step profile on $(0,\infty)$. Put $B_0(a)=\int a\,dB$, and write
\[
 D_+(a)=\frac14\iint\frac{a(u)a(v)}{u+v}\,dB(u)\,dB(v).
\]
The height $h$ on marked lines is the logarithmic height with the chosen determinant-one metric. Binary heights of integers will always be indicated explicitly.

\begin{introtheorem}[Averaged reflection]\label{fronta}
Let $P$ be a constant nonrational line defined over a finite Galois extension of $\Q$. Use primitive rational unimodular flags with finitely supported nonnegative weights, a single real metric of determinant one and the same profile $a$ at every automorphism. From the external theorems listed in Section~\ref{sec:input} we obtain the unrestricted comparison \eqref{sg15:ineq} with flag height and reflection term
\[
 h_{\rm ch}(\alpha_v)=\max\{h(\alpha_v),-B_0(a)/2\},\qquad
 D_{\rm av}(a)=\left(1-\frac{2r_1(\Q(P))}{[\Q(P):\Q]}\right)D_+(a).
\]
Here $r_1$ counts real embeddings of the field of definition. We denote the averaged rule by $\mathsf S$ when discussing its arithmetic applications.
\proofat{sg15:sec}
\end{introtheorem}

The sign in this formula is useful when the reciprocal fibre has real lines. We first record the three exclusions obtained after combining the corresponding estimates with the finite tests.

\begin{introtheorem}[Three exclusion criteria]\label{frontb}
For each pair assume the rational comparison, local rules, domain reductions and finite tests specified for that pair in Section~\ref{sec:input}. At $(4,7)$ use Theorem~\ref{fronta} for sums. At $(5,6)$ also use the indicated relative comparison over $\Q(\sqrt5)$. For positive coprime $A,C$ with $\mu(A)\ge k$, $\mu(C)\ge\ell$ one has
\[
 (k,\ell)\in\{(4,8),(4,7),(5,6)\}
 \quad\Longrightarrow\quad
 \mu(J)=1\qquad(0<J\in\{A+C,|A-C|\}).
\]
For $(4,8)$ the proof does not use averaged reflection. In particular both neighbours of each fourth-full integer larger than one have simple prime divisors under these hypotheses.
\par\hfill\textup{Proofs in Sections~\ref{r6:boxes}, \ref{lp17:sec} and~\ref{r6s:sec}.}
\end{introtheorem}

The same comparison can measure the product of the two inputs. This changes the problem from excluding a powerful value to bounding the distance between arbitrary full integers, even when cancellation occurs.

\begin{introtheorem}[Spacing with common factors]\label{frontc}
Let $A,C$ be distinct positive integers with $\mu(A)\ge k$, $\mu(C)\ge\ell$. Using \cite[Sections~2 and~3]{ASH9} and the exact computation of Lemma~\ref{gap:finite}, we obtain, for $M=\max(A,C)$,
\[
 |A-C|>
 \begin{cases}M^{3/50}& (k,\ell)=(4,6),\\
 M^{3/40}& (k,\ell)=(5,5).
 \end{cases}
\]
Neither coprimality nor fullness of the gap is required.
\proofat{prod10:sec}
\end{introtheorem}

Returning to coprime inputs, the three exclusions force the smallest prime orders in either unresolved signature. The restrictions apply to every placement of the powerful entry.

\begin{introcorollary}[The two open signatures]\label{frontd}
Assume the $(4,7)$ and $(5,6)$ conclusions of Theorem~\ref{frontb}. Every primitive witness for either open cell satisfies
\[
 \big(\mu(A),\mu(C)\big)=(k,\ell)
 \qquad\big((k,\ell)=(4,6)\ \text{or}\ (5,5)\big).
\]
No unordered triple witnesses both cells. Under the inputs of Lemma~\ref{extra:five}, at least one input $N$ in a $(2,5,5)$ witness has a prime divisor $p$ with $v_p(N)>5$ and $5\nmid v_p(N)$.
\proofat{sec:boundary}
\end{introcorollary}

For exact powers, divisibility of each order by the exponent adds a second constraint. The two-adic orders then isolate a single orientation.

\begin{introcorollary}[Mixed powers and generalized Fermat equations]\label{fronte}
Use the $(2,4,7)$ and $(2,5,6)$ exclusions of Theorem~\ref{frontb}, Lemma~\ref{extra:five}, and the inputs of Lemma~\ref{hyp:extra}. Let $a,b$ be coprime positive integers, $4\le r\le s$ integers with $r+s\ge10$ and $J$ any positive member of $\{a^r+b^s,|a^r-b^s|\}$. Then
\[
 \mu(J)\ge2\ \Longrightarrow\
 (r,s)=(4,6),\quad 2\nmid ab,\quad J=a^4-b^6>0,\quad
 J\notin\{z^2:z\in\NN\},\quad \mu(J)=2 .
\]
In particular, for every integer $t\ge2$,
\[
                   J\ne z^t \qquad (z\in\mathbb Z_{>0}).
\]
The possible nonsquare powerful differences in the displayed orientation remain unresolved.
\proofat{sec:mixed}
\end{introcorollary}

The preceding reductions use spectral comparisons. A different argument, based on counting auxiliary forms, gives a much larger bound for every placement of the three entries.

\begin{introproposition}[Effective height without reflection]\label{frontf}
Put $T_0(s)=s$, $T_{j+1}(s)=2^{T_j(s)}$. Let $M=\max(A,C,J)$ for a primitive weak sum. The two-column form of the counted Witt comparison gives
\[
 M<T_3(51.973987)\quad\text{for }(2,4,6),\qquad
 M<T_3(51.962751)\quad\text{for }(2,5,5).
\]
The first estimate also holds for $(2,4,5)$. In the second case $J\ge M^{.971}$ permits $M<T_3(51.954778)$. Neither estimate uses spectral height inequalities. The numerical bounds are too large to settle existence by enumeration.
\proofat{sec:signed-witt}
\end{introproposition}

To bring a search within reach we return to the spectral estimates. At six, ordering the two inputs first allows one to treat the larger six-full input separately.

\begin{introtheorem}[The larger six-full term]\label{frontg}
Let $C>A>0$ be coprime, $C$ six-full and $A$ fourth-full. Assume the rational and all-real comparisons, local bounds and finite checks in Section~\ref{sec:exhaust}. The finite checks include Theorem~\ref{pa17:test} for square $C$ and fourth powers $A$. Then $C-A$ has a simple prime divisor. This exclusion does not use $\mathsf S$. With the additional sum estimates of Corollary~\ref{rev:no-relative}, including $\mathsf S$, the same conclusion holds for $C+A$. Thus a primitive $(2,4,6)$ witness requires $A>C$ under the combined hypotheses. With the simple-prime estimates in Corollary~\ref{rev:simple}, the product of primes of order one in $C-A$ exceeds $C^{1/270}$, and the corresponding product for $C+A$ exceeds $C^{1/290}$.
\proofat{sec:exhaust}
\end{introtheorem}

When both thresholds are five, the orientation can be fixed by symmetry. The important distinction is whether the output is divisible by three or five.

\begin{introtheorem}[Two five-full terms]\label{fronth}
Let $A>C>0$ be coprime and five-full, with $J=A\pm C$ powerful. Use $\mathsf S$ and assume the remaining signed comparisons, local estimates and finite tests of Sections~\ref{sec:finer} and~\ref{sec:high}. In particular we require the comparison inputs for the ceilings of Proposition~\ref{hyp:fiveceil} and the corresponding covering lists. Then
\[
 h=\log_2 A<149,\qquad
 h\ge144.06\ \Longrightarrow\
 v_2(AC)=5,\quad J=z^2,\quad z\text{ squarefree},\quad (z,30)=1 .
\]
For even $C$ in this upper range, the dyadic calculation in Proposition~\ref{prop:pole255} reduces the list of possible ordered exceptional factors from $2750$ to $2126$. The displayed implications hold independently of this last refinement. With the refinement and the tests of Theorem~\ref{thm:v5upper}, we obtain
\[
 h<148.75,\qquad h\ge144.06\ \Longrightarrow\ v_3(A)\in\{0,5\}.
\]
\proofat{sec:five5}
\end{introtheorem}

At four against six the surviving differences split according to which input is even. A local calculation at three and a second digit at the dyadic pole sharpen the bounds in these two cases.

\begin{introtheorem}[Differences with one even input]\label{fronti}
Let $A>C$ be coprime with $A$ fourth-full, $C$ six-full
and $A-C$ powerful. Under the direct and reciprocal comparisons,
orientation bounds and finite tests of Theorem~\ref{thm:even6},
put $m=v_2(A)$ and $n=v_2(C)$. Suppose $(m,n)\in\{(5,0),(0,7)\}$. For the counts only, also assume the difference exclusion at $(4,7)$ in Theorem~\ref{frontb} with its own inputs. Then
\[
\begin{array}{c|rr|r}
(m,n)&\log_2 A<&\log_2 C<&\text{number of possible }C\text{ at most}\\\hline
(5,0)&109&106.978&213\,535\\
(0,7)&117.80&111.091&188\,439
\end{array}
\]
These conclusions do not require $\mathsf S$.
\proofat{sec:evens6}
\end{introtheorem}

At five against five we can go further than a height bound. Removing the ordinary fifth powers isolates two coefficients that can be restricted by testing both signs together.

\begin{introcorollary}[Two exceptional factors]\label{frontj}
In the upper interval $144.06\le h<148.75$ of Theorem~\ref{fronth}, retain in $X$
and $Y$ all prime powers of order above five in $A$ and $C$
respectively, as well as $5^5$ if the order at five is exactly
five. With the additional tests of Theorem~\ref{thm:residual6},
$Y\le5^8$. If $X,Y>1$ then $X=p^6$ with $p\le479$ prime
and $Y$ is a power of a distinct prime in $\{3,5,7\}$.
\proofat{sec:residual6}
\end{introcorollary}

The independent-order result explains how far averaging extends.
The relevant line is the one \emph{before} evaluation. Its conjugate
appears in the finite reading but can have a different mass.
Let $F/\Q$ be totally imaginary Galois of degree $f$ and group
$G$. Choose arbitrary compactly supported nonnegative integral
step orders $a_g$ on $(0,\infty)$ and stepwise constant lines
$\Lambda_g(u)$ over $F$ wherever $a_g>0$. At $v\mid p$ put
$n_v=[F_v:\Q_p]/f$ and take flags $\alpha_v\in\mathbb P^1(F)$
with finitely supported weights $w_v\ge0$. Let $h$ use compatible
determinant-one Hermitian metrics and the maximum norm at finite
places. With $\delta_L$ the point mass at $L$, put
\[
 \mu_{\rm lines}=
 \frac1f\sum_{g\in G}\int a_g(u)\,\delta_{\Lambda_g(u)}\,dR(u)
 +\sum_v n_vw_v\delta_{\alpha_v}.
\]
Let $G_v^F$ be the normalized gain of \cite[Definition~10.1]{ASH9}
with evaluated marks $g\Lambda_g$. In the archimedean form
$A_\Gamma$ of \cite[Section~8.1]{ASH9} reverse the sign of
each cross term between different lines before evaluation.
Denote this form by $\mathcal A_\Lambda$.

\begin{introtheorem}[Independent orders and the metric criterion]\label{frontk}
Under the external volume and local results of
Section~\ref{sec:input}, the inequality
\[
 \sum_v n_v G_v^F \le \int h\,d\mu_{\rm lines}
                   +\frac{\mathcal A_\Lambda(a)}{2f}
\]
holds for every compatible metric as above if and only if
\[
 2\mu_{\rm lines}(\{L\})\le\mu_{\rm lines}(\mathbb P^1(F))
 \qquad\text{for every }L .
\]
With arbitrary masses the explicit correction in
Corollary~\ref{ind:any} suffices. At most one line requires
a correction. Corollary~\ref{ind:arbitraryfield} allows
orders indexed by the embeddings of any number field.
\proofat{sec:indord}
\end{introtheorem}

For stable masses, \cite[Theorem~10.2]{ASH9} already allows
independent orders, with an invariant majorant and a cost for
the differences between normalized orders. The necessity argument
is the metric test of
Chen \cite[Theorem~2.1]{chenrank}. That result allows arbitrary
rank. At rank two we change the construction of the ordered
lists, allowing classes defined by equality of lines and
removing the envelope cost. Proposition~\ref{ind:optimum} shows that for separate
lines the improvement can persist after optimizing the
envelope, even for stable data. We
make no claim of a higher-rank extension.

\section{Preliminaries and hypotheses}\label{sec:input}
The comparison supplies an inequality for one choice of marks,
weights and orders. To apply it to integers one must also bound the
local coefficients, establish that the resulting lists cover the
arithmetic domain and check those lists. We separate these steps
because the finite assertions can be tested independently.
Write $p^m\Vert n$ for $v_p(n)=m>0$, $[x]_+=\max(x,0)$ and $\one_I$ for an indicator. All logarithms without a subscript are natural. At $v\mid p$ write $\nu$ for the order with $\nu(p)=1$. In logarithmic local formulas the corresponding quantity is $-\log|x|_v=\nu(x)\log p$. Use normalized local weight $n_v=[E_v:\Q_p]/[E:\Q]$. In the spectral sections $J$ denotes a symmetric-power coefficient and $R$ may count slots. Starting in Section~\ref{sec:frames}, $J$ is an integer output, and $R$ denotes the mass of a profile. For arithmetic applications $h=\log_2\max(A,C)$, unless a subscript identifies a local height. An order retained on a reduced input must be checked afresh when a common factor is cancelled.

\subsection{Notation for the two comparisons}\label{v9:notation}
The volume calculation uses different objects from the integer
applications. Step functions have a common finite interval
refinement. Write $E$ for a working field of degree $e$. For
an algebraic row $x$ put
\[
 d_v(x)=\min_i(-\log|x_i|_v),\qquad
 h([x])=\frac1e\sum_{\iota:E\hookrightarrow\C}
 \log\|\iota x\|_\iota-\sum_v n_vd_v(x),
 \quad |p|_v=p^{-1}.
\]
In this calculation $\nu_v(x)=-\log|x|_v$ is logarithmic. A profile prescribes the number of readings of a line.
At base frequency $1\le u<p$ a slot is $(g,p^s u)$ for an
integer $s$ and a field automorphism $g$. Its line after
evaluation is obtained by applying $g$ to the specified row.
We use \cite[Sections~6.2, 6.6 and 8.1]{ASH9} for the
evaluation ring, pivot rule and scalar energy. A pivot is
computed on the common kernel of all earlier readings, with
earlier layers at the same slot divided out.
Put $R(b)=\sum_g\int b_g\,dR$ and $B(b)=\sum_g\int b_g\,dB$.
\begin{center}\small
\begin{tabular}{@{}p{.21\linewidth}p{.74\linewidth}@{}}
\toprule
Symbol&Meaning in the volume calculation\\\midrule
$V_v^E,\ C_v(b)$&Rank-two pivot sum with primitive marked rows, and the scalar sum of contacts of distinct unordered slots weighted by $b_sb_z$, respectively.\\
$\delta_v,\ D_E$&Logarithmic order of the local different and its weighted sum $\sum_v n_v\delta_v$.\\
$G_v^E$&Normalized gain $(V_v^E-C_v(a)/2-\delta_vR(a^2)/4)/e$. The reduced gain for common rational data is $G_v$.\\
$W(b)$&Scalar energy $A_\Gamma(b)+D_E R(b^2)/2+B(b)R(b)/e-\sum_v n_v C_v(b)$.\\
$n,r,J$&Symmetric degree, dimension $n+1$ and coefficient $n(n+1)(n+2)/6$ in the volume calculation.\\
$\mathsf S$&Common-profile reflection rule. The ordinary $S$ in a local score is a target height.\\
\bottomrule
\end{tabular}
\end{center}
For the integer problems $J$ again denotes the positive output.
In an arithmetic fibre calculation $R$ counts one profile, $\lambda$ is the
mass of order-two intervals divided by $R$, and $\Phi$ is the
scalar cost per unit mass. A polynomial $F(U)$ and the signed
parameter $Y$ are local to the fibre under consideration.

\paragraph{External results for reflection}
We use the following statements as given in the cited versions.
\begin{enumerate}
\item The volume comparison \cite[Theorem~8.4, (8.3)]{ASH9} requires a totally imaginary Galois field, a triangularization of the given packets, compatible Hermitian metrics and finite flags, and admissibility of all blocks. Lemma~\ref{sg15:finite} checks the finite presentation. Local contact, change of coefficients and null-profile estimates use \cite[(6.3), Lemmas~6.18, 9.2 and 9.6]{ASH9}. The unstable case uses \cite[Lemma~3.2]{ASH9}.
\item Davenport's estimate \cite{dav13} gives the cancellation of
M\"obius sums in fixed residue classes used in Lemma~\ref{lo15:majorant}.
\end{enumerate}
Lemmas~\ref{v8:trace}, \ref{lo15:cyclo} and~\ref{gr14:exact}
construct the means and the ordered packets at a single prime.
Theorem~\ref{sg15:rule} deduces $\mathsf S$ without an additional
reflection or scalar hypothesis. That proof uses a common
profile. For independent orders, Lemma~\ref{ind:offset} changes the
list construction, and the change of field uses \cite[Lemma~10.3]{ASH9}.
Theorem~\ref{frontk} is proved separately in Section~\ref{sec:indord}
and its consequences.

\paragraph{Arithmetic hypotheses}
The rational comparisons use \cite[Theorem~3.3]{ASH9} on
nonrational marks and the stability or excess test below
when a mark is rational. Section~\ref{sec:frames} specifies
the allowed choices of flags and weights. Each row includes the contact depths, derivative estimates, numerical enclosures, coverage of the projected domains and finite outcomes invoked in its proof. We distinguish a local estimate assumed at a given profile from a finite calculation with a specified domain, algorithm and recorded output. The latter is a computer-assisted step. Section~\ref{sec:code} identifies which searches were repeated and which use earlier runs. In either case the application requires a correct execution on the full stated domain.
\begin{enumerate}
\item For $(4,8)$ use the comparisons and local calculations
for \eqref{gauss:interval}, \eqref{r6l:inverse} and
Theorem~\ref{dh:height}. The rational-mark exception at eight
uses just the lower box in Lemma~\ref{r6f:test}. At smaller
thresholds the symmetric result in Appendix~\ref{auxl} uses
$\mathcal B_6=\{n:p^e\Vert n\Rightarrow e\ge6\text{ or }p\mid e\}$. The two
integer searches are given in Lemma~\ref{r6:join}. No prior
parity or height assumption is required.
\item For $(4,7)$ use the inputs of Lemma~\ref{seven:floor}, the profile and local inputs of Appendix~\ref{auxv} and the finite outcomes used there. Lemma~\ref{aux7} gives the inequalities used to construct the projected lists. The sum uses Lemma~\ref{v8:recip} with twelve real lines and assumes the finite tests of Theorem~\ref{gpu16:main}. For the difference the larger initial list and the sieve of Theorem~\ref{lp17:diff} suffice. The ternary refinement gives a separate smaller list.
\item For $(5,6)$ the larger five-full term uses the rational calculation of Proposition~\ref{r6f:budget} with the finite procedure of Lemma~\ref{r6f:test}. For the larger six-full term use both the rational frame and the relative pentagonal frame in Appendices~\ref{auxg} and~\ref{auxd}, using the single active embedding verified below
from \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. Proposition~\ref{auxrelative} derives the relative inequality, including the charge for each orbit of flags. The arithmetic estimates require their stated local inputs. Sections~\ref{r6f:sec} and~\ref{r6s:sec} give the complete finite tests. Corollary~\ref{rev:no-relative} gives another route, using the new difference calculation and, for the sum, the signed bounds at four against six.
\item The spacing argument applies \eqref{dh:ash} to the negative parameter of Section~\ref{prod10:sec}. The sign excludes rational marks. Lemma~\ref{prod10:lemma} derives the local costs for both profiles, including orders lowered by cancellation. Lemma~\ref{gap:finite} checks the remaining finite intervals independently of any height floor for powerful outputs.
\end{enumerate}

\begin{lem}[The exact fifth-power case]\label{extra:five}
Use the spectral theorem, the square case of Liu's classification
and the finite tests in \cite[Theorem~A]{fifthstudy}.
For coprime $x>|y|>0$, the integer $x^5+y^5$ has a simple prime.
\end{lem}
\begin{proof}
Apply the cited common-exponent theorem to the positive bases
$x,|y|$ at exponent five with the indicated sign. Its proof
uses the square case of Liu's cyclotomic classification and a
separate finite calculation. It uses neither the mixed-power
consequence of that article nor the projections below.
\end{proof}

The fourth and sixth powers require a different input.
\begin{lem}[Orientation for exact powers]\label{hyp:extra}
Let $A=x^4$ and $C=y^6$ be coprime with $x,y>0$ and put
$c=\log_2 C$. Use the
comparisons and finite tests of Lemma~\ref{orient:parity} only
at orders divisible by four on $A$ and six on $C$. For the
difference $C-A>0$ with odd inputs use the upper cut $c<109.50$ of
Proposition~\ref{gxi:shape} restricted to fourth powers in its first
finite test, and Theorem~\ref{pa17:test}. A positive powerful
output requires $A>C$, the difference sign and odd $x,y$.
\end{lem}
\begin{proof}
Equality would give $A=C=1$. For $m=v_2(A)$ and $n=v_2(C)$
we have $4\mid m$ and $6\mid n$. Lemma~\ref{orient:parity}
therefore leaves $m=n=0$. For the even differences with $A>C$ the only finite tests
on the fourth-power side below order sixteen have $m=4,8,12$.
Lemma~\ref{ex13:even} gives a separate verification for those
exact powers, independent of the odd-prime charge filters in
the general search. For a sum of odd inputs, $A+C\equiv2\bmod4$.
If $C>A$, the difference has $c\ge86$. The comparisons
in Proposition~\ref{gxi:shape} imply $c<114$ and require a
squarefree sixth root for $c\ge109.50$. Since $A$ is a fourth
power, only the $q=1$ part of that upper test is relevant.
Below $109.50$ we have $C=(y^3)^2$ and
Corollary~\ref{pa17:case} applies. Neither the nonsquare
tests nor the sizes of the projected lists enter this argument.
\end{proof}

\section{Proof strategy and dependencies}
The first diagram traces the proof of averaged reflection. The second shows which arithmetic exclusions use that comparison. The third separates the estimates for powerful outputs from the spacing argument, which allows an arbitrary positive difference. The fourth diagram separates the Witt argument from the searches for Theorems~\ref{frontg} and~\ref{fronth}. Heavy boxes mark the introductory results. A blue dashed box cites a source and a red dashed box identifies additional assumptions. Arrows point from premises to conclusions.

\tikzset{box/.style={draw=black!65,rounded corners=1.4pt,align=center,text width=4.44cm,minimum height=1.18cm,inner sep=3.2pt,font=\footnotesize},
 headline/.style={box,fill=black!6,very thick},
 cited/.style={box,dashed,draw=citeblue},
 assume/.style={box,dashed,draw=BrickRed,fill=BrickRed!3},
 edgeA/.style={-{Stealth[length=1.7mm]},semithick,draw=black!75}}
\begin{figure}[htbp]\centering
\begin{tikzpicture}
\node[cited] (a) at (0,0) {Local rules\\\cite[Lemmas~6.18, 9.2]{ASH9}};
\node[cited] (b) at (5.1,0) {Scalar estimates \cite{dav13}\\and \cite[Lemma~9.6]{ASH9}};
\node[box] (c) at (10.2,0) {Trace and ordered lists\\Lemmas~\ref{v8:trace}, \ref{gr14:exact}};
\node[box] (d) at (0,-1.85) {Symmetric volumes\\Lemmas~\ref{lo15:sym}, \ref{lo15:common}};
\node[box] (e) at (5.1,-1.85) {Domination and prime\\Lemmas~\ref{lo15:majorant}, \ref{lo15:cyclo}};
\node[box] (f) at (10.2,-1.85) {Admissibility\\Lemma~\ref{sg15:finite}};
\node[cited] (g) at (5.1,-3.7) {Volume comparison\\\cite[Theorem~8.4]{ASH9}};
\node[box] (h) at (10.2,-3.7) {Remainder\\Lemma~\ref{sg15:vanishing}};
\node[headline] (i) at (5.1,-5.55) {Theorem~\ref{sg15:rule}\\Theorem~\ref{fronta}};
\node[box] (j) at (10.2,-5.55) {Fibre counts\\Corollary~\ref{sg15:apply}};
\foreach \x/\y in {a/d,b/e,c/f,e/f,f/h,g/i,i/j}{\draw[edgeA] (\x)--(\y);}
\draw[edgeA] (h.south west) -- (i.north east);
\draw[edgeA] (d.south) |- (i.west);
\end{tikzpicture}
\caption{Averaging with one common profile. Lemma~\ref{radius19:permlemma} separately tests permutations at fixed profile.}
\end{figure}

\begin{figure}[htbp]\centering
\begin{tikzpicture}
\node[assume] (a) at (0,0) {Gaussian comparison\\and small boxes};
\node[assume] (b) at (5.1,0) {Projections at seven\\and Corollary~\ref{sg15:apply} for sums};
\node[assume] (c) at (10.2,0) {Local bounds at five\\and finite tests};
\node[box] (d) at (0,-1.87) {Double targets\\Theorem~\ref{r6l:frame}};
\node[box] (e) at (5.1,-1.87) {Two sieves\\Theorems~\ref{gpu16:main}, \ref{lp17:diff}};
\node[box] (f) at (10.2,-1.87) {Forward and reverse\\Results~\ref{r6f:forward}, \ref{r6s:diffbox}, \ref{r6:gpu}};
\node[box] (g) at (0,-3.74) {Intersection at eight\\Lemma~\ref{r6:join}, Theorem~\ref{r6:eight}};
\node[box] (h) at (5.1,-3.74) {Fourth and seventh\\Corollary~\ref{lp17:both}};
\node[box] (i) at (10.2,-3.74) {Fifth and sixth\\Theorem~\ref{r6:six}};
\node[headline] (j) at (5.1,-5.61) {Theorem~\ref{frontb}\\Three signatures};
\node[box] (k) at (0,-7.48) {Signed fifth powers\\Lemma~\ref{extra:five}};
\node[headline] (l) at (5.1,-7.48) {Corollary~\ref{frontd}\\Minimum orders};
\node[box] (m) at (10.2,-7.48) {Orientation and parity\\Lemma~\ref{hyp:extra}};
\node[headline] (n) at (5.1,-9.35) {Corollary~\ref{fronte}\\Mixed powers};
\foreach \x/\y in {a/d,b/e,c/f,d/g,e/h,f/i,h/j,j/l,k/l,l/n}{\draw[edgeA] (\x)--(\y);}
\draw[edgeA] (g.south) |- (j.west);
\draw[edgeA] (i.south) |- (j.east);
\draw[edgeA] (m.south) |- (n.east);
\draw[edgeA] (k.south) |- (n.west);
\end{tikzpicture}
\caption{The first column treats neighbours independently. In the last column the joint bounds of Proposition~\ref{r6s:bounds} use Lemmas~\ref{r6a:reflection}, \ref{r6a:rational}, \ref{r6f:positive} and~\ref{r6f:short}. The sum reductions use Lemma~\ref{r6s:sums} and Corollary~\ref{r6s:residual}. For the mixed powers the output test also uses Lemma~\ref{v8:exactpowers}.}
\end{figure}

\begin{figure}[htbp]\centering
\begin{tikzpicture}
\node[cited] (a) at (0,0) {Rational comparison\\\cite[Theorem~3.3]{ASH9}};
\node[box] (b) at (5.1,0) {Two inequalities\\Lemma~\ref{prod10:lemma}};
\node[box] (c) at (10.2,0) {Powerful outputs\\Theorem~\ref{prod10:powerthm}};
\node[box] (d) at (0,-1.85) {Finite range\\Lemma~\ref{gap:finite}};
\node[headline] (e) at (5.1,-1.85) {Common factors\\Theorems~\ref{prod10:spacing}, \ref{frontc}};
\node[box] (f) at (10.2,-1.85) {Two orientations\\Corollary~\ref{prod10:both}};
\foreach \x/\y in {a/b,b/c,b/e,c/f,d/e}{\draw[edgeA] (\x)--(\y);}
\end{tikzpicture}
\caption{The proof of Theorem~\ref{frontc} uses neither open exclusion. The right column also uses the height cuts and reciprocal estimate specified in the text.}
\end{figure}
\begin{figure}[htbp]\centering
\begin{tikzpicture}
\node[cited] (a) at (0,0) {Counted vanishing \cite{wc:aac}\\and two columns \cite{wc:merged}};
\node[box] (b) at (5.1,0) {A signed sum and\\Frobenius reduction};
\node[headline] (c) at (10.2,0) {Effective bounds\\Proposition~\ref{frontf}};
\node[assume] (d) at (0,-1.8) {Rational and all-real\\estimates for $C-A$};
\node[box] (e) at (5.1,-1.8) {Two projections and\\the fourth-full search};
\node[headline] (f) at (10.2,-1.8) {Difference without $\mathsf S$\\Theorem~\ref{frontg}};
\node[assume] (g) at (0,-3.6) {Signed height bounds\\and the square condition};
\node[box] (h) at (5.1,-3.6) {Residues at three and five\\and signed fifth powers};
\node[headline] (i) at (10.2,-3.6) {Height and output\\Theorem~\ref{fronth}};
\foreach \x/\y in {a/b,b/c,d/e,e/f,g/h,h/i}\draw[edgeA] (\x)--(\y);
\end{tikzpicture}
\caption{The first row applies to every placement. The second proves the difference part of Theorem~\ref{frontg}. Its sum part also uses $\mathsf S$. The third uses the original factor lists and is independent of the new dyadic calculation.}
\end{figure}

\section{Symmetric local volumes and a construction with one auxiliary prime}
\label{lo15:sec}

There are two distinct issues in the comparison with a reflected
term. The finite places have to accommodate different trace orders
at different automorphisms. At infinity the scalar operations need
two extensions with opposite exterior signs. We give a calculation
of the first kind for every positive symmetric degree. For the
second we work over a single fixed cyclotomic enlargement. Thus the
argument below uses neither a formula for primitive characters of
composite conductor nor a limit over cyclotomic extensions.

\subsection{The local calculation in an arbitrary degree}

We use the coefficient ring $S$, the slot parameters
$\xi_\tau$ and the evaluation maps $\theta_\tau$ of
\cite[Section~6.2]{ASH9}. In this subsection the rational prime
under $v$ is denoted by $\ell$. The inputs are the regular
evaluation parameters and their contacts \cite[(6.3)]{ASH9},
the pivot, scaling and continuity rules of
\cite[Definition~6.17 and Lemma~6.18]{ASH9}, and the normalization
\cite[(10.2)]{ASH9}. Write $e=[E:\Q]$,
$r=n+1$, $J=n(n+1)(n+2)/6$, and let $R$ count all slots.
The letter $a$ may here stand for a separate order at each slot.
For a representative $\lambda_g(u)$ of the line before evaluation
put
\[
 U_v=\sum_g\int a_g(u)d_v(g\lambda_g(u))\,dR(u).
\]
The notation $d_v$ means the minimum valuation of the two entries.

\begin{lem}[Offsets of any integral size]\label{lo15:sym}
Let $a,b$ be nonnegative integer step profiles of compact
support and put $m=b+na/2$, where $n\ge1$ need not be even.
At every slot complete $\lambda$ to a determinant-one pair
$(\lambda,\mu)$ and give $\lambda^i\mu^{n-i}$ order $b+ia$,
$0\le i\le n$. Use the symmetric power of the rank-two flag
with weights $w_v(i-n/2)$. Then its volume is
\[
 D_v^{(n)}
   =J\bigl(V_v^E+U_v-C_v(a)/2\bigr)+rC_v(m)
   =eJ G_v^E+JU_v+\frac{J\delta_v}{4}R(a^2)+rC_v(m).
\]
Here $V_v^E$ uses a primitive representative at the slot.
In particular the second identity holds with independent integer
offsets, including a common addition that varies over automorphisms.
\end{lem}

\begin{proof}
We compute at one base frequency with shifts in the value group.
Use the monomial substitution matrix $\rho_n$ in the ordinary
monomials, ordered by decreasing $i$. It satisfies
$\rho_n(BC)=\rho_n(B)\rho_n(C)$ and
$\det\rho_n(B)=(\det B)^{n(n+1)/2}$ by polynomial identity.
Thus integral changes of coordinates on the rank-two kernel
induce integral changes in degree $n$ with integral inverses.
There is no division by binomial coefficients.

We first impose only the orders $ia$. Write $B$ for a current
rank-two kernel basis including the original shifts. Initially
the corresponding basis in degree $n$ is $\rho_n(B)$, since
the two initial shifts are opposite. Choose brackets
$T_d,T_d^{-1}$ for the two shifts and $T_d^{2i-n}$ for the
induced shifts, using bracket independence in
\cite[Lemma~6.18]{ASH9}. We show that the same
relation persists after each rank-two layer. Work at a slot
$\tau=(g,s)$ where $j$ layers have already been obtained, put
$\xi=\xi_\tau$, and make an integral change of basis clearing
the second entry of the next evaluated row. Use the thickening
$D=S[1/\ell]/(\xi^n)$ and form
\[
 T=\begin{pmatrix}\lambda B/\xi^j\\ \mu B\end{pmatrix},
 \qquad
 \theta_\tau(T)=\begin{pmatrix}X&0\\ *&Y\end{pmatrix}.
\]
For the division one may start modulo $\xi^{n(j+1)}$.
Inverse brackets are units after evaluation and hence in the
thickening. The initial determinant is a unit at every slot,
and each rank-two layer inserts its parameter in the determinant.
If $j_\omega$ is the current depth at $\omega$,
\[
 x=\nu_v(X),\qquad
 z=\nu_v(XY)=\sum_{\omega\ne\tau}
            j_\omega\,\nu_v(\theta_\tau(\xi_\omega)).
\]
In particular $T$ is invertible over $D$.

For $0\le t\le n$ define the submodule
\[
 L_t=\bigoplus_{i=0}^n \xi^{\min(i,t)}D\,e_i\subset D^r .
\]
Both $T$ and $T^{-1}$ have upper right entry in $(\xi)$. For
either matrix the $(i,k)$ entry of its symmetric substitution
is divisible by $\xi^{\max(i-k,0)}$, by counting the factors
from the first row. Since
\[
 \min(k,t)+\max(i-k,0)\ \ge\ \min(i,t),
\]
we have $\rho_n(T)L_t=L_t$ for every $t$. After the previously
attained factors $\xi^{ij}$ have been removed, the new row map
is $\rho_n(T)$. Hence the kernel of the first $\min(i,t)$
additional conditions on all rows is precisely the indicated
column divisibility. This conclusion holds for the integral
input coordinates too. Indeed $S/(\xi^q)$ is $\ell$-torsion
free for $q\ge1$, by its successive layers
$S/(\xi)\simeq\mathcal O_{\C_\ell}$.

For the transition $L_t\to L_{t+1}$ only indices $i>t$
are active. After division by $\xi^t$ the map on these
coordinates is triangular with diagonal $X^iY^{n-i}$.
The inputs range over independent copies of $\mathcal O_{\C_\ell}$.
The sum of the pivot valuations is the valuation of this
determinant. Impose the rows in decreasing index order and
each nonzero diagonal entry forces the corresponding evaluated
input to vanish before the next row. At $t=n$ the kernel
update multiplies column $i$ by $\xi^i$, exactly
$\rho_n(\operatorname{diag}(\xi,1))$. This proves the
induction. The total contribution before the discount is
\[
 \sum_{i=0}^n i\bigl(ix+(n-i)(z-x)\bigr)
       =J(x-z/2)+r(n/2)^2z .
\]
Each later rank-two layer counts one contact with each earlier
layer at a different slot. Multiplication by $\ell^{-s}$ turns
the term $\nu_v(\theta_\tau(\xi_\omega))$ into the symmetric
contact of \cite[(6.3)]{ASH9}. Integrating therefore gives
$J(V_v^E+U_v-C_v(a)/2)+rC_v(na/2)$, using the scaling rule for
the chosen representative.

Now insert one extra layer on all $r$ rows at an arbitrary
slot. If the current means are $m_\omega$, the kernel
determinant is a unit times
$\prod_\omega\xi_\omega^{rm_\omega}$. All exponents are
integers even for odd $n$. The row matrix has determinant
one. Dividing out its attained row orders cancels the entire
factor $\xi_\tau^{rm_\tau}$. The evaluated map for the new
list is invertible and its determinant valuation equals
\[
 r\sum_{\omega\ne\tau}m_\omega
                        \nu_v(\theta_\tau(\xi_\omega)).
\]
The pivot sum on this list equals this value by triangular
elimination over the valuation ring, taking a least-valuation
entry of each successive row as pivot. The new kernel multiplies
every column by $\xi_\tau$. After discounting this is exactly
the increment of $r$ times the contact sum on the current
means, because that sum has no diagonal. Iteration replaces
$na/2$ by $m$. Continuity in the original shifts and the
definition of $G_v^E$ give the result.
\end{proof}

\begin{lem}[Common evaluated line]\label{lo15:common}
Suppose the rank-two flag is rational with integral unimodular
basis, $a$ depends only on frequency and $g\lambda_g(u)$ is
a common representative at that frequency. Under the
change of coefficients \cite[(9.2) and~(9.3)]{ASH9},
$G_v^E$ is the rational gain. This identification puts no
condition on the offsets in Lemma~\ref{lo15:sym}.
\end{lem}
\begin{proof}
Apply the change of coefficients to the primitive rank-two
calculation at $v$ and to the scalar profile $a$ alone.
Primitivity may be arranged by scaling the common evaluated
representative and pulling that choice back at each $g$.
After division by $e$, the first change contributes
$\delta_v R_0(a^2)/2$, where $R_0$ integrates over frequency
alone. Subtracting half the scalar contact removes
$\delta_v R_0(a^2)/4$. The different in \cite[(10.2)]{ASH9}
removes the remaining quarter. This proves the assertion
without applying a common-order formula to the whole block.
\end{proof}
\subsection{A null majorant on the same cyclotomic field}

Fix an odd prime $p$ unramified in the initial Galois field $F$,
put $E=F(\zeta_p)$, and use clusters above the pairs
$h,-h$ in $H_p=(\Z/p\Z)^\times$. In this subsection a carry
means one of the binary profiles of \cite[(9.14)]{ASH9} at
modulus $p$, including the unshifted case. We use the two
truncation estimates of \cite[Lemma~9.6]{ASH9} at this prime
only. We will also use the M\"obius sum estimate of
\cite{dav13} in fixed residue classes. Throughout the proof of the reflection
rule we take $F$ totally imaginary, enlarging it if needed.
The Eisenstein polynomial of $1-\zeta_p$ at a prime above $p$
gives $\operatorname{Gal}(E/\Q)=\operatorname{Gal}(F/\Q)\times H_p$.
Each conjugation interchanges the two sides of every cluster.
We write $dR=du/u^2$, $dB=du/u$ and use the scalar energy $W$
of \cite[Section~8.1]{ASH9}.

\begin{lem}[Dyadic domination]\label{lo15:majorant}
Fix a side $h_0\in H_p$, $0<l<r$ and an integer $Y>r/l$.
There is a finite signed integer combination $f$ of carries
agreeing with
$\mathbf1_{h=h_0}\mathbf1_{[l,r)}$ for $u<Yl$.
There is also a nonnegative locally finite sum $G$ of
unshifted carries, vanishing below $Yl$, such that
$|f_h|\le G$ on $[Yl,\infty)$ for every $h$. For each fixed
$A>0$,
\[
 \int_{Yl}^\infty G(u)\,\frac{du}{u^2}
       \ll_{p,l,r,A}(1+\log Y)^{-A}.
\]
For fixed $Y$ the number of summands of $G$ needed below $X$
is $O_{p,l,r,Y}(1+\log X)$, counting multiplicities for $X\ge2$.
\end{lem}
\begin{proof}
Use the following version of the trace construction. Put
\[
 \begin{aligned}
 \theta_{d,h}&=\{-h(dh_0)^{-1}/p\},\qquad
 s=\frac{l^{-1}-r^{-1}}p\sum_{\substack{d\le Y\\p\nmid d}}
                                  \frac{\mu(d)}d,\\
 D_0&=\max(1,\lceil Yl|s|\rceil),\\
 f_h(u)&=
 \sum_{\substack{d\le Y\\p\nmid d}}\mu(d)
 \left(\left\lfloor\frac{u}{pdl}+\theta_{d,h}\right\rfloor
      -\left\lfloor\frac{u}{pdr}+\theta_{d,h}\right\rfloor\right)
 -\operatorname{sgn}(s)D_0\lfloor |s|u/D_0\rfloor .
 \end{aligned}
\]
The inverse in $\theta$ is taken modulo $p$. Below $Yl$,
a jump at $kl$ or $kr$ requires $k\equiv h/h_0\bmod p$
and $d\mid k$. Its coefficient before choosing the
endpoint sign is $\sum_{d\mid k}\mu(d)$, so only $k=1$
contributes. The last floor vanishes there. Complete each
difference by its unshifted third floor to obtain the shifted
carries. The residual positive and negative unshifted slopes
have equal total. Merging two slopes at a time on each side
expresses their difference as signed unshifted carries.

Here are the uniform estimates needed for domination. The
sum of $\mu(d)$ up to $x$ on any residue class modulo $p$
is $O_{p,B}(x/(1+\log x)^B)$ for each $B>0$, by additive
orthogonality and \cite{dav13}. Partial summation gives
$s=O_{p,l,r,B}((1+\log Y)^{-B})$ for every $B$, using
the limit zero at one of
$1/(\zeta(z)(1-p^{-z}))$. Indeed the preceding bound gives
convergence of the series at one, so the Euler product for
real $z>1$ determines its limit.
Subtract the linear part from each difference of floors
and also from the last correction. The individual errors
are bounded by two and the final one by $D_0$. Thus
$\sup_{h,u}|f_h(u)|=O_{p,l,r}(Y)$.

Let $W=(1+\log Y)^A$. On $Yl\le u\le 2WYl$, terms
$d\le Y/W$ after linear subtraction contribute $O(Y/W)$.
For larger $d$ in a fixed residue class the shift is fixed.
Each floor changes at most $O_{p,l,r}(W^2)$ times as $d$
increases, since $u/d\le 2lW^2$. The sum of $\mu$ on any
subinterval in that class is $O_{p,A}(Y/W^3)$, uniformly
by the preceding estimate. Thus the sum of the two floors
against $\mu$ on this range is $O_{p,l,r,A}(Y/W)$.
By partial summation the subtracted linear terms cost
$O_{p,l,r,A}(u/W^2)=O_{p,l,r,A}(Y/W)$ as well.
Since $D_0=O_{p,l,r,A}(Y/W)$ this proves the improved
uniform bound on the indicated range.

For $T_j=2^jYl$ let $b_j$ be the maximum of $|f_h|$ over
all sides on $[T_j,2T_j)$. This is a nonnegative integer.
Take
\[
 G(u)=\sum_{j\ge0} b_j
 \left(\left\lfloor\frac{u}{T_j}\right\rfloor
         -2\left\lfloor\frac{u}{2T_j}\right\rfloor\right).
\]
The $j$th carry is binary, equals one on the specified
interval and vanishes below it. Its integral is at most
$1/T_j$. For $2^j\le W$ use $b_j\ll Y/W$, and for the
remaining terms use $b_j\ll Y$. Both geometric sums are
$O_{p,l,r,A}(1/W)$. The assertion about the number of
summands follows from the global bound on $b_j$.
\end{proof}

\subsection{Nonnegative trace orders and scalar comparisons}

The extra copies of a symmetric power will have different integer
offsets. We first construct all of their means in the same field.
The sign of the extension will allow us to restore each offset
with a single comparison.

\begin{lem}[Nonnegative trace orders]\label{v8:trace}
Let the marked region consist of $t\ge1$ disjoint half-open
intervals in $[u_-,u_+)$, where $0<u_-<u_+$. Let $a$ have
constant integer value between $1$ and $D$ on each interval.
Choose one element of each pair $h,-h$ of $H_p$ for the first
side and the other for the second. A coordinate is an interval
together with a choice of side, giving $b=2t$ coordinates.
For even $n\ge2$ and fixed $L\ge2D$, let $Z=2^\nu-1$ be least
with $Z\ge Ln$. Put $e=[E:\Q]$.

Given $\eta>0$, there is a fixed core $[u_-,H)$ with a finite
partition independent of $n$. For each
$\sigma=(i_1,\ldots,i_b)\in\{0,\ldots,Z-1\}^b$ there is a
nonnegative integer step profile $B_\sigma$ on this partition,
zero outside the core, with a common baseline $T\ge na/2$ and
\[
 B_\sigma=T+i_j\ \text{on coordinate }j,\qquad
 B_\sigma=T+E_\sigma\ \text{off the marked region}.
\]
Here $T,B_\sigma$ depend on the automorphism only through $H_p$,
are $O_\eta(n)$ with the original data fixed, and satisfy
\[
 |W(B_\sigma)|\le e\eta n^2,\qquad E_\sigma\ge0,\qquad
 \int E_\sigma(g,u)\,dR(u)\le\eta n\quad\text{for every }g .
\]
We extend $E_\sigma$ by zero on the marked region. Its support
lies above $2u_+$.
\end{lem}
\begin{proof}
For coordinate $j$ sum the functions $f+G$ of
Lemma~\ref{lo15:majorant} over the residues of its side with
the indicated interval. Call the sum $P_j$. It is nonnegative
everywhere and equals the coordinate indicator below $Yu_-$.
Take a common $Y$ with $Yu_->2u_+$ so large that at each
automorphism
\[
 \int_{Yu_-}^\infty P_j\,dR \le \frac{\eta}{b(2L+1)} .
\]
This is possible because each summand is at most $2G$ on its
tail. Write $P_j^{[H]}$ for truncation to $u<H$ with $H>Yu_-$.
Take
\[
 T=\lceil Dn/2\rceil\sum_j P_j^{[H]},\qquad
 B_\sigma=T+\sum_j i_jP_j^{[H]} .
\]
The indicator property and $Z/n\le2L+1$ give all assertions
except the energy estimate and the choice of $H$.

With $Y$ fixed, $B_\sigma/n$ is a signed combination of
$O_Y(1+\log H)$ truncated carries with bounded coefficients
and bounded slopes, uniformly in $\sigma,n$. Applying
\cite[Lemma~9.6]{ASH9} to every pair gives
\[
 \sup_{n,\sigma}\frac{|W(B_\sigma)|}{e n^2}
      \ll_Y \frac{(1+\log H)^5}{H}.
\]
Fix $H$ so that the right-hand bound is at most $\eta$.
The finitely many $P_j^{[H]}$ give the required partition.
\end{proof}

On the core of a single cluster call a profile uniform if it is
constant over the automorphisms on each side at each frequency.
A localized order vanishes elsewhere, apart from a common
addition described below. The two outputs of a scalar comparison
are its minimum and maximum, in that order. They are the orders
on the diagonal and its quotient.

\begin{lem}[One fixed auxiliary prime]\label{lo15:cyclo}
Fix the parameters of Lemma~\ref{v8:trace}, the core partition
and a bound on prescribed orders divided by $n$, collectively
$\mathcal T$. Up to a common addition $U$ one can supply or
absorb any localized uniform nonnegative integer profile $c$
within that bound. One can also supply $c+Z\mathbf1_S$ for
any set $S$ of core pieces in the cluster, allowing a different
indicator at each automorphism.

For every $\epsilon>0$ and integer $K\ge1$ these operations
have archimedean cost $O_{\mathcal T}(\epsilon n^2)$ each.
In the common truncation limit the absolute dispersion and
absolute residual energy per operation are bounded by
\[
 O_{\mathcal T,\epsilon,K}(n),\qquad
 O_{\mathcal T,\epsilon}\bigl(K(1+n/K)^2\bigr),
\]
respectively. With $\mathcal T,\epsilon,K$ fixed, the number
of packet rows and comparison depth are bounded, and the
integrated packet orders against $dR$ are $O(n)$, uniformly
in the truncation. All operations use the same field $E$
and the same dyadic shares.
\end{lem}

\begin{proof}
For the scalar operations choose a new integer $Y$, independently
of the trace cutoff. For every unit prescription on a core
interval $[l,r)$ of a single side use
Lemma~\ref{lo15:majorant}, with $Yu_->2H$ and $Y$ so large
that $\int G\,dR\le\epsilon$ for each prescription.
Use $f+G$ and $f-G$ for the two extensions of that unit.
They are exact on the entire core, including zero on the
other sides. Outside that core the former is nonnegative
and the latter nonpositive, and both vanish up to $Yu_-$
there. Extend additively to a nonnegative profile $b$
supported on the selected cluster, and truncate at $X>H$.
Write the results as $D^+b,D^-b$. The first extension is
monotone in $b$. At each automorphism the integral of the
absolute exterior value of either extension is
$O_{\mathcal T}(\epsilon n)$ for $b=O_{\mathcal T}(n)$.
The constant is independent of the new $Y$, since each
unit contributes at most $2\int G\,dR$.

\smallskip
\noindent\emph{Nonnegative packets.}
Some positive extensions now also have negative coefficients
in their carry representations. Include both signs of extension
when forming the common addition $U$. More precisely, for each
carry type add its largest negative multiplicity in absolute
value over all the individual lines to be supplied as packets.
The bound on the prescriptions is independent of $K$ and of
the number of copies. One may take the maximum over all
prescriptions within that bound. This adds $O_{\mathcal T,\epsilon}(n)$
copies for each fixed signed term and for each dyadic band
of each unit prescription. The geometric integral bound gives
$R(U)=O_{\mathcal T,\epsilon}(n)$ uniformly in $X$.
Actual packet inputs are now sums of nonnegative binary
carries and possibly $Z\mathbf1_S$. Addition of $U$ commutes
with minimum and maximum and preserves the comparison gaps.

At fixed $n$ the number of terms with multiplicities per line
is $O_{\mathcal T,\epsilon,n}(1+\log X)$, with all slopes bounded.
Reserve $Z$ leaves of share $1/(Z+1)$ for the binary increment,
using zero when absent. Split the remaining share equally
over the least power of two sufficient for every carry list.
The inverse shares are then $O_{\mathcal T,\epsilon,n}(1+\log X)$.
By \cite[Lemma~9.6]{ASH9} the pairing of two truncated carries
is $O_p((1+\log X)^3/X)$ with the fixed slope bound. Their
pairings with any fixed core profile are
$O(\exp(-c_p\sqrt{\log X}))$ for some $c_p>0$.
Both estimates absorb any fixed power of $1+\log X$.
Thus in this limit the dispersion of a packet with increment
$Z\mathbf1_S$ is just
$(Z(Z+1)-Z^2)W(\mathbf1_S)$, and without the increment it
vanishes. The same estimates leave only the energy of the
fixed core discrepancy on every scalar remainder and give
$W(U+B_{\mathbf i})\to W(B_{\mathbf i})$.

\smallskip
\noindent\emph{Absorption.}
Omit $U$ in the description of every comparison. Suppose
a line has uniform order $c$ on the chosen cluster core and
equals $D^+b$ elsewhere, where $0\le b\le c$ is uniform.
For $0\le j\le K$ put
\[
 c_j=b+\lfloor (1-j/K)(c-b)\rfloor .
\]
At step $j\ge1$ compare the continuing line with a fresh
$D^+c_j$ and continue with the minimum. Its core is $c_j$
and its exterior remains that of $D^+b$ by monotonicity.
The maximum equals $D^+c_j$ plus the localized discrepancy
$c_{j-1}-c_j$. The final minimum is $D^+b$. The only surviving
energies come from $K$ discrepancies of size
$O_{\mathcal T}(1+n/K)$ on a fixed partition. This proves
the residue bound by quadraticity. Taking $b=0$ absorbs a
localized uniform line.

\smallskip
\noindent\emph{Supply.}
For a prescribed uniform $c$ let $b$ be its pointwise remainder
modulo $Z$. Take the minimum of $Z$ on the chosen cluster core
and $D^+b$. This gives the localized $b$. The maximum has
core value $Z$ and exterior $D^+b$, so the preceding procedure
absorbs it. To raise the current localized order $b$ by $Z$ on
the pieces $S$ still requiring a step, compare it with
$D^-b+Z\mathbf1_S$. The maximum is the desired localized
increase and the minimum is $D^-b$, of vanishing limiting
energy. Since $Z\ge Ln$, only a bounded number of lifts is
needed. Finally to supply $c+Z\mathbf1_S$ with arbitrary
labels, take the minimum of the localized uniform order $c+Z$
and $D^+c+Z\mathbf1_S$. Absorb the maximum with core $c+Z$
and exterior $D^+c$ as above.

\smallskip
\noindent\emph{Cost.}
By \cite[(9.23)]{ASH9}, only gaps of opposite signs on
interacting slots contribute. In each of the preceding
comparisons the gaps have one weak sign on the chosen core
and the opposite weak sign outside. A nonzero exterior gap
occurs only at $v\ge Yu_->2H$. For $u<H$ both kernels are
bounded by $2/v$, changing $dB(v)$ to at most $2\,dR(v)$.
The exterior integral of the gap is $O_{\mathcal T}(\epsilon n)$
at each automorphism. In the $K$ lowering steps the absolute
core gaps telescope to $c-b=O_{\mathcal T}(n)$. All other
comparisons have bounded count and gaps $O_{\mathcal T}(n)$
on the core. This proves the stated cost independently of $K$.
The mass bound follows by adding the core, exterior and $U$
estimates. Each comparison is a fixed two-row change of
coordinates, and there are $O_{\mathcal T}(K)$ comparisons.
\end{proof}

\begin{rem}[Finite controls]\label{lo15:checks}
The program \path{new15/local/check.py} checks $240$ substitution
matrices, including inverse matrices, in
$\mathbb F_\ell[z]/(z^n)$ for $\ell=2,3,5,7$ and $1\le n\le10$.
There are $104\,520$ divisibility tests for entries at the
different levels and $512$ arithmetic checks of the pivot
sum through $n=128$. A second test constructs the signed
carry lists for $72$ unit prescriptions at $p=3,5,7$ and
$Y=8,13$. It checks their exact core values and both
exterior signs on $29\,110$ subintervals up to $16Yl$.
These are tests of finite algebra and finite initial intervals.
The evaluation rings in the volume argument and the uniform
tail bound require the preceding proofs.
\end{rem}

\section{A fixed field for the mixed reflection rule}
\label{sg15:sec}

We now deduce the averaged rule of Theorem~\ref{fronta}
from the filtered volume theorem of \cite{ASH9}, with its
local and null-profile lemmas. In particular, the volume
estimate for our finite lists is an application of
\cite[Theorem~8.4]{ASH9}. It need not be imposed separately
on an enlarged class of presentations. We use one auxiliary
prime and the exact ordered lists of Lemma~\ref{gr14:exact}.
Neither the auxiliary construction for composite conductors in
Lemma~\ref{tr13:composite} nor a per-embedding signed
inequality enters the deduction. We give the finite hypotheses
and limit argument explicitly. The cited volume theorem remains
an external input.

\subsection{Rational data and a finite presentation}

Use the rational flags of \cite[Section~2.1]{ASH9} over a
finite Galois extension $F$ of $\Q$. Thus at a finite place $v$ the flag
is given by the rows $\alpha_v,\beta_v$ of a matrix in
$\operatorname{GL}_2(\Z)$ and a nonnegative weight $w_v$,
with only finitely many positive weights. Use a single
$L_0\in\operatorname{SL}_2(\R)$ for the metric. Let $a$ be
a nonnegative integer step function compactly supported in
$(0,\infty)$ and $P(u)$ a line in $\mathbb P^1(F)$ on the
marked pieces, constant on each piece of a finite partition.
Write $B_0(a)=\int a\,dB$, $R_0(a)=\int a\,dR$ over frequency
alone. In this section $B,R$ without a subscript also sum
over the automorphisms of the working field.

For each $\tau:F\hookrightarrow\C$ let
$c_\tau=\tau^{-1}\circ\overline{\phantom{x}}\circ\tau$.
Define
\begin{align}
 p(u,v)&=[F:\Q]^{-1}\#\{\tau:c_\tau P(u)=P(v)\},
 \label{sg15:prob}\\
 D_{\rm av}(a)&=\frac14\iint
  \frac{a(u)a(v)(1-2p(u,v))}{u+v}\,dB(u)\,dB(v).
 \label{sg15:D}
\end{align}
The integral runs over the full marked square. The probability
is symmetric since each $c_\tau$ is an involution. Both formulas
are invariant under Galois enlargement by restriction of
embeddings. We retain $C_P$ from \cite[(2.3)]{ASH9} and
$G_v$ from \cite[(2.2)]{ASH9}.

Enlarge $F$ first to be totally imaginary, if necessary.
Choose once and for all an odd prime $p_0$ unramified there.
Use $E=F(\zeta_{p_0})$, $e=[E:\Q]$ for all subsequent choices
of approximation parameters. Pull finite flags and weights up
by restriction of places. A frequency $u$ gives at the slot
$(g,u)$ the line $g^{-1}P(u)$ before evaluation. For every
line $V$ over $E$, assume for the moment that
\begin{equation}\label{sg15:stable}
 \sum_{v:[\alpha_v]=V}n_vw_v+
 \frac1e\sum_{g\in\operatorname{Gal}(E/\Q)}
 \int_{\{u:g^{-1}P(u)=V\}} a\,dR
 \ \le\ \frac12\left(\sum_v n_vw_v+R_0(a)\right).
\end{equation}
This is precisely stability over the original field. A new line
has zero mass, each conjugate of a mark occurs equally often,
and the weights of the places above a given place add to its
weight. The heights and rational gains descend under the same
restriction.

Refine a nonempty marked partition so that each marked line is constant on each of the resulting $t$ intervals. Choose $D\ge\max(1,\|a\|_\infty)$. For even $n\ge2$ put
\[
 r=n+1,\qquad J=n(n+1)(n+2)/6,\qquad
 Z=2^\nu-1,\quad N=Z^{2t},
\]
where $\nu$ is least with $Z\ge 2Dn$. Thus $Z=O_D(n)$.
Work with the one-prime form of the scalar constructions
in Lemma~\ref{lo15:cyclo}. Use the means $B_\sigma$ of
Lemma~\ref{v8:trace} and the common addition $U$ at
a finite truncation $X$, and write $b_\sigma=B_\sigma+U$.
The desired orders, including the common addition, are
\begin{equation}\label{sg15:orders}
 q_{\sigma,i}=b_\sigma+(i-n/2)a,\qquad 0\le i\le n .
\end{equation}
Choose one representative $\lambda$ of each mark and a
complement $\mu$ of determinant one. Pull both back by
$g^{-1}$ at the slot and use the standard pair off the marked
region.

\begin{lem}[Finite admissibility]\label{sg15:finite}
For every sufficiently large finite $X$, with the auxiliary
choices in Lemma~\ref{lo15:cyclo}, one can realize
\eqref{sg15:orders} on $N$ admissible symmetric blocks and
only scalar blocks besides them. The realization satisfies
\cite[Definitions~8.1 and~8.3]{ASH9} with the orthogonal sum
of the prescribed symmetric metrics and unit scalar metrics.
The inequality \cite[(8.3)]{ASH9} therefore holds at each such
finite stage.
\end{lem}
\begin{proof}
\emph{Rows and shares.}
Take one independent coordinate for each initial packet,
including every fresh packet needed in a source, comparison or
sink. At fixed $X$ the support is compact away from zero.
The floors have finitely many jumps and all operations use a
common finite refinement. Each initial order after adding $U$
is a sum of binary carries with nonnegative integral
multiplicities, possibly with $Z$ copies of one extra indicator.
Use $Z$ shares $1/(Z+1)$ for that indicator, setting it to
zero when absent. Choose $2^j$ to be the least power of two at least the maximum number
of other summands on any packet, including the common
addition after cancellation of negative multiplicities.
Give each remaining leaf share $1/(2^j(Z+1))$, padding by
zero indicators. All shares are common, strictly dyadic and
sum to one. There are at least two. Neither $j$ nor the number
of partition pieces is required to stay fixed as $X$ tends
to infinity.

\emph{The common flag.}
For scalar comparisons use the diagonal subspace followed
by its quotient. At each positive level the former takes the
minimum and the latter the maximum. The coordinate change
$(x,y)\mapsto(x,y-x)$ is invertible over $E$. In each
cluster group the marked pieces by equality of $g^{-1}P(u)$.
All pieces in such a class have the same flag of monomials,
since each prefix consists of the forms divisible by a
prescribed power of the same linear form. The class indicator
is constant at a fixed automorphism on each marked interval.
Thus Lemma~\ref{gr14:exact} supplies both the initial uniform
rows and all four lists in the exchange table of
Section~\ref{exchangetable}. Its widths are $sd$ at profile
value $s$, with $0\le d\le n$, so $2sd\le Z$.

Identify each initial set of equal scalar rows with the
symmetric space in a basis over $E$ approaching an orthonormal
basis at the embeddings, as in the metric argument below.
At an increase take the selected coordinates
$W$ with their inclusion $\iota$ in a basis adapted to the
current class. In the symmetric space $V$ use the change
\[
 V\oplus W\longrightarrow W\oplus V,\qquad
             (v,w)\longmapsto(w,v+\iota w).
\]
The first step is the kernel of the second projection.
The new orders on $V$ are the larger ones in the chosen
class. At an outside slot with $W$ active the entire $V$
is present at that level by the lower bound in the table.
For a decrease use the projection $\pi$ in the adapted
basis and the change
\[
 V\oplus W\longrightarrow V\oplus W,\qquad
             (v,w)\longmapsto(v,w-\pi v).
\]
The first step is the graph of $\pi$. The new orders on
$V$ are now the smaller ones in the class. At an outside
slot with $V$ active the whole of $W$ is present by the
upper bound there. Consequently these operations retain
every other flag. The displaced coordinates form filtered
direct sums, so each can be sent to its own sink.
\emph{Order of the cuts.}
Keep the current symmetric steps in lexicographic copy order.
For each index changed in an exchange take a fresh source
list on an independent space, with one selected step per copy.
Merge each such list into the current flag by identifying the
selected steps with their corresponding symmetric steps.
Place intervening unused steps just before the next selection
and terminal unused steps at the end. This preserves strict
order in each input list. Lemma~\ref{sr14:cut} permits a
single exchange at each merged cut. Order the displaced
steps within a copy by index. For any one index the resulting
subsequence is still in copy order, so the auxiliary lists
for its sink may be inserted by the same procedure. Induction
over the exchanges preserves the order of the symmetric
steps. In particular two distinct steps of a previously
constructed flag are never combined at a later cut. All
coordinate changes are fixed over $E$, independently of
the slot to be evaluated.

At the last step merge the independent cluster flags at their
symmetric steps in copy order. Take the sum of the cluster copies for
each $\sigma$, retaining the first $m_0-1$ cluster coordinates
as kernel coordinates if there are $m_0$ clusters. Express
these in bases over $E$ approximating orthonormal bases
for the symmetric metric at all embeddings before assigning
unit metrics to the kernel coordinates. Through
level $U$ the whole direct sum is active. Higher levels meet
at most one cluster, on which the sum is injective. Hence
the kernel has just the uniform order $U$ on all its
coordinates and is split into scalar blocks. This accounts
for every coordinate, including those whose final orders
are zero.

\emph{Triangularization.}
The product of the fixed coordinate changes, splittings and
permutations is an isomorphism on the entire packet space.
Its rows $L_i$ therefore form a basis, so any active subset
is independent. For the resulting common flag $F_j$ and
the slot level $V_b$, the level in quotient $j$ is
$(V_b\cap F_j)/(V_b\cap F_{j-1})$.
Choose the required monomials or scalar unit rows in each
quotient. For every row of positive order $b$ lift it once
to $V_b\cap F_j$. At every level $c$ the lifts with $b\ge c$
project to bases of all successive quotients of $V_c$.
They therefore form a basis of that level and vanish on
all blocks after their assigned block. This proves both
conditions of \cite[Definition~8.1]{ASH9}, including the
use of a single lift at all levels up to $b$.

\emph{Admissibility.}
In block $\sigma$ put $\widetilde b=b_\sigma-na/2$.
This is a nonnegative integer profile by the trace majorant
and $U\ge0$. In decreasing order of $i=n-j$ the rows have
orders $\widetilde b+a(n-j)$ exactly as required in
\cite[Definition~8.3(ii)]{ASH9}. Use the corresponding
monomials of the integral unimodular flag basis with weights
$w_v(n/2-j)$. The symmetric power of its inverse is integral
too. The weights are nonincreasing, have sum zero and vanish
away from finitely many places. The remaining test on this
block is \eqref{sg15:stable}, independently of $\widetilde b$.
Use weight zero and basis $1$ on scalar blocks. Finally the
orthogonal sum gives the specified quotient metrics and is
compatible with conjugation, since $L_0$ is real. This proves
the claim by \cite[Theorem~8.4]{ASH9}. The restriction on
classes in \cite[Definition~9.13]{ASH9} belongs to one
construction of presentations and is absent from the
hypotheses just checked.
\end{proof}

\subsection{An error bound over the fixed field}

Write $q_i^{\rm pkt}$ for packet orders, $f_j$ for final
scalar orders, and $k$ for the number of packets. Use the
dispersion $\epsilon_{\rm disp}$ of
\cite[Definition~9.4]{ASH9}, and put
\begin{align*}
 \epsilon_{\rm res}&=\sum_j W(f_j),\\
 \epsilon_\Gamma&=\sum_i A_\Gamma(q_i^{\rm pkt})
 -\sum_j A_\Gamma(f_j)
 -r\sum_\sigma A_\Gamma(b_\sigma)
 -\frac{NeJ}{2}\bigl(C_P(a)+D_{\rm av}(a)\bigr).
\end{align*}
Let $L_\infty$ denote the sum of the integrated log volumes of
the final leading rows, as in \cite[Section~9.1]{ASH9}.
With $R_i=R(q_i^{\rm pkt})$, use the original metric term
\[
 \epsilon_{\rm met}=\int\operatorname{avg}\log|D_{\rm mult}|\,dR
  -L_\infty+
  \sum_{i:R_i>0}R_i\operatorname{avg}\log(\sqrt{k}\|L_i\|).
\]

\begin{lem}[Normalized remainder]\label{sg15:vanishing}
For every $\xi>0$ there is a finite presentation as in
Lemma~\ref{sg15:finite} for which
\begin{equation}\label{sg15:err}
 \frac{r\sum_\sigma W(b_\sigma)+\epsilon_{\rm disp}
 +\epsilon_{\rm res}+\epsilon_\Gamma+\epsilon_{\rm met}}
      {NeJ}<\xi .
\end{equation}
\end{lem}
\begin{proof}
We detail the estimates, since cancellation of the large common
addition must occur before its truncation is removed. Take $J_0$
clipping rounds and a trace tolerance $\eta$. Denote by
$\mathcal T$ the parameters through the resulting trace cutoff
$H$, including the core partition. Use exterior tolerance
$\varepsilon$ in Lemma~\ref{lo15:cyclo} and then $K$ lowering
steps per stage. Keep these choices fixed for the estimates
in $n$.

\emph{Centred target and clipping.}
At each $g$ the same-line pairing uses equal indices and
the other pairing uses reversed indices. Applied to
\eqref{sg15:orders}, a pair of slots $s,z$ has dot product
\[
 r b_\sigma(s)b_\sigma(z)\ \pm\ (J/2)a(s)a(z)
\]
since $\sum_i(i-n/2)^2=J/2$. For a pair at $g,c_\tau g$
the plus sign applies precisely when
$g^{-1}P(u)=(c_\tau g)^{-1}P(v)$, equivalently
$c_\tau P(u)=P(v)$. The corresponding archimedean coefficient
is negative. There are $e/2$ unordered edges per embedding,
each with kernel $1/(2(u+v))$ on the whole square.
After averaging, their centred contribution is
$eJD_{\rm av}/2$ per copy. Pairs at the same automorphism
and the diagonal give $eJC_P/2$ per copy by
\cite[(2.3) and~(9.11)]{ASH9}. No sign choice depends on
the order of the global coordinate changes.

During a round each operation preserves the sum of entries
at every slot. Common offsets at the two slots therefore
cancel from the change of a dot product. For distinct classes
and a round from $h$ to $h'=h+\Delta$, an increase has zero
increment, since its opposite partner still has the outside
lower order. During a decrease at index distance $x>h$, write
$y=\min(x,h')$. The increment at one end of a pair is
$a(s)a(z)(y-h)(h'-y)$. Summing over both ends and over
the indices gives
\[
 2a(s)a(z)\sum_{j=1}^{\Delta-1}j(\Delta-j)
 =a(s)a(z)(\Delta^3-\Delta)/3
\]
for $\Delta>0$, and zero for an empty round. Pairs within
a class have no increment. Between different classes at the
same automorphism the original intervals are distinct, so
even adjoining intervals have finite pair integrals. The sum
of the relevant kernel coefficients times $a(s)a(z)$ is
$O(e)$, independently of all subdivisions, by additivity on
the fixed marked partition. With $\sum\Delta=n/2$ and
$\max\Delta\le 1+n/(2J_0)$ the total clipping error is
$O(Ne n(1+n/(2J_0))^2)$.

\emph{Scalar operations.}
There are $O(eJ_0 r)$ source or sink lists including the
initial rows. The number of classes in a cluster is bounded
using the original marked partition and $F$. By
Lemma~\ref{gr14:exact}, in its one-prime form, each list
uses $O_{t}(N)$ elementary operations. Each comparison in
the matching argument changes a single side on a single
marked interval. Its opposite side has zero gap, and at any
one automorphism all the gaps have one weak sign. Hence
there is no additional cost there. Restoring the trace
correction costs $O(\eta n^2)$ per copy per list, since
$d\le n$ in the width $sd$. Its constant uses just the
fixed field, marked region, orders and partition before
choosing $\eta$. The cost of each elementary scalar operation
is $O_{\mathcal T}(\varepsilon n^2)$, uniformly in $K$.
All intermediate terms cancel, as each output used again
occurs once with each sign. The final summation costs zero
since distinct clusters do not interact and a common addition
preserves every cost. Altogether
\[
 \epsilon_\Gamma\ \le\
 O\bigl(Ne n(1+n/(2J_0))^2\bigr)
 +O(NeJ_0 r\eta n^2)
 +O_{\mathcal T}(NeJ_0 r\varepsilon n^2).
\]

At fixed $n$ take the common truncation limit of the energy
estimates in Lemma~\ref{lo15:cyclo}. Then
$W(b_\sigma)\to W(B_\sigma)$, with
$|W(B_\sigma)|\le e n^2\eta$. The extra kernel orders $U$
have vanishing energy. In upper limit the remaining dispersion
and residue are bounded, respectively, by
\[
 O_{\mathcal T,\varepsilon,K}(NeJ_0rn),\qquad
 O_{\mathcal T,\varepsilon}(NeJ_0r K(1+n/K)^2).
\]
These limits apply to finitely many packets at each $n$.
The number of leaves can depend on $X$ as accounted for
in the null-profile estimate.

\emph{Metrics.}
For every fixed finite choice including $X$, choose adapted
bases approaching orthonormality simultaneously at the
embeddings. Indeed $E$ is dense in $E\otimes_\Q\R$ by
approximating in a rational basis. Triangular changes in
the prescribed flag order give Gram--Schmidt orthonormal
bases in the limit and preserve all flags exactly before
the limit. At scalar splits the product of the level volumes
is preserved. For exchanges inside the class this is the
same two-line calculation in the limiting orthonormal basis.
Outside the class the whole lower or upper space is present
when needed, so the active level map is triangular with
unit determinant or isometric on the sole active part.
At the final summation the map at a full level has determinant
of modulus one, and the higher levels embed isometrically.
By Lemma~\ref{sr14:cut} the product of these volume ratios
is the ratio of the determinant of a lifted packet basis
to the product of its leading volumes. At the finite set of
levels, pieces and embeddings, choose the approximations
so that the absolute integrated log discrepancy is at most
one.

The limiting norms at an exchange are at most two, and at
summation at most $1+\sqrt{m_0}$. Keep all stage norms
within twice their limiting bounds by the same approximations.
Parallel sums take the largest norm. Interleaving permutes
coordinates and the matching splits use logarithmic depth.
For fixed earlier parameters the norm $\Lambda$ of the entire
map therefore satisfies $\log\max(1,\Lambda)=O(1+\log Z)$.
Moreover $k=O(Nn)$ and $\sum_iR_i=O(Nn^2)$ uniformly in
$X$, since the integral of the dyadic tails is bounded
by a geometric sum and every elementary operation has
a bounded packet count. Thus
\[
 \epsilon_{\rm met}
 \le 1+\bigl(\tfrac12\log k+\log\max(1,\Lambda)\bigr)\sum_iR_i
 =O\bigl(1+Nn^2(1+\log n)\bigr).
\]
Here $\log N=2t\log Z$ and $t$ is fixed.

\emph{Choice of finite data.}
After these metric choices take the upper limit first in
$X$ and then in even $n$. Since $rn^2/J\le6$, the resulting
upper bound for the left side of \eqref{sg15:err} is
\[
 6\eta+O(J_0^{-2}+J_0\eta)
 +O_{\mathcal T}(J_0\varepsilon)
 +O_{\mathcal T,\varepsilon}(J_0/K).
\]
Choose $J_0$ large, then $\eta$ small and the trace parameters
accordingly, then $\varepsilon$ small, finally $K$ large.
Make the bound less than $\xi/2$. The two successive upper
limits give first a finite even $n$, then a finite $X$ and
the indicated approximations satisfying \eqref{sg15:err}.
No limit of the packet spaces or of their flags is required.
\end{proof}

\subsection{The signed comparison}

We now sum the volume comparisons over conjugates of one line.
The proportion of real embeddings determines the coefficient of
the reflection kernel after this sum.
\begin{thm}[Averaged reflection from the filtered volume theorem]
\label{sg15:rule}
For the rational data above, use Davenport's estimate
\cite{dav13}, the filtered volume theorem
\cite[Theorem~8.4]{ASH9}, the local results
\cite[(6.3), Lemmas~6.18 and~9.2]{ASH9} and the
prime-modulus null-profile estimates \cite[Lemma~9.6]{ASH9}
as external results. Then stable data satisfy
\begin{equation}\label{sg15:ineq}
 \sum_v n_v\bigl(G_v-w_vh(\alpha_v)\bigr)
 \le \int a(u)h(P(u))\,dR(u)
       +\tfrac12\bigl(C_P(a)+D_{\rm av}(a)\bigr).
\end{equation}
If every marked line is nonrational, then for arbitrary
nonnegative weights of finite support one may use
\eqref{sg15:ineq} with $h(\alpha_v)$ on the left replaced by
$\max\{h(\alpha_v),-B_0(a)/2\}$, using also
\cite[Lemma~3.2]{ASH9}. In particular, for a constant
nonrational mark $P$ the reflected coefficient in the
unrestricted-weight estimate is
\[
 D_{\rm av}(a)=
 \left(1-2\frac{r_1(\Q(P))}{[\Q(P):\Q]}\right)D_+(a).
\]
Here $r_1$ counts real embeddings. The result uses a common
order profile at all automorphisms.
\end{thm}
\begin{proof}
Take stable data first. For a nonempty marked partition apply
\cite[(8.3)]{ASH9} to the finite presentation of
Lemma~\ref{sg15:finite}. We record the calculation before
removing any truncation.

For packet $i$ the energy identity of
\cite[Section~8.1]{ASH9} rewrites its contribution as
$A_\Gamma(q_i^{\rm pkt})+D_E R((q_i^{\rm pkt})^2)/2$
plus its dispersion. At each slot the dimensions of the levels
determine the multiset of all positive orders, so their
squared sum can be computed in the final blocks. Each unit
scalar block then leaves
\[
 A_\Gamma(f_j)+D_E R(f_j^2)/2+B(f_j)R(f_j)/e-C(f_j)
 =W(f_j),
\]
since its local volume is scalar contact.
For a symmetric block $\sigma$ one has
\[
 \sum_{i=0}^n q_{\sigma,i}^2=r b_\sigma^2+Ja^2/2,\qquad
 \Delta_\sigma=R(b_\sigma)/e,\qquad
 B_{\rm block}=rB(b_\sigma).
\]
By Lemmas~\ref{lo15:sym} and~\ref{lo15:common}, its local
volume equals
\[
 eJG_v+JU_v+\frac{J\delta_v}{4}R(a^2)+r C_v(b_\sigma),
\]
with $U_v$ the representative correction of
Section~\ref{lo15:sec}. Since $\sum_v n_v\delta_v=D_E$,
the centred part of the discriminant cancels exactly. The
remaining mean contribution, including the block product,
is $rW(b_\sigma)$.

For completeness, the successive log lengths in the order
$i=n,\ldots,0$ are
\[
 (2i-n)\log\|\lambda\|-\tfrac12\log\binom ni.
\]
Indeed orthogonalizing the second vector against the first
preserves each prefix and gives a second length reciprocal
to the first, and the symmetric tensor quotient gives the
binomial norm in \cite[(9.9)]{ASH9}. Each length occurs in
$q_{\sigma,i}$ levels. The binomial part of $L_\infty$ on
this block is $R(b_\sigma)G_{\rm sym}$ by symmetry, cancelling
$e\Delta_\sigma G_{\rm sym}$. The other part has coefficient
$Ja$ on the first log length in rank two. Pullback by $g^{-1}$
permutes the embeddings in the average for the common real
metric. After subtracting $J\sum_v n_v U_v$, this part is
$eJ\int a(u)h(P(u))\,dR(u)$. With the finite flag weights in
place of the orders the binomial terms sum to zero and the
flag contribution per block is $eJ\sum_v n_v w_v h(\alpha_v)$.

Divide by $NeJ$. The result is \eqref{sg15:ineq} with the left
side of \eqref{sg15:err} added to its right side. The mean,
contact and discriminant cancellations have all taken place
for the actual finite $X$. In particular there is no need to
bound $B(U)$ uniformly in $X$. Lemma~\ref{sg15:vanishing}
and arbitrariness of $\xi$ give the stable result. When the
marked partition is empty the stable assertion follows from
the determinant inequality $h(\alpha)+h(\beta)\ge0$ on
distinct rational lines. Indeed at most one height is negative,
and its weight is at most half the total. For the unrestricted
version with empty partition every charge is nonnegative.

Suppose now that the marks are nonrational and stability
fails. A nonrational line has no flag mass and receives at
most $R_0(a)/2$ from the conjugate distributions. Thus the
excess line $\alpha$ is rational and differs from every mark.
Let $W_1$ be its flag mass and $W_2$ that of all other flags,
and put $b=B_0(a)$, $r_0=R_0(a)$,
$\gamma=W_1-W_2-r_0>0$. We have
\[
 C^0-br_0 \le C_{\rm const}(a)-D_+(a)
             \le C_P(a)+D_{\rm av}(a),
 \qquad C^0=\sum_{\ell\ {\rm prime}}C_\ell^0(a).
\]
For the first inequality apply the stable case to the constant
coordinate mark $[1:0]$ and the flag $[0:1]$ of total weight
$r_0$ in the identity metric. The gain is the scalar
half-contact less $w_v b/2$ by the single column calculation
in \cite[(3.10)]{ASH9}. The second inequality follows from
the signs of both kernels. Use \cite[(3.7)]{ASH9} with this
line $\alpha$. Its determinant term is at most
$\int a(u)h(P(u))\,dR(u)+r_0h(\alpha)$ by the product
formula and the determinant bound. Its contact and weight
terms are $(C^0-br_0-b\gamma)/2$. Writing $S_0=h(\alpha)$,
the total flag charge in the unrestricted version is at least
\[
 W_1\max(S_0,-b/2)-W_2S_0
 \ \ge\ r_0 S_0-\gamma b/2,
\]
since every other rational flag has height at least $-S_0$.
This proves the estimate. Finally, for one mark the
conjugation fixes it exactly when the embedding of $\Q(P)$
is real. Each such embedding has the same number of extensions
to $F$, proving the constant-mark formula.
\end{proof}

\begin{cor}[The two fibre counts]\label{sg15:apply}
Suppose a list of $24$ constant nonrational marks is equipped
with one common order profile at every embedding, as in
Theorem~\ref{sg15:rule}. If each embedding gives $t_0$ real lines,
the sum of the reflected coefficients in units of $D_+(a)$ is
$24-2t_0$. Thus the coefficient is zero for $t_0=12$ and eight for
$t_0=8$. The next two lemmas verify these conditions on the
reciprocal sum and reverse Gaussian fibres, respectively.
\end{cor}
\begin{proof}
For a list of marks $P_j$ with exactly $t_0$ real lines at
each embedding, double counting gives
\[
 \sum_j\frac{r_1(\Q(P_j))}{[\Q(P_j):\Q]}=t_0.
\]
The factor two from the sign change cancels the outer
factor $1/2$ in \eqref{sg15:ineq}. Thus the amount
subtracted from the positive-sign sum in bits is
$t_0D_+(a)/(R_0(a)\log 2)$, with $t_0=12$ or $8$,
respectively. All finite-place terms and all flag charges
are unchanged. For clarity, if mark $P_j$ instead has its own order $a_j$,
common to its embeddings, its own metric and its own flags, apply
Theorem~\ref{sg15:rule} separately and divide by $R_0(a_j)$.
Writing $\eta_j=r_1(\Q(P_j))/[\Q(P_j):\Q]$, the total saving
in bits over positive reflection is then
\[
 \sum_j\eta_j\,\frac{D_+(a_j)}{R_0(a_j)\log 2}.
\]
The count $t_0$ alone suffices in the displayed calculation
above because the quotient multiplying every $\eta_j$ is
the same. In either calculation the finite charges use the
profile of the very same mark. The sign average follows from
the common-profile construction before any arithmetic
specialization. It requires no comparison for independent
orders.
\end{proof}

\subsection{Arithmetic verification of the two fibres}

The real count alone does not justify the unrestricted-weight
comparison. A rational line could carry too much mass. In the
following arguments the only additional global input is
\cite[Corollary~7.3]{Beal9}. It excludes a primitive sum of
three cube-full integers in which two of the terms are fourth-full.
In particular, two distinct coprime odd cube-full integers cannot
have squares with cube-full difference. The squares would be
six-full and coprime to that difference.

\begin{lem}[The reciprocal sum]\label{v8:recip}
Let $A,C$ be positive and coprime. Suppose each odd prime
dividing $C$ has order at least six. Set
\[
 J=A+C,\qquad B=(\sqrt{A/C}+\sqrt{J/C})^2.
\]
Over $y=B,B^{-1}$ take the twelve lines
$[1-U:\zeta-\zeta^2 U]$ on each fibre of \eqref{dh:fibre},
where $\zeta$ is a primitive cube root of unity. Exactly
twelve of the twenty-four lines are real at each embedding.
A rational line would require $C=3d^2$ with $d\in\Z$,
$v_2(C)$ even and at least six, and $v_3(C)$ odd and at least
seven. Under \cite[Corollary~7.3]{Beal9} the remaining case
is also impossible.
\end{lem}
\begin{proof}
The two parameters have product one and sum $2+4A/C$.
Every embedding therefore gives the same unordered pair,
with $0<B^{-1}<1<B$ in the indicated real embedding.
Conjugation on the row replaces $U$ by $1/\overline U$,
and the row is injective in $U$. The roots of
$T+1/T=2-4y$ are on the unit circle exactly for the smaller
parameter. Each yields six distinct $U$, proving the count.

For a rational line, inversion gives $U\in\Q(\sqrt{-3})$
and $|U|=1$. Thus $y=(2-U^6-U^{-6})/4$ is rational.
Rationality of $B$ gives $\sqrt{AJ}\in\Q$. Coprimality
gives $A=a^2$, $J=j^2$ with $j>a>0$. Consequently
\[
 y=\frac{j-a}{j+a},\qquad C=(j-a)(j+a).
\]
The two factors have greatest common divisor at most two.
Every odd prime in the reduced numerator of $y$ therefore
has order at least six.

There are two local restrictions before invoking any result on
cube-full sums. The element $U^3-U^{-3}$ changes sign under
conjugation and is thus a rational multiple of $\sqrt{-3}$.
It follows that $y=-(U^3-U^{-3})^2/4$ is three times a rational
square. The same holds for $C=y(j+a)^2$, hence $C=3d^2$ with
integral $d$. In particular $v_3(C)$ is odd, so it is at least
seven. At two, $\Q_2(\zeta)$ is unramified quadratic because
$X^2+X+1$ is irreducible modulo two. Since $U\overline U=1$,
$U$ is a unit and $U^3=1+2b$ with $b$ integral. Taking norms
gives $b+\overline b=-2b\overline b$. Thus the residue of $b$
is fixed by Frobenius and lies in $\mathbf F_2$. Consequently
$U^6-1=4b(1+b)$ is divisible by eight and $v_2(y)\ge4$.
Now $j,a$ must both be odd, and $v_2(j+a)=1$ since
$v_2(j-a)>v_2(j+a)$ and $(j,a)=1$. This proves
$v_2(C)=v_2(y)+2\ge6$, with even parity by the square class.

It remains to treat these exceptional inputs.

Put $\delta=\sqrt{-3}$. After multiplication by a sixth root
of unity we may write
\[
 U=\frac{r+s\delta}{r-s\delta},\qquad
 r,s\in\Z,\quad \gcd(r,s)=1,\quad 3\nmid r,\quad r+s\ \text{odd}.
\]
Indeed start from $(1+U)/(1+\overline U)=U$ and scale
the numerator to primitive integral coefficients. The exceptional
$U=-1$ would give $y=0$. If $3\mid r$, division by $\delta$
and rescaling gives the pair $(s,-r/3)$ and multiplies the
quotient by $-1$. If both coefficients are odd choose
$\epsilon=\pm1$ with $r+\epsilon s\equiv0\pmod4$.
Multiplication of the numerator by $(1+\epsilon\delta)/4$
gives the integral pair
\[
 (r',s')=((r-3\epsilon s)/4,(s+\epsilon r)/4).
\]
It is primitive since $r'-\epsilon s'=-\epsilon s$
and $r'+3\epsilon s'=r$. The coefficients have opposite
parity, $3\nmid r'$, and the quotient changes by a cube
root of unity. These changes preserve $U^6$.

Expanding the sixth powers now gives
\[
 y=\frac{108\bigl(rs(r-s)(r+s)(r-3s)(r+3s)\bigr)^2}
          {(r^2+3s^2)^6}.
\]
At an odd prime other than three the six linear forms have
pairwise distinct zero directions, and none shares a zero
with the denominator at a primitive pair. Indeed their
nonzero determinants have prime factors only at two and
three, and substitution gives unit multiples of $1,3,4$
or $12$ in the quadratic form. Each such prime thus has
order at least three in the unique factor it divides.
At three the denominator is a unit and
$v_3(y)=3+2v_3(s)$, so $v_3(s)\ge2$.

The odd numbers $|r+3s|,|r-3s|$ are coprime, since a common
odd prime would divide $r$ and $3s$. They are distinct
nonzero cube-full integers. The difference of their squares
in absolute value is $12|rs|$, which is cube-full also at
two and three by the parity and valuation just proved.
This contradicts \cite[Corollary~7.3]{Beal9}.
\end{proof}

The second fibre has a different real locus. Its rational
points would impose simultaneous divisibility on four linear
forms, for which the same obstruction suffices.

\begin{lem}[Reverse Gaussian fibre]\label{v8:reverse}
Let $q<0$ or $q>1$ be rational. Suppose the reduced numerator
of $1/q$ is cube-full outside two. Put $\iota^2=-1$,
$a=3+4\iota$, $b=3-4\iota$ and take
\[
 f(v)=-\frac{(v-1)^4((v-3)^2+16)}{256v}=q,\qquad
 t=\frac{b(v-a)}{a(v-b)},\quad U^4=t,\quad
 T=\iota\frac{1+U}{1-U}.
\]
Exactly eight of the twenty-four lines $[1:T]$ are real at
each embedding. A rational line requires $v_2(1/q)\ge9$ and
$v_3(1/q)>0$. With \cite[Corollary~7.3]{Beal9} it is excluded
even under these two restrictions. These conclusions apply to
$q=\varepsilon J^2/(4AC)$ for coprime five-full $A>C>0$,
$J=A+\varepsilon C$ and $\varepsilon=\pm1$.
\end{lem}
\begin{proof}
Write $H(v)=v^3-5v^2+15v+5$. Direct differentiation gives
\[
 1-f(v)=\frac{H(v)^2}{256v},\qquad
 f'(v)=-\frac{5H(v)(v-1)^3}{256v^2}.
\]
All six roots are simple since $q\ne0,1$. The function $H$
is strictly increasing on the real line and has a single
negative zero. On the positive half-line $f$ rises from
$-\infty$ to zero at one and decreases to $-\infty$.
On the negative half-line it decreases from $+\infty$ to one
at the zero of $H$ and increases to $+\infty$.
For either permitted range of $q$ there are exactly two
real $v$. None of $t=0,1,\infty$ can occur, as these
would require $v=a,0,b$, respectively. Since $a,b$ are
conjugate, $|t|=1$ exactly for real $v$. Each of these
gives four unit roots $U$, precisely the condition for $T$
to be real. This works at either embedding of $\iota$.

A rational line would give $T=s/r$ in primitive integral
coordinates and $U=(s-\iota r)/(s+\iota r)$. Put
$V=25(t-1)$ and $W=at-b$. Then $v=V/W$ and
\[
 t-1=\frac{-8\iota rs(s^2-r^2)}{(s+\iota r)^4},
 \qquad \frac1q=\frac{4(t-1)W^5}{(V-W)^4t}.
\]
Normalize all local valuations by $v_p(p)=1$. If $r,s$ have
opposite parity, the denominator in $t-1$ is a dyadic unit and
$v_2(t-1)\ge4$. If both are odd, then $v_2(s+\iota r)=1/2$
by the norm and $8\mid s^2-r^2$, with the same conclusion.
Hence $v_2(W)=3$ by $W=8\iota+a(t-1)$ and $v_2(V-W)=3$.
The formula for $1/q$ gives $v_2(1/q)=5+v_2(t-1)\ge9$.
Also one of $r,s,s-r,s+r$ vanishes modulo three, whereas
$s^2+r^2$ is a unit there. Thus $t\equiv1\pmod3$ and both
$W,V-W$ are units at three, giving $v_3(1/q)>0$.
In the application this forces $v_2(AC)\ge7$ and $3\mid AC$.
Only the remaining cases need the following global obstruction.

For any odd prime $p$ dividing $D=rs(s-r)(s+r)\ne0$,
the norm $s^2+r^2$ is prime to $p$. At a place over $p$
we have $t\equiv1$, $W\equiv8\iota$ and $V\equiv0$.
Hence $v_p(1/q)=v_p(D)$, including at $p=5$.
Only one of the four forms can vanish modulo $p$.
Each is therefore cube-full outside two.

When $r,s$ are odd, take $x=|r|$, $z=|s|$. Otherwise take
$x=|r+s|$, $z=|r-s|$. In either case $x,z$ are distinct
coprime odd cube-full integers. Their squares have difference
$|(r-s)(r+s)|$ or $4|rs|$, respectively. It is divisible
by eight and cube-full at every odd prime, a contradiction
to \cite[Corollary~7.3]{Beal9}. Finally the application
has $q<0$ for the difference and $q>1$ for the sum, and
every odd numerator order of $1/q$ comes from $AC$.
\end{proof}

Thus the two deductions in Corollary~\ref{sg15:apply}
apply on these fibres without further assumptions about
their real or rational lines. The finite-place estimates,
profile bounds and projected searches remain separate
requirements of the arithmetic applications.

\begin{rem}[Finite checks on exchanges and edge counts]
\label{sg15:checks}
The integer calculation in \path{new15/sign/check.py} uses
even symmetric degrees from two through twenty and orders
from zero through three. It takes every possible start and
end of a clipping round, including zero width, with independent
class orders in the two phases for distinct classes. With
unequal means it checks the aggregate product change in
$20\,805$ cases comprising $300\,300$ coordinate exchanges.
It also enumerates $30\,012$ unordered edges in ten permutation
actions, checking all $149$ entries of the resulting directed
pair counts against the conjugation formula. The tests concern
the finite table and the counting conventions. They do not
verify the analytic estimates.
\end{rem}

\subsection{A restriction on rearranging the marks}
\label{radius19:perm}

One might try to improve the real contribution by assigning
different conjugate lines to different frequencies. The following
observation limits the possible saving from the signs alone.

\begin{lem}\label{radius19:permlemma}
Use a common nonnegative step profile $a$ and a fixed multiset
of marked lines. Permute the list by steps in the frequency.
The sum of the forms $C_P(a)+D_{\rm av}(a)$ in
Theorem~\ref{sg15:rule} is at least its value for constant lists.
\end{lem}
\begin{proof}
Refine all partitions simultaneously. For $u<v$ let $m(u,v)$
be the number of indices $j$ at which $P_j(u)\ne P_j(v)$.
In \cite[(2.3)]{ASH9} each change adds $1/(v-u)$ to the
pair coefficient. At any embedding the number of matches
$c_\tau P_j(u)=P_j(v)$ exceeds the number at $(u,u)$ by at
most $m(u,v)$. The latter count is invariant under permutation.
Combining the two orders of the pair in \eqref{sg15:D},
we thus obtain a lower bound for the increase of the sum,
\[
 \int_{u<v}a(u)a(v)m(u,v)
 \left(\frac{1}{v-u}-\frac{1}{u+v}\right)
       \,dB(u)\,dB(v)\ge0.
\]
Distinct adjacent intervals have finite pair integral. The
bound is positive if the lines actually change on a pair of
intervals of positive profile mass.
\end{proof}
This comparison concerns just the two archimedean forms.
It allows for the possibility of improving local gains,
varying the profiles or changing the cover.

\subsection{Independent orders on the embeddings}\label{sec:indord}
We now modify the construction to distinguish more than two
orders at one frequency on one side. This is needed when one
wants both the signed interaction of equal lines and independently
prescribed orders. The obstruction in \cite[Definition~9.13]{ASH9}
is a condition on that particular presentation. Its stability
condition has a different role.

\begin{lem}[Several offsets at one frequency]\label{ind:offset}
In Lemma~\ref{gr14:exact} keep the product of the $2t$
index sets and the trace means. On each coordinate $j$ allow
instead the orders
\[
 B_{\mathbf i}+u_{g,j},\qquad
 u_{g,j}\in\Z,\quad |u_{g,j}|\le Dn/2 .
\]
Take $n$ even. The offset at this coordinate may vary
arbitrarily with the automorphism but is independent of the
copy index $\mathbf i$. Take $T\ge Dn/2$ on the marked region as in
Lemma~\ref{v8:trace} and take $Z=2^\nu-1$ least of this form with $Z\ge2Dn$.
Thus $Z=O_D(n)$ and $1/(Z+1)$ is dyadic. Supply and absorption in
the same lexicographic order still cost $O(N)$ elementary
operations of depth $O(1+\log Z)$, for fixed field and
partition. Beyond Lemma~\ref{lo15:cyclo} the extra cost is
$O(\eta n^2)$ per copy.
\end{lem}
\begin{proof}
Suppress the common addition and the exterior correction.
On one coordinate write $m=\min_g u_{g,j}$ and use the
nonnegative baseline $T+m$. Let $d_1<\cdots<d_s$ be the
distinct positive values of $u_{g,j}-m$, and let $S_k$ be
the corresponding disjoint level sets. Each $2d_k\le Z$.
If $s=0$ use the constant prescription. Otherwise take an
independent copy of the binary supply of Lemma~\ref{gr14:match}
for each $d_k$. With the baseline suppressed its selected
steps are $i+d_k\mathbf1_{S_k}$, $0\le i<Z$.
Interleave in increasing $i$ with a common cut for equal $i$.
At each cut compare two entries, emit the minimum and keep
the maximum for the next comparison. The minimum is always
$i$ because the positive supports are disjoint. The last
maximum gives the required entry.

For absorption of an entry of this form, supply a fresh
binary list with offsets $0$ on $S_s$ and $d_s$ elsewhere.
The maximum at each cut is the fixed value $i+d_s$ and
the minimum replaces $d_s$ by zero, leaving all smaller
offsets unchanged. Repeat with $s-1,\ldots,1$. The final
minimum is $i$. Every comparison therefore joins a single
continuing step to a fresh independent step, never two
previously separated steps from one flag. The unchanged
coordinates agree in each comparison. Only one interval
on one side can have a gap, of a single sign at each fixed
automorphism. Hence all these comparisons have zero cost
by \cite[(9.23)]{ASH9}.

More explicitly, introduce the coordinates in the order of
the induction in Lemma~\ref{gr14:exact}. At stage $k+1$
each binary input or fixed splitting value is supplied by a
fresh list over the first $k$ coordinates. The target
coordinate of such an input is fixed or has width $Z$.
Interleave by prefix, then by the selected index in the new
coordinate. Each fixed output at a given new index occurs
once per prefix and is absorbed by the preceding induction
step. This includes all unused binary outputs. The cuts
are compatible by Lemma~\ref{sr14:cut}. Their number and
depth obey the same recursions as in Lemma~\ref{gr14:exact},
with constants enlarged by a bounded factor since $s$ is
bounded by the field degree. To restore the exterior
correction use the coordinatewise minima and maxima in
place of $L_j,H_j$ in that lemma. The gap is at most $Dn$
on the core and the exterior integral is at most $\eta n$
at each automorphism. This gives the stated cost.
\end{proof}

We use the following conventions to state the result. Let
$F/\Q$ be totally imaginary and Galois, with group $G$ and
degree $f$. Use the determinant-one Hermitian metrics compatible
with conjugation, the absolute height $h$ and the local gains
$G_v^F$ of \cite[Definition~10.1, (10.2)]{ASH9}. For $g\in G$
let $a_g$ be arbitrary nonnegative integral step profiles of
compact support in $(0,\infty)$, with a finite common partition.
Specify a stepwise constant line $\Lambda_g(u)\in\mathbb P^1(F)$
on the positive pieces. It is the line before evaluation,
so the evaluated line is $g\Lambda_g(u)$. At each finite
place $v$ take an $F$-line $\alpha_v$ and a nonnegative
weight $w_v$, of finite support. Write
\[
 \bar R=f^{-1}\sum_g\int a_g\,dR,\quad
 \bar B=f^{-1}\sum_g\int a_g\,dB,\quad
 H_a=f^{-1}\sum_g\int a_gh(\Lambda_g)\,dR.
\]
For an $F$-line $L$ write
\[
 \mathfrak m(L)=f^{-1}\sum_g\int_{\Lambda_g=L}a_g\,dR,\qquad
 \mathfrak f(L)=\sum_{\alpha_v=L}n_vw_v,\qquad \mathfrak f_*=\sum_v n_vw_v .
\]
Let $\mathcal A_\Lambda(a)$ have the diagonal of $A_\Gamma(a)$
from \cite[Section~8.1]{ASH9}. For each unordered pair of
distinct positive pieces $s,z$ with coefficient $-\kappa_{sz}$
in that form, use
\[
 \kappa_{sz}a_sa_z
 \bigl(1-2\mathbf1_{\Lambda_s=\Lambda_z}\bigr),
 \qquad\kappa_{sz}\ge0.
\]
A subdivision of a piece preserves the form, since all its
subpieces have the same line. In particular
$\mathcal A_\Lambda(a)\ge A_\Gamma(a)$.

\begin{thm}[Signed comparison for independent orders]\label{ind:theorem}
Use the external inputs of Theorem~\ref{sg15:rule} and
\cite[Lemma~10.3]{ASH9}. If every line satisfies
\[
 2\bigl(\mathfrak m(L)+\mathfrak f(L)\bigr)\le \bar R+\mathfrak f_*,
\]
then
\begin{equation}\label{ind:eq}
 \sum_v n_v\bigl(G_v^F-w_v h(\alpha_v)\bigr)
 \le H_a+\frac{\mathcal A_\Lambda(a)}{2f}.
\end{equation}
If the displayed mass test is required only for lines with
$\mathfrak m(L)>0$, the same conclusion holds with the flag height
replaced by $h_*(\alpha_v)=\max\{h(\alpha_v),-\bar B/2\}$.
In particular, arbitrary weights are allowed if no weighted
flag occurs as a mark and every mark has mass at most $\bar R/2$.
\end{thm}
\begin{proof}
For $\bar R=0$ all gains and order terms vanish. In the
stable case the determinant inequality
$h(L)+h(L')\ge0$ for $L\ne L'$ and the half-mass condition
give a nonnegative total flag charge. In the second case
all truncated heights are nonnegative. Suppose $\bar R>0$.

\emph{Enlargement and the stable case.}
As in the proof of \cite[Theorem~10.2]{ASH9}, principalize
the ideals of the positive-weight flags in a finite Galois
extension. Indeed, for a fractional ideal $\mathfrak a$
generated by the two coordinates, choose
$\mathfrak a^d=(z)$ and adjoin $z^{1/d}$. Torsion freeness
of the fractional ideal group gives
$\mathfrak a\mathcal O=(z^{1/d})$, so the rescaled row
extends to a unimodular pair. Use the standard lattice at
weight zero. Choose an odd prime unramified in this enlarged field and adjoin a primitive root of unity of that order as in
Lemma~\ref{lo15:majorant}. Denote the final field by $E$,
its degree by $e$. Pull back all data by restriction.
The evaluated lines and orders obey \cite[(10.6)]{ASH9},
so the local gains are preserved by \cite[Lemma~10.3]{ASH9}.
The heights and masses are unchanged. Each same-automorphism
pair and each conjugate edge lifts $e/f$ times for every
lift of an archimedean embedding. Equality of the lines is
preserved. Thus the signed form upstairs is
$(e/f)\mathcal A_\Lambda(a)$.

Refine the union of the positive supports into $t$ intervals
on which all orders and active lines are constant. Use
$D=\max_{g,u}a_g(u)$ and construct the trace of
Lemma~\ref{v8:trace} with the auxiliary order $D$ on every
one of these intervals. Thus the mean $B_\sigma$ dominates
$nD/2$ there, even at a slot of actual order zero. Keep
$b_\sigma=B_\sigma+U$. At slot $s$ in copy $\sigma$ use
\[
 q_{\sigma,i}(s)=b_\sigma(s)+(i-n/2)a_s,\quad 0\le i\le n.
\]
In each cluster group the marked pieces by the line
$\Lambda_s$ itself. At zero order all indices agree and
any basis can be used. At positive order take a
determinant-one pair with first row on $\Lambda_s$.
Equality of the first lines gives identical monomial
flags, irrespective of the complements.

In the table of Section~\ref{exchangetable}, multiply each
entry by the actual $a_s$ at its slot. Every resulting offset
has absolute value at most $Dn/2$. Lemma~\ref{ind:offset}
therefore supplies and absorbs the required lists. Outside
the active class the auxiliary orders are still respectively
lower and upper bounds for the entire current list there.
Consequently the quotient, graph, interleaving and lifting
arguments of Lemma~\ref{sg15:finite} give a triangularization
with the requested leading rows. The offsets
$b_\sigma-na_s/2$ are nonnegative integers. The mass test
of \cite[Definition~8.3]{ASH9} is precisely the assumed
stability. The flag bases are globally unimodular, and
the symmetric quotient metrics use the chosen metric at
each embedding.

For clarity, the pairing used to telescope the cost is a
separate auxiliary quantity for each pair of slots. Within a
class pair the entries of the symmetric list in index order.
For two different classes pair index $i$ with $n-i$.
There is no simultaneous reversal of all distinct classes.
The pairings stay fixed through the rounds and at the initial
constant lists their values coincide with the ordinary dot
products. At the end they compute the desired signed form.
The centred dot products are
$\pm Ja_sa_z/2$, with positive sign exactly for equal
lines. Distinct clusters have no interaction. For different
lines the change over a clipping round of width $\Delta$ is
\[
 2a_sa_z\sum_{j=1}^{\Delta-1}j(\Delta-j)
   =a_sa_z(\Delta^3-\Delta)/3
\]
when $\Delta>0$, and is zero otherwise. Indeed the outside
order in an increase uses $-ha_z$ and that in a decrease
uses $h'a_z$, so the gaps at the partner slot have the
same factors as in Lemma~\ref{sg15:vanishing}. In particular
the change vanishes if one slot is unmarked. This calculation
does not use an invariant envelope.
In the definition of $\epsilon_\Gamma$ in that lemma replace
the last subtracted term by
$NeJ\mathcal A_\Lambda(a)/(2f)$. The number of classes and
of distinct levels depends only on the original finite data
and the fixed field. Lemma~\ref{ind:offset} has the same
operation and depth bounds and exterior error
$O(\eta n^2)$ per list per copy. Hence the scalar, metric
and clipping estimates of Lemma~\ref{sg15:vanishing}
give \eqref{sg15:err} with this replacement. In particular
the metric approximation uses a common basis over $E$
approaching the conjugation-compatible choices at all
embeddings, without requiring equal metrics.

Apply \cite[Theorem~8.4]{ASH9}. For each symmetric block
Lemma~\ref{lo15:sym} gives
\[
 eJG_v^E+JU_v+\tfrac14J\delta_v R(a^2)+r C_v(b_\sigma).
\]
Here $R$ sums over the slots of $E$. The discriminant
cancellation uses
$\sum_i q_{\sigma,i}^2=r b_\sigma^2+Ja^2/2$ pointwise,
leaving $rW(b_\sigma)$ from the mean. At infinity the
logarithmic binomial term again cancels. The other term
is $J$ times the sum of $a_g$ times the mean log length
of the representative $\lambda_g$ before evaluation,
integrated against $dR$. Since
$\sum_v n_vd_v(g\lambda_g)=\sum_v n_vd_v(\lambda_g)$,
subtracting $J\sum_vn_vU_v$ turns it into $eJH_a$.
The flag contribution uses the primitive bases and is
$eJ\sum_v n_vw_vh(\alpha_v)$. These are the height
identities of \cite[Section~10.3]{ASH9}. Dividing by
$NeJ$ and letting the normalized error tend to zero
proves \eqref{ind:eq}.

\emph{A line exceeding half the total.}
Return to the original field. Write
\[
 K_a=\frac1{2f}\sum_vn_v C_v(a)
      -\frac{R(a^2)}{4f}\sum_v n_v\delta_v,
\]
where now $R$ sums over $G$. For the same orders give all
marks the second coordinate line, all flags the first,
with total weight $\bar R$ and the identity metrics.
These data are stable. Only the second column is tested.
By \cite[Lemma~6.18(a)]{ASH9} its volume before the weight
shift is exactly the scalar contact, since every previous zero imposes the corresponding
kernel generator on that column and the product of those
generators attains the pivot. The negative shift integrates
to $-w_v\bar B/2$ after normalization by $f$. Subtracting half the scalar contact
and the different term as in \cite[(10.2)]{ASH9} leaves $K_a$
before this shift. The stable result on these data gives
\begin{equation}\label{ind:cal}
 K_a-\bar R\bar B/2
 \ \le\ A_\Gamma(a)/(2f)
 \ \le\ \mathcal A_\Lambda(a)/(2f).
\end{equation}

If stability fails with the stated restricted test, the
overweight line $L$ has $\mathfrak m(L)=0$. Set
$D_*=2\mathfrak f(L)-\mathfrak f_*>\bar R$. At a place with flag $L$ test
the second input column. For a marked representative
$\lambda_g$ the valuation of its primitive second coefficient
is
\[
 c_v(g,u)=\nu_v\bigl(\det(g\lambda_g,g\ell)\bigr)
              -d_v(g\lambda_g)-d_v(g\ell),\qquad [\ell]=L .
\]
Indeed the primitive basis is taken on the factor at
$g^{-1}v$. This coefficient is nonzero, with
$c_v(g,u)\ge0$. At every other place choose a column with
unit coefficient. Multiply each test column by all earlier
kernel generators, with multiplicities. Parameters at the
current slot cancel upon division, and the other parameters
cost their scalar contacts. The weight shifts at the first
places are negative and at the others at most the positive
shift. Integrating and using continuity for arbitrary shifts
as in \cite[Lemma~6.18]{ASH9} gives
\[
 \sum_v n_vG_v^F
 \le H_a+\bar R h(L)+K_a-D_*\bar B/2.
\]
Indeed extending the contact depths to all finite places
only increases their sum, and
$\sum_vn_v c_v(g,u)\le h(\Lambda_g(u))+h(L)$
by the product formula after permuting the finite places
and applying the determinant inequality at infinity.
For any distinct flag $\beta$, one has
$h_*(\beta)\ge-h_*(L)$. The total charge is at least
$D_*h_*(L)$. Subtracting it and $H_a$ leaves at most
\[
 K_a-\bar R\bar B/2
 -(D_*-\bar R)\bigl(h_*(L)+\bar B/2\bigr),
\]
as required by \eqref{ind:cal}.
\end{proof}

\subsection{The precise line requiring a correction}\label{ind:unstable}
An independent prescription can concentrate all its mass on
a single mark. There is still a comparison in that case. The
following sufficient correction involves only the exceptional
line and agrees with the usual cutoff in the flag-only case.

\begin{cor}[Arbitrary concentrations]\label{ind:any}
Use the same external inputs and the same data, without the
mass test. If there is a line $L$ of excess
\[
 \delta_*=2(\mathfrak m(L)+\mathfrak f(L))-\bar R-\mathfrak f_*>0,
\]
it is unique. Put
\[
 b_L=f^{-1}\sum_g\int_{\Lambda_g=L}a_g\,dB,\qquad
 E_L=(\bar R+\mathfrak f_*-2\mathfrak f(L))\bar B/2+\mathfrak f(L)b_L.
\]
Then \eqref{ind:eq} holds with the term
$[E_L-\delta_*h(L)]_+$ added to its right side.
For stable data the required correction is zero.
\end{cor}
\begin{proof}
The masses sum to $\bar R+\mathfrak f_*$, proving uniqueness.
Repeat the column test from Theorem~\ref{ind:theorem}
with this $L$. At a place with flag $L$, use the first
column at marks equal to $L$. Its primitive coefficient
is a unit and the shift is positive. At the other marks
use the second column with the determinant cost as before.
Thus only the latter marks contribute to that cost. Writing
$H_{\ne L}=H_a-\mathfrak m(L)h(L)$ gives
\begin{align*}
 \sum_v n_vG_v^F
 &\le H_{\ne L}+(\bar R-\mathfrak m(L))h(L)+K_a\\
 &\qquad +(\mathfrak f_*-2\mathfrak f(L))\bar B/2 +\mathfrak f(L)b_L .
\end{align*}
This also holds with no marked pieces, when both sides
are zero. The flag charge with the original heights is at least
$(2\mathfrak f(L)-\mathfrak f_*)h(L)$. Subtract it and $H_a$ and use
\eqref{ind:cal} to get the bound, in fact with the signed
correction before taking its positive part.
\end{proof}

\subsection{A criterion uniform in the metric}\label{ind:iff}
Here we keep the orders, the flags with their weights and the
lines before evaluation fixed. All compatible determinant-one
metrics are allowed to vary. This quantifier is essential in the
converse. The argument is the rank-two form of the metric
variation in \cite[Theorem~2.1]{chenrank}.

\begin{cor}[Metric criterion and sharp slope]\label{ind:metric}
The uncorrected inequality \eqref{ind:eq} with the original
heights holds for every such metric if and only if
\[
 2(\mathfrak m(L)+\mathfrak f(L))\le\bar R+\mathfrak f_*
 \quad\text{for every }L .
\]
If an excessive line exists, the coefficient $\delta_*$ of
$-h(L)$ in Corollary~\ref{ind:any} cannot be decreased with
a metric-independent constant term.
\end{cor}
\begin{proof}
Sufficiency follows from Theorem~\ref{ind:theorem}. For the
converse, at each infinite embedding take the orthogonal
decomposition into the image of $L$ and its perpendicular for
a fixed compatible reference metric. Multiply lengths on the
two summands by $t$ and $t^{-1}$ respectively, with $0<t<1$.
These metrics remain compatible and have determinant one.
The height of $L$ is $\log t+O(1)$. Every other fixed line
has nonzero perpendicular component at every embedding, so
its height is $-\log t+O(1)$. Only finitely many lines carry
mass. Consequently
\[
 H_a+\sum_v n_v w_v h(\alpha_v)=\delta_*\log t+O(1).
\]
Both the gains and the quadratic form are unchanged. When
$\delta_*>0$ the right side tends to $-\infty$. The same
contradiction persists after adding any correction bounded
above by $c(-\log t)+O(1)$ for $c<\delta_*$. This proves
necessity and the slope assertion, without asserting that
the constant $E_L$ is best possible.
\end{proof}

For example, take $F=\Q(\sqrt{-1})$, $a_1=\mathbf1_{[1,2)}$,
$a_g=0$ for the other automorphism, no positive weights and
$\Lambda_1=[1:\sqrt{-1}]$. Then $\bar R=1/4$ and
$\mathfrak m(\Lambda_1)=1/4$. Thus $\delta_*=1/4$.
Even a nonrational evaluated line can break the uncorrected
inequality. The failure is detected by the mass.

\begin{cor}[Independent orders at a common evaluated point]\label{ind:orbit}
Let $P\in\mathbb P^1(F)$ be nonrational, $\Lambda_g=g^{-1}P$
wherever $a_g>0$, and use rational flags. With the truncated
flag heights of Theorem~\ref{ind:theorem}, the comparison
holds for every choice of weights and compatible metrics if
and only if
\[
 2\max_{L\in G P}\sum_{g:\ g^{-1}P=L}\int a_g\,dR
 \ \le\ \sum_g\int a_g\,dR .
\]
\end{cor}
\begin{proof}
None of the lines in the orbit is rational. The displayed
condition therefore implies the marked-line test with any
flag weights. Conversely, take all weights zero and apply
Corollary~\ref{ind:metric}. For equal profiles each conjugate
receives the same mass. This explains why no further restriction
was visible for the constant nonrational mark in
Theorem~\ref{fronta}.
\end{proof}

\subsection{Indexing by the embeddings of a number field}\label{ind:fields}
Orders often belong to the embeddings of a smaller coefficient
field. The following formulation does not require that field
to be normal or totally imaginary.

\begin{cor}[Change of indexing field]\label{ind:arbitraryfield}
Let $K$ be any number field of degree $m$. In a totally
imaginary finite Galois field $F$ containing its normal
closure, attach to each $\sigma:K\hookrightarrow F$ an
independent profile $a_\sigma$ and piecewise constant lines
$L_\sigma(u)\in\mathbb P^1(K)$ on its support. Use flags,
weights and metrics over $K$ pulled up by restriction.
For $g|_K=\sigma$ set $a_g=a_\sigma$ and
$\Lambda_g=L_\sigma$. Then \eqref{ind:eq}, its mass criterion
and the excess correction apply to these lifted data. All
normalized terms are independent of the choice of $F$,
with embedding labels transported through a common extension.
\end{cor}
\begin{proof}
The evaluated row is on $\sigma L_\sigma$, so the orders
and evaluated lines depend only on the restriction. The
normalized gains are the relative ones by
\cite[(10.6)--(10.8), Lemma~10.3]{ASH9}. We always sum
over the places of the ambient field with their local
weights. No equality between different places over a given
place of $K$ is needed. Every embedding has $[F:K]$ lifts,
so the masses and height sums are the corresponding averages
over the $m$ embeddings. In any further Galois enlargement
the normalized signed form is unchanged by the edge count
in Theorem~\ref{ind:theorem}. Using a common Galois
overfield proves independence. Finally every positive-mass
line is defined over $K$. The contracting metrics in
Corollary~\ref{ind:metric} may therefore be chosen already
over the infinite places of $K$, including real places.
\end{proof}
This proves Theorem~\ref{frontk}. The conclusion concerns
the signed comparison. Obtaining specific arithmetic exclusions
still requires the local estimates and coverage conditions
stated at the beginning of the article.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=stealth,thick,every node/.style={align=center,font=\footnotesize}]
\node[box] (o) at (0,0) {Disjoint offset levels\\Lemma~\ref{ind:offset}};
\node[cited] (t) at (5.05,0) {Volume and field change\\\cite[8.4 and 10.3]{ASH9}};
\node[box] (s) at (0,-1.8) {Stable comparison\\Theorem~\ref{ind:theorem}};
\node[box] (c) at (5.05,-1.8) {Two opposite lines\\Calibration \eqref{ind:cal}};
\node[headline] (k) at (0,-3.6) {Metric test and converse\\Corollary~\ref{ind:metric}};
\node[headline] (a) at (5.05,-3.6) {One excess line\\Corollary~\ref{ind:any}};
\draw[->] (o)--(s);\draw[->] (t.south west)--(s.north east);
\draw[->] (s)--(c);\draw[->] (s)--(k);\draw[->] (c)--(a);
\draw[->] (a)--(k);
\end{tikzpicture}
\caption{The comparison for independent orders. The calibration
uses the stable case with auxiliary marks only. The converse
varies the metric with fixed finite data.}
\end{figure}

\subsection{The minimum over invariant envelopes}\label{ind:opt}
The former inequality already permits independent profiles.
One might therefore try to recover the signed form by optimizing
the envelope in \cite[(10.3)--(10.5)]{ASH9}. We bound the infimum for separate lines and compute it
when the nonempty supports agree on each side.
The choice of square roots of orbit sums goes back to
\cite[Section~10.5, Theorem~10.9 and (10.14)]{ASH9} for
profiles proportional to a common one. Here the orbit sums
are taken separately at each frequency, and we determine the
difference from the signed form. This is a comparison of two quadratic forms and uses no volume
theorem.

Let $G^+$ be generated by products of two complex conjugations
in $G$. A side is a coset $G^+g$. Refine the step partition
simultaneously for all automorphisms. For a piece $s=(g,I)$
write $a_s$ for its order and set
\[
 \rho_s=\left(\frac1{|G^+|}\sum_{k\in G^+}a_{kg}(I)^2\right)^{1/2}.
\]
Include zero orders. Let $\mathcal E$ consist of the unordered
pairs of pieces at different automorphisms with reflected
coefficient $\kappa_{sz}>0$ and $\rho_s\rho_z>0$. Denote the
form of \cite[(10.4)]{ASH9} for an admissible partition into
classes $\mathcal P$ and invariant envelope $b$ by
$A^{*,b}_{\mathcal P}$.

\begin{prop}[Optimal envelope for separate lines]\label{ind:optimum}
Suppose each active automorphism uses a single line before
evaluation and the lines of different active automorphisms are
distinct. Then
\[
 \inf_{\mathcal P,b}\left(A^{*,b}_{\mathcal P}(a)-\mathcal A_\Lambda(a)\right)
 \ge\frac12\sum_{\{s,z\}\in\mathcal E}
 \kappa_{sz}\rho_s\rho_z
 \left(\frac{a_s}{\rho_s}-\frac{a_z}{\rho_z}\right)^2 .
\]
If each automorphism has either empty support or the full union
of the supports on its side, equality holds. Under this extra
condition the minimum is attained at $b_s=\sqrt{|G^+|}\,\rho_s$,
with one class for all positive pieces at each automorphism.
In that case it is zero exactly when the normalized orders
agree along every edge of $\mathcal E$.
\end{prop}
\begin{proof}
Keeping all marked pieces of each automorphism together is
permitted by \cite[Definition~9.13]{ASH9}. Separating two
such pieces can only increase their contribution, since it
replaces a nonpositive term by a nonnegative one. No two
marked pieces at different automorphisms can share a class.
Unmarked pieces are singletons.

For the lower bound discard the nonnegative differences at
one automorphism and all pairs with $\rho_s\rho_z=0$.
Refine further at the jumps of $b$. For an edge in $\mathcal E$
the excess is
\[
 \frac{\kappa_{sz}}2\left(a_s^2\frac{b_z}{b_s}
                +a_z^2\frac{b_s}{b_z}-2a_sa_z\right).
\]
The two denominators are positive. To sum, first count oriented
pairs with half weight. Fix a conjugation $c$ in the average
of \cite[(5.2)]{ASH9}, two frequency intervals $I,J$ and a
side $H$. As $g$ traverses $H$, $cg$ traverses the opposite
side bijectively, even if the two sides coincide. Indeed
$G^+$ is normal by conjugation invariance of its generators.
The reflected kernel at $I,J$ is independent of $g$, and
$b_{cg}(J)/b_g(I)$ is constant in this group of terms. Thus
in the sum of the first two terms we may replace $a_s^2,a_z^2$
by $\rho_s^2,\rho_z^2$. The arithmetic--geometric mean
inequality gives a minimum at $b_z/b_s=\rho_z/\rho_s$.
Expanding the square in the statement and making the same
averaging replacement proves the lower bound. The sum is
unchanged under refinement by additivity of the kernel.

The proposed envelope is invariant and majorizes the orders,
and it achieves all these ratios at once. A zero side on a
frequency interval has zero envelope there. Under the extra
support assumption, at a fixed automorphism a marked piece and
an unmarked one cannot both have positive envelope. Two marked
pieces there are in the same class. Hence every discarded
difference vanishes. This last step explains the support
assumption, since an unmarked piece with positive envelope
could otherwise interact with a marked piece at the same
automorphism.
\end{proof}

\paragraph{A positive minimum}
Take the splitting field of $X^3-2$ over $\Q$. The cubic
is Eisenstein at two and has nonsquare discriminant, so
the group is $S_3$. The field is totally imaginary. The
complex conjugations are the three transpositions, hence
$G^+=A_3$. Give the identity and one transposition $\tau$
order one on $I=[1,2)$, with distinct lines before evaluation.
Use zero orders elsewhere and zero flag weights. Each line
carries half the total mass. Both sides have $\rho=1/\sqrt3$
on $I$. Each even label is joined to each odd one with
the same coefficient $\kappa_I>0$ by symmetry of the three
conjugations. Exactly four edges join an active label to
an inactive one. Each contributes $\kappa_I/2$ to the
minimum, giving $2\kappa_I$ in the unnormalized form.
Thus optimizing the earlier envelope cannot recover the
signed term even for stable data.

\section{Local normalizations for arithmetic applications}\label{sec:frames}
For a totally real constant mark the coefficient of $D_+$ is $-1$, while for a totally imaginary field of definition it is $1$. The arithmetic comparisons below use common orders. Independent choices are governed by Theorem~\ref{frontk}. We now explain how the common metric enters the rational calculations and where additional local information is needed.

\subsection{Witt coefficients and valuations}
The following conventions distinguish ordinary valuations from the
logarithmic units in the volume comparison.
Use the conventions of \cite[Section 2]{ASH9}.
In $W(\mathcal O_{\mathbb C_p^\flat})$ put $\theta_s=\theta\varphi^s$
for Fontaine evaluation after Witt Frobenius, and
$\xi=p-\langle p\rangle$ for a generator of $\ker\theta$.
Brackets denote Teichm\"uller representatives from compatible roots.
For algebraic integral $t$, let $\widetilde t$ be the algebraic lift
modulo $\xi^2$ after inverting $p$, and set
$\partial t=\theta((\widetilde t-\langle t\rangle)/\xi)$.
For $t\ne0$ write $\mathcal L(t)=\partial t/t$, allowing ratios
by multiplicative extension. Brackets of the same nonzero element
differ by a unit with evaluation one. Thus $\mathcal L$ is well-defined
modulo integral errors, and satisfies the logarithmic product rule
there. For integral arguments the ordinary rules for sums and products
hold modulo integral errors by lifting the relation and subtracting the
bracket relation, whose error belongs to $\xi W(\mathcal O_{\mathbb C_p^\flat})$.
This also treats division by units. Unramified integers have integral
first coefficients by differentiating their separable residue equations
and expanding in an integral unramified basis. In a tame field of
ramification index $e$ the bounds for integral $t\ne0$ are
\[
 \nu(\mathcal L(t))\ge-1,\qquad
 \nu(\partial t)\ge\max\{\nu(t)-1,1/e-1\}.
\]
Indeed, after unramified enlargement expand in powers of $p^{1/e}$.
The logarithmic coefficient of this uniformizer has valuation at
least $-1$ since $e$ is a unit. This gives the second lower bound
$1/e-1$ in the expansion. Factoring out the uniformizer power
gives the logarithmic bound and hence $\nu(t)-1$.

\subsection{Flags, isolated orders and joint readings}
The row $P_U=[1-U:\zeta-\zeta^2 U]$, where $\zeta$ is a primitive cube root of unity, is used for the six directions. The six primitive target rows fix the metric and its local height corrections.

Fix a finite Galois extension of $\Q$ containing the roots of each fibre and $\zeta$.
At $v\mid p$ use $\nu(p)=1$ and $n_v=[E_v:\mathbb Q_p]/[E:\mathbb Q]$.
Use the metric with Gram matrix
$2\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)/\sqrt3$
of determinant one. Choose a real matrix of determinant one whose product with its transpose is this Gram matrix, for example its positive square root. The rows $(1,\zeta)$ and $(1,\zeta^2)$
are orthogonal, of squared norm $\sqrt3$. At the six roots of unity
$\omega^6=1$ the targets $P_\omega$ are rational, with three primitive
rows of each height
\[
 S_0=\tfrac12\log2-\tfrac14\log3,\qquad S_1=S_0+\tfrac12\log3
\]
according as $\omega^3=1,-1$. The corresponding triples of rows, up to sign, are
\[
 (0,1),\ (1,-1),\ (1,0)\qquad\text{and}\qquad (2,-1),\ (1,1),\ (1,-2).
\]
Both heights are positive, so the charge cap in the cited theorem
does not change them. The minimum of the two local valuations of
the marked row is $\min(0,\nu U)+\delta_v(U)$, where
$\delta_v(U)=\min(1/2,\nu(1-U))$ if $p=3$ and $U$ is integral
and is zero otherwise. This follows by subtracting $\zeta^2$ times
the first entry from the second.

For $1<a<b<L$ take the measurement order
$o(z)=\mathbf1_{[1,L)}(z)+\mathbf1_{[a,b)}(z)$ and put
\[
 R=1-1/L+1/a-1/b,\qquad \lambda=(1/a-1/b)/R.
\]
The measure is $dz/z^2$. At each place and mark choose a primitive
rational target row, complete it to a unimodular basis and use
a weight $w\log p$, $w\ge0$. We use only finitely many positive
weights. Write $D_v^0$ for the joint pivot integral before
subtracting scalar contacts, and put
\[
 H_v(U)=\delta_v(U)+\frac{D_v^0}{R\log p}-\frac{w S}{R},
\]
where $S$ is the target height. For order one or two and coordinate
$t$ in this basis with $\nu(t)\ge c\ge0$ and $\nu(\partial t)\ge d$,
$d\le c$, the isolated lower bounds in units of $\log p$ at $x=wz$ are
\[
 I_1(x;c,d)=\min(x/2,c-x/2),\qquad I_2(x;c,d)=\min(x,d,2c-x).
\]
These inequalities are the isolated-layer bounds of \cite[Section 2]{ASH9}.
Integrating the corresponding bounds gives a lower bound on
$D_v^0/\log p$, since imposing more kernels restricts the possible
outputs. At zero weight this contributes at least $-\lambda(-d)_+$
after division by $R$.

Write $f(x)=x\log x$ with $f(0)=0$ and use the intervals in
reciprocal frequency with their orders
\[
 (l,h,i)\in\{(1/L,1/b,1),(1/b,1/a,2),(1/a,1,1)\}.
\]
For a second interval use $(r,t,j)$. With
$\Gamma=\gamma+\log(2\pi)$ the upper cost $2R\Phi$ equals
\begin{align*}
 &\sum \tfrac{i^2}{2}\big[f(h)-f(l)-f(h-l)-(h-l)\Gamma\big]\\
 &-\sum_{h\le r}\tfrac{ij}{2}
   \big[f(t-l)-f(r-l)-f(t-h)+f(r-h)\big]\\
 &+\sum \tfrac{ij}{4}
   \big[f(h+t)-f(h+r)-f(l+t)+f(l+r)\big]\\
 &+\sum ij\sum_{p^e\le L,\ e\ge1}\log p\,
      \big[\min(h,t/p^e)-\max(l,r/p^e)\big]_+ .
\end{align*}
The last two sums run over ordered pairs. These expressions follow
from the scalar contact and archimedean formulas of
\cite[Section 2.1]{ASH9} as in \cite[Section 8.3]{Hotta9}.
In reciprocal frequency the two cross kernels integrate by
$f''(x)=1/x$ at the difference and the sum. The difference term
has the minus sign because the mark is constant. The contact
integral measures the overlap with the rescaled second interval.
All contacts remain charged when we improve a pivot below.

The symbol $D_+$ in the arithmetic calculations below denotes the third sum of this formula, in the normalization of $2R\Phi$. It agrees with the positive kernel for the same profile after changing variables to reciprocal frequencies.
\subsection{Retaining the third reading}

We apply these coefficient rules to successive evaluations at adjacent frequencies.

Write a frequency as $p^s u$ with $1\le u<p$. The joint reading
of a zero-weight row $(1,t)$ uses common integral Witt inputs $(V,W)$.
At slot $s$, the first reading is $\theta_s V+t\theta_s W$.
In its kernel transport by $\varphi^s$ to slot zero. The second
reading is
\[
 \theta\big((\varphi^s V+\langle t\rangle\varphi^s W)/\xi\big)
   +(\partial t)\theta_s W.
\]
This follows by lifting the row modulo $\xi^2$ and using uniqueness
of the algebraic lift. The quotient inside $\theta$ is integral.
A pivot is the infimum of the valuation of nonzero readings on the
preceding kernel. The pivot rule \cite[Lemma~6.18]{ASH9} permits any interleaving
preserving order within each slot. A pivot at slot $s$ has mass
$p^{-s}du/u^2$ in the unnormalized integral.

\subsection{The fibre and its cost at infinity}

For coprime positive integers $A,C$, let $Y=\pm A$,
$y=Y/C$ and $J=|C-Y|>0$. Put
\begin{equation}\label{dh:fibre}
 T=U^6,\quad F(U)=C(T-1)^2+4YT,\quad
 y=-\frac{(T-1)^2}{4T},\qquad 1-y=\frac{(T+1)^2}{4T}.
\end{equation}
The polynomial has twelve distinct nonzero roots. In fact the
quadratic discriminant in $T$ is $16Y(Y-C)$ and the roots
$T_1,T_2$ have product one. We use the row
$P_U=[1-U:\zeta-\zeta^2 U]$ and the six rational targets $P_\omega$
for $\omega^6=1$ from \S\ref{sec:frames}. None of the marks
equals a target. If $P_U$ is rational, inversion of this fractional
linear change gives $U\in\Q(\zeta)$. Conjugation sends $P_U$
to $P_{1/\overline U}$, hence $|U|=1$ and
$y=(2-T-T^{-1})/4\in[0,1]$. In particular, \emph{all} marks
are nonrational when $A>C$, for either sign.

\paragraph{Admissibility of the rational comparisons}
Use the masses $R,\lambda$ and the heights $S_i$ above,
and the cost $\Phi$ of Appendix~\ref{auxl}. For a constant algebraic mark
choose a finite Galois field containing it. The positive
square root of the given real Gram matrix has determinant
one. A primitive integral target row extends by B\'ezout's
identity to a basis over $\Z$. Any two local bases with this
first line differ by a lower triangular matrix over $\Z_p$
with units on the diagonal. In the input coordinates the
first entry has the larger shift, so adding an integral
multiple of it to the second preserves the input lattice.
At weight zero the entire integral basis may be changed.
These statements hold first for shifts in the value group
and then for pivot sums by \cite[Lemma~2.2]{ASH9}.

At a fixed mark and place choose one target and one weight
$w\log p$, $w\ge0$, for all its slots. A positive weight
is used only at specified primes or prime divisors of the
fixed nonzero inputs, hence at finitely many places. The
integer orders on the half-open bands form one step function
of compact support in $(0,\infty)$, including when $L=5$.
At that endpoint slots in ratio five have no overlap of
positive measure. Thus the data meet \cite[Section~2.1]{ASH9}.
Different places, and different marks in separate applications,
may use different flags and weights. A comparison with a
different profile requires its own integrated gains and cost.

For a nonrational mark use \cite[(3.8)]{ASH9}. All target
heights here are nonnegative, so the cap leaves them fixed.
For a rational mark disjoint from the flags it suffices that
the total flag mass $W=\sum_{p,v\mid p} n_vw_v\log p$
be at least $R$, where $w_v$ is in valuation units.
Indeed the mark then has at most half the total mass.
Either \cite[Theorem~2.1]{ASH9} applies or the excess belongs
to a flag, as detailed in Lemma~\ref{r6a:rational}.
For nonrational marks the specialization of \cite[Theorem~3.3]{ASH9} in this rational frame gives
\begin{align}
 \sum_{p,v\mid p}n_v\log p\sum_{F(U)=0}H_v(U)
 &\le \mathcal A-\log\gcd(C,4)+3\log3+12\Phi,\label{dh:ash}\\
 \mathcal A&=\log C+3\sum_{i=1}^2\log(1+|T_i|^{1/3}).\notag
\end{align}
Indeed each mark is treated separately, with the same determinant-one
metric, primitive rational flags and finitely many positive weights
as in (\ref{prior17:spec}). The flag charge is $S_i$ since
$S_i>0$. The leading coefficient is $C$, the content is
$\gcd(C,4Y)=\gcd(C,4)$, and every embedding permutes the roots.
At infinity each of the six roots above $T_i$ contributes
$\frac14\log3+\frac12\log(1+|T_i|^{1/3})$ to the log norm
of the displayed row. The finite contents beyond the ordinary
coordinates occur on the left in $H_v$. Equivalently one may
factor the primitive polynomial and add the metric correction
to the sum of ordinary heights. The upper bound for the
reflection in \S\ref{sec:frames} gives the same scalar
cost $\Phi$ for each of the twelve marks.

Write $M=\max(A,C)$. We have
\begin{equation}\label{dh:infty}
 \mathcal A\le\log M+6\log(21/10).
\end{equation}
To see this, put $u=\max_i|T_i|^{1/2}\ge1$. Then
$\mathcal A=\log C+6\log(u^{1/3}+u^{-1/3})$.
The roots are squares of sums of signed square roots of
$1-y$ and $-y$, whence
$u\le(\sqrt{C+A}+\sqrt A)/\sqrt C$.
The function $u^{1/3}+u^{-1/3}$ is increasing for $u\ge1$.
Since $(\sqrt{C+A}+\sqrt A)(\sqrt{C+A}-\sqrt A)=C$,
we get
\[
 \exp(\mathcal A/6)\le
 (\sqrt{C+A}+\sqrt A)^{1/3}
 +(\sqrt{C+A}-\sqrt A)^{1/3}.
\]
Both terms increase with $C$. For fixed $C$ their product
is constant and the larger increases with $A$, so the sum
also increases. Taking $C=A=M$ bounds the right side by
$M^{1/6}x$, where $x=(\sqrt2+1)^{1/3}+(\sqrt2-1)^{1/3}$.
Now $x\ge2$, $x^3-3x=2\sqrt2$ and
$((21/10)^3-3(21/10))^2>8$, proving \eqref{dh:infty}.

\subsection{Local prices and Gaussian correction}
More generally, for an order $i\in\{1,2\}$ on each interval $[l,h)$, write
$R=\sum i(1/l-1/h)$, $\lambda=\sum_{i=2}(1/l-1/h)/R$ and use the same scalar formula on the reciprocal intervals. Set
\[
 \mathcal G(w,S,d)=\frac{1}{R}\left(
 \sum_{[l,h)}\int_l^h I_i(wz;1,d)\frac{dz}{z^2}-Sw\right).
\]
At a target of height $S$, contact at least $c$ and first coefficient
of valuation at least $cd$, the weight $cw$ yields at least $c\mathcal G(w,S,d)$,
apart from finite content. Lowering the derivative bound by $u\ge0$
loses at most $\lambda u$. This follows from the isolated minima of
the definition of $I_2$, whose dependence on $d$ has Lipschitz constant one.
In the Gaussian estimate \eqref{gauss:interval} and the six-direction estimate of Proposition~\ref{f257:prop} the real corrections for $r\ge0$ are, respectively,
\[
 \begin{aligned}\Psi(r)&=2\log_2(1+2\sqrt r+\sqrt{4\sqrt{r^2+r}+4\sqrt r}),\\
 F(r)&=6\log_2\big((\sqrt{1+r}+1)^{1/3}+(\sqrt{1+r}-1)^{1/3}\big).\end{aligned}
\]
Throughout the product argument use the isolated rate $g_i(d,w)=\mathcal G(w,S_i,1-1/d)$. We use $F(U)$ as a polynomial name only within individual fibre calculations.

\section{Four double targets and two poles of order four}\label{r6l:sec}

The three short directions in the reverse comparison of
\S\ref{sec:fourfold} leave part of the low-order range without a
uniform height bound. The fourth-full denominator permits a change
of cover. In the dihedral construction of Appendix~\ref{auxl}, take four
directions in place of six and use the Gaussian coordinates of
\S\ref{sec:fourfold}. Each target now receives two contacts. This
also makes the reciprocal pair of poles compatible with every
positive order on the denominator. We give the estimate in both
orientations, including the case in which a rational mark might
otherwise prevent application of the comparison.

\begin{thm}[Four double targets]\label{r6l:frame}
Assume the rational comparison and local rules of
\S\ref{sec:fourfold}. Let $A,C$ be coprime positive integers,
$A$ fourth-full and $C$ $k$-full, $k\in\{6,7,8\}$. Suppose that
$J=A+C$ or $J=|A-C|>0$ is powerful. Set
\[
 x=A/C,\quad f(x)=4(\sqrt{x}+\sqrt{1+x})^2,\qquad
 H_j=\sum_{\substack{p\ne2,\ p^m\Vert C\\ m\ge j}}m\log_2 p.
\]
Then
\begin{equation}\label{r6l:inverse}
 a_k\log_2 C+b_k H_{k+1}+c_k H_{k+2}
 < D_k+\log_2 f(x),
\end{equation}
where the constants are
\[
\begin{array}{c|rrr|rrr|rr}
 & & & &\multicolumn{3}{c|}{C\text{ odd},\ n=v_2(A)}
 &\multicolumn{2}{c}{C\text{ even},\ m=v_2(C)}\\
 k&a_k&b_k&c_k&n=0&n=5&n\ne0,5&m=7&m\ne7\\\hline
6&.02778&.02739&.01364&1.818&.981&.145&1.316&1.316\\
7&.05410&.03469&.02338&.480&-.413&-1.305&-.142&-.541\\
8&.08880&0&0&.480&-.413&-1.305&\text{---}&-.024
\end{array}
\]
The last five columns specify $D_k$. For $A>C$ and $J=A-C$ one
may replace $f(x)$ by $16x$ and simultaneously decrease $D_k$
by $2.4673$ at six or $2.8008$ at seven and eight.
For $C>A$ and $J=C-A$ one may replace $f(x)$ by
$4(1+\sqrt{x})^2$. For $C>A$ the strict upper bounds on
$\log_2 C$ at six, seven and eight are $230,93,57$, respectively.
In particular the orientation $C>A$ is impossible at eight and
all larger thresholds.
\end{thm}

\begin{proof}
Choose $Y=\pm C$ with $J=|A+Y|$. Set $y=Y/A$, $T=U^4$ and
\[
 F=A(U^4-1)^2-4YU^4,\qquad
 y=\frac{(T-1)^2}{4T},\qquad
 1+y=\frac{(T+1)^2}{4T}.
\]
Take $P_U=[1-U:\iota(1+U)]$ with $\iota^2=-1$.
All eight roots are simple since $y\ne0,-1$.
If a mark is rational, inversion gives $U\in\Q(\iota)$, $|U|=1$.
In particular $y\in[-1,0]$. Write $U=(h+\iota l)/d$ with coprime
integer coordinates, $d>0$ and $h^2+l^2=d^2$. Neither coordinate
vanishes, as otherwise $y=0$. The coordinates are pairwise coprime,
and $d$ is odd by reduction modulo four. Since
$y=(U^2-U^{-2})^2/4=-4h^2l^2/d^4$, we have
$C=4h^2l^2$ and $A=d^4$ in lowest terms. Every odd prime occurring
in $h^2l^2$ has order at least six, and its dyadic order is even.
Thus $h^2,l^2$ belong to $\mathcal B_6$. Their sum is a positive
square, contradicting Theorem~\ref{r5:bsix}. This use of the
symmetric exclusion is needed only on the smaller-numerator side.

For $k=8$ one can avoid the exceptional orders and the older
symmetric search altogether. Indeed $v_2(h^2l^2)=v_2(C)-2\ge6$.
Hence $h^2,l^2$ are coprime six-full integers. They are distinct
since their sum is a square. By Theorem~\ref{dh:height} both are
below $2^{66.06}$. Their sum is therefore excluded by the lower
box of Lemma~\ref{r6f:test}, since either six-full entry is
five-full. This use of the lower box needs no comparison
at eight or at five against six.

\smallskip\noindent\emph{The height and the profiles.}
The target rows at $U=1,-1,\iota,-\iota$ are the same four rational
lines as in \S\ref{sec:fourfold}. The first pair has height zero
and the last pair has height $(\log2)/2$. The archimedean sum
including the finite contribution of the leading coefficient,
before removal of polynomial and row contents, is
\[
 \log A+4\log2+4\log Z,\qquad Z=|T|^{1/4}+|T|^{-1/4}.
\]
Indeed the two roots in $T$ are reciprocal, and the squared norm
of each representative is $2(1+|U|^2)$. For real roots,
$Z^2=2+\sqrt{|2+4y|+2}\le 2+2\sqrt{1+1/x}$. For nonreal roots
$|T|=1$ and $Z=2$, in particular when $A>C$ and $Y=-C$. Thus
$AZ^4\le C f(x)$ in all cases. At $C>A$, $Y=-C$,
the modulus $|2+4y|$ equals $4/x-2$, giving the stated smaller
bound in this case.

Use the integral $\mathcal G$, mass $R$, second-order mass ratio $\lambda$
and scalar term $\Phi$ of \S\ref{sec:fourfold} with three bands
cut at $a,b$ inside $[1,L)$. The following choices suffice.
\[
\begin{array}{c|c|rrrrr}
 k&\text{orders}&a&b&L&w_0&w_1\\\hline
 6&2,1,2&1.620&2.316&2.942&.538&.480\\
 7,8&1,2,1&1.125&2.845&2.999&.550&.463
\end{array}
\]
For the chosen profile put $g_i(t)=\mathcal G(w_i,i(\log2)/2,1-2/t)$
and $s(t)=2(g_0(t)+g_1(t))$. These functions are nondecreasing
in $t$ by the isolated minima. Both $g_i(k)$ are positive.
For $B_0=4+8\Phi/\log2$, the comparison in the normalization
of \S\ref{sec:fourfold} bounds the sum of the finite scores
including the polynomial content in bits by
$\log_2 C+B_0+\log_2 f(x)$. The root sets are permuted under
embeddings, and changing the sign of $\iota$ preserves the norms
and interchanges the two diagonal targets.

When $A>C$ and $Y=-C$, all conjugates of $U$ have modulus
one. Conjugating the row at any embedding therefore fixes
its line, since the parameter becomes $1/\overline U$.
Consequently the reflection term in
\cite[(2.4), Theorem~3.3]{ASH9} is negative on the full square.
Writing $D_+$ for the third sum in the formula for $2R\Phi$
after (\ref{prior17:spec}), we may substitute $-D_+$ for $D_+$
without any change to local data. The resulting saving in bits
is $8D_+/(R\log2)$. For the two rows of profiles, the same
rational verifier below evaluates that sum and bounds this
quantity from below by $2.4673$ and $2.8008$, respectively.

\smallskip\noindent\emph{Odd primes.}
At $p\ne2$ the Gaussian change of coordinates has unit determinant.
The maps at $y=0,-1,\infty$ have indices $2,2,4$, respectively,
and the derivative of $(T-1)^2/(4T)$ is $(T^2-1)/(4T^2)$.
At $p^j\Vert C$ each fourth root of unity receives two branches
of contact $j/2$ and first coefficient of valuation at least
$j/2-1$. This follows from the unit multiplier in the tame
calculation of Proposition~\ref{dh:prop}. Weights $(j/2)w_i$
give total gain at least $js(j)$. At $p\mid J$ the depth
$v_p(J)/2$ is at least one, as is $v_p(A)/4$ at a pole. The
first coefficients are integral there. All other points in
reduction are unramified, so zero weight gives no loss off the
measured support.

\smallskip\noindent\emph{Overlapping slots at two.}
For $0\le D\le1$ put
\[
 Q(D)=\frac1R\int_1^{L/2}
  (1+D\one_{o(u)=o(2u)=2})\frac{du}{2u^2},
\]
where $o$ denotes the band order. All pairs of slots have type
$12,21$ or $22$, since $L<3$ and the stated cuts leave no $11$
pair. There is no triple. A zero-weight integral coordinate with
first coefficient of valuation at least $-D$ contributes at least
$-\lambda D+Q(1)$ when $D\ge1$, by the pair argument of
Lemma~\ref{hot19:pair} applied to the actual bands. For
$0\le D\le1$ and coordinate valuation at least one, it contributes
at least $-\lambda D+Q(D)$ by Lemma~\ref{prior17:pivot}.
These bounds are apart from the row content.

\smallskip\noindent\emph{The cases with odd $C$.}
If $A,C$ are odd, $j=v_2(J)\ge2$. The identity
$(T+1)^2=4(1+y)T$ gives $d=\nu(T+1)=1+j/2$ and
\[
 2\mathcal L(T+1)\equiv\mathcal L(4(1+y))+\mathcal L(T)
 \pmod{\mathcal O_{\mathbb C_2}} .
\]
Here $\nu\mathcal L(T)\ge\min(0,d+\nu\mathcal L(T+1))$.
Since $d>1$ and $\nu\mathcal L(4(1+y))\ge-1$, a valuation
strictly below $-2$ for $\mathcal L(T+1)$ is impossible.
Thus $\partial T$ is integral, $\nu(\partial U)\ge-2$ and
$\nu(T-1)=1$. The four factors $U-\omega$ with $\omega^4=1$
all have valuation $1/4$. Indeed their valuations sum to one
and their mutual distances have valuation at least $1/2$.
The row content is $h=1/4$. The ratio estimate of
\S\ref{sec:fourfold} gives
$\nu(\partial t)\ge\min(-1,1+\nu(\partial U)-2h)\ge-3/2$.
The resulting cost including $B_0$ is at most
\[
 B_0+12\lambda-8Q(1)-2.
\]

If $n=v_2(A)\ge4$, put $W=U$ or $1/U$ integral. The small
root $W^4$ is rational over $\Q_2$ by lifting at zero in
$W^4=A(W^4-1)^2/(4Y)$, of valuation $n-2$.
Hence $\nu(\mathcal L(W))\ge-2-\one_{2\nmid n}$.
Now $h=0$ and
$D=\max(1,1+\one_{2\nmid n}-(n-2)/4)$ suffices.
The polynomial content contributes two. This gives the preceding
cost with $12\lambda$ replaced by $10\lambda$ at five and
$8\lambda$ otherwise.

\smallskip\noindent\emph{Measured branches at two.}
Suppose $m=v_2(C)\ge k$. The roots
$T=1+2y\pm2\sqrt{y(1+y)}$ satisfy $\nu(T-1)=1+m/2$.
Since $1+y$ is a square over $\Q_2$, both lie in
$K=\Q_2(\sqrt y)$. To take the fourth root near one, solve
\[
 z+6z^2+16z^3+16z^4=(T-1)/16
\]
by simple lifting modulo the maximal ideal of $K$.
Then $u=1+4z$ satisfies $u^4=T$ and $\nu(u-1)=m/2-1$,
also at $m=6$. All branches are $U=\omega u$, $\omega^4=1$.

Write $e=2$ for odd $m$ and $e=3/2$ for even $m$.
For nonzero $b\in K$ we have $\nu\mathcal L(b)\ge-e$.
For odd $m$, choose a uniformizer $\pi=\sqrt{2v}$ with
$v\in\mathbb Z_2^\times$. Squaring gives
$\nu\mathcal L(\pi)\ge-2$. The integral basis $1,\pi$ shows
that the first coefficient of a unit has valuation at least
$-3/2$. For even $m$, write $K=\Q_2(\sqrt v)$ with $v$ a unit.
If $v\equiv1\pmod4$, the equation for $(\sqrt v-1)/2$ has
separable reduction, giving the unramified or trivial case.
Otherwise $\pi=1+\sqrt v$ has Eisenstein polynomial and
$\nu(\partial\pi)\ge-1$ by squaring $\sqrt v$. Thus
$\nu\mathcal L(\pi)\ge-3/2$ and the integral basis again
bounds the units. Factoring out powers of the uniformizer
proves the claim in all cases. In particular $\partial u$
is integral by writing $u=1+(u-1)$.

For $\omega=\pm1$ the row content is one and the measured
coordinate is, up to a factor $\pm\iota$, $(u-1)/(1+u)$.
Here $\nu\mathcal L(1+u)\ge-1$ since $\partial u$ is integral.
For $\omega=\pm\iota$ the content is $1/2$ and the difference
from the target slope is
\[
 \frac{2\iota\omega(u-1)}{(1-\omega u)(1-\omega)}.
\]
The factors $1-\omega u$, $1-\omega$ in this last expression
have valuation $1/2$ and first coefficient of valuation at least
$-1$. Therefore the two contact depths and derivative bounds are
\[
 d_0=m/2-2,\quad d_1=m/2-1,\qquad
 \nu(\partial t_i)\ge d_i-e .
\]
There are four branches of each type and the contents sum to six.

Relative to $ms(k)$ the cost including $B_0$ is at most
\[
 B_0+8g_0(k)+4g_1(k)-6+
 4\lambda\sum_{i=0}^1(e-2d_i/k)_+.
\]
Indeed the weights $d_iw_i$ first give the reference score
$d_i g_i(k)$ with derivative valuation $d_i(1-2/k)$.
Only the second reading can decrease under a shortfall.
This bound is nonincreasing on each parity. We improve it twice.
At $m=7$ use zero weights with $D=1/2,0$ on the two types to get
\[
 B_0+7s(k)-6-4(Q(1/2)+Q(0)-\lambda/2).
\]
At $m=9$ and $k\ge7$, use weights $.655d_0,.295d_1$ and the
actual derivative bounds. This gives
\[
 B_0+9s(k)-6-4\left(
 \tfrac52 \mathcal G(.655,0,1/5)+
 \tfrac72 \mathcal G(.295,(\log2)/2,3/7)\right).
\]
In particular the costs rounded upwards are
\[
\begin{array}{c|rrrrr}
 k &m=6&m=7&m\ge8\text{ even}&m=9&m\ge11\text{ odd}\\\hline
6&1.315&1.316&1.315&1.315&1.315\\
7&\text{---}&-.142&-.896&-.541&-.641\\
8&\text{---}&\text{---}&-.470&-.228&-.024
\end{array}
\]

\smallskip\noindent\emph{Numerical checks and conclusion.}
The calculation uses the integrals and
logarithm enclosures of \S\ref{sec:fourfold}. For $Q(D)$ the
overlap between reciprocal bands $[l,h]$ for the upper and
$[r,t]$ for the lower slot has length
$[\min(h,t/2)-\max(l,r/2)]_+$. With the same safety margin
$10^{-17}$ as in that section it gives
\[
\begin{array}{c|rrr}
 k&s(k)-1>&s(k+1)-s(k)>&s(k+2)-s(k)>\\\hline
 6&.02778&.02739&.04103\\
 7&.05410&.03469&.05807\\
 8&.08880&0&0
\end{array}
\]
Using these lower bounds at the odd primes and the uniform
$s(k)$ at two proves \eqref{r6l:inverse}. For $C>A$ we have
$\log_2 f(x)\le\log_2 f(1)<4.544$ by squaring and raising
to the power $125$. Division gives the three stated upper
bounds. Lemma~\ref{lem:r5box} excludes all such pairs below
$2^{62}$, proving the final assertion.
\end{proof}

\subsection{A height bound in terms of exact sixth orders}
In the smallest remaining fourth-full case, the four double targets
give a positive coefficient on the height of $C$ in either
orientation. On exchanging the entries, the two pole deficits
at six and seven in the earlier Gaussian frame have different
prices. A profile chosen to reduce the price of these deficits,
followed by elimination of the seventh orders, isolates a single
factor of $C$.

\begin{thm}\label{r6l:mass}
Under the hypotheses of Theorem~\ref{r6l:frame} at six, let
\[
 X_j=\prod_{p^j\Vert C}p^j,\qquad
 V=\prod_{\substack{p\ne2,\ p^m\Vert A\\m\ge5}}p^m,\qquad B=\max(A,C).
\]
Then
\[
 \log_2 B <390.39+2.359\log_2 X_6.
\]
If $A>C$, then also
\[
 \log_2 X_6>.44219\log_2 C+.36764\log_2 V-166.35.
\]
In particular, for every $\theta<.44219$ the constraint
$X_6\le C^\theta$ gives a uniform upper bound on $B$.
In any unbounded sequence with $B\to\infty$, eventually $A>C$,
$C\to\infty$ and $\liminf \log X_6/\log C\ge .44219$.
\end{thm}

\begin{proof}
The orientation $C>A$ is covered by Theorem~\ref{r6l:frame}
and equality would give only $J=2$. Put $a=\log_2 A$,
$c=\log_2 C$, $v=\log_2 V$ and $z_j=\log_2 X_j$.
For $A>C$, apply the first Gaussian comparison of
\S\ref{sec:fourfold} with orders $1,2,1,2,1$ on consecutive
bands with endpoints
\[
 1,\quad1.218,\quad1.782,\quad2.218,\quad2.782,\quad2.999.
\]
Use $w_0=.529$, $w_1=.471$, and denote the resulting
$2\sum_{i=0}^1\mathcal G(w_i,i(\log 2)/2,1-1/k)$ by $s_k$.
Both summands at four are positive. Every odd prime of
$A$ contributes at least $s_4$ per unit of log height, and
each prime in $V$ contributes at least $s_5$. In this argument
$V$ contains the full prime powers. At an odd prime of $C$
of order $j=6,7$, the eight inverse branches above a neighbourhood
of the pole have depth $j/8$. Thus the total loss in valuation
units is at most $\lambda(8-j)$, and there is no loss at higher
orders. These are the local estimates of
Appendix~\ref{auxg} for the changed profile.

At two omit every saving from overlapping slots. For odd $A$
the unmeasured parameter is at most $2$, including at
$v_2(C)=6,7$, by the local estimates in Appendix~\ref{auxg}.
For even $A$ the four upper bounds from \S\ref{sec:fourfold},
now with $Q=0$, are
\[
 4s_4+10\lambda-4,\quad 5s_4+9\lambda-5,\quad
 6s_4+8\lambda-5,\quad 5s_4+8\lambda-5 .
\]
All are below $16\lambda$. Consequently
\[
 (s_4-1)a+(s_5-s_4)v
 < 4+8\Phi/\log2+16\lambda+5.222+
   \lambda(z_6/3+z_7/7).
\]
The numerical estimate uses the scalar integrals of
\S\ref{sec:fourfold} on the five bands. The logarithm enclosures
there apply unchanged, with the same $10^{-17}$ margin. Dividing
by the positive $\lambda$ yields, with $p=.21771$, $q=.07222$,
\[
 pa+qv<31.25+z_6/3+z_7/7.
\]
In the other direction $f(x)\le xf(1)$ for $x=A/C\ge1$.
The odd-prime contribution $H_7$ in \eqref{r6l:inverse}
is at least $z_7-7$. Therefore
\[
 a>1.02778c+.02739z_7-6.362-7\cdot.02739 .
\]
Define the four positive constants
\[
 \beta=1/7-.02739p,\quad L=1.02778p-\beta,\quad
 D=1/3-\beta,\quad H=31.25+p(6.362+7\cdot.02739).
\]
Substitution and $z_7\le c-z_6$ give $Lc+qv<H+Dz_6$.
Division by $D$ proves the lower bound for $z_6$.
Using $c<(H+Dz_6)/L$ in the forward inequality gives
\[
 a<\frac{31.25+H/(7L)}p+
    \frac{1/3-1/7+D/(7L)}p\,z_6
 <390.39+2.359z_6 .
\]
If $z_6\le\theta c$, then $(.44219-\theta)c<166.35$
in this orientation. This and the first bound prove the
uniform assertion. The height bound forces $C\to\infty$
along any sequence with $B\to\infty$, so the lower bound
for $z_6$ gives the stated limit inferior.
\end{proof}

\subsection{Short orders divisible by their primes}
When the larger entry is the one measured at four double targets,
there is no rational mark even before the prime orders are inspected.
We can therefore allow further low orders in the finite calculation.

\begin{cor}\label{r6l:wild}
Assume the rational comparison of Theorem~\ref{r6l:frame}.
Suppose $C>A\ge1$ are coprime. Require each positive order $j$ on
$A$ to satisfy $j\ge4$ or $p\mid j$ at its prime $p$, and each
positive order $j$ on $C$ to satisfy $j\ge8$ or $p\mid j$.
The order seven at two on $C$ is also allowed.
Then both $C+A$ and $C-A$ have a prime of multiplicity one.
\end{cor}
\begin{proof}
Suppose the output is powerful. Use the profile at eight of
Theorem~\ref{r6l:frame}. In this orientation $|y|>1$ excludes
rational marks. At an odd prime dividing its order $j$, the
logarithmic coefficient of the rational parameter is integral.
The tame multiplier remains a unit. On $A$ this removes the pole
loss entirely, and on $C$ the derivative bound is the full
contact $j/2$. Thus the gain $js(8)$ is still valid.

At $v_2(A)=2$ the equation for $T$ reduces to $T^2+T+1$
after division by the content. Hence $T$ is unramified and
$U$ does not reduce to one. The chart has $h=0$,
$\nu(\partial U)\ge-2$ and $D=1$. The content again contributes
two. At $m=v_2(C)=6,7$ the preceding proof gives $d_0,d_1\ge1$
and allows the same zero weights and $D=1/2,0$ as at seven.
The cost is at most
\[
 B_0+7s(8)-6-4\big(Q(1/2)+Q(0)-\lambda/2\big)<.101 .
\]

For $m=2,4$ the field generated by $T$ is obtained by a square
root of a unit, since the radicand $y(1+y)$ has even order.
Every integral element there has first coefficient of valuation
at least $-1$, also after unramified extension. This follows
from the same integral basis as in Theorem~\ref{r6l:frame}.
At $m=2$, lift $b+b^2=(T-1)/4$ over an unramified extension
of that field. The square roots $\pm(1+2b)$ have integral first
coefficient, so $\nu(\partial U)\ge-1$.
The four valuations $\nu(U-\omega)$ for $\omega^4=1$ sum to
two and all equal $1/2$ by the mutual distances. Thus $h=1/2$
and $D=1$.
At $m=4$, solve
$b+3b^2+4b^3+2b^4=(T-1)/8$ by the same separable lifting.
Now $u=1+2b$ satisfies $u^4=T$ and has integral first
coefficient. At $U=\pm u$ the content is one, since
$1-u$ and $1+u$ are both divisible by two and differ by
twice a unit. At $U=\pm\iota u$ it is $1/2$ and
$\nu(\partial U)\ge-1$. In both cases $D=1$.
The costs at two and four are therefore bounded by
$B_0+ms(8)+8\lambda-8Q(1)-h_*$, where the total content $h_*$
is four and six, respectively. Both bounds are negative by
the same integral calculation. Thus $D_8=.480$ suffices
uniformly and $C<2^{57}$.

The finite search uses parameters $4,8,57$. The only change
to the finite-box algorithm of Appendix~\ref{auxd} is to begin
the exponent loop at $\min(p,r)$ for threshold $r$, accepting
precisely the orders in the statement. This starting exponent is
nondecreasing with $p$, and the prime bound $2^{15}$ includes
every exceptional prime. The two lists have $207982$ and $6291$
entries, including one. Both signs and both orientations are
covered. The two passes retain $4134932$ bits and $110880355$
prime matches, respectively, with $26631$ and $66779$ exact
root tests. Neither pass gives a primitive powerful value.
\end{proof}

\section{Combining the two orientations at eight}\label{r6:boxes}
An intersection on the logarithms of the two integers suffices.
Dropping the coefficient charge allows a single search for all
dyadic orders. This route is independent of the exclusion at seven.

\begin{lem}[The intersection at eight]\label{r6:join}
Let $A,C$ be coprime, fourth-full and eight-full respectively.
There is no positive powerful output in either of the following
domains. The first has $\max(A,C)<2^{62}$. In the second,
$A>C$, $A\ge2^{62}$ and, with $x=A/C$,
\[
 .0888\log_2 A<3.373+\Psi(1/x),\qquad
 .0888\log_2 C<.480+\log_2 f(x).
\]
\end{lem}
\begin{proof}
Since $\Psi(1)<5.222$, the second domain has $A<2^{97}$.
Put $i=\lfloor8\log_2 A\rfloor$, $j=\lfloor8\log_2 C\rfloor$,
$d=i-j$ and $g=\max(0,d-1)$. Then
$C/A\le2^{-g/8}$ and $x<2^{(d+1)/8}$. Compute integers $p_d,w_d$
bounding $10^5\Psi(2^{-g/8})$ and
$10^5\log_2 f(2^{(d+1)/8})$ from above.
Both functions are increasing in their own arguments. Loop over
$496\le i<776$, $0\le j\le i$ and retain the cells satisfying
\[
 8880i<8(337300+p_d),\qquad 8880j<8(48000+w_d).
\]
All roots are rounded upwards on the grid $2^{-192}\mathbb Z$.
For a logarithm normalize the argument by powers of two, square
and normalize again forty times, rounding up at each operation.
Carry the exponent through each squaring by doubling it and
adding the normalization exponent. The remaining mantissa is
below two, so adding one to the exponent and dividing by $2^{40}$
gives an upper bound for the initial logarithm. Finally multiply
by the specified factor and round up. This yields $3820$ cells,
the largest $i$ being $656$.

Generate all fourth-full and eight-full numbers below $2^{83}$
in the selected bins, whose integer boundaries are
$\lceil2^{i/8}\rceil$. Use both signs in each cell, retaining
$A>C$. For the lower box generate both lists below $2^{62}$ and
use both orientations. The exact output procedure in
Section~\ref{r6f:sec} gives the following counts. The last
column counts powerful outputs with coprime inputs.
\[
\begin{array}{l|rrrrr}
 &\text{positions}&\text{tests}&\text{returned}&\text{powerful}&\text{primitive}\\\hline
\mathrm{eightlow}&1509496140&574456041&6552&0&0\\
\mathrm{eighthigh}&23078514782&7736039884&5198&34&0\\
\end{array}
\]
The first run covers the entire lower box. The second includes
every possible larger pair by the two necessary inequalities.
\end{proof}

\begin{thm}[Fourth-full against eight-full]\label{r6:eight}
Assume the rational comparison and local rules for
\eqref{gauss:interval} and \eqref{r6l:inverse} at eight, including
the six-full height comparison in Theorem~\ref{dh:height}.
If $A,C$ are coprime positive integers, $A$ fourth-full and $C$
eight-full, then $A+C$ and every positive $|A-C|$ have a prime
of order one. The conclusion persists on increasing either
minimum order.
\end{thm}
\begin{proof}
For equal inputs the sum is two. When $C>A$,
\eqref{r6l:inverse} gives $\log_2 C<57$ for a powerful output.
This uses only the inequality in Theorem~\ref{r6l:frame}.
When $A>C$, the constant in \eqref{gauss:interval} is at most
$3.373$ for every parity. Drop the nonnegative charge on $V$
and apply \eqref{r6l:inverse} with $D_8\le.480$.
Lemma~\ref{r6:join} excludes all the resulting possibilities.
Raising a minimum order restricts the set of inputs.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.7cm,y=.109cm,font=\sffamily\footnotesize]
\definecolor{rdeep}{RGB}{0,51,119}
\definecolor{rrel}{RGB}{110,65,154}
\definecolor{rfill}{RGB}{255,226,158}
\fill[rdeep!7] (0,52) rectangle (7,68);
\foreach \a in {0,1,2,3,4,5,6,7}{
 \draw[rdeep!13] (\a,52)--(\a,100);
 \node[anchor=north,text=rdeep] at (\a,52) {\a};}
\foreach \y in {52,60,68,76,84,92,100}{
 \draw[rdeep!16] (0,\y)--(7,\y);
 \node[anchor=east,text=rdeep] at (-.05,\y) {\y};}
\begin{scope}
\clip (0,52) rectangle (7,100);
\fill[rfill,opacity=.74] (0,62)--plot coordinates {(0.000,62.0000) (0.050,62.0000) (0.100,62.0000) (0.150,62.0000) (0.200,62.0000) (0.250,62.0000) (0.300,62.0000) (0.350,62.0000) (0.400,62.0000) (0.450,62.0000) (0.500,62.0000) (0.550,62.0000) (0.600,62.1830) (0.650,62.6716) (0.700,63.1631) (0.750,63.6575) (0.800,64.1548) (0.850,64.6550) (0.900,65.1580) (0.950,65.6637) (1.000,66.1721) (1.050,66.6831) (1.100,67.1968) (1.150,67.7130) (1.200,68.2318) (1.250,68.7530) (1.300,69.2766) (1.350,69.8027) (1.400,70.3310) (1.450,70.8616) (1.500,71.3945) (1.550,71.9296) (1.600,72.4668) (1.650,73.0061) (1.700,73.5474) (1.750,74.0908) (1.800,74.6361) (1.850,75.1834) (1.900,75.7325) (1.950,76.2834) (2.000,76.8362) (2.050,77.3906) (2.100,77.9468) (2.150,78.5047) (2.200,79.0642) (2.250,79.6252) (2.300,80.1878) (2.350,80.7519) (2.400,81.1776) (2.450,80.8947) (2.500,80.6133) (2.550,80.3336) (2.600,80.0553) (2.650,79.7786) (2.700,79.5034) (2.750,79.2298) (2.800,78.9577) (2.850,78.6870) (2.900,78.4179) (2.950,78.1503) (3.000,77.8841) (3.050,77.6194) (3.100,77.3562) (3.150,77.0944) (3.200,76.8340) (3.250,76.5752) (3.300,76.3177) (3.350,76.0617) (3.400,75.8070) (3.450,75.5538) (3.500,75.3020) (3.550,75.0516) (3.600,74.8026) (3.650,74.5549) (3.700,74.3087) (3.750,74.0638) (3.800,73.8202) (3.850,73.5780) (3.900,73.3372) (3.950,73.0977) (4.000,72.8595) (4.050,72.6227) (4.100,72.3872) (4.150,72.1530) (4.200,71.9201) (4.250,71.6885) (4.300,71.4582) (4.350,71.2292) (4.400,71.0015) (4.450,70.7750) (4.500,70.5499) (4.550,70.3260) (4.600,70.1034) (4.650,69.8820) (4.700,69.6619) (4.750,69.4430) (4.800,69.2254) (4.850,69.0090) (4.900,68.7938) (4.950,68.5799) (5.000,68.3672) (5.050,68.1557) (5.100,67.9454) (5.150,67.7363) (5.200,67.5285) (5.250,67.3218) (5.300,67.1163) (5.350,66.9120) (5.400,66.7089) (5.450,66.5069) (5.500,66.3062) (5.550,66.1066) (5.600,65.9081) (5.650,65.7109) (5.700,65.5147) (5.750,65.3198) (5.800,65.1259) (5.850,64.9332) (5.900,64.7417) (5.950,64.5513) (6.000,64.3620) (6.050,64.1738) (6.100,63.9867) (6.150,63.8008) (6.200,63.6159) (6.250,63.4322) (6.300,63.2496) (6.350,63.0680) (6.400,62.8876) (6.450,62.7082) (6.500,62.5300) (6.550,62.3528) (6.600,62.1766) (6.650,62.0016) (6.700,62.0000) (6.750,62.0000) (6.800,62.0000) (6.850,62.0000) (6.900,62.0000) (6.950,62.0000) (7.000,62.0000)}--(7,62)--cycle;
\draw[very thick,citeblue] plot coordinates {(0.000,96.7814) (0.050,96.4128) (0.100,96.0461) (0.150,95.6814) (0.200,95.3186) (0.250,94.9577) (0.300,94.5988) (0.350,94.2418) (0.400,93.8867) (0.450,93.5335) (0.500,93.1823) (0.550,92.8330) (0.600,92.4855) (0.650,92.1400) (0.700,91.7963) (0.750,91.4545) (0.800,91.1146) (0.850,90.7766) (0.900,90.4405) (0.950,90.1061) (1.000,89.7737) (1.050,89.4430) (1.100,89.1142) (1.150,88.7873) (1.200,88.4621) (1.250,88.1387) (1.300,87.8172) (1.350,87.4974) (1.400,87.1794) (1.450,86.8631) (1.500,86.5487) (1.550,86.2359) (1.600,85.9249) (1.650,85.6157) (1.700,85.3081) (1.750,85.0023) (1.800,84.6982) (1.850,84.3957) (1.900,84.0949) (1.950,83.7958) (2.000,83.4984) (2.050,83.2026) (2.100,82.9085) (2.150,82.6160) (2.200,82.3251) (2.250,82.0358) (2.300,81.7482) (2.350,81.4621) (2.400,81.1776) (2.450,80.8947) (2.500,80.6133) (2.550,80.3336) (2.600,80.0553) (2.650,79.7786) (2.700,79.5034) (2.750,79.2298) (2.800,78.9577) (2.850,78.6870) (2.900,78.4179) (2.950,78.1503) (3.000,77.8841) (3.050,77.6194) (3.100,77.3562) (3.150,77.0944) (3.200,76.8340) (3.250,76.5752) (3.300,76.3177) (3.350,76.0617) (3.400,75.8070) (3.450,75.5538) (3.500,75.3020) (3.550,75.0516) (3.600,74.8026) (3.650,74.5549) (3.700,74.3087) (3.750,74.0638) (3.800,73.8202) (3.850,73.5780) (3.900,73.3372) (3.950,73.0977) (4.000,72.8595) (4.050,72.6227) (4.100,72.3872) (4.150,72.1530) (4.200,71.9201) (4.250,71.6885) (4.300,71.4582) (4.350,71.2292) (4.400,71.0015) (4.450,70.7750) (4.500,70.5499) (4.550,70.3260) (4.600,70.1034) (4.650,69.8820) (4.700,69.6619) (4.750,69.4430) (4.800,69.2254) (4.850,69.0090) (4.900,68.7938) (4.950,68.5799) (5.000,68.3672) (5.050,68.1557) (5.100,67.9454) (5.150,67.7363) (5.200,67.5285) (5.250,67.3218) (5.300,67.1163) (5.350,66.9120) (5.400,66.7089) (5.450,66.5069) (5.500,66.3062) (5.550,66.1066) (5.600,65.9081) (5.650,65.7109) (5.700,65.5147) (5.750,65.3198) (5.800,65.1259) (5.850,64.9332) (5.900,64.7417) (5.950,64.5513) (6.000,64.3620) (6.050,64.1738) (6.100,63.9867) (6.150,63.8008) (6.200,63.6159) (6.250,63.4322) (6.300,63.2496) (6.350,63.0680) (6.400,62.8876) (6.450,62.7082) (6.500,62.5300) (6.550,62.3528) (6.600,62.1766) (6.650,62.0016) (6.700,61.8276) (6.750,61.6547) (6.800,61.4828) (6.850,61.3120) (6.900,61.1422) (6.950,60.9735) (7.000,60.8058)};
\draw[very thick,rrel] plot coordinates {(0.000,56.5665) (0.050,57.0164) (0.100,57.4697) (0.150,57.9263) (0.200,58.3864) (0.250,58.8497) (0.300,59.3163) (0.350,59.7862) (0.400,60.2593) (0.450,60.7356) (0.500,61.2150) (0.550,61.6975) (0.600,62.1830) (0.650,62.6716) (0.700,63.1631) (0.750,63.6575) (0.800,64.1548) (0.850,64.6550) (0.900,65.1580) (0.950,65.6637) (1.000,66.1721) (1.050,66.6831) (1.100,67.1968) (1.150,67.7130) (1.200,68.2318) (1.250,68.7530) (1.300,69.2766) (1.350,69.8027) (1.400,70.3310) (1.450,70.8616) (1.500,71.3945) (1.550,71.9296) (1.600,72.4668) (1.650,73.0061) (1.700,73.5474) (1.750,74.0908) (1.800,74.6361) (1.850,75.1834) (1.900,75.7325) (1.950,76.2834) (2.000,76.8362) (2.050,77.3906) (2.100,77.9468) (2.150,78.5047) (2.200,79.0642) (2.250,79.6252) (2.300,80.1878) (2.350,80.7519) (2.400,81.3175) (2.450,81.8844) (2.500,82.4528) (2.550,83.0225) (2.600,83.5936) (2.650,84.1659) (2.700,84.7394) (2.750,85.3142) (2.800,85.8902) (2.850,86.4673) (2.900,87.0455) (2.950,87.6248) (3.000,88.2051) (3.050,88.7865) (3.100,89.3688) (3.150,89.9522) (3.200,90.5364) (3.250,91.1216) (3.300,91.7076) (3.350,92.2946) (3.400,92.8823) (3.450,93.4708) (3.500,94.0602) (3.550,94.6503) (3.600,95.2411) (3.650,95.8326) (3.700,96.4249) (3.750,97.0178) (3.800,97.6113) (3.850,98.2055) (3.900,98.8003) (3.950,99.3957) (4.000,99.9917) (4.050,100.5882) (4.100,101.1853) (4.150,101.7829) (4.200,102.3810) (4.250,102.9796) (4.300,103.5786) (4.350,104.1781) (4.400,104.7781) (4.450,105.3785) (4.500,105.9793) (4.550,106.5805) (4.600,107.1821) (4.650,107.7841) (4.700,108.3865) (4.750,108.9892) (4.800,109.5923) (4.850,110.1956) (4.900,110.7993) (4.950,111.4034) (5.000,112.0077) (5.050,112.6123) (5.100,113.2172) (5.150,113.8224) (5.200,114.4278) (5.250,115.0335) (5.300,115.6394) (5.350,116.2456) (5.400,116.8520) (5.450,117.4586) (5.500,118.0654) (5.550,118.6725) (5.600,119.2797) (5.650,119.8872) (5.700,120.4948) (5.750,121.1026) (5.800,121.7106) (5.850,122.3188) (5.900,122.9271) (5.950,123.5356) (6.000,124.1442) (6.050,124.7530) (6.100,125.3619) (6.150,125.9710) (6.200,126.5802) (6.250,127.1895) (6.300,127.7990) (6.350,128.4086) (6.400,129.0183) (6.450,129.6281) (6.500,130.2380) (6.550,130.8481) (6.600,131.4582) (6.650,132.0684) (6.700,132.6788) (6.750,133.2892) (6.800,133.8997) (6.850,134.5103) (6.900,135.1210) (6.950,135.7317) (7.000,136.3426)};
\end{scope}
\draw[rdeep,densely dashed] (0,62)--(7,62);
\node[anchor=west,text=rdeep,font=\sffamily\bfseries\footnotesize] at (0,105) {Height of the fourth-full input};
\node[text=rdeep,anchor=east] at (7,105) {$\log_2 A$};
\node[text=rdeep] at (3.5,43) {Logarithmic ratio $\log_2(A/C)$};
\node[text=rdeep] at (3.45,57) {Direct test below $2^{62}$};
\node[text=rdeep,font=\sffamily\scriptsize] at (2.61,72.0) {Joint search};
\node[text=citeblue,anchor=west] at (.25,97.0) {First bound};
\node[text=rrel,anchor=west] at (3.93,96.5) {Second bound};
\end{tikzpicture}
\caption{The two limits in Lemma~\ref{r6:join} after dropping
the coefficient charge. Gold marks their intersection above the
lower box. The search uses integer enclosures on every cell.}\label{r6:plot}
\end{figure}

\subsection{A neighbour application}\label{eight:adj}
If $X>1$ is fourth-full, take $A=X$ and $C=1$ in Theorem~\ref{r6:eight}.
The two inputs are coprime, and $\mu(1)=+\infty$ meets the order-eight condition.
Consequently $X-1$ and $X+1$ each have a simple prime under the same assumptions.
For $X<2^{88}$ the separate finite lemma in \cite{gapstudy} is sufficient.
Its two exceptional first coordinates are $2^3$ and $23^3$, neither fourth-full.
This finite argument requires no height comparison. For an
alternative global deduction, \cite[Proposition~7.3]{gapstudy}
uses only the fourth-full gap, the relative comparison and a
separate enumeration below $2^{68}$. Neither deduction feeds
back into the proof of the exclusion at eight.

\section{Exhausting the reflected sum at seven}
\label{gpu16:sec}
Lowering the threshold from eight to seven enlarges the set of candidates. We now restore the notation of the introduction. The coprime inputs $A,C$ are fourth-full and seventh-full, respectively, and $J$ is powerful. As in Appendix~\ref{auxv}, put $A=Wx^4$ and $C=wy^7$. The squarefree bases $x$ and $y$ collect the primes of exact orders four and seven respectively, except that $7^7\Vert C$ contributes to $w$. Thus $(W,x)=(w,y)=1$. Lemma~\ref{seven:floor} gives the initial orientation, parity and height for the projected search.

Assume the hypotheses of Corollary~\ref{cn15:list}, the additional
profiles of Proposition~\ref{sv16:project} and the finite checks
in this section. Put $a=h=\log_2 A$, $c=\log_2 C$,
$A>C$, $u=a-c$ and $J=A+sC$ with $s=\pm1$. Once the domain is fixed, the unsigned projection
does not require mixed reflection. This distinction matters for
the sum. In Lemma~\ref{seven:floor} the signed comparison
$\mathsf S$ excludes a sum with $C>A$ and both inputs odd,
as well as sums with $A>C$ and $v_2(A)=4$ or $v_2(A)\ge6$. For the difference, both
the orientation and the unsigned projection avoid $\mathsf S$. Lemma~\ref{aux7} and
Proposition~\ref{sv16:project} then compare the same inputs
in several frames. The flag and mark checks at the start
of Appendix~\ref{auxv} apply to each of these profiles.
For the signed column only, Corollary~\ref{sg15:apply}
subtracts $12D_+/(R\log2)$ on the reciprocal dihedral
fibre, evaluated afresh for its chosen cuts. The projected
lists, endpoint coverage and final integer tests are separate
premises. None follows from the spectral inequality alone.

\begin{thm}\label{gpu16:main}
Under the comparisons, list coverage and numerical tests
specified in Section~\ref{sec:input} for $(4,7)$, the remaining
unsigned cases at $(2,4,7)$ satisfy
\[
\begin{array}{c|cc|r}
 J& a&c&c\text{ if }3\mid C\\\hline
 A-C &[96.550,127.5)&[93,118.427)&<116.835\\
 A+C &[94.137,127.5)&[93,118.428)&<116.835
\end{array}
\]
With the averaged rule $\mathsf S$ there is no primitive sum at this
signature. The displayed difference row uses only the unsigned estimates.
\end{thm}

\begin{proof}
\smallskip\noindent\emph{The upper end.}
Use the argument and notation of Theorem~\ref{cn15:main} in
four intervals of width $1/8$ for each ordinary sign, starting
at $127.5$, and two intervals of width $1/4$ for the reflected
sum, starting at $118.5$. All lower endpoints for $c$ exceed
$116$ in the first two cases and $100$ in the last. In those
ranges the projected inequalities force $W=w=1$. When $3\mid C$ this implies
$3^7\Vert C$, so apply Lemma~\ref{sv15:local} to the reciprocal
profile with slope $.232274$ and constant $21.12578$ or
$15.82841$, subtracting $1.85118$ from that constant.
This tighter charge is used only after obtaining the lower
cut for $c$.

The columns in \path{new16/upper/cuts.txt} have the meaning of
Theorem~\ref{cn15:main}. The maximum allowed extra cost on $A$
is $.158346<.189$. Hence $3\nmid A$ by
Proposition~\ref{sv14:odd}. Test squarefree $x,y$ with
$A=x^4$, $C=y^7$, $(x,6)=(y,14)=1$, $y\equiv-s\bmod 4$.
If $-sy\equiv1\bmod 3$, require $x^4\equiv-sy\bmod9$.
Use $b=(x^2-1)/2$ and test the odd part of
$J/4=b(b+1)+(1+sy^7)/4$. The host tests $J$ itself for every
returned pair. A separate host sieve and a M\"obius count of
the $x$ bases reproduce the forty input domains. The controls
give $32$ planted hits for each sign.
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{c|rr|rr}
J&\text{before mod }9&\text{after mod }9&\text{returned}&\text{powerful}\\\hline
 A-C&153267244556&102407121572&27692&0\\
 A+C&155029506983&103407380811&28820&0\\
 A+C\text{ with }S&28321703326&19785593633&5552&0
\end{array}
\]}
Thus $a<127.5$ in the ordinary cases and $a<118.5$ in the
reflected sum. To bound $c$, take the smaller of the
reciprocal upper functions from Theorem~\ref{cn15:main} and
Proposition~\ref{sv15:project}. Split as in
Corollary~\ref{cn15:list} at $j/65536$. For $3\mid C$ use
just the latter profile with the extra charge above the stated
thresholds. The conclusions also hold trivially below them.
\[
\begin{array}{c|rr|rr}
 J&j&j_3&c<&c_3<\\\hline
 A-C&594648&698968&118.427&116.835\\
 A+C&594579&698944&118.428&116.835\\
 A+C\text{ with }S&776191&876562&106.657&105.125
\end{array}
\]

\smallskip\noindent\emph{Exhausting fourth-full partners.}
Start with the initial list of Corollary~\ref{cn15:list}. The new
projection is not needed for the finite searches. Factor
$A=Wx^4$ as in Theorem~\ref{bt15:cut}. We retain exactly the
two direct inequalities of that proof, with $H_\epsilon$ and
$\Psi_\epsilon$ for the actual sign as in Section~\ref{sv15:sec}.
Their right sides decrease with $u$. Apply the same additive
charge $P(W)$, lower prime logarithms, and directed rounding
in millionths as in Theorem~\ref{bt15:cut}. For type 1 use
only $W=1$. Require $W+sC\equiv0\bmod 4$.

For $81\le c<85$ take $i=\lfloor8a\rfloor$, $v=\lfloor8c\rfloor$.
Use $i/8$ on the left and $(i-v-1)/8$ for $u$ on the right.
Test $i\ge680$. The direct tests fail at $840$ even with
zero cost on $W$, as checked for every $C$. Thus $W<2^{105}$.
In the Gaussian comparison use the same upper bound for
$\log_2(C/w)$ as in Theorem~\ref{bt15:cut}.
Here we also require $(W,C)=1$.

For $85\le c<93$ retain the two reverse tests of
Proposition~\ref{sv15:project}, with $v/8$ as a lower bound on $c$.
Find the least nonnegative grid index $k$ for which both may
hold at $u=(k+1)/128$, keeping the prime costs on $C$.
Set $j=\lfloor k/16\rfloor$, so $8u\ge j$ and $i\ge v+j$.
Use $\max(0,i-v-1)/8$ for the direct tests. For the upper
bound on $\log_2(C/w)$ use $(v+1)/8-8\lfloor(\log_2 w)/8\rfloor$.
This permits a common interval computation for all $C$ with
the same indices, residue and flag. At $i=928$ the tests fail
even with $W=1$, so $W<2^{116}$. Repeat this procedure for
$93\le c<100$ in the reflected sum, changing the reciprocal
constant to $15.82841$. In this last range $j\ge24$ for
every input. This is a checked lower bound used to shorten
the prime list.

In all ranges enumerate the complete powers of $W$ in increasing
prime order under the allowance from the first direct test.
Each prime costs at least $.31565\log_2p$. If $P_0$ is the
upper allowance in millionths, take all odd primes below
$2^{1+\lfloor P_0/315650\rfloor}$, at most $2^{18}$.
For $p\ge5$ and $e\ge10$ use $.12985e\log_2p$ as an increasing
lower bound. At three continue to the size limit on $W$.
For each row use bisection to find the first failing index $B$
above the initial index $L$, skipping a failure at $L$.
At either endpoint $t=L,B$ the least $x$ with $W^8x^{32}\ge2^t$
equals
\[
 1+\left\lfloor\sqrt[32]{\left\lfloor(2^t-1)/W^8\right\rfloor}\right\rfloor .
\]
Test all odd $x$ in the resulting half-open interval.
We permit extra bases, including nonsquarefree ones, and
skip $A\le C$ before testing powerfulness.

\smallskip\noindent\emph{The final reflected range.}
There remain $3063$ inputs with $100\le c<106.657$ after
the specialized cut at three. All have $C=y^7$, $W=w=1$.
For $i=\lfloor128c\rfloor$ take $k=\lfloor128u\rfloor$.
The same reciprocal tests at $(k+1)/128$ bound $k$ below.
At $k/128$ use the two direct tests and also profile II of
Proposition~\ref{sv14:odd}. In the last test retain $.189$
when $3\mid x$. Use $(i+k)/128$ as the lower bound for $a$.
If $k_0$ is the first possible index and $k_1$ the first
failing direct index, then
\[
 2^{i+k_0}\le x^{512}<2^{i+1+k_1},\qquad x^{512}<2^{15168}.
\]
The second bound is $a<118.5$. Use integer roots as before.
For each odd residue modulo $450$ discard multiples of $9$ or
$25$, common divisors at three or five, and exact first orders
of $J$ at either prime. The surviving progressions have step
$450$. The files \path{new16/pure/tailrows.py} and \path{new16/pure/pure.py}
implement this final test.

\smallskip\noindent\emph{The exact test and the counts.}
Each packed row has a $128$-bit $C$, a $128$-bit $W$, and
two $32$-bit endpoints. The block map assigns
$\lceil n/256\rceil$ consecutive blocks to $n$ positions,
discarding the padded threads. The full $J$ fits in $106$,
$117$ and $119$ bits respectively for the first range,
the two middle ranges and the last range. In each run there
are $48$ planted squares per sign, recovered with their
neighbouring controls checked by the host.

Remove the factor at two, already known to have order at
least two, and strip odd primes through $127$, rejecting
exact first orders. For a powerful remainder $N=b^2d^3$
one has $\min(b,d)^5\le N$. For a strict bound $N<2^t$
list all positive $r$ coprime to the stripped primes with
$r^5<2^t$, including one. If $d$ is smaller, $N$ has the same
quadratic characters as $d$. If $b$ is smaller it has the
same cubic characters as $b^2$. Use $24$ quadratic and $14$
cubic characters at stripped primes. A device match also
requires $r\mid N$. On the host test $r^3\mid N$ with
square quotient or $r^2\mid N$ with cube quotient respectively,
and check $\gcd(A,C)$ on every powerful output.
This gives the following counts. The position column counts
the assigned progressions before the test $A>C$.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|c|rr|rr}
c&J&\text{rows}&\text{positions}&\text{powerful}&\text{primitive}\\\hline
{}[81,85)&A-C&3189103&11640425588&357&0\\
{}[81,85)&A+C&5174895&12280523731&311&0\\
{}[85,93)&A-C&453813&96767376058&875&0\\
{}[85,93)&A+C&15374589&110739292025&1684&0\\
{}[93,100)&A+C,\ S&2816&158782156180&57&0\\
{}[100,106.657)&A+C,\ S&367648&149538645817&9&0
\end{array}
\]}
The domain hashes agree with separate generation on the
second machine. An independent reconstruction from the squarefree seventh-power bases in the final range matches all seven progression digests and the total count. The scripts and transcripts are in
\texttt{new16}. The last two rows exhaust the reflected
sum once the two earlier sum rows and the upper bound
on $c$ are included.

For the remaining difference the reciprocal Gaussian
inequality from Section~\ref{sv16:sec} gives
$u>.054953\cdot93-1.560274$. For the ordinary sum
the reciprocal upper bound on $c$ at $u=74569/65536$
is below $93$. Monotonicity gives the asserted lower
bounds on $a$.
\end{proof}

\begin{cor}\label{gpu16:list}
Restrict to odd $A>C$ with $a\ge85$. Within this domain,
intersecting Proposition~\ref{sv16:project} with the unsigned
endpoint cuts of Theorem~\ref{gpu16:main} gives
\[
\begin{array}{c|r|rr|rr}
J&\text{total}&W=1\text{ required}&\text{other}&\# w&3\mid C\\\hline
A-C&43796&23183&20613&67&14171\\
A+C&44094&23079&21015&92&14190
\end{array}
\]
The union has $63323$ distinct $C$ and $92$ distinct $w$.
The intersection has $24567$ values of $C$.
\end{cor}
\begin{proof}
At an upper bound $c<t/1000$ compare the integer $C^{1000}$
with $2^t$, using the specialized cutoff when $3\mid C$.
Remove all $C<2^{93}$. Keep the flags of
Proposition~\ref{sv16:project} on each remaining side.
The file \path{new16/upper/final.py} preserves an intermediate
list of the last $3063$ reflected inputs for the test above.
The distributed endpoint table sets that column to zero
after the final check. No entry certifies a solution.
\end{proof}

\section{A ternary descent for the difference at seven}
\label{sv17:sec}

Assume the hypotheses of Corollary~\ref{gpu16:list} with the
same comparisons and local rules for the profiles below. Here we apply the averaged rule $\mathsf S$ of Theorem~\ref{sg15:rule} to measure the gain from refining the ternary calculation. The final test for the difference in Section~\ref{lp17:sec} starts from the larger list.
Write $J=A-C>0$, $A=Wx^4$, $C=wy^7$, with the conventions of
Section~\ref{gpu16:sec}, and put $a=\log_2 A$, $c=\log_2 C$,
$u=a-c$.

\subsection{Real lines and the exact archimedean factor}

A real line in (\ref{dh:fibre}) requires $|U|=1$, hence the
parameter lies in $[0,1]$. The direct parameter is $X=A/C>1$.
For $B=(\sqrt X+\sqrt{X-1})^2$ the two reciprocal parameters
of Appendix~\ref{auxd} are $-B,-1/B$. Thus neither
dihedral comparison receives a subtraction from
Corollary~\ref{sg15:apply}. In the inverse Gaussian comparison
the eight lines are already real by Theorem~\ref{r6l:frame}.
For the direct Gaussian equation $T^2-4T/X+4/X=0$ one has
$|T|=2/\sqrt X<1$ by $u>3$ in the proof of
Theorem~\ref{gpu16:main}. Thus $|U|\ne1$ and none of
$[1-U:\iota(1+U)]$ is real. The sign count gives no further
improvement on these four comparisons.

For $t\ge0$ define $G_{\rm cub}(1+t)=2\cosh(\operatorname{arsinh}(\sqrt t)/3)$, the largest real solution of $X^3-3X=2\sqrt{1+t}$.
In each reciprocal dihedral estimate use
\[
 \mathcal L_*(u)=6\log_2
 \frac{G_{\rm cub}(1+B)G_{\rm cub}(1+1/B)}{4.5366}.
\]
The numerator retains the factors belonging to $B$ and $1/B$ separately. We check monotonicity on the two factors.
The derivative of its logarithm with respect to $\log t$ is
\[
 \tfrac16\sqrt{t/(1+t)}
 \tanh\!\left(\operatorname{arsinh}(\sqrt t)/3\right).
\]
It increases with $t$, so the product increases with $B\ge1$.

\subsection{Removing ramification from a local row}

At three the field containing every conjugate may have more
ramification than a single measured row needs. Descending the row
first improves the valuation of its derivative.
\begin{lem}\label{sv17:descent}
On the measured reciprocal fibre at $3^7\Vert C$, every
integral target coordinate lies in an unramified extension of
$\mathbb Q_3$. At the six long targets, with depth three,
the first coefficient has valuation at least three.
\end{lem}
\begin{proof}
The measured parameter $Y$ lies in $\mathbb Q_3$ with
$\nu Y=7$ by Appendix~\ref{auxd}. Take
$z^2=1-Y$, $d^2=-Y$, $U^3=z+d$. Choose a finite unramified
extension $K$ containing $z$ and a square root of $Y/3^7$.
Write $\rho=\zeta-\zeta^2$, so $\rho^2=-3$ and
$d=\pm3^3\rho\sqrt{Y/3^7}$. The nontrivial automorphism
$\sigma$ of $K(\rho)/K$ negates $d$ and inverts $\zeta$.

Choose the sign $\delta$ congruent to $z$ modulo three.
Since $\nu(z-\delta)=7$, the lifting argument in
Proposition~\ref{dh:prop} gives a root $V$ in $K(\rho)$
of $V^3=z+d$ with $\nu(V-\delta)=5/2$.
It is the unique such root because distinct cube roots differ
at depth $1/2$. Now $(z+d)(z-d)=1$. Both $\sigma V$ and
$V^{-1}$ have that depth at $\delta$ and cube $z-d$,
so they coincide. Every $U=\zeta^j V$ therefore satisfies
$\sigma U=U^{-1}$. In particular
\[
 \sigma(1-U,\zeta-\zeta^2U)
   =-U^{-1}(1-U,\zeta-\zeta^2U).
\]
The projective line descends to $K$, as do its coordinates
in each rational target chart. The long contact from
Proposition~\ref{dh:prop} is $(7-1)/2=3$.
Write that coordinate as $3^3v$ with $v$ an unramified unit.
Both $3\mathcal L(3)$ and $\mathcal L(v)$ are integral,
so the logarithmic product rule gives the assertion.
\end{proof}

Use the following reciprocal profiles with $r=s-1$,
constant $M$ and ternary gain $E_7$ as in Section~\ref{sv16:sec}.
The last three columns are in millionths.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrr|rr|rrr}
 & L&\alpha& b&w_0&w_1&r&M&E_7\\\hline
 1&4.646&1.33334&3.99999&.41436&.30841&233022&21200145&1919554\\
 2&4.476&1.31142&3.93424&.42173&.31422&235620&21555731&2034826\\
 3&4.42424&1.29384&3.88151&.42580&.31603&236908&21745883&2082349\\
 4&4.71&1.33334&3.99999&.41296&.30632&232358&21128082&1886525
\end{array}
\]}
The pairs of multipliers at $3^7$ are, in order,
$(.30574,.32854)$, $(.31120,.33440)$,
$(.31419,.33766)$ and $(.30500,.32762)$.
Retain Lemma~\ref{sv15:local} at all other orders.
At seven use its short calculation with $H=2$, $D=1$
and the indicated first multiplier. On the long branches
use only the isolated gain, with $H=3$ and the relative
derivative bound $1-10^{-6}$ by Lemma~\ref{sv17:descent}.
Thus the first profile increases the previous $1.877719$
to $1.919554$ bits at the same cuts. The third profile
gives a larger ternary gain with a different slope and constant.

\subsection{Additional direct and Gaussian inequalities}

Use the following direct rows in Proposition~\ref{hh10:forward},
with $b=2$ and the last two columns in millionths.
\[
\begin{array}{rrrrr|rr}
 L&\alpha&w_0&w_1&k&r&V\\\hline
 5.01857&1.16219&.36910&.28046&.13624&34968&1948699\\
 5.01067&1.14645&.37051&.28153&.13727&35874&2046537\\
 5.00693&1.13967&.37113&.28200&.13774&36232&2089991
\end{array}
\]
Since $1<\alpha<L/4<1/(4k)<2$, $4k>1/2$ and $L/3<2$,
the dyadic patterns $111,211,21$ and ternary patterns $11,21$
are unchanged. The scalar integral now includes the overlap
at ratio five with coefficient $\log5$. At five keep the
isolated lower bounds, which remain valid on a preceding
kernel. For the short target at $3^4$ take absolute weight
$1/(2L)$ so that $3x\le1/2$ on the paired interval.
The improvement $\Delta$ in Proposition~\ref{hh10:forward}
then has the lower bound
\[
 \frac{\tfrac12\log(L/(3\alpha))+\tfrac12\log(3/2)-S_0}{2LR}.
\]
Use the order-five calculation at three
of Section~\ref{sv16:sec}, and the old order-six and higher
bounds of Proposition~\ref{hh10:forward} evaluated at the new
cuts. For $p\ge5$ use the three pairs of excess weights in
Section~\ref{sv16:sec}. The costs in millionths are
{\small
\[
\begin{array}{c|rrrr|rrr}
 &3^4&3^5&3^6&3^{\ge7}&e=5&e\ge6&p\mid e\\\hline
 1&147772&1311226&1325624&1885004&61989&89286&152886\\
 2&180170&1360695&1385476&1944324&62553&90224&154854\\
 3&194362&1381998&1411810&1970305&62782&90615&155692
\end{array}
\]}
The last three entries are rates per $e\log_2p$, with the
last superseding the preceding two when applicable.

Finally add two inverse Gaussian tests of
Section~\ref{sv16:sec} with the fixed pairs shown here for
all orders. The last two entries are in millionths.
\[
\begin{array}{rrrrr|rr}
 L&\alpha&b&w_0&w_1&r(7)&D\\\hline
 3.13149&1.09766&3&.53477&.44970&54707&-2465038\\
 3.09080&1.08839&2.99037&.53810&.45249&55292&-2402304
\end{array}
\]
These cuts preserve the paired intervals of that section.
The script \path{new17/seven/bounds.py} verifies
all constants by rational enclosures.

\subsection{Projection before the finite searches}

The saving at three changes the feasible interval for the larger
input. Its effect on the computation can be seen by projecting this
interval onto the possible values of $C$.
\begin{prop}\label{sv17:projection}
Under the stated hypotheses the difference satisfies
\[
 96.552789<a<127.5,\qquad 93\le c<118.426 .
\]
When $3\mid C$ one has $a>97.312$ and $c<115.427$.
If $w>1$ then $c<114.287$, and if $W>1$ then $c<110.219$.
The following counts refer to the projection alone.
\[
\begin{array}{c|r|rr|rr}
 &\#C& W=1\text{ required}&\text{other}&\# w&3\mid C\\\hline
 A-C&43465&23005&20460&67&13861\\
 A+C\text{ before }S&44094&23079&21015&92&14190\\
 A+C\text{ with }S&0&0&0&0&0
\end{array}
\]
There are $18\,770$ difference inputs with $w=1$ and
$C\equiv1\bmod4$, necessary for $W=w=1$.
\end{prop}
\begin{proof}
Use $N=16384$ and lower indices $i,v$ for $Nc,N\log_2 w$.
Start with the rows of Corollary~\ref{gpu16:list}.
Retain the old reciprocal inequalities and add those above,
all with $\mathcal L_*$ for the dihedral terms.
The Gaussian inequalities supply a lower bound for
$j=\lfloor Nu\rfloor$. In particular
$u>.054707\cdot93+2.465038-4=3.552789$.
For $3\mid C$ the second dihedral profile requires
$\mathcal L_*(u)>2.391755$, including the smallest charge
over the encountered orders. At $70648/N>4.312$ the upper
enclosure is $2.391579$. This proves the lower bounds for $a$.

Use bisection with the right sides at $(j+1)/N$ to discard
initial indices. At a failing upper endpoint monotonicity
discards the entire preceding interval. Apply the old and
new direct tests at $j/N$ and use $(i+j)/N$ on the left
for $a$. For $W>1$ keep the joint costs of
Section~\ref{sv16:sec}. In the additional three direct tests
use another common representative as in that section.
A single prime up to thirteen is tested at orders five and
six subject to the residue and coprimality conditions.
At five order six covers all orders above five. At larger
primes use the lower representatives seventeen and nineteen
for residues one and three of the prime, respectively.
For several primes retain five times the ordinary fifth rate
times $\log_2 15$. The displayed ternary table suffices for
this lower bound also at three. A failure at $W>1$ still
allows $W=1$ only when $C\equiv1\bmod4$.

The file \path{new17/seven/project.py} uses the rounding directions
of Proposition~\ref{sv15:project}, with $96$ fractional bits
for radicals. In $1+B=2X+2\sqrt{X(X-1)}$ use an upper bound
for the first factor and a lower bound for $B$ in the
second factor of $\mathcal L_*$. The integer cubic solver
checks its upper output in the increasing branch.
Rates and gains round down and right sides up in millionths.
The calculation drops $242$ rows of type one and $89$ of
type two and restricts another $64$ to type one. Of the
$331$ removed inputs, $310$ are divisible by three.
The file \path{new17/seven/audit.py} compares the maxima of the four
specified sets by integer thousandth powers and replays
every changed flag with separate real arithmetic.
The two sum columns are inherited unchanged. The union
before applying $\mathsf S$ contains $63\,081$ inputs, with
$24\,478$ in both lists.
\end{proof}

\section{The remaining difference at seven}
\label{lp17:sec}

We return to the original projected list of Appendix~\ref{auxv}. The calculation does not
rely on the new descent or on the refinement of
Proposition~\ref{sv17:projection}. Using the larger list
separates the finite verification from the improvements at three.
We assume the rational comparisons, local rules and finite steps
used for the difference in Theorem~\ref{gpu16:main}, retaining
Propositions~\ref{sv14:odd} and~\ref{sv14:refined}.

\begin{lem}\label{lp17:cover}
For a primitive difference $J=A-C$ of signature $(2,4,7)$,
write $A=Wx^4$, $C=wy^7$ with the conventions of
Theorem~\ref{bt15:cut} and Proposition~\ref{sv14:project}.
The following finite sets of progressions in $x$ suffice.
A group in a row fixes $\lfloor\log_2 C\rfloor$. The last column
counts terms before the additional prime tests on the device.
{\small
\[
\begin{array}{l|r|r|r|r}
 &\text{groups}&\text{step}&\text{progressions}&\text{terms}\\\hline
 W>1                 &18&18 &1140206&46981398312\\
 W=1,\ w>1           &22&450&1547136&270537328701\\
 W=w=1               &26&450&2216528&2980192233663\\\hline
 \text{total}        &66&   &4903870&3297710960676
\end{array}
\]}
\end{lem}

\begin{proof}
Let $a=\log_2 A$, $c=\log_2 C$, $u=a-c$, $v=\log_2 w$.
The unsigned difference row of Theorem~\ref{gpu16:main} gives $a<127.5$, $93\le c<118.427$
and $c<116.835$ for $3\mid C$. We have $0<u<30$ by
Proposition~\ref{sv14:project}. The initial list of
Corollary~\ref{cn15:list} has $44132$ nonzero difference
entries satisfying the new cuts on $C$. This count precedes
the restriction on $W$. In the partner test, type one requires
$W=1$ by Corollary~\ref{cn15:list}.

\smallskip\noindent\emph{Lower endpoint.}
Put $i=\lfloor128c\rfloor$ and $l=\lfloor128v\rfloor$.
Apply both reciprocal tests of Proposition~\ref{sv15:project}
for the difference with the costs of Lemma~\ref{sv15:local}
and the Gaussian excess there. For $3\mid C$, $3\nmid w$,
include the charge at order seven. At grid index $k$ use
$i/128$ on the left and $(k+1)/128$ for $u$ on the right.
The first Gaussian row in Section~\ref{sv16:sec}
gives $u>.054953c-1.560274$. Take $j$ to be the least
nonnegative index passing both tests, increased if necessary
to at least
$\lfloor .054953i-128\cdot1.560274\rfloor$.
Then $j\le\lfloor128u\rfloor$. A value $j\ge3840$ is impossible.

\smallskip\noindent\emph{Upper endpoint.}
Use $t=2^{-k/128}$ and the functions for the difference of
Section~\ref{sv15:sec}. With $P(W)$ as in
Theorem~\ref{bt15:cut}, the direct tests are
\begin{align*}
 .036509(i+k)/128+P(W)&<2.12610+6\log_2 H_0(t),\\
 \frac{.177150i+.423590l}{7\cdot128}
   +.08582k/128+.04114\log_2 W&<3.199+\Psi(t).
\end{align*}
Here $.177150=7(.08582)-.423590$. We use $(i+k)/128$
as a lower bound for $a$ at the true index.
For $W=1$ impose in addition profile I of
Proposition~\ref{sv14:odd}, with $z=\mathbf1_{3\mid x}$,
\[
 .0363439(i+k)/128+.189z<2.104259+6\log_2 H_0(t).
\]
The gain at three uses the exact fourth order. For $W>1$
use the additional bounds $c<110.25$, $a<117.15$ from
Proposition~\ref{sv14:refined}. Enforce the first through
$i/128$ and the second through $(i+k)/128$.

Use lower logarithms $\lfloor1024\log_2 p\rfloor/1024$
in the extra charges, rounding each charge down in millionths.
For the direct tests put the linear cost in $k$ on the right,
round that side up and round the remaining costs down, as in
Proposition~\ref{sv15:project}. To reuse the first table for
profile I add $\lceil36509k/128\rceil-21841$ in millionths,
and round the new slope term down. The rounded margins
decrease with $k$. Even at $j$ the allowance on $P(W)$
is at most $2.685923$. Enumerate the larger list under $3.5$ bits,
using $W<2^{118}$ and primes below $4096$, since a single
prime costs at least $.31565\log_2 p$. This gives $729$ products
including one. Keep $W\equiv C\bmod4$, $(W,C)=1$ and impose
$W=1$ for type one.

Let $b$ be the first failing index at or above $j$, taking
$3840$ if no such index occurs. Discard a failure at $j$.
Since $128a=128c+128u<i+1+b$, we may use the following
function and interval.
\[
 F(n,W)=\min\{x\ge1:(Wx^4)^{128}\ge 2^n\}.
\]
\[
 F(i+j,W)\le x<\min(F(i+1+b,W),F(16320,W)).
\]
To compute $F$ take seven successive integer square roots of
$2^n-1$, divide by $W$ rounding down, take two more integer
square roots and add one. The upper endpoints can be found
separately for $3\mid x$ and $3\nmid x$.

Restrict to odd $x$. At $p=3$, and also at $p=5$ when $W=1$,
forbid $p^2\mid x$, $p\mid\gcd(x,WC)$, or $p\Vert Wx^4-C$.
These conditions are necessary by squarefreeness, coprimality
and powerfulness. The steps are $2\cdot9$ and $2\cdot9\cdot25$.
There are $221853$ intervals before splitting. The two programs
\path{new17/lower/domain.py} and \path{new17/seven/partner_audit.py} use different
constructions of $W$ and the interval endpoints with the same
scalar comparison routines. They agree on all progression
counts and on all $66$ input digests.
\end{proof}

\begin{lem}\label{lp17:rough}
Let $0<J<2^{128}$ and $4\mid J$. Strip all powers of two and
all prime factors through $127$, rejecting any odd prime of
order one. If $J$ is powerful, the remainder $D$ has one of
the forms
\[
 D=b^3z^2\qquad\text{or}\qquad D=b^2z^3,\qquad
 b^5<2^{128},\quad (b,\prod_{p\le127}p)=1.
\]
Conversely, either form suffices after this stripping test.
\end{lem}
\begin{proof}
Every exponent at least two is a nonnegative combination of
two and three. Write $D=s^2t^3$ and choose $b=\min(s,t)$.
The converse follows prime by prime, including the stripped
orders. The list of permitted $b$ includes one and has
$5789596$ entries with maximum $50859007$.

For the square test, take the $24$ largest primes at most
$127$. For every such $p$ the quadratic character of $D$
equals that of $b$ in the first case. For the cube test take
the $14$ largest primes $p\le127$ congruent to one modulo
three. In the second case $D^{(p-1)/3}$ agrees with
$(b^2)^{(p-1)/3}$ modulo $p$. The entries are units, so
indexing the lists by these two vectors loses no witness.
In either list it suffices on the device to test $b\mid D$,
returning every match for the stronger divisibility and
exact root tests in both lists on the host.
\end{proof}

\begin{thm}\label{lp17:diff}
Assume the hypotheses of Lemma~\ref{lp17:cover} and the
finite checks below. There is no primitive difference of
signature $(2,4,7)$. This assertion does not require $\mathsf S$.
\end{thm}
\begin{proof}
Only $A>C$ with both inputs odd and $4\mid J$ remains.
First use the step $18$ on every row with $W>1$, then step
$450$ for $W=1$, $w>1$. Form $Wx^4-C$ in two unsigned words.
For an odd prime $p$, multiplication by $p^{-1}\bmod 2^{128}$
gives a word pair at most $\lfloor(2^{128}-1)/p\rfloor$
exactly when $p$ divides the input, in which case this pair
is its quotient. This implements the stripping in
Lemma~\ref{lp17:rough}. Divisibility by a possible $b$
is tested by expanding $D$ in four base-$2^{32}$ digits and
reducing the positional weights modulo $b$ before summing.
The sum is below $2^{60}$. Every returned position is recomputed
with arbitrary precision, including a gcd test on every
powerful difference.

\smallskip\noindent\emph{The pure case.}
It remains to consider $J=x^4-y^7$ where $x,y$ are odd and
squarefree, $y\equiv1\bmod4$ and $7\nmid y$. The progressions
cover $18907$ distinct smaller inputs before the new analytic
projection. The search interval for $x$ is enlarged. A true
solution in this representation has $x$ squarefree and
$\gcd(x,y)=1$, but the preliminary sieve enforces these
restrictions only at the small primes. This distinction explains
the nonprimitive returns below. For each $C=y^7$ and prime $7\le p\le127$ construct
two masks of length $32$ indexed by $x\bmod p^2$. For
$X=x+450j$, $0\le j<32$, set the first bit at $j$ if
\[
 p^2\nmid X,\qquad p\nmid\gcd(X,C),\qquad
 p\nmid X^4-C\ \ \text{or}\ \ p^2\mid X^4-C ,
\]
where the last disjunction is a single condition. Set the
second bit if $p^2\mid X^4-C$. The sum of the $28$ moduli is
$138796$. Each table entry uses a square reduced modulo $p^2$
before the next squaring, so $127^4<2^{32}$ suffices.

Intersect the first masks and truncate at the progression end.
Split the result according to the union of the second masks.
Without a bit in the union, no prime from seven through $127$
divides the difference. Thus this queue needs to strip only
two, three and five. The complementary queue includes all
positions needing an additional division and uses the full test.
The two queues occupy opposite ends of one array of padded
positions. Their masks are disjoint and every live bit is
written once. A group has at most $1524$ different values of $C$.
The host checks $x_{\rm upper}+256\cdot450<2^{32}$,
$Wx^4<2^{128}$ and positivity. There are at most $2231679$
terms per progression. Each batch has at most $2^{27}$ terms
and $200000$ progressions in this run. Even with padding by
$255$ slots per progression the offsets fit in $32$ bits.
The first two runs use the same limits on offsets with at most
$2^{28}$ terms. All three require fewer than two million
matches per batch, checked before reading the results.

\smallskip\noindent\emph{Indexing the two queues.}
For a row with first term $x_0$, excluded endpoint $x_1$ and step $450$,
put $m=\lceil(x_1-x_0)/450\rceil$. Reserve $\lceil m/256\rceil$ blocks
and let $B$ be the first block of this row. Word $\omega$ of block $d$
and bit $j$ encode
\[
 s=32(8d+\omega)+j,\qquad
 x=x_0+450(s-256B),\qquad 0\le\omega<8,\quad 0\le j<32.
\]
Truncation keeps exactly $0\le s-256B<m$ before the local tests.
The inverse uses block $\lfloor s/256\rfloor$ to recover the row.
Thus padding cannot identify positions from different rows.

Let $N$ be the padded length of a batch and $n_0,n_1$ its two final
population counts. Each atomic increment reserves a disjoint
interval of ranks in its own queue. The respective addresses are
$r$ and $N-1-r$ for ranks starting at zero. Disjointness of the
two masks in each word gives $n_0+n_1\le N$, so the two address sets
are disjoint even if the increments occur in arbitrary order.
After synchronization the second kernel reads precisely the first
$n_0$ and last $n_1$ entries, recovering the stored slots $s$.
It does not depend on the order of insertion.

The two batch limits above give padded lengths at most
$185\,217\,728$ and $319\,435\,456$, respectively. In a pure
group the table has at most $1524\cdot138796<2^{32}$ entries.
For $b<2^{26}$ the sum of the four weighted limbs in the
divisibility test is at most
$(2^{32}-1)(1+3(2^{26}-1))<2^{60}$.
The independent checks in
\path{paper/series/v12/Reproduction/queues/check_invariants.py}
verify the local residue classes, character encodings, index
limits and archived totals. They do not replay the device search.

\smallskip\noindent\emph{Controls and counts.}
The direct kernel recovered $50$ planted powerful values
at each step size. The mask kernel recovered all $297$ planted
coprime controls and the direct host classification agreed
on all $21681$ control positions. A separate sequential CPU
translation of each generated device source checked $24003$
constructed powerful numbers and $12000$ first-order
rejections. It also compared the mask queues against direct
tests at $4034$ positions. These controls test the implementation.
Exhaustion depends on the actual device runs.

\[
\begin{array}{l|r|r|r}
 &\text{returned}&\text{powerful}&\text{primitive}\\\hline
 W>1&20480&15&0\\
 W=1,\ w>1&97293&47&0\\
 W=w=1&886955&20&0\\\hline
 \text{total}&1004728&82&0
\end{array}
\]
The counts omit controls. The two pure queues contain
$1\,205\,843\,706\,681$ and $66\,542\,591\,076$ positions respectively. The search files are
in \texttt{new17/lower}, with independent checks in
\texttt{new17/seven}. The last column rules out every
remaining difference.
\end{proof}

\paragraph{A check on coprimality}
A separate CPU search covers the nonprimitive part of the pure
packets. Let $p$ be the least prime dividing both $x$ and $y$.
The device masks force $p>127$. Writing $x=pz$ gives
\[
 x^4-y^7=p^4K,\qquad K=z^4-p^3(y/p)^7 .
\]
Since $y$ is squarefree, $p\mid K$ implies $p\mid z$ and
$p^3\Vert K$. Thus $K$ must itself be powerful, and this
condition is sufficient. The bounds give $K<2^{100}$.
Generate the intervals for each possible $p$ and remove
duplicates by the least-prime rule. Of $8542968128$ odd
positions before the local masks, $1662495164$ survive.
The CPU calculation gives $20$ powerful differences, with the
same counts by group as the pure device run. For each one we
observe $x=ap^2$, $y=bp$, $\gcd(x^4,y^7)=p^7$. In $17$ of them
$a=b=1$. The other triples $(p,a,b)$ are
$(2909,7,5)$, $(4987,7,3)$ and $(3389,65,17)$.
These shapes were checked after the search.

For example, in the pure group at $\lfloor\log_2 C\rfloor=110$,
take $x=746545865=5\cdot13\cdot3389^2$ and $y=57613=17\cdot3389$.
One obtains
\[
 x^4-y^7=2^2\cdot3^3\cdot103^2\cdot229^2\cdot3389^7.
\]
This is powerful. But $\gcd(x^4,y^7)=3389^7$ and the quotient
$x^4/3389^7$ has order one at $3389$. Thus even reducing the
pair to coprime integers loses the required fourth-full
condition. The separate computation in
\texttt{new17/nonprimitive} recovers this example by restricting
to common prime factors of the two bases.

\begin{cor}\label{lp17:both}
Assume the comparisons, local rules and finite checks in
Theorems~\ref{gpu16:main} and~\ref{lp17:diff}. With averaged
reflection $\mathsf S$ for the sum, the standard integral model admits
no primitive weak sum of signature $(2,4,7)$ in any placement.
\end{cor}
\begin{proof}
Theorem~\ref{gpu16:main} excludes the sum with $\mathsf S$, and
Theorem~\ref{lp17:diff} treats the difference. The former
theorem already incorporates the restrictions on the order
of the two larger thresholds. On the odd domain $A>C$,
$a\ge85$, the unsigned projection in
Corollary~\ref{gpu16:list} leaves $44094$ sum inputs, of which
$23079$ require a fourth power. These are necessary tests only.
Without the sum orientation, this list need not cover all sums.
\end{proof}

\section{A signed estimate when the smaller entry is measured}\label{r6a:sec}

Changing the active entry has an additional effect in a difference.
The auxiliary points on the circle become totally real after the
change of coordinates to the marked lines. This changes the sign of
the reflection integral, including in the real quadratic frame.

\begin{lem}[The real part of the comparison]\label{r6a:reflection}
Let $X<Y$ be coprime positive integers and put $y=X/Y$, so that the
output under consideration is $Y-X$. Use
\[
 T=U^n,\qquad y=-\frac{(T-1)^2}{4T},
 \qquad n\in\{5,6\},
\]
with the respective frames of Section~\ref{pent:sec} and Appendix~\ref{auxl}.
Write $D_+$ for the third sum in the formula for $2R\Phi$
following (\ref{prior17:spec}). Use the comparisons of those sections
with their signed archimedean forms. At $n=6$ assume first that all
marked lines are nonrational. Then, without changing the finite-place
calculation, one may use
\[
 \mathcal A_n=\log Y+n\log2,\qquad
 \Phi_- = \Phi-\frac{D_+}{R}
\]
in the upper bound on the sum over the $2n$ roots.
Here $\mathcal A_6$ denotes $\mathcal A$ of (\ref{dh:ash}).
The same substitution holds with an upper enclosure of $\Phi$
and a lower enclosure of $D_+/R$.
\end{lem}

\begin{proof}
The two roots of $T^2+(4y-2)T+1$ are nonreal complex conjugates
of product one. Every conjugate of every $U$ therefore has modulus
one. At any embedding the conjugate of the row line is obtained by
replacing its parameter $u$ by $1/\overline u$. In particular
the line itself is fixed by every complex conjugation of the
common Galois field. Also $|T|=1$ in the two real-place formulas.
For $n=6$, the reflection sign in \cite[(2.4), Theorem~3.3]{ASH9}
is consequently negative throughout the integration square.
Replacing $D_+$ by $-D_+$ gives the indicated correction.

For $n=5$ the lines lie outside $\mathbb P^1(\Q(\sqrt5))$
by the subfield argument in Proposition~\ref{f257:prop}.
Use the notation of \S\ref{pent:sec}. In
\cite[Definition~9.13 and Theorem~10.2]{ASH9}, the active subgroup
$H=\operatorname{Gal}(E/\Q(\sqrt5))$ is a union of components of
the graph with edges $g,cg$ for complex conjugations $c$, since
$c$ fixes the real quadratic field. On such an edge the two lines
$g^{-1}P$ and $(cg)^{-1}P$ coincide. Place all marked pieces of
each active component into a single class. Indeed they carry one
line, and the order profile is identical at every vertex, hence
on each side of the component. Unmarked pieces retain singleton
classes. The envelope equals the order profile and satisfies the
invariance in \cite[(10.3)]{ASH9}. Thus the same-index terms and
all local data stay fixed. Every reflected edge now has its two
endpoints in the same class wherever both orders are positive.
Its interaction has the negative sign by the rule preceding
\cite[(10.4)]{ASH9}. The pair count of
Appendix~\ref{auxg} therefore gives $-D_+$ in place of $D_+$.

For unstable data the argument of \S\ref{pent:sec} with a
dominant target uses $-RB/4\le R\Phi_-$, where $B$ here is
the profile integral $\int o(t)\,dt/t$. To see this inequality
directly, apply the stable comparison with the identity metrics,
constant coordinate line $[1:0]$ and opposite flag $[0:1]$ of
total mass $R/2$. Both lines have height zero and the coordinate
mark is totally real. Use exactly the merged classes above.
The scalar contact is zero for the profiles in
\S\ref{pent:sec}. Only the negatively shifted column is read.
Its integral contributes $-(R/2)B/2=-RB/4$ in the smaller frame.
This proves the required lower bound on $R\Phi_-$, so the
dominant-target argument also gives the signed estimate.
\end{proof}

\begin{lem}[Rational marks in the six-direction comparison]\label{r6a:rational}
For $n=6$ a rational mark in Lemma~\ref{r6a:reflection}
requires $y=3b^2$ and $1-y=a^2$ with $a,b\in\Q$, and implies
$X>Y^{5/6}$. Suppose $Y\ge2^{62}$, $X$ is five-full and
$R\le5/4$. At every prime dividing $X$ use the measured
weights of Proposition~\ref{dh:prop} with each normalized
weight at least $1/12$. Then the signed conclusion of
Lemma~\ref{r6a:reflection} holds even with rational marks,
using also \cite[Theorem~2.1 and (3.9)]{ASH9}.
\end{lem}

\begin{proof}
A rational mark gives $U\in\Q(\sqrt{-3})$ by inversion. Write
$U^3=a+b\sqrt{-3}$. Its norm is one, so $a^2+3b^2=1$ and
the formula for $y$ gives the two square conditions. In particular
$Y$ is a square. Write $U=u/v$ in lowest terms in the Eisenstein
integers, which are Euclidean for the squared modulus since
every point in the plane is within distance strictly less than
one of a lattice point. For instance, rounding the two real
coefficients in the basis $1,\zeta_3$ gives a difference of
squared norm at most $3/4$. Put $N=|u|^2=|v|^2$.
In $4y=-(u^6-v^6)^2/(u^6v^6)$ the numerator and denominator
are coprime. Taking norms of the denominator ideals in this
expression and in the reduced rational expression gives
$Y/\gcd(Y,4)=N^6$. For a nearest sixth root of unity $\omega$,
write $U=\omega e^{i\theta}$, $|\theta|\le\pi/6$. The nonzero
Eisenstein integer $u-\omega v$ has modulus at least one. Thus
\[
 |U^6-1|=2|\sin(3\theta)|
 \ge (12/\pi)|\theta|\ge (12/\pi)|U-\omega|
 \ge 12/(\pi\sqrt N).
\]
It follows that $X/Y=|U^6-1|^2/4>1/N\ge Y^{-1/6}$.

For this rational mark let $W$ be the sum of the flag masses.
At a prime of order $e$ in $X$ the contact is at least $e/2$,
except at three where it is at least $e/2-3/2$. This holds on
every branch. Therefore
\[
 W\ge\tfrac1{12}(\tfrac12\log X-\tfrac32\log3)
 >\tfrac1{12}(\tfrac5{12}\,62\log2-\tfrac32\log3)>5/4\ge R.
\]
The mark has mass $R$ and is disjoint from the flags, so it
cannot be overweight. In the stable case use
\cite[Theorem~2.1]{ASH9}. Otherwise the excess belongs to a
target $\alpha$ of mass $W_1>(R+W)/2\ge R$. By
\cite[(3.9) and (3.5)]{ASH9} the upper bound on the gain is at
most $R(h(P)+h(\alpha))$ plus the signed archimedean term.
Indeed the additional excess term is nonpositive. Both target
heights are positive, so the sum of the flag charges absorbs
$Rh(\alpha)$. This is exactly the required inequality.
\end{proof}

The total saving in bits from the reflection alone is
$2nD_+/(R\log 2)$. For the profiles in the table, specified
by the outer endpoint $L$ and the inner endpoints $a,b$, the
last column gives strict lower bounds. Each corresponding upper
bound is obtained by adding $10^{-5}$.
\begin{equation}\label{r6a:bonus}
\begin{array}{c|rrr|r}
 n& L&a&b&2nD_+/(R\log2)>\\\hline
 6&4.12&1.38&3.6&4.81542\\
 6&4.545&1.516&3.473&4.72312\\
 5&4&2&3&3.94162\\
 5&3.856&2.255&2.564&4.30758
\end{array}
\end{equation}
Use orders $1,2,1$ for six and $2,1,2$ for five.
For reciprocal intervals $[l,h]$ and $[r,t]$ of orders $i,j$,
sum $ij(f(h+t)-f(h+r)-f(l+t)+f(l+r))/4$ over all ordered
pairs, with $f(x)=x\log x$. This is $D_+$ by integration.
The numerical calculation evaluates these sums with
the rational enclosures of Theorem~\ref{dh:height} and checks
$R<5/4$ in the two six-direction rows.

\section{Simultaneous weighted readings for five against six}
\label{r6f:sec}

At orders five and seven the individual readings at two leave
a large range of possible heights for the larger five-full term.
We impose the first two layers at one frequency
before measuring at the neighbouring frequency. This
joint estimate uses both Witt inputs and changes the cost even
at a positive derivative valuation. We will also need a small
positive weight when both integers are odd.

Figure~\ref{fig:dyadicrestored} illustrates the earlier elimination for
$(2,5,6)$, with $A$ five-full and $C$ six-full. It compares two
charges for the local derivative at~$2$ with the other parameters fixed.
In that calculation $M=\max(J,A,C)$. The bounds in this section are
derived separately.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.0064cm,font=\scriptsize]
\begin{scope}[xshift=0cm]
\foreach \a in {100,300,500}{
 \draw[black!17] (0,\a)--(5,\a);
 \node[left] at (0,\a){\the\numexpr 900+\a\relax};
}
\draw (0,620)--(0,40)--(5.15,40);
\foreach \i/\e in {0/6,1/8,2/10,3/12,4/14,5/16}
 \node[below] at (\i,40){\e};
\node at (2.5,-65){Exact order $v_2(A)$};
\draw[thick,citeblue,mark=*,mark size=1.5pt] plot coordinates {(0,581) (1,461) (2,344) (3,229) (4,113) (5,90)};
\draw[thick,urlgreen,dashed,mark=square*,mark size=1.5pt] plot coordinates {(0,278) (1,161) (2,137) (3,113) (4,90) (5,67)};
\end{scope}
\begin{scope}[xshift=7cm]
\foreach \a in {100,300,500}{
 \draw[black!17] (0,\a)--(5,\a);
 \node[left] at (0,\a){\the\numexpr 900+\a\relax};
}
\draw (0,620)--(0,40)--(5.15,40);
\foreach \i/\e in {0/6,1/8,2/10,3/12,4/14,5/16}
 \node[below] at (\i,40){\e};
\node at (2.5,-65){Exact order $v_2(C)$};
\draw[thick,citeblue,mark=*,mark size=1.5pt] plot coordinates {(0,545) (1,480) (2,432) (3,389) (4,350) (5,328)};
\draw[thick,urlgreen,dashed,mark=square*,mark size=1.5pt] plot coordinates {(0,337) (1,289) (2,263) (3,239) (4,218) (5,197)};
\end{scope}
\node[rotate=90] at (-1.28,330){Upper bound on $\log_2 M$};
\draw[thick,citeblue,mark=*] plot coordinates {(2,730) (2.7,730)};
\node[right] at (2.8,730){Uniform charge};
\draw[thick,urlgreen,dashed,mark=square*] plot coordinates {(6.55,730) (7.25,730)};
\node[right] at (7.35,730){Order-dependent charge};
\end{tikzpicture}
\caption{Illustrative conditional upper bounds for two choices of the dyadic derivative charge. These historical values are not used in the proofs. The six values in each line are individual even orders. The connecting segments serve only as visual guides.}
\label{fig:dyadicrestored}
\end{figure}

All global assertions in this section use the rational comparison
(\ref{dh:ash}) with the local conventions in
Appendix~\ref{auxl}. We keep
the profile
\[
 (L,a_0,b_0,w_0,w_1)=(4.12,1.38,3.60,.416,.267)
\]
of Proposition~\ref{f257:prop}. The subscript on $a_0,b_0$
distinguishes endpoints from logarithmic heights.
Write $R,\lambda,s=s_5,Q_2,Q_3,\Phi^+$ for the corresponding
constants of Appendix~\ref{auxl}, with the height cost rounded upwards
as in Theorem~\ref{dh:height}. Local weights at two will be
specified separately.

\subsection{A joint estimate at positive contact}

Consider an integral dyadic coordinate $t$ with $\nu(t)=c>0$
and $\nu(\partial t)= d$. We first take $d\ge0$.
At frequency $2^i u$ with $1\le u<2$, let $x=uw$ for an
absolute weight $w\ge0$ in valuation units. Use the Witt inputs
$(T_x V,W)$ of Appendix~\ref{auxl}, so the unshifted first
reading has coefficients of valuations $y=2^i x$ and $c$.
The common shift costs $y/2$ per layer.
For $k\in\{1,2\}$ define
\begin{align*}
 e(y)&=\min(y,c),\qquad
 z_k(y)=\one_{k=2}(e(y)-d)_+,\\
 v_k(y)&=(c-y+z_k(y))_+,\qquad
 t_k(y)=\max\{z_k(y),y-c+v_k(y)\},\\
 N_k(y;v,t')&=\min(y+v,c+t')+
 \one_{k=2}\min(e(y),d+t')-ky/2 .
\end{align*}
Let $D(q)=\min(1,2q)$ and $E(q)=\min(1,q)/2$.
For a pair of orders $i,j$ put
$(v,t')=(v_i(x),t_i(x))$ and
$(V',T')=(v_j(2x),t_j(2x))$. Define
\begin{align*}
 P_{ij}(x)=\max\big\{&
 2N_i(x;0,0)+N_j(2x;D(v),D(t')),\\
 &N_j(2x;0,0)+2N_i(x;E(V'),E(T'))\big\},\\
 q&=\min(2\min(1,v),V'),\\
 Z&=\max\{D(V'),\min(2,4\min(1,v),2q-1)\},\\
 P_{121}(x)&=P_{12}(x)+\tfrac12 N_1(4x;Z,D(T')) .
\end{align*}
The last formula uses $i=1$, $j=2$. Here the symbol $t'$ is
a valuation bound on the second input, distinct from the
coordinate $t$.

\begin{lem}[Two orders and three frequencies]\label{r6f:positive}
The shifted joint pivots in units of the second slot have sum
at least $P_{ij}(x)$, or $P_{121}(x)$ for the triple. The
formulas allow the shifted first coordinate to have larger
valuation than the second.
\end{lem}
\begin{proof}
At the current slot suppose the two inputs before weighting have
evaluations with respective lower valuation bounds $v,t'$.
The unshifted first pivot is at least $\min(y+v,c+t')$.
On its kernel, the Witt numerator in the quotient of the
second reading in Appendix~\ref{auxl} is divisible by a bracket
of valuation $e(y)$ since both coefficients are divisible by it.
After division by the bracket the numerator still has zero
evaluation, so the quotient by $\xi$ also retains the bracket.
Consequently the unshifted second pivot is at least
$\min(e(y),d+t')$. This proves the bound $N_k$.

On the kernel of the two readings, cancellation of
$(\partial t)\theta_i W$ against the bracket-divisible term
implies that the evaluation of $W$ has valuation at least
$(e(y)-d)_+$.
This is where the exact derivative valuation in the hypothesis
is used. A first kernel alone gives the trivial lower bound zero on
the second input. In either case the first equation equates
the valuations $y+\nu(\theta_i V)$ and $c+\nu(\theta_i W)$,
including the possibility of zero evaluations. Thus the bounds
on $V,W$ are $v_k(y),t_k(y)$.

By reduction modulo two, an evaluation with bound $q$ gives
the bound $D(q)$ at the next slot or $E(q)$ at the preceding
slot. Reading either slot first gives the two alternatives in
$P_{ij}$. After reading both, the bounds from each slot remain
valid. Apply Lemma~\ref{d18:digits} to $V$, and also use the
one-step transfer from the middle slot, to obtain $Z$. The last
evaluation of $W$ has bound $D(T')$. This proves the triple
bound. The argument with bracket inputs applies to rational
shifts, and continuity gives the same lower bound in the integral.
\end{proof}

\subsection{Measured and unmeasured dyadic branches}

Let $A>C$ be coprime five-full integers with a positive powerful
output $J=A+C$ or $J=A-C$. Put $m=v_2(A)$, $n=v_2(C)$.
Use the fibre of (\ref{dh:fibre}) with $y=Y/C$ and $Y=\pm A$
chosen to give $J=|C-Y|$. At $m=5,7$ the measured coordinate
in the proof of Proposition~\ref{dh:prop} has
\[
 c=m/2,\qquad \nu(\partial t)=m/2-2.
\]
Indeed $w^2=-y$ in that proof has rational order $m$ odd,
so $\nu(\mathcal L(w^2))=-1$. This is exact since
$\partial 2=1$ with the defining bracket, the unit part is
unramified and multiplication by $m$ preserves the valuation.
Thus $\nu(\mathcal L(w))=-2$. In the factorization
$U^3-\delta=w(1+(z-\delta)/w)$ the inner ratio has positive
valuation $m/2-1$. Its logarithmic coefficient has valuation
at least $-2$ because $z-\delta$ is locally rational and
$\mathcal L(w)$ has valuation $-2$. The unit factor therefore
has logarithmic coefficient of valuation strictly greater
than $-2$, even after the integral error in addition.
The other units in the passage to the measured coordinate
have integral derivatives as in Proposition~\ref{dh:prop}.
In particular they cannot cancel the term of valuation $-2$.

The case $m=n=0$ admits a different improvement. Here
$j=v_2(J)\ge2$, and $w^2=-y$ is congruent to $-1$ modulo four.
Thus $\nu(w-1)=1/2$ by expanding $(1+(w-1))^2+1$,
since $\nu(w^2+1)=j\ge2$. As $\nu z\ge1$,
$\nu(U^3-1)=1/2$. Each mark consequently has a nearest
short target with $\omega^3=1$ at contact $c=1/2$.
The other factors of $U^3-1$ are units. In the integral chart
the derivative is bounded below by $-1$ by the unmeasured
calculation in Proposition~\ref{dh:prop}. Choose the positive
weight $1/8$ at the short target. Put $x=u/8$, so $2x\le1/2$
throughout the dyadic orbit.

\begin{lem}[Short target at two]\label{r6f:short}
For $m=n=0$ the shifted sums of the joint readings in units of
the second slot satisfy
\[
 S_{12}\ge x,\quad S_{21}\ge x-1,\quad S_{22}\ge-1,
 \qquad S_{121}\ge 3/4 .
\]
\end{lem}
\begin{proof}
Use the proof of Lemma~\ref{d18:weighted} with $c=1/2$.
In the slot of order two put
$r=\max(-y,-\nu(\partial t))$ for the local shift $y$,
so $-y\le r\le1$. The kernel bounds (\ref{d18:k})
use only $y\le c$. Starting with the second slot for $12$,
or the first for $21$, gives respectively
$x+\min(c,1-r)$ and $x+\min(c,1-2r)$ as lower bounds.
For $22$ start with the first slot. The sum is at least
\[
 -2r+\min(1,c+2r)+\min(2x,1-r,2x+r).
\]
It is concave on $[-x,1]$ with endpoint values $c+x$ and
$-1$, since $2x\le c=1/2$. This proves all three pair estimates.

For $121$ read both middle layers, then the lower layer,
obtaining the bound for $12$. The last unshifted reading
has valuation at least one by the two first-kernel congruence
in Lemma~\ref{prior17:pivot} with inputs $T_x V,W$.
If $r\le1/2$ the sum is at least
$x+1/2+1/2-x=1$. If $r>1/2$, then
$\nu(\theta_1 V)\ge c+r$ and
$\nu(\theta_1 W)\ge 2x+r$ are both above $1/2$.
Both evaluations at slot two have valuation at least one.
The last first reading before shifting has valuation at
least $1+\min(4x,c)=3/2$ since $u\ge1$.
Its shifted contribution is at least $3/4-x$, as desired.
\end{proof}

\subsection{A bound depending on exact fifth orders}

The dyadic argument does not require the smaller integer to be
six-full. In the five-full case we keep a factor for precisely
those fifth orders which increase the local budget. Put
\[
 P(C)=\prod_{\substack{p^5\Vert C\\p\ne5}}p,\qquad
 A'=\prod_{\substack{p^e\Vert A\\p\ge5,\ e\ge6}}p^e .
\]
Write $F$ for the real correction function in
Proposition~\ref{f257:prop}, and $a=\log_2 A$.

\begin{prop}[The fifth orders of the smaller input]\label{r6f:budget}
Let $A>C$ be coprime positive five-full integers, with $J=A+C$
or $J=A-C$ powerful. Under the rational comparison of this section,
\begin{equation}\label{r6f:inequality}
 .0846a+.0825\log_2 A'
   < V+F(C/A)+.743\log_2 P(C).
\end{equation}
One can take $V=1.793$ in all cases. For $m=5,7$ one can take
$1.207,.153$ respectively. When $J=A-C$, the real term on the
right may also be replaced by six. In particular
\[
 \log_2 A<96.48+8.79\log_2 P(C)-.975\log_2 A'.
\]
\end{prop}

\begin{proof}
The ordinary-prime gain and the ternary estimate are those in the
first part of Proposition~\ref{f257:prop}, using the actual
denominator term in Proposition~\ref{dh:prop}. In particular
$s>1.0846$, $s_6-s>.0825$ and $2\lambda<.743$.
For $p\ge5$ the extra cost is zero except when
$p\ne5$ and $v_p(C)=5$, when it is at most
$2\lambda\log_2p$ in bits. This includes the improvement at five
from $p\mid v_p(C)$ in $D_6(C)$. The ternary term costs at
most $b_3=6\lambda-12Q_3$ in local units, plus
$2\lambda$ if $v_3(C)=5$. Thus apart from the factor $P(C)$
the constant before accounting for the dyadic branches is
\[
 V_{\rm base}=12\Phi^+/\log 2+(3+b_3)\log_2 3<.940022 .
\]

At $n>0$ the original estimate gives at most $.729$ including
$V_{\rm base}$, plus $4\lambda$ if $n=5$. In that event $2\lambda$
is already paid for by the factor two of $P(C)$ and
$.729+2\lambda<1.793$. For $m>0$ even or $m\ge11$ odd, the
dyadic loss vanishes. At $m=9$ the depth at two is $D=9/2$, and the measured
derivative has valuation at least $D-2$ by the factorization in
Proposition~\ref{dh:prop}. For the local reading alone put
$h_*=9/4$, so $D-D/h_*=D-2$. Put
\[
 T(h,w,v)=3\big(g_0(h,w)+g_1(h,v)\big),\quad
 s_*=T(9/4,.400,.255).
\]
Keep $s=T(5/2,.416,.267)$ in the global profile.
The local weights $D(.400,.255)$ give at least $2Ds_*=9s_*$
since each of the six targets occurs twice. Hence the loss
relative to the baseline is at most $9(s-s_*)$. On the bands
with endpoints $1,1.38,3.60,4.12$, the order-one minimum
changes at $1/w$ and the order-two minimum at
$(1-1/h)/w,(1+1/h)/w$, clipped to the band, and likewise for $v$.
Integration with the logarithm enclosures of
Theorem~\ref{dh:height} gives
\[
 .598708<9(s-s_*)<.598709,\qquad
 V_{\rm base}+9(s-s_*)<1.540 .
\]
These local calculations also apply when $C>A$ and $C$ is
six-full. The real term must then be read separately.

If $m=n=0$, the four intervals in the variable $u$ are
\[
 [1,L/4),\qquad[L/4,a_0),\qquad[a_0,b_0/2),\qquad[b_0/2,2).
\]
Their respective patterns are $121,12,22,21$. The zero-weight
estimates in Lemma~\ref{hot19:pair} with $D=1$ give shifted
sums $1/2,0,-1,-1$ as lower bounds in second-slot units.
Lemma~\ref{r6f:short} improves them by $1/4,x,0,x$.
Integrating against $du/(2u^2)$ and subtracting the short
flag charge for each mark therefore saves
\[
 \Delta=\frac{12}{R}\left(
 \frac{1-4/L}{8}+
 \frac{\log(4a_0/L)+\log(4/b_0)}{16}
 -\frac{S_0}{8}\right)>.194514.
\]
Hence $V_{\rm base}+12\lambda-12Q_2-\Delta<1.793$.

For each $m=5,7$ let $P^{(m)}(uw)$ be the appropriate
$P_{121},P_{12},P_{22},P_{21}$ on these same intervals, using
$c=m/2$, $d=m/2-2$. Each of the three short targets and the
three long targets occurs twice, so the total dyadic score
for weights $w_{0,*},w_{1,*}$ is bounded below by
\[
 Z_m=\frac{6}{R}\sum_{h=0}^1
 \left(\int_1^2 P^{(m)}(uw_{h,*})\frac{du}{2u^2}
              -S_h w_{h,*}\right).
\]
The local budget relative to $sm$ is at most $sm-Z_m$.
The following are strict bounds.
\[
\begin{array}{c|rr|rr}
 m&w_{0,*}&w_{1,*}&Z_m>&V_{\rm base}+sm-Z_m<\\\hline
 5&.718&.238&5.15650&1.207\\
 7&1.202&.668&8.37965&.153
\end{array}
\]
For a direct rational verification, split each interval wherever
the affine expressions compared by a minimum or maximum agree.
On each piece $[l,h]$ with expression $ku+t$ the integral
is $(k\log(h/l)+t(1/l-1/h))/2$. The integration procedure compares the affine functions at the midpoint,
records every interior crossing in the comparisons made, then
repeats on each subdivision. When no interior crossing remains,
the order of the compared expressions is constant throughout
the open piece, by induction on the expression tree. There are
only finitely many affine candidates. The logarithm enclosures
are those of Theorem~\ref{dh:height}.

Finally for the difference $J=A-C$ the exact real correction is
\[
 6\log_2\big((1+\sqrt{1-C/A})^{1/3}
            +(1-\sqrt{1-C/A})^{1/3}\big)\le6 ,
\]
by the roots in (\ref{dh:fibre}) and concavity of the cube root.
The general correction $F(C/A)$ remains valid and is below
$6.369$. Substitution proves both inequalities.
\end{proof}

\subsection{An exact test for the output}
We give the common arithmetic test first. It also applies to the
two boxes at eight and the preliminary interval at seven. In
every application $0<J<2^{113}$. A position is an ordered pair
in a listed rectangle, before exclusions. Generate each $k$-full
integer by fixing the exponent of two, then adjoining all powers
$p^e$ of odd primes in strictly increasing prime order, $e\ge k$,
up to the cutoff. Include the empty product. Unique factorization
gives completeness without repetitions. Primes below $2^{23}$
suffice for every list. Discard equal inputs, pairs sharing one
of the first $64$ primes and pairs outside the required orientation.
Equality for a primitive pair gives only the sum two. Count each
remaining sign with $J\not\equiv2\bmod4$ as one test.

Remove every prime through $127$ from $J$ and reject any order
one. For each odd such prime $p$, multiplication by its inverse
modulo $2^{128}$ gives the exact quotient precisely when the
result is at most $\lfloor(2^{128}-1)/p\rfloor$. Indeed in that
range the product by $p$ cannot wrap. This implements trial
division with two words. The remaining integer $N$ is powerful
if and only if $N=x^2y^3$ with $x,y$ positive, by assigning one
cube to each odd order. At least one of $x,y$ has fifth power
below $2^{113}$. There are $725731$ such small factors coprime
to the stripped primes, including one.

For a possible $y$ compare the quadratic characters of $N,y$
at the largest $24$ odd primes up to $127$. For a possible $x$
compare the powers of $N,x^2$ to exponent $(p-1)/3$ at the
largest $14$ primes $p\equiv1\bmod3$ up to $127$. Both conditions
are necessary on their respective lists. The device returns
a record whenever a matching small factor divides $N$. On the
host use exact division by $y^3$ or $x^2$ and an integer square
or cube root, respectively, checking the result by multiplication.
All powerful records undergo the full greatest common divisor
test. In particular, a record for the residual one is retained.

\subsection{The larger five-full integer}
When $C$ is six-full, $P(C)=1$. The local estimates thus give a
finite test for each possible order at two, without a preliminary
restriction on parity.

\begin{lem}[The lower box and the forward direction]\label{r6f:test}
Let $A,C$ be coprime, five-full and six-full respectively.
If $\max(A,C)<2^{77}$ then neither positive output is powerful.
For $A>C$ and $A\ge2^{77}$ the same holds under
\eqref{r6f:inequality} with the constants in the proof below.
\end{lem}
\begin{proof}
The two lower lists have lengths $587314$ and $135628$.
Take their entire product and both signs. For the upper ranges
the following constants come from the proof of
Proposition~\ref{r6f:budget}. The last column gives an integer
$h$ such that $.0846h>V+6.369$, hence $A<2^h$.
\[
\begin{array}{l|cc|rr}
 &m&n& V&h\\\hline
 \mathrm{F0}&0&0&1.793&97\\
 \mathrm{F5}&5&0&1.207&90\\
 \mathrm{F7}&7&0&.153&78\\
 \mathrm{F9}&9&0&1.540&94\\
 \mathrm{Fe}&6,8,\text{ or }\ge10&0&.941&87\\
 \mathrm{Fc}&0&\ge6&.729&84
\end{array}
\]
Write $h_8(z)=\lfloor8\log_2 z\rfloor$ and
$(i,j,q)=(h_8(A),h_8(C),h_8(A'))$, $g=\max(0,i-j-1)$.
Compute $F_g\ge10^5 F(2^{-g/8})$ by the upward rounding of
Lemma~\ref{r6:join}. Since $F$ is increasing, it suffices
to loop through $616\le i<8h$ and $0\le j\le i$ and keep
\[
 8460i+8250q\le800(1000V)+8F_g .
\]
For fixed $i,j$ sort the first list by $q$ and take the full
permitted prefix against the second list. The right side is
nonincreasing as $j$ decreases, so a negative maximum for $q$
ends the inner loop. Both signs give the following counts.
\[
\begin{array}{l|rrrrr}
 &\text{positions}&\text{tests}&\text{returned}&\text{powerful}&\text{primitive}\\\hline
\mathrm{lower77}&79656223192&25699304460&206766&1748&0\\
\mathrm{F0}&6236576103&2823375493&1189&120&0\\
\mathrm{F5}&458927454&413679260&210&29&0\\
\mathrm{F7}&204856&155506&0&0&0\\
\mathrm{F9}&795578389&720789700&204&2&0\\
\mathrm{Fe}&962603309&860191062&491&50&0\\
\mathrm{Fc}&613214679&549161688&242&6&0\\
\end{array}
\]
All powerful returns fail coprimality.
\end{proof}

\begin{thm}[Forward exclusion at five against six]\label{r6f:forward}
Assume the rational comparison and local rules of
Proposition~\ref{r6f:budget}. If $A>C$ are coprime,
$A$ five-full and $C$ six-full, then each of $A+C,A-C$ has
a prime of order one.
\end{thm}
\begin{proof}
A powerful output satisfies \eqref{r6f:inequality} with
$P(C)=1$. Coprimality and the two minimum orders give precisely
the six dyadic alternatives of Lemma~\ref{r6f:test}. That lemma
excludes every height.
\end{proof}

\subsection{Simple divisors and a gap for unequal multiplicities}

The forward exclusion provides the initial range for a lower
bound at all heights. In the difference problem one can also
allow common factors. Their local effect is controlled by the
orders in the original inputs, before division.

\begin{thm}[Spacing at five against six]\label{r6f:spacing}
Under the assumptions of Theorem~\ref{r6f:forward} and the simple-prime estimate used below, let $X>Y$ be positive
integers with $X$ five-full and $Y$ six-full.
For coprime $X,Y$, the product of primes occurring to order
one satisfies
\[
 \operatorname{sp}(X+Y)>X^{1/126},\qquad
 \operatorname{sp}(X-Y)>X^{1/121}.
\]
If $XY$ is even and $X,Y$ are coprime, both lower bounds can
be replaced by $X^{1/86}$. Without any coprimality condition,
\[
                  X-Y>X^{1/122}.
\]
\end{thm}
\begin{proof}
Put $G=\gcd(X,Y)$, $A=X/G$, $C=Y/G$, $J=A\pm C$,
$x=\log_2 X$, $v=\log_2 G$ and $Z=\log_2\operatorname{sp}(J)$.
We claim
\begin{equation}\label{r6f:simple}
 .0846(x-v)<1.987+F_{\pm}+6\lambda(v+Z),
 \qquad F_+=6.369,\quad F_-=6 .
\end{equation}
If $G=1$ and $XY$ is even, $1.987$ may be replaced by $1.540$.

First suppose $G=1$. At each prime of order one on $J$, both
inputs are units. Use the simple-prime calculation of Theorem~\ref{dhgap:simple} with the present profile. The cost
at every such prime is at most $6\lambda$ times its logarithm
in addition to the original budget. At two this uses the
zero-weight estimate $12\lambda-12Q_2$ before the additional
loss, so we use the original bound $1.987$ for odd inputs.
For $XY$ even, two cannot be a simple prime of $J$. The
largest available constant for even product is $1.540$, by
the dyadic rows in the proof of Proposition~\ref{r6f:budget}.
The numerator gain above the baseline may be discarded.
This proves the assertion for coprime inputs.

Now allow $G>1$. The only new calculations concern positive
orders below five in $A$ or below six in $C$. These are
disjoint from the cases of simple primes in $J$. If $m=v_p(A)$
is between one and four, then $u=v_p(G)=v_p(Y)\ge6$.
If $n=v_p(C)$ is between one and five, then
$u=v_p(G)=v_p(X)\ge5$. At $p\ge5$ the shortfall for an active
order $m$ is at most $12\lambda(1-m/5)$ by the twelve
contacts of depth $m/2$. At a pole it is at most
$2\lambda(6-n)$. Either is bounded by $6\lambda u$.

At two and three, the local derivative estimates of Theorem~\ref{dhgap:spacing} apply without changing coordinates.
For $1\le m\le4$ on the numerator the zero-weight derivative
loss parameter $D$ is at most $3/2$ at two and at most two
at three, on all twelve branches. Even dropping all content
and simultaneous gains at that prime, the deficit from $sm$
is bounded by
\[
          4s+24\lambda < 36\lambda\le 6\lambda u.
\]
Here $s<1.085$ and $.371<\lambda<.372$. For $1\le n\le5$
on the denominator both local calculations permit $D\le2$,
hence $24\lambda<6\lambda u$ suffices. The uniform
dyadic and ternary budgets used before these extra losses are
nonnegative. The other places give the same lower bounds
as in the coprime calculation. Summation proves
\eqref{r6f:simple}.

The ratio $.0846/(6\lambda)$ exceeds $.03798$.
For $G=1$ Theorem~\ref{r6f:forward} gives $Z\ge1$.
Equation~\eqref{r6f:simple} gives
$Z>.03798(x-98.78)$ for the sum and
$Z>.03798(x-94.42)$ for the difference when the respective
right sides are nonnegative. The affine bounds exceed one
at $126$ and $121$, respectively. Their slopes exceed
$1/126$ and $1/121$. This proves the first two estimates
by splitting at these points. For even product, $J$ is odd,
so $Z\ge\log_2 3>19/12$. The sharper constant gives
$Z>.03798(x-93.49)$ for $x\ge93.49$. At $x=86\cdot19/12$
the latter bound exceeds $19/12$, proving the improvement.

For the general difference put $d=\log_2(X-Y)$. Since
$X-Y=GJ$ and $\operatorname{sp}(J)\le J$, we have
$v\le v+Z\le d$. Equation~\eqref{r6f:simple} implies
\[
 d>\frac{.03798}{1+.03798}(x-94.42)
 \quad (x\ge122).
\]
Indeed if $d\ge x-94.42$ this holds directly, and otherwise
one uses $x-v-94.42\ge x-d-94.42>0$ before replacing the
ratio by its lower bound. At $122$ the right side exceeds
one and its slope is greater than $1/122$. For $x<122$,
a difference of one would force $G=1$ and contradict
Theorem~\ref{r6f:forward}, since the unit is powerful.
Thus $d\ge1$ in this range and the proof is complete.
\end{proof}

\section{The larger six-full integer}\label{r6s:sec}
Theorem~\ref{r6f:forward} leaves the orientation $C>A>0$. We retain coprime inputs, with $C$ six-full, $A$ five-full and $J=C+A$ or $C-A$ powerful. The two signs now require separate sieves. Write
\[
 a=\log_2 A,\quad c=\log_2 C,\quad d=c-a,\quad r=A/C,\qquad
 m=v_2(A),\quad n=v_2(C).
\]
Lemma~\ref{r6f:test} gives $c\ge77$ independently of any global
height comparison. We use the rational comparison of
\S\ref{r6f:sec} with the signed variant in \S\ref{r6a:sec}, and the
relative comparison over $\Q(\sqrt5)$ of \S\ref{pent:sec} with
the additional flags in Proposition~\ref{auxrelative}. All statements in
this section that pass from an arbitrary height to a finite range
use those inputs. We separate out the finite computations.

\subsection{Two bounds retaining the ratio}
The first estimate measures $A$ in the six-direction frame. In the
second we measure $C$ in the five-direction frame. The first gives
a lower bound for $d$ when $c$ is large. The second limits $d$
even at the bottom of the interval. In both estimates we retain a
term that is sensitive to individual prime orders. Put
\[
 A_*=\prod_{\substack{p^e\Vert A\\p\ge5,\ e\ge6\ \mathrm{or}\ (p,e)=(5,5)}}p^e,
 \qquad
 C_*=\prod_{\substack{p^e\Vert C\\(p\ge7,\ e\ge7)\ \mathrm{or}\ p=3}}p^e .
\]
We use the following functions of $d$ with $r=2^{-d}$.
\begin{align*}
 H_+(d)&=6\log_2\big((\sqrt{1+r}+\sqrt r)^{1/3}
                           +(\sqrt{1+r}-\sqrt r)^{1/3}\big),\\
 H_-(d)&=1.185,\\
 P_+(d)&=5\log_2\big((\sqrt{1+r}+1)^{2/5}
                           +(\sqrt{1+r}-1)^{2/5}\big),\\
 P_-(d)&=5\log_2\big((1+\sqrt{1-r})^{2/5}
                           +(1-\sqrt{1-r})^{2/5}\big).
\end{align*}
The functions are nonincreasing. For $H_+$ the two arguments of
the cube roots have product one, with the larger decreasing to one.
For $P_+$ both arguments decrease. For $P_-$ the arguments have
constant sum and move apart, so concavity gives the assertion.

\begin{prop}[Joint necessary inequalities]\label{r6s:bounds}
For the sign occurring in $J$ we have
\begin{align}
 .0846a+.0825\log_2 A_*&<d+V+H_\pm(d),\label{r6s:d}\\
 .05606c+.039\log_2 C_*&<1.902+P_\pm(d)-b-2.28\one_{5\mid C}.
 \label{r6s:p}
\end{align}
The following table gives the constants and strict upper bounds
on $c$. An upper endpoint below $77$ excludes the case.
\[
\begin{array}{cc|rr|rr}
 m&n&V&b&C-A&C+A\\\hline
 0&0&1.793&.159&89&112\\
 5&0&1.207&.197&86&109\\
 6&0&.941&1.098&74&99\\
 7&0&.153&2&60&86\\
 \ge8&0&1.541&2&66&95\\
 0&\text{even positive or }\ge11&-1.059&2.37&51&76\\
 0&7&.729&.968&75&99\\
 0&9&-.36&1.787&61&85
\end{array}
\]
At $m\ge8$, $m\ne9$, one may replace $1.541$ by $.941$.
In every case $0<d<10$.
\end{prop}

\begin{proof}
In the rational comparison take $y=\mp A/C$ for the indicated sign.
The finite-place calculations of Proposition~\ref{r6f:budget}
depend on prime orders and continue to hold. The term for exact
fifth orders in the denominator vanishes. In addition, at
$p=5$ with $v_p(A)=5$ the derivative estimate at an active contact
of depth $5/2$ has no unit loss, by $p\mid v_p(A)$ in
Proposition~\ref{dh:prop}. The normalized coefficient bound is
therefore at least that used at order six. This explains the
additional factor in $A_*$. For the sum, $y<0$ rules out rational
marks. The two roots in $T$ have moduli
$(\sqrt{1+r}\pm\sqrt r)^2$, so the cost at infinity is precisely
$(c+H_+(d))\log 2$ before the fixed corrections.
For the difference, Lemmas~\ref{r6a:reflection} and
\ref{r6a:rational} give $c+6$ in bits with a saving exceeding
$4.81542$ by \eqref{r6a:bonus}. Indeed the profile has $R<5/4$,
and odd $m>0$ already precludes a rational mark since $A/C$
cannot be three times a rational square. Otherwise the weights
at the primes dividing $A$ are the original ones, normalized
by $.416,.267$. Subtracting $a$ from $c$ gives the term $d$.
This gives \eqref{r6s:d} with the stated constants for $n=0$
and $n=7$.

For $n>0$ the integral choice $W=U$ or $1/U$ has positive
depth and $W^6$ is locally rational of order $n-2$.
The integral coordinate $t$ from the second-to-first ratio of the
marked row reduces to $\zeta$ or $\zeta^2$ at two, so
$t^2-t$ is a unit. The derivative valuation is at least $-D$ for
\[
 D=\max(0,1+\one_{2\nmid n}-(n-2)/6).
\]
We can use $D=1/2$ for the sixth row of the table and $D=5/6$
for the last row. Read the first layers of slots zero and one
before any second layers. Their first equations on the common
kernel are $\theta_i V+t\theta_i W'=0$ for $i=0,1$,
where $V,W'$ now denote the two Witt inputs.
Squaring the first equation modulo two and subtracting the other
gives $(t^2-t)\theta_1 W'\equiv0$ modulo two. Hence
$\nu(\theta_1 W')\ge1$ and $\nu(\theta_0 W')\ge1/2$, the latter
by reduction under Frobenius. The second layers at slots one and
zero thus cost at most zero and $(D-1/2)_+$ respectively, by
the integral Witt quotient of Lemma~\ref{prior17:pivot}.
In the triple $121$ the last first layer saves one unit of that
slot, by the same congruence at the next index. All first-layer
pivots are nonnegative at zero weight. In the variable
$1\le u<2$ the lower second layer occurs on $[1.38,2)$ and
the last first layer on $[1,4.12/4)$. After accounting for the
content the upper constant is therefore at most
\[
 .940022-2+\frac{12}{R}
 \left((D-1/2)_+(1/1.38-1/2)-1/4+1/4.12\right).
\]
This is below $-1.059$ and $-.36$ in the two cases respectively.

For \eqref{r6s:p} apply (\ref{pent:comparison}) with $y=\mp C/A$.
Use successive orders $1,2,1,2,1$ on the half-open bands with
endpoints
\[
 1,\quad 1.083,\quad 2.33,\quad 2.65,\quad 3.901,\quad 4 .
\]
The last endpoint is excluded, so scalar contacts still vanish.
Write $R,\lambda,\Phi^+$ for the constants of this profile in
(\ref{pent:phi}) with the usual lower replacement for
$\gamma+\log(2\pi)$, and $f$ for the normalized score of
Proposition~\ref{pent:mixedprop}. Set $w=.4023$ and
$s=f(w,2/3)$. Direct integration gives
\begin{align*}
 1.056068 &<s<1.056069,\qquad
 .450626 <\lambda<.450627,\\
 f(w,5/7)-s&>.039,\qquad
 \frac{10\Phi^++(5/4+5\lambda/2)\log5}{\log2}<1.902 .
\end{align*}
At every prime in $C_*$ the normalized derivative bound is at
least $5/7$, using $3\mid6$ in the logarithmic rule at order six
at three. The weights at all ordinary numerator primes are their
depths times $w$. Thus the excess over $s\log_2 C$ is at least
$.039\log_2 C_*$ away from two and five. At five the default
deficit is $5\lambda/2$, but at a positive numerator order the
deficit is at most $5(s-1)/2$ by the proof of
Proposition~\ref{pent:mixedprop}. The difference saves more than
$2.28$ bits. For the real term, use the two roots
$(\sqrt{1-y}\pm\sqrt{-y})^2$ in the last calculation of
\S\ref{pent:sec}. When $y=-C/A$ their moduli are
$(\sqrt{1+r}\pm1)^2/r$. When $y=C/A$ the corresponding moduli
are $(1\pm\sqrt{1-r})^2/r$. In each case the real cost is
$(c+P_\pm(d))\log2$ before the fixed corrections.

It remains to justify $b$, the guaranteed dyadic saving.
When $m=n=0$, put $j=v_2(J)\ge2$ and use the flags
$\omega^5=-1$ of Proposition~\ref{auxrelative}. With
$z^2=1-y$, $w^2=-y$, choose signs such that
$T=(z+w)^2$. Then $T+1=2z(z+w)$ has depth $c_0=1+j/2$.
The square-root rule gives logarithmic coefficient valuation
at least $-1-\one_{2\nmid j}$ for $z$ and at least $-1$
for the unit $w$. Both ordinary coefficients have valuation
at least $-1$, so the unit $z+w$ has logarithmic coefficient
valuation at least $-1$. The product rule gives
$\nu(\partial(T+1))\ge c_0-1-\one_{2\nmid j}\ge1/2$.
Also $\partial T$ is integral by squaring $z+w$, whence
$\partial U$ is integral by the unit fifth-root rule.
In $U^5+1$ exactly one factor $U-\omega$ is nonunit.
The remaining four factors and the flag chart unit have
integral coefficients, since the roots of unity here are
unramified and the chart determinant is a unit. Thus the
coordinate at the nearby target has depth $c_0$ and
coefficient valuation at least $1/2$. There is no extra
shift at two by Lemma~\ref{v8:relativejet}.

With weight $1/8$ the argument $t/8$ is below $1/2$
on $[1,4)$, so the two isolated scores before the flag
charge are $t/16$ and $t/8$. Write $D'=\int o(t)\,dt/t$.
The gain from all ten marks in bits is at least
\[
 \frac{10}{8R}\left(D'/2-S_+\right)>.159,
 \qquad D'=\log\frac{4\cdot2.33\cdot3.901}{1.083\cdot2.65},
 \qquad S_+=\log2+\tfrac14\log5 .
\]
Indeed $R<1.36520$, $D'>2.53910$ and $S_+<1.09551$.
For $m>0$, the pole depths are $(m-2)/5$,
and the total loss before the content saving of two is at most
$2\lambda(7-m)_+$. For $n>0$ let $h=1+\one_{2\nmid n}$.
The score above the ordinary baseline is at least
\[
 (n+2) f(v,1-2h/(n+2))-ns ,
\]
by the active dyadic calculation in Proposition~\ref{pent:mixedprop}.
For $n=7,9$ take $v=.3887,.399$ respectively. Otherwise
use $v=w$. For each fixed $h$ the expression with $v=w$ is
nondecreasing from $n=6$ for even $n$ or $n=11$ for odd $n$,
since then $1-2h/(n+2)\ge2/3$ and $f$ is nondecreasing in its
second argument. Substitution at those two endpoints suffices.
This proves the two necessary inequalities.

For the last assertions, $1.902+P_+(10)-.159<77\cdot.05606$
and $P_-\le P_+$, giving $d<10$. On a subinterval
$g/16\le d<(g+1)/16$, $0\le g<160$, both inequalities give
\[
 c<\min\left\{
 \frac{1.902-b+P_\pm(g/16)}{.05606},\
 \frac{1.0846(g+1)/16+V+H_\pm(g/16)}{.0846}
 \right\}.
\]
Maximizing this minimum gives upper bounds strictly below the
endpoints displayed in the table.

The comparison uses rational arithmetic and the logarithm intervals in Theorem~\ref{dh:height}. It rounds upper bounds on the functions upwards to
units of $10^{-5}$. More explicitly, take a grid of step $2^{-192}$
and round $r=2^{-g/16}$ up by comparison of sixteenth powers.
For $P_-$ enclose $\sqrt{1-r}$ between two consecutive grid points,
with zero allowed as an exact endpoint. Use the upper endpoint in
the sum with one and the lower in the difference. For $H_+$ use
the same rule with $\sqrt r$ and an upper estimate of
$\sqrt{1+r}$. Other roots are rounded upward, including fifth
roots of squares. To compute an upper bound on the base-two
logarithm of a number at least one, repeatedly halve upwards
until the result is in $[1,2)$, retaining the extracted exponent.
Square upwards forty times, doubling the exponent and adding one
whenever the new value is halved to bring it back to $[1,2)$.
If $k$ is the final exponent, $(k+1)/2^{40}$ bounds the original
logarithm from above. Multiply by five or six before rounding
up to units of $10^{-5}$. All steps are comparisons of integers
or use division with upward rounding.
\end{proof}

For clarity, the common majorant $P_-\le P_+$ used in
Proposition~\ref{r6s:bounds} follows from a direct identity.
For $0<r\le1$, divide the two sums inside $5\log_2$ by
$2r^{1/5}$. The quotients are, respectively,
\[
 \cosh\!\left(\tfrac25\operatorname{arcosh}(1/\sqrt r)\right),
 \qquad
 \cosh\!\left(\tfrac25\operatorname{arsinh}(1/\sqrt r)\right).
\]
Indeed the two bases in each sum have product $r$.
For $t\ge1$, $\log(t+\sqrt{t^2-1})\le\log(t+\sqrt{t^2+1})$,
and the hyperbolic cosine is increasing on the nonnegative axis.
This also justifies the common majorant in the fifth-power
coefficient estimates.

\subsection{An integer sieve for the two signs}
To be precise about the conclusions of the calculation, we give
the finite argument using the inequalities alone. It is enough to
know the lower cutoff $c\ge77$ and that the inputs satisfy
\eqref{r6s:d}--\eqref{r6s:p} and the table of
Proposition~\ref{r6s:bounds}. No enumeration of algebraic marks
is required. The same sieve will use smaller upper endpoints when
one part of the table has already been removed.

Put $h(x)=\lfloor16\log_2 x\rfloor$ and write
\[
 i=h(A),\quad j=h(C),\quad u=h(A_*),\quad v=h(C_*),
 \quad g=\max(0,j-i-1).
\]
Since $0<d<10$, $a>67$ and $0\le j-i\le160$. We allow
$j-i=161$ as well. If $\widehat H_g,\widehat P_g$ are upper
bounds for $10^5H_\pm(g/16)$ and $10^5P_\pm(g/16)$ rounded
up as in the proof, use the necessary integer conditions
\begin{align}
 8460i+8250u&\le 16(10^5 V+\widehat H_g)+10^5(j-i+1),
 \label{r6s:si}\\
 5606j+3900v&\le 16(190200+\widehat P_g-10^5 b).
 \label{r6s:sj}
\end{align}
These follow by monotonicity and
$g/16\le d<(j-i+1)/16$. We drop the saving at five in the
second inequality. For fixed $i,j$ and dyadic class the conditions
are separate upper bounds on $u,v$. Sorting each bin by that key
gives two initial intervals. Every member of their Cartesian
product is included before the arithmetic screens.
We start with $2^{66}\le A$ and $2^{77}\le C$. For each pair of
bins compute the two integer upper limits, discard a bin pair if
either is negative, and retain the corresponding prefixes.
For the terms involving subtraction, enclose both radicals before
subtracting, using the lower endpoint of the subtracted radical.
At $r=2^{-g/16}$ round $r$ upwards first by monotonicity, then
use the common grid of Lemma~\ref{r6:join}. For $P_-$ this
means enclosing $1\pm\sqrt{1-r}$ separately at that rounded
argument. The same convention applies to $H_+$. Use the
arithmetic test of Section~\ref{r6f:sec} in every rectangle.

\begin{lem}[The reverse difference interval]\label{r6s:diffbox}
No primitive pair in the two surviving difference rows of
Proposition~\ref{r6s:bounds}, satisfying its inequalities with
$c\ge77$, has powerful difference $C-A$.
\end{lem}
\begin{proof}
For $n=0$ and $m=0,5$ take $c<90$, with
$(V,b)=(1.793,.159),(1.207,.197)$ respectively.
Use the difference only and retain even the multiples of five
on the $C$ side. The selected rectangles give
\[
\begin{array}{l|rrrrr}
 &\text{positions}&\text{tests}&\text{returned}&\text{powerful}&\text{primitive}\\\hline
\mathrm{D0}&79621122&32969661&102&23&0\\
\mathrm{D5}&16294209&14114448&7&0&0\\
\end{array}
\]
Only the first row has powerful differences. All have a common
prime on the two inputs.
\end{proof}

\begin{thm}[Exclusion of the reverse difference]\label{r6s:diff}
Under the comparisons specified in this section,
if $C>A$ are coprime, $A$ is five-full and $C$ is six-full,
then $C-A$ has a prime of order one.
\end{thm}
\begin{proof}
A powerful difference requires $c\ge77$ by
Lemma~\ref{r6f:test}. The signed column of
Proposition~\ref{r6s:bounds} leaves only $m=0,5$ and $n=0$.
Lemma~\ref{r6s:diffbox} excludes both rows. This argument
includes the unit, since the allowed ratio forces $a>67$.
\end{proof}

\subsection{Positive sums with the larger entry six-full}
For the sum there is no negative reflection term in the argument
above. The powers of two split the remaining computation into
two ranges. The first range already contains all possible cases
with $C$ even and all even orders on $A$.

\begin{lem}[Six parity classes]\label{r6s:sums}
Assume $77\le c<99$ and the inequalities
\eqref{r6s:d}--\eqref{r6s:p} with the positive sign.
If $n=7,9$ or if $m\ge6$, the sum $C+A$ cannot be powerful.
\end{lem}
\begin{proof}
Take $c<99$. In the first four rows $n=0$ and
$m$ is $6,7,9$ or a member of $\{8\}\cup[10,\infty)$,
respectively. In the last two rows $m=0$ and $n=7,9$.
Use Proposition~\ref{r6s:bounds} with $V=1.540$ for $m=9$
by the calculation in Proposition~\ref{r6f:budget}, and $.941$
for the fourth row. Only the sum is tested.
\[
\begin{array}{l|rrrrr}
 &\text{positions}&\text{tests}&\text{returned}&\text{powerful}&\text{primitive}\\\hline
\mathrm{S6}&743229501&539607208&181&13&0\\
\mathrm{S7}&14179312&11541811&5&0&0\\
\mathrm{S9}&87629758&68318594&20&0&0\\
\mathrm{Se}&349075547&275615955&131&12&0\\
\mathrm{Sc7}&747921120&542989198&183&4&0\\
\mathrm{Sc9}&7600854&6480569&2&0&0\\
\end{array}
\]
The last column excludes a primitive pair in each class.
\end{proof}

\begin{cor}[Residual sum classes]\label{r6s:residual}
Under the comparisons of this section, an example with $C>A$
requires $J=C+A$, with $C$ odd and either
\[
 m=0,\quad 77\le c<112,\qquad\text{or}\qquad
 m=5,\quad 77\le c<109.
\]
Both cases require $A>C/1024$.
\end{cor}
\begin{proof}
Theorem~\ref{r6s:diff} leaves only the sum. Its column in
Proposition~\ref{r6s:bounds} excludes all positive orders on
$C$ except seven and nine. These two and every $m\ge6$ have
$c<99$ and are removed by Lemma~\ref{r6s:sums}. The two
remaining endpoints and $d<10$ give the assertion.
\end{proof}

\subsection{The remaining two sums at five against six}\label{r6:device}
Keeping both bounds on the prime powers avoids testing all pairs of
full numbers. We first give a finite assertion with explicit inputs.

\begin{lem}[The last two classes]\label{r6:gpu}
Suppose $C>A$ are coprime, $C$ odd and six-full, $A$ five-full,
$m=0$ or $5$, $77\le c<112$ and $0<d<10$. If
\eqref{r6s:si} and \eqref{r6s:sj} hold for the sum with the
corresponding $V,b$, then $C+A$ has a prime of order one.
\end{lem}
\begin{proof}
Use the common upper cutoff $2^{112}$ on both inputs, allowing
$2^{66}\le A$ and $2^{77}\le C$. In the two rows impose
$(V,b)=(1.793,.159),(1.207,.197)$ respectively. Use the positive
sign in both inequalities and test the sum.
\[
\begin{array}{l|rrrrr}
 &\text{positions}&\text{tests}&\text{returned}&\text{powerful}&\text{primitive}\\\hline
\mathrm{S0}&56441569377&20073939374&6965&251&0\\
\mathrm{S5}&10993546559&7857458322&2337&62&0\\
\end{array}
\]
The two rows give $313$ powerful sums. In every case the inputs
have a common prime divisor.
\end{proof}

\begin{thm}[Five-full against six-full]\label{r6:six}
Use the rational and real quadratic comparisons and local rules of
\S\S\ref{r6a:sec}, \ref{r6f:sec} and \ref{r6s:sec}.
For coprime positive integers $A,C$, with $A$ five-full and $C$
six-full, $A+C$ and every positive $|A-C|$ have a prime of order one.
\end{thm}
\begin{proof}
If the inputs agree they are both one. If $A>C$ use
Theorem~\ref{r6f:forward}. If $C>A$ and a powerful output exists,
Corollary~\ref{r6s:residual} forces the sum and puts the inputs
in the range of Lemma~\ref{r6:gpu}. The integer inequalities follow
from Proposition~\ref{r6s:bounds} by the rounding argument preceding
\eqref{r6s:si}. This contradicts that lemma.
\end{proof}

The three stated exclusions can now be assembled without using
any conclusion for mixed powers.

\begin{proof}[Proof of Theorem~\ref{frontb}]
At $(4,8)$ apply Theorem~\ref{r6:eight}. At $(4,7)$ use
Corollary~\ref{lp17:both}, taking the reflected column for
the sum and the unsigned column for the difference. For $(5,6)$
use Theorem~\ref{r6:six} with its two orientations. In each
case an input equal to one is allowed. If both inputs are one
the only positive output is two.
\end{proof}

\subsection{Checks on coverage and arithmetic}
\label{r6audit:screen}
The integer inequalities specify supersets of the necessary
domains. The arithmetic procedure checks those supersets, with no
floating point decision on an endpoint. In particular the forward
and reverse tests impose different conditions on the part of $A$
supported at five.

Each rectangle is tiled by disjoint blocks of at most $256$ by
$1024$ entries. A launch of at most $512$ blocks visits at most
$2^{27}$ positions and makes at most $2^{28}$ sign tests.
Thus the unsigned $32$-bit counters suffice. The two list
indices are below $2^{31}$, leaving room for the sign in one
$64$-bit record. The host requires fewer than $500000$ returned
indices per launch, rejects duplicate records and compares the
visit count to the sum of the rectangle areas.
An independent sieve reproduces the $564163$ input primes through
$2^{23}$. On the rectangle $[1,200]\times[1,127]$ the four
orientation and sign modes were checked against direct trial
division, with empty masks. Six further controls include
$2^{64},2^{108},3^{44},7^{33},1000003^5$ and $(2^{50}+13)^2$.
These tests check the implementation. The coverage argument
uses the monotone inequalities and the enumeration by increasing primes.

\section{Reading the product with separate local weights}\label{prod10:sec}

We turn from excluding signatures to bounding the distance between two full integers. The transformation below sends a small difference to a pole whose
orders are even. We choose the frequencies to use that parity. At a dyadic pole we use both first
equations before reading either second layer. At a dyadic zero
of odd order the order of reading depends on the frequency.
In both calculations it matters that the numerator and the
square in the denominator come from the same pair.

\subsection{A bound for the transformed product}

Let $A,C$ be distinct positive integers, respectively $k$-full
and $\ell$-full, where $(k,\ell)$ is $(4,6)$ or $(5,5)$. Set $X=\max(A,C)$, $h=\log_2X$,
$K=|A-C|$, $t=\gcd(A,C)$, $A_0=A/t$, $C_0=C/t$ and
$g=2$ if both reduced entries are odd, $g=1$ otherwise. Recall
\[
 P=4A_0C_0/g^2,\qquad N=(K/t)^2/g^2,\qquad
 L=P+N=(A_0+C_0)^2/g^2.
\]
These are pairwise coprime. In particular $L$ has no prime of
order one. In this section $L$ denotes the square $P+N$.
The upper endpoint of the frequency support is $5$.
We apply the rational comparison directly to the reduced product.
The local gain on the numerator must first repay the term
$\log P$ in the archimedean estimate. The excess will control the
two reduced entries separately. The last step pays for any loss
of fullness on passing to those entries.

\begin{lem}[Two product inequalities]\label{prod10:lemma}
Suppose $P>N$. Use the following constants.
\[
\begin{array}{cc|rrrr}
 k&\ell&r_k&r_\ell&c&V\\\hline
 4&6&.02604&.14107&1.2392&-.22\\
 5&5&.09724&.09724&1.1486&-.30
\end{array}
\]
With $F$ as in Section~\ref{sec:frames}, one has
\begin{equation}\label{prod10:plain}
 r_k\log_2 A+r_\ell\log_2 C<F(N/P)+2c\log_2 K.
\end{equation}
If $t=1$ and $K$ is powerful, put $Q=\prod_{p\text{ odd},\ p^2\Vert K}p$.
Then
\begin{equation}\label{prod10:power}
 r_k\log_2 A+r_\ell\log_2 C<V+F(N/P)+c\log_2 Q.
\end{equation}
\end{lem}

\begin{proof}
Use \eqref{dh:fibre} with numerator $-P$ and denominator $N$.
A rational mark would give $|U|=1$ and $y\in[0,1]$, whereas
$y=-P/N<0$. Thus every mark qualifies for \eqref{dh:ash}.
At each place of each mark the target and weight chosen below
are fixed across its slots. Positive weights occur only over
prime divisors of $P$. The targets are the primitive rows of
Section~\ref{sec:frames} and the profile is common to all twelve
marks. These are the data required by
\cite[Section~2 and Theorem~3.3]{ASH9}. The expression for
$\mathcal A$ in \eqref{dh:ash} gives
$\mathcal A/\log 2=\log_2P+F(N/P)$, since the two square roots
of the quadratic roots can be taken as
$\sqrt{1+P/N}\pm\sqrt{P/N}$.
Use $o=\one_{[1,5)}+\one_{[a,b)}$, where
\[
 (a,b)=(1.25,2.268),\quad (1.311,2.27)
\]
respectively. Put $R=4/5+1/a-1/b$ and
$\lambda=(1/a-1/b)/R$. In particular $4\lambda<c$.
In both cases
$1<b/2<5/4\le a<5/3<2<b<3$.
For a base frequency $1\le u<p$, list the orders at $u,pu,\ldots$
while the frequency is less than five. At two the successive
patterns are $121,111,11,21$, with cuts $b/2,5/4,a$ and any
empty interval omitted. At three the overlapping pairs are
$11,21$ on $[1,a),[a,5/3)$. At $p\ge5$ there is no overlap.
This enumerates the slots for the ordering $a>b/2$ directly.
Write $g_i(d,w)$ for the integral $\mathcal G(w,S_i,1-1/d)$ of Section~\ref{sec:frames}
with the present profile and $S_i$ unchanged. Thus at contact $H$
and derivative valuation at least $H(1-1/d)$ the absolute weight
$Hw$ gives the isolated gain $Hg_i(d,w)$. Write
$s(d,w,v)=3(g_0(d,w)+g_1(d,v))$.

First suppose each positive order on $A_0,C_0$ meets the
corresponding threshold. We use the local calculations in
the proof of Proposition~\ref{dh:prop} separately at each
place. The condition on the third entry there holds because
$L$ is a square. Smaller numerator and pole orders are treated
below, so we need no global fullness condition on $P$ or $N$. At $p\ge5$ on the numerator an
order $j$ on the entry of threshold $i$ gives contact $j/2$
twice at each of the six targets and derivative valuation at
least $j/2-1$ by the proof of Proposition~\ref{dh:prop}.
Use the following weights.
\[
\begin{array}{cc|crr|r}
 k&\ell&i&w&v&s(i/2,w,v)>\\\hline
 4&6&4&.35155&.26712&1.02604\\
 4&6&6&.40593&.30844&1.14107\\
 5&5&5&.38046&.28909&1.09724
\end{array}
\]
The gain is at least $j(1+r_i)$. At poles of orders $2,4$
and at least six the respective losses are bounded by
$8\lambda,4\lambda,0$ in units of $\log p$, by the depth
$j/6$ at pole order $j$. Indeed each of twelve branches loses
at most $\lambda(1-j/6)_+$ at zero weight. On $L$ each positive
order is at least two, giving depth at least one in the tame
chart and hence no loss.

\smallskip\noindent\emph{The ternary contribution.}
At numerator order zero the two-slot patterns are $11,21$
on $[1,a),[a,5/3)$. By Lemma~\ref{prior17:pivot} they save
at least $1/2,1$ in upper units at depth at least $1/2$ and
loss parameter $D\ge1/2$. Hence use
\[
 Q_3=\frac{1/3+1/(3a)-2/5}{2R},\qquad B_3^*=6\lambda-12Q_3.
\]
The translated chart of Proposition~\ref{dh:prop} allows $D=1/2$
except at pole orders two and four, where $D=7/6,5/6$.
In fact at a pole the integral root in \eqref{dh:pole} has
derivative valuation at least $j/6-2$ for pole order $j$.
Translation gives at least $\min(-1/2,j/6-3/2)$ at depth
at least $1/2$. Relative to $B_3^*$ the excess costs are
$12\lambda(D-1/2)$, giving the same allowances
$8\lambda,4\lambda$ as at larger primes.

When $j=v_3(P)>0$, charge a deficit relative to $j(1+r_i)$,
taking $i=\ell$ if $j\ge\ell$ and $i=k$ otherwise. The cubic
lifting in Proposition~\ref{l9:forward} gives six contacts of
each depth $(j-3)/2,(j-1)/2$, after removing short contents
of total order three. At $j=4$, possible here only for $(4,6)$, take zero short weight and
bound the deficit by
\[
 4(1+r_4)-3+3\lambda-6Q_3-9g_1(1.5,.21810).
\]
At $5\le j\le8$ use
\[
 j(1+r_i)-3-3(j-3)g_0((j-3)/2,w)-3(j-1)g_1((j-1)/2,v),
\]
with $(w,v)$ in the following table.
\[
\begin{array}{cc|cccc}
 k&\ell&5&6&7&8\\\hline
 4&6&(.30897,.26712)&(.30897,.29262)&(.35155,.30844)&(.38510,.31927)\\
 5&5&(.31628,.26390)&(.31628,.28909)&(.34731,.30472)&(.38046,.31542)
\end{array}
\]
For $j\ge9$ use the ordinary row $\ell$ on both contacts, giving
deficit at most $9g_0+3g_1-3$ since both depths are at least
$\ell/2$. Every one of these bounds is below $B_3^*$.
Define $\Phi^+$ by the scalar formula following
\eqref{prior17:spec} with the present reciprocal bands, the
ratios $2,3,4$ and $\Gamma$ replaced by its lower bound
$2.41509$. Then $\Phi\le\Phi^+$ and
\[
 E=12\Phi^+/\log 2+(3+B_3^*)\log_2 3
 <1.18611,\quad 1.22675
\]
in the respective cases.

\smallskip\noindent\emph{The dyadic denominator.}
Write $m=v_2(P)$ and $n=v_2(N)$. Count the dyadic deficit $B_2$
after the height on $P$ and the polynomial content, relative
to the required excess on the two reduced entries.
If $n=2$, then $K/t=4u$ with $u$ odd. Thus $P=A_0C_0\equiv1$
modulo four, and $T^2+(-4P/N-2)T+1$ is congruent to $T^2+T+1$
modulo four. Its roots are congruent modulo four to the two
primitive cube roots of unity by simple lifting. Each root has
an unramified square root, since $1+4b'$ admits the square root
$1+2w'$ after solving the separable equation $w'^2+w'=b'$
in an unramified extension. Taking cube roots is also unramified.
Only the content remains, giving $B_2\le-2$.

If $n\ge4$, then $n$ is even and (\ref{dh:pole}) gives
$D\le2/3$. Read both first equations as in Lemma~\ref{up9:pole}.
The residue of the coordinate is a primitive cube root, so
the upper and lower evaluations of the second input have
valuations at least $1,1/2$. Only a lower second layer can lose,
by at most $1/6$ on $[a,2)$. Any third slot has order one.
Consequently
\[
 B_2\le-2+2(1/a-1/2)/R<-1.41,\quad -1.53
\]
respectively.

\smallskip\noindent\emph{The dyadic numerator.}
Suppose $m>0$. The even entry has order $m-2$. Set $H=m/2$,
$d=H-1-\one_{2\nmid m}$. The measured coordinate has contact
$H$ and derivative valuation at least $d$ by Proposition~\ref{dh:prop}.
For normalized weight $w$ put $x=Hwu$, $1\le u<2$, and
$[y]_1=\min(1,\max(0,y))$. The bonus in units of the second
slot is at least $f(u)=[H-2x]_1$ by Lemma~\ref{up9:pivot}.
For $m=7,9$ use instead
\[
 f(u)=
 \begin{cases}
 1+\tfrac12[4x-2d]_1 & 1\le u<b/2,\\
 [H-2x]_1 & b/2\le u<a,\\
 [H-2x]_1+[2x-2d]_1 & a\le u<2 .
 \end{cases}
\]
After transferring lower bounds $v',s'$ on the two
inputs to a first layer with shift $y'$, the increase over the
isolated first estimate is at least
\[
 \min(y'+v',H+s')-\min(y',H).
\]
The shift cancels in this difference. In particular the increase
is nonnegative, and all unused layers retain their isolated
bounds by restriction of kernels. A bound $q$ transfers as
$\min(1,2q)$ upwards and $\min(1,q)/2$ downwards by reduction
modulo two. The improved readings use the exact derivative
valuation in Lemma~\ref{r6f:positive}.

For odd $m=7,9$ the derivative
valuation equals $H-2$. Indeed the logarithmic coefficient of
the square root of $P/N$ has valuation exactly $-2$ by the
odd order, and the factor $1+(z-\delta)/\sqrt{P/N}$ in the
proof after Lemma~\ref{r6f:positive} contributes strictly
higher valuation since the inner ratio has depth $H-1>0$.
The other unit factors have integral derivatives there.

On $[1,b/2)$ the pattern is $121$. Read the middle slot first,
where $2x\le H$. In the notation of Lemma~\ref{r6f:positive}
its two kernels give valuations at least $(2x-d)_+$ on the
second input and $H-2x+(2x-d)_+\ge2$ on the first input.
The latter transfers to $1/2$ below and one above, while
the former transfers to $[4x-2d]_1$ above. Thus the lower
first pivot gains at least $1/2$ since $x\le H-1/2$. The last
first pivot gains at least $[4x-2d]_1$, even if $4x>H$.
Converting to middle units gives the first line.

On $[a,2)$ the pattern is $21$. Read the lower slot first.
The two kernels give at least $(x-d)_+$ on the second input
and $H-x\ge1/2$ on the first. The upper first pivot before
shifting is at least $\min(2x+1,H+[2x-2d]_1)$.
Subtract $\min(2x,H)$. If $2x\ge H$ or $x\le d$ the last
line follows immediately. In the remaining case use
$H-2x+2(x-d)=H-2d\le1/2$. This proves the bonus formula.
For both weights at these two orders, $bw\le1$ gives $2x\le H$
on the first interval, and $2w\le1-1/(2H)$ gives
$x\le H-1/2$ throughout.

Put $B(m,w)=\int_1^2 f(u)\,du/(2Ru^2)$ and
$D_m=\min(3,H/(H-d))$. With $i=\ell$ for $m-2\ge\ell$
and $i=k$ otherwise, we have
\[
 B_2\le(m-2)(1+r_i)+2-ms(D_m,w,v)-6(B(m,w)+B(m,v)).
\]
Here the two extra orders in the height are included explicitly.
The following rows give upper bounds for this expression.
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{(4,6)}&\multicolumn{3}{c}{(5,5)}\\
 m&w&v&B_2<&w&v&B_2<\\\hline
 6&.33144&.23226&-1.92&&&\\
 7&.32034&.24041&-1.92&.31380&.23761&-1.62\\
 8&.35155&.24635&-1.54&.34731&.24348&-1.85\\
 9&.37373&.25173&-1.58&.36509&.24795&-1.91\\
 10&.36308&.25893&-1.58&&&\\
 11&.35874&.26481&-1.49&&&
\end{array}
\]
For $m\ge2\ell$ use $D_m=\ell/2$ instead and take the ordinary
row $\ell$. The basic bonus is nondecreasing with $m$ since
its integrand is $[H(1-2wu)]_1$. At $m=2\ell$ the bounds
are $-1.413,-1.546$ respectively. They persist thereafter
because the rate exceeds $1+r_\ell$. For a check of all numerical
bounds, the calculation integrates each affine piece
$\alpha+\beta u$ against $du/u^2$ by endpoint reciprocals and
a logarithm, enclosing each logarithm by rational series bounds.

To collect the terms, write $\mathcal P$ for the odd primes
dividing $N$ and $\rho(j)=2\lambda(6-j)_+$. For the orders
considered so far, \eqref{dh:ash} now reads
\begin{align*}
 r_k\log_2 A_0+r_\ell\log_2 C_0
 &\le F(N/P)+E+B_2\\
 &\quad+\sum_{p\in\mathcal P}\rho(v_p(N))\log_2 p.
\end{align*}
Here the numerator gains have paid for $\log_2(A_0C_0)$.
The difference $\log_2P-\log_2(A_0C_0)$ and the content
$-\log_2\gcd(N,4)$ are both included in $B_2$.
Combining the dyadic cases so far gives $E+B_2<V$. For
$t=1$ and powerful $K$, either $m$ or $n$ is positive and
all odd poles of order below six come from $Q$ with order
four. This proves \eqref{prod10:power}.

\smallskip\noindent\emph{Removing restrictions on common factors.}
If $m=n=0$, then $v_2(K/t)=1$ and $L$ is an even square.
At zero weight take $D=1$ by the proof of Proposition~\ref{dh:prop}.
The patterns $121,111,11,21$ split at $b/2,5/4,a$
with empty intervals allowed. By Lemma~\ref{prior17:pivot}
they save at least $3/4,1/4,0,1/2$ in lower units.
Thus $B_2\le12(\lambda-Q_2)$ with
$RQ_2=1/2-1/5+1/(2a)-1/b$. We have $E+B_2<2c$,
paid by this single dyadic order of $K/t$.
All odd poles together cost at most $2c$ times the binary
logarithm of the odd part of $K/t$.

It remains to treat a positive order below its threshold in
a reduced entry. Such a prime divides $t$ and cannot be a pole.
Write $e=v_p(P)$ and measure costs in units of $\log_2 p$.
The foregone gain per order of the reduced entry is at most
$1.142$. We show that an extra $9.10$ per affected prime
suffices, including that gain.

For $p\ge5$ we have $1\le e\le5$. At depth $e/2$ the derivative
valuation is at least $e/2-1\ge-1/2$. Zero weight therefore
costs at most $6\lambda+5(1.142)$ in total.

At three write $U^3=z+w$ with $z^2=1-y$, $w^2=-y$.
Choose $\delta=\pm1$ with $\nu(z-\delta)=e$. Then
$\nu(z+w-\delta)=e/2$. For $e=4,5$ the cubic lifting above
gives tame coordinates. For $e=3$, adjoin $\pi^2=-3$ to
the tame field of $z,w$ and substitute $U=\delta+\pi Z$.
The resulting equation
\[
 Z^3-\delta\pi Z^2-Z=(z+w-\delta)/\pi^3
\]
has integral right side and separable reduction. All its roots
lie in an unramified extension of this tame field. Thus for
$3\le e\le5$ an integral row coordinate has derivative valuation
at least $-1$ by Section~\ref{sec:frames}. The excess cost
is at most $12\lambda+5(1.142)-B_3^*$, since $B_3^*$ has
already been included in $E$.

For $e=1,2$ the square-root estimates and the cube equation
give $\nu(\partial U)\ge-1-(1-e/2)_+$, as $U$ is a unit.
Put $r=\nu(1-U)$. If $r>0$ then $\delta=1$ and $r=e/6$.
Indeed $\nu(U^3-1)=e/2<3/2$ forces $r<1/2$, so the cubic
term in the expansion has strictly least valuation. Otherwise
$r=0$. The translated row coordinate is
\[
 \frac{\zeta-\zeta^2 U}{1-U}-1=\zeta^2-1+v,\qquad
 (1-U)v=\zeta-\zeta^2 .
\]
Here $\nu v=1/2-r\ge0$. Differentiating the product of
integral elements modulo integral errors gives
\[
 \nu(\partial v)\ge
 \min\{-1/2-r,\ 1/2-2r-1-(1-e/2)_+\}\ge-4/3,
\]
since $\zeta,\zeta^2$ have derivative valuations at least $-1/2$.
The same bound holds for the coordinate. Dropping the nonnegative
row content and the positive allowance $B_3^*$ leaves a cost of
at most $16\lambda+2(1.142)$.

At two the reduced order is $e-2$. For $3\le e\le5$ we have
$1-y\equiv1\bmod 8$, so $z\in\Q_2$ and $\partial z$ is integral.
The logarithmic rule applied to $w^2=-y$ gives
$\nu(\partial w)\ge e/2-2\ge-1/2$. Cubing a unit at two and
changing to an integral row coordinate preserve this lower bound.
We charge the two additional orders of $P$ and restore the
saving used in $E+B_2<V$. The charge is at most
\[
 6\lambda+3(1.142)+2+1.53<8.815.
\]
For $e=6,7$ the dyadic rows above suffice with at most
$5(.14107-.02604)$ additional charge for a reduced sixth-full
entry. In the remaining case $e=6$ at five against five, take
the ordinary fifth-order row since $H=3$ and $d=2$.
Even without a bonus the deficit is less than
$4(1+r_5)+2-6(1+r_5)<0$, so restoring $1.53$ suffices.

Each of these charges is below $9.10$. Every prime of $t$
occurs to order at least $k$, so the total allowance including
the missing heights is at most
$(9.10/k+r_k+r_\ell)\log_2 t<2c\log_2 t$ when $t>1$.
Adding the costs proves \eqref{prod10:plain}.
\end{proof}

\subsection{Consequences for the output and for arbitrary differences}

The improvement in the coefficient of the odd pole cost
is most visible when the inputs nearly agree. For a powerful
output it forces a large factor of exact second orders. A
related separation holds even when the output has simple
prime divisors.

\begin{thm}[Size of a powerful output]\label{prod10:powerthm}
Use the finite height floors in Appendix~\ref{auxd} for the respective rows. Suppose
the inputs are coprime and $J=A+C$ or $J=|A-C|>0$ is powerful.
Allow also equal inputs for the sum. Then
\[
 J>X^{7/30}\quad\text{at }(4,6),\qquad
 J>X^{3/10}\quad\text{at }(5,5).
\]
For $Q=\prod_{p\text{ odd},\ p^2\Vert J}p$, the following
lower bounds hold at the indicated minimum heights.
\[
\begin{array}{cc|r|rrr}
 k&\ell&h\ge& Q\ (J^2<4AC)& Q\ (J/X\le2^{-58}) & J\ \text{in all cases}\\\hline
 4&6&80&45&655&429025\\
 4&6&82&55&789&622521\\
 5&5&85&411&7703&59336209\\
 5&5&86&461&8663&75047569
\end{array}
\]
The first height in each pair is an input of Appendix~\ref{auxd}.
The second row of each pair uses the corresponding extended
range of Appendix~\ref{auxd}.
\end{thm}
\begin{proof}
Equal coprime inputs have sum two. For $J^2<4AC$ the output
is a difference and $P>N$. Solving $(X-\min(A,C))^2<4AC$
gives $\min(A,C)>X/(3+2\sqrt2)>2^{-2.55}X$.
The calculation leading to \eqref{dh:infty} gives the sharper real correction $6\log_2 x$ with $x^3-3x=2\sqrt2$ and $x\ge2$. Since $(2.087^3-3\cdot2.087)^2>8$ and the cubic is increasing here, $x<2.087$, so $6\log_2 x<6.369$.
With $r=r_k+r_\ell$, \eqref{prod10:power} gives
\[
 \log_2 Q>\frac{r(h-2.55)-V-6.369}{c}.
\]
If $J/X\le2^{-58}$ we have $N/P<2^{-116}$ and
$\log_2\min(A,C)>h-10^{-6}$, using
$-\log(1-x)\le x/(1-x)$. The two cube roots in $F(N/P)$
are bounded by $1.26$ and $2^{-38}$, since $\sqrt{1+x}\le1+x/2$ for $x\ge0$. Hence $F(N/P)<2.001$. This gives
\[
 \log_2 Q>\frac{r(h-10^{-6})-V-2.001}{c}.
\]
Rounding each lower bound for $Q$ up to an odd integer gives
the two columns.
Since $Q^2\mid J$, squaring the second column of bounds for
$Q$ gives the final column. It also applies for $J/X>2^{-58}$
since every listed square is below $2^{h-58}$ in its row.

For $\eta=7/30,3/10$ respectively, the supposition
$J\le X^\eta$ implies $J/X\le2^{-58}$ already at the first
heights. Therefore
\[
 (r-c\eta/2)h<V+2.002,
\]
using $2\log_2Q\le\log_2J$. This fails at $h=80,85$ respectively
and the left sides increase with $h$.
\end{proof}

\begin{cor}[Both orientations]\label{prod10:both}
Use the inputs of Theorem~\ref{prod10:powerthm} and
\cite[Theorem~3.3 and the local pivot rules]{ASH9}. All the
powerful outputs of that theorem satisfy
\[
 Q>2^{-5.646}X^{.110639}.
\]
In particular a family with $Q\le B X^\delta$, $B>0$ and
$\delta<.110639$, has $h<(\log_2 B+5.646)/(.110639-\delta)$.
\end{cor}
\begin{proof}
For $J^2<4AC$ the first lower bound for $\log_2Q$ in the preceding
proof is stronger at $h\ge80$ in both rows. Otherwise put
$P=4AC/g^2$, $N=J^2/g^2$, also for sums. These integers are
coprime and $N>P$ since equality would require equal inputs.
We prove the reciprocal estimate
\begin{equation}\label{rec11:estimate}
 .18392\log_2 N <18.30+(256/77)\log_2 Q .
\end{equation}
This step uses only the comparison for nonrational marks and
the local rules, independently of the product lemma.

\smallskip\noindent\emph{The two fibres.}
Choose $\sigma=1$ for $J=A+C$ and $\sigma=-1$ otherwise,
and put $D=N-\sigma P$. In either case $D$ is a positive
square, namely $(A-C)^2/g^2$ or $(A+C)^2/g^2$, respectively.
Write $f=\sqrt P$, $b=\sqrt{-\sigma D}$, so
$(f+b)(f-b)=\sigma N$. Use \eqref{dh:fibre} at
$y=-(f+b)/(f-b)$ and $1/y$. Their common product polynomial is
\[
 \sigma N(T-1)^4-8(2P-\sigma N)T(T-1)^2+16\sigma NT^2,
 \qquad T=U^6 .
\]
For $\sigma=1$ the parameters are nonreal. For $\sigma=-1$
they are positive reciprocals, one above one. A rational mark
would have $U\in\Q(\sqrt{-3})$, $\bar U=1/U$, and hence
a rational parameter of the form $3r^2$, $r\in\Q$, by the
norm calculation of Lemma~\ref{r6a:rational}. In the real case
rationality forces $f/b\in\Q$. Since $D,N$ are squares, both
parameters $(b\pm f)^2/N$ would then be nonzero rational
squares, a contradiction. Thus all $24$ marks are nonrational.
Take the sum of their single-mark estimates as in
\eqref{dh:ash} over a common splitting field. The product has
leading coefficient of modulus $N$ and content $2^{\min(n,4)}$
for $n=v_2(N)$. Indeed no odd prime can divide both $N$ and
$2P-\sigma N$. If $n>0$, then $n$ is even and $v_2(2P-\sigma N)=1$.

\smallskip\noindent\emph{The real factor.}
For $t\ge1$ define $G(t)\ge2$ by $G^3-3G=2\sqrt t$.
On a fibre with quadratic roots of moduli $r,r^{-1}$,
the real term apart from the leading coefficient and the
constant from the metric is $6\log(r^{1/6}+r^{-1/6})$.
The expression in parentheses is $G((r+r^{-1}+2)/4)$.
For $\sigma=1$, $|y|=1$, so $|T-1|^2=4|T|$ gives
$r+r^{-1}\le6$. For $\sigma=-1$ the larger parameter
is $B=(\sqrt{P/N}+\sqrt{1+P/N})^2\le(1+\sqrt2)^2$.
The two factors are $G(B)$ and $2$ by $T+1/T=2-4y$.
Since $G(2)<2.088$ and $G((1+\sqrt2)^2)<2.2683$ by cubing,
the product is bounded by $4.5366$ in either case.

\smallskip\noindent\emph{The common profile.}
Take the order one on $[1,4)$ raised to two on $[5/4,15/4)$,
with normalized weights $w_0=.43$, $w_1=.31$ at measured
contacts. Put $g_i=\mathcal G(w_i,S_i,2/3)$,
$s=3(g_0+g_1)$. All flags are primitive and rational with the
metric of Section~\ref{sec:frames}. The weights have finite
support. With $R=77/60$, $\lambda=32/77$, the unmeasured
savings per row at two and three are
\[
 Q_2=23/77,\qquad Q_3=5/77 .
\]
Indeed at two the pairs $12,22,21$ split at $5/4,15/8$
with savings $1,2,1$ in upper units at loss parameter one.
At three the pairs $12,21$ split at $5/4$ and each saves one
upper unit for depth and loss parameter at least $1/2$.
Integrate over $1\le z<4/p$ against $dz/(pRz^2)$ using
Lemmas~\ref{prior17:pivot} and~\ref{hot19:pair}. No third
slot has positive mass.

\smallskip\noindent\emph{The odd primes.}
At $p\nmid N$ the two factors $f\pm b$ are units and $f,b$
have integral first coefficients. Indeed $D$ is a square
and every positive odd-prime order of $P$ is at least four.
The unit parameter has integral derivative, while $1-y=2f/(f-b)$
and its reciprocal-fibre analogue have order $v_p(P)/2$
and logarithmic derivative of valuation at least $-1$.
Thus in $U^3=\sqrt{1-y}+\sqrt{-y}$ the square roots have
integral derivatives. Cubing costs at most one at three
and nothing elsewhere. The translated chart in
Proposition~\ref{dh:prop} therefore allows loss parameter
$1/2$ at three on both fibres, with cost per fibre
$b_3=6\lambda-12Q_3$.

For $p^e\Vert N$, $p$ odd, $b/f=\sqrt{1-\sigma N/P}$
lies locally in $\Q_p$ by simple lifting. The parameters have
orders $e,-e$, with $e\ge6$ except for $e=4$ at $p\mid Q$.
At $p\ge5$ the measured contacts have depth $e/2$ and
derivative valuation at least $e/2-1$. Thus they give at least
$es$ for $e\ge6$, with no pole loss. For $e=4$ the measured
loss is at most $12\lambda(1-2/3)=4\lambda$, and the pole
loss is at most $2\lambda(6-4)=4\lambda$.

At three, for $e\ge6$ the measured deficit relative to $es$
is at most $9g_0+3g_1+4\lambda-3<b_3$, including the short
row contents, by the proof of Proposition~\ref{dh:prop}.
The pole costs at most $b_3$. For $e=4$ the two measured
square roots lie in an unramified extension, and the equation
$U^3=\delta+9a$ with $\delta=\pm1$ and $a$ a unit has a root
$U=\delta+3z$ by simple lifting of
$z+3\delta z^2+3z^3=a$. Rotating by the cube roots of unity
gives the same multiplicities at depths $1/2,3/2$.
Tameness bounds the derivative valuation by the depth minus
one from below. Thus the derivative allowance is
$6\lambda((1-1/6)+(1-1/2))=8\lambda$ in place of $4\lambda$.
The pole uses loss parameter $5/6$ by \eqref{dh:pole} and
the translated chart, costing another $4\lambda$ above $b_3$.
The joint savings still apply. This gives an extra $8\lambda$
per prime of $Q$, also at three.

\smallskip\noindent\emph{The prime two.}
Write $B_2$ for the deficit relative to $ns$, including
polynomial content. When $n=0$, $m=v_2(P)\ge6$ and $f\pm b$
are units with derivative valuation at least $-1$.
Hence $1-y$ has order $1+m/2$ and logarithmic derivative of
valuation at least $-1-\one_{2\nmid m}$. The derivative of
$y$ is integral. Those of $\sqrt{1-y}$ and $\sqrt{-y}$ have
valuation at least $(1+m/2)/2-2-\one_{2\nmid m}$ and $-1$,
respectively. Both permit loss parameter one.

When $n=2$, write $b/f=1+2z$. The equation
$z^2+z=-\sigma N/(4P)$ has simple reduction, so $z$ belongs
to an unramified extension. Both $1\pm b/f$ have order one.
Thus $y,1-y$ and their counterparts are unramified units,
again permitting loss parameter one on the two fibres.

For $n\ge4$, $b/f$ is locally rational and $1\pm b/f$
have orders $1,n-1$. Put $k=n-2$. The parameters have orders
$k,-k$. If $k=2$, the measured square root of $1-y$ is
unramified by the same quadratic substitution, and that of
$-y$ has integral derivative by the even order. Use zero
weight. On the pole fibre $T^2+(4y-2)T+1$ reduces to
$T^2+T+1$, so its roots are unramified units and their sixth
roots allow loss parameter one.

If $k\ge4$, the active estimate of Proposition~\ref{dh:prop}
costs at most $12\lambda(1-k/6)_+\le4\lambda$ relative to
$ks$. At $k=4$ the nearer sign $\delta$ to $\sqrt{1-y}$
has difference of order three with derivative valuation at
least two. The other square root has order two and derivative
valuation at least one. Factoring out that root from
$U^3-\delta$ leaves a unit with integral derivative since the
quotient of the two small terms has order one and logarithmic
derivative of valuation at least $-1$. The unramified cube-root
step therefore gives the claimed depth two and derivative
valuation at least one also at this endpoint. At the pole
\eqref{dh:pole} permits loss parameter one since $k$ is even.

Combining terms gives $(s-1)\log_2N\le V+B_2+8\lambda\log_2 Q$
with
\[
 V=\frac{6\log(4.5366)+24\Phi+(6+2b_3)\log3}{\log2},
 \qquad 1.183929<s<1.183930 .
\]
The four upper roundings follow by inserting the scalar formula
of Section~\ref{sec:frames} with $\Gamma>2.41509$.
The file \path{paper/series/v11/Reproduction/dihedral/reciprocal.py}
checks them by rational intervals.
\[
\begin{array}{c|l|r}
 n & B_2\text{ at most} & V+B_2<\\\hline
 0&24(\lambda-Q_2)&17.927333\\
 2&24(\lambda-Q_2)+2s-2&18.295192\\
 4&12(\lambda-Q_2)+4s-4&17.260454\\
 \ge6&16\lambda-12Q_2+2s-4&16.554932
\end{array}
\]
Since $8\lambda=256/77$, this proves \eqref{rec11:estimate}.

\smallskip\noindent\emph{Return to the original inputs.}
We have $J\ge2(\sqrt2-1)X$.
For the difference this follows by solving
$(1-y)^2\ge4y$ for $y=\min(A,C)/X$ in $[0,1]$.
Thus $\log_2 N>2h-2.55$. Applying \eqref{rec11:estimate} gives
\[
 \log_2 Q>\frac{77}{256}\big(.18392(2h-2.55)-18.30\big)
 >.110639h-5.646 .
\]
Taking logarithms of the family bound proves the claim.
\end{proof}

\begin{lem}[Exact finite spacing check]\label{gap:finite}
For each row below, there is no pair of distinct positive integers with $A$ $k$-full, $C$ $\ell$-full, $X=\max(A,C)<2^b$ and $|A-C|^D\le X^3$.
\[
\begin{array}{cc|rrr|r|r|r}
 k&\ell&b&D&L&\# C&\text{signed tests}&\text{hits}\\\hline
 4&6&109&50&94&7\,398\,974&1\,022\,325\,117&0\\
 5&5&91&40&114&4\,521\,865&750\,916\,747&0
\end{array}
\]
\end{lem}
\begin{proof}
In both rows $L^D>2^{3b}$. Starting from $1$, enumerate $C$ by adjoining prime powers of exponent at least $\ell$ in increasing prime order. Every required prime is below $2^{19}$, since $19\ell>b$. Unique factorization gives each integer exactly once. For $1\le j\le L$ compute $T_j=\lceil (j^D)^{1/3}\rceil$ by integer bisection. Test $A=C\pm j$ only if $A>0$ and $T_j\le X<2^b$. Stop when $T_j>C+j$, since $x^{D/3}-x$ is strictly increasing for $x\ge1$.

Remove prime powers through $8192$, rejecting any positive order smaller than $k$. The remaining cofactor has at most eight prime factors with multiplicity, since $8192^9>2^{109}$. If it is $k$-full it must be $1$ or a power of exponent between $k$ and $8$, including the product of two fourth powers. The converse is immediate. After necessary residue tests the program checks exact integer powers. In the parallel implementation division by an odd prime $p$
is tested using $q=A p^{-1}\bmod 2^{128}$ for the current
cofactor $A$. If $pq<2^{128}$ then $pq=A$ by congruence.
Conversely an exact quotient necessarily gives this residue.
The sieve moduli are below $2^{15}$, so a product of two
residues fits in $32$ bits. The trial powers $p^\ell$ are below
$2^{114}$, and $(2^{\lceil109/i\rceil})^i<2^{117}$ for
$4\le i\le8$. Thus the final power tests fit in $128$ bits.

The serial and parallel runs agreed. A separate count, writing $C=m^\ell R$ with all positive orders of $R$ in $[\ell+1,2\ell-1]$, reproduced both totals. Section~\ref{sec:code} identifies the programs.
\end{proof}

\begin{thm}[Separation with common factors]\label{prod10:spacing}
For distinct positive inputs as at the start of this section,
\[
 |A-C|>X^{3/50}\quad\text{at }(4,6),\qquad
 |A-C|>X^{3/40}\quad\text{at }(5,5).
\]
\end{thm}
\begin{proof}
Suppose $K^D\le X^3$ for the corresponding row in Lemma~\ref{gap:finite}. That lemma forces $h=\log_2 X\ge b$, so
\[
 K/X\le 2^{-(1-3/D)b}<2^{-58},\qquad
 \frac NP=\frac{K^2}{4X(X-K)}<2^{-116}.
\]
Thus $P>N$ even if the inputs have a common divisor. The inequality $-\log(1-u)\le u/(1-u)$ at $u=K/X$
gives $\log_2(X-K)>h-10^{-6}$. Since $\sqrt{1+N/P}<1+2^{-117}$,
we get $F(N/P)<6\log_2(1.26+2^{-38})<2.001$. Putting $r=r_k+r_\ell$, the first inequality of Lemma~\ref{prod10:lemma} yields
\[
 r(h-10^{-6})\le r_k\log_2 A+r_\ell\log_2 C
 <2.001+2c\log_2 K\le2.001+6ch/D.
\]
Hence $(r-6c/D)h<2.002$. Yet at $h=b$ the two left sides are
$109(.16711-6(1.2392)/50)=2.006254$ and
$91(.19448-6(1.1486)/40)=2.01929$. Both slopes are positive. This proves Theorem~\ref{frontc}.
\end{proof}

\section{Joint restrictions on the two open signatures}\label{sec:boundary}
Raising either minimum in an open signature leads to one of the exclusions in Theorem~\ref{frontb}. To compare the two signatures, we must also allow a different choice of the distinguished powerful entry in the same triple.

\begin{proof}[Proof of Corollary~\ref{frontd}]
At $(2,4,6)$ any increase of $\mu(A)$ above four gives the excluded $(2,5,6)$, and any increase of $\mu(C)$ above six gives the excluded $(2,4,7)$. At $(2,5,5)$ raising either input minimum to six gives the excluded $(2,5,6)$ after interchanging the inputs if necessary. In particular a unit cannot occupy a high input in either open cell.

Order the three minima of the same unordered triple as $m_1\le m_2\le m_3$. An assignment to $(2,4,6)$ gives $m_3\ge6$, while an assignment to $(2,5,5)$ gives $m_2\ge5$. In both assignments $m_1\ge2$. Those three inequalities give a placement of $(2,5,6)$, an impossibility.

Finally each input at $(2,5,5)$ has a prime of order five. If the input equals $z^e$ with $e>1$, then $e\mid 5$ and $e=5$. Two such inputs would contradict Lemma~\ref{extra:five}, taking the smaller base with negative sign for a difference. Equality of the inputs would force $A=C=1$, whose sum is two. Consequently at least one input has an order not divisible by five. It is at least six and prime to five, proving the last assertion.
\end{proof}

For instance $2^5 3^6$ has the required pattern of orders but gives no witness by itself. The exact minima also show that an example in either cell would violate the proposed bound $\mu(A)+\mu(C)\le9$ with $\mu(A),\mu(C)\ge4$. Conversely, write the two input minima, both at least four, in the order $k\le\ell$. If their sum is at least ten, then either $k=4$ and $\ell\ge6$ or $k\ge5$, including the unit convention. Thus excluding the two open cells is equivalent to that bound for primitive triples with powerful output. The examples in the introduction attain nine.

\subsection{Which orientations survive the local tests?}
Figure~\ref{fig:tower} records the consequences of increasing thresholds. The next table covers all fourth-full and sixth-full inputs. Write $m=v_2(A)$, $n=v_2(C)$ and $h=\log_2\max(A,C)$. Here and in Figure~\ref{fig:cuts} a sum is written with the larger term first. Use the inputs of Proposition~\ref{domains6} to obtain its five rows. Theorem~\ref{frontg} removes the first. For the four rows left by that exclusion we additionally assume the sign-specific comparisons, local readings and finite tests in Section~\ref{sec:v5}. In particular the sum uses $\mathsf S$. The two even rows use Theorem~\ref{thm:even6}. The last also uses Proposition~\ref{prop:evenpole121}. All remaining rows have $A>C$.
\[
\begin{array}{ccc|cc}
 J&m&n&h&\log_2 C\text{ below}\\\hline
 A+C&0&0&[83,126.75)&117.134\\
 A-C&0&0&[83,144.290)&137.852\\
 A-C&5&0&[83,109)&106.978\\
 A-C&0&7&[83,117.80)&111.091 .
\end{array}
\]
For $(2,5,5)$ order $A>C$. Proposition~\ref{domains} gives $h\ge87$ for both signs. With its stated analytic inputs the difference also requires $A>6C$. With all the hypotheses of Theorem~\ref{fronth} the remaining range is $87\le h<148.75$. If $3\mid J$ or $5\mid J$ the upper endpoint falls to $144.06$. These are necessary intervals. Existence inside them remains open.

\begin{figure}[htbp]\centering
\definecolor{cydeep}{RGB}{0,51,119}
\definecolor{asbright}{RGB}{32,111,177}
\definecolor{relative}{RGB}{110,65,154}
\definecolor{amberh}{RGB}{249,212,129}
\definecolor{slateq}{RGB}{225,231,240}
\begin{tikzpicture}[x=.99cm,y=.86cm,font=\sffamily\small,
  rseventile/.style={rounded corners=2.2pt,minimum width=8.8mm,minimum height=7.56mm,
  text=white,font=\sffamily\bfseries,inner sep=0pt},
  rsevenlegend/.style={rounded corners=1.6pt,minimum width=4.9mm,minimum height=4.3mm,
  text=white,font=\sffamily\scriptsize\bfseries,inner sep=0pt}]
\path[use as bounding box] (-1.1,-10.31) rectangle (12.73,2.24);
\node[anchor=west,font=\sffamily\bfseries\large,text=cydeep,inner sep=0pt] at (-1,1.90) {Campana signatures $(2,k,\ell)$};
\node[anchor=east,text=cydeep,font=\sffamily\footnotesize,inner sep=0pt] at (12.48,1.90) {$k\le\ell$};
\draw[cydeep!35] (-1,1.45)--(12.48,1.45);
\node[text=cydeep] at (-.82,.91) {$k\,\backslash\,\ell$};
\foreach \j in {3,...,15}{\node[text=cydeep] at (\j-3,.91) {\j};}
\foreach \i in {3,...,10}{\node[text=cydeep,font=\sffamily\bfseries] at (-.82,3-\i) {\i};}
\node[rseventile,fill=urlgreen] at (0,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (1,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (2,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (3,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (4,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (5,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (6,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (7,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (8,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (9,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (10,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (11,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (12,0) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (1,-1) {$\checkmark$};
\node[rseventile,fill=urlgreen] at (2,-1) {$\checkmark$};
\node[rseventile,fill=amberh,text=cydeep] at (3,-1) {H};
\node[rseventile,fill=TealBlue!78!black] at (4,-1) {S};
\node[rseventile,fill=asbright] at (5,-1) {$\bigstar$};
\node[rseventile,fill=asbright] at (6,-1) {$\times$};
\node[rseventile,fill=asbright] at (7,-1) {$\times$};
\node[rseventile,fill=asbright] at (8,-1) {$\times$};
\node[rseventile,fill=asbright] at (9,-1) {$\times$};
\node[rseventile,fill=asbright] at (10,-1) {$\times$};
\node[rseventile,fill=asbright] at (11,-1) {$\times$};
\node[rseventile,fill=asbright] at (12,-1) {$\times$};
\node[rseventile,fill=amberh,text=cydeep] at (2,-2) {H};
\node[rseventile,fill=relative] at (3,-2) {$\bigstar$};
\node[rseventile,fill=TealBlue!78!black] at (4,-2) {S};
\node[rseventile,fill=asbright] at (5,-2) {$\bigstar$};
\node[rseventile,fill=asbright] at (6,-2) {$\times$};
\node[rseventile,fill=asbright] at (7,-2) {$\times$};
\node[rseventile,fill=asbright] at (8,-2) {$\times$};
\node[rseventile,fill=asbright] at (9,-2) {$\times$};
\node[rseventile,fill=asbright] at (10,-2) {$\times$};
\node[rseventile,fill=asbright] at (11,-2) {$\times$};
\node[rseventile,fill=asbright] at (12,-2) {$\times$};
\node[rseventile,fill=asbright] at (3,-3) {$\bigstar$};
\node[rseventile,fill=asbright] at (4,-3) {$\times$};
\node[rseventile,fill=asbright] at (5,-3) {$\times$};
\node[rseventile,fill=asbright] at (6,-3) {$\times$};
\node[rseventile,fill=asbright] at (7,-3) {$\times$};
\node[rseventile,fill=cydeep] at (8,-3) {$\bigstar$};
\node[rseventile,fill=cydeep] at (9,-3) {$\times$};
\node[rseventile,fill=cydeep] at (10,-3) {$\times$};
\node[rseventile,fill=cydeep] at (11,-3) {$\times$};
\node[rseventile,fill=cydeep] at (12,-3) {$\times$};
\node[rseventile,fill=cydeep] at (4,-4) {$\bigstar$};
\node[rseventile,fill=cydeep] at (5,-4) {$\times$};
\node[rseventile,fill=cydeep] at (6,-4) {$\times$};
\node[rseventile,fill=cydeep] at (7,-4) {$\times$};
\node[rseventile,fill=cydeep] at (8,-4) {$\times$};
\node[rseventile,fill=cydeep] at (9,-4) {$\times$};
\node[rseventile,fill=cydeep] at (10,-4) {$\times$};
\node[rseventile,fill=cydeep] at (11,-4) {$\times$};
\node[rseventile,fill=cydeep] at (12,-4) {$\times$};
\node[rseventile,fill=cydeep] at (5,-5) {$\times$};
\node[rseventile,fill=cydeep] at (6,-5) {$\times$};
\node[rseventile,fill=cydeep] at (7,-5) {$\times$};
\node[rseventile,fill=cydeep] at (8,-5) {$\times$};
\node[rseventile,fill=cydeep] at (9,-5) {$\times$};
\node[rseventile,fill=cydeep] at (10,-5) {$\times$};
\node[rseventile,fill=cydeep] at (11,-5) {$\times$};
\node[rseventile,fill=cydeep] at (12,-5) {$\times$};
\node[rseventile,fill=cydeep] at (6,-6) {$\times$};
\node[rseventile,fill=cydeep] at (7,-6) {$\times$};
\node[rseventile,fill=cydeep] at (8,-6) {$\times$};
\node[rseventile,fill=cydeep] at (9,-6) {$\times$};
\node[rseventile,fill=cydeep] at (10,-6) {$\times$};
\node[rseventile,fill=cydeep] at (11,-6) {$\times$};
\node[rseventile,fill=cydeep] at (12,-6) {$\times$};
\node[rseventile,fill=cydeep] at (7,-7) {$\times$};
\node[rseventile,fill=cydeep] at (8,-7) {$\times$};
\node[rseventile,fill=cydeep] at (9,-7) {$\times$};
\node[rseventile,fill=cydeep] at (10,-7) {$\times$};
\node[rseventile,fill=cydeep] at (11,-7) {$\times$};
\node[rseventile,fill=cydeep] at (12,-7) {$\times$};
\begin{scope}[font=\sffamily\footnotesize]
\node[anchor=west,align=left,text=cydeep] at (-.23,-5.73) {$\bigstar$\enspace First exclusion for\\each comparison.\\[5pt]Raising the orders\\preserves exclusion.};
\node[rsevenlegend,fill=TealBlue!78!black] at (0.00,-7.22) {S};
\node[anchor=west,text=cydeep] at (.36,-7.22) {Rational with $\mathsf S$};
\draw[cydeep!35] (-1,-7.71)--(12.48,-7.71);
\node[rsevenlegend,fill=cydeep] at (-0.74,-8.27) {$\times$};
\node[anchor=west,text=cydeep] at (-0.40,-8.27) {Cyclic exclusion};
\node[rsevenlegend,fill=asbright] at (-0.74,-9.05) {$\times$};
\node[anchor=west,text=cydeep] at (-0.40,-9.05) {Rational exclusion};
\node[rsevenlegend,fill=relative] at (-0.74,-9.83) {$\times$};
\node[anchor=west,text=cydeep] at (-0.40,-9.83) {Relative exclusion};
\node[rsevenlegend,fill=urlgreen] at (5.88,-8.27) {$\checkmark$};
\node[anchor=west,text=cydeep] at (6.21,-8.27) {Known example};
\node[rsevenlegend,fill=amberh,text=cydeep] at (5.88,-9.05) {H};
\node[anchor=west,text=cydeep] at (6.21,-9.05) {Global height bound};
\end{scope}
\end{tikzpicture}
\caption{The order relation on signatures. A star denotes the first excluded case in the indicated comparison family. Blue cells indicate separate cyclic exclusions, shown as conditional comparison data only. A cross also follows by increasing one or both thresholds from an excluded pair. The two amber cells remain open.}\label{fig:tower}
\end{figure}

\begin{figure}[htbp]\centering
\definecolor{inkeleven}{RGB}{0,46,101}
\definecolor{goldel}{RGB}{207,137,24}
\definecolor{paleel}{RGB}{202,218,236}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\footnotesize,text=inkeleven]
\node[anchor=west,inner sep=0pt,font=\sffamily\small\bfseries] at (0,12.10) {Height intervals by placement};
\node[anchor=east,inner sep=0pt] at (13.34,12.10) {$h=\log_2\max(A,C)$};
\draw[inkeleven!40](0,11.75)--(13.34,11.75);
\foreach \t in {80,90,100,110,120,130,140,150}{
 \pgfmathsetmacro\xx{4.24+(\t-80)*.103}
 \draw[inkeleven!13](\xx,1.72)--(\xx,11.10);
 \node at (\xx,11.38) {\t};}
\node[anchor=west,inner sep=0pt] at (0,11.38) {Inputs and sign};
\node[anchor=east,inner sep=0pt] at (13.34,11.38) {Limit};
\foreach \y/\desc/\start/\now/\signed in {
10.70/{(4,6)\ \ C-A,\ m=0}/86/106/1,
10.02/{(4,6)\ \ C+A,\ m=0}/86/115.290/1,
9.34/{(4,6)\ \ C+A,\ m=5}/86/98.125/1,
8.66/{(4,6)\ \ A+C,\ n=0}/83/141.22/126.75,
7.98/{(4,6)\ \ A-C,\ m=n=0}/83/144.290/0,
7.30/{(4,6)\ \ A-C,\ m=5}/83/114/109,
6.62/{(4,6)\ \ A+C,\ n=7}/83/121.65/1,
5.94/{(4,6)\ \ A-C,\ n=7}/83/121/117.80,
5.27/{(4,7)\ \ A+C}/94.137/127.5/1,
4.04/{(5,5)\ \ A-C,\ r=1}/90/105/1,
3.25/{(5,5)\ \ A-C,\ r=2}/90/103/1,
2.22/{(5,5)\ \ \text{other cases}}/87/149.296/148.75}{
 \pgfmathsetmacro\lx{4.24+(\start-80)*.103}
 \pgfmathsetmacro\rx{4.24+(\now-80)*.103}
 \node[anchor=west,inner sep=0pt] at (0,\y) {$\desc$};
 \fill[paleel](\lx,\y-.104) rectangle (\rx,\y+.104);
 \ifdim\signed pt=0pt \let\mx\rx
 \else\ifdim\signed pt=1pt \let\mx\lx
 \else\pgfmathsetmacro\mx{4.24+(\signed-80)*.103}
 \node[anchor=south,inner sep=1pt,font=\sffamily\tiny] at (\mx,\y+.10) {\signed};
 \fi\fi
 \let\gx\lx
 \ifdim\y pt>10.6pt
  \node[anchor=west,inner sep=0pt,text=TealBlue!80!black,font=\sffamily\bfseries\footnotesize] at (\rx+.14,\y) {Excluded without $\mathsf S$};
 \fi
 \fill[goldel!85](\gx,\y-.104) rectangle (\mx,\y+.104);
 \draw[inkeleven,line width=.7pt](\rx,\y-.155)--(\rx,\y+.155);
 \fill[inkeleven](\lx,\y) circle (1.15pt);
 \node[anchor=east,font=\sffamily\footnotesize\bfseries,inner sep=0pt] at (13.34,\y) {\now};}
\node[anchor=west,inner sep=0pt] at (0,4.62) {$(4,7)\ \ A-C$};
\node[anchor=west,inner sep=0pt,text=TealBlue!75!black,font=\sffamily\bfseries\footnotesize] at (4.24,4.62) {Excluded in both columns};
\draw[inkeleven!40](0,1.58)--(13.4,1.58);
\fill[goldel!85](0,1.02) rectangle ++(.4,.18);
\node[anchor=west,inner sep=0pt] at (.55,1.11) {Remains after the tests};
\fill[paleel](6.5,1.02) rectangle ++(.4,.18);
\node[anchor=west,inner sep=0pt] at (7.05,1.11) {Removed by comparisons or tests};
\fill[inkeleven](.18,.57) circle (1.15pt);
\node[anchor=west,inner sep=0pt] at (.55,.57) {Lower endpoint included};
\draw[inkeleven,line width=.7pt](6.70,.45)--(6.70,.69);
\node[anchor=west,inner sep=0pt] at (7.05,.57) {Upper endpoint excluded};
\end{tikzpicture}
\caption{Selected conditional intervals from Appendix~\ref{auxd}, updated by Theorems~\ref{frontg}, \ref{fronth} and Sections~\ref{sec:v5} and~\ref{sec:evens6}. The right column gives the drawn endpoints. Interior labels mark the revised cuts. The three $(4,6)$ differences with $A>C$ are shown separately. At $(5,5)$, $r$ counts primes of order at least six in $AC$ for a difference with $A\le6C$. Proposition~\ref{domains} excludes the short differences shown here under its stated analytic inputs.}\label{fig:cuts}
\end{figure}

\section{Mixed powers and the remaining orientation}\label{sec:mixed}
For a perfect power, every prime order is a multiple of the
exponent. At two this restriction removes two of the five
rows for $(2,4,6)$. The remaining output test is independent
of the bounds and searches used to select the orientation.

\begin{lem}[Output of a fourth power minus a sixth power]\label{v8:exactpowers}
Let $a,b$ be coprime positive integers with $a^4>b^6$. Then
$J=a^4-b^6$ is not a square. If $J$ is powerful,
\cite[Corollary~7.3]{Beal9} implies that $v_p(J)=2$ for some
odd prime $p$. Both assertions hold for either parity.
\end{lem}
\begin{proof}
The nonsquare assertion is the case $e=4$ of Zelator's
theorem \cite[Theorem~4.1]{zelator12}. Indeed $J=x^2$
would give $x^2+b^6=a^4$ with $x,b,a>0$, and a common
prime of $x,b$ would divide $a$. For odd $a,b$ one can
also see the reduction directly. The even integer $x$
is smaller than $a^2$, and the two odd factors
$a^2-x,a^2+x$ of $b^6$ are coprime since their greatest
common divisor divides $2a^2$. They would be distinct
sixth powers $u^6,v^6$, contrary to
$u^6+v^6=2a^2$ and \cite[Proposition~3.2]{zelator12}.

Now $J+b^6=a^4$ is primitive. If $J$ were cube-full,
two entries of the triple would have to contain primes
of exact order three by \cite[Corollary~7.3]{Beal9}.
Neither $a^4$ nor $b^6$ can supply one. A powerful $J$
therefore has an order exactly two. If either input is even
then $J$ is odd. Otherwise $a^4\equiv b^6\equiv1\bmod8$,
so two cannot have order two in $J$.
\end{proof}

We now restrict the input exponents and apply the lemma only
to the orientation that survives.

\begin{proof}[Proof of Corollary~\ref{fronte}]
Set $A=a^r$, $C=b^s$. The inputs are coprime, with $\mu(A)\ge r$, $\mu(C)\ge s$. For $r=4$ and $s\ge7$ use the $(2,4,7)$ exclusion. For $r\ge5$ and $s\ge6$ use $(2,5,6)$. If $r=s=5$ and the bases differ, order the bases and apply Lemma~\ref{extra:five} with the smaller base of either sign. If the bases agree, coprimality gives two units, and their only positive output is two.

It remains to consider $A=a^4$, $C=b^6$. If $J$ is powerful,
Lemma~\ref{hyp:extra} forces the difference $A-C>0$ and odd
bases.

By Lemma~\ref{v8:exactpowers}, the remaining powerful
$J$ is nonsquare and has an odd prime of order two. It
cannot equal $z^t$ with $t\ge3$, since such a power is
cube-full. This proves the corollary.
\end{proof}

\begin{rem}[Local form of a possible exceptional difference]
For odd coprime $a,b$ with $a^4>b^6$, write $a^2\pm b^3=2^{e_\pm}u_\pm$ with $u_\pm$ odd. Every common prime of the two factors divides both $2a^2$ and $2b^3$. Their sum is twice an odd square, so one dyadic order is one and the other is at least two. Thus $\gcd(u_+,u_-)=1$, and $a^4-b^6$ is powerful if and only if both odd parts are powerful. The factor of dyadic order one alone therefore gives no contradiction. The exact minima in Corollary~\ref{frontd} also imply $\mu(a)=\mu(b)=1$ for any exceptional difference, since $\mu(a^4)=4$ and $\mu(b^6)=6$.
\end{rem}

\section{A signed application of the counted Witt comparison}
\label{sec:signed-witt}

The two remaining signatures admit effective upper bounds without a
spectral height comparison. They are much larger than the cutoffs
needed for an exhaustive search. We use the polynomial method of
Alp\"oge, Anonymous and Claude \cite{wc:aac}, in the two-column
form of Pineda Montoya \cite{wc:merged}. Put $T_0(u)=u$ and
$T_{j+1}(u)=2^{T_j(u)}$. An immediate consequence of
\texttt{campana245Merged} in the combined proof is
$M<T_3(52.017)$ for both signatures, where $M$ is the largest entry.
Indeed, six-full implies five-full and five-full implies fourth-full.

The numerical improvement in \cite{wc:merged} comes from counting
the variables of the enlarged system and packing the two direct
columns. For $(2,4,5)$ the successive arguments are $53.754$,
$52.280$ and $52.017$. We use the specialization with the arithmetic
input supplied. The implication with an uninstantiated
\texttt{Counted} parameter would not suffice.
Throughout this section $\log$ is natural.

The key choice here is the order assigned to the second column.
A term with a carry already contains at least one determinant.
This lets us spread the required order over $t-1$ factors and
use a pure power in that column. When the powerful term is large,
we can put it in the second column and use a shorter auxiliary power.

\begin{prop}[Signed Witt bounds]\label{prop:signed-witt}
Use the counted prime vanishing theorem
\texttt{System.primeCounted} of \cite{wc:merged}, with its
\texttt{Counted} input from \cite{wc:aac,wc:merged}.
Let three positive pairwise coprime integers form a weak sum,
in any order, and let $M$ be their maximum. Then
\[
\begin{array}{c|c}
 \text{signature}&\text{upper bound}\\ \hline
 (2,4,5)\ \text{and hence }(2,4,6)& M<T_3(51.973987)\\
 (2,5,5)& M<T_3(51.962751).
\end{array}
\]
Write $J$ for the term with threshold two. At $(2,5,5)$ the
stronger bound $M<T_3(51.954778)$ holds if $J\ge M^{.971}$.
No reflection rule or computational search for integer solutions
is used.
\end{prop}

\begin{proof}
For one row and two slots the counted criterion has the following
consequence. If the arithmetic conditions and the height budget
below hold, there is a prime $p>k$ outside the prime divisors of
the forbidden integer such that every admissible polynomial
vanishes at the Witt lift of the point. Admissibility requires
the ordinary and weighted degree bounds and membership in each
column space. For a column $D_0$ of multiplicity $b$ this space
contains sums of the zeroth slot of $D_0$ raised to $bp$, $r_0^p$
and $r_1$, each multiplied by a polynomial of ordinary slot degree
at most $k$. Here $r_0,r_1$ are the relation slots.

Write $H=\log M$, and suppose $H\ge2^{32}$. Order the entries
as $x_0,x_1,x_2$, with thresholds $m_0,m_1,m_2$ and
$h_i=\log x_i$. We take
$\varepsilon x_0+x_1=x_2$ with $\varepsilon=\pm1$.
Except in the last row, choose $x_2$ as the larger of the two
terms with threshold at least four, so $x_2\ge M/2$, and set
$x_1=J$. In the last row choose $x_2=J$ and let $x_1$ be the
larger of the two five-full terms. The third and fourth rows
are used for $J<M^{.971}$ and $J\ge M^{.971}$, respectively.
{\small
\[
\begin{array}{c|rrrrrrr}
(m_0,m_1,m_2)&t&q_2&S_0&k&W&\eta&a\\\hline
(4,2,5)&40&31&124&1865&80.898&0&20\\
(5,2,4)&40&29&116&1865&80.935&.00315&20\\
(5,2,5)&20&15&60&1130&40.9488&.0054&21\\
(5,5,2)&15&7&48&1077&30.7501&0&21
\end{array}
\]}
For $i=0,1$ put $G_i=t-t/m_i$, both positive even integers.
In each row $q_2/(t-1)\le1-1/m_2$.

\paragraph{The arithmetic data}
Use the monomials $U_i=\prod_{e=m_i}^{2m_i-1}X_{i,e}^{e}$.
An integral point giving $U_i=x_i$ exists since each exponent
$r\ge m_i$ is $qm_i+e$ with $q\ge0$ and $m_i\le e<2m_i$.
Take positive coordinates and set unused ones to one.
The sole relation and the two columns, of multiplicities two and
one respectively, are
\[
 \varepsilon U_0+U_1-U_2,\qquad
 P=U_0^{G_0/2}U_1^{G_1/2},\qquad
 Q=U_2^{q_2}.
\]
The sign occurs only in the relation. Each column has a positive
value at the chosen point and the values are coprime. The coefficients
have absolute value at most one. Each $U_i$ has degree $m_i(3m_i-1)/2\le35$.
Substitution in the table gives
$(G_0\deg U_0+G_1\deg U_1)/2<k$ and $q_2\deg U_2<k$.
The number of variables after enlargement is
$a=\sum_i m_i+1+4\cdot1\cdot2$.

Take height $S_0H$, forbidden integer $p_0!\,x_0x_1x_2$ with
$p_0=2^{24}$, and weights equal to the coordinate logarithms
divided by $S_0H$. The logarithms of coordinates and column
values are at most $S_0H/4$. Indeed,
\[
 \frac{G_0+G_1}{2}\le S_0/4,\qquad
 q_2\le S_0/4 .
\]
Since $\log(p_0!)\le p_0\log p_0<H$, the forbidden integer
costs less than $4H$. Put
\[
 \gamma=\frac{WH-G_0(H-h_0)-(G_1+t\eta)(H-h_1)}{S_0H}.
\]
This is nonnegative. The excess needed in the height criterion is
\[
 \frac{2\log P+\log Q}{H}-S_0\gamma
 =G_0+G_1+q_2-W
   +t\eta(1-h_1/H)-q_2(1-h_2/H).
\]
In the first three rows the final loss is at most $31/H$.
The penultimate term is nonnegative and in the third row is
at least $.029t\eta$. In the fourth row the loss is at most
$.029q_2$. The table now gives a strict lower bound of $S_0/k$
in each case.

\paragraph{Orders and the two degree bounds}
The forbidden integer ensures $p>p_0$. Define
\[
 (\lambda_0,\lambda_1,\lambda_2)
 =\left(\frac{G_0}t,\frac{G_1}t+\eta,\frac{q_2}{t-1}\right),
 \qquad b_i=\lceil p\lambda_i\rceil .
\]
Let $s=\sum_i b_i$, $D=p+\lfloor s/2\rfloor$ and
$d_i=b_i$ except that $d_1$ increases by one when $s$ is
even. Then $d_i\le p$, $2D+1=2p+\sum_i d_i$ and $D>2p$.
The parameters give
\[
 t(D+1)<t(1+\tfrac12\textstyle\sum_i\lambda_i)p+5t/2\le Wp .
\]

Write $(x,x'),(y,y'),(z,z')$ for the two Witt coordinates of
$\varepsilon U_0,U_1,U_2$ as polynomials in the coordinate slots
over $\overline{\mathbb F}_p$. In this paragraph $x,y,z$ are
polynomials. For odd $p$, Witt negation changes both signs, by the
ghost polynomials over $\mathbb Z$ and reduction modulo $p$.
Let $c$ be the reduction of $((X+1)^p-X^p-1)/p$.
For $E=D,D+1$ use pairs $A,B$ satisfying
\[
 \deg A\le E-d_1,\quad \deg B\le E-2p,\quad
 X^{d_0}\mid A,\quad (X+1)^{d_2}\mid A+cB .
\]
With $[A]_E=y^EA(x/y)$ and the same convention for $B$, form
\[
 F=[A]_E+[B]_{E-2p}(y^px'-x^py').
\]
Assign weights $1/p,1$ to the two slots of each variable.
Their logarithmically weighted versions use the coordinate weights
above as multipliers. For monomials with degree bounds $u/p,v/p$
at the first slot and $u,v$ at the second, where $u,v\le R$,
the degree of $F$ is at most
\[
 \frac{ER-d_0(R-u)-d_1(R-v)}p .
\]
Indeed the first term has at least the indicated powers of both
bases. The determinant supplies $p$ units of each base degree.
In particular $F^t$ has logarithmically weighted degree at most
$\gamma$ using $(R,u,v)=(H,h_0,h_1)/(S_0H)$.
We first work in the formal six-variable ring on the three pairs,
then substitute the coordinate polynomials. In the formal ring use
ordinary slot weights $u/p,u$ on the first pair, $v/p,v$ on the
second and $w/p,w$ on the third, where $(u,v,w)$ are the degrees
of $U_0,U_1,U_2$. These bound the degrees after substitution.

\paragraph{Membership in both column spaces}
We spell out the divisibility checks because the new parameters are
not among the rows formalized in \cite{wc:merged}. For a factor $g$
in the zeroth slot belonging to exponent $e$ of $U_i$, the two
coordinates are divisible by $g^e$ and $g^{p(e-1)}$ respectively,
by the Witt multiplication formula. In a term with $j$ determinants
the direct order for $i=0,1$ is at least
\[
 e(t-j)d_i+jp(e-1)\ge epG_i
\]
since $eG_i\le t(e-1)$. The supports are disjoint before imposing
the relation. The product of these divisors is $P^{2p}$ on the
zeroth slots, and division by this monomial does not increase degree.

The following modification is needed only for $(m_0,m_2)=(5,4)$.
Write a term of the expanded $F^t$ as a scalar multiple of
$x^r y^s (x')^j(y')^l$. We have
\[
 r/p\ge (t-j-l)d_0/p+l\ge32-4j/5,
 \quad \beta=s/p+l\ge20+40\eta+(j+l)(1/2-\eta).
\]
Replace $q=\lfloor r/p-(32-4j/5)\rfloor$ blocks $x^p$ by $z^p-y^p$.
The resulting polynomial $F_*$ is congruent to $F^t$ modulo
$r_0^p=(x+y-z)^p$. Every new term retains the required direct
orders since $e(r/p-q)+j(e-1)\ge32e$ for $e\ge5$,
and the second base is unchanged or gains factors.
Its logarithmically weighted degree is still at most $\gamma$ since
the remaining first and second base weights in units $h_i/(S_0H)$
are at least $32,20+40\eta$. Let $N_*=tE/p=r/p+j+\beta$. The ordinary degree is at most
\[
 35N_*-30\beta-13q
 =22N_*+13(r/p-q+j)-17\beta
 \le22W+13(33+j/5)-17\beta .
\]
Here moving each block replaces weight $35$ by at most $22$.
For $j\ge1$ the last expression is below $1865$, since after
inserting the lower bound for $\beta$ it decreases with $j$.
For $j=0$ and $q\ge28$ the first expression is at most
$35W-30(20+40\eta)-13\cdot28<1865$.
For $j=0$ and $q\le27$ one has $r/p<60$, whereas
$N_*\ge t(1+\sum_i\lambda_i/2)-20/p>80.93$. Hence $\beta>20.93$, which
again suffices in the last expression.

For the other three rows put $F_*=F^t$. Their respective
bounds are $22W-17G_1$, $35W-30(G_1+t\eta)$ and $35W$, each below $k$.
Thus $F_*$ belongs to the direct column space in all cases.

For the other column write $r_0,r_1$ for the two slots of the relation.
Let $C_p(V,W)$ be the homogeneous carry
$((V+W)^p-V^p-W^p)/p$ reduced modulo $p$.
In these conventions
$r_1=x'+y'-C_p(x,y)-z'+C_p(z,r_0)$ since
$C_p(x+y,-z)=-C_p(z,r_0)$.
Put $L=[B]_{E-2p}$ and
$N=([A]_E+C_p(x,y)y^pL)/(x+y)^{d_2}$.
The divisibility at $-1$ ensures $N$ is a polynomial.
It has the factor $y^{d_1}$ because both summands in the numerator
do and $x+y$ is coprime to $y$ in the binary polynomial ring.
The Witt addition formula gives $F=\Psi_{\rm W}(r_0)+r_1Ly^p$ with
\[
 \Psi_{\rm W}(Z)=(Z+z)^{d_2}N+
 L\big(y^p(z'-C_p(z,Z))-(Z+z)^py'\big).
\]
Modulo $r_0^p,r_1$ our test polynomial equals
$\sum_{h<p}[Z^h]\Psi_{\rm W}^t\,r_0^h$.
We first check divisibility, then bound the multipliers of the relations.

Consider a factor $g$ in $U_2$ with exponent $e$. In the coefficient
of $Z^h$ for $h<p$, a term of $\Psi_{\rm W}^t$ with $j$ determinants has
$b=(t-j)d_2$ moving base factors. If it contains a carry,
then $j\ge1$. A carry at degree $l$ contributes $z^{p-l}$
and gains $p$ over the ordinary determinant bound before
charging $el$. The $g$-order is thus at least
\[
 eb+jp(e-1)+p-eh\ge ep\big((t-j)\lambda_2
                   +(j-1)(1-1/e)\big)\ge epq_2.
\]
The last inequality follows from
$\lambda_2\le1-1/m_2\le1-1/e$ and $(t-1)\lambda_2=q_2$.

Without a carry the determinant is constant modulo $Z^p$.
Frobenius leaves at least $p\lfloor b/p\rfloor$ powers of $z$.
For $j=0$ this is at least $pq_2$. For $j\ge1$,
\[
 \lfloor b/p\rfloor\ge q_2-\lceil(j-1)\lambda_2\rceil,
 \qquad
 \lceil(j-1)\lambda_2\rceil
 \le j-1-\lfloor(j-1)/m_2\rfloor\le j(1-1/e).
\]
Including the $j$ determinants gives order at least $epq_2$.
Multiplying over the factors yields the required $Q^p$.

For $(m_0,m_2)=(5,4)$ or $(5,2)$ use normal forms in the formal ring.
Eliminate $x'$ by $r_1$, then divide by the monic polynomial
$r_0^p=x^p+y^p-z^p$ in $x$. This gives a unique remainder modulo
$(r_1,r_0^p)$, since $r_1$ is monic linear in $x'$ and $r_0^p$
does not involve $x'$. Neither step increases slot degree, as
$x'$ and $x^p$ both have weight $35$ and the other terms in the
two relations have weight at most $35$. Applied to $F_*$ this
gives relation multipliers and a remainder of degree at most $k$.
The same remainder is obtained from the low coefficients above.
They contain no $x'$, and reducing powers of $x$ adds only powers
of $z$ and $y$. Hence their proved $Q^p$ divisibility survives
term by term after substitution.

For the other two placements $u\le w=35$.
Give $Z$ degree $35/p$. The first term in $\Psi_{\rm W}$ has degree at most
\[
 (uE+(35-u)d_2-(u-5)d_1)/p
\]
by the factor $y^{d_1}$ in $N$. The second term has degree at most
$u(E-2p)/p+40$, as does $r_1Ly^p$. Multiplying the first bound
by $t$ gives at most $22W+13(32+40/p_0)-17G_1$ for $(4,5)$
and $35W-30(G_1+t\eta)$ for $(5,5)$, both below $k$.
Multiplying the second by $t$ gives $u(W-2t)+40t$ as an upper bound,
also below $k$. Substituting $r_0$ for $Z$ does not increase degree.
Separating terms involving $r_1$ or $r_0^p$ in $F^t$ therefore
leaves multipliers of degree at most $k$. In every case the
remaining quotient by the monomial $Q^p$ has degree at most $k$.
This proves membership in the second column space by the relation
generators in \cite[\texttt{RelationsExtra.lean}]{wc:merged}.

\paragraph{Contradiction and cost}
The determinant lemma \cite[\texttt{Determinant334.lean},
\texttt{exists\_pair}]{wc:merged} applies with degrees
$D-d_1,D-2p$. Their sum plus one is $d_0+d_2$, the latter degree
is positive, their difference is at least $p$, and
$c'=(X+1)^{p-1}-X^{p-1}$. It supplies two such pairs in the
successive degrees whose values $A(u)+B(u)v$ cannot both vanish
for $u(u+1)\ne0$, for any $v$. Use $u=x/y$ and
$v=(y^px'-x^py')/y^{2p}$ at the arithmetic point.
The forbidden integer excludes $y=0$, $u=0$ and $u=-1$.
The modifications leave these values unchanged since $r_0=0$ at the point.
Thus the two tests cannot both vanish, contradicting the
conclusion of the counted criterion whenever its height threshold
is reached.

Finally the estimate \texttt{groupedCost} in
\cite[\texttt{RefinedCost.lean}]{wc:merged} bounds that threshold
by $2^J$ with the following binary lengths for the two inner factors.
\[
\begin{array}{rr|rr|r|c}
 a&k&b_V&b_Y&J&\log_2(J+1)\text{ below}\\\hline
20&1865&355325&6312&4423122518654859&51.973987\\
21&1130&350912&5942&4388806829550033&51.962751\\
21&1077&348799&5907&4364619109729807&51.954778
\end{array}
\]
The two lengths are those of $X^{36c_0+30}$ and
$128\cdot 8\cdot81(2c_0)^4X^{64}$ with
$X=2000k^8+2$, $c_0=5a$. The script \path{signed_witt_v6.py}
checks the integer substitutions and encloses the final logarithms
by setting $z=(y-1)/(y+1)$ after binary scaling to $1\le y\le2$.
The first 24 odd powers give
\[
 0\le \log y-2\sum_{i=0}^{23}\frac{z^{2i+1}}{2i+1}
 \le\frac{2z^{49}}{49(1-z^2)}.
\]
The upper bound follows by replacing each remaining denominator by $49$.
Consequently $H<2^J$, which also covers $H<2^{32}$.
Since $\log_2 M<2^{J+1}$, the stated bounds follow.
\end{proof}

This proves Proposition~\ref{frontf}.
The previous signed bounds had arguments $51.974404$ and
$51.963420$, with $k=1869$ and $1134$, respectively.
The new parameters permit the additional distinction by the
size of the powerful term. The new signed specialization has not been formalized. The combined Lean
check in \cite{wc:merged} concerns the earlier constants. The new
bounds give effective finiteness independently of the spectral inputs,
but their size precludes a direct search. For instance $49+32=81$
already satisfies the weaker signature $(2,4,5)$.
The recent length-two calculation of justin \cite[Sections 3--5]{wc:ew}
uses the auxiliary forms of \cite{wc:forms} for three consecutive
integers. Its single distinguished factor and its fixed graph
do not supply the two column conditions for arbitrary weak sums.

For comparison let $R=\rad(ACJ)$. The two rows give
$R\le M^{11/12}$ and $R\le M^{9/10}$, respectively, by multiplying
the three elementary radical bounds. Both satisfy $R^{42}\le M^{41}$.
The general height calculation of \cite{wc:height}, with the revised
cost of \cite{wc:merged}, therefore applies but gives the larger
$T_3(525.339)$. The smaller arguments above use the specific
multiplicities of the entries. The separate verification of
Sernau's formalization \cite{wc:sernau} concerns the general
arithmetic results. It does not check the specializations here.

Goel \cite{wc:goel} uses the exact support of the terms in a
fourth-moment estimate on Witt grids. To compare scales, take
$n=11$ and $9$ in that estimate for $(2,4,6)$ and $(2,5,5)$,
respectively. Then $R^{1+1/(n+1)}$ is at most $M^{143/144}$
and $M^{99/100}$, respectively. The remaining term is
$T_6(65536(n+2))$ in both cases. The gain in the top argument
of that estimate leaves six exponentials, so it gives no
improvement here. Eto \cite{wc:eto} illustrates the construction
of low-degree Witt forms. To use such a construction in our
calculation one must also control the relation multipliers
and the low coefficients of $\Psi_{\rm W}^t$ in the second column.
The length-three power tests of \cite{wc:mixed} address the
propagation of directional orders. We keep two slots here,
where we can trade the order of the second column against the
degree of the auxiliary form.

\section{Further finite exclusions}\label{sec:finer}
Unlike the preceding height bound, each exclusion here starts
from an explicit restriction on the initial domain. The finite calculations are
independent of the proof of the reduction. Their relevance to
all primitive sums in the stated range depends on that reduction.

\subsection{A larger six-full term}
Changing the orientation interchanges the roles of the height
variable and the ratio. In the difference case the resulting
interval bounds both ends of the search for $C$.
\begin{prop}\label{rev:band}
In signature $(2,4,6)$ suppose $J=C-A>0$ and assume
the inputs of the first row of Proposition~\ref{domains6},
including the projected list and its finite tests.
With the computation below,
\[
       97\le \log_2 C<106 .
\]
The projection leaves at most $66\,836$ possible values of $C$,
including at most $47\,760$ squares.
\end{prop}
\begin{proof}
The cited result gives odd $A,C$ and $87\le\log_2 C<106$.
Since $J$ is even and powerful, $A\equiv C\bmod4$. We use the
raw projection, before deleting values subjected to an earlier
separate test. Thus in each band $H\le\log_2 C<H+1$ we test a
superset. Fix $r=C\bmod4$. Every odd fourth-full $A<2^{H+1}$
in that class is uniquely
\[
            A=bj^4,\qquad b\equiv r\bmod4,\quad j\ \text{odd},
            \qquad v_p(b)\in\{0,5,6,7\}.
\]
For each positive order use its residue modulo four to choose
the exponent in $b$, leaving a nonnegative multiple of four.
The factors $b,j$ may share primes. Enumerate $b$ by increasing
primes, then all possible $j$ by two integer square roots.
For each pair retain only $A<C$.

To test $C-A$, remove the primes through $127$ and reject any
positive order one. For odd $p$, division in two unsigned words
uses the least residue $z$ of $np^{-1}$ modulo $2^{128}$.
Then $p\mid n$ if and only if $z\le\lfloor(2^{128}-1)/p\rfloor$,
in which case $pz=n$. Indeed the two integers lie in the same
residue class and both are below $2^{128}$.

Write $N$ for the residual integer. It is powerful exactly when
$N=u^2v^3$ for positive integers $u,v$. For $N<2^B$ at least one
of $u,v$ is below $2^{B/5}$. Use $B=95$ for $H\le94$ and $B=97$
above that. Include one among the small factors and keep only
those prime to every prime through $127$. If $v$ is small,
the quadratic characters of $N$ and $v$ agree at every test
prime. If $u$ is small, the cubic characters of $N$ and $u^2$
agree. We use 24 and 14 primes respectively. All are at most
$127$, so the arguments are units. The device requires a matching
entry dividing $N$. The host checks exact division by $v^3$ or
$u^2$, then an exact square or cube, respectively. Finally test
$\gcd(A,C)=1$.

In the following table $P$ counts pairs with $A<C$ and matching residues, $E$ counts
values of $C$ still present after the earlier deletions, $D$
counts powerful differences, and $D_1$ counts the primitive ones.
\[
\begin{array}{c|r|r|r|r|r}
 H&\# C&P&E&D&D_1\\\hline
87&4947&22608239606&4896&45619&0\\
88&5237&28616159344&5211&45952&0\\
89&5747&37391626564&5704&49768&0\\
90&6206&48059966343&6179&52323&0\\
91&6276&58019655858&6213&51060&0\\
92&5759&66133367293&5674&42060&0\\
93&5900&81012411238&5813&42015&0\\
94&6187&101120542127&6064&41629&0\\
95&6677&130321964505&6541&43509&0\\
96&7120&166016652026&7047&43724&0\\
\hline
 \text{all}&60\,056&739\,300\,584\,904&59\,342&457\,659&0
\end{array}
\]
The raw rectangles contain $805\,229\,991\,059$ positions. A second generator,
using decreasing primes for $b$, reproduced both input arrays
by digest and counted $P$ by binary search. A separate CPU test
of the $194\,695\,647\,715$ ordered pairs in the first five bands
also returned no primitive hit. Its early common-divisor filters
allow fewer nonprimitive hits. The device control on small inputs
agreed with trial division, including $9494$ primitive examples.

The original residual list contained $126\,178$ values including
$80\,681$ squares. The $E$ column removes $59\,342$ of these, of
which $32\,921$ are squares. Only this column is subtracted.
\end{proof}

\subsection{The joint condition at three and five}

We can remove one of the high branches left in
Corollary~\ref{f18:exception}. The new step tests the multipliers of
the exceptional factors, including both signs of the smaller term.

\begin{prop}[A height cut at three and five]
\label{branch35}
Let $A>C>0$ be coprime five-full integers with
$J=A+\varepsilon C$ powerful, $\varepsilon\in\{-1,1\}$.
Assume the high-range estimates and finite reductions of
Appendix~\ref{auxy}, including $\mathsf S$, its local hypotheses and the
recorded factor lists. With the finite test below,
\[
                    3\mid A,\quad 5\mid J
           \quad\Longrightarrow\quad A<2^{144.06}.
\]
\end{prop}
\begin{proof}
Suppose $h=\log_2 A\ge144.06$. The quoted estimates give
$h<148.242$, $v_2(AC)=5$ and $J$ an odd square. Write
\[
 A=Xu^5,\qquad C=Yv^5,\qquad w=\varepsilon v .
\]
Here $u,v$ are positive and squarefree, coprime to one another
and to $5XY$. The factors $X,Y$ retain all powers of five and
every other prime power of order at least six. Under our two
divisibility conditions, $5\nmid XY$ and $X/Y$ is a fifth power
modulo $25$. The tests in Corollary~\ref{f18:exception}
leave $135$ ordered pairs $(X,Y)$ for even $C$ and $23$ for even
$A$. In both cases $Y=1$ or $(X,Y)=(1,7^e)$ with $6\le e\le9$,
and the latter case for even $A$ requires $e=6$.

Since $3\mid A$, exactly one of $X,u$ is divisible by three.
Also $J\equiv1\bmod3$ and $Y\equiv1\bmod3$. Reduction of the
square modulo eight and of the sum modulo five now gives
\[
\begin{array}{c|cc|cc}
 & u & w & w\bmod3 & Yw\bmod5\\\hline
 2\mid C & X\bmod8 & 2\bmod4 & 1 & -Xu\\
 2\mid A & 2\bmod4 & 1\bmod8 & 1 & -Xu
\end{array}
\]
where we used $Y\equiv1\bmod8$ for even $A$. Thus at fixed
$u$ one signed progression modulo $60$ or $120$ suffices.

For clarity, here is the window construction. Retain the notation
$d_*(h)$, $f$, $\ell$ and the nine sets of normalized coefficients
in Proposition~\ref{f18:list}. The lower charge $E_i$ on $X$
uses $\ell(p)$ in place of $\log_2 p$ and includes the extra charge
for $3^5\Vert A$ when $3\nmid X$. On each eighth-bit band
$[h_0,h_1)\subset[144,148.25)$, the two bounds are
\[
 \max_i \frac{\sigma_i h_0+E_i-V_i-f(d_*(h_0))}{q_i}
       <5\log_2|w|<
 h_1-d_*(h_1)-\ell(Y).
\]
These follow from the lower bound on $\log_2(A/C)$ and the
nine inequalities since $d_*$ and $h-d_*(h)$ are increasing
and $f$ is decreasing. At the leftmost band the inequalities
are used only at actual heights $h\ge144.06$.
Use the outward rounding of Appendix~\ref{auxy} for $f$
and round the logarithm endpoints for $|w|$ outwards to multiples
of $1/256$. Use the integer part of the corresponding power of two
below, and the integer part plus one above. Test both endpoints.
The bounds on $u$ are exact by integer comparison of
$(Xu^5)^8$ with $2^{8h_j}$.

For each admissible $u$ the code intersects the progression with
both signed windows. At each prime $7\le p\le211$ reject a
common divisor or a nonsquare residue of $Xu^5+Yw^5$, allowing
the zero residue for the square. Up to $83$ the program uses
periodic bit masks. For step $b$ and residue $r$ the mask of
$bk+r$ is obtained from that of $bk$ by shifting the word
index by $r(64b)^{-1}$ modulo $p$. Exact integer square testing
finishes the procedure. The counters are
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|r|r|r|r|r}
 &\text{bands}&u\text{ rows}&\text{signed tests}&
 \text{past }83&\text{squares}\\\hline
 2\mid C&4\,519&32\,015\,054&7\,338\,373\,839\,710&10\,423\,936&0\\
 2\mid A&782&17\,538\,977&2\,498\,202\,732\,370&3\,370\,300&0\\
\end{array}
\]}
The primes up to $211$ eliminate all $13\,794\,236$ survivors, so no exact square tests are needed.
\end{proof}

The program \path{signed_windows.py} uses the factors and scalar
profiles in \path{new18/five}. The CPU implementation
\path{signed_filter.cpp} uses OpenMP and GMP.
The independent check \path{count_windows.py} uses M\"obius
inversion and arithmetic progressions to recover the numbers
of $u$ rows and signed tests for each factor pair. The bound
does not address $3\mid C$ or $3\mid J$ in place of $3\mid A$.

\subsection{An upper bound for the difference of odd inputs}
With both inputs odd, the ternary residue of the difference
determines which local charge can be retained. This yields a
separate upper bound even before enumerating partners.
\begin{lem}\label{lem:q246-slice}
For odd $A,C$ with $J=A-C>0$ at $(2,4,6)$, assume the reduction in
Corollary~\ref{hi11:bounds} and the two inequalities and initial
bounds in Theorem~\ref{dr18:cut}. With the finite check below,
\[
              a=\log_2 A<144.300,\qquad c=\log_2 C<137.860.
\]
The two comparisons used here do not require averaged reflection.
\end{lem}
\begin{proof}
Write $u=a-c$. The initial bounds are $a<144.315$ and $c<137.872$.
For $a\ge144.300$, the first reduction applies since $a\ge142.14$.
It gives $A=x^4$, $C=y^6$ with coprime squarefree bases prime to six,
$x^2\equiv1\bmod 9$ and $J\equiv0,9\bmod 27$. The direct comparison
gives
\[
 .036783508a<2.164100652+6\log_2 H(u),\qquad
 H(u)^3-3\cdot 2^{-u/3}H(u)=2,\quad H(u)>1.
\]
The root decreases with $u$. Each row below gives $u<r$ when
$a\ge b$ by substitution at $r$. The integer columns cover
the resulting bases on successive strips. In all three, $y\le8265478$.
\[
\begin{array}{cc|r|rrr}
 b&r&H(r)\text{ below}&x_{\min}&x_{\max}&y_{\min}\\\hline
 144.300&6.446 &1.437883 &72386419205&72450419204&8248307\\
 144.305&6.445 &1.4379209&72450419205&72511964055&8254026\\
 144.310&6.4445&1.4379413&72511964056&72574818110&8259272
\end{array}
\]
Indeed each left endpoint has $4\log_2 x_{\min}>b$, and
$6\log_2 y=c>b-r$. The script \texttt{check\_slice.py} verifies
these comparisons and the outer endpoints by integer powers.

Exactly one sign $s$ gives $x^2+s y^3=2W$ with $W$ odd. Since
$\gcd(x^2-y^3,x^2+y^3)=2$, both odd parts must be powerful.
In particular $W=d^3v^2$ with $d$ squarefree and $d,v$ odd.
Also $W\equiv0,1\bmod9$ since $y^3\equiv\pm1\bmod9$.

For each sign and residue, split the $x$-interval into blocks of
at most $16\,000\,000$ integers. Bound $W$ between $L$ and $D$
by evaluating $(x^2+s y^3)/2$ at the two extreme corners of each
block and rounding down. For each odd squarefree $d\le D^{1/3}$
enumerate odd $v$ satisfying
\[
       \left\lfloor\sqrt{(L-1)/d^3}\right\rfloor<v
       \le \left\lfloor\sqrt{D/d^3}\right\rfloor .
\]
The program \texttt{square\_slice.cpp} marks four bit arrays from
the low 64 bits of each eligible $2d^3v^2$. It tests the same
four bits of $x^2+s y^3$, so collisions only add candidates.
It imposes squarefreeness on $y$ alone, which enlarges the search.

The three strips give respectively
$24\,699\,262\,350$, $15\,860\,334\,240$ and $8\,757\,665\,136$
pairs before the bit tests and coprimality check. A separate
count in the odd classes modulo 54 agrees in each sign and
residue. As a control, on $5000\le x\le50000$ and $5\le y\le257$
a direct search allowing every $d$ confirms the count of
139 pairs with powerful $W$ before testing coprimality.
For every surviving coprime pair, strip powers of two
from both factors and divide by all odd primes up to $32768$,
rejecting any exponent one. Each remaining cofactor is below
$2^{73}<32768^5$, so it is powerful precisely when it is a square
or a cube, including one. Integer corrections certify all roots.
Of the $1\,246\,285$ pairs passing the array tests, $1\,149\,594$ were coprime. No pair passed both tests of the odd parts. This proves the bound on $a$.

If $c\ge137.860$, then $u<6.44$. The reverse comparison gives
\[
 .1835246c<21.21045+
 6\log_2\!\left(\frac{G_{\rm cub}(1+B)G_{\rm cub}(1+1/B)}{4.5366}\right),
\]
where $B=(\sqrt{2^u}+\sqrt{2^u-1})^2$ and
$G_{\rm cub}(z)^3-3G_{\rm cub}(z)=2\sqrt z$, $G_{\rm cub}(z)\ge2$. The product increases
with $u$ by Theorem~\ref{dr18:cut}. At $6.44$ one has
$345.28<B<345.29$ and the two factors are below $3.63754$ and
$2.000322$. Thus the logarithmic term is below $4.09$, which
contradicts $c\ge137.860$.
\end{proof}

\section{A larger six-full term in the difference}\label{sec:exhaust}

We now complete the projection of Proposition~\ref{rev:band}. First
we isolate the assumptions which are actually needed for this sign.
This also yields a second proof of one part of Theorem~\ref{frontb}.

\subsection{A square six-full input above a fourth power}
\label{pa17:sec}

The square case can be decided before any comparison of signs.
Factoring a difference of squares makes a direct test of both
odd parts possible, even when the larger input is not a sixth power.

\begin{thm}\label{pa17:test}
Let $N$ be odd and cube-full, $1<N<320000^3$. Under the finite
checks in this proof there is no positive odd $x$ with $(x,N)=1$,
$x^2<N$ and $N^2-x^4$ powerful. This finite assertion requires
no height comparison.
\end{thm}
\begin{proof}
Put $L=N-x^2$ and $R=N+x^2$. Their gcd is two. Thus the odd
parts of both must be powerful, and this is also sufficient
since both factors are even. Write
\[
 L=d z^2,\qquad d=2^\epsilon v,\qquad v\mid z,
 \quad \epsilon\in\{0,1\},\quad v\text{ odd and squarefree}.
\]
This is the unique squarefree decomposition of $L$, including
its factor at two. In particular $d v^2<N$ and $z$ is a unit
modulo $N$. The condition $v\mid z$ is equivalent to powerfulness
of the odd part of $L$.

\smallskip\noindent\emph{A short search for the squarefree part.}
Let $B=\lceil N^{1/3}\rceil$. By oddness $x^2\equiv1\bmod8$.
If $N\equiv3,7\bmod8$ then $d=2v<2B$, $z$ is odd, and
$d\equiv N-1\bmod8$. If $N\equiv5\bmod8$, then $d=v$ and
$4dv^2<N$. For $N\equiv1\bmod8$ we need $16dv^2<N$ for odd
$d$ and $4dv^2<N$ for even $d$. In these last two residue
classes $d<B$ since for $d=2v$ we have $4dv^2=d^3$.

Write $N=t y^3$ by taking $v_p(y)=\lfloor v_p(N)/3\rfloor$.
Then $t$ is cube-free, $\operatorname{rad}(t)\mid y$, and
$3\le y<320000$. For every odd $y$ use $t=1$ and all products
of the first and second powers of distinct primes of $y$ below
$320000^3/y^3$. Up to a sign, $xz^{-1}$ reduces modulo $y$ to
a unique $1\le r\le(y-1)/2$. Thus
\[
 d\equiv-r^2\pmod y .
\]
For each $r$ enumerate the indicated progression with the
bounds just proved. When $t=1$ and $d<2B$ is even, exactly one
even representative in $(0,2y)$ is possible for a unit $r$.
Use all lifts of the residue of $d$ within its specified range
for the general case. Check squarefreeness of $v$ by a sieve.
A nonunit $2r$ modulo $y$ can be discarded.

\smallskip\noindent\emph{Recovering the base.}
There is a unique lift of $r$ to a root of $-d$ modulo $N$.
Starting with $w=r$, $m=y$, take $n=\gcd(y,N/m)$ and replace
\[
 w\longleftarrow w+m\left[-\frac{w^2+d}{m}(2r)^{-1}\right]_n,
 \qquad m\longleftarrow mn ,
\]
where brackets give the least nonnegative residue. Indeed
$n\mid y\mid m$ and $2w\equiv2r\bmod n$. The first two steps
have $n=y$ and the remaining steps use the prime factors of $t$.
Replace the final $w$ by $\min(w,N-w)$.

For a solution there is an integer $k$ with
$|wz-kN|=x$, and $\gcd(k,z)=1$. The latter follows from
$\gcd(x,z)=1$. Also $2xz<N$ since
$N-2xz=(x-z)^2+(d-1)z^2$ and $N$ is odd.
Thus $k/z$ is a convergent of $w/N$. To see this directly,
put $\alpha=w/N$ and take consecutive convergents
$p_i/q_i,p_{i+1}/q_{i+1}$ with $q_i\le z<q_{i+1}$, starting
at $0/1$. Such a pair exists as the final denominator is $N$.
If $(k,z)$ differs from $(p_i,q_i)$, its coefficients in this
unimodular basis are nonzero with opposite signs by the
denominator bounds. Since consecutive errors alternate or the
last one vanishes, $|z\alpha-k|\ge|q_i\alpha-p_i|$. This gives
\[
 1\le |kq_i-p_i z|\le 2z|z\alpha-k|=2zx/N<1 .
\]
We can therefore use the ordinary Euclidean algorithm on $N,w$,
keeping the absolute remainders $x$ and corresponding denominators
$z$. Test every pair for which $x,z\le\lfloor\sqrt N\rfloor$.
The denominator starts at one and increases, so termination loses
no solution. Require $x$ odd, $v\mid z$, $x^2+dz^2=N$ and
$\gcd(x,y)=1$. This is a version of Cornacchia's algorithm that
also checks later convergents.

\smallskip\noindent\emph{Checking the other factor.}
Remove two and every prime through $4096$ from $R$, rejecting
any odd prime of order one. A powerful remainder below $2^{60}$
is a square or a cube. Indeed write it as $a^2 b^3$. If both
factors exceed one, both exceed $4096$, which is impossible.
Conversely either perfect power suffices. Integer comparisons
correct the square and cube root estimates in both directions.

The two programs in \path{Reproduction/paired} give the following
counts. The second column counts eligible $N$. The next counts
$(N,r,d)$ after the unit test, followed by the counts of coprime
pairs with the indicated odd parts powerful.
\[
\begin{array}{c|r|r|r|r}
 & N &\text{lifts}&L&L,\ R\\\hline
 t=1&159999&2541857583&233220&0\\
 t>1&259368&3584576190&187034&0
\end{array}
\]
The pure cube program compares the actual $x$ lists with direct
enumeration through $y=401$. The other program checks $N\le401^3$
the same way. The main inequalities are integer tests, with
$N<2^{55}$ and 128-bit unsigned products for the lifting and
representation tests that need them.

\smallskip\noindent\emph{Independent checks.}
Write $N=z_0^3a^4b^5$ with odd squarefree $a,b$ and $(a,b)=1$.
Reduce every exponent modulo three to obtain this representation
uniquely, allowing primes of $ab$ also in $z_0$. Now $y=z_0ab$
and $t=ab^2$. The CUDA calculation generates these inputs afresh,
testing units by the prime factors of $y$.
The counts before and after the unit test agree with both CPU
programs in each of the $64$ blocks indexed by the type of $t$
and $\lfloor y/10000\rfloor$. The GPU checks the domain of the
lifts. The Euclidean steps and the tests of $R$ run on the CPU.
We also checked the accepted bases directly in $1160$ small and
$24$ large control cases.
\end{proof}

\begin{cor}\label{pa17:case}
Let $C>A>0$ be odd and coprime, $C$ six-full and $C<2^{109.50}$.
If $C-A$ is powerful and $C$ is a square then $A$ is not a
fourth power, subject only to the finite check in Theorem~\ref{pa17:test}.
\end{cor}
\begin{proof}
Write $C=N^2$. Every positive order in $N$ is at least three.
The integer comparison $2^{219}<320000^{12}$ gives $N<320000^3$.
If $A=x^4$, apply the theorem with $x>0$.
\end{proof}

\subsection{The remaining projection}
We use the square test only once the parity and the range of
the larger input have been established for the difference.

\begin{lem}[The projection for the difference alone]\label{rev:withoutS}
Assume the rational comparisons, local bounds and finite outcomes
for the difference specified below, including the all-real
comparison of Appendix~\ref{auxm}. Include the test of Theorem~\ref{pa17:test}. The projected list of
Proposition~\ref{rev:band} for $J=C-A>0$ remains valid without
the mixed reflection rule $\mathsf S$.
\end{lem}
\begin{proof}
Write $c=\log_2 C$. Apply Lemma~\ref{orient:parity} only to
$C-A$. It gives odd $A,C$ and $c\ge86$ without mixed reflection.
The upper cut in Proposition~\ref{gxi:shape}, Theorem~\ref{top17:cut} and
Lemma~\ref{orient:band} give $c<106$, again for this difference
alone. It remains to check that the preliminary projection can be
made without the exclusion of the sum at seven.

We need only the ordering step in the proof of
Theorem~\ref{lp17:diff}. Indeed, if $C$ has no prime of
order six, then it is seven-full. Use Theorem~\ref{r6l:frame}
at $k=7$ with $x=A/C<1$ and the real term for $C-A$.
Discarding the nonnegative higher-order charges gives
\[
 4.6526=.05410\cdot86\le .05410 c
  <.480+\log_2\!\big(4(1+\sqrt{x})^2\big)<4.480,
\]
a contradiction. This step requires neither the sieve for $A>C$
nor an assertion about $A+C$.
With $c<106$ and both inputs odd, Corollary~\ref{pa17:case}
excludes fourth powers $A$ whenever $C$ is a square.

Now use the direct inequality and reciprocal profile III in
equation~\ref{oc13:direct} with the local charges of that section.
The split at $t=A/C$ in the proof of
Proposition~\ref{cs18:project} uses only these two inequalities.
For the residue $A\equiv C\equiv3\bmod4$ some order above four
costs at least $.886$. For residue one, if $A$ is not a fourth
power of a squarefree integer, the lower charge is $1.168$.
Indeed two exceptional primes suffice. A single order of at least
five at three costs $1.400$ or more. At $p\ge5$ an order at least
six or the pair $(p,e)=(5,5)$ suffices. A remaining single order
five requires $p\equiv1\bmod4$ and hence $p\ge13$.
Use charge zero when no exception is guaranteed.

Thus the same enumeration applies directly. In $C=d y^6$,
take all powers of three and every order exceeding six in $d$,
so that an order six is equivalent to $y>1$ or $v_3(d)=6$.
The raw list for $d=1$ allows $y<289560$,
which suffices since $208064^6>2^{106}$. For an independent coverage check, \path{project_audit.py}
adjoins odd primes in increasing order with every exponent at least
six. This gives $908\,406$ odd six-full integers in $[2^{86},2^{106})$.
The seven-full test removes $193\,035$. The reciprocal inequality
at $t=1$ rules out $570\,522$ more, and splitting the two
inequalities excludes another $11\,948$. The program also certifies
the fourth-power restriction and $3A>C$ on all $2205$ forced
inputs. As in Proposition~\ref{cs18:project}, a real approximation
proposes a cut but the final tests use integer inequalities.
The lower logarithm enclosure uses the first 22 odd terms for
the normalized mantissa, rounding down at 80 fractional bits.

The raw list within this interval has $132\,901$ entries.
Use the deletions verified in
Proposition~\ref{cs18:low} and the finite calculation
of Proposition~\ref{rev:band}. The result is the same list of
$66\,836$ values. All comparisons used here are those for the
difference. The earlier finite outcomes remain hypotheses.
\end{proof}

\begin{thm}[Exhaustion of the larger six-full difference]\label{rev:done}
Assume the comparisons, local estimates and earlier finite inputs of
Lemma~\ref{rev:withoutS} including the computation for square inputs, and the computation below.
If $C>A>0$ are coprime, $C$ is six-full and $A$ is fourth-full,
then $C-A$ has a simple prime divisor.
\end{thm}
\begin{proof}
Suppose $C-A$ is powerful. Group the $66\,836$ remaining values
according to the preceding lemma. We reduce the search in each
group by bounding $A/C$ in terms of the exponents in $A$ alone.

For clarity, the filter on $A$ is the direct inequality of
equation~\ref{oc13:direct}. For $c=\log_2 C$ and $t=A/C$
it reads
\[
 .036509 c+1.036509\log_2 t+P<3.7951.
\]
Use the unique representation $A=bj^4$ of
Proposition~\ref{rev:band}. For a square $C$, omit $b=1$ by Corollary~\ref{pa17:case}. Let
$L(n)=\lfloor1024\log_2 n\rfloor$. A lower bound $P_0$ for $10^6P$
is obtained as follows. For $p^e\Vert b$ with $p\ge5$, add
$\lfloor e\,r\,L(p)/1024\rfloor$, where
$r=63130,91090,107140$ for $e=5,6,7$, respectively. If $p\mid e$
use $r=156560$ instead. This last convention remains valid even if
$p\mid j$ because
$9(.12466)>5(.15656)$ and $11(.12985)>7(.15656)$.
At three add $1400000,2521000,2378000$ for $e=5,6,7$,
respectively, or $523000$ if $3\nmid b$ and $3\mid j$.
All lower bounds follow from the local costs at
the direct profile in Appendix~\ref{auxm} and the higher representatives in
the minimal charges in Appendix~\ref{auxd}.

For $H=\lfloor c\rfloor$, choose the least $T\in[1,10000]\cap\Z$
such that
\[
1024(36509H+P_0-3795100)
 +1036509\bigl(L(T)-L(10000)-1\bigr)>0,
\]
setting $T=10000$ if no such integer exists.
Then $10000 A<T C$. Indeed $T=10000$ is immediate, and
$t\ge T/10000$ otherwise contradicts the displayed direct inequality.
Group the projected $C$ by $H$, residue modulo four and squareness.
In each group with largest element $z$, retain the matching $A$
with $10000 A<Tz$. This group test only enlarges the allowed set.

\paragraph{Enumeration}
Write $m=\operatorname{rad}(b)$, $q=b/m^4$, $x=mj$.
Then $A=qx^4$, with $x<2^{27}$. Since every prime in $b$
occurs to order at least five and $2500000^5>2^{106}$,
a complete list of primes through $2\,500\,000$ suffices.
We used two independent enumerations. The device input generator
builds $b$ by adjoining increasing primes, finds the allowed
interval for $j$ by integer roots and forms $qx^4$ in two words.
The second program adjoins decreasing primes and evaluates
$bj^4$ on the CPU. Both order the resulting arrays by $b$ and $j$.
The arrays of $A,C,T$ agreed by SHA-256 for every group.

\paragraph{Modular and exact tests}
For each odd prime $p\le47$, a residue $A\bmod p^2$ selects
a mask on at most 32 consecutive values of $C$.
It clears a position if $p$ divides both entries or
$p\mid C-A$ but $p^2\nmid C-A$. These tests preserve every
primitive witness. A second program constructs bit vectors over
each entire group of $C$ and independently counts the intersections.
The two counts agree in all 27 groups before imposing the
individual inequality $10000A<TC$. On the device each block of
at most $2^{23}$ inputs $A$ has room for all $2^{28}$ possible
indices, including the five bits selecting $C$. The program checks
the length of each subsequent output buffer before using its contents.

The individual test is exact since the products are below $2^{120}$.
For each surviving difference apply the method of
Proposition~\ref{rev:band} through $127$, now with $B=106$.
The table of possible small factors consists of the $275\,481$
integers $z$ with $z^5<2^{106}$ prime to the primes through $127$,
including one. A divisor matching a character vector is only a
candidate. The host tests the exact decomposition of the residual
integer and computes the common divisor of the original entries.
For a control on $122\,500$ small positions with varying cutoffs,
the outputs agreed as sets with trial division and included
$7505$ primitive powerful differences.

\paragraph{Counts}
In the table $P$ counts positions satisfying $10000A<TC$ before
any modular sieve, $F$ counts positions passing the masks before
the individual inequality, $D$ counts powerful differences after
all tests except the final gcd, and $D_1$ counts the primitive ones. In particular $P$ and $F$ are separate counts on the same
rectangles. Both are checked on the CPU.
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{r|r|r|r|r|r}
H&\#C&P&F&D&D_1\\\hline
97&7\,738&101\,288\,223\,687&34\,019\,314\,932&197&0\\
98&7\,437&116\,331\,032\,592&40\,511\,785\,782&194&0\\
99&7\,173&135\,050\,664\,323&48\,889\,727\,890&209&0\\
100&6\,565&145\,841\,200\,789&55\,992\,914\,691&173&0\\
101&6\,906&179\,797\,332\,722&69\,333\,072\,957&162&0\\
102&7\,236&221\,819\,512\,119&85\,707\,236\,769&173&0\\
103&7\,773&279\,896\,321\,614&108\,045\,115\,355&209&0\\
104&7\,783&332\,294\,720\,152&129\,952\,241\,746&204&0\\
105&8\,225&403\,371\,035\,058&155\,195\,772\,165&231&0\\
\hline\text{all}&66\,836&1\,915\,690\,043\,056&727\,647\,182\,287&1\,752&0\\
\end{array}
\]}
The rectangles contain $2\,086\,428\,433\,509$ positions,
of which $2\,069\,305\,922\,018$ satisfy $A<C$.
For $H=105$ and $C\equiv3\bmod4$, a separate CPU computation
uses character tables for the odd part of $(C-A)/4<2^{104}$ and
exact integer roots. It covers all $367$ values of $C$ in that
group. Both implementations leave exactly one powerful difference
before the gcd test. In fact, putting $g=89^5\cdot127^6$, we have
\[
 A=7^4\cdot89^5\cdot127^7,\qquad
 C=11^7\cdot89^6\cdot127^6,\qquad
 C-A=2^2\cdot3^3 g\cdot4007^2.
\]
The common divisor $g$ survives the early checks through $47$.
The digest of this single triple $(A,C,g)$ matches both logs.
In total the device returned $563\,251$ candidates.
Exact tests left $1752$ powerful differences, all with nontrivial
common divisor. The final column proves the assertion.
\end{proof}

\begin{cor}[An alternative at five against six]\label{rev:no-relative}
Assume Theorem~\ref{rev:done} for $C-A$ with $C>A$ at $(2,4,6)$,
and the hypotheses of Theorem~\ref{r6f:forward}. For primitive
inputs at $(2,5,6)$ every positive difference has a simple prime
divisor. Consequently a primitive powerful difference between
two five-full integers forces an order five on both inputs.
These deductions need neither $\mathsf S$ nor the relative pentagonal
comparison. With the further rational estimates and finite tests
of the exclusion of even larger six-full inputs in Appendix~\ref{auxd}
and the larger odd summand in Appendix~\ref{auxd}, including $\mathsf S$ for the
sum, both conclusions hold for sums as well.
\end{cor}
\begin{proof}
Label the five-full input $A$ and the six-full input $C$.
If $A>C$, Theorem~\ref{r6f:forward} covers both signs.
For $C>A$ the input $A$ is also fourth-full, so the exclusion
just proved applies to the difference. For the sum, the extra
inputs first force $C$ odd and then exclude that case.
Equal coprime inputs are both one and the sum is two.
Finally, if either five-full input lacks a prime of order five
it is six-full, so the corresponding exclusion applies after
choosing the labels.
\end{proof}

\begin{cor}[Simple prime divisors with the six-full input larger]\label{rev:simple}
Let $C>A$ be coprime positive integers, with $C$ six-full and
$A$ fourth-full. For the difference assume the preceding exclusion
of a powerful $C-A$. For the sum assume the exclusion of a
powerful $C+A$ by the parity reduction in Appendix~\ref{auxd} and
the odd case in Appendix~\ref{auxd}, including $\mathsf S$. For either sign use
the rational comparison and local rules of Theorem~\ref{r6l:frame}
at six, allowing zero weight also at the simple primes of the
output. Then, with $\operatorname{sp}(n)=\prod_{p\parallel n}p$,
\[
 \operatorname{sp}(C-A)> C^{1/270},\qquad
 \operatorname{sp}(C+A)> C^{1/290}.
\]
If $AC$ is even the respective exponents may be increased to
$1/181$ and $1/194$. The difference bound does not require $\mathsf S$.
\end{cor}
\begin{proof}
Fix one sign, put $J=C\pm A$, $c=\log_2 C$ and
$Z=\log_2\operatorname{sp}(J)$. Use the proof of
Theorem~\ref{r6l:frame}, with $y=-C/A$ for the difference
and $y=C/A$ for the sum. Both parameters are outside $[-1,0]$,
so the marks are nonrational independently of the orders in $J$.
For $(a,b,L)=(1.620,2.316,2.942)$ the order-two mass ratio is
\[
 w=1-1/a+1/b-1/L,\qquad
 \lambda=\frac{w}{1-1/L+w}<.41826.
\]

At an odd prime $p\parallel J$ the inputs are units. The branch at
$y=-1$ has index two and depth $1/2$, so the first coefficient
has valuation at least $-1/2$ by the tame calculation of
Proposition~\ref{dh:prop}. With zero weight each of the eight
marks thus costs at most $\lambda/2$ in units of $\log_2 p$.

If $2\parallel J$ then both inputs are odd. Write $T=U^4$ as
in Theorem~\ref{r6l:frame}. Here $T$ is a unit since
$T+T^{-1}=2+4y$ is integral. Now $(T+1)^2=4(1+y)T$ gives
$\nu(T+1)=3/2$ and $\nu(T-1)=1$. We still have
$\nu\mathcal L(T+1)\ge-2$. Indeed, if this valuation were
$s<-2$, the left side of
\[
 2\mathcal L(T+1)\equiv\mathcal L(4(1+y))+\mathcal L(T)
                  \pmod{\mathcal O_{\mathbb C_2}}
\]
would have valuation $1+s<-1$, whereas the right side has
valuation at least $\min(-1,3/2+s)>1+s$ by the rational
logarithmic rule and $T=(T+1)-1$. Thus
$\nu(\partial T)\ge-1/2$ and $\nu(\partial U)\ge-5/2$.
The four distances from $U$ to the fourth roots of unity all
have valuation $1/4$, since their valuations sum to one and
the mutual distances have valuation at least $1/2$.
The row content remains $1/4$. For the integral ratio $t$
the same quotient estimate gives
\[
 \nu(\partial t)\ge\min(-1,1+\nu(\partial U)-2/4)\ge-2.
\]
Replacing $D=3/2$ by $D=2$ in the zero-weight estimate
$-\lambda D+Q(1)$ leaves the overlap saving unchanged. The
additional cost is at most $4\lambda$ over all eight marks.

Dropping the nonnegative higher-order terms, the real bounds
$4$ and $4.544$ in bits for the difference and sum now give
\[
 .02778c < B+1.67304Z,\qquad
 B=D_0+
 \begin{cases}
  4 & (C-A),\\
  4.544 & (C+A),
 \end{cases}
\]
where $D_0=1.818$ in general and $D_0=1.316$ if $AC$ is even.
The exclusion for the chosen sign gives $Z\ge1$. When $AC$
is even, $J$ is odd, so $Z\ge\log_2 3>1.5849$ by
$3^{10000}>2^{15849}$. The four numerical checks are
\[
\begin{array}{c|r|r|r}
 B&Z_0&k&(.02778k-1.67304)Z_0\\\hline
 5.818&1&270&5.82756\\
 6.362&1&290&6.38316\\
 5.316&1.5849&181&5.317561386\\
 5.860&1.5849&194&5.889932172
\end{array}
\]
In every row $Z\ge Z_0$ and the final entry exceeds $B$,
whence $Z>c/k$.
\end{proof}

\section{The output and the upper interval at five}\label{sec:high}

Write $A>C>0$, $J=A+\varepsilon C$, $\varepsilon=\pm1$,
$h=\log_2 A$ and $d=\log_2(A/C)$ for a primitive
$(2,5,5)$ witness. We work in $h\ge144.06$.
Throughout, the square condition and the parity of the
inputs come from Proposition~\ref{hyp:fiveceil}. The signed
hypotheses and factor lists are those of
Appendix~\ref{auxy}. Recall that $X,Y$ retain all orders
above five and any order five at the prime five. The other
orders are carried by $u^5,v^5$ in $A=Xu^5$, $C=Yv^5$.
In particular $u,v$ are squarefree and prime to $5XY$.
The coefficients $a_A,a_C$ retain the residues of the orders
in $X,Y$ modulo five.

For later use define $\ell(u)=\lfloor1024\log_2 u\rfloor/1024$
for $u>0$. For $p^e\Vert XY$ set $10^6 b(p,e)=72873$ if
$p\mid e$, and use $0,22425,35878,44583,50539,54793$ at
$e=5,6,7,8,9,\ge10$, respectively, otherwise. Put
\begin{align*}
 D'&=\max\left\{.312415,\sum_{p^e\Vert XY}b(p,e)e\ell(p)\right\},\\
 d_*(h)&=16.217+.2299(h-144.06)+.885(D'-.312415),\\
 f(t)&=2+\frac6{.693}\left(\frac{2^{-t}}{12}+2^{-(t+2)/3}\right).
\end{align*}
Here $D'$ is the rounded reverse charge. In each direct
profile $i$, $\sigma_i$ is its excess over unit slope, $q_i$
its coefficient of the fifth-power term, $V_i$ its parity
constant and $E_i$ the lower charge on $X$.
We use $d>d_*(h)$ only after applying
Theorem~\ref{f18:height}, and $F(2^{-d})\le f(d_*(h))$
only under this inequality.

The first two calculations split the output according to its
prime divisors. The third improves the local estimate for even
$C$. The first upper-interval calculation uses the earlier, larger lists so
that the new upper bound can be checked separately. We then apply the smaller lists to high orders at three.

\begin{figure}[htbp]
\centering
\definecolor{inkeleven}{RGB}{0,46,101}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\footnotesize,text=inkeleven]
\definecolor{sea}{RGB}{0,105,93}
\definecolor{sky}{RGB}{205,220,238}
\definecolor{sand}{RGB}{225,171,78}
\node[anchor=west,inner sep=0pt,font=\sffamily\small\bfseries] at (0,4.65) {Two five-full inputs};
\node[anchor=east,inner sep=0pt] at (13.35,4.65) {$h=\log_2 A,\ A>C$};
\foreach \y/\labelx in {3.53/{5\mid J,\ 3\mid A},2.91/{5\mid J,\ 3\nmid A},2.29/{5\nmid J,\ 3\mid J},1.67/{(J,15)=1}}{
 \node[anchor=west,inner sep=0pt] at (0,\y) {$\labelx$};}
\foreach \y in {3.53,2.91}{
 \fill[sea] (3.75,\y-.11) rectangle (11.278,\y+.11);
 \fill[sky] (11.278,\y-.11) rectangle (13.024,\y+.11);}
\fill[sea] (3.75,2.18) rectangle (13.024,2.40);
\fill[sand] (3.75,1.56) rectangle (12.192,1.78);
\fill[sea] (12.192,1.56) rectangle (13.024,1.78);
\foreach \x/\lab in {3.75/144.06,5.442/145,7.242/146,9.042/147,11.278/148.242,13.024/149.212}{
 \draw[inkeleven!35,thin] (\x,3.94)--(\x,1.28);
 \node[anchor=south,inner sep=1pt] at (\x,4.01) {\lab};}
\draw[inkeleven,line width=.65pt] (12.192,1.87)--(12.192,1.26);
\node[anchor=north,inner sep=1.5pt,font=\sffamily\bfseries\footnotesize] at (12.192,1.25) {148.75};
\foreach \x/\shade/\lab in {0/sea/Excluded by finite tests,4.85/sky/Excluded by M,9.25/sand/Still possible}{
 \fill[\shade] (\x,.38) rectangle ++(.35,.17);
 \node[anchor=west,inner sep=0pt] at (\x+.5,.47) {\lab};}
\end{tikzpicture}
\caption{Conditional exclusions in the upper interval for either sign.
The first row is Proposition~\ref{branch35}. The next two rows separate
the remaining outputs divisible by three or five. The common endpoint
$148.75$ in the last row belongs to the excluded interval by Theorem~\ref{thm:v5upper}. All tests use
the initial reductions of Appendix~\ref{auxy}. The lower heights are outside this diagram.}
\label{fig:quintic}
\end{figure}

\subsection{Excluding a factor of five in the powerful output}

When five divides the output, the reverse comparison uses a
different local weight. Its upper interval admits a direct test
on the two exceptional factors.
\begin{prop}\label{prop:fifth-output}
Assume the hypotheses and finite check of Proposition~\ref{branch35},
the output bounds of Appendix~\ref{auxy} and the additional finite checks
below. For a primitive witness of signature $(2,5,5)$ with $A>C$,
\[
                  5\mid J\quad\Longrightarrow\quad \log_2 A<144.06.
\]
\end{prop}

\begin{proof}
Assume $5\mid J$ and $h=\log_2 A\ge144.06$.
By Proposition~\ref{branch35} it remains to consider $3\nmid A$.
Keep the notation $A=Xu^5$, $C=Yv^5$, $w=\varepsilon v$.
In this range the dyadic bounds in Appendix~\ref{auxy} and
Theorem~\ref{f18:height} give $v_2(AC)=5$, $h<148.242$
and $J=z^2$ with $z$ odd and squarefree. In particular
$5\nmid XY$ and $X/Y$ is a fifth power modulo $25$.
The lists of Corollary~\ref{f18:exception} contain $312$ pairs
for even $C$ and $50$ for even $A$. Removing the $43$ and $3$
pairs with $3\mid X$ leaves $269$ and $47$. The same pair can
occur in both searches if $3\nmid X$, but the conditions on
$u$ are disjoint.

The lower and upper bounds for $|w|$ are those in the proof of Proposition~\ref{branch35}, omitting the charge for $3^5\Vert A$. Use all $34$
eighth-bit bands covering $[144.06,148.242)$ and retain nonempty
windows. Enumerate squarefree $u$ coprime to $15XY$ in the
prescribed interval. Since $Y$ may now be any odd integer on
the list, the dyadic tests and the condition at five are
\[
\begin{array}{c|ccc}
 &u&w&Yw\bmod 5\\\hline
 2\mid C&X\bmod 8&2\bmod4&-Xu\\
 2\mid A&2\bmod4&Y\bmod8&-Xu .
\end{array}
\]
Write $a=Xu^5$. Squarefreeness of $z$ determines two disjoint
cases.
\begin{enumerate}
\item If $3\nmid J$, then $Yw\equiv1-a\pmod3$.
For $3\nmid Y$ there is one signed progression for $w$ of step
$60$ or $120$. For $3\mid Y$ one needs $a\equiv1\pmod3$.
We then allow every residue of $w$ at three, giving step $20$ or $40$.
\item If $3\mid J$, then $3\nmid Y$ and $J\equiv9\pmod{27}$.
Since $5\cdot11\equiv1\pmod{18}$, the unique residue is
\[
        w\equiv\big((9-a)Y^{-1}\big)^{11}\pmod{27}.
\]
Combining the three congruences gives step $540$ or $1080$.
\end{enumerate}

For each signed progression we reject common factors and nonsquare
residues as in Proposition~\ref{branch35}, now using all primes
from $7$ through $251$. A zero residue is allowed for the square.
After the masks through $83$ the remaining primes are applied
individually, followed by an exact square test when needed.
The column headed $u$ counts rows and $P$ counts signed positions.
The last columns count survivors after the two sets of primes.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{cc|r|r|r|r|r}
 &\text{even}&\#(X,Y)&u&P&83&251\\\hline
 3\nmid J&C&269&171\,721\,869&27\,063\,635\,394\,900&38\,304\,752&0\\
 3\nmid J&A&47&145\,876\,671&14\,435\,521\,548\,118&19\,836\,761&0\\
 3\mid J&C&148&137\,462\,683&2\,293\,922\,868\,942&3\,112\,367&0\\
 3\mid J&A&29&136\,811\,338&1\,408\,569\,198\,859&1\,889\,521&0\\
\end{array}
\]}
No candidate reached the exact square test. This excludes the stated branch.
\end{proof}

For Proposition~\ref{prop:fifth-output}, \path{windows.py} reads the
archived factors and profiles in \path{new18/five/}. The program
\path{scan.cpp} tests the signed progressions on the CPU.
Independently, \path{recount.py} reconstructs the residues by the
Chinese remainder theorem, then uses M\"obius inversion for
squarefreeness and inclusion--exclusion for the remaining coprimality
conditions on $u$. It recovers every progression count and every
signed position count for each factor pair. In
\path{controls.cpp}, $124$ synthetic squares of both signs passed
all stages, including the final exact test.

\subsection{Excluding a factor of three in the powerful output}

Removing five leaves three as the remaining small odd prime.
At this prime two local rows have to be read together to obtain
the required restriction on the output.
\begin{prop}\label{prop:third-output}
In addition to the assumptions of Proposition~\ref{prop:fifth-output},
use the local comparison of Proposition~\ref{lg16:main} and the
finite tests below. If $A>C$ and $h\ge144.06$ in signature
$(2,5,5)$, then
\[
                            \gcd(J,30)=1 .
\]
In particular $J\equiv1$ or $49\pmod{120}$ and every prime
factor of the squarefree root of $J$ is at least seven.
\end{prop}

\begin{proof}
By the preceding proposition $5\nmid J$, and the output is odd.
Suppose $3\mid J$. Then $3\nmid AC$ and $J\equiv9\pmod{27}$.
This time the list in Corollary~\ref{f18:tail} need only be
filtered by $3\nmid XY$. It leaves $1508$ pairs for even $C$
and $282$ for even $A$. Use $42$ bands covering
$[144.06,149.212)$ and the same bounds on $u$ and $|w|$
as in Proposition~\ref{prop:fifth-output}.

For each $u$ use the dyadic and modulo $27$ progressions of
that proposition. Replace the condition at five by
\[
            a+Yw^5\equiv1,4\pmod5,\qquad a=Xu^5.
\]
When $5\mid Y$ this restricts only $a$. We use the entire
progression of step $108$ or $216$, even allowing $5\mid w$
in this enlarged test. Otherwise keep only $5\nmid w$.
At most two residues modulo five remain. When also $5\nmid X$,
discard
\[
            a/(Yw^5)\equiv1,2,13\pmod{25}
\]
by Proposition~\ref{lg16:main}. This uses only $w\bmod 5$
since $(w+5)^5\equiv w^5\pmod{25}$.
Each remaining class has step $540$ or $1080$ when $5\nmid Y$.

Test both signs by the same masks and square predicate.
Here $R$ counts progressions, including both classes for the
same $u$ when appropriate. The other columns have the meaning
of the preceding table.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|r|r|r|r|r}
 \text{even}&\#(X,Y)&R&P&83&251\\\hline
 C&1\,508&1\,559\,575\,758&35\,348\,535\,615\,121&57\,506\,312&1\\
 A&282&836\,715\,778&20\,123\,985\,609\,746&33\,112\,210&0\\
\end{array}
\]}
The sole survivor failed the exact square test. This excludes the stated branch.
The claimed pair of residue classes follows from $J\equiv1\pmod{24}$
and $J\equiv 1,4\pmod5$.
\end{proof}

The files \path{windows3.py} and \path{scan3.cpp} implement this
test, using the kernel in \path{scan.cpp}. For the replay,
\path{recount3.py} uses \path{recount.py} to generate independent
counts. They agree for each of the $1790$ pairs. In
\path{controls3.cpp}, $120$ artificial squares, one for each
sign and each choice of parity and $Y$, passed all tests.
For both computations, \path{periods.cpp} checks every mask bit
through $83$ over its full period, including all residue shifts
and the padding of the final word blocks. It also verifies the
scalar tests through $251$ on each pair of residues at the
corresponding prime.
The only survivor of the sieve was
\[
      (X,Y,u,w)=(17^6,1,28813633,-43793566).
\]
Its value of $Xu^5+Yw^5$ is $76$ modulo $269$.
Since $76^{134}\equiv-1\pmod{269}$, this candidate also
has a short certificate of rejection independent of GMP.

\subsection{Two Witt digits at the dyadic poles}
\label{sec:pole255}

Continue with $A>C$, $J=A+\varepsilon C$, $h=\log_2 A$,
$d=\log_2(A/C)$ and $(A,C)=(Xu^5,Yv^5)$ as in
Appendix~\ref{auxy}. The next local calculation uses both
the low and the high evaluations of each Witt input. It improves
the cost of the twelve poles when $C$ is even.

\begin{lem}\label{lem:pole255}
Write $D_i=\theta\varphi^i D$ for an integral Witt input
$D\in W(\mathcal O_{\mathbb C_2^\flat})$, and normalize
$\nu(2)=1$. If $\nu(D_1)\ge3/2$, then
\[
 \nu(D_0)\ge1/2,\qquad D_2\equiv-D_0^4/2
                   \pmod{4\mathcal O_{\mathbb C_2}}.
\]
\end{lem}
\begin{proof}
Write $D=[z_0]+2[z_1]+4D'$ with
$a=z_0^\sharp$, $b=z_1^\sharp$. Reduction of $D_1$ modulo
two gives $\nu(a)\ge1/2$, hence the same bound for $D_0$.
Now $D_1\equiv a^2+2b^2\pmod4$. Squaring and dividing by
two gives
\[
 0\equiv D_1^2/2\equiv a^4/2+2a^2b^2+2b^4
                    \equiv a^4/2+2b^4\pmod4 .
\]
Since $a^4\equiv0\pmod4$, one has $D_2\equiv2b^4\pmod4$.
Finally $D_0\equiv a\pmod2$ gives $D_0^4\equiv a^4\pmod8$.
\end{proof}

\begin{prop}[A smaller list for even $C$]\label{prop:pole255}
Apply $\mathsf S$ and assume the other comparisons, local hypotheses
and finite reductions of Appendix~\ref{auxy}. For $h\ge144.06$
and even $C$, the list of necessary ordered pairs $(X,Y)$
decreases from $2750$ to $2126$. Their projections to
$(a_A,a_C)$ number $1801$ and $a_Aa_C\le60025$. With the
additional condition $3\mid A$, the corresponding counts are
$795$ and $752$, with $a_Aa_C\le6875$.
\end{prop}
\begin{proof}
Here $v_2(C)=5$. In the direct dihedral fibre
of equation~\ref{dh:fibre}, choose $Z$ to be $U$ or $1/U$,
whichever is integral. The pole equation~\eqref{dh:pole} gives
$Z^6\in\mathbb Q_2$ with $\nu(Z^6)=3$, so $\nu(Z)=1/2$.
With the local conventions in Section~\ref{sec:frames},
$\nu(\mathcal L(Z^6))=-1$ since $\partial 2=1$ and the
rational unit factor has integral first coefficient.
The logarithmic product rule modulo integral errors then gives
$\nu(\partial Z)=-3/2$. Each row has coordinate
\[
 \tau=\frac{\zeta-\zeta^2 Z}{1-Z}
       \quad\text{or}\quad
 \tau=\frac{\zeta Z-\zeta^2}{Z-1},
\]
where $\zeta$ is a primitive cube root of unity. The determinant
and denominator are units, and $\zeta$ is unramified. Thus
$\nu(\partial\tau)=-3/2$, and $\tau$ differs from $\zeta$
or $\zeta^2$ by an element of valuation at least $1/2$.
In particular $\nu(\tau^4+\tau)\ge1/2$.

At zero weight, use the joint readings of Lemma~\ref{prior17:pivot} for the
pattern $121$ with common inputs $V,W$. Read both middle
layers, then the bottom and finally the top. The middle pivots
are at least $0,-3/2$. On their common kernel the second
equation has an integral quotient term, so
$\nu(W_1)\ge3/2$. The first equation $V_1=-\tau W_1$
gives the same for $V_1$. The bottom pivot is at least $1/2$
by Lemma~\ref{lem:pole255}, recovering the ordinary saving
of one middle unit. On the additional kernel $V_0=-\tau W_0$
we have
\[
 V_2+\tau W_2\equiv
       -(\tau^4+\tau)W_0^4/2\pmod{4\mathcal O_{\mathbb C_2}}.
\]
The top pivot is therefore at least $3/2$, improving the
previous bound of one by half a unit.

In each of the nine profiles of Proposition~\ref{f18:list},
$121$ occurs for $1\le z<\min(5/4,\beta/2)$. The top slot
has mass $dz/(4z^2)$ before division by
$R=4/5+1/\alpha-1/\beta$. The twelve rows thus save
\[
 \eta=\frac{12}{8R}\left(1-\frac1{\min(5/4,\beta/2)}\right).
\]
Subtracting $\lfloor10^6\eta\rfloor$ from the old integer
entries gives the new values of $10^6 V_C$ in profile order,
\[
\begin{gathered}
936962,\quad744287,\quad636586,\quad659967,\quad864228,\\
634831,\quad565890,\quad869835,\quad702451 .
\end{gathered}
\]
All other terms are unchanged. Starting from the
signed lists in Corollary~\ref{f18:tail}, \texttt{dyadic.py} intersects
the nine rational intervals of Appendix~\ref{auxy}
over $[144.06,149.212]$ with these entries. It counts full
pairs and distinct projections separately. For $3\mid A$ it
also excludes $3\mid Y$ and retains the order-five charge
at three whenever $3\nmid X$.
\end{proof}

\begin{cor}\label{cor:pole255}
For either parity at $h\ge144.06$ under the same hypotheses, with $C_5=v^5$, one has the strict bounds
\[
\begin{array}{c|rrr}
 &d<&\log_2 C_5>&\log_2(uv)>\\\hline
 2\mid C &44.307&94.587&39.770\\
 2\mid C,\ 3\mid A&37.918&100.875&41.060\\
 2\mid A&37.135&101.789&42.410\\
 2\mid A,\ 3\mid A&30.884&108.077&43.676
\end{array}
\]
\end{cor}
\begin{proof}
For even $A$ use the unchanged inequalities and signed list.
Let $h_0=144.06$, $h_1=149.212$. For each retained pair put
\[
 b=\max_i\frac{\sigma_i h_0+E_i-V_i-f(d_*(h_0))}{q_i},
\]
using the lower charges and upward rounding of $f$ from
Appendix~\ref{auxy}. The inequalities give
$\log_2 C_5>b$ and $5\log_2(uv)>h_0-\log_2 X+b$.
Take $t=44,37,37,30$ in row order. If $d\ge t$, then
$q_i>\sigma_i$ and the decrease of $f$ give
\[
 d<\min_i\frac{(q_i-\sigma_i)h_1+V_i+f(t)-E_i}{q_i}
       -\log_2 Y .
\]
For $d<t$ the stated upper bounds already hold. The script
\texttt{dyadic.py} rounds $\log_2 X$ up and $\log_2 Y$
down on the grid of step $1/1024$ by integer powers and
takes the extreme bounds over the lists. Starting from the
original signed lists, \texttt{audit.py} checks each claimed
inequality against the retained pairs and reproduces both
lists using a separate interval calculation.
\end{proof}

\subsection{An upper bound on the ratio at fixed height}
\label{sec:ratio255}

The direct comparison bounds the disparity between the two
inputs. Expressing the result as a function of their maximum
allows us to combine it with the reverse comparison.
\begin{lem}\label{lem:ratio255}
Assume the hypotheses of Theorem~\ref{f18:height}. In each
row below, $h\ge h_0$ implies $d<d_0$ for either sign.
\[
\begin{array}{r|rr|rr}
 r&D_-&D_+&h_0&d_0\\\hline
 54&101810016583&101810019440&149.177709&20.2452\\
116&101813900090&101813910494&149.187945&19.1421\\
158&101815866869&101815879834&149.193126&18.6963\\
206&101817775274&101817790997&149.198155&18.3136
\end{array}
\]
\end{lem}
\begin{proof}
Write $R_*=J^2/(4AC)$ and $Z=2^{24}/r$. Since $h_0>148.242$,
we have $5\nmid J$. If $R_*>Z$, the
forward comparison in Appendix~\ref{auxy} gives
\[
 h<\frac{14.999704164+B}{2\cdot .088515079}
       +\log_2\frac{4Z}{4Z-1}.
\]
For $Q_{\rm pol}+wP_{\rm pol}$ in the
forward order in Appendix~\ref{auxy}, take $2^{24}w$ in $[-r,0]$
and $[0,r]$ respectively. With $n=32768$, $G=128$ and
$M=40$, the corresponding upper integers $D_-,D_+$ give
\[
 B\le\frac{\max(D_-,D_+)}{512Gn}-36+
                   \frac{12000}{693(2n-1)} .
\]
The resulting height is strictly below $h_0$ in each row.
Hence $R_*\le Z$, and $4R_*=2^d+2^{-d}+2\varepsilon$
implies $d<\log_2(4Z+2)<d_0$.
The script \texttt{caps.py} evaluates both meshes using
\texttt{new17/large/mesh.py} and rounds the two logarithmic
bounds outwards with \texttt{new17/large/scalar.py}.
\end{proof}

\subsection{Excluding the common upper interval}

On the common upper interval the admissible ratios must pass
both comparisons at a single height. We impose this before
testing any square.
\begin{thm}\label{thm:upper255}
Assume the signed and local inputs, factor lists and finite reductions
of Proposition~\ref{branch35}, the output condition in
the dyadic bounds in Appendix~\ref{auxy}, the residue bound in
Proposition~\ref{lg16:main} and the finite tests of this section.
For either sign a primitive $(2,5,5)$ witness with $A>C$ satisfies
\[
             h<149,\qquad
 h\ge144.06\quad\Longrightarrow\quad
 \begin{cases}
 v_2(AC)=5,\\
 J=z^2,\quad z\ \text{squarefree},\quad (z,30)=1 .
 \end{cases}
\]
The height bound uses the lists in Appendix~\ref{auxy}. It does not require
the additional dyadic saving of Proposition~\ref{prop:pole255}.
\end{thm}
\begin{proof}
The square and parity conditions are the quoted dyadic bounds.
Propositions~\ref{prop:fifth-output} and~\ref{prop:third-output}
remove the factors five and three in that order. In particular
$J\equiv1,49\bmod120$ at these heights.

Suppose now that $149\le h<149.212$, the upper endpoint being
Theorem~\ref{f18:height}. The same result already excludes
$5\mid J$ here. Start with all $2750+440$ ordered pairs
$(X,Y)$ in the signed lists of Appendix~\ref{auxy}. Use the endpoints
\[
149,\quad149.05,\quad149.10,\quad149.15,\quad149.18,\quad
149.19,\quad149.195,\quad149.20,\quad149.212 .
\]
On each consecutive range $[h_0,h_1)$ let $D_0$ denote a strict
upper bound on $d$. Use $150$ on the first four ranges and
$20.2452,19.1421,18.6963,18.3136$ on the last four, by
Lemma~\ref{lem:ratio255}.

As in Proposition~\ref{branch35}, write $w=\varepsilon v$.
Take $\ell(Y)=\lfloor1024\log_2Y\rfloor/1024$. We require
\[
\begin{split}
 5\log_2 |w|&>h_0-D_0-\ell(Y)-1/1024,\\
 5\log_2 |w|&>\max_i
       \frac{\sigma_i h_0+E_i-V_i-f(d_*(h_0))}{q_i},\\
 5\log_2 |w|&< h_1-d_*(h_1)-\ell(Y).
\end{split}
\]
Here $E_i$ counts only the factors in $X$, even when $3\mid u$.
The first bound uses $C=Y|w|^5$ and the other two use the same
monotonicities and upward enclosure for $f$ as before. Round the
bounds on $\log_2|w|$ outwards on the grid of step $1/1024$.
Ten integer square roots give the floors of the corresponding
powers of two. Allow both endpoints and increase the upper integer
by one. The interval $2^{h_0}\le Xu^5<2^{h_1}$ is tested by
integer roots, with equality allowed at its left endpoint only.

Take squarefree $u$ coprime to $5XY$, and impose the dyadic
residues of Proposition~\ref{prop:fifth-output}. For
$a=Xu^5$ and $b=Yw^5$ we need
\[
 a+b\equiv1\pmod3,\qquad a+b\equiv1,4\pmod5.
\]
If $5\nmid Y$ require $5\nmid w$. If $5\nmid XY$ also exclude
$a/b\equiv1,2,13\bmod25$ by Proposition~\ref{lg16:main}.
These tests depend on $u,w$ modulo $15$ apart from the dyadic
conditions, since $(w+5)^5\equiv w^5\bmod25$. A divisor of
$Y$ removes the corresponding condition on $w$ at three or five.
Thus for each $u$ there are at most two progressions with step
\[
   b_2\cdot 3^{\one_{3\nmid Y}}\cdot5^{\one_{5\nmid Y}},
   \qquad b_2=\begin{cases}4&2\mid C,\\8&2\mid A.\end{cases}
\]
Allowing $5\mid w$ when $5\mid Y$ only enlarges the search.

Both signs are tested using the prime masks and remaining square
tests of Proposition~\ref{prop:fifth-output}. The table counts
factor pairs having nonempty outer windows, progression rows
$R$ (one per $u$ and residue), signed positions $P$, and
survivors through the indicated prime. A pair may contribute to
several rows of the table. Heights are disjoint.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|r|r|r|r|r}
[h_0,h_1)&\#(X,Y)&R&P&83&251\\\hline
[149,149.05)&3\,019&62\,291\,534&21\,612\,922\,049\,215&36\,088\,116&0\\
{}[149.05,149.10)&3\,019&62\,724\,248&21\,870\,492\,365\,600&36\,519\,738&0\\
{}[149.10,149.15)&3\,019&63\,159\,503&22\,131\,116\,008\,192&36\,941\,886&0\\
{}[149.15,149.212)&3\,011&74\,271\,921&16\,278\,406\,541\,751&27\,187\,492&0\\
\end{array}
\]}
Across the two output searches and the common upper interval, an independent endpoint
check on the factor lists recovers $10\,659$, $74\,030$ and
$21\,461$ outer windows, respectively. The verifier raises the
integer endpoints to the prescribed powers and verifies the integer cutoffs on both sides.
A separate program constructs unit squares modulo $25$, counts
admissible $u$ by residue class and counts positive magnitudes
for each sign separately. It agrees with both counts $R,P$ for
each factor pair. The last column rules out every remaining
position.
\end{proof}

\subsection{Orders at three in the larger input}
Below the preceding upper bound, a high ternary order leaves
less room for the other exceptional prime powers. This gives
an independent restriction on $A$.
\begin{cor}\label{cor:order255}
Assume the inputs of Theorem~\ref{thm:upper255} and
Proposition~\ref{prop:pole255}, including the local readings
at two, and the additional finite tests below. If $h\ge144.06$,
then
\[
 v_3(A)\in\{0,5,6,7,8\},\qquad
 3^6\mid A\quad\Longrightarrow\quad C=v^5
 \text{ with $v$ squarefree and }5\nmid v.
\]
In particular, if $3\mid A$ and $5\mid C$ then $3^5\Vert A$.
\end{cor}
\begin{proof}
The factor $X$ records every order of at least six at three.
Among the $2126+440$ ordered pairs, impose $3^6\mid X$ and
$Y>1$. Direct extraction gives nine pairs, all with even $C$.
They are the Cartesian products within each of the following rows.
\[
 \begin{array}{c|l}
 X&Y\\\hline
 3^6,\ 3^8&5^5,\ 5^6\\
 3^7&5^5,\ 5^6,\ 5^7,\ 7^6\\
 3^7\cdot7^6&5^5
 \end{array}
\]
For $Y=1$ and $3^9\mid X$ there are eleven pairs with even $C$
and two with even $A$.

On these disjoint lists use the original eighth-bit windows of
Proposition~\ref{branch35}, with the nine adjusted constants
for even $C$ and no extra charge on $u$. Take the 42 bands
from $144$ to $149.25$, retaining only nonempty windows.
By Theorem~\ref{thm:upper255} we need only the residue conditions
for $(J,15)=1$. Apply its signed test to both lists. The progression and position counts are independently checked as in that theorem.
{\small\setlength{\arraycolsep}{4pt}
\[
 \begin{array}{l|r|r|r|r|r}
 &\text{windows}&R&P&83&251\\\hline
Y>1,\ 3^6\mid X&356&30\,216\,348&13\,243\,177\,065\,561&22\,742\,655&0\\
Y=1,\ 3^9\mid X&505&35\,481\,473&17\,297\,438\,193\,860&29\,568\,292&0\\
 \end{array}
\]}
For $(X,Y)=(3^7\cdot7^6,5^5)$ and $(3^7,7^6)$, a second
implementation on the GPU evaluates the residues directly without
periodic masks. Its $3\,214\,290\,978$ and $255\,576\,320\,416$
positions reproduce $4370$ and $354\,538$ survivors through $83$,
respectively, and none through $251$.
These searches overlap the preceding upper interval and their
counts are reported separately. They eliminate both lists. If
$3^6\mid A$, the smaller input therefore has $Y=1$. Its remaining
factor $v$ is squarefree and prime to five by construction.
\end{proof}

\section{Ternary coefficients and the four remaining orientations}
\label{sec:v5}

We now assume $A>C$ at $(2,4,6)$. The two odd orientations
lead to lists of possible smaller inputs. In the two even
orientations we can test the larger input as well, over
specified height intervals. The direct and reciprocal
comparisons use Proposition~\ref{aux6}. On a signed sum
the count comes from Lemma~\ref{v8:recip} and the subtraction
from Corollary~\ref{sg15:apply}. Refining a local coefficient
preserves the chosen mark and order profile. The local
inequalities, interval coverage and finite tests are required
separately.

\subsection{An integral logarithmic coefficient at three}

The ternary calculation in Section~\ref{oc13:sec} writes a local coordinate as
a power of a uniformizer times a tame unit. On a measured dihedral
branch we can control this unit more closely.

\begin{lem}\label{lem:ternary-integral}
Use the local coefficient rules of Appendix~\ref{auxl} with $\mathcal L(t)=\partial t/t$ and normalize
$\nu(3)=1$. On the dihedral fibre of equation~\ref{dh:fibre}, suppose
$y\in\mathbb Q_3$ and $e=\nu(y)\ge4$. Write $H=(e-3+2i)/2$ for
the contact with a short target ($i=0$) or a long target ($i=1$).
If $3\mid 2H$, then the corresponding local coordinate $t$ satisfies
$\nu(\partial t)\ge H$.
\end{lem}

\begin{proof}
Let $\zeta$ be a primitive cube root of unity, $\rho=\zeta-\zeta^2$
and $K$ the compositum of $\mathbb Q_3(\rho)$ with a sufficiently
large finite unramified extension. Here $\rho^2=-3$. Each element
of $1+3\mathcal O_K$ has integral logarithmic coefficient.
Indeed for $v\in\mathcal O_K$ one has $\nu(\partial v)\ge-1/2$
by writing $v$ in the integral basis $1,\rho$ over the unramified
ring. Thus $\partial(3v)$ is integral, by the product rule and
integrality of $\partial 3$. The errors of the coefficient rules
for sums of integral elements are integral.

Write $U^3=z+w$, $z^2=1-y$, $w^2=-y$ and choose
$\delta=\pm1$ so that $\nu(z-\delta)=e$.
Since $y$ is locally rational, $w=\rho^e c$ for an unramified
unit $c$. Take the root $U=\delta+h$ in $K$ with
$\nu(h)=e/2-1$, given by the lift of Proposition~\ref{l9:forward}, including
the endpoint $e=4$. Its defining equation gives
\[
       h=\frac{w}{3}\,
           \frac{1+(z-\delta)/w}{1+\delta h+h^2/3}.
\]
The fraction belongs to $1+3\mathcal O_K$, since $e/2-1\ge1$
and $e-3\ge1$. In particular $h$ is $\rho^{e-2}$ times an
unramified unit and an element of $1+3\mathcal O_K$.

Put $r=1-U$ and $s=\zeta-\zeta^2U$. For $\delta=1$ take
$t=r/s=B/(1+\zeta^2 B)$ with $B=-h/\rho$. For $\delta=-1$
take $t=(r+2s)/s=-\rho h/(1+\zeta^2 h)$.
Both changes of row coordinates are unimodular. In the first case
$3\mid e-3$ implies $\nu(B)\ge3/2$. In the second,
$\nu(h)\ge1$. The denominators are therefore in
$1+3\mathcal O_K$. The numerator in each case is $\rho^{2H}$
times an unramified unit and an element of $1+3\mathcal O_K$.
Since $\nu(\mathcal L(\rho))\ge-1$ and $3\mid 2H$, the logarithmic
product rule gives $\nu(\mathcal L(t))\ge0$.
Finally $P_{\zeta U}=[s:-r-s]$ for $P_U=[r:s]$, so integral
unimodular changes carry these charts to the other branches.
This proves the assertion at every target.
\end{proof}

\subsection{The two odd orientations with the fourth-full input larger}

For odd inputs the sum and the difference have different
ternary costs. Keeping these costs separate avoids weakening
the smaller of the two upper bounds.
\begin{prop}\label{prop:odd-refined}
For $(2,4,6)$ suppose that $A>C$ and both inputs are odd.
Use the corresponding inputs of Proposition~\ref{domains6},
including the mixed reflection rule $\mathsf S$ for the sum,
Lemma~\ref{lem:q246-slice} for the difference, and the finite checks
below. Put $a=\log_2 A$ and $c=\log_2 C$. The following upper
bounds are strict.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{3\mid C}&\multicolumn{2}{c}{3^6\Vert C}\\
 J&a&c&a&c\\ \hline
 A-C&137.101&129.440&136.182&128.342\\
 A+C&125.910&115.422&122.907&111.245
\end{array}
\]
Over the full odd ranges the numbers of possible $C$ are at most
$6\,022\,627$ for the difference and $591\,545$ for the sum.
\end{prop}

\begin{proof}
Use the direct and reciprocal comparisons of Appendix~\ref{auxx},
with the two Gaussian tests of Corollary~\ref{os18:projection}. Write $u=a-c$
and $\epsilon=0,1$ for the difference and the sum, respectively.
In the notation of Appendix~\ref{auxx} the first pair reads
\[
 .036509a+P<2.12610+F_\epsilon(u),\qquad
 .17982055c+E<M_\epsilon+L_\epsilon(u),
\]
where $(M_0,M_1)=(20.753219,15.348424)$.
We refine $E$ in reciprocal profile III of Appendix~\ref{auxx}.
Write $L=4.9999$, $\alpha=1.3333$, $b=3.9998$ and use
$R,\lambda,Q_3,g_i$ as in Appendix~\ref{auxm}. Put
$s=3(g_0(6,.40036)+g_1(6,.27735))$.

Suppose $3^e\Vert C$. The measured parameter belongs to
$\mathbb Q_3$ by Appendix~\ref{auxd}. Retain the passive bound on
the other fibre. At a measured target of type $i$ put
$H=(e-3+2i)/2$. When $3\mid2H$ apply
Lemma~\ref{lem:ternary-integral}. The isolated derivative fraction
$1-2/10^6$ is then permissible. With $w=.426,.319$ in type
order the gain per mark is at least
\[
 H g_i(10^6,w)+
 \frac1{3R}\int_{b/3}^{\alpha}
 \min(1,\max(0,H-3Hwu))\,\frac{du}{u^2}.
\]
The integral uses only the two first readings in the $11$ pattern
of Lemma~\ref{oc13:pivot}. Take the larger of this bound and the former
bound at the weights in Appendix~\ref{auxm}. In the latter calculation
use the last pair $.416,.309$ from order twelve on, retaining the
applicable pair savings at each order. Denote the resulting gains
by $U_0,U_1$. The additive charge at three is bounded below by
\[
 (3+6\lambda-12Q_3-es+6U_0+6U_1)\log_2 3.
\]
The interval computation in \path{charge.py} gives lower bounds
$2.967855,2.291301,2.614437$ for $e=6,7,8$ and $3.52$ for
$9\le e\le87$. Larger orders exceed $2^{138}$ in the prime
power alone. For $p^e\Vert C$, $p\ge5$, $e\ge7$, the same script
rounds down the excess $3(g_0(k,w)+g_1(k,v))-s$ to millionths
and multiplies by $e\log_2 p$. It uses the largest tabulated
$k\le e$ and the corresponding weights, or $k=10^6$ for
$p\mid e$, by the logarithmic calculation of Appendix~\ref{auxm}.

Since $4\mid J$, a required residue $A\equiv3\bmod4$ costs at
least $.886$ in $P$ by Appendix~\ref{auxx}. When the factor
$C/3^e$ is $3\bmod4$, an odd order at a prime
$p\equiv3\bmod4$ contributes at least $1.177867$ to $E$ as
in Appendix~\ref{auxx}. Thus for a difference with $e=7$ either
$E\ge2.614437$ or $P\ge.886$. For a sum with $e=6$ either
$E\ge4.145722$ or $P\ge.886$. The following cuts give the
stated bounds by using the reverse comparison below $u=j/65536$
and the direct one above it, with either comparison at equality.
Both right sides are evaluated at the cut, using monotonicity as
in Appendix~\ref{auxx}. The script \path{cut.py} checks the endpoints.
\[
\begin{array}{c|rrr|rr}
 J&E\text{ at least}&P\text{ at least}&j&a<&c<\\\hline
 A-C&2.614437&0&502095&137.101&129.440\\
 A-C&2.967855&0&513767&136.182&128.342\\
 A-C&2.291301&.886&362379&126.799&121.270\\
 A+C&2.291301&0&687353&125.910&115.422\\
 A+C&2.967855&.886&549703&109.384&100.997\\
 A+C&4.145722&0&764268&122.907&111.245
\end{array}
\]

For the count use the full ranges $83\le a<144.300$, $c<137.860$
for a difference and $83\le a<127.48$, $c<117.50$ for a sum.
Retain the restrictions on $c$ from Corollary~\ref{sx17:upper} outside the
respective families $y^6$ and $11^7y^6$ with $y$ squarefree
and coprime to $6$ and $66$, respectively. Require a prime of
order six in $C$. This restriction uses the corresponding
signed $(4,7)$ exclusion of Theorem~\ref{frontb}. Otherwise
$C$ would be seven-full. Write $W$ for the product of the prime powers
of order at least five in $A$. If $W=1$ require the residue
$A\equiv1\bmod4$. Otherwise impose $c<130.07,110.39$ in sign
order and use the following simultaneous lower bounds for
$(P,W)$ in the direct comparisons.
\[
\begin{array}{l|rr}
 &P&W\\\hline
 3^5\mid A&1.400&3^5\\
 3^5\nmid A,\ A\equiv3\bmod4,\ 7\nmid C&.886&7^5\\
 3^5\nmid A,\ A\equiv3\bmod4,\ 7\mid C&1.091&11^5\\
 3^5\nmid A,\ A\equiv1\bmod4,\ 13\nmid C&1.168&5^5\\
 3^5\nmid A,\ A\equiv1\bmod4,\ 13\mid C&1.268&5^5
\end{array}
\]
The first row requires $3\nmid C$. The next two require a prime
$3\bmod4$ other than three at odd order. The bounds on $P$
follow from Appendix~\ref{auxm} and Appendix~\ref{auxx}.

On the mesh of Appendix~\ref{auxx} we round the logarithms of
primes down on the left and up on the right in units of $1/128$.
The program \path{odd.cpp} builds $C$ by increasing prime factors
and tests the reverse inequalities at the largest allowed ratio
index. Independently, \path{audit.cpp} writes $C=d y^6$, with
$y$ the product of primes at least five of exact order six,
and tests the direct inequalities at the smallest allowed ratio
index. The monotonicities and outward rounding are those of Appendix~\ref{auxx}.
Both enumerations give the following upper counts. The middle
column keeps all other refinements but uses the former derivative
bound $H-1/2$ when $3\mid2H$.
\[
\begin{array}{c|rrr}
 J&\text{initial}&\text{former derivative}&\text{Lemma~\ref{lem:ternary-integral}}\\\hline
 A-C&6\,458\,261&6\,128\,611&6\,022\,627\\
 A+C&645\,896&601\,108&591\,545
\end{array}
\]
These counts concern distinct six-full inputs. A retained input
still needs a coprime fourth-full partner with powerful output.
\end{proof}

% Standalone reduction. The two scans of the case d=1 are separate.
\subsection{Differences with one even input at the upper endpoint}
When one input is even, the power of two fixes the appropriate
pair of profiles. We first bound the room available for any
further prime of exceptional order.
All numerical reductions of the exceptional cases here are
conditional on independent tests with the correct sign $A-C$.
The old program used the opposite sign. The replacement tests
are described in the proof of Theorem~\ref{thm:even6}. We use
only those finite tests, never the conclusion of that theorem.

\begin{lem}\label{lem:even5exception}
Assume the prime-order bounds in Proposition~\ref{sx17:list}
and Corollary~\ref{sx17:upper}, and the two comparisons in
Theorem~\ref{dr18:cut}. Put $J=A-C>0$ at $(2,4,6)$,
$a=\log_2 A$, $c=\log_2 C$ and $(m,n)=(v_2(A),v_2(C))$.
In the two ranges below the finite check in this proof reduces
every primitive witness to $A=2^m x^4$ and $C=2^n y^6$ with
$x,y$ odd and squarefree and $3\nmid y$. In the second row
$3\nmid x$ as well.
\[
\begin{array}{cc|cc|c}
 m&n&a\ge &a<&r\\\hline
 5&0&110.94&114&.04823\\
 0&7&118.59&121&.046
\end{array}
\]
The reduction does not use averaged reflection.
\end{lem}
\begin{proof}
The earlier bounds on a fourth-full input outside the prescribed
form are $a<110.94,110.97$, respectively. At $n=7$, the earlier
bound for $3\mid A$ is $a<114.98$. To treat $C$, write $u=a-c$
and retain the local deductions $P,E$ in the two comparisons
\[
 \rho a+P<V+F_0(u),\qquad
 \tau c+E<M+\mathcal L_*(u).
\]
Use the even rows of Theorem~\ref{dr18:cut} for the constants
and the charges from Proposition~\ref{sx17:list}.
Put $e_p=7r\log_2 p$. A violation of the asserted shape of $C$
costs at least $e_5$. It costs at least $e_{11}$ unless
\[
 C=2^n5^7 y^6,\qquad y\ \text{squarefree},\quad (y,30)=1.
\]
Indeed $e_{11}$ is below $2.26$ for an order at three,
$7\cdot.180\log_2 7$ for order seven at seven, and
$8\cdot.078\log_2 5$ for any other order at least eight.

Set $N=65536$. At $t=i/N$ a strict upper bound for $a$ is
\[
 \max\left\{t+\frac{M-E+\mathcal L_*(t)}{\tau},
                  \frac{V-P+F_0(t)}{\rho}\right\}
\]
by the reverse comparison when $u\le t$ and the direct one
otherwise. These are the cut numerators and upper bounds
for each pair of lower charges. In the last column
$P_3=.237,.523$, respectively, is available when $3\mid A$.
\[
\begin{array}{cc|rr|rr|rr}
 &&\multicolumn{2}{c|}{(0,e_5)}
 &\multicolumn{2}{c|}{(0,e_{11})}
 &\multicolumn{2}{c}{(P_3,e_5)}\\
 m&n&i&a<&i&a<&i&a<\\\hline
5&0&235809&112.14&244561&110.94&210210&110.94\\
0&7&493799&119.53&505537&118.59&413568&118.59
\end{array}
\]
Thus on the exceptional shape $3\nmid x$ in both rows.
Reduction modulo three gives $3\mid J$, so powerfulness gives
$9\mid J$. Since $y^6\equiv1\bmod9$, both rows require
$x^4\equiv1\bmod9$, or $x\equiv\pm1\bmod9$. Also $5\nmid x$
by primitivity.

Partition the two exceptional intervals into strips $b\le a<b+.02$.
For each strip, \path{five_windows.py} certifies integers $l,h$
such that
\[
 l/N+(M-e_5+\mathcal L_*(l/N))/\tau<b,\qquad
 (V+F_0(h/N))/\rho<b.
\]
Consequently $b-h/N<c<b+.02-l/N$. Round these limits outwards
to thousandths and convert the intervals for $a,c$ to integer
ranges for $x,y$ by exact powers. With the squarefreeness and
residue conditions above, the counts are
\[
\begin{array}{cc|r|r|r|r}
m&n&\text{strips}&\#x&\text{pairs}&\text{primitive hits}\\\hline
5&0&60&1\,833\,110&402\,660\,376&0\\
0&7&47&12\,561\,800&1\,854\,669\,799&0
\end{array}
\]
Separate counts by M\"obius inversion in \path{five_counts.py}
check the two base counts in every strip.

The counts of pairs here specify the earlier search domains.
The zero-hit assertions in this lemma and its extension below
assume the independent signed checks of \path{exception.cpp}
on the windows described in Section~\ref{sec:evens6}.
The original implementation of the test had an incorrect
residue sign. The pure-power computation of the earlier search is unaffected.
It has no exceptional input. For the corrected test, $J$ is odd and
$0<J<2^{120}$. For primes from $5$ through $83$ and for
$97,103,109,127$, discard order one and remove higher powers.
If the remainder $z$ is powerful it admits $z=s^2t^3$ with
$s,t$ odd and prime to every trial prime. Then $\min(s,t)<2^{24}$.
The two tables contain all such smaller factors, including one.
When $t$ is small, $z$ and $t$ have the same quadratic
characters and the same residue modulo eight. When $s$ is small,
$z$ and $s^2$ belong to the same cubic cosets at the trial
primes congruent to one modulo three. These necessary conditions
index the tables. Exact division and integer roots decide the
remaining cases. This proves the reduction.
\end{proof}
% Independent of the CPU and GPU endpoint searches.
\subsection{An extra dyadic digit on the even pole}
At the even pole the second Witt reading contains information
lost in an isolated valuation bound. We retain the first
coefficient that is forced by the preceding reading.
\begin{lem}\label{lem:evenpole121}
Normalize $\nu(2)=1$ and let $\omega$ be a primitive cube root
of unity. In the zero-weight joint readings of
Lemma~\ref{prior17:pivot}, assume $\nu(\tau-\omega)\ge 5/6$
and $\nu(\partial\tau)\ge-7/6$. With orders $1,2,1$ at three
consecutive dyadic slots, the total contribution in units of
the lowest slot is at least $1/4$.
\end{lem}
\begin{proof}
Write $V_i=\theta\varphi^i V$, $W_i=\theta\varphi^i W$
for the two integral Witt inputs. Read the first equations
at slots zero and one. Both pivots are nonnegative. On their
common kernel $V_i=-\tau W_i$ for $i=0,1$. Reduction modulo
two gives $(\tau^2-\tau)W_1\equiv0$. The coefficient is a unit,
so both inputs have valuation at least one at slot one, and
at least $1/2$ at slot zero.

Put $m_*=\max(1,-\nu(\partial\tau))\le7/6$.
The second reading at slot one is an integral quotient
evaluation plus $(\partial\tau)W_1$. Its pivot is at least
$1-m_*$, and its kernel forces $\nu(W_1)\ge m_*$.
For either input $Z$ we have
\[
 Z_2\equiv (Z_1^2+Z_0^4)/2\pmod{4\mathcal O}.
\]
Indeed, if the first two Teichm\"uller digits have sharp
images $r,s$, then $Z_i\equiv r^{2^i}+2s^{2^i}\pmod{4\mathcal O}$
and $\nu r\ge1/2$. Expansion proves the congruence, since
$2r^2s^2$ has valuation at least two. Thus the last reading is
congruent modulo $4\mathcal O$ to
\[
 \tfrac12(\tau^2+\tau)W_1^2+\tfrac12(\tau^4+\tau)W_0^4 .
\]
The two terms have valuations at least $2m_*-1$ and $11/6$,
using $\omega^4+\omega=2\omega$. With the slot masses the
required bound is $(1-m_*)/2+(2m_*-1)/4=1/4$.
\end{proof}

\begin{prop}\label{prop:evenpole121}
For $A>C$, $J=A-C$ at $(2,4,6)$ with $v_2(C)=7$, assume the
comparisons of Theorem~\ref{dr18:cut}, with the direct
comparison and local rules of Proposition~\ref{hh10:forward}
and Lemma~\ref{oc13:pivot} also at the
parameters below. Each bound in the table is strict. In its
last row take $y$ squarefree with $(y,6)=1$ for $128y^6$ and
$(y,30)=1$ for $128\cdot 5^7 y^6$.
\[
\begin{array}{l|r|rr}
 \text{condition}&i&a<&c<\\\hline
 3\mid A&383632&114.228&108.374\\
 A\text{ outside fourth powers of squarefree integers}
      &334889&110.273&105.163\\
 C\text{ outside }128y^6,\ 128\cdot 5^7 y^6
      &502692&118.334&110.663
\end{array}
\]
\end{prop}
\begin{proof}
Use the direct dihedral comparison in Proposition~\ref{hh10:forward} with
\[
 (L,\alpha,\beta,w_0,w_1)=(5,1.13864,2.0467,.3692,.28053),
 \qquad R=1-1/L+1/\alpha-1/\beta .
\]
The order is two on $[\alpha,\beta)$ and one on the rest
of $[1,L)$. At two, the pole equation~\eqref{dh:pole} gives a
parameter of valuation $5/6$. The two row charts therefore
have coordinates within valuation $5/6$ of $\zeta$ or
$\zeta^2$ and derivative valuation at least $-7/6$.
The patterns on $[1,2)$ are $121,111,211,21$, with breaks
$\beta/2,\alpha,d=L/4$. By Lemma~\ref{lem:evenpole121}
the first two have the same lower bound $1/4$. For the last
two retain $3/4-7/6$ and $1/2-7/6$ from the original argument.
Consequently, including the polynomial content,
\[
 Q=\tfrac14(1-1/\alpha)+\tfrac34(1/\alpha-1/d)+
       \tfrac12(1/d-1/2),\qquad
 B_2\le \frac{12}{R}\left(\tfrac76(1/\alpha-1/2)-Q\right)-2.
\]
At three the paired patterns remain $11,21$. Put
$\lambda=(1/\alpha-1/\beta)/R$ and
$Q_3=((1-1/\alpha)/2+1/\alpha-3/L)/(3R)$, so the baseline
deficit is $B_3^*=6\lambda-12Q_3$.
With the gain notation of the direct comparison in Proposition~\ref{hh10:forward},
$s=3(g_0(2,w_0)+g_1(2,w_1))$ satisfies
\[
 s>1.0361402,\qquad
 12\Phi^+/\log 2+(3+B_3^*)\log_2 3+B_2<1.399033.
\]
At $p\ge5$ the excess over $s$ per unit of $e\log_2 p$
exceeds $.06628$ at order five and $.09618$ from order six,
using weights $(.407,.309)$ and $(.429,.319)$. If $p\mid e$,
use $(.51,.32)$ and derivative fraction $1-10^{-6}$ for
an excess above $.168$.

For orders four and five at three use
the active ternary contacts and weights in Appendix~\ref{auxm}.
At order four the short contribution becomes
\[
 -\lambda/2+Q_3+
 \frac{\log(L/(3\alpha))+\log(3/\beta)-2S_0}{20R}
\]
since the unpaired first-order interval starts at $\beta$.
For the other three contacts $H$, take the stated multiplier
$w$. The $11$ bonus integrates to
$[H(1-1/\alpha)-3Hw\log\alpha]/(3R)$, and at $H=1$ the
$21$ bonus adds $(1/\alpha-3/L)/(3R)$. Drop the remaining
nonnegative bonuses. The resulting charges exceed $.56819$
and $1.448$ bits respectively. For orders six and higher the
two direct deficit formulas in Appendix~\ref{auxm} alone give more than
$1.517$ bits. Thus the first two rows permit $P=.56819,.9303$,
respectively. In the last row take $E=7\cdot.046\log_2 11$
as in Lemma~\ref{lem:even5exception}.

Intersect $.0361402a+P<1.399033+F_0(a-c)$ with the same
reverse comparison at $i/65536$ as in
Lemma~\ref{lem:even5exception}, subtracting $i/65536$ from
the maximum for the bound on $c$. The rational enclosures
are in \path{new_witt.py}.
\end{proof}
% This corollary depends on the Witt proposition. The GPU test of the pure
% family belongs to a separate statement.
\begin{cor}\label{cor:evenpole-extension}
With the assumptions of Proposition~\ref{prop:evenpole121},
Lemma~\ref{lem:even5exception} and the additional finite test
below, the reduction for $n=7$ in Lemma~\ref{lem:even5exception}
extends to $a\ge118.34$.
\end{cor}
\begin{proof}
Only $118.34\le a<118.59$ needs consideration. The first two
rows of Proposition~\ref{prop:evenpole121} require $A=x^4$
with $x$ squarefree and coprime to six. The last row permits
only $C=128y^6$ or $C=128\cdot5^7y^6$. In the latter case
$5\nmid x$ and $x\equiv\pm1\bmod9$ as before.
Use the same directed window construction, now with
$(\rho,V)=(.0361402,1.399033)$, $E=7\cdot.046\log_2 5$
and strips of width $.01$. The 25 strips generated by
\path{extra_windows.py} contain $3\,010\,450$ admissible
values of $x$ and $695\,448\,444$ pairs. The counts are independent of the character test. The expanded
signed test of \path{exception.cpp}, taken as a finite input,
excludes the exceptional shape on this whole interval.
\end{proof}
\begin{cor}\label{cor:even-ternary}
Under the comparison and local hypotheses of
Proposition~\ref{prop:evenpole121} and
Lemma~\ref{lem:even5exception}, retain the
reciprocal cancellation at three in Appendix~\ref{auxm}.
For $J=A-C>0$, the following bounds are strict.
\[
\begin{array}{cc|l|r|rr}
 m&n&\text{condition}&i&a<&c<\\\hline
 5&0&A=32x^4,\ x\ \text{squarefree},\ 3\mid x&210218&110.212&107.004\\
 0&7&3\mid A&404213&111.912&105.744
\end{array}
\]
\end{cor}
\begin{proof}
For $n=7$ the second row of Proposition~\ref{prop:evenpole121}
already suffices unless $A=x^4$ with $x$ squarefree.
Thus $v_3(A)=4$ in both cases. Take $P=.237,.56819$,
respectively. Unless $C=2^n y^6$ with $y$ squarefree and
prime to six, the available reverse charges are at least
$.78436,.74766$ by Corollary~\ref{sx17:upper}.

For this remaining shape, $A/81\equiv-C\bmod3$ in both rows.
In the reciprocal comparison write
$f^2=A$, $g^2=A-C$ and $Y=-(f+g)/(f-g)$.
The unit $f/(9g)$ has square congruent to one modulo three,
so one sign gives $1-Y=2f/(f-g)\equiv9\bmod27$.
On this fibre the six improved derivatives of
Appendix~\ref{auxx} have valuation at least $-1/6$.
With the reciprocal parameters $(L,\alpha,\beta)$ from
the row for five in Appendix~\ref{auxx} and the row for seven in Appendix~\ref{auxx},
the paired patterns at three are $12,11,21$ since
$1<\beta/3<\alpha<L/3$. Only $12$ loses a third of an upper
unit. Thus the reverse saving in bits is at least
\[
 \frac{2\log_2 3}{1-1/L+1/\alpha-1/\beta}
 \left(\frac1\alpha-\frac13\right)
 >\begin{cases}
  1.03321 & (m=5),\\
  1.12910 & (n=7).
 \end{cases}
\]
This supplies the same lower charges in both alternatives.
Use the original direct comparison at $m=5$ and the improved
one at $n=7$. Splitting at the indicated $i/65536$ gives
the bounds, as checked in \path{extra_ternary.py}.
\end{proof}
\subsection{A quadratic character restriction for differences with an even input}
The remaining pure powers must satisfy a quadratic residue
condition at every prime dividing the output. Its use requires
only the factorization of the candidate difference.
\begin{lem}\label{lem:split5}
Suppose $A=32x^4$, $C=y^6$ or $A=x^4$, $C=128y^6$, with
$(A,C)=1$ and $A>C$. Every odd prime $p\mid A-C$ is congruent
to $1$ or $7$ modulo eight.
\end{lem}
\begin{proof}
Modulo $p$ all the bases are units. In the first case
$2=(y^3/(4x^2))^2$, and in the second
$2=(x^2/(8y^3))^2$. The supplementary law for two gives the claim.
\end{proof}

\begin{lem}[Pure tests in the two upper intervals]\label{v9:pure}
Use the difference bounds of Theorem~\ref{dr18:cut}, the indicated
divisibility restrictions and the pure computations below.
On the respective intervals $110.94\le a<114$ and $118.34\le a<121$
there is no primitive powerful difference of the form
$2^m x^4-2^n y^6$ for $(m,n)=(5,0),(0,7)$ respectively,
with $x,y$ odd squarefree, $3\nmid y$ and $3\nmid x$ except in
the first interval below $113.38$.
\end{lem}
\begin{proof}
Use the strip construction and the two pure tests detailed
immediately below, starting directly with the stated $x,y$.
The strips require only the two profile inequalities and the
displayed restrictions. Their coverage and the finite verdict
are independent of the reduction of other inputs to this form.
\end{proof}

\begin{thm}\label{thm:evens5}
At $(2,4,6)$ assume the reductions of Lemma~\ref{lem:even5exception} and, for $n=7$, Corollary~\ref{cor:evenpole-extension},
the preceding height exclusions of Theorem~\ref{dr18:cut} and the tests
below. For a primitive powerful difference $A-C>0$ the two
even cases satisfy the following strict bounds.
\[
\begin{array}{cc|rr}
m&n&a&c\\\hline
5&0&110.94&108.493\\
0&7&118.34&111.734
\end{array}
\]
\end{thm}

\begin{proof}
Cover the two intervals in Lemma~\ref{lem:even5exception}, with the extended interval for $n=7$, by $b\le a<B=b+.01$. Use $N=65536$ and choose integers $i,j$
satisfying
\[
 (V+F_0(i/N))/\rho<b,\qquad
 j/N+(M+\mathcal L_*(j/N))/\tau<B .
\]
The first inequality implies $u<i/N$. If $u\ge j/N$ then
$c<B-j/N$. For smaller $u$ the same conclusion follows
from the second inequality. Round the interval
$(b-i/N,B-j/N)$ outwards to thousandths, obtaining endpoints
$l,v$. We use all pairs of odd squarefree integers in
\[
 2^b\le2^m x^4<2^B,\qquad 2^l\le2^n y^6<2^v .
\]
Require $3\nmid y$, and also $3\nmid x$ except in the first
row when $b<113.38$, by Corollary~\ref{sx17:upper}. The script
\path{windows5.py} verifies both cuts with rational enclosures
and adjusts the four endpoints by integer powers.

Remove each prime through $127$ to its full order and reject
order one. A powerful remainder would have the form $z=w^2t^3$
with $\min(w,t)^5\le z<2^{121}$. By Lemma~\ref{lem:split5} it is
enough to keep the $839\,131$ integers $f$ with $f^5<2^{121}$
having only prime factors above $127$ congruent to $\pm1$ modulo
eight. These include one. Their largest element is $19\,271\,951$.
For $f=t$, the quadratic characters of $z$ must agree with those
of $f$. For $f=w$, the cubic residue classes of $z$ must agree
with those of $f^2$ modulo the trial primes that are one modulo
three. All the residues in these comparisons are units.

The device uses $22$ quadratic and $13$ cubic characters, storing
every integer with each character vector. A pair reaches the host
if some entry in either matching list divides $z$. The host checks
the two lists by exact division and square or cube roots and then
checks coprimality. With noncoprime bases the character restriction
need not hold, so the exclusion is only for primitive pairs.
\[
\begin{array}{cc|r|r|r|r}
 m&n&\text{strips}&\text{pairs}&\text{sent to host}&\text{primitive hits}\\\hline
5&0&306&206\,139\,941\,565&203\,212&0\\
0&7&266&616\,985\,552\,754&684\,904&0
\end{array}
\]
Separate sieves reconstruct the ordered bases of every strip.
Their digests agree with the device inputs. For a positive control
we ran $20\le x\le60$, $0\le y\le3$ in both placements, including
the boundary $y=0$ to supply known powerful values. The two
outputs of $41$ and $43$ pairs agree entry by entry with trial
division on these small boxes.

This proves both bounds on $a$. For $a<b$ we have
\[
 c<\max\{b-i/N,(M+\mathcal L_*(i/N))/\tau\}
\]
by splitting at $u=i/N$. Use $(b,i)=(110.94,160390)$ and
$(118.34,432954)$, respectively, to obtain the bounds on $c$.
\end{proof}

\subsection{A finite test for the odd sum above $126.75$ bits}

Above this threshold the exceptional prime factors in the
odd sum belong to a short list. The following test exploits
that restriction before searching the fourth powers.
\begin{lem}\label{lem:odd-sum-rows}
Assume Proposition~\ref{prop:odd-refined} and its hypotheses.
For an odd sum $J=A+C$ with $A>C$ at $(2,4,6)$, suppose
$a=\log_2 A\ge126.75$. Then
\[
 A=x^4,\qquad C=p^7z^6,\qquad p\in\{11,19,23,31\},
\]
where $x,z$ are squarefree and $(xz,6p)=(x,z)=1$.
The following rows count a covering set of pairs $(x,z)$.
The last column omits the test $(x,z)=1$.
\[
\begin{array}{r|r|r}
 p&\text{windows}&\text{positions}\\\hline
 11&73&23\,703\,844\,444\\
 19&73&19\,062\,329\,991\\
 23&57&2\,925\,944\,168\\
 31&29&1\,604\,974\,317\\\hline
 &232&47\,297\,092\,920
\end{array}
\]
\end{lem}
\begin{proof}
By Corollary~\ref{sx17:upper}, $A=x^4$ with $x$ squarefree and $3\nmid x$.
Proposition~\ref{prop:odd-refined} gives $3\nmid C$.
Use $c=\log_2 C$, $u=a-c$, and write
\[
 D(u)=\frac{2.12610+F_1(u)}{.036509},\qquad
 R_e(u)=\frac{15.348424-e+L_1(u)}{.17982055}.
\]
The comparisons give $a<D(u)$ and $c<R_e(u)$ whenever $E\ge e$.
Here $D$ decreases and $R_e$ increases. At $r=668980/65536$,
both $D(r)$ and $r+R_{1.84}(r)$ are strictly less than $126.75$.
Splitting at $u=r$ proves $E<1.84$.

As $4\mid J$, we have $C\equiv3\bmod4$. Some prime
$p\equiv3\bmod4$ occurs to odd order. An order of at least nine
costs at least $9(.10435)\log_2 7>1.84$. Order seven at seven
costs at least $7(.19052)\log_2 7>1.84$. Put
$e_p=7(.048641)\log_2p$ using the rate of
Proposition~\ref{prop:odd-refined}. We have $e_{43}>1.84$
and $e_{11}+e_5>1.84$. Thus only the four indicated seventh
powers remain and every other prime of $C$ has order six.
For $p=11,23$ one has $3\mid J$, hence $9\mid J$ and
$x^4\equiv-p^7\bmod9$ since $z^6\equiv1\bmod9$.

Set $B=65536$ and $a_0=h/100$, $a_1=(h+1)/100$ for
$12675\le h<12748$. These bands cover the range by
Theorem~\ref{os18:sum}. The script \path{grid.py} chooses integers
$i,j$ satisfying
\[
        i/B+R_{e_p}(i/B)<a_1,\qquad D(j/B)<a_0.
\]
Consequently $u<j/B$. For the upper bound on $c$, use
$c<R_{e_p}(i/B)$ if $u\le i/B$ and $c=a-u$ otherwise.
This gives
\[
        a_0-j/B<c<\min(117.50,a_1-i/B).
\]
The script uses \path{new17/six/core.py} to validate the strict
inequalities, with $e_p$ rounded down. It encloses the integer
bases in half-open intervals. The endpoints for $x$ follow from
$x^{400}$ compared with $2^h$ and $2^{h+1}$. For $z$ round the
bounds on $c$ outwards to multiples of $1/B$. For a rounded
value $k+r/B$, $0\le r<B$, start with $q=2^{180+r}$ and replace
$q$ by $\lfloor\sqrt{2^{180}q}\rfloor$ sixteen times. The error
in units of $2^{-180}$ stays below two by the derivative bound
$1/2$. Compare $p^7z^6$ with the resulting lower and upper
enclosures after multiplication by $2^k$.

Independently \path{count.py} uses
$\mathbf1_{\rm squarefree}(x)=\sum_{d^2\mid x}\mu(d)$, with
$\mu$ here denoting the M\"obius function. For each $d$ coprime
to $6p$ the conditions on $x/d^2$ are periodic modulo $18p$.
Counting these residues and enumerating eligible $z$ gives the
displayed products summed over the windows.
\end{proof}

\begin{cor}\label{cor:odd-sum-rows}
For the odd sum under the hypotheses of Proposition~\ref{prop:odd-refined} and the following finite verification, $a<126.75$ and $c<117.134$.
\end{cor}
\begin{proof}
In each window we check $J=x^4+p^7z^6<2^{128}$
at the upper corner. Since $4\mid J$, after removing all
primes through $127$ the remainder is below $2^{126}$.
Use the two character tables described in the proof of
Theorem~\ref{thm:evens5}, now with all $4\,388\,283$ integers
$f$ prime to the trial primes satisfying $f^5<2^{126}$.
No splitting condition modulo eight is imposed.
One window at $p=31$ has no eligible $z$. Of the pairs in
the remaining $231$ windows, 47\,141 reached the exact host
test and none gave a primitive powerful sum. A separate
reconstruction of the ordered bases checks all input digests.
This gives the first inequality. For the second assume
$c\ge117.134$. By Corollary~\ref{sx17:upper} and
Proposition~\ref{prop:odd-refined}, $A$ is a fourth power
and $3\nmid C$. The same residue argument gives $E\ge e_{11}$.
With $r=630251/65536$ the script checks
$r+R_{e_{11}}(r)<126.75$. If $u\le r$ use the reciprocal
bound and otherwise $c=a-u$. In both cases
$c<126.75-r<117.134$, a contradiction.
\end{proof}

\subsection{One further interval for the odd difference}
For the odd difference one can move the upper endpoint again
by imposing the direct and reciprocal restrictions at the same
value of the ratio.
\begin{cor}\label{cor:odd-diff5}
Assume Lemma~\ref{lem:q246-slice} with its hypotheses and
the additional computation below. For odd $A,C$ at $(2,4,6)$,
a primitive powerful difference $A-C>0$ requires
$a<144.290$ and $c<137.852$.
\end{cor}
\begin{proof}
Only $144.290\le a<144.300$ remains to test. Retain the
direct comparison of Lemma~\ref{lem:q246-slice}. Substitution
of $422518/65536$ in the decreasing bound for $a$ gives less
than $144.290$, so $c>144.290-422518/65536$.
Together with $c<137.860$ this puts $A=x^4$, $C=y^6$ in the box
\[
 72\,261\,091\,719\le x\le72\,386\,419\,204,\qquad
 8\,237\,724\le y\le8\,254\,027 .
\]
We used the four arrays in Lemma~\ref{lem:q246-slice} with the
same residue tests. Of 46\,036\,962\,459 positions, 1\,454\,767 passed the array tests and 1\,341\,724 of those were coprime. No coprime pair had two powerful odd parts. The congruence count in
\path{verify.py} reproduces the number of pairs separately
for each sign and residue. It also checks the endpoints with
the enclosures of Theorem~\ref{dr18:cut}. Finally, splitting the
reverse comparison at $421984/65536$ gives
$c<137.852$ from $a<144.290$.
\end{proof}

After both finite exclusions, repeat the two enumerations of
Proposition~\ref{prop:odd-refined}. For $J=A-C$ use $a<144.290$
and $c<137.852$. For $J=A+C$ use $a<126.75$ and $c<117.134$.
The script \path{post.sh} checks agreement on the resulting
upper counts of distinct $C$.
\[
\begin{array}{c|rr}
J&\text{all retained}&\text{allowing }A\text{ outside }\mathcal F\\\hline
A-C&6\,020\,313&2\,021\,672\\
A+C&590\,086&255\,820
\end{array}
\]
Here $\mathcal F$ denotes the fourth powers of squarefree integers.

\section{Signed fifth powers and the remaining squares}\label{sec:five5}
The tests at three and five leave a square with root coprime to $30$.
We first sharpen one local estimate and then test a larger list
that does not depend on this saving.
\subsection{The nine cases at exact order six}

Exact order six is the first exceptional ternary order above
the basic exponent five. The nine profiles give independent
restrictions on the same pair of exceptional factors.
\begin{prop}\label{prop:six-at-three}
Under the hypotheses of Proposition~\ref{prop:pole255}, assume
$h\ge144.06$ and $3^6\Vert A$. Then $Y=1$. For even $A$ we have
$X=3^6$. For even $C$ we have
\[
 \frac{X}{3^6}\in
 \{1,5^6,5^7,7^6,11^6,13^6,17^6,19^6\}.
\]
\end{prop}
\begin{proof}
We need only the second profile of
Proposition~\ref{f18:list}. Since $3\nmid C$, the direct
dihedral parameter has order six at three. In the notation of
the ternary scores in Appendix~\ref{auxy}, the six short rows have depth
$H=3/2$. Lemma~\ref{lem:ternary-integral} gives
$\nu(\partial t)\ge H$. We may therefore use the isolated
lower bound $H g_0(.47375,200000)$ on these rows, with
derivative fraction $1-1/200000$. Relative to the old score,
including its joint corrections at $D=1$, the increase on the
six rows together exceeds $.310114$. Keeping the long rows
unchanged, we may replace $T_6=1300278$ by $1610392$.

Put $X'=X/3^6$. Write $E'$ for the ordinary charges from $X'$
in bits and set $\Lambda=E'+.110962\log_2Y$. With $f$ and $d_*$
as in Appendix~\ref{auxy}, the second profile gives
\[
 \Lambda<V+f(d_*(h))+.110962(h-d_*(h))-.092030h
       -1.610392\log_2 3 ,
\]
where $V=.744287$ for even $C$ by
Proposition~\ref{prop:pole255} and $.119602$ for even $A$.
The order at three alone gives
$D'\ge6\cdot.072873\,\ell(3)>.692$.
Use $.692$ for $D'$ in $d_*$ and round as in Appendix~\ref{auxy}.
For even $C$ the right side is below $1.202$ at $144.06$
and $1.140$ at $149.212$. Convexity gives $\Lambda<1.202$
throughout. For even $A$ the same argument gives $\Lambda<.578$.

If $Y>1$, then $Y\ge5^5$, contradicting either bound.
For $p^e\Vert X'$ the following are lower bounds on the charge
in units of $\log_2 p$.
\[
\begin{array}{c|rrrr}
 e&5\ (p=5)&6&7&\ge8\\\hline
 &.753115&.253261&.466327&.657424
\end{array}
\]
For the last column we may keep the weights at eight, since
the derivative fraction and the resulting score cannot decrease.
The smallest possible charge exceeds $.578$, so $X'=1$
for even $A$. For even $C$, two distinct primes would cost at
least $.253261\log_2 35>1.202$. The table also removes order
five, orders at least eight and order seven at $p\ge7$.
Finally, if $X'=p^6$ with $p\ge23$, then
$D'>.692+6\cdot.022425\,\ell(23)>1.300$.
Using $1.300$ at the same endpoints gives $\Lambda<1.129$,
whereas $.253261\log_2 23>1.145$. This leaves just the stated
possibilities. The script \texttt{single\_profile.py} checks the
charges and endpoints. As a cross-check, \texttt{order\_six.py}
reproduces the nine cases from the signed lists.
\end{proof}

\subsection{Excluding the remaining high orders at three}

The preceding list leaves only the higher ternary orders to
be checked. Their larger local charges permit a shorter search
than the unrestricted one.
\begin{thm}\label{thm:v5upper}
Use the assumptions of Theorem~\ref{thm:upper255} and
Corollary~\ref{cor:order255}, including $\mathsf S$ and the two-digit
calculation at two. With the additional finite tests below,
every primitive $(2,5,5)$ witness with $A>C$ satisfies
\[
 h<148.75,\qquad
 h\ge144.06\quad\Longrightarrow\quad v_3(A)\in\{0,5\}.
\]
In particular, when $3\mid A$ in this interval, exactly one
factor of three occurs in the squarefree fifth-power base $u$.
\end{thm}
\begin{proof}
For $144.06\le h<149$, start with the $2\,126$ ordered pairs for even $C$
from Proposition~\ref{prop:pole255} and the $440$ for even $A$ from Corollary~\ref{f18:tail}, counting the parity as
part of the pair. Remove the $22$ cases of
Corollary~\ref{cor:order255}. This gives $2\,544$ pairs.
We deliberately keep the full list for order six, so that
the test does not depend on the improved coefficient at three.

We perform two disjoint calculations. On $148.75\le h<149$,
use all remaining pairs. Below $148.75$, select only
$v_3(X)=8,7,6$, for which the earlier corollary gives $Y=1$.
Use the intervals $[i/8,(i+1)/8)$ with $1190\le i<1192$ in
the first calculation and $1152\le i<1190$ in the second.
The latter starts at $144$, an outward enlargement for generating
windows only. The logical conclusion starts at $144.06$.

Apply the window construction of Theorem~\ref{thm:upper255}
with $D_0=149$, valid since $d=h-\log_2 C\le h$,
and the nine revised constants for even $C$. In particular
we round the bounds on $\log_2|w|$ outwards on the grid with
denominator $1024$. The same residue tests, signed progressions
and prime masks apply since $J=z^2$ and $(z,30)=1$.
The following table records pairs having nonempty windows
and the signed positions actually tested. A position consists
of $u$ and one signed value $w$, for a fixed ordered pair.
\[
\begin{array}{l|r|r|r|r|r}
 \text{selection}&\text{pairs}&\text{windows}&
 \text{positions}&\text{through }83&\text{through }251\\\hline
h\ge148.75&2\,418&4\,834&94\,029\,115\,986\,044&157\,105\,650&0\\
v_3(X)=8&39&1\,443&23\,619\,111\,301\,462&39\,541\,467&0\\
v_3(X)=7&110&4\,002&39\,756\,079\,280\,464&69\,583\,584&0\\
v_3(X)=6&30&1\,094&46\,086\,279\,067\,641&78\,140\,050&1
\end{array}
\]
A second program factors the coefficients independently and
checks the outer endpoints by exact powers. It also checks
the omitted intervals, where the two inequalities are incompatible
or no integral $u$ is possible. A third program computes the
numbers of progressions and positions from congruences and agrees
for each ordered pair. Exactly one position survived through $251$. It occurs in
the sum with even $A$, and a short certificate is
\[
 J=729(182084858)^5+(46791889)^5\equiv170\bmod277,\qquad
 170^{138}\equiv-1\bmod277 .
\]
The modulus is prime, so Euler's criterion excludes a square.
The exact integer test and a separate replay between consecutive
squares agree with this calculation. This excludes the upper interval
and all three remaining orders above five. Since $A$ is five-full,
$v_3(A)=5$ whenever $3\mid A$ in the remaining upper range.
\end{proof}

\section{Additional local and finite restrictions}\label{sec:extra6}
The differences with one even input below use the earlier direct and reciprocal
comparisons and a corrected exceptional search. At five we separate
the gain from an unramified lift at three from the tests that
only require the preceding signed windows.
\subsection{Two improvements for differences with one even input}
\label{sec:evens6}

Let $A>C$ and $J=A-C$ form a primitive witness of signature
$(2,4,6)$. Write $a=\log_2 A$, $c=\log_2 C$, $u=a-c$ and
$(m,n)=(v_2(A),v_2(C))$. We use the comparisons of
Theorem~\ref{dr18:cut}, with their local rules at the weights specified
below. The two improvements concern different fibres. At $m=5$
the lower second reading restricts the third slot on a measured
branch. At $n=7$ the reciprocal pole admits the two-digit argument
of Lemma~\ref{lem:pole255}.

\begin{prop}\label{prop:even6coeff}
Under these hypotheses and the order charges of
Appendix~\ref{auxx} and Proposition~\ref{prop:evenpole121},
the following strict inequalities hold.
\[
 \rho a+P<V+F_0(u),\qquad
 \tau c+E<M_*+\mathcal L_*(u).
\]
\[
\begin{array}{cc|rrrr}
 m&n&\rho&V&\tau&M_*\\\hline
 5&0&.037203&.088220&.18080513&18.541523\\
 0&7&.0361402&1.399033&.1860427&16.351378
\end{array}
\]
Keep the old nonnegative charges $P,E$ and increase the direct
charges at three for $m=5$ to $.55230,1.44542$ at orders four
and five, respectively. Neither row needs the mixed rule $\mathsf S$.
\end{prop}

\begin{proof}
For $m=5$ use the direct profile of Appendix~\ref{auxx}. Its order is
one on $[1,5)$ with a second layer on $[\alpha,2)$, where
$\alpha=1.119148$. Keep the odd-prime weights $.37295,.28338$
and put $d=5/4$, $R=.3+1/\alpha$. At two both types of
measured coordinate $t$ have $\nu(t)=5/2$ and
$\nu(\partial t)=1/2$ by Appendix~\ref{auxd}. Use absolute weight
$w=.7783$ at a short target and zero at a long one. We claim
the following shifted gains in units of slot zero for $x=wz$.
\[
\begin{array}{c|c|c|c}
 z&\text{pattern}&\text{short}&\text{long}\\\hline
 {}[1,\alpha)&111&9/8+x/2&1\\
 {}[\alpha,d)&211&15/8&3/2\\
 {}[d,2)&21&\min(1+x/2,9/4-x/2)&1
\end{array}
\]

Write $V_i=\theta\varphi^i V$, $W_i=\theta\varphi^i W$
for integral Witt inputs. The short flag replaces $V$ by
$T_xV$, where $T_x$ is a bracket of valuation $x$.
The shift subtracted per layer in slot $i$ is $2^ix/2$,
before multiplication by the mass $2^{-i}$.
Start with rational shifts, as in Lemma~\ref{d18:weighted}.
On $111$ we have $3/4<x<1$. The first reading before shifting
has valuation at least $x$. Its kernel gives
$\nu(V_0)\ge5/2-x$ and hence $\nu(V_1)\ge1$.
The second pivot is at least $5/2$ before shifting. On the
two first kernels, $\nu(W_1)\ge2x-3/2$. Thus the last pivot
before shifting is at least
$\min(4x+1,5/2+4x-3)=4x-1/2$. This gives the first row.

For $211$ and $21$ read both bottom layers first.
Since $x>3/4$, their shifted contribution is at least
$1/2$. In the first kernel the quotient term at the second
reading is divisible by $T_x$ by Lemma~\ref{d18:weighted}. The other
term is $(\partial t)W_0$. Cancellation forces
\[
        \nu(W_0)\ge x-1/2,\qquad \nu(V_0)\ge2 .
\]
Reduction modulo two now gives $\nu(V_1)\ge1$ and
$\nu(W_1)\ge\min(1,2x-1)$. The next unshifted reading is
therefore at least $\min(2x+1,7/2)$. This proves the $21$ row.
In $211$, $x<5/4$ and the same lower kernel gives
$\nu(W_2)\ge\min(1,4x-2)=1$. Also $\nu(V_2)\ge1$.
Thus the unshifted last pivot is at least $7/2$, giving
$1+x/2+(7/2-2x)/4=15/8$.
The improvement uses the information on $W_0$ from the second
layer even when a third slot is present.

At zero weight read the two first equations before the
possible second layer. The two pivots contribute at least
$1/2$ together and $\nu(V_0),\nu(V_1)\ge5/2$ on their kernel.
The quotient $Z=(V+\langle t\rangle W)/\xi$ satisfies
$-2\theta_1Z=(t^2-t)W_1$, so $\nu(\theta_0 Z)\ge1/2$.
The lower second reading, if present, contributes at least
$1/2$. Lemma~\ref{lem:pole255} gives $\nu(V_2)\ge2$, hence
another $1/2$ when there is a top slot. This proves the long
column. The bounds extend to real shifts by continuity.

Integrate each column against $dz/z^2$. Subtract $wS_0$ from
the short integral and multiply their sum by $6/R$. The result
exceeds $6.511192$. The calculation of Appendix~\ref{auxx} now gives
the first direct row. At three use the charges in the proof of
Proposition~\ref{prop:evenpole121}, at the present profile.
Explicitly, use the short order-four correction of Appendix~\ref{auxm}
and the multiplier $.2814$ at the long contact. For order five
use $.2763,.2652$. Include the $11$ bonuses at the last three
contacts and the unit $21$ bonus at depth one from
Lemma~\ref{oc13:pivot}. The interval evaluations are in \path{witt.py}.

For $n=7$ keep the direct comparison of
Proposition~\ref{prop:evenpole121}. In the reciprocal comparison
of Appendix~\ref{auxx}, the pole has a locally rational parameter of
order $-5$ by Appendix~\ref{auxd}. As in
Proposition~\ref{prop:pole255}, the integral root $Z$ has
$Z^6\in\mathbb Q_2$ of order three. The local coordinate $\tau$
is within valuation $1/2$ of a primitive cube root of unity and
$\nu(\partial\tau)=-3/2$. On $121$ read both middle layers
first. They contribute at least $-3/4$ in bottom units. Their
kernel gives $\nu(V_1),\nu(W_1)\ge3/2$, hence the bottom
reading has valuation at least $1/2$. On its kernel
$V_0=-\tau W_0$. Lemma~\ref{lem:pole255} yields
\[
 V_2+\tau W_2\equiv-(\tau^4+\tau)W_0^4/2
                    \pmod{4\mathcal O}.
\]
Since $\nu(\tau^4+\tau)\ge1/2$, the valuation is at least $3/2$.
The total contribution is at least $-3/4+1/2+3/8=1/8$.
The former bound on this interval was zero in
the pole cost in Appendix~\ref{auxx}. For $L=4.901$,
$\alpha=1.2362$, $\beta=3.7083$, put
$R=1-1/L+1/\alpha-1/\beta$. Summing over twelve poles
improves the constant by
\[
 \frac{12}{8R}\int_1^{L/4}\frac{dz}{z^2}
   =\frac{3}{2R}(1-4/L)>.2065269 .
\]
Subtract this from $16.557904$ for the second reciprocal row.
The measured fibre and the odd-prime bounds are unchanged.
\end{proof}

\begin{lem}\label{lem:even6rates}
In the reciprocal estimates of
Proposition~\ref{prop:even6coeff}, let $p^e\Vert C$ be odd.
For $p=3$ the following additive charges in millionths of a
bit may be used in $E$.
\[
\begin{array}{c|rrrrrrr}
 e&6&7&8&9&10&11&12\\\hline
 m=5&2981240&2301245&2610104&4018391&3537520&3871027&4944843\\
 n=7&3093123&2385177&2606667&4110889&3649911&3925756&5068967
\end{array}
\]
For larger orders retain $3.84,3.614$ bits from
Appendix~\ref{auxx}. For $p\ge5$ and $e\ge7$
multiply $e\log_2 p$ by the rate in the next table, expressed
in millionths. Use the largest displayed $k\le e$ unless
$p\mid e$, when the last line applies.
\[
\begin{array}{r|rrr|rrr}
 &\multicolumn{3}{c|}{m=5}&\multicolumn{3}{c}{n=7}\\
 k&1000w_0&1000w_1&\text{rate}&1000w_0&1000w_1&\text{rate}\\\hline
 7&409&297&48269&425&300&46994\\
 8&413&312&81139&429&315&78859\\
 9&416&316&104415&432&319&101486\\
 10&418&318&120988&434&319&117769\\
 11&420&319&133199&436&319&129901\\
 12&421&319&142450&437&319&139143\\
 16&424&319&163606&440&319&160278\\
 20&425&319&173336&441&319&169999\\
 10^6&427&319&190535&443&319&187183
\end{array}
\]
\end{lem}
\begin{proof}
Use the two reciprocal profiles of Appendix~\ref{auxx}, row II,
and Appendix~\ref{auxx}. In the notation of
Proposition~\ref{prop:odd-refined}, the arguments of the
gain $g_i(k,w)$ correspond to derivative fraction $1-2/k$
and normalized weight $w$. At each $p\ge5$ the lower bound is
$3(g_0(k,w_0)+g_1(k,w_1))-s$, where $s$ is the order-six
slope at that profile. The choice of $k$ is permitted by
Appendix~\ref{auxm}, including the divisible case.

At three use the same proof as for reciprocal profile III in
Proposition~\ref{prop:odd-refined}. In both profiles
$1<\beta/3<\alpha<L/3$, so the paired patterns are unchanged.
For $i=0,1$ put $H=(e-3+2i)/2$ and $D=H-1$, raised to
$H-1/2$ if $3\mid2H$. With the reciprocal weights of
Appendix~\ref{auxm} and $f=3Hw$, use
\[
 U_i=H g_i(2H/(H-D),w)+
       \frac1{3R}\int_1^{L/3} q(z)\frac{dz}{z^2},
\,
 q(z)=\begin{cases}
 {}[2H-D-fz]_0^{H-D}&z<\beta/3,\\
 {}[H-fz]_0^1&\beta/3\le z<\alpha,\\
 {}[fz-3D]_0^1&\alpha\le z<L/3.
 \end{cases}
\]
Here $[t]_0^v=\min(v,\max(0,t))$. When $3\mid2H$,
Lemma~\ref{lem:ternary-integral} permits an alternative
with $k=10^6$, $w=.426,.319$ respectively and only the
middle integral retained. Use the better lower bound for
each $U_i$ in $(3+6\lambda-12Q_3-es+6U_0+6U_1)\log_2 3$.
The script \path{ternary.py} integrates the affine pieces
and rounds each lower enclosure down.
\end{proof}

\begin{thm}\label{thm:even6}
At $(2,4,6)$ let $A>C$ with $A-C$ powerful, $a=\log_2 A$,
$c=\log_2 C$ and $(m,n)=(v_2(A),v_2(C))$ one of the two rows
below. Assume the comparisons of Proposition~\ref{prop:even6coeff},
the difference rows of Proposition~\ref{sx17:list} and Corollary~\ref{sx17:upper},
the corresponding estimates of Proposition~\ref{aux6} and
Theorem~\ref{dr18:cut}, the pure tests of Lemma~\ref{v9:pure}
and the signed tests below. For the counts only, also use the
difference exclusion for $(4,7)$ in Theorem~\ref{frontb}, with
its hypotheses. The following bounds do not use mixed reflection.
\[
 \begin{array}{cc|rr|rr}
 m&n&a<&c<&\# C\text{ at most}&
       \# C\text{ allowing }W>1\\\hline
 5&0&109&106.978&213\,535&124\,700\\
 0&7&117.80&111.091&188\,439&52\,845
 \end{array}
\]
Here $W$ is the product of the full odd prime powers of
order at least five in $A$.
\end{thm}

\begin{proof}
We give the reductions independently of the earlier
$5^7$ exception test. The new calculation also covers the
exceptional ranges of Lemma~\ref{lem:even5exception} and
Corollary~\ref{cor:evenpole-extension}. In the earlier program
\path{five_exception.cpp}, the offsets used $C-A$ for a
positive difference $A-C$. Negation can change quadratic
characters. The replacement below uses the signed residues
of $A-C$ at every query.

For reproducibility, the finite search uses the slightly
weaker direct constant $.108193$ when $m=5$ and the reciprocal
constant $16.557904$ when $n=7$. It also uses the former charges
$.237,.576$ at orders four and five in $A$ at three when $m=5$.
Thus the new local improvements are needed only for the sharper
bounds following the search. Put $N=65536$ and
\[
 D_P(u)=\frac{V+F_0(u)-P}{\rho},\qquad
 B_E(u)=u+\frac{M_*+\mathcal L_*(u)-E}{\tau}.
\]
As $D_P$ decreases and $B_E$ increases, $a$ is less than
$\max(D_P(r),B_E(r))$ at any cut $r>0$.

For $m=5$ take $a\ge109$. A prime $p\ge5$ of order at least
five in $A$ costs at least $.886$ by Appendix~\ref{auxx}.
An order of at least six at three costs at least $1.490$.
The direct and reciprocal bounds with $P=.886,E=0$ exclude
these cases. For $n=7$ take $a\ge117.80$. By
Proposition~\ref{prop:evenpole121} we already have
$A=x^4$ with $x$ squarefree and prime to six.

Use $e_p=7r\log_2 p$ with $r=.04823,.046$, in row order.
For the two lower thresholds, the reverse charge alone cannot
reach $e_{29},e_{19}$, respectively. Indeed the cut numerators
over $N$ are $254874,509354$ at these charges. By the rates
of Appendix~\ref{auxx}, each threshold is exceeded by an order at
three, a seventh order at seven, distinct orders of at least
seven at two primes, a single order of at least nine, or
order eight at a prime at least seven. At five, order eight
costs at least $8\cdot.08110\log_2 5$ or
$8\cdot.078\log_2 5$, respectively, the latter exceeding
$e_{19}$. Consequently the odd part of $C$ is $dy^6$
with $y$ squarefree, $(y,6d)=1$, and $d$ as in the table.

For $m=5$, a fifth order at three on $A$ requires $d=1$,
since $(P,E)=(.576,e_5)$ already gives $a<109$.
A fourth order there with $d>1$ requires $d=5^7$,
using $(.237,e_{11})$ or $(.237,8\cdot.08110\log_2 5)$.
For $d=1$ the notation $32x^4$ permits $3\mid x$.

We obtain the following exhaustive upper endpoints for the
exceptional coefficients. In every row $x$ is odd and squarefree,
$(x,dy)=1$, and $y$ is as above. On the first line $3\nmid x$.
\[
\begin{array}{cc|c|c|l}
m&n&A&d&a\text{ below, in prime order}\\\hline
5&0&32\cdot3^5x^4&1&110.85\\
5&0&32x^4,\ 3\mid x&5^7&110.22\\
5&0&32x^4,\ 3\nmid x&5^8&109.41\\
5&0&32x^4,\ 3\nmid x&p^7,\ p=5,11,13&112.14,\ 110.68,\ 110.37\\
5&0&32x^4,\ 3\nmid x&p^7,\ p=17,19,23&109.88,\ 109.68,\ 109.33\\
0&7&x^4,\ 3\nmid x&p^7,\ p=5,11,13,17&
119.30,\ 118.34,\ 118.14,\ 117.82
\end{array}
\]
The script \path{families.py} verifies each cut using the
numerator recorded in \path{families.log}. Write
$A=fx^4$ and $C=gy^6$. When $3\nmid x$ and
$f\equiv g\not\equiv0\bmod3$, powerfulness forces
$9\mid J$ and hence $fx^4\equiv g\bmod9$.

For $b=h/100\le a<B=(h+1)/100$ choose integers $i,j$ with
$D_P(i/N)<b$ and $B_E(j/N)<B$. Then
$b-i/N<c<B-j/N$, by the argument of Theorem~\ref{thm:evens5}.
Round the endpoints outwards to thousandths and take integer
roots as in that theorem. The script \path{windows.py} makes
the pure windows and supplies the same routine for
\path{families.py}. The following counts allow noncoprime
$x,y$ in each window.
\[
\begin{array}{cc|l|r|r|r}
m&n&\text{type}&\text{windows}&\text{positions}&
  \text{primitive hits}\\\hline
5&0&\text{exceptional}&1156&7\,152\,525\,896&0\\
0&7&\text{exceptional}&240&4\,005\,067\,104&0\\
5&0&\text{pure}&194&138\,218\,681\,570&0\\
0&7&\text{pure}&54&147\,620\,043\,722&0
\end{array}
\]

For the exceptional rows, \path{exception.cpp} uses the
quadratic and cubic tests in the proof of
Lemma~\ref{lem:even5exception}. For each product of trial primes
the two offsets are $A$ and $-C$ reduced separately. At $2\,952\,821$ positions we also recompute the packed character data
from the integer $J$ itself and compare the verdict with the
unpacked division and integer-root test. We impose the
coprimality test on every powerful output. These calculations
replace the earlier exceptional checks, including their upper
ranges.

For the pure rows, use $110.94$ and $118.34$ as the upper
endpoints by the earlier pure tests. We repeat the device method
of Theorem~\ref{thm:evens5} on these additional windows, with
the same split-prime restriction and exact host check.
The two device runs sent $136\,233$ and $163\,952$ pairs to the
host, respectively. Independent M\"obius inversion in
\path{audit.py} verifies the list sizes on every row of both
computations. For the device test the program also reconstructs
both ordered input lists from odd progressions, compares their
digests and checks the reported powerful outputs.

Restoring Proposition~\ref{prop:even6coeff}, use the reciprocal
bounds at $u=132521/N$ and $439693/N$, respectively. For a
proved bound $a<H$, either $u\ge r$ gives $c<H-r$, or $u<r$
gives $c<B_0(r)-r$. These tests give the claimed bounds on $c$.

Finally, use only the difference comparisons and the mesh of
Corollary~\ref{os18:projection} with the revised height limits and the
coefficients of Proposition~\ref{prop:even6coeff}.
Use Lemma~\ref{lem:even6rates} for the reverse charges.
If $C$ has no prime of order six it is seven-full, contrary
to the assumed $(4,7)$ difference exclusion. Such a prime
is odd since $n=0$ or $7$. For the last column
of the statement partition $W>1$ by its least prime factor
$\ell$. The two direct tests may use the following lower
bounds simultaneously.
\[
\begin{array}{c|rrr}
 \ell&128\log_2 W&P\ (m=5)&P\ (n=7)\\\hline
 3&1014&1.44542&1.448\\
 5&1486&1.26220&1.33993\\
 7&1796&.89133&.93035\\
 \ge11&2214&1.09836&1.14645
\end{array}
\]
Exclude the first three rows whenever the indicated prime
divides $C$. The first row uses the ternary estimates above.
At five the least cost follows from the order-six rate,
since $5\mid5$. Elsewhere the order-five rate suffices.
As all tests weaken for smaller charges, one may merge the
last two rows when $7\nmid C$.
The script \path{project.cpp} first generates the odd part
of $C$ by adjoining prime powers in increasing prime order.
It tests the reverse inequalities at the largest ratio index
allowed by the direct ones. A second enumeration factors out
the sixth power of the product of all primes at least five of
exact order six. It tests the direct inequalities at the
smallest index allowed by the reverse ones. The two counts
agree, with outward rounding as in Appendix~\ref{auxx}. For comparison,
the preceding upper counts of Corollary~\ref{os18:projection} were $270\,354$
and $232\,474$. None of the retained $C$ is thereby shown to
admit a partner. The last two counts use the difference exclusion at $(4,7)$ only as specified above.
\end{proof}

\begin{cor}\label{cor:even6cuts}
Under the local comparisons of Proposition~\ref{prop:even6coeff}
and the cancellation of Corollary~\ref{cor:even-ternary},
the following strict bounds hold independently of the finite
search of Theorem~\ref{thm:even6}.
\[
\begin{array}{cc|l|r|rr}
m&n&\text{condition}&i&a<&c<\\\hline
5&0&W>1&126721&108.604&106.670\\
0&7&W>1&340111&109.581&104.391\\
5&0&3\mid A&175546&107.680&105.002\\
0&7&3\mid A&410464&111.236&104.973\\
5&0&3\mid C&268751&106.277&102.176\\
0&7&3\mid C&551494&114.674&106.259\\
5&0&3^6\Vert C&285106&103.799&99.449\\
0&7&3^6\Vert C&575956&113.043&104.255\\
0&7&C\notin\{128y^6,128\cdot5^7y^6\}&510110&117.741&109.957
\end{array}
\]
In the last row $y$ is squarefree and prime to $6$ and,
for the second shape only, prime to $5$ as well.
\end{cor}
\begin{proof}
Use $P=.89133,.93035$ and $E=0$ for the first two rows.
For the next two, if $W=1$ use $P=.55230,.56819$ and
$E=.78454,.76381$ respectively. For the ordinary sixth
powers the proof of Corollary~\ref{cor:even-ternary} gives
more, and in every other case the rates of
Lemma~\ref{lem:even6rates} suffice. When $W>1$ the second
row suffices at $n=7$. At $m=5$ an order of at least
five at three costs more than $1.40$, while an order of
four together with a second exceptional prime costs at least
$.55230+.89133$. With $P=1.40,E=0$ the cut $i=80149$
gives $a<105.514$, $c<104.291$. For the four rows involving
three in $C$, apply Lemma~\ref{lem:even6rates} with $P=0$.
For the last row take $E=7\cdot.046994\log_2 11$. A seventh order at seven costs
more by the divisible-order rate, as does any order above
seven or an active order at three. In each case use the
maximum of $D_P(i/N)$ and $B_E(i/N)$ for the bound on $a$
and subtract $i/N$ from that maximum for $c$, as certified
in \path{witt.py}.
\end{proof}

\subsection{Unramified coordinates at exact order five}
\label{sec:ternary5}

If $3^5\Vert A$, the ordinary tame derivative bound misses a
second constraint at the next Witt slot. The relevant row coordinates
are unramified at three. We use this fact before separating the
two evaluations.

\begin{lem}\label{lem:unr5}
Use the local rules of Appendix~\ref{auxl}, with $\nu(3)=1$.
Suppose a row has coordinate $t$ in an unramified extension
of $\mathbb Q_3$, with $H=\nu(t)\ge1$. For an orbit with orders
$21$, the unshifted first pivot at the upper slot is at least
$\min(2,H)$ after both lower readings. This holds with inputs
$T_xV,W$, where the bracket $T_x$ has valuation $x\ge0$.
For rational $t\in\mathbb Q_3$ the bound is two even if $H=1$.
For $12$ at zero weight, the lower pivot after both upper readings
is at least $2/3$.
\end{lem}

\begin{proof}
Write $\mathcal W=W(\mathcal O_{\mathbb C_3^\flat})$,
$\xi=3-[3]$ and $\theta_i=\theta\varphi^i$. Let $t^*$ be
the integral lift of $t$ in $W(\overline{\mathbb F}_3)$.
It agrees modulo $\xi^2$ with the algebraic lift after inverting
three, by uniqueness of the lift of a simple root. Its Frobenius
has evaluation $\sigma t$, where $\sigma$ is arithmetic Frobenius.
Write $B=T_x V$. On the common lower kernel,
\[
                  B+t^* W\in\xi^2\mathcal W.
\]
Indeed the first reading gives divisibility by $\xi$. In the
second reading the quotient with this lift has zero evaluation.
This gives the second factor of $\xi$ in the integral ring.
Therefore $\theta_1 B+t\theta_1 W$ is a sum of a multiple
of $(3-27)^2$ and $(t-\sigma t)\theta_1 W$. This proves the
first two assertions. At zero weight the upper kernel likewise
gives $\varphi B+t^*\varphi W\in\xi^2\mathcal W$.
Applying $\theta_{-1}$ and using
$\nu(3-3^{1/3})=1/3$ proves the last assertion.
\end{proof}

\begin{prop}\label{prop:ternary5}
Assume the inputs of Theorem~\ref{thm:v5upper}, the local rules
of Lemma~\ref{lem:unr5} and the same direct comparison with
the weights below. Suppose $144.06\le h<148.75$ and $3^5\Vert A$.
Put $\chi\equiv A/3^5\equiv Xu/3\pmod3$, with $\chi=\pm1$.
The following are upper bounds for the numbers of necessary
ordered pairs and their distinct projections, and for the
product of the projected coefficients.
\[
\begin{array}{cc|rrr}
\text{even term}&\chi&\#(X,Y)&\#(a_A,a_C)&a_Aa_C\\\hline
C&+1&587&565&4913\\
C&-1&542&527&3025\\
A&+1&141&140&625\\
A&-1&108&108&625
\end{array}
\]
\end{prop}

\begin{proof}
Use the direct fibre of equation~\ref{dh:fibre}, with
$y=-\varepsilon A/C$ for $J=A+\varepsilon C$. Write
$\rho=\zeta-\zeta^2$, $w^2=-y$, $z^2=1-y$, $U^3=z+w$,
as in Lemma~\ref{lem:ternary-integral}.
We have $z\in\mathbb Q_3$ and $w=\rho^5 c$ with $c$ an
unramified unit satisfying $c^2=y/3^5$. Over
$\mathbb Q_3(c,\rho)$, choose the root $U$ near $\delta=\pm1$
with $\nu(U-\delta)=3/2$. The involution fixing $c$ and
negating $\rho$ sends this root to $1/U$, by uniqueness near
$\delta$ and $(z+w)(z-w)=1$. It acts in the same way on the
other roots, since it inverts $\zeta$. It thus fixes the
projective row $[1-U:\zeta-\zeta^2 U]$ and its rational chart
coordinates. These belong to $\mathbb Q_3(c)$. Moreover,
$\varepsilon C\equiv J\equiv1\pmod3$, so
$c^2\equiv-\chi\pmod3$. If $\chi=-1$ then $c\in\mathbb Q_3$.

Retain the nine profiles of Proposition~\ref{f18:list},
with cuts $\alpha,\beta$, and put $r=\max(1,\beta/3)$.
The patterns $12,11,21$ occupy successive intervals of
$[1,5/3)$ cut at $r,\alpha$. For the six short rows, $H=1$.
At zero weight these patterns give savings in upper units
of $2,1,1+\mathbf 1_{\chi=-1}$, respectively, by
Lemma~\ref{lem:unr5} and the ordinary first kernel for $11$.
Use the larger of the original score and
\[
 \frac{2(1-1/r)+(1/r-1/\alpha)
       +(1+\mathbf 1_{\chi=-1})(1/\alpha-3/5)}{3R}.
\]
For the six long rows, $H=2$ and the derivative bound is $D=1$.
Use the normalized weights $z_1$ below. At frequency $u'$
put $x=2z_1u'$. We have $3x<2$. Keep the bonuses for $12,11$
from Appendix~\ref{auxy}. For $21$ use both lower readings first.
Lemma~\ref{lem:unr5} raises the unshifted upper first pivot
from $3x$ to at least two, hence the bonus $2-3x$.
The lower isolated bounds and the flag charge are unchanged.

The next table gives the new integer charges $T_5$ in profile
order. For each column add to the previous charge the floor
of $6\cdot10^6$ times the increase in the sum of the short
and long scores per row, rounding outwards as in
Appendix~\ref{auxy}.
\[
\begin{array}{r|r|rr}
 &1000z_1&T_5(+1)&T_5(-1)\\\hline
1&159&498206&571489\\
2&159&493724&567723\\
3&160&506314&586247\\
4&189&978179&1135215\\
5&159&501534&578224\\
6&184&608833&733363\\
7&180&663392&806153\\
8&163&562715&669879\\
9&193&1019815&1181600
\end{array}
\]
Starting from the $2566$ pairs of Proposition~\ref{prop:pole255} and Corollary~\ref{f18:tail},
the script \texttt{ternary.py} keeps $3\nmid XY$.
It intersects the nine height intervals with the additional
charge $T_5(\chi)\ell(3)/10^6$ on $A$, where
$\ell(3)=\lfloor1024\log_2 3\rfloor/1024$.
The reverse charge $D'$ is unchanged. The counts follow.
\end{proof}

\begin{cor}\label{cor:both5}
Under Proposition~\ref{prop:ternary5}, suppose $X,Y>1$.
Then $X=p^6$ for a prime $p$. If $A$ is even, the only case is
$\chi=+1$ and $(X,Y)=(7^6,5^5)$. If $C$ is even, the following
table gives the possible $Y$ and upper bounds for $p$.
A dash excludes the case.
\[
\begin{array}{c|rrrrrrr}
 Y&5^5&5^6&5^7&5^8&7^6&7^7&11^6\\\hline
\chi=+1&71&41&19&7&17&5&5\\
\chi=-1&47&29&13&-&11&-&-
\end{array}
\]
\end{cor}
\begin{proof}
For each list, \texttt{ternary.py} selects $X,Y>1$ and factors
both entries. Each has just one prime divisor, with exponent
six in $X$. For even $C$ there are $39$ pairs with $\chi=+1$
and $24$ with $\chi=-1$. Taking the largest first prime in
each nonempty group gives the table.
\end{proof}

\subsection{The exceptional factors when neither contains three}
\label{sec:sixth-candidate}

If three divides neither exception, the lower bounds for the
remaining primes increase. We use them to describe the
factorizations that can still occur.
\begin{prop}\label{prop:shape0}
Assume Theorem~\ref{thm:v5upper} and, if $3\mid A$, the additional
hypotheses of Proposition~\ref{prop:ternary5}. Suppose $144.06\le h<148.75$,
$X,Y>1$ and $3\nmid Y$. Then $Y$ is a prime power. The table
gives all possible shapes for $X$, with $p,q$ distinct primes.
The pair counts are upper bounds.
\[
\begin{array}{cc|rrr}
\text{even term}&X&\#(X,Y)&\rad(X)\le&Y\le\\\hline
A&p^6&40&73&7^7\\
C&p^6&268&373&23^6\\
C&(pq)^6&49&377&11^6\\
C&5^5&1&5&7^6\\
C&p^7&20&29&7^8\\
C&p^8&4&11&7^6
\end{array}
\]
In particular, only $25$ pairs in these lists can have $X$
outside the sixth powers. Such a pair requires $3\nmid A$.
\end{prop}
\begin{proof}
Theorem~\ref{thm:v5upper} gives $3\nmid X$. Of the $2566$
pairs of Proposition~\ref{prop:pole255}, keep those with
$X,Y>1$ and $3\nmid XY$. The script \texttt{classify.py}
factors the two integers independently by trial division.
There are $40$ pairs for even $A$ and $342$ for even $C$.
Each $Y$ has a single prime divisor. Grouping by the exponents
of $X$ gives the table. The last three rows contain exactly
four pairs with $Y\ge3^{12}$ and $21$ with $Y<3^{12}$.
If $3\mid A$, the last three rows are excluded by
Corollary~\ref{cor:both5}.
\end{proof}

\subsection{A prime sixth power on the larger side}\label{sec:residual6}
A single prime to order six in the larger input leads to a
particularly short list of possible exceptional factors on the
other side. We state that restriction separately.
\begin{thm}\label{thm:residual6}
Assume the hypotheses of Theorem~\ref{thm:v5upper} and the
finite tests of this subsection. Suppose $144.06\le h<148.75$.
In the notation of Section~\ref{sec:high},
\[
 Y\in\{1,3^6,3^7,3^8,3^9,3^{10},3^{11},5^5,5^6,5^7,5^8,7^6\}.
\]
If $X,Y>1$, then $X=p^6$ for a prime $p\le479$ coprime to $Y$.
If $X=1$, the values $5^5$ and $3^{10}$ are also excluded for $Y$.
Counting the even input as part of the data, the following are
upper bounds on the numbers of ordered pairs.
\[
\begin{array}{c|rrr|r}
 & X=1<Y&Y=1<X&X,Y>1&\text{total}\\\hline
 A\text{ even}&9&230&126&365\\
 C\text{ even}&9&855&551&1415\\\hline
 \text{both parities}&18&1085&677&1780
\end{array}
\]
No additional hypothesis at three from
Proposition~\ref{prop:ternary5} is used here.
\end{thm}
\begin{proof}
By Theorem~\ref{thm:v5upper} we may delete every pair with
$3^6\mid X$ from the list of $2566$. This leaves $2365$.
On that list take the following tests in order, each time
omitting pairs already tested.
\begin{enumerate}
\item Take $Y\ge500\,000$.
\item For $X,Y>1$ and $3\nmid XY$, take $X$ outside the sixth powers.
\item For $X,Y>1$, take $X$ with at least two distinct prime divisors.
\item For $X,Y>1$, take $X$ a prime power with exponent different from six.
\end{enumerate}
In each test use the $38$ intervals $[i/8,(i+1)/8)$,
$1152\le i<1190$, and the same nine profiles, bound $D_0=149$
and outward rounding as in Theorem~\ref{thm:v5upper}. The first
interval enlarges the lower end only for the arithmetic search.
For each ordered pair and each retained $u$, both signs occur
through $w=\pm v$ in the admissible progressions of
Theorem~\ref{thm:upper255}. The columns after the window count
give the number of signed positions and the numbers left after
the prime tests through $83$ and $251$.
\[
\begin{array}{c|rr|r|rr}
\text{test}&\text{pairs}&\text{windows}&\text{positions}&83&251\\\hline
1&201&7\,283&151\,389\,750\,177\,894&254\,820\,724&0\\
2&21&761&4\,799\,827\,485\,316&7\,318\,186&0\\
3&292&10\,886&8\,835\,096\,718\,220&13\,137\,263&0\\
4&71&2\,595&49\,678\,839\,891\,026&87\,005\,174&0\\
\end{array}
\]
The independent endpoint calculation accounts for every omitted
window, respectively $355,37,210,103$. A separate enumeration
without the prime masks agrees on the numbers of progressions
and positions for each pair. No position survived through $251$.
Thus none of the $585$ tested pairs can occur. Factoring the
remaining entries gives the restrictions in the
statement. In particular, the largest prime occurring as a
sixth root in the third column is $479$. The alternatives
$3^{11}$ and $7^6$ for $Y$ are both smaller than $5^8$.
\end{proof}

The restrictions on $Y$ apply even when $X=1$. The conclusion
on $X$ requires $Y>1$ and $X>1$. Intersecting this last case with
Corollary~\ref{cor:both5} under its additional hypotheses when
$3^5\Vert A$ leaves only $(7^6,5^5)$ for even $A$ and forces
$p\le71$ for even $C$. These are necessary conditions, with
no assertion that any of the indicated pairs occurs.

\section{Scope and open questions}
Omitting two would admit $1+1=2$ for every signature. In the
integral model the results leave two distinct questions.
At $(2,4,6)$ with the combined assumptions of Sections~\ref{sec:boundary}, \ref{sec:v5} and~\ref{sec:extra6}, one sum and three difference rows
with $A>C$ remain. The exhaustive calculation for $C-A$ does
not test these rows. At $(2,5,5)$ neither the heights below
$144.06$ nor the remaining squares prime to $30$ in
$144.06\le h<148.75$ with $v_3(A)=0$ or $5$ have been exhausted.

The finite tests concern explicitly specified integer sets.
Their interpretation as exclusions of primitive sums uses the
stated reductions, including the spectral comparisons of OpenAI.
For the difference in Theorem~\ref{frontg}, removing $\mathsf S$ still
leaves the all-real comparison and the earlier finite inputs.
The local calculations in Lemmas~\ref{lem:pole255}, \ref{lem:ternary-integral} and~\ref{lem:evenpole121} are independent of the global comparisons. Applying them to all the proposed rows requires
the quoted rules for the local readings.

Lemma~\ref{radius19:permlemma} concerns permutations at fixed
profile. For independently varying profiles Theorem~\ref{frontk}
gives a metric criterion, with the correction of
Corollary~\ref{ind:any} when it fails. Neither assertion
supplies the extra arithmetic tests in Section~\ref{sec:input}.

\section{Code and reproducibility}\label{sec:code}
The computational material used here is available in the public
repository \cite{campanacode}. Paths are relative to the root of
that repository at the cited revision of the main branch, unless
a different directory or historical revision is specified. Use
the archived versions of the programs, not the most recent
substitute for a specific search. Run all programs with assertions
enabled. The finite certificates are divided into
domain generation, arithmetic output tests, and independent
recounts or comparisons against stored records. These operations
have different logical roles: only the output tests determine
the finite arithmetic verdict, and their coverage is justified
by the corresponding mathematical reductions. None proves an
analytic hypothesis.

The following entry points provide a practical route through the
latest verification material. The detailed descriptions below
also identify the earlier programs used in the proofs.
\begin{itemize}[leftmargin=*]
\item The initial signed domains of Proposition~\ref{domains}
use \path{paper/series/v13/Reproduction/history/README.md}.
In that directory run \texttt{python3 -B e1\_inputs.py} to regenerate
the binary inputs (compare \path{e1_inputs.log}). Run
\texttt{python3 -B replay.py} for transcript reconciliation
(\path{replay.log}); its \path{--mode low} and \path{--mode both}
options run the arithmetic programs, as specified in the guide.
The latter is a recipe for a full replay, not a claim that this
edition repeated every historical second pass.
\item For the directed and short difference domains, the guide
\path{paper/series/v13/Reproduction/dyadic/README.md}
gives the public-prime invocations of \path{early.py},
\path{short.py}, and \path{fifth.py}. The Python checks
\path{compare.py} and \path{device_check.py} reconcile the records
and independently reconstruct the sparse input list, respectively.
The guide also gives the supplementary C++ run for the missing
values of $C$.
\item The exact factor test, end intervals and weighted-product
certificate have separate instructions in the directories
\path{exact/}, \path{tails/}, and \path{product/} under
\path{paper/series/v13/Reproduction/}. Their entry points are
\path{exact/check.py} and \path{exact/factors.py},
\path{tails/verify.py}, \path{tails/edge.cpp} and
\path{tails/m15.cpp}, and \path{product/weighted.py}.
The product guide also specifies the compilation and invocation
of the two original spacing and counting programs in
\path{paper/series/v3/Reproduction/II/spacing/}.
\item The completed searches at seven, the queue checks,
and the Witt statement checks have instructions in
\path{paper/series/v12/Reproduction/seven/README.md},
\path{paper/series/v12/Reproduction/queues/README.md}, and
\path{paper/series/v12/Reproduction/witt/README.md}.
The first guide distinguishes the device traversals from
\path{seven/check.py}, which reconciles the records; the second
checks the residue tables and queue invariants. The third requires
a separate checkout of the cited Witt repository.
\end{itemize}
The CPU tests use GNU C++17 (including 128-bit integers, GMP
or OpenMP where specified); the device tests use the stated CUDA
environment. The archived GPU runs and independently repeated
CPU or GPU passes are identified below. The public-prime options
remove the dependence on a private prime-list provider, not the
need for a GPU when executing a CUDA kernel.
The two original spacing programs and their logs are in
\href{https://github.com/sapinedamo/weak-campana-sums/tree/a2703f9e534b4ec6e1d1228a04b62e448d6cfd17/paper/series/Reproduction/II}{\path{paper/series/Reproduction/II/}} at revision \texttt{a2703f9}.
\def\UrlBreaks{\do\/}\def\UrlBigBreaks{}

\paragraph{Projection at seven}
In \path{paper/series/v10/Reproduction/seven/}, \path{replay.py}
evaluates the Gaussian integrals and smaller-factor counts and
rebuilds the projection in a temporary directory. It uses
\path{new14/seven/core.py}, \path{forward.py} and \path{retune.py},
then \path{new14/sevenplus/project.py}, \path{refine.py} and
\path{coherent.py}. In \path{new14/corner/}, \path{bounds.py},
\path{recount.py}, \path{final.py} and \path{check.py} reconstruct
the intervals, base lists and final columns and compare them with
the transcript of \path{corner.py}. The decompressed result is
compared byte for byte with \path{new15/seven/input.csv.gz}.
In \path{new15/bottom/}, \path{build.py} and \path{check.py}
reconstruct the partner intervals and check the archived counts.
These host checks leave the outcomes of the exhaustive searches
as finite inputs.

\paragraph{Independent orders}
In \href{https://github.com/sapinedamo/weak-campana-sums/tree/main/paper/series/v9/Reproduction/profiles}{\texttt{paper/series/v9/Reproduction/profiles}},
\path{profile_check.py} checks the construction and absorption of
eight offsets with eight possible values each. It separately
tests the clipping identity for four parameters in $[0,63]$.
Each test covers $16\,777\,216$ inputs on an NVIDIA RTX 3050.
The CPU implementation \path{cross_check.cpp} agrees. The
binary lists are checked by \path{lists.py} for $1\le Z\le255$ and $0\le 2w\le Z$. The logs record these finite diagnostics. The
proof of Theorem~\ref{frontk} uses none of the counts.

\paragraph{Current certificates}
In \path{paper/series/v6/Reproduction/} we used the following programs.
\begin{itemize}
\item \path{witt/signed_witt_v6.py} checks the parameters and
integer rounding in Proposition~\ref{prop:signed-witt}.
\item In \path{four/}, \path{witt.py} and \path{ternary.py}
bound the local charges. The inputs to the signed searches are
from \path{windows.py} and \path{families.py}. We ran
\path{exception.cpp} and the earlier \path{split5.py} from
\path{paper/series/v5/Reproduction/gpu/} on the new
\path{pure.txt}. The latter used the RTX 3050 Laptop GPU with
PrimeLabCUDA 2.0.0 and a separate comparison of its full prime
array. We used \path{audit.py} for both sets of counts and
\path{project.cpp} for the two enumerations of $C$.
\item In \path{five/}, \path{ternary.py} and \path{classify.py}
give the restrictions in Propositions~\ref{prop:ternary5}
and~\ref{prop:shape0}. In \path{search/}, \path{other.py},
\path{select.py} and \path{prime_cases.py} generate the windows.
We ran \path{upper.cpp} including \path{scan.cpp}, used
\path{verify.py} for the independent endpoints and
\path{independent.cpp} for the position counts. The program
\path{check.py} reconciles the four transcripts. We used \path{remaining.py} to export and check the residual pairs.
\end{itemize}

\paragraph{Revised Witt bounds and the remaining orientations}
The preceding programs and transcripts are in
\href{https://github.com/sapinedamo/weak-campana-sums/tree/main/paper/series/v5/Reproduction}{\texttt{paper/series/v5/Reproduction/}}.
\begin{itemize}
\item The certificate \path{witt/signed_witt_v5.py} covers
only the previous parameters.
\item In \path{odd/}, \path{charge.py} and \path{cut.py}
enclose the local rates and height cuts. We ran \path{odd.cpp}
and \path{audit.cpp} on \path{new18/odd/mesh.txt}, checked
by \path{new18/odd/validate.py}. In \path{sum/}, \path{grid.py}
produces the four families of windows, \path{count.py} counts
them independently and \path{post.sh} repeats the projections
after the final cuts. We used \path{odd_diff/square_slice.cpp}
and \path{odd_diff/verify.py} for the additional odd difference.
\item In \path{even/}, \path{new_witt.py} and
\path{extra_ternary.py} verify the new profiles and cancellation.
We used \path{five_windows.py} and \path{extra_windows.py} to set
the intervals, the superseded \path{five_exception.cpp} for the exceptional
factor at five, and \path{five_counts.py} for the independent
counts. The arithmetic routines come from
\path{new18/direct/bounds.py} and \path{new17/six/core.py}.
\item In \path{gpu/}, \path{windows5.py} produces the even
difference windows. We used \path{split5.py} for the even
differences and \path{sums.py} for the odd sums on an NVIDIA
GeForce RTX 3050 Laptop GPU. Both runs used PrimeLabCUDA 2.0.0
and compared the complete prime list with an independent sieve.
The public replay in \path{public.py} uses that sieve directly.
The scripts \path{check.py} and \path{../sum/check_sum.py} and \path{../sum/digest.py} reconcile
input digests and numerical records.
\item In \path{five/}, \path{single_profile.py} and
\path{order_six.py} verify Proposition~\ref{prop:six-at-three}.
In \path{search/}, we used \path{windows.py} and \path{verify.py}
for the eighth-bit intervals and checked their endpoints by
integer powers. We ran \path{upper.cpp} with \path{scan.cpp}
for both signs and \path{independent.cpp} for the counts.
The script \path{check.py} compares the transcripts. We used \path{record.py} to replay the last modular survivor and to check both adjacent squares.
\end{itemize}

\paragraph{Exhaustion and signed windows}
See
\href{https://github.com/sapinedamo/weak-campana-sums/tree/main/paper/series/v4/Reproduction}{\texttt{paper/series/v4/Reproduction/}}.
\begin{itemize}
\item In \path{difference/} we used V3's
\path{projection.py}, then \path{project_audit.py}, \path{domains.cpp}
and \path{masks.cpp} for the independent projection, array and mask
checks. The program \path{exhaust.py} generated the prime list with
PrimeLabCUDA 2.0.0 on an NVIDIA GeForce RTX 3050 Laptop GPU,
checked it against an ordinary sieve, ran the CUDA search
and performed the host tests. The private sieve is unnecessary
for replay with \path{public_replay.py}. The program
\path{check.py} reconciles the records. For the additional CPU
test we ran \path{sample.cpp} with the preceding edition's
\path{band.cpp} and \path{shape.cpp}.
\item In \path{output/} we used \path{windows.py}, \path{scan.cpp},
\path{controls.cpp} and \path{recount.py} for the case at five
and \path{windows3.py}, \path{scan3.cpp}, \path{controls3.cpp}
and \path{recount3.py} for the case at three. The program
\path{record.py} recovers the inputs reaching the exact test.
The program \path{periods.cpp} compares the periodic bit masks
with the scalar tests.
\item In \path{local/} we ran \path{dyadic.py} and \path{audit.py}
for the ordered pairs and \path{caps.py} for the radius bounds.
\item In \path{upper/} we used \path{windows.py}, \path{upper.cpp}
with the same \path{scan.cpp}, \path{independent.cpp} and
\path{check.py} for the last interval.
The programs \path{nine.py} and \path{order.py} supply the two
lists for Corollary~\ref{cor:order255}. We checked two rows by
direct evaluation in \path{direct.py} on the same GPU. We used \path{audit_windows.py} one level
above to check the endpoints of the signed windows independently
by raising integers to powers. The five-full programs
read the archived data and profile functions in \path{new18/five/}
and use the interval routines in \path{new17/large/}.
\end{itemize}

\paragraph{Programs retained from the preceding revision}
Under \href{https://github.com/sapinedamo/weak-campana-sums/tree/main/paper/series/v3/Reproduction/II}{\texttt{paper/series/v3/Reproduction/II}} the following directories contain the scripts and numerical records.
\begin{itemize}
\item In \path{witt/}, \path{signed_witt.py} checks the earlier parameters. For the revised parameters use the current certificate above. The underlying vanishing theorem and the polynomial argument are separate.
\item In \path{spacing/}, \path{spacing_extend.py} produces the table of integer thresholds for \path{spacing_new.cpp}. We ran that program and \path{spacing_parallel.cpp} and checked the totals with \path{spacing_count.py}.
\item In \path{reverse/}, \path{projection.py} rebuilds the input list, \path{window.py} and \path{high.py} perform the device searches and exact host tests, and \path{summary.py} verifies reported common divisors and compacts the transcripts. We used the CUDA backend of PrimeLabCUDA 2.0.0 and compared its primes with a complete ordinary sieve. The private prime generator can be replaced by the included sieve for replay. We ran \path{recount.cpp} on the entire input range and \path{band.cpp} with \path{shape.cpp} on the first five bands. The script \path{check.py} reconciles the counts and input digests.
\item In \path{quintic/}, \path{signed_windows.py} reads the factors and bounds in \path{new18/five/}. We used \path{signed_filter.cpp} for the search, \path{positive_controls.cpp} for planted examples and \path{count_windows.py} for the independent counts.
\item In \path{quartic/}, \path{run_tiles.sh} runs \path{square_slice.cpp} and \path{check_slice.py} checks the endpoints and counts.
\end{itemize}

\paragraph{Independent spacing checks}
In the series directory, \path{product_rates.py} verifies the numerical bounds of Section~\ref{prod10:sec} with rational intervals. In $G$ we split each band at every crossing of its affine functions. On a subinterval $[l,h]$ with active piece $\alpha+\beta u$, the integral is
\[
   \alpha(1/l-1/h)+\beta\log(h/l).
\]
The clipped functions in the dyadic calculation use the same formula after subdivision at the clipping thresholds. For each logarithm, divide out a power of two to reach $1\le x\le2$. With $t=(x-1)/(x+1)$,
\[
0\le \log x-2\sum_{j=0}^{44}\frac{t^{2j+1}}{2j+1}
\le \frac{2t^{91}}{91(1-t^2)}.
\]
The bound follows by summing the positive tail with denominator at least $91$. We round the resulting interval endpoints outwards on the grid $10^{-40}\Z$. For the lower estimate $\gamma+\log(2\pi)>2.41509$, use
$\gamma>H_{512}-\log512-1/1024$ with $H_n=\sum_{i=1}^n1/i$. Indeed strict convexity of $1/x$ gives
$\log(1+1/j)-1/(j+1)<(1/j-1/(j+1))/2$ by the trapezoidal bound, and the sum telescopes. For $\pi$ use Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$ with the first ten and five alternating terms, respectively. The resulting enclosure gives $E<1.186102,1.226744$ in the two rows. The script checks ordinary gains, ternary deficits, dyadic costs, and the displayed lower bounds on the odd product. For the refined calculation we ran
\path{paper/series/v13/Reproduction/product/weighted.py}.
It reconstructs the two sets of slot patterns and checks the
weighted gains before integration. On each interval it inserts
every crossing in the minimum and maximum operations, then
tests the affine difference at both endpoints. It also checks
the short-order charges, both final slopes and the $208$
integer thresholds in \path{spacing_parallel.cpp} by cubing
each proposed cutoff and its predecessor. We reran this
parallel search and \path{spacing_count.py} for the two rows of
Lemma~\ref{gap:finite}. The counts agreed exactly.

In \path{paper/series/Reproduction/II/}, \path{spacing.cpp} implements the earlier, shorter checks for exponents $1/17$ and $1/14$. Compile with a C++17 compiler supporting unsigned 128-bit integers, for example \texttt{g++ -O3 -std=c++17 spacing.cpp -o spacing}, and run \texttt{./spacing}. The CPU run tested $298\,511\,749$ candidates for $(4,6)$ and $188\,452\,183$ for $(5,5)$, with no hits. The two programs reproduced the corresponding files \path{product_rates.log} and \path{spacing.log} byte for byte.

\paragraph{Finite models and archived computations checked on CPU}
\begin{enumerate}
\item For Theorem~\ref{fronta}, \path{new15/local/check.py} tested the local identities and \path{new15/sign/check.py} checked clipping and conjugation.
\item In Section~\ref{eight:adj}, \path{unit-gap/check_records.py} confirmed both hits recorded by \path{unit-gap/frontier.cu} in \path{unit-gap/records/check88.txt}.
\item For the sum at $(2,4,7)$ we ran \path{new16/finish.py}. This calls \path{new16/check_gpu.py} to reconcile the recorded domains, controls and returns, then checks the final projection \path{data/Campana_247_R16.csv}. Its output matched \path{new16/gpu.log}.
\item For Proposition~\ref{sv17:projection}, \path{new17/seven/audit.py} compared that table with \path{new17/seven/projected.csv.gz}. The difference list fell from $43\,796$ to $43\,465$ entries. The output matched \path{ternary.log} in the series directory.
\item For Theorem~\ref{lp17:diff}, \path{new17/lower/check.py} checked the stored packet records and tables, including \path{data/search_247_R17.csv}. Its output matched \path{new17/lower/check.log}. We also verified the archived transcript digests with \path{new17/device_hashes.py}.
\item For Section~\ref{lp17:sec}, \path{new17/nonprimitive/verify.py} with \texttt{-{}-gpu-log} and \path{new17/lower/pure.log} confirmed agreement with \path{new17/nonprimitive/cross.cpp} on all 26 domains and the counts of 20 nonprimitive hits.
\item For the initial limits in Figure~\ref{fig:cuts}, \path{scripts/intervals18.py} compared the 14 rows of \path{data/intervals_R18.csv} with the initial intervals. This checks the historical intervals. The subsequent changes are documented in Section~\ref{sec:finer}.
\end{enumerate}

\paragraph{Recomputed square projection}
In \path{paper/series/v10/Reproduction/paired}, we ran
\path{cornacchia.cpp} and \path{cubes.cpp} for Theorem~\ref{pa17:test}.
The programs \path{lift_gpu.py} and \path{compare.py} count the
admissible lifts independently and compare the two sets of block
totals. We ran \path{audit.py} with \texttt{-{}-controls-only}
to check the accepted bases on both scales.

\paragraph{Reconstruction of the projections}
We reran \path{new17/six/cases.py}, \path{new17/six/counts.cpp}
and \path{new17/six/upper.py} for the six-full projections.
For the five-full argument we used \path{new16/large/verify.py}
and \path{new17/large/verify.py} with \texttt{-{}-real} on the
latter. In \path{new17/large}, \path{replay.py} with
\texttt{-{}-windows -{}-controls} regenerated the windows and
checked the control cases. The full signed search is a separate
input. The logs and \path{ceilings.py} are under
\path{paper/series/v10/Reproduction/five}. The additional script \path{local.py} uses the integrals of
\path{Reproduction/fifth/verify.py} for the Gaussian charges.
The same module computes the real mesh in \path{middle.py}.
We ran \path{new18/five/verify.sh} with \texttt{-{}-real},
including \path{forward.py} and \path{arch.py}.
We also repeated the counted Witt substitutions with \path{signed_witt_v6.py}.
The independent local integration in
\path{paper/series/v11/Reproduction/dihedral/check_profiles.py}
checks the nine profiles and the four coarse variants, including
the two margins for extension beyond order nine. It uses the
interval arithmetic, logarithms and scalar cost of
\path{new17/large/scalar.py} and checks exponent coverage on
\path{new17/large/remaining.csv.gz}.

\paragraph{Orientation at six}
For Lemma~\ref{orient:parity} the scripts listed with
Proposition~\ref{domains} also cover the directed boxes.
We used \path{paper/series/v11/Reproduction/orientation/verify.py}
with \path{new14/biga/core.py} for the dyadic constants and
splits. In \path{paper/series/v13/Reproduction/tails} we ran \path{edge.cpp}
and \path{m15.cpp}, using \path{new16/six/run.cpp} for the
latter's power test. The interval and count checks in
\path{verify.py} in that directory include the independent orientation
at seven. In \path{new14/biga} we ran \path{verify.py},
\path{check.py} and \path{audit.py}. In \path{new15/six}
and \path{new16/six} we ran \path{direct.py} and
\path{verify.py}, and additionally \path{new16/six/five.py}
and \path{new16/five/check.py}. The signed grids use
\path{new17/six/verify.py}, including the charges checked
by \path{direct.py} and \path{lcost.py}. These domain and
record checks are distinct from a full repeat of the sieves.
For the square tests and the two ratio tests we used
\path{new17/paired/squares_check.py}, \path{new18/reverse/replay.sh}
with \texttt{domains} and \path{new18/reverse/verify.py}.
The record checks in \path{new17/top/check.py} and
\path{new18/gpu/check.py} factor the reported powerful
returns again.

\paragraph{Dyadic searches and an independent factor test}
Here the paths \path{dyadic/} and \path{exact/} start at
\href{https://github.com/sapinedamo/weak-campana-sums/tree/main/paper/series/v13/Reproduction}{\texttt{paper/series/v13/Reproduction/}}.
We reran \path{new14/biga/grid.py} and \path{other.py}
for $n=9$ and $m=12,13$. The program \path{dyadic/compare.py}
compares all $344$ windows and their returned records by digest.
The domain at $m=12,13$ also needs the $2728$ values of $C$
omitted by a prime cutoff at $18000$. We repeated the
$40198285$ additional positions with \path{missing.py} and
\path{plus.cpp}. The three calculations together cover
$13301936235$ positions.

We independently repeated jobs 11-11 and the difference
part of 11-10 with \path{dyadic/early.py}. We generated
the full input lists and used the two character tests of
Proposition~\ref{domains} on every output surviving the
small-prime tests, without the preliminary join modulo a
prime square. The first rectangle contains $26865680814$
pairs with both signs, the second $53180223257$ pairs with
one sign. No primitive pair survived. Finally
\path{exact/factors.py} implements Lemma~\ref{ex13:even}.
The host program \path{exact/check.py} recomputes the limits,
the table input, the small controls and the position counts.
We repeated the factor search with the surviving pairs
retained and checked both factors and the gcd of each pair
independently. The device runs used CUDA on a GeForce RTX 3050.

\paragraph{Archived searches}
For the following earlier searches we used recorded device results. The device runs of Section~\ref{sec:finer} are separate.
\begin{itemize}
\item The $(2,4,7)$ search uses \path{new16/low/grid.py} and \path{new16/middle/sweep.py} for the lower ranges. The final reflected sum uses \path{new16/middle/reflect_gpu.py} and \path{new16/pure/pure.py}, with the last domain supplied by \path{new16/pure/tailrows.py}. The intermediate projection in \path{new16/upper/final.py} precedes the last test.
\item The ternary refinement uses \path{new17/seven/bounds.py} and \path{new17/seven/project.py}. The difference search starts instead from \path{new15/corner/final.csv.gz} with the endpoint cuts of Section~\ref{gpu16:sec}. Its domain generator is \path{new17/lower/domain.py}, with a second construction in \path{new17/seven/partner_audit.py}. The device programs are \path{new17/lower/scan.py} and \path{new17/lower/fast.py}.
\end{itemize}
The initial searches in Proposition~\ref{domains} use the two passes described there. For the earlier tests in Appendix~\ref{auxl} we use the recorded outcomes wherever indicated. For exact fifth powers we use
\cite[Theorem~A]{fifthstudy}. The local calculations in
the appendices also use the Gaussian
maps and scores of \cite[Section~6]{fifthstudy} where
specified. Neither input uses the mixed-power corollary of
that work. Its references back to the present exclusions
apply only after the equal-power theorem has been proved.

\paragraph{Recomputed comparisons and integer tests}
In \path{paper/series/v11/Reproduction/boxes/} we used
\path{charges.py} for the order-nine loss, \path{domains.py}
for the two orientations at five against six, \path{four.py}
for the intersection at eight and the initial band at seven,
and \path{sweep.py} for enumeration, CUDA testing and exact
host verification. The execution logs are \path{boxes.log} and
\path{four.log}. The program \path{check.py} reconciles the
counts and program digests and checks rounding against a separate
decimal evaluation of the real functions. The runs used the RTX 3050 Laptop GPU with
PrimeLabCUDA 2.0.0 for the prime list. The option
\path{--reference-primes} uses the independently checked sieve
for that list. Both modes run the same output tests on the device.

The other paths here are relative to the same reproduction
directory. We used \path{dihedral/reciprocal.py} for the product,
\path{dihedral/check_profiles.py} for the nine direct profiles,
\path{six/six_rows.py} for the two comparisons at six and
\path{orientation/verify.py} for their dyadic specializations.
For Lemma~\ref{seven:even} we also ran
\path{sevenparity/rows.py}, \path{sevenparity/even.cpp},
\path{sevenparity/audit.py} and \path{sevenparity/powers.py}.
The checks on older lists validate only the recorded domains
and returns unless a full search is expressly reported.

\paragraph{The initial ranges and the short difference}
The paths for Proposition~\ref{domains} are relative to
\path{paper/series/v13/Reproduction/history/}. The searches
used \path{box.cpp} with \path{r9/screen.py},
\path{r10/screen_fixed.py} and \path{r11/screen.py}, each
in its own directory. The additional directed tests use
\path{r10/seven/box.cpp} and \path{r10/seven/screen.py},
\path{r11/extra.cpp} and \path{r11/extra.py}, and
\path{r12/gaps.cpp} and \path{r12/target.py}. The last
two tests of the short difference used
\path{r12/sweep.cpp} and \path{r12/upper.py}. In each directory
\path{portable.py} regenerates the prime list from the recorded
range and checks its digest. We recomputed the real bound,
local savings and rounding in \path{r12/short/verify.py}
using \path{cert.py} and \path{scalar.py}.

For these tests and the overlapping searches at four against six
we ran \path{e1_inputs.py} with \path{e1_inputs.cpp}. This
independent decomposition reproduced all $23$ distinct binary
inputs, including the shared control, with the recorded SHA-256
digests. The program \path{replay.py} reconciles the two sets
of return counts and supplies commands to repeat either pass.
We repeated the first pass on the four controls and
on 11-1, 11-5 through 11-8, 11-10, 11-11, 12-1, 12-4 and
12-13. The second-pass totals in the tables come from
the archived CUDA runs. Input agreement alone does not
test their outputs.

For the two final tests 12-1 and 12-4 we also used
\path{short.py} in the adjacent \path{dyadic/} directory.
Its two regenerated input streams have the historical digests.
The program tests the full Cartesian products by direct
subtraction and the character sieve of \path{early.py}.
Among $270883436062$ and $253812710718$ positions, it found
$1256$ and $553$ powerful outputs after the small-prime masks,
respectively. All failed the gcd test. The counts before that
test need not agree with the join, which can return a pair
for more than one prime. In the same directory \path{fifth.py}
uses the sparse list of admissible differences of bases
in the exact fifth-power calculation. The host check
\path{device_check.py} generates that list in the second
way described in the proof and counts the effect of the
common-prime masks by inclusion and exclusion.

\paragraph{Local and arithmetic checks at seven}
The following paths are relative to
\path{paper/series/v12/Reproduction/}. We used
\path{profiles/admit.py} to integrate the local savings for
nineteen profiles and verify the endpoint cases. It tests
the order patterns and the inequality for two consecutive
double readings. These checks do not substitute for the
hypotheses on marks, flags or the real places.
The program \path{queues/check_invariants.py} checks both
character lists, word and index limits, all local residue
tables and the archived queue counts. We also ran
\path{new17/seven/kernel_audit.py} from the repository,
using its sequential translation and constructed controls.

The program \path{seven/check.py} separates completed runs
from checks of stored transcripts. The CPU reconstructions used
\path{rows.py}, \path{middle.py}, \path{reflected.py},
\path{tailrows.py} and \path{recount.py} in the respective
subdirectories of \path{new16/}. For the difference we used
\path{new17/seven/partner_audit.py} to reconstruct all $66$
groups. Its $4\,903\,870$ progressions have the same integer
endpoints, steps and input digests as the original groups.
The nonprimitive check uses \path{domains.py}, \path{cross.cpp},
\path{mask_audit.cpp} and \path{verify.py} in
\path{new17/nonprimitive/}.
The program \path{witt/check.py} compares the radical
and multiplicity statements with the combined declarations
in \cite{wc:merged}. We checked their form without repeating
the proof verification. The rational parameter calculation
uses \path{paper/series/v10/Reproduction/witt/signed_witt_v6.py}.

\paragraph{Scope of the device replay}
For the tests of Theorem~\ref{gpu16:main}, the $78$ recorded
domains account for $765\,348\,515\,415$ assigned positions.
This includes $225\,600\,096\,016$ positions in the upper bands
after the initial filter, out of $336\,618\,454\,865$ before it.
An interrupted run repeated two cells on resumption. We compared
the common cells and counted them once.
For the difference in Theorem~\ref{lp17:diff}, the $66$ groups
account for $3\,297\,710\,960\,676$ positions. Of the
$1\,004\,728$ returns, $82$ yielded powerful differences and
none was primitive. The counts measure work on the specified
domains. They exclude controls and need not count distinct
integers across different tests.

We reran all these domains on an NVIDIA GeForce RTX 3050
with the recorded programs. A failed allocation in group
$112$ of the difference led us to restart that group in full.
For groups $112$ through $117$, \path{seven/compact.py} divides
the input into blocks of at most $8192$ consecutive rows,
with at most $2^{25}$ positions in a batch. The kernels and
the original row numbers of the returns are unchanged.
We checked the indices and endpoints in \path{seven/blocks.py}.
For each completed domain,
\path{seven/check.py} matches the program and input digests,
the recorded integer counts and the digest of the returns.
The repeated computation tests reproducibility on those
domains. The initial exclusions, the mathematical proof of
coverage and the analytic comparisons remain separate
requirements of the two theorems.

\appendix
\section{Packet means and ordered cuts}\label{auxs}
For Theorem~\ref{sg15:rule} the required parts of this appendix
are the exchange table in Section~\ref{exchangetable},
the exact ordered lists in Section~\ref{gr14:piecewise}
and the compatible cuts of Lemma~\ref{sr14:cut}. Their
scalar inputs are proved in Section~\ref{lo15:sec}.
The estimates with two auxiliary primes and the shorter arrays
below give alternative constructions for more restricted lists.
\subsection{Two auxiliary primes}
\label{tr13:two-primes}

We use the notation of \cite[Sections~8 and~9]{ASH9}.
In particular $W$ is the scalar quadratic form of its Section~8.1,
$A_\Gamma$ its archimedean part, $dB=du/u$ and $dR=du/u^2$.
Fix a finite Galois field $F/\Q$ containing the given data before
choosing the following primes.

\begin{lem}\label{tr13:composite}
Let $p,M$ be distinct odd primes unramified in $F$ and put
$m=pM$, $E=F(\zeta_m)$, $e=[E:\Q]$.
Use $H_m=(\Z/m\Z)^\times$ as cyclotomic quotient.
The assertions of \cite[Lemmas~9.6 and~9.9, Corollary~9.8]{ASH9}
hold for modulus $m$, with shifts $c=0$ or $(c,m)=1$ in the
carry formula and with character conductor $q\mid m$.
In particular the sides above $h$ and $-h$ form a cluster
of size $2[F:\Q]$. For a core $[u_-,H)$ with
$H<(m-1)u_-$ its positive extensions vanish on that cluster
throughout $[H,(m-1)u_-)$.
\end{lem}

\begin{proof}
For $l=p,M$, the extension by $\zeta_l$ is totally ramified
of degree $l-1$ above $l$ after adjoining the other root of
unity, by the Eisenstein polynomial for $1-\zeta_l$ over the
unramified local base. Thus the quotient is the full product
$H_p\times H_M$ and the inertia group above $l$ maps isomorphically
onto the corresponding factor. The translation and character
decomposition in the proof of \cite[Lemma~9.9]{ASH9} use the
average over $\varphi(m)$ elements. Write $\chi=\chi_p\chi_M$,
with primitive inducing character $\chi^*$ and conductor
$q=\prod_{l:\,\chi_l\ne1} l$.

For the distinct-frequency terms of \cite[(9.16)]{ASH9},
the average of $\chi$ on a Frobenius coset of exponent $j>0$
above a prime $l$ is $\chi^*(l^j)$. Away from $m$ this follows
from the cyclotomic action of Frobenius. For $l\mid m$ a
nontrivial inertia character averages to zero, and otherwise
Frobenius acts by $l$ on the other factor. At equal frequencies
the contribution vanishes off $m$. For $l\mid m$, each
nonidentity inertia element $\sigma$ has
$\nu_v((1-\zeta_l)-\sigma(1-\zeta_l))=\log l/(l-1)$.
The coefficient at $v$ is consequently
\[
 \frac{\log l}{2(l-1)}
 \sum_{\sigma\in H_l}\bigl(1-\Re\chi_l(\sigma)\bigr)
 =\frac12\,\mathbf 1_{\chi_l\ne1}\log l .
\]
After weighting the places, the sum is $\tfrac12\log q$.
This proves the same contact identity. The archimedean parity
is $\chi(-1)$, so the explicit formula with $L(s,\chi^*)$
and the absolute convergence proof give exactly
\cite[(9.15)]{ASH9}.

For a unit shift, the jump computation in the proof of
\cite[Lemma~9.6]{ASH9} now gives
\[
 sH_{f_\chi}(s)=
 ((U+V)^s-U^s)
 \frac{m^s\chi((-c)^{-1})}{\varphi(m)}L(s,\chi)
 -\mathbf 1_{q=1} V^s\zeta(s).
\]
Indeed the positive jump numerators run through all integers
prime to $m$, once each. The extra Euler factors in
$L(s,\chi)$ preserve the vanishing at nontrivial zeros of
$L(s,\chi^*)$. In the principal case the factors at $1$ multiply
to $\varphi(m)/m$, cancelling the pole in the difference.
The unshifted case is unchanged. The tail estimates there use
only the bounded carry, its jump count on dyadic intervals
and the finitely many fixed primitive characters. This gives
both truncation limits, including the pairing against a fixed
step profile. The same character formula shows that for profiles
pulled back from $H_p$, the normalized pairing
$e^{-1}\langle\cdot,\cdot\rangle_W$ agrees with the one
over $F(\zeta_p)$.

Finally, for an interval $[b,b')$ on side $h$, take
$ch\equiv-1\pmod m$, $U+V=1/(mb)$, $U=1/(mb')$.
On side $k$ the first pair of shifted jumps is at $jb,jb'$,
where $1\le j<m$ represents $-ck$. On $h,-h$ these indices are
$1,m-1$. The unshifted last floor first jumps above $mb$.
This is the extension and the gap asserted in the lemma.
\end{proof}

\subsection{Independent offsets on opposite sides}

Choose an odd unramified $p$ first. Orient each pair of opposite
residues in $H_p$ and pull this orientation back to $H_m$. Fix
$L\ge 1$ and take $Z=2^d-1$ least with $Z\ge Ln$. Thus
$Z\le (2L+1)n$. We use $Z^2$ copies indexed by $0\le i,j<Z$.

\begin{lem}[Independent trace offsets]\label{tr13:trace}
Given $\eta>0$ one can choose $Y$ with $Yu_->2u_+$ and then a
finite $H>Yu_+$ so that there are nonnegative integer means,
supported on $[u_-,H)$, of the form
\[
 B_{ij}=T+a\begin{cases}i&\text{on the first side},\\
                         j&\text{on the second side}\end{cases}
          +E_{ij}.
\]
Here $T$ is common, $T\ge na/2$, and on each side $E_{ij}$ is
supported in $[Yu_-,H)$ with $\int |E_{ij}|\,dR\le\eta n$.
All means have $|W(B_{ij})|/(en^2)\le\eta$. A common partition suffices, with bound $O_{L,Y,H}(n)$ uniform in $M$.
One can require $T\ge Cn$ on $I$ for any fixed $C$.
\end{lem}
\begin{proof}
We give the construction since an independent shift restricted to
one interval need not have small energy. For $[b,b')\subset I$
and $h_0\in H_p$, use, at side $h$, the sum
\[
 F_h(u)=\sum_{\substack{d\le Y\\p\nmid d}}\mu(d)
 \left(\left\lfloor\tfrac u{pdb}+\theta_{d,h}\right\rfloor
 -\left\lfloor\tfrac u{pdb'}+\theta_{d,h}\right\rfloor\right),
 \qquad \theta_{d,h}=\{-h(dh_0)^{-1}/p\}.
\]
The inverse in the fractional part is taken modulo $p$. Each positive
jump is at $kb$ with $k\equiv h/h_0\bmod p$ and $d\mid k$,
and the negative jumps obey the same rule at $kb'$. Up to $u<Yb$
the coefficient is $\sum_{d\mid k}\mu(d)$. This realizes just
$\mathbf1_{h=h_0}\mathbf1_{[b,b')}$.

Put
\[
 s=\frac{b^{-1}-(b')^{-1}}p
 \sum_{\substack{d\le Y\\p\nmid d}}\frac{\mu(d)}d,\qquad
 D=\max(1,\lceil Yb|s|\rceil),\qquad
 f_h=F_h-\operatorname{sgn}(s)D\lfloor |s|u/D\rfloor.
\]
The correction vanishes below $Yb$. The prime number theorem in
fixed progressions in its M\"obius form gives $s=o(1)$ and $D=o(Y)$.
More explicitly, Davenport's exponential sum bound \cite{dav13}
and additive orthogonality give $O_{p,A}(Y/\log^A Y)$ for each
progression sum of $\mu$. Partial summation gives convergence at
one for the sum with $1/d$, whose limit is zero by the Euler
product $1/(\zeta(z)(1-p^{-z}))$ as $z\downarrow1$.

We check $\int_{Yb}^\infty |f_h|\,dR=o(1)$. Subtract the linear
part in each difference of floors. Its remainder is bounded by two.
On $Yb\le u\le BY$, $B>b$ fixed, terms $d\le\epsilon Y$ thus
contribute $O(\epsilon Y)$. On the rest, in each residue class
the shifted floors are constant on a bounded number of subintervals
of $[\epsilon Y,Y]$, uniformly in $u$, since $u/d\le B/\epsilon$.
Their signed sums are $o(Y)$ by the same progression estimate.
Partial summation gives the same bound for the subtracted linear
parts. The last correction has rounding error at most $D$.
Above $BY$ the bound $2Y+D$ suffices. Integrate, let $Y$ tend to
infinity, then let $\epsilon$ tend to zero and $B$ to infinity.

Each $f$ is a finite signed sum of null carries. Complete each
shifted difference by subtracting its unshifted floor of slope
$(1/b-1/b')/(pd)$. The remaining signed floors have equal total
positive and negative slopes, hence telescope to signed unshifted
carries by merging two slopes at a time. This proves the assertion
by \cite[Lemma 9.6]{ASH9}.
Combine these functions on the fixed marked partition with
coefficients $ai$ or $aj$ on the prescribed sides. Choose $Y$
so that the sum of the tail bounds, with coefficients divided by
$n$, is below $\eta$. The functions are $O_{Y,L}(n)$ even on the
tail. For the common $T$ add a sufficiently large integer multiple
of $n$ times the sum of unshifted carries with initial intervals
$[2^k u_-,2^{k+1}u_-)$, $k\ge0$, $2^k u_-<H$.
This dominates all negative parts up to $H$ and permits the
prescribed margin on $I$. Truncate at $H$. After division by $n$
there are $O_{Y,L}(1+\log H)$ bounded-coefficient summands of
bounded slopes. The first estimate in \cite[Lemma~9.6]{ASH9} bounds their
normalized energy by $O_{Y,L}((1+\log H)^5/H)$.
Choose $H$ last. Lemma~\ref{tr13:composite} ensures that adjoining
the second root of unity leaves this normalized energy unchanged.
\end{proof}
\subsection{Large baselines with a fixed binary increment}
On the core $[u_-,H)$ of one cluster, a side-uniform profile
has an integer value on each interval on each side. Localization
means zero off those core slots. Work on a fixed finite partition,
with all prescribed values nonnegative and $O(n)$. The implicit
constant may depend on all earlier choices, in particular $H,L$,
but is independent of $M,n$. The second prime $M$ can be arbitrarily
large.

\begin{lem}[Large scalar orders]\label{tr13:scalar}
Up to a common null addition $U$, one can supply and absorb
localized side-uniform profiles. One can also supply and absorb
one-sided binary variations of width at most $Z$, with a fixed
high or low label per automorphism. For a side-uniform baseline $b$
one can supply a localized line $b+Z\mathbf1_S$ for any set $S$
of core pieces. The same dyadic shares apply to every construction.
For each operation the limiting dispersion is $O_{m,K}(n)$, the
residue $O_m(K(1+n/K)^2)$ and the archimedean cost
$O(n^2/\sqrt m)$, uniformly in the number $K$ of lowering steps.
The first two constants may depend also on the fixed partition and
bounds. For fixed $m,K$ the number of rows and comparison depth
are bounded, and their integrated packet orders are $O_{m,K}(n)$.
\end{lem}
\begin{proof}
Write $D^+b$ for the positive extension of
Lemma~\ref{tr13:composite}, with common truncation $X>H$.
We also need a signed extension $D^-b$ which equals $b$ on the
chosen core and is nonpositive everywhere else.
For one unit summand supported on $[b_0,b_1)$ of side $h$ start
with its positive carry. Put $Q=\lfloor\sqrt m/2\rfloor$ and take
$Q u_->2H$. For every $2\le j\le Q$ prime to $m$, subtract the
carry for $[jb_0,jb_1)$ centred on side $jh$. Below $Q u_-$ this
cancels every unwanted positive value by the first-jump calculation.
There are no early returns to the two selected sides. A return
would require $jj'\equiv\pm1\bmod m$ with $j'\ge1$, hence
$jj'\ge m-1$ since $j\ge2$. Its first frequency is at least
$(m-1)u_-$. Finally subtract the unshifted carries with initial
intervals $[2^k Q u_-,2^{k+1}Q u_-)$ up to $X$. They dominate
the initial positive carry throughout $[Q u_-,X)$. This proves the
sign assertion everywhere, including the other clusters. On the
selected cluster the integral of the absolute exterior order against
$dR$ is at most
\[
 \frac{1+Q}{(m-1)u_-}+\sum_{k\ge0}\frac{1}{2^k Q u_-}
 =O(m^{-1/2}).
\]
Adding with multiplicities yields $O(n/\sqrt m)$ per side, supported
above $Q u_-$.

To implement signed orders, add a single common profile $U$ to
every row. For each carry type appearing negatively, include its
largest required multiplicity on any one line. The fixed partition
and the finitely many sides allow $O_m(n)$ copies per type,
independently of the number of rows. The only growing family as
$X$ increases consists of dyadic tails, whose integrated orders
form a geometric sum. Thus $R(U)=O_m(n)$. At each slot a minimum
or maximum commutes with the addition, and the two gaps in
\cite[(9.23)]{ASH9} are unchanged. All actual inputs are
nonnegative sums of carries and, possibly, a binary increment.
Reserve $Z$ leaves with share $1/(Z+1)$ for the binary increment.
Split the remaining share equally into a power of two sufficient
for all positive carry lists, padding with zeros. The number is
$O_m(n(1+\log X))$. At fixed $n,m,K$, all slopes are bounded.
The two estimates of \cite[Lemma~9.6]{ASH9} absorb every fixed power of $\log X$.
Thus the cross terms with any fixed core profile disappear, the
energy of the common addition alone tends to zero, and the dispersion
of a packet with increment $Z\mathbf1_S$ tends to
$Z W(\mathbf1_S)$. For a scalar remainder with a core discrepancy
$f$ only $W(f)$ remains. In particular $W(U+B_{ij})$ tends to
$W(B_{ij})$ with $H$ already fixed.

Omit $U$ from now on. The lowering operation of
\cite[Lemma 9.11]{ASH9} works unchanged for any $O(n)$ profiles
$H_0\ge L_0\ge b$, with exterior $D^+b$. Compare successively
with $D^+b'$ at $K$ rounded steps from $H_0$ to $L_0$ and $K$
from $L_0$ to $b$, retaining the minimum. Each maximum differs
from $D^+b'$ on the core by $O(1+n/K)$. The final minimum is
$D^+b$. With only one side variable there are no opposite strict
core gaps on interacting slots. The exterior gap in the cluster
starts at $(m-1)u_-$, and the positive core gaps telescope to
$O(n)$ per slot. This gives the stated residue bound and cost
$O(n^2/m)$ for the whole sink.

Start a uniform localized order at its pointwise remainder modulo
$Z$, using the minimum of $Z$ on the cluster core and the positive
extension of that remainder. The maximum goes to the preceding
sink. To increase the present order $b$ by $Z$ on the pieces $S$
still needing a step, compare it with $D^-b+Z\mathbf1_S$ and
keep the maximum. The minimum is exactly $D^-b$ and is null.
The gap is nonnegative on the core in the packet-minus-line
convention and nonpositive on the exterior. Only the same
cluster interacts. Since $1/|u'-u|\le2/u'$ for $u'\ge Q u_-$
and $u<H$, the exterior estimate gives $O(n^2/\sqrt m)$.
There are only $O(1)$ lifts.

To supply an arbitrary binary increment above $b$, take the
minimum of the localized uniform order $b+Z$ and the packet
$D^+b+Z\mathbf1_S$. The maximum is uniform $b+Z$ on the core
with exterior $D^+b$ and goes to the sink. Finally for a one-sided
variation use the localized high profile in the first input and
the low profile for $b$, marking only the high labels of the
variable side. The minimum is the request. The maximum is fixed
on the fixed side and varies between the high profile and $b+Z$
on the other, again admissible for the sink. Only exterior gaps
can cost anything in these comparisons. The bounds on maps follow
from the two-line coordinate changes of \cite[Section 9.3]{ASH9}
at bounded depth.
\end{proof}

\subsection{Simultaneous scalar orders on the two sides}
\label{s13:scalars}

Let the common marked profile $a$ take values in $\{0,1,2\}$,
with support in $[u_-,u_+)$. Orient each cluster by its image
in $H_p$ as in Lemma~\ref{tr13:trace}, calling the sides $A,B$.
Use $Z=2^\nu-1$ with $\nu$ minimal subject to $Z\ge L n$,
where $n$ is even and $L\ge4$. We work with $Z^2$ copies indexed
lexicographically by $0\le i,j<Z$. Their trace orders on the
marked region are $T+ia$ on $A$ and $T+ja$ on $B$. On the rest
of the core denote the common baseline by $T$ and the
copy-dependent correction by $E_{ij}$. We first omit the
correction. All scalar profiles below omit the common null
addition $U$ of Lemma~\ref{tr13:scalar} from the notation.

A comparison uses the diagonal and quotient of two scalar rows,
in that order, giving the minimum and maximum. In the terminology
of \cite[(9.23)]{ASH9}, its cost for an unordered pair of pieces
is $\kappa$ times the product of the absolute gaps if their signs
are opposite, and zero otherwise. Interactions are confined to
a single automorphism or to the ends of a conjugation edge.
In particular the ends of every edge are on different sides.
Call a line variable on a side if it takes two prescribed
profiles there, according to a binary label on the automorphisms
which is independent of frequency. The two profiles are
coordinatewise ordered. Throughout, the corrections $E_{ij}$
of Lemma~\ref{tr13:trace} are constant on each cyclotomic side at
a fixed frequency, since they factor through $H_p$. We use the uniform and one-sided
operations and the localized packets $b+Z\mathbf 1_S$ of
Lemma~\ref{tr13:scalar}. The estimates for additional comparisons
exclude the costs already incurred by those operations.

\begin{lem}[Two-sided orders]\label{s13:tiles}
Fix labels $\epsilon_g\in\{0,1\}$ independently on the two
sides of a cluster, and integers
$-n/2\le l\le l+d\le n/2$. For every copy request the line
\[
 T(u)+E_{ij}(g,u)+
 a(u)\bigl(l+d\epsilon_g+
       i\mathbf 1_{g\in A}+j\mathbf 1_{g\in B}\bigr)
\]
on the cluster core and zero elsewhere, taking $E_{ij}=0$
on the marked region. One can supply the whole ordered list,
or absorb such a list, using $O(Z^2)$ elementary scalar
operations of Lemma~\ref{tr13:scalar} and comparisons.
If $E_{ij}$ vanishes below $Y u_->2u_+$ and
$\int |E_{ij}(g,u)|\,dR(u)\le\eta n$ at each $g$, the
additional archimedean cost, divided by $Z^2$, is
\[
 O\bigl(d^3/Z+d\eta n\bigr).
\]
The implied constant depends only on the original marked
region and the initial field. The maps can be arranged in
$O(1+\log Z)$ successive stages of parallel operations.
\end{lem}

\begin{proof}
We give the construction with the order of the output blocks
specified. For constructions on independent packet spaces,
interleave their ordered flags in any order preserving each
component order. One may combine steps from different spaces
by taking them at the same time. Indeed at each cut take the
direct sum of the corresponding subspaces of the individual
flags. Intersections with a slot level and passage to successive
quotients give the direct sums of the component levels, by
\cite[(9.20)]{ASH9}. One can then refine the combined step
internally. This also proves the assertion for repeated
interleaving by induction. All unused steps, including residue
steps, keep their relative order. The volume identities of
\cite[(9.21)]{ASH9} compose under this operation. In particular
two pieces already separated in the same construction will
never have to be joined.

\smallskip
\noindent\emph{A direct operation for short intervals.}
Suppose the two widths, measured by the maximum gap on each
side, are $x,y\le Z$, supported in the marked region.
For a source take the maximum of two independent lines,
each variable on just one side and set to the low profile
on the other side. The minimum is uniform. For a sink compare
the requested line with a line having reversed labels on $A$
and the low profile on $B$. The minimum is uniform and the
maximum is fixed high on $A$ and unchanged on $B$.
The outputs other than a requested line go to the corresponding
uniform or one-sided sinks. Within a single automorphism all
gaps have one weak sign. Only the opposite sides can cost
anything, at most $O(xy)$ by the sum kernel on the original
marked region. In particular the size of the baseline is
absent from this bound.

\smallskip
\noindent\emph{Splitting one side.}
An interval $[v,w]$ of profiles on $A$ means the two choices
$v,w$ in increasing coordinatewise order, with a fixed binary
label. To split at $v\le z\le w$, compare the line with a fresh
one having value $z$ throughout $A$ and exactly the original
orders on $B$. The latter is a one-sided source. The minimum
and maximum give $[v,z]$ and $[z,w]$ with the same labels.
At each automorphism on $A$ all gaps have one weak sign, and on
$B$ they vanish. Thus the comparison has zero cost. A chain
of $s$ intervals is obtained in order with $s-1$ comparisons
by splitting at a middle cut recursively, to depth
$O(1+\log s)$. This applies also with the labels reversed, and
with the roles of the two sides interchanged.

\smallskip
\noindent\emph{Two different positive orders.}
Assume $d>0$, since otherwise the operations are uniform.
Work on $A$ first. Write the increments on the sets $a=1,2$
as a vector in that order, ignoring a coordinate if its set
is empty. For residue $0\le r<d$ subtract the baseline
$T+a(l+r)$ on $A$. Let
\[
 q=\lfloor Z/d\rfloor,\qquad t=\lfloor Z/(2d)\rfloor,\qquad
 b=td,\qquad v_k=(kd,2kd).
\]
Hold the orders on $B$ identical in three independent packets.
On $A$ take the following intervals, with the first two
using the prescribed labels and the last using the reversed
labels.
\[
\begin{array}{c|cc}
 &\text{low}&\text{high}\\ \hline
 1 &(0,0)&(Z,Z)\\
 2 &(0,Z)&(Z,2Z)\\
 3 &(0,Z)&(Z,Z)
\end{array}
\]
Each is an allowed packet since each coordinate width is
zero or $Z$. Initially $B$ will itself be one of three such
packet prescriptions. Put $z=(b,Z)$. Split the three intervals
at the following ordered lists of vertices, allowing repetitions.
\[
\begin{array}{c|l}
 1 &v_0,\ldots,v_t,\ z,\ (Z,Z)\\
 2 &(0,Z),\ z,\ v_{t+1},\ldots,v_q,\ (Z,2Z)\\
 3 &(0,Z),\ z,\ (Z,Z)
\end{array}
\]
The inequalities $2td\le Z<2(t+1)d$ and $qd\le Z$ ensure
coordinatewise monotonicity. Compare the first segment of
packet 3 with the first of packet 2, and the second of packet
3 with the last of packet 1. Since the labels are opposite
on $A$ and the profiles identical on $B$, both comparisons
cost zero. Their outputs are fixed on $A$ and can be absorbed.
The two comparisons may be inserted, in the order just given,
after the initial part of packet 1 ending at $z$ and before
the part of packet 2 starting at $z$. This preserves all
three internal orders.

The retained segments $[v_k,v_{k+1}]$ for $0\le k<q$, $k\ne t$,
are exactly the requests at $i=r+kd$ on this side.
The three other segments
\[
 [v_t,z],\qquad [z,v_{t+1}],\qquad [v_q,(Z,2Z)]
\]
have widths at most $2d$. Absorb them by the direct operation,
including zero widths if present. For each residue at most
two indices in $[0,Z)$ were missed, namely $r+td$ and,
if present, $r+qd$. In particular there is no divisibility
requirement on $Z$.

\smallskip
\noindent\emph{Both sides and the boundary estimate.}
For each pair of residues $(r,s)$ take nine independent packets,
one for each choice of rows of the displayed three-row table
on $A,B$, using the baseline $T+a(l+s)$ on $B$. Hold a row
of $B$ fixed while carrying out the construction on $A$.
For each retained index on $A$ the three resulting lines
now have identical $A$ and the required three rows on $B$.
Interleave the three ordered lists by this retained index,
then split $B$ in the same way. This gives the retained pairs
$(i,j)$ in lexicographic order inside the residue pair.
The different residue pairs are independent, so their
ordered lists can be interleaved in global lexicographic order.

The discarded short segments on $A$ have partner width at
most $Z$. There are $O(d^2)$ of them over all residue pairs,
at cost $O(dZ)$ each. Those on $B$ have partner width at most
$2d$ and number $O(Zd)$, at cost $O(d^2)$ each. Finally $O(Zd)$
pairs missed on either side can be inserted directly, at cost
$O(d^2)$ each. Thus the total extra cost is $O(Zd^3)$.
The number of scalar operations is
$O(d^2(1+q)^2+Zd)=O(Z^2)$. In particular the count of
discarded intervals does not hide any cost of size $Z^2$
per interval.

\smallskip
\noindent\emph{Absorption and the trace correction.}
For absorption supply the ordered list just constructed with
the labels reversed on $B$ only. Interleave with the incoming
list and compare corresponding entries. The gaps vanish on
$A$ and have one weak sign per automorphism on $B$.
The two resulting lines are fixed on $B$ and are absorbed
independently.

To put back $E_{ij}$ at the output of a source, first raise
all the positive changes by taking a maximum with a uniform
line at the low marked profiles and with the increased unmarked
values. The minimum is uniform on each side. Next lower the
negative changes by a minimum with a uniform line at the high
marked profiles and the required unmarked values. The maximum
is again uniform on each side. Use the same procedure in the
reverse direction before a sink. In either comparison the
unmarked gaps all have one weak sign. On the marked region
the gaps have absolute size at most $2d$ and one weak sign.
For $u\le u_+$ and $v\ge Yu_->2u_+$ both kernels are bounded
by $2/v$, so the cost per copy is
\[
 O\left(d\int_{u_-}^{u_+}dB(u)
     \max_g\int_{Yu_-}^\infty |E_{ij}(g,v)|\,\frac{dv}{v^2}\right)
 =O(d\eta n).
\]
These constants use the fixed cluster size. All intermediate
profiles are nonnegative before adding $U$, and their bounds
are $O(n)$ with the previously fixed trace parameters.
The binary splits on each side have logarithmic depth,
all independent lists run in parallel, and interleaving itself
requires only coordinate permutations. This proves the lemma.
\end{proof}

\subsection{Orders in one exchange}\label{exchangetable}
For symmetric degree $n$ and copy $\sigma$, write $B_\sigma$
for the trace mean at the chosen slot of a cluster and $a$ for
the unit increment. Omit the common addition $U$. The
exchange interpolates between the baseline and the ordered offsets.

Take $J_0$ rounds with $h_s=\lfloor ns/(2J_0)\rfloor$,
$0\le s\le J_0$. In one round write $h=h_{s-1}$, $h'=h_s$.
The lists at the end of the round are
$B_\sigma+(k-n/2)a$ clipped to $B_\sigma\pm h'a$.
First perform all increases class by class and then all
decreases. For each index $k=n/2\pm x$ with $x>h$, set
$y=\min(x,h')$. In the next table the entries are the
coefficients of $a$ added to $B_\sigma$ on the auxiliary row.
\[
\begin{array}{c|rr|r}
 &\multicolumn{2}{c|}{\text{in the class}}&
        \text{outside the class}\\
 &\text{incoming}&\text{outgoing}&\text{both}\\ \hline
 \text{increase}& y& h&-h\\
 \text{decrease}&-y&-h& h'
\end{array}
\]
All four requests are covered by Lemma~\ref{gr14:exact},
using the class indicator for the first row and its
complement for the second. The outside order in an increase
is a lower bound for every current entry there, and in a
decrease it is an upper bound. Thus the quotient for an
increase and graph subspace for a decrease in the proof of
\cite[Proposition~9.14]{ASH9} act as required in the class
and preserve every other flag. The bounds and these maps
are unchanged by the common null addition.

\subsection{The signed extension}

To reverse an increment one must control the first index at which
an offset returns to the original cluster.
\begin{lem}[First returns]\label{gr14:tail}
For any fixed $0<\epsilon<1$ the archimedean bound in
Lemma~\ref{tr13:scalar} can be replaced by
$O_\epsilon(n^2m^{-1+\epsilon})$, with the same permitted dependence
on the core and the prescribed order bounds. This is uniform in the
number $K$ of lowering steps. The other conclusions of that lemma
are unchanged.
\end{lem}
\begin{proof}
In the construction of $D^-$ take $Q=(m-1)/2$ and require
$Q u_->2H$. For a unit interval prescription $[b_0,b_1)$ on side
$h$ use the positive carry there. For $2\le j\le Q$ prime to $m$,
subtract the positive carry on side $jh$ for
$[jb_0,jb_1)$. Also subtract the dyadic tails starting at
$Q u_-$ as in Lemma~\ref{tr13:scalar}. All truncations are at the
same $X$.

Below $Q u_-$ the initial carry on any side $k$ has just the
interval $[jb_0,jb_1)$ intersected with this range, for the least
positive $j$ with $k=jh$ modulo $m$. If $j>1$ and this intersection
is nonempty, the corresponding subtracted carry is one there.
The dyadic tails dominate the initial carry from $Q u_-$ on.
For a return to either of the prescribed sides let $r_j^\pm$ be
the least positive representative of $\pm j^{-1}$ modulo $m$.
The first possible frequency of the subtracted carry there is
$jr_j^\pm b_0$. Since $jr_j^\pm>1$ this is at least $(m-1)u_-$.
This proves both the core prescription and the exterior sign.

On the selected cluster a subtracted carry contributes at most
$1/(jr_j^\pm u_-)$ to the integral against $dR$ on the indicated
side. To sum this bound write $jr_j^\pm=km\pm1$.
Here $1\le k\le Q$ and each $j$ divides $km\pm1$. Thus, for
$\tau$ the positive divisor function and $0<\delta<1$,
\[
 \sum_{\substack{2\le j\le Q\\(j,m)=1}}\frac1{jr_j^\pm}
 \le \sum_{k=1}^{Q}\frac{\tau(km\pm1)}{km\pm1}
 \ll_\delta m^{-1+\delta}\sum_{k=1}^Q k^{-1+\delta}
 \ll_\delta m^{-1+2\delta}.
\]
Indeed $a+1\le 2^a\le p^{a\delta}$ for $p\ge2^{1/\delta}$,
and for the finitely many smaller primes the supremum of
$(a+1)p^{-a\delta}$ is finite. This proves the divisor bound
used here. The initial carry outside the core on this cluster
contributes at most $1/((m-1)u_-)$ per side. The dyadic tails
add at most $2/(Qu_-)$. Put $\delta=\epsilon/2$ and sum with
the prescribed multiplicities.

The exterior integral on each interacting side is now
$O_\epsilon(nm^{-1+\epsilon})$. Its support starts above $2H$.
The core gaps in each lift are $O(n)$, so the kernel bound $2/v$
at exterior frequency $v$ gives the claimed cost for the bounded
number of lifts. The positive-extension lowering costs remain
$O(n^2/m)$ over all $K$ steps by telescoping. At fixed $m$ there
are still only finitely many nondyadic carries per core interval.
The common addition, shares and truncation argument of
Lemma~\ref{tr13:scalar} therefore apply with their original
dependence on $m$.
\end{proof}

\subsection{Subdivision along an integer ray}

Fix $D\ge1$. Allow $a$ to be an integer step profile with values
in $\{0,\ldots,D\}$ on the same bounded marked region.
The trace offsets of Lemma~\ref{tr13:trace} work without change.
Indeed the finitely many coefficients, after division by $n$,
are bounded by $D(2L+1)$, and the common majorant can be chosen
to dominate $na/2$. Use the same orientation of the sides and
take $L\ge\max(4,D)$. Let $\mathcal A$ be the set of distinct
positive values of $a$. A vector indexed by $s\in\mathcal A$
specifies the increments on all pieces where $a=s$.
The low or high label is fixed at a given automorphism across
all those pieces.

\begin{lem}[Ordered grids]\label{gr14:grid}
With these parameters, Lemma~\ref{s13:tiles} holds for
$0\le a\le D$ with the same $Z^2$ copies and the same
lexicographic order. The number of scalar operations and
comparisons is $O_D(Z^2)$, with $O_D(1+\log Z)$ parallel stages
at the level of these operations. The additional cost per copy
is
\[
 O_D\bigl(d^3/Z+d\eta n\bigr).
\]
The implicit constants of the cost may also depend on the
original marked region and the initial field. For $d>0$, if
$C$ is the number of intervals in the subdivision of $[0,Z]$
at all $kZ/s$ with $s\in\mathcal A$, $0<k<s$, then at most
$2CZd$ pairs of indices require direct insertion.
\end{lem}

\begin{proof}
If $a$ vanishes or $d=0$, the requests are side-uniform.
Otherwise $1\le d\le n$ and $Dd\le Z$. We omit the common
addition $U$ and the trace correction $E_{ij}$ for the moment.

\smallskip
\noindent\emph{Cells and their joining intervals.}
Fix a residue $0\le r<d$ on the first side. Subtract the baseline
$T+a(l+r)$ there, leaving the other side unchanged.
Write the subdivision in the statement as
\[
 0=t_0<t_1<\cdots<t_C=Z,\qquad
 C\le1+\sum_{s\in\mathcal A}(s-1).
\]
Put $w(t)_s=\lfloor st\rfloor$. On the cell $[t_i,t_{i+1}]$
define the lower and upper corners
\[
 (b_i)_s=Z\lfloor st_i/Z\rfloor,\qquad
 (c_i)_s=(b_i)_s+Z .
\]
Thus $b_i\le w(t_i)\le w(t_{i+1})\le c_i$ coordinatewise.
At each inner cut $t_i$ we have
\[
 b_i\le w(t_i)\le c_{i-1},\qquad
 (c_{i-1}-b_i)_s\in\{0,Z\}.
\]
In fact a coordinate crossing a multiple of $Z$ has
$(b_i)_s=w(t_i)_s=(c_{i-1})_s$. The other coordinates
remain in their previous interval. This also covers simultaneous
crossings.

Use one packet for each $[b_i,c_i]$ with the given labels
and one for each $[b_i,c_{i-1}]$ at an inner cut with the
labels reversed. Both prescriptions use a side-uniform low
profile and, at selected pieces, an increment of $Z$.
Hence any choice on this side can be combined with any of the
corresponding choices on the other side in the localized packet
of Lemma~\ref{tr13:scalar}. There are $2C-1$ choices per side.

Hold the other side identical across these packets. Split
$[b_i,c_i]$ by the ordered list
\[
 b_i,\ w(t_i),\ (w(kd))_{t_i<kd<t_{i+1}},\
 w(t_{i+1}),\ c_i .
\]
Repeated vertices may be retained. To split at an intermediate
vertex compare with a line fixed there on the first side and
identical on the other side. Such a one-sided source is available
since its variable width is at most $Z$. All gaps at a given
automorphism have one weak sign and on the partner side they vanish.
The comparison has zero cost. Splitting at a middle vertex
recursively gives the ordered segments at logarithmic depth.

Call the first and last segments of each cell its head and tail.
At $t_i$ split the reversed packet at $w(t_i)$. Its first segment
cancels the head of cell $i$ and its second cancels the tail of
cell $i-1$. More precisely, compare each pair of segments with
opposite labels. Both outputs are fixed on this side and go to
one-sided sinks. Again the cost is zero. The initial head and
the final tail have width zero and can be absorbed directly.

For the flag order, start with the initial head and the interior
segments of the first cell. At each new cut place the comparison
with the next head first, the comparison with the preceding tail
second, and then the next interior segments. Finish with the
final tail. This schedule respects every cell list and both
pieces of each reversed packet. It can be implemented as one
interleaving of independent flags followed by refinements of
the paired steps, using the direct-sum argument of
Lemma~\ref{s13:tiles}. The two pieces of an individual split
never have to be recombined.

\smallskip
\noindent\emph{Counting the unresolved segments.}
Put $q=\lfloor Z/d\rfloor$. Every full step
$[kd,(k+1)d]$, $0\le k<q$, with no cut in its interior yields
the exact required segment at index $r+kd$, since both endpoints
have integral coordinates before rounding. At most $C-1$ full
steps contain a cut in their interior. The only further possible
index is $r+qd$ if it is less than $Z$. Thus at most $C$ indices
per residue are omitted. In each cell there are at most two
other interior segments. These are bounded in width by $Dd$
because their parameter length is at most $d$ and $sd$ is an
integer. In particular this applies even to cells too short to
contain a single full step.

\smallskip
\noindent\emph{Two sides.}
For each pair of residues use all $(2C-1)^2$ independent
combinations. First split the first side for each fixed choice
of the second. For a retained first index the outputs agree on
that side for all $2C-1$ choices. Interleave by that index
and run the construction on the second side. Its fresh splitting
lines now have partner width at most $Dd$. Each residue pair
produces the retained pairs in lexicographic order. Merging the
lists in this order and inserting the missing pairs from fresh
sources preserves all component orders.

The first side discards at most $2C(2C-1)d^2$ short segments
with partner width at most $Z$. The second side discards at
most $2CZd$ with partner width at most $Dd$. At most $Cd$
individual indices on either side were missed. This accounts
for at most $2CZd$ missing pairs. Use the direct source or sink
of Lemma~\ref{s13:tiles}, whose cost for widths $x,y$ is
$O(xy)$. For the three counts just obtained the respective
products are at most $DdZ$, $D^2d^2$ and $D^2d^2$.
The total is $O_D(Zd^3)$. The splits, cancellations, absorptions
and direct insertions use $O_D(d^2(1+q)^2+Zd)=O_D(Z^2)$
operations. The two rounds of balanced splitting give the
asserted depth. All the intermediate profiles are nonnegative
and $O_D(n)$ with the fixed trace parameters.

For a sink supply the list with its labels reversed on the
second side only. Match in the same order. The first side has
zero gaps and the second has one weak sign at each automorphism.
Both outputs have just one variable side. Finally use the two
uniform comparisons of Lemma~\ref{s13:tiles} for the positive
and negative parts of $E_{ij}$. The marked gap bound is now
$Dd$. The integral of the exterior correction is at most
$\eta n$ against $dR$ at each automorphism and its support
begins above $2u_+$. The two comparisons therefore add
$O_D(d\eta n)$ per copy. Dividing the preceding total by
$Z^2$ proves the claim.
\end{proof}

\subsection{Exact matching with an offset for each marked interval}
\label{gr14:piecewise}

A larger array of copies removes the short segments altogether.
It also allows a different label on every marked interval of each
automorphism. We first give the requisite permutation of the
endpoints.

\begin{lem}[Matching the terminal segments]\label{gr14:match}
Fix one side of a cluster and one interval in the core. On this
set write $[x,y]$ for the profile taking values $x,y$ according
to the two labels of its automorphisms, with $x\le y$. A reversed
interval uses the opposite labels. Given integers $w,Z$ with $0\le 2w\le Z$, $Z>0$, we can
produce in order all
\[
 [i,i+w],\qquad 0\le i<Z,
\]
from fixed values and intervals of length $Z$, ordinary or
reversed. All other outputs are fixed on the chosen set.
In this assertion all inputs and outputs are identical to each
other on the other slots. The comparisons have zero cost, use
$O(Z)$ operations at depth $O(1+\log Z)$, and respect the
component flags. A common nonnegative integer baseline, uniform on
the side but allowed to vary with frequency, can be added.
\end{lem}

\begin{proof}
The case $w=0$ uses fixed values. Otherwise for each $0\le r<w$
let $t_r$ be the unique integer in $[Z-w,Z)$ congruent to $r$
modulo $w$. In particular $t_r\ge w$. Take the following three
intervals of length $Z$ per residue. Each row lists its ordered
vertices, including both endpoints.
\[
\begin{array}{c|l|l}
 \text{row}&\text{vertices}&\text{labels}\\ \hline
 P_r&r,\ r+w,\ldots,t_r,\ Z,\ Z+r&\text{ordinary}\\
 Q_r&w,\ t_r,\ t_r+w,\ Z+w&\text{ordinary}\\
 H_r&w,\ t_r,\ Z,\ t_r+w,\ Z+w&\text{reversed}
\end{array}
\]
Retain zero segments at repeated vertices. Split each row at
the indicated vertices by balanced successive comparisons with
fixed values. The endpoints of $H_r$ are in the stated order
since $t_r+w\ge Z$. First take the steps of size $w$ in the
initial progressions of $P_r$, ordered by left endpoint. They
are precisely the requests for $0\le i<Z-w$.

The next three stages consume the first three segments of each
$H_r$. Pair its first segment with the first of $Q_r$ on
$[w,t_r]$, and its second with the penultimate one of $P_r$ on
$[t_r,Z]$. For the third, put $s_r=t_r+w-Z$. Then
$s_r\in[0,w)$ and $s_r\equiv r-Z\bmod w$. In particular
$r\mapsto s_r$ is a permutation. Pair the third segment of
$H_r$ with the last of $P_{s_r}$, both on $[Z,Z+s_r]$.
These comparisons give fixed values at both outputs because
the labels are opposite.

Next take the middle segments of the $Q_r$ in order of $t_r$.
They give the remaining $w$ requests. Pair the last segments
of $Q_r$ and $H_r$ on $[t_r+w,Z+w]$. This consumes every
segment in its own row order. The schedule is a simultaneous
interleaving of the independent lists with a common step for
each pair. No two steps separated by a split in the same list
are joined. The comparisons change orders only on the chosen
side and interval. Thus every gap at a fixed automorphism has
one weak sign and the opposite side has zero gap. All costs
vanish by \cite[(9.23)]{ASH9}. There are $Z$ requested segments
and $4w$ pairs. Thus the $3w$ initial rows split into $Z+8w$
segments using $Z+5w$ fixed splitting values. The count and depth follow from balanced
splitting and the simultaneous comparisons.
\end{proof}

\begin{lem}[Exact product of the ordered lists]\label{gr14:exact}
Use the $b=2t$ coordinates, the orders $1\le a\le D$ and the
means $B_{\mathbf i}$ of Lemma~\ref{v8:trace}. In a given
cluster localize these means to its two sides on the core.
Put $N=Z^b$ and omit the common addition $U$.
Let $\epsilon_{g,j}$ be
any binary label on the automorphisms of coordinate $j$. For
$-n/2\le l\le l+d\le n/2$ the localized orders
\[
 B_{\mathbf i} + a(l+d\epsilon_{g,j})
 \quad\text{on coordinate }j,\qquad
 B_{\mathbf i}\quad\text{on the unmarked core}
\]
can be supplied or absorbed in lexicographic order. They use
$O_b(N)$ elementary scalar operations and comparisons at
$O_b(1+\log Z)$ stages. Beyond the costs of
Lemma~\ref{lo15:cyclo} the only additional cost per copy
is $O_D(d\eta n)$ for restoring the trace correction,
where the implicit constant can also depend on the original
marked partition and field.
\end{lem}

\begin{proof}
At a fixed frequency the correction $E_{\mathbf i}$ depends
only on the cyclotomic side of this cluster.
Omit the correction for the moment. Fix $0\le k\le b$.
We prove simultaneously that we can supply and absorb ordered
lists indexed by the first $k$ coordinates. On coordinate
$j\le k$ the prescription is
\[
 c_j+i_j+w_j\epsilon_{g,j},\qquad 0\le 2w_j\le Z .
\]
On each remaining coordinate allow either a fixed order or
$c_j+Z\epsilon_{g,j}$, independent of all the indices. The
baselines $c_j$ are arbitrary nonnegative integer step profiles
of size $O(n)$, side-uniform on each piece of a common finite
refinement. Translation by such a profile preserves all the
comparisons and widths. The unmarked core has any fixed side-uniform
order of that size. We claim cost zero for all comparisons
outside the elementary scalar operations.

For $k=0$ a single localized packet as in
Lemma~\ref{lo15:cyclo} suffices as a source. For a sink
compare the line with a fresh such packet reversing its
labels on just one variable coordinate. The two outputs
are fixed there and identical to the inputs elsewhere.
Repeat on each output for the other variable coordinates.
At most $2^b$ side-uniform sinks remain. Each comparison
changes just one side on one interval, giving zero cost.

Suppose the assertion for $k$ and consider coordinate $k+1$.
Use Lemma~\ref{gr14:match} of width $w_{k+1}$ on that coordinate.
For each input, including every fixed splitting value, take an
independent source list over the first $k$ coordinates.
The induction hypothesis applies since the new coordinate
in each input is fixed or has width $Z$. Interleave these
lists by their common prefix $(i_1,\ldots,i_k)$. Within
each prefix carry out the matching construction. All other
slots are identical in each comparison. Each specified role
of a fixed output gives one line per prefix, in prefix order,
and hence can be absorbed by the induction hypothesis.
The requested outputs have prefix order and within each
prefix increasing $i_{k+1}$, as required.

To absorb a list at stage $k+1$, supply one with the last
active label reversed. Compare corresponding entries.
The outputs are fixed on coordinate $k+1$ and agree elsewhere.
For each value of $i_{k+1}$ and each of the two outputs, the
subsequence is a list of the preceding stage in prefix order.
Absorb it by induction. To perform all these absorptions,
interleave the incoming flag with independent auxiliary flags,
one for each subsequence. Within a subsequence preserve its
order, inserting the requisite fresh steps between its
successive entries. Equivalently, merge all auxiliary lists
in the order of their selected entries in the incoming flag,
placing each intervening group of unused steps immediately
before its next selected entry, and all terminal unused steps
last. This realizes the direct sums at the selected entries
by \cite[(9.20)]{ASH9}. No exchange of previously separated
blocks is needed. The same argument applies to the fixed
outputs during supply.

Each stage uses $O(Z)$ independent lists for inputs and
$O(Z)$ lists for absorption of the fixed outputs, as well
as $O(Z)$ comparisons per prefix. The lists in each phase are
independent. If $C_k,d_k$ bound the cost in elementary
operations and the depth of either construction, then
\[
 C_{k+1}\le cZ C_k+cZ^{k+1},\qquad
 d_{k+1}\le c d_k+c(1+\log Z).
\]
Here $c$ includes the cost of the extra source for absorption.
The bounds at $k=0$ depend only on $b$, counting each elementary
operation as one stage. For $k=b$ this gives $O_b(N)$ operations
at depth $O_b(1+\log Z)$.

Take $c_j=T+al$ and $w_j=ad\le Dn\le Z/2$ on coordinate $j$,
and use $T$ on the unmarked core. The baseline is nonnegative
by Lemma~\ref{v8:trace}. For each copy denote the low and high
marked orders by $L_j=T+i_j+al$ and $H_j=L_j+ad$.
To restore the correction after supply, compare with the uniform
line having $L_j$ on the marked pieces and $T+E_{\mathbf i}$
on the rest. The maximum is the requested line, since
$E_{\mathbf i}\ge0$. The minimum is uniform and can be
absorbed. Before absorbing a requested line, compare instead
with the uniform line having $H_j$ on the marked pieces and
$T$ on the rest. The minimum is the list entry with correction
removed and the maximum is uniform. In either comparison,
opposite gaps require one marked and one exterior slot.
The former gap is at most $Dd$. For the latter, the support
and integral bounds of Lemma~\ref{v8:trace} give
\[
 \int \frac{2}{v} E_{\mathbf i}(g,v)\,dB(v)\le 2\eta n.
\]
Both kernels are at most $2/v$ there. Integration over the
fixed marked region and summation over the cluster give
the asserted extra cost.
\end{proof}

\subsection{Which blocks can be combined}

A common increasing flag in a packet space $U$ and a decreasing
filtration $U_s[b]$ at each slot $s$ induce at a step
$F_{j-1}\subset F_j$ the levels
\[
 (F_j/F_{j-1})_s[b]=
 (U_s[b]\cap F_j)/(U_s[b]\cap F_{j-1}).
\]
Two such steps from the same flag cannot in general be
identified with their direct sum inside a later construction.
This issue arises because splitting one scalar order can
produce requests for several different copies of a symmetric
power.

\begin{lem}[Compatible cuts]\label{sr14:cut}
Take independent filtered spaces $U_i$ with finite common flags
$F^i_\bullet$. Label the steps in each flag by strictly increasing
integers. Labels belonging to different spaces may coincide.
One may apply any further common flag on the direct sum of all
steps of a given label, independently for every label. The resulting
list is the list of successive quotients of one common flag. Its
slot levels use the direct sum filtrations at each label. At every
slot and level, the determinant map is the composite of the
individual determinant maps up to sign.
\end{lem}
\begin{proof}
Set $q_i(t)$ equal to the number of labels of $i$ at most $t$.
At cut $t$ take $F_t=\bigoplus_i F^i_{q_i(t)}$. Intersecting
with $\bigoplus_i(U_i)_s[b]$ commutes with the direct sum.
Since $q_i(t)-q_i(t-1)$ is zero or one, the successive level
quotient is exactly the specified direct sum. Lift the flag at
each label by inverse image under $F_t\to F_t/F_{t-1}$.
For an inserted space $F_{t-1}\subset W\subset F_t$, a level
vector in the target subspace $W/F_{t-1}$ lifts from the level in
$F_t$ into $W$ automatically. This verifies the asserted levels
under refinement. Wedge adapted bases in order along the resulting
chain. Reordering the wedges by summands gives the second
description of the determinant up to a permutation sign.
\end{proof}

\section{Local calculations in the dihedral frame}\label{auxl}
The numerator and denominator give different bounds at a
ramified place. Working with two successive Witt readings before
integrating the gains keeps track of their common divisibility.
Use the conventions of Section~\ref{sec:frames} throughout.
We first spell out the degree-$24$ normalization underlying
the scalar cost. Its local conventions agree with the degree-$12$
normalization in Section~\ref{sec:frames}.
Let $A,J,G$ be positive pairwise coprime integers with one the sum of
the other two. Take $y=A/G$ if $J=|A-G|$ and $y=-A/G$ if $J=A+G$.
Thus $|y|=A/G$ and $|1-y|=J/G$, including $G=A+J$.
Assume $A$ is $k$-full, $k\ge3$, and $J$ is powerful. Put
$Y=Gy\in\{\pm A\}$ and consider
\[
 F(U)=G(T-1)(T-9)^3+64YT^3,\qquad T=U^6,\qquad
 P_U=[1-U:\zeta-\zeta^2U],
\]
where $\zeta$ is a primitive cube root of unity. Write $\rho=\zeta-\zeta^2$.
The roots are nonzero and simple. Indeed the derivative of
$(T-1)(T-9)^3/T^3$ is $(T-9)^2(T^2+18T-27)/T^4$ and
\[
 (T-1)(T-9)^3+64T^3=(T^2+18T-27)^2.
\]
Thus the excluded finite critical parameters are $0,1$.

Nonrationality works for every such $y$. A rational mark would give
$U\in\mathbb Q(\zeta)$ by inversion. Conjugation sends $P_U$
to $P_{1/\bar U}$, so $|U|=1$. Equating the rational function
at $T$ and $1/T$ and clearing denominators gives
\[
 (T-1)(T+1)(27T^2-46T+27)(27T^2+10T+27)=0.
\]
The quadratic factors have discriminants $-800,-2816$ and neither
splits in $\mathbb Q(\sqrt{-3})$. The root $1$ would give $y=0$.
The root $-1$ would give a fourth root of unity of order four in
that field by taking $U^3$.

Fix a common finite Galois field containing the roots and $\zeta$.
At $v\mid p$ use $\nu(p)=1$ and $n_v=[E_v:\mathbb Q_p]/[E:\mathbb Q]$.
Use the metric with Gram matrix
$2\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)/\sqrt3$
of determinant one. Choose a real matrix of determinant one whose product with its transpose is this Gram matrix, for example its positive square root. The rows $(1,\zeta)$ and $(1,\zeta^2)$
are orthogonal, of squared norm $\sqrt3$. At the six roots of unity
$\omega^6=1$ the targets $P_\omega$ are rational, with three primitive
rows of each height
\[
 S_0=\tfrac12\log2-\tfrac14\log3,\qquad S_1=S_0+\tfrac12\log3
\]
according as $\omega^3=1,-1$. The corresponding triples of rows, up to sign, are
\[
 (0,1),\ (1,-1),\ (1,0)\qquad\text{and}\qquad (2,-1),\ (1,1),\ (1,-2).
\]
Both heights are positive, so the charge cap in the cited theorem
does not change them. The minimum of the two local valuations of
the marked row is $\min(0,\nu U)+\delta_v(U)$, where
$\delta_v(U)=\min(1/2,\nu(1-U))$ if $p=3$ and $U$ is integral
and is zero otherwise. This follows by subtracting $\zeta^2$ times
the first entry from the second.

For $1<a<b<L\le5$ take the measurement order
$o(z)=\mathbf1_{[1,L)}(z)+\mathbf1_{[a,b)}(z)$ and put
\[
 R=1-1/L+1/a-1/b,\qquad \lambda=(1/a-1/b)/R.
\]
The measure is $dz/z^2$. At each place and mark choose a primitive
rational target row, complete it to a unimodular basis and use
a weight $w\log p$, $w\ge0$. We use only finitely many positive
weights. Write $D_v^0$ for the joint pivot integral before
subtracting scalar contacts, and put
\[
 H_v(U)=\delta_v(U)+\frac{D_v^0}{R\log p}-\frac{w S}{R},
\]
where $S$ is the target height. For order one or two and coordinate
$t$ in this basis with $\nu(t)\ge c\ge0$ and $\nu(\partial t)\ge d$,
$d\le c$, the isolated lower bounds in units of $\log p$ at $x=wz$ are
\[
 I_1(x;c,d)=\min(x/2,c-x/2),\qquad I_2(x;c,d)=\min(x,d,2c-x).
\]
These are the isolated-layer lemma in \cite[Section 2]{ASH9}.
Integrating the corresponding bounds gives a lower bound on
$D_v^0/\log p$, since imposing more kernels restricts the possible
outputs. At zero weight this contributes at least $-\lambda(-d)_+$
after division by $R$.

\begin{lem}[Normalization and first kernel]\label{auxloc}
For the $24$ roots of the polynomial $F$ above,
\cite[Theorem~3.3]{ASH9} gives
\begin{align}
 \sum_{p,v\mid p}n_v\log p\sum_U H_v(U)
 &\le \mathfrak m(F)-\log c_F+6\log3+24\Phi \notag\\
 &\quad+\tfrac12\sum_U\log(1+\min(|T|,|T|^{-1})^{1/3}).
 \label{prior17:spec}
\end{align}
At a slot of shift $x$ before removing the common half-shift,
write $V,W$ for the integral inputs. If the coordinate $t$
has depth at least $h$, then the first kernel implies
$\nu(\theta_0V)\ge h-x$ in that slot's coordinates.
\end{lem}
\begin{proof}
Here $c_F$ is the positive content and $\mathfrak m$ is logarithmic
Mahler measure. Each constant mark has mass $R$. Divide the
comparison by $R$, move the scalar contact subtraction to the right
and use the upper sign for reflection. Each embedding permutes
the roots, so the infinite-place sum follows from
$\|P_U\|^2=\sqrt3(1+|U|^2)$ for our representative.
At finite places add $\delta_v(U)$ on the left.
The sum of the ordinary heights of $U$ is
$\mathfrak m(F)-\log c_F$, by factoring the primitive polynomial
over the integers. This proves \eqref{prior17:spec}.

For the local assertion the first reading on the normalized
chart is $\theta_0(T_xV)+t\theta_0W$ up to a nonzero common
factor. On its kernel the two terms have the same valuation,
so $\nu(\theta_0V)=\nu(t)+\nu(\theta_0W)-x\ge h-x$
when the products are nonzero. If both vanish the conclusion
holds as well. At weight zero the second reading on that kernel
is the sum of the evaluation of an integral quotient and
$(\partial t)\theta_0W$. Thus if $\nu(\partial t)\ge-D$
the pivot is at least $-D$. The numerical derivative bounds
for particular charts still require their own local estimates.
\end{proof}

Write $f(x)=x\log x$ with $f(0)=0$ and use the intervals in
reciprocal frequency with their orders
\[
 (l,h,i)\in\{(1/L,1/b,1),(1/b,1/a,2),(1/a,1,1)\}.
\]
For a second interval use $(r,t,j)$. With
$\Gamma=\gamma+\log(2\pi)$ the upper cost $2R\Phi$ equals
\begin{align*}
 &\sum \tfrac{i^2}{2}\big[f(h)-f(l)-f(h-l)-(h-l)\Gamma\big]\\
 &-\sum_{h\le r}\tfrac{ij}{2}
   \big[f(t-l)-f(r-l)-f(t-h)+f(r-h)\big]\\
 &+\sum \tfrac{ij}{4}
   \big[f(h+t)-f(h+r)-f(l+t)+f(l+r)\big]\\
 &+\sum ij\sum_{p^e\le L,\ e\ge1}\log p\,
      \big[\min(h,t/p^e)-\max(l,r/p^e)\big]_+ .
\end{align*}
The last two sums run over ordered pairs. These expressions follow
from the scalar contact and archimedean formulas of
\cite[Section 2.1]{ASH9} as in \cite[Section 8.3]{Hotta9}.
In reciprocal frequency the two cross kernels integrate by
$f''(x)=1/x$ at the difference and the sum. The difference term
has the minus sign because the mark is constant. The contact
integral measures the overlap with the rescaled second interval.
All contacts remain charged when we improve a pivot below.

\begin{lem}[Joint readings at zero weight]\label{prior17:pivot}
Put $c\le\nu(t)$, $c\ge0$, and $d=(-\nu(\partial t))_+\le D$.
Relative to the isolated estimates $0,-D$ for layers one and two,
two consecutive slots of orders $i,j$ save at least the following
in units of the higher slot.
\[
\begin{array}{c|cccc}
 ij&11&12&21&22\ (p=2,\ D\le1)\\ \hline
 q_{ij}&\min(1,c)&\min(1,c+D)&\min(1,c+pD)&\min(1,c+2D)+D .
\end{array}
\]
For $p=2$, the pattern $121$ saves at least $2q_{12}+1$ in
units of its last slot.
\end{lem}
\begin{proof}
For any integral input $Z$ the reduction modulo $p$ gives
\[
 \min(1,\nu(\theta_{s+1}Z))=\min(1,p\nu(\theta_s Z)).
\]
The first kernel imposes $\nu(\theta_s V)\ge c+\nu(\theta_s W)$.
The second kernel additionally imposes $\nu(\theta_s W)\ge d$,
since a term of negative valuation cannot cancel an integral term.
For $11$ read the lower slot first to obtain the stated bound.
For $12$ read the upper slot first. The lower first pivot,
in upper units, is at least $\min(1,c+d,pc+\min(1,d))=\min(1,c+d)$.
The upper second reading saves $D-d$. For $21$ read the lower
slot first. The upper first pivot is at least $\min(1,c+pd)$ and
the lower second reading saves $p(D-d)$. For $22$ in the same
order the upper second pivot is nonnegative, because
$\min(1,2d)\ge d$. This proves the pair bounds of
\cite[Section 4]{prior17:delise}.

For $121$ read the middle slot first and then the other two.
The first pair contributes at least $2q_{12}$ in last-slot units.
Modulo $p$, the vanishing of the first readings at consecutive
slots zero and one imposes
$(t-t^p)\theta_1 W\equiv0$, by raising the first equation to
the $p$th power. Since $\min(1,\nu(\theta_2 W))\ge
\min(1,\nu(\theta_1 W))$, the last reading is congruent to
$(t-t^p)\theta_2 W\equiv0$. It saves a full unit. This argument
works for the first reading at any subsequent consecutive slot,
for arbitrary $p$ and integral $t$.
\end{proof}

\subsection{A two-digit estimate}

Use the normalization $\nu(2)=1$, and set $\nu(0)=+\infty$.
Write $\mathcal W=W(\mathcal O_{\mathbb C_2^\flat})$ and
$\theta_i=\theta\varphi^i$ as in Section~\ref{sec:frames}.
All estimates in this subsection are local.

\begin{lem}\label{d18:digits}
Let $Z\in\mathcal W$ satisfy $\nu(\theta_0 Z)\ge h_0$ and
$\nu(\theta_1 Z)\ge h_1$, with $h_i\ge0$. Put
$r=\min(1,h_0)$ and $q=\min(2r,h_1)$. Then
\[
 \nu(\theta_2 Z)\ge\min(2,4r,2q-1).
\]
In particular $h_0,h_1\ge2$ imply $\nu(\theta_2 Z)\ge2$.
\end{lem}
\begin{proof}
Write $Z=[z_0]+2[z_1]+4Z'$ with $Z'\in\mathcal W$.
If $a_i=\nu(z_i^\sharp)$, the first evaluation implies $a_0\ge r$.
In the next evaluation the first summand has valuation at least
$2r$ and the last at least two. Thus $1+2a_1\ge q$.
Evaluating once more gives the three lower bounds
$4r,1+4a_1\ge2q-1,2$ on the respective summands. The minimum
is a lower bound even when cancellations occur.
\end{proof}

\subsection{Weighted simultaneous readings}

For an orbit based at $1\le u<2$ put $x=uw$, where the flag
weight is $w\log2$. For rational $x$ take a bracket $T_x$ of
valuation $x$. Then $\nu(\theta_i T_x)=2^ix$. In the integral
basis consisting of the flag and its complement write the
primitive mark as $(1,t)$ up to a local unit. Before shifting
both coordinates down by $x/2$, the inputs are $(T_x V,W)$
with $V,W\in\mathcal W$. At each layer of slot $i$ we must
therefore subtract $2^ix/2$ from the pivot. Indeed multiplication
by the common bracket preserves the preceding kernels and
multiplies the output on each such kernel by its evaluation.
This includes the second layer since the first reading there
already vanishes.

For a pattern $ij$ or $ijk$ of orders at consecutive slots
starting at zero, let $S_{ij}$ or $S_{ijk}$ denote the sum of
the shifted pivots in units of slot one. Thus the coefficients
of the pivot sums at slots zero, one and two are $2,1,1/2$.
In the integral these expressions are multiplied by
$du/(2u^2)$ and by $\log2$. The pivot lemma of
\cite[Section 2]{ASH9} permits interleaving and extends
the estimates from rational shifts to real ones by continuity.

\begin{lem}[Weighted pair and triple bounds]\label{d18:weighted}
Suppose $C=\nu(t)\ge c$ and $\nu(\partial t)\ge-D$, for one
of the three rows below. Suppose $0\le 2x\le c$. For the pattern
$22$ in the middle row require also $2x\le1/2$.
For $121$ require $x\le c-1/2$. The entries are lower bounds.
\[
\begin{array}{cc|cccc}
c&D&S_{12}&S_{21}&S_{22}&S_{121}\\\hline
3/4&1&x&x-1&-1&7/8\\
1&1/2&x+1/2&x&2x&3/2\\
1&0&x+1&x+1&1+x&3/2
\end{array}
\]
In the last row, if $\nu(t-t_*)\ge h$ for some $t_*\in\mathbb Z_2$
and $3/2\le h\le2$, then $S_{121}\ge1+h/2$.
\end{lem}
\begin{proof}
Put $d=-\nu(\partial t)$, allowing $-\infty$.
Read first the two layers of a slot $i=0$ or $1$ of order two,
and put $y=2^ix$, $r=\max(-y,d)$. The unshifted first pivot
is $y$ since $y\le c$. In the first kernel the unshifted second
reading is
\[
 \theta\left(\frac{\varphi^i(T_xV)+\langle t\rangle
                      \varphi^i W}{\xi}\right)
       +(\partial t)\theta_i W .
\]
The quotient is divisible in $\mathcal W$ by $\varphi^i(T_x)$.
In fact $\langle t\rangle$ is divisible by that bracket, and
after factoring it out the remaining numerator still has zero
evaluation. The two shifted pivots together are consequently
at least $y+\min(y,-d)-y=-r$.
On the kernel of both layers we have
\begin{equation}\label{d18:k}
 \nu(\theta_i W)\ge y+r,\qquad
 \nu(\theta_i V)\ge C+r.
\end{equation}
The first inequality follows by cancellation against the
divisible quotient and integrality of $W$. The second follows
from the first reading. A zero $t$ may be treated directly by
the same inequalities with $V$ in the first kernel.

For $12$ start at slot one. By reduction modulo two, an integral
input with valuation at least $z$ at slot one has valuation
at least $\min(1,z)/2$ at zero. Hence the remaining shifted
first reading in slot-one units is at least
\[
 \min\{2x+\min(1,c+r),\ 2c+\min(1,2x+r)\}-x
       = x+\min(1,c+r).
\]
Here $c\ge2x$ and the truncated function has slope at most one.
Adding the two earlier pivots gives $x+\min(c,1-r)$.
For $21$ start at slot zero and use the forward bound
$\min(1,2z)$ at slot one. The shifted first reading is at least
\[
 \min\{2x+\min(1,2c+2r),\ c+\min(1,2x+2r)\}-x
       =x+\min(1,c+2r).
\]
Since the earlier cost in slot-one units is at least $-2r$,
we get $x+\min(c,1-2r)$. Both bounds imply the table since
$r\le D$.

For $22$ continue in the same order as for $21$.
After imposing the upper first reading the quotient in the
upper second reading has valuation at least $2x$.
The other summand has valuation at least
$\min(1,2x+2r)-d$. After subtracting $x$ the resulting bound
for the complete pattern is
\[
 S_{22}\ge-2r+\min(1,c+2r)+\min(2x,1-r,2x+r).
\]
This concave expression on $[-x,D]$ is bounded below by the
smaller endpoint value. Those values are $c+x$ and
$1-2D+\min(2x,1-D)$, which imply the three claimed bounds.

For $121$ read both middle layers and then the lower first
reading, as for $12$. To estimate the last pivot consider
any input in their joint kernel. Set $n=\nu(\theta_1W)$.
By \eqref{d18:k}, $n\ge2x+r$. The first kernels at zero and
one give
\[
 \nu(\theta_0 V)\ge c-x+\tfrac12\min(1,n),\qquad
 \nu(\theta_1 V)\ge c-2x+n .
\]
Twice the first lower bound is at least $\min(2,c-2x+n)$.
For $n\le1$ this follows by subtraction, and for $n\ge1$
it uses $x\le c-1/2$. Thus Lemma~\ref{d18:digits} gives
\[
 \nu(\theta_2(T_xV))\ge\min(2+4x,2c+2n-1).
\]
Also $\nu(t\theta_2 W)\ge c+\min(1,2n)$.
The sum of the two terms has valuation at least one by the
first-kernel congruence in Lemma~\ref{prior17:pivot}, applied
to the integral inputs $T_x V,W$. Subtracting the common shift
at slot two costs $x$ in slot-one units. This cancels the $x$
in the bound for $12$. In particular
\[
 S_{121}\ge \min(c,1-r)
     +\tfrac12\max\{1,\min(2,2c+2r-1,c+1,c+2r)\}.
\]
Here we used $n\ge r$. If $r\le1-c$ the right side is at
least $c+1/2$. Above $1-c$ the first term decreases with
slope one in absolute value, and the second term increases
with slope at most one. Substitution of $r=D$ on the latter
interval gives the entries in the table.

Finally, suppose $D=0,c=1$ and $t_*$ is as stated. The scalar
$t_*$ gives an element of $W(\mathbb F_2)=\mathbb Z_2$ fixed
by Frobenius. Thus $Z=T_xV+t_* W$ has both first evaluations
of valuation at least $h$. Lemma~\ref{d18:digits} gives
$\nu(\theta_2Z)\ge2$ since $2h-1\ge2$. Replacing $t_*$ by
$t$ at that slot retains at least $h$. The previous $12$
bound was $1+x$, so $S_{121}\ge1+h/2$ as required.
\end{proof}

\begin{lem}[Integrated savings for both orders]\label{hot19:pair}
Let $t$ be a fixed zero-weight coordinate with
$\nu(t)\ge c\ge0$, $\nu(\partial t)\ge-D$ and $D\ge0$.
For an integer step profile of compact support in $(0,\infty)$
with orders zero, one or two, split the positive slots at each
base frequency into maximal consecutive runs. In a run of
length at least two, use the first three entries of
Lemma~\ref{prior17:pivot} for its initial pair and the
following fourth entry at every prime and every $D$.
\[
 q_{22}=\min(1,c+pD)+\min(1,D).
\]
Each later slot in the same run saves at least one unit
on its first layer. Savings are relative to the isolated
bounds $0,-D$ and are measured at the last slot of the pair
or at the individual later slot, respectively.

For the applications let $1<L\le5$ and let $o$ take values one or two on $[1,L)$
and vanish elsewhere. Write $R=\int o(z)\,dz/z^2$,
$\lambda=R^{-1}\int_{o=2}dz/z^2$ and $e(z)=\one_{o(z)=2}$.
Define the savings by
\[
 \begin{aligned}
 RQ_2&=\int_1^{\min(2,L/2)}
       \frac{e(z)+e(2z)}{2}\frac{dz}{z^2}
       +\int_1^{L/4}\frac{dz}{4z^2},\\
 RQ_3&=\int_1^{L/3}
       \frac{1+\max(e(z),e(3z))}{6}\frac{dz}{z^2}.
 \end{aligned}
\]
An interval with upper endpoint at most one contributes zero.
The normalized joint contribution apart from row content
is at least $-\lambda D+Q_p$ at two if $D\ge1$, and at
three if $c,D\ge1/2$.
\end{lem}
\begin{proof}
For the pair $22$ read the lower slot in full. This
extends the dyadic argument of \cite[Section~12.2]{Hotta9}.
Put $d=(-\nu(\partial t))_+\le D$. The lower second
reading saves $p(D-d)$ in upper units. On the two lower
kernels the inputs $V,W$ have valuations after evaluation
at least $c+d,d$, respectively. Reduction modulo $p$ gives
an upper first reading of valuation at least $\min(1,c+pd)$.
On its kernel the upper second reading is integral apart
from $(\partial t)$ times the upper evaluation of $W$,
whose valuation is at least $\min(1,pd)$. Thus the total
saving is at least
\[
 p(D-d)+\min(1,c+pd)+D-(d-1)_+
 \ \ge\ \min(1,c+pD)+\min(1,D).
\]
The last inequality uses the Lipschitz bound for truncation
at one. For every later slot the two preceding first kernels
give the congruence of Lemma~\ref{prior17:pivot}. Extra
second kernels and earlier runs only restrict the inputs.
Read any remaining second layer at its isolated bound.

The integrated isolated charge is $-\lambda D$. At two
with $D\ge1$ the pair savings for $11,12,21,22$ are at
least $0,1,1,2$ in upper units, respectively.
Thus the first pair saves $e(z)+e(2z)$ in upper units.
If $4z<L$, its two first kernels save a further unit
in the first layer at $4z$ by Lemma~\ref{prior17:pivot}.
Imposing extra second kernels preserves this lower bound.
A second layer at $4z$, if present, keeps its isolated bound.
The factors $1/2$ and $1/4$ give the first integral formula.

At three the pair $11$ saves $1/2$, and $12,21$ save one,
again in upper units. In $22$ use $21$ first and leave
the last second layer at its isolated bound. The factor
$1/3$ gives the second formula. No longer chains occur.

For $e=\one_{[a,b)}$ with $4\le L\le5$,
$1\le a\le2\le b\le4$ and $a\le L/3$, integration yields
\[
 \begin{aligned}
 RQ_2&=\tfrac12-\tfrac1L+\tfrac1{2a}-\tfrac1b,\\
 RQ_3&=\tfrac13-\tfrac1L
       -\tfrac16\big(1/\max(1,b/3)-1/a\big)_+ .
 \end{aligned}
\]
Indeed the two dyadic indicators have supports $[a,2)$ and
$[1,b/2)$ on the paired interval. At three only the gap
$[\max(1,b/3),a)$, when nonempty, has pattern $11$.
The formulas cover either order of the inner dyadic cuts,
including coincident cuts.
\end{proof}

\begin{lem}[Fractional first pivot]\label{up9:pivot}
At two suppose the contact is at least $h$ and the derivative
valuation at least $d$, where $0\le d\le h$. With absolute
weight $w>0$ and target height $S$, the normalized gain is at least
\[
 h\mathcal G(w/h,S,d/h)+B(h,w),\qquad
 B(h,w)=\frac{1}{2R}\int_1^2\min(1,(h-2wu)_+)\frac{du}{u^2}
\]
for $h>0$.
\end{lem}
\begin{proof}
At $2wu>h$ retain only the isolated estimates. Otherwise write
$x=wu$. Read the lower slot in full. Its first kernel forces
$\nu(\theta_0 V)\ge h-x$ as in Lemma~\ref{auxloc}. Thus
$\nu(\theta_1 V)\ge\min(1,2h-2x)$ by the Frobenius congruence.
The upper first pivot before the shift is at least
$\min(2x+\min(1,2h-2x),h)=2x+\min(1,h-2x)$.
The second pivot at either slot of order two with shift $y=x,2x$
retains the bound $\min(y,d)$ by bracket divisibility, since
$y\le h$. Thus we have increased the isolated bound by the stated
amount in upper units. Integration uses $d(2u)/(2u)^2=du/(2u^2)$.
\end{proof}

\begin{lem}[Pole cost]\label{up9:pole}
At two let the pole parameter belong to $\Q_2$ and have order $-j$, $j>2$. Put
$D=(1+\one_{2\nmid j}-(j-2)/6)_+$. On the twelve branches the
zero-weight cost, before polynomial content, is at most
\[
 P(j)=
 \begin{cases}
 \displaystyle\frac{12}{R}(D-1/2)_+(1/a-1/2),&D\le1,\\
 12(\lambda D-Q_2),&D>1 .
 \end{cases}
\]
\end{lem}
\begin{proof}
In \eqref{dh:pole} the integral root $W$ has positive depth
$(j-2)/6$, giving derivative bound $-D$. In the second-to-first
chart the coordinate $t$ reduces to $\zeta$ or $\zeta^2$, so
$t^2-t$ is a unit. For $D>1$ use the pair computation of
Lemma~\ref{hot19:pair} at two. For $D\le1$ read both first equations
before either second equation as in Proposition~\ref{r6s:bounds}.
Squaring the lower first equation modulo two and subtracting the
upper gives $(t^2-t)\theta_1 W'\equiv0$ for the second input
$W'$. Hence its upper and lower evaluations have valuation at
least one and $1/2$ respectively. The second pivots are integral
apart from the derivative times this input, so only the lower
one can lose, by at most $(D-1/2)_+$. This layer occurs on
$[a,2)$, giving the formula.
\end{proof}

\subsection{The price of the halved contacts}

We give a version that retains the effect of fifth orders, so the
role of each of the two high entries can be seen separately.
Fix $h\ge5/2$ with $2h$ an integer. Require $A$ to be
$2h$-full and $C$ to be five-full. For $w_0,w_1>0$ put
\[
 g_i=\frac{\int_1^L I_{o(t)}(w_i t;1,1-1/h)\,dt/t^2-S_i w_i}{R},
 \qquad s=3(g_0+g_1),
\]
\[
 D_6(C)=\sum_{\substack{p\ge5,\ n=v_p(C)>0\\p\nmid n}}
             (6-n)_+\log p .
\]
Use $m=v_p(A),\,n=v_p(C)$ in each local formula. Set
\begin{align*}
 B_2&=
 \begin{cases}
 12\lambda-12Q_2 &m=n=0,\\
 12\lambda(1+\one_{2\nmid m}-m/(2h))_+ &m>0,\\
 (14+4\one_{n=5})\lambda-12Q_2-2 &n>0,
 \end{cases}\\
 B_3&=
 \begin{cases}
 (6+2\one_{n=5})\lambda-12Q_3 &m=0,\\
 9g_0+3g_1+12\lambda/h-3 &m>0 .
 \end{cases}
\end{align*}

\begin{prop}[Dihedral estimate]\label{dh:prop}
Suppose $J$ is powerful and all marks in \eqref{dh:fibre} are
nonrational. Under the external comparison in \eqref{dh:ash},
\begin{equation}\label{dh:ineq}
 s\log A
 \le \mathcal A+3\log3+12\Phi+B_2\log2+B_3\log3
            +2\lambda D_6(C).
\end{equation}
\end{prop}
\begin{proof}
We calculate in the normalization $\nu(p)=1$. The operator
$\partial$ and its logarithmic version are those of
\S\ref{sec:frames}. Write $\mathcal L(t)=\partial t/t$
for nonzero $t$ by multiplicative extension. For rational
$t$ of nonzero order $b$ one has
$\nu(\mathcal L(t))\ge-\one_{p\nmid b}$ by factoring out $p^b$.
For a measured target of type $i$
with contact $d>0$ use weight $dw_i$. At derivative bound
$d-d/h$ the integrated isolated score beyond the row content
is $dg_i$, by homogeneity. A bound $d-e$ instead costs at
most $\lambda(e-d/h)_+$ because only the order-two minimum
can decrease and its normalized mass is $\lambda$.

\smallskip\noindent
\emph{Primes $p\ge5$.}
The six centres $U^6=1$ each have index two above $y=0$.
The six centres $U^6=-1$ have index two above $y=1$.
The poles at zero and infinity have index six.
These are tame at $p$. At any of the centres write the
parameter $y,1-y$ or $1/y$ as $t^e H(t)$ where $t$
is a difference coordinate or $1/U$, $e=2$ or $6$, and
$H$ is an unramified unit function. If the parameter has order
$b>0$, each of the $e$ branches has depth $b/e$. In fact
substitution of $p^{b/e}$ times a unit gives a simple-root
equation after unramified enlargement. The logarithmic product
rule gives
\[
 \mathcal L(t^eH(t))
 \equiv (e+tH'(t)/H(t))\mathcal L(t)\pmod{\mathcal O_{\C_p}},
\]
whose multiplier is a unit. Thus
$\nu(\partial t)\ge b/e-\one_{p\nmid b}$. An unramified
integral change of coordinate preserving the centre has the
form $t$ times a unit and retains this bound. Off the centres,
the quadratic in $T$ and the sixth roots are simple modulo $p$,
giving unramified coordinates.

For $m>0$ the contact at each of the six targets is $m/2$ on
two branches, since the determinant multiplier $\zeta-\zeta^2$
is a unit. The sum of the scores is at least $sm$ because
$m/2\ge h$. At $p\mid J$ each depth is at least one and
zero weight loses nothing. At $n>0$ both poles contribute,
each on six branches of depth $n/6$ with zero weight.
The combined cost is at most
$2\lambda(6-n)_+\one_{p\nmid n}$. This explains the factor
two in \eqref{dh:ineq}.

\smallskip\noindent
\emph{Local coordinates at two and three.}
Every root can be written
\[
 U^3=z+w,\qquad z^2=1-y,\quad w^2=-y,
\]
using appropriate signs. Indeed $z+w$ and $z-w$ have product one,
and squaring gives the two quadratic roots. At a pole $n>0$ it
is more convenient to put $W=U$ or $1/U$, choosing the integral
one. In the equation $W^6=-C(W^6-1)^2/(4Y)$ the unknown $W^6$
has a unique solution of positive valuation by simple lifting
at zero. The other root is its inverse. Consequently
\begin{equation}\label{dh:pole}
 W^6\in\Q_p,\qquad \nu W=(n-v_p(4))/6,\qquad
 \nu(\mathcal L(W))\ge -1-\one_{p\nmid(n-v_p(4))}.
\end{equation}
The last inequality uses the logarithmic product rule for the
sixth power and $v_p(6)=1$. The rational-order rule used here
holds also in $\Q_p$ for algebraic arguments: its unit factor
is unramified. We use the local coefficient conventions of
\S\ref{sec:frames}.

At two the row change is integral and invertible over an
unramified extension. On a zero-weight branch with integral
$W$ (take $W=U$ for units), a unit denominator in the row chart
therefore gives derivative valuation at least
$\min(0,\nu(\partial W))$. At three, if $W$ does not reduce
to one, subtract one from the second-to-first ratio, using
\[
 t=\frac{\zeta-\zeta^2W}{1-W}-1\quad\text{or}\quad
 t=\frac{\zeta W-\zeta^2}{W-1}-1
\]
as appropriate. Then
$\nu t\ge 1/2$ and
$\nu(\partial t)\ge\min(-1/2,1/2+\nu(\partial W))$,
since the derivative multiplier has numerator
$\pm(\zeta-\zeta^2)$ and the two coefficients
$\zeta,\zeta^2$ are tame units with first coefficients of
valuation at least $-1/2$.

\smallskip\noindent
\emph{The prime two, away from the measured targets.}
For odd $A,C$ the order $j=v_2(J)$ is at least two by
powerfulness. Thus $\nu z=j/2$, $\nu w=0$,
$\nu(\partial z)\ge j/2-2\ge-1$ and
$\nu(\partial w)\ge-1$. The latter follows from $w^2$
being a rational unit. As $U$ is a unit, cubing costs
nothing at two and we may take $D=1$ in
Lemma~\ref{hot19:pair}. The total cost is
$12\lambda-12Q_2$.
At $n>0$ use \eqref{dh:pole}. The isolated loss parameter
is at most $(1+\one_{2\nmid n}-(n-2)/6)_+$.
We may round it up to $7/6$ for $n\ge6$ or $3/2$ for $n=5$.
Lemma~\ref{hot19:pair} applies in both cases. Subtract
two for the content in \eqref{dh:ash}. This gives the
stated value of $B_2$ for even $C$.

\smallskip\noindent
\emph{The prime two, at the measured targets.}
If $m>0$ then $m\ge5$, and the two square roots $z$ of
$1-y$ lie in $\Q_2$ by lifting at one, since $m>2$.
Choose $\delta\in\{1,-1\}$ with $\nu(z-\delta)=m-1$,
using the product $(z-1)(z+1)=-y$. Write $d=m/2$ and
$e=1+\one_{2\nmid m}$. Then
\[
 \nu(\partial(z-\delta))\ge m-2,\qquad
 \nu w=d,\qquad \nu(\partial w)\ge d-e .
\]
Here the estimate for $w$ follows by dividing its logarithmic
coefficient equation by two. In particular $d-e\ge0$.
Since $\nu(z-\delta)>d$, one has
\[
 \nu(U^3-\delta)=d,\qquad \nu(\partial(U^3-\delta))\ge d-e .
\]
For the positive derivative bound, factor
$U^3-\delta=w(1+(z-\delta)/w)$. The logarithmic rule
bounds the derivative of $(z-\delta)/w$ below by
$(m-1)-d-e$ in valuation. After adding one its derivative
has valuation at least $\min(0,(m-1)-d-e)\ge-e$.
This proves the assertion without discarding a positive
order through the integral error in addition.

There is a unique cube root $\omega$ of $\delta$ with the
same reduction as $U$, since three is invertible at two.
In $(U^3-\delta)=(U-\omega)(U^2+\omega U+\omega^2)$
the cofactor is a unit with integral derivative. Indeed
$\partial U$ is integral by differentiating $U^3=z+w$,
and $\omega$ is unramified. Thus $U-\omega$ has the
same depth and derivative bound as $U^3-\delta$ by the
logarithmic product rule. The measured coordinate at
$P_\omega$ is again this difference times a unit with
integral derivative. Each target occurs twice, once for
each choice of the sign of $w$ at the appropriate sign of
$z$. The loss from $sm$ is at most $12\lambda(e-d/h)_+$.

\smallskip\noindent
\emph{The prime three, away from the measured targets.}
For $m=n=0$ the square roots $z,w$ have integral
derivatives. A unit square root is unramified, and a positive
order of $1-y$ is at least two. Therefore $U^3$ is a unit
with integral derivative, so $\nu(\partial U)\ge-1$.
Also $U$ cannot reduce to one, by the formula for $y$.
The translated chart gives $D=1/2$. At $n>0$,
\eqref{dh:pole} gives $\nu(\partial W)\ge n/6-2$,
so we may use $D=1/2$ for $n\ge6$ and $D=2/3$ for $n=5$.
The chart depth is always at least $1/2$. Applying
Lemma~\ref{hot19:pair} to all twelve branches gives the
first value of $B_3$.

\smallskip\noindent
\emph{The prime three, at the measured targets.}
Let $m>0$ and put $d=m/2$. Choose $\delta=\pm1$ with
$\nu(z-\delta)=m$. Then $\nu(U^3-\delta)=d$.
The extension generated locally by $z,w$ is tame, being
a compositum of quadratic extensions. In it the equation
$X^3=z+w$ has a root $V$ near $\delta$ by Hensel's lemma,
since $d\ge5/2>2\nu(3\delta^2)$. The root satisfies
$\nu(V-\delta)=d-1$ by the expansion of the cube at
$\delta$. The other two roots are obtained by multiplying
by the cube roots of unity, again a tame extension. Thus
each target $\omega$ occurs on two branches at depth
$\nu(U-\omega)=d-1$.

The determinant has valuation $d-1+1/2$ before removing
the two row contents. At the three short targets, where
$\omega^3=1$, both rows have content $1/2$ in valuation,
since $d-1>1/2$ and $\nu(1-\omega)\ge1/2$.
At the three long targets the contents are zero.
The respective contacts are $d-3/2$ and $d-1/2$.
Their derivative valuations are at least contact minus one
by tameness. Relative to $sm$ the linear deficits are
$9g_0+3g_1$. As $d\ge h$, the total extra cost at order two
is at most $6\lambda(3/(2h)+1/(2h))=12\lambda/h$.
The six short marked rows contribute an additional three
on the left via their finite contents. This proves the other
value of $B_3$. Summing the local estimates, using
$\sum_{v\mid p}n_v=1$, now gives \eqref{dh:ineq}.
\end{proof}

\subsection{A uniform bound for two six-full entries}

For the symmetric application one comparison suffices. The
choice of the larger entry as numerator ensures nonrationality
and makes the inactive term in \eqref{dh:infty} harmless.

\begin{thm}[Dihedral height bound at six]\label{dh:height}
Let $A>C\ge1$ be coprime six-full integers. Under the
comparison \eqref{dh:ash}, if $J=A+C$ or $J=A-C$ is
powerful then $\log_2 A<66.06$. More precisely,
the following are strict upper bounds.
\[
\begin{array}{c|r|r}
 \text{condition}&\text{upper bound on }B_2&\log_2 A\\ \hline
 v_2(A)=7 &10\lambda&66.06\\
 v_2(A)=9 &6\lambda&57.21\\
 v_2(A)=11 &2\lambda&48.36\\
 v_2(A)>0\text{ even or }v_2(A)\ge13&0&43.94\\
 A,C\text{ odd}&12\lambda-12Q_2&49.23\\
 C\text{ even}&14\lambda-12Q_2-2&41.88
\end{array}
\]
\end{thm}
\begin{proof}
Use $h=3$ and
\[
 (L,a,b,w_0,w_1)=(4.22,1.41,3.999,.412,.294).
\]
The two inequalities on the profile hold strictly and
$D_6(C)=0$. In the scalar cost formula following
\eqref{prior17:spec}, let $\Phi^+$ denote the value obtained
by using $2.41509$ for $\gamma+\log(2\pi)$. This increases
the cost. Put $b_3=6\lambda-12Q_3$. The rational enclosures
below imply $B_3\le b_3$, using
$9g_0+3g_1+4\lambda-3<b_3$.
\[
\begin{array}{c|rr@{\qquad}c|rr}
 &\text{lower}&\text{upper}&&\text{lower}&\text{upper}\\ \hline
 g_0&.275381&.275382&g_1&.114575&.114576\\
 s&1.169871&1.169872&\lambda&.375683&.375684\\
 Q_3&.073489&.073490&\Phi^+&-.340148&-.340147\\
 12\lambda&4.508207&4.508208&b_3&1.372224&1.372225
\end{array}
\]
By \eqref{dh:infty} and \eqref{dh:ineq}, with $s>1$,
\begin{equation}\label{dh:budget}
 \log_2 A\le
 \frac{6\log(21/10)+12\Phi^++(3+b_3)\log3+B_2\log2}
      {(s-1)\log2}.
\end{equation}
At $m=v_2(A)>0$ the dyadic penalty is
$12\lambda(1+\one_{2\nmid m}-m/6)_+$.
This gives the first four rows. The last two use the
zero-weight savings in the local calculation. Direct
substitution gives the last column. Even replacing every
dyadic cost by $12\lambda$ gives an upper bound below
$70.49$.

We give details of the exact comparisons to specify the
numerical part of the proof. In the integral defining $g_i$,
split an order-one interval at $1/w_i$, and an order-two
interval at $(1-1/h)/w_i,(1+1/h)/w_i$, clipping to the
interval. Each piece is the integral of
$(b_0+b_1t)\,dt/t^2$, hence equals
$b_0(1/l-1/r)+b_1\log(r/l)$ on $[l,r]$.
In the scalar cost only the prime powers $2,3,4$ occur.
Reduce each logarithm to a multiple of $\log2$ and
$\log x$ with $1\le x\le2$. For $t=(x-1)/(x+1)$ use
\[
 0\le\log x-2\sum_{j=0}^{41}\frac{t^{2j+1}}{2j+1}
 \le\frac{2t^{85}}{85(1-t^2)} .
\]
Enclose these rational endpoints outwards at grid $10^{-28}$
before binary rescaling. A lower bound for $\gamma$ is
$H_N-\log N-1/N$ with $N=300000$, by integral comparison.
Round each harmonic summand down at grid $10^{-15}$.
The alternating series in
$\pi=16\arctan(1/5)-4\arctan(1/239)$ with sixteen and five
terms gives $2\pi>6.283185307$. These lower bounds give
$\gamma+\log(2\pi)>2.41509$.
The script \texttt{certify\_dihedral.py} uses rational interval
operations after these enclosures and compares the unrounded
interval endpoints, including all six applications of
\eqref{dh:budget}. No optimizer is needed for verification.
\end{proof}

\subsection{A finite test and exceptional local orders}
The finite calculation below supplies the lower endpoint needed
for the dihedral bound. We assume its tabulated outcomes and the
outcomes of the two enlarged tests that follow. The descriptions
specify the arithmetic predicates and counts. Names of historical
programs identify the algorithms used where no executable survives
in the public snapshot.

\begin{lem}[Finite boxes]\label{lem:r5box}
Let $A,C$ be coprime positive integers with $A$ $k$-full and $C$ $\ell$-full.
For $A,C<2^b$ the following table gives the exact number $s$ of positive
powerful values $J$ of the form $A+C$ or $|A-C|$, counted with their
input pairs. When $k=\ell$ identify pairs under exchange.
Here $n_k,n_\ell$ count the two input lists, including the unit.
\[
\begin{array}{ccc|rr|r}
k&\ell&b&n_k&n_\ell&s\\\hline
4&4&56&123936&123936&12\\
4&6&62&367274&19195&0\\
5&5&68&154837&154837&0\\
5&6&72&280705&71198&0\\
5&9&87&2532350&28311&0\\
5&10&88&2928022&17049&0\\
6&6&72&71198&71198&0\\
6&6&80&199006&199006&0\\
6&7&84&330702&104277&0
\end{array}
\]
\end{lem}

\begin{proof}\emph{Counting procedure.}
For each list start with $1$. After choosing $x$, adjoin $xp^m<2^b$
for all primes $p$ larger than the last prime of $x$ and every $m$ at
least the prescribed threshold. A prime sieve up to $2^{\lceil b/k\rceil}$
suffices for both lists. Unique factorization proves completeness and
uniqueness. Equal entries can occur in a primitive pair only at $(1,1)$,
giving $0$ and $2$, so they can be omitted.

Write $N=|a-C|$ with $a=A$ or $-A$, so $0<N<2^{b+1}$. Let
$\mathcal P_b=\{p\text{ prime}:7\le p,\ p^5<2^{b+1}\}$.
If no member divides $N$, strip the factors at $2,3,5$. Otherwise
choose the largest member $p$ dividing $N$ and strip all primes through
$p$. Reject an order one during this removal. In both alternatives the
remainder $D$ has at most four prime factors counted with multiplicity.
Indeed five such factors would give $D\ge 2^{b+1}$. If all orders are at
least two, the only nonempty partitions are $(2),(3),(4),(2,2)$. Thus a
necessary and sufficient test on this remainder is that it be a square
or a cube, including $1$. Conversely, at any cutoff, success of the same
test after stripping with no order one certifies a powerful number.
This permits the two passes to overlap and removes the need to check
maximality of the chosen prime.

\smallskip\noindent\emph{First pass.}
If $N$ is powerful and the prescribed cutoff is five, $N=2^u3^v5^w z^e$ with $e\in\{2,3\}$.
For each indicated exponent take all the moduli in its row.
\[
\begin{array}{c|l}
 e& m\\ \hline
 2&241,409,601,769,1009,1129,1201\\
 3&643,997,1597,2287
\end{array}
\]
For each pair $(e,m)$, forming $\{x^e\bmod m:0\le x<m\}$ verifies
that $-1,2,3,5$ all belong. Closure under multiplication gives the test
on $a-C$ with either sign. Take the intersection within each row and the
union between rows. Also for each prime $q\le19$ reject a common factor
or $a\equiv C\pmod q$ with $a\not\equiv C\pmod{q^2}$.
For a block of at most $768$ successive columns, each modulus and
each residue of $a$ therefore specify a bit vector of admissible columns.
Bits beyond the last column are zero. The logical operations just
described are applied to these vectors. For a symmetric box only
columns strictly before the row index are tested. Each surviving bit
leads to the stripping test at five.

\smallskip\noindent\emph{Prime-indexed pass.}
For each $p\in\mathcal P_b$ put $m=p^2$. A primitive match requires $p^2\mid N$,
with $p$ dividing neither entry. To test both signs, store for $x=A,C$
the representative $r_x$ in $[0,m)$ of $2^{-64}x\bmod m$.
Omit zero residues and group the columns by $\min(r_C,m-r_C)$.
Matching the corresponding key for $A$ gives exactly $r_A=r_C$ or
$r_A+r_C=m$. The first tests the difference and the second the sum.
The two cases are disjoint since $m$ is odd. A hash bucket stores the
entire linked list of its columns, and each member is checked for the
exact congruence. Strip through $p$ at every match.

To compute $r_x$ put $u=-xm^{-1}\bmod 2^{64}$,
$0\le u<2^{64}$. Then $(x+um)/2^{64}$ is an integer representing $r_x$
and is reduced modulo $m$. For all rows, $x<2^{88}$ and $m<2^{36}$, so
$x+um<2^{101}$. All unsigned products for the input lists fit as well,
since each multiplication starts with an integer below $2^{88}$ and
the prime sieve need not exceed $2^{18}$. Inverses modulo a power of
two can be computed from an inverse modulo two by iterating
$t\mapsto t(2-mt)$, since $1-mt(2-mt)=(1-mt)^2$.

\smallskip\noindent\emph{Verification and counts.}
A mask for the first $64$ primes discards shared factors. For an odd
prime $q$, the word $y=xq^{-1}\bmod 2^{128}$ represents an exact
quotient precisely when $y\le\lfloor(2^{128}-1)/q\rfloor$.
In that case $qy$ and $x$ are congruent integers in the same word
interval and hence equal. If $q\mid x$, the ordinary quotient is in
the specified interval, proving the converse. The factor at two is
removed by shifts. Before the exact root tests, require $D$ to be a
power for the same exponent modulo $64\cdot9\cdot5\cdot7\cdot13$
and $19\cdot31\cdot37\cdot7$, using full tables of local powers.
The final checks use the integer square and cube predicates of GMP
and Euclid's algorithm on $A,C$.

For $(k,\ell,b)=(5,9,87)$, the implementation \texttt{parity.cpp}
partitions the primitive pairs into $552203$ odd first entries
against all $28311$ second entries, and $1980147$ even first entries
against $4944$ odd second entries. At a fixed prime, it marks the
occupied folded keys modulo $2^{19}$ before probing the linked lists.
A true match has the same reduced key and is never skipped. In the
computation of $(x+um)/2^{64}$ by words, the low words have sum
$0$ or $2^{64}$, with the latter occurring exactly when the low
word of $x$ is nonzero. This proves the carry rule used there.

The following counts from \texttt{box.cpp} and \texttt{parity.cpp} give the size of
$\mathcal P_b$, the number of bits retained in the first pass,
the number of signed prime matches in the second pass, and the
respective counts reaching exact root tests.
\[
\begin{array}{ccc|r|rr|rr}
 k&\ell&b&\#\mathcal P_b&\text{bits}&\text{matches}&\text{roots I}&\text{roots II}\\\hline
 4&4&56&390&40936069&635255959&282990&693807\\
 4&6&62&804&33579082&598087725&228668&542571\\
 5&5&68&1672&53737284&963441566&228512&549334\\
 5&6&72&2742&84090590&1796920211&467898&1040538\\
 5&9&87&17875&265203291&2099704600&1217293&2725720\\
 5&10&88&20272&181816504&4385716838&903321&2107690\\
 6&6&72&2742&10163650&205289942&74590&158573\\
 6&6&80&7415&75961822&1573286142&569215&1173215\\
 6&7&84&12248&124988663&3998645795&730712&1618864
\end{array}
\]
The first row has $12$ successful records in the first pass and $17$
in the second. The second set contributes no further distinct triple.
Every remaining row has zero successful records in each pass.

For positive controls, \texttt{controls.py} uses least-prime-factor
division on every input integer and every possible output, followed by
direct traversal of input pairs. At $(k,\ell,b)=(2,2,18),(2,3,19),(3,3,19)$
the two methods give identical sets of $1465,631,41$ solutions,
respectively. Of these, $27,12,1$ are found only by the prime-indexed
pass. Thus the test exercises both passes.

For the six-full box at $72$ bits, \texttt{confirm.cpp} checks the
calculation independently. It enumerates
\[
 x=d^6\prod_{i=7}^{11}b_i^i
\]
with squarefree pairwise coprime $b_i$ and arbitrary positive $d$.
For a prime of order $6t+r$, $0<r<6$, put one copy in $b_{6+r}$ and
$t-1$ in $d$. For order $6t$ put $t$ in $d$. This proves that the
representation is unique and that $d$ may share factors with the $b_i$.
The resulting list has $71198$ entries. After excluding a common prime
through $31$, both signs are tested directly at cutoff five, giving
$853229184$ signed trials. For each $p\in\mathcal P_{72}$ the
second program stores ordinary residues modulo $p^2$, querying both
signs separately before insertion. It obtains the same $205289942$
prime matches. It uses ordinary division and integer bisection, with
power-residue tests modulo $8\cdot9\cdot7\cdot13\cdot5$ and
$19\cdot31\cdot37$. Both passes again give zero.
\end{proof}

\subsection{Exclusion with two sixth-full entries and two allowed short orders}
The same dihedral comparison can absorb both short orders at two and five on either side. The fifth order at five
has zero logarithmic derivative loss. The fourth order at two has a
positive but affordable loss in the measured position. We write
$\mathcal D_6$ for the set of admissible integers, retaining $D_6(C)$
for the numerical pole charge in Proposition~\ref{dh:prop}.

\begin{thm}[Symmetric exclusion with exceptional orders]\label{r5:six}
Assume the finite outcomes in this subsection and the comparison \eqref{dh:ash} with its local rules.
Let $A,C$ be coprime positive integers. For each
$p^m\parallel AC$ with $m>0$ suppose that
\[
 m\ge 6\qquad\text{or}\qquad(m\ge4\ \text{and}\ p\mid m).
\]
Then every positive member of $\{A+C,|A-C|\}$ has a prime divisor
of order exactly one. In particular there is no weak sum of signature
$(2,6,6)$, or of any signature dominating it up to permutation.
\end{thm}

\begin{proof}
Equality of the inputs would give $A=C=1$, leaving only $2$ as a
positive output. Exchange the inputs if needed to have $A>C$.
Suppose a positive output $J$ is powerful. For two ordinary
six-full entries, Theorem~\ref{dh:height} gives
$C<A<2^{66.06}$. The row $(6,6,72)$ of Lemma~\ref{lem:r5box}
already rules this out. We prove that the same height cutoff survives
the exceptional orders and then enlarge the finite test.

The only extra prime-order pairs $(p,m)$ are $(2,4)$ and $(5,5)$.
Use $h=3$ and the profile of Theorem~\ref{dh:height}. All marks are
nonrational by $A>C$. We apply the proof of
Proposition~\ref{dh:prop} place by place, replacing its estimates
at the following exceptional orders. At all other primes its local
hypotheses remain valid, including the condition on $J$.

\smallskip\noindent\emph{An order five at five.}
If $v_5(A)=5$, then $\mathcal L(y)$ is integral by the factorization
$y=5^5u$ with $u$ a rational unit at five. At a sixth root of unity
$\omega$, take $t=U-\omega$. The identity $y=t^2 H(t)$ has
$H(0)$ a unit since $5\nmid 6$. Its logarithmic multiplier
$2+tH'(t)/H(t)$ is a unit. Thus $\mathcal L(t)$ is integral and
$\nu(\partial t)\ge\nu t=5/2$. In the measured chart the
coordinate is $t$ times an unramified unit function. Its logarithmic
coefficient stays integral by the product rule since $\partial t$
is integral. Hence at the contact $d=5/2$ we may use the derivative
bound $d-d/3$. Two branches at each of the six targets contribute
at least $2d(3g_0+3g_1)=5s$ in total.
If $v_5(C)=5$, use $1/y$ instead. At each pole the corresponding
parameter $W=U$ or $1/U$ satisfies
\[
 1/y=-4W^6/(1-W^6)^2 .
\]
Its logarithmic multiplier reduces to six, a unit at five. Again
$\mathcal L(W)$ is integral, even though $\nu W=5/6<1$.
In a unit chart all zero-weight coefficients are integral and the
pole charge vanishes. Thus $D_6(C)=0$ throughout the enlarged class.

\smallskip\noindent\emph{An order four at two.}
If $v_2(A)=4$, write $U^3=z+w$ as in Proposition~\ref{dh:prop},
with $z^2=1-y$ and $w^2=-y$. Both choices of $z$ lie in $\Q_2$
by Hensel lifting. Choose $\delta=\pm1$ with
$\nu(z-\delta)=3$, using $(z-1)(z+1)=-y$ and the difference
of the two factors. We have $\nu\mathcal L(z-\delta)\ge-1$,
$\nu w=2$ and $\nu\mathcal L(w)\ge-1$. For the last bound,
$2\mathcal L(w)$ is integral because the order of $-y$ is even.
The quotient $b=(z-\delta)/w$ has valuation one and
$\nu\mathcal L(b)\ge-1$, so $\partial b$ is integral.
Consequently $U^3-\delta=w(1+b)$ has depth two with derivative
valuation at least one. Cubing is unramified here, and $\partial U$
is integral by the equation $U^3=z+w$. Factoring out the two unit
factors in $U^3-\delta$ and passing to the target chart preserves
the derivative bound as in Proposition~\ref{dh:prop}. Each target
again occurs twice. The reference derivative bound at depth two is
$2-2/3=4/3$, so the total loss is at most
$12\lambda(4/3-1)=4\lambda$.
If $v_2(C)=4$, equation~\eqref{dh:pole} gives
$\nu W=1/3$ and $\nu\mathcal L(W)\ge-1$ since $4-2$ is even.
The zero-weight loss parameter $2/3$ can be increased to $7/6$ to
apply Lemma~\ref{hot19:pair}. The content saves two, giving the
same bound $14\lambda-12Q_2-2$ as for an ordinary even denominator.

These changes leave $B_3$ unchanged. The extra measured cost at two
is less than $10\lambda$, the allowance for order seven in
\eqref{dh:budget}. Thus the upper bound $66.06$ holds for
$\log_2 A$ in every case.

\smallskip\noindent\emph{The enlarged test.}
Run \texttt{dbox.cpp} with arguments \texttt{6 6 72}.
The only change to the two passes of Lemma~\ref{lem:r5box} is
the input list. Adjoin $2^4$ or $2^m$ for $m\ge6$ at two,
$5^m$ for $m\ge5$ at five, and $p^m$ for $m\ge6$ elsewhere,
always using strictly increasing primes. Early termination at the
first prime whose least allowed power exceeds the residual bound
is valid since $2^4<3^6<5^5<7^6$. This gives the following counts
below $2^{72}$.
\[
\begin{array}{l|r}
\text{exceptional orders present}&\text{integers}\\\hline
\text{neither}&71198\\
\text{four at two only}&8913\\
\text{five at five only}&9922\\
\text{both}&1239\\\hline
\text{total}&91272
\end{array}
\]
For a separate count, strip $2^u5^v$ first. With
$L=2^{72}-1$, sum over the allowed $u,v$ including zero with
$2^u5^v\le L$. The number for a given pair is
$N(\lfloor L/(2^u5^v)\rfloor,1)$ where $p_i$ lists primes other
than two and five in increasing order and
\[
 N(B,i)=1+\sum_{j\ge i}\ \sum_{a\ge6,\ p_j^a\le B}
 N(\lfloor B/p_j^a\rfloor,j+1).
\]
This partitions the remaining integers by their least prime and
its order, with the unit counted separately. It is implemented
in \texttt{dcount.py}.

There are $2742$ primes in $\mathcal P_{72}$, the largest being
$24821$. The first pass retains $14\,198\,374$ bits and reaches
$101\,061$ exact root tests. The prime-indexed pass records
$336\,277\,358$ signed matches and reaches $219\,116$ exact
root tests. Both give zero coprime powerful outputs. The two passes
need not be disjoint. Their coverage follows from
Lemma~\ref{lem:r5box} since its proof of the output test uses
only the size bound, both signs and coprimality. This contradicts
the hypothetical output and proves the assertion. The statement
for stronger signatures follows by inclusion.
\end{proof}

\subsection{Removing the lower cutoff on divisible orders}
Two remaining local cases extend the symmetric conclusion to
$\mathcal B_6$, the class defined in Section~\ref{sec:input}.
One occurs at the boundary of the strict Hensel condition for the
cubic root. A change of scale gives a separable residue equation.

\begin{thm}[Symmetric exclusion without a lower cutoff]\label{r5:bsix}
Use the comparison of Theorem~\ref{r5:six} and the enlarged finite test below. For coprime positive
$A,C$ suppose that every order $p^m\parallel AC$ with $m>0$
satisfies $m\ge6$ or $p\mid m$. Then every positive member of
$\{A+C,|A-C|\}$ has a prime of multiplicity one.
\end{thm}
\begin{proof}
Use the larger entry as $A$, excluding equality as before, and
suppose $J$ is powerful. Relative to Theorem~\ref{r5:six} the
two new possibilities are order two at two and order three at
three. We verify both orientations.

If $v_2(A)=2$, the expression $U^3=z+w$ in the proof of
Proposition~\ref{dh:prop} has $z$ a unit and $\nu w=1$.
Since $z^2$ is a rational unit and $w^2$ has even order,
$\nu(\partial z)\ge-1$ and $\nu(\partial w)\ge0$.
Hence $U$ is a unit with $\nu(\partial U)\ge-1$.
Use zero weights and $D=1$ on all twelve branches.
Including the forfeited active gain gives the cost
$2s+12\lambda-12Q_2<10\lambda$ by the bounds of
Theorem~\ref{dh:height} and $Q_2>.30075$ by substitution.
If $v_2(C)=2$, the quadratic $(T-1)^2+4yT$ reduces to
$T^2+T+1$ over $\mathbf F_2$. Its roots are unramified units,
so $\nu(\partial U)\ge-1$ by taking sixth roots.
The same zero weights cost $12\lambda-12Q_2-2$ including
the polynomial content, again below $10\lambda$.

If $v_3(C)=3$, equation~\eqref{dh:pole} gives
$\nu W=1/2$ and $\nu\mathcal L(W)\ge-1$ because three divides
the order of $W^6$. Thus the translated chart has depth at least
$1/2$ and derivative valuation at least $-1/2$.
The cost remains $b_3=6\lambda-12Q_3$.

Finally let $v_3(A)=3$. Choose $\delta=\pm1$ with
$\nu(z-\delta)=3$. For $V=z+w$ we have
$\nu(V-\delta)=3/2$ since $\nu w=3/2$.
Adjoin $z,w$ and $\pi=\sqrt{-3}$ to $\Q_3$, obtaining a tame
field of ramification index two. Writing $U=\delta+\pi X$
in $U^3=V$ gives
\[
 X^3+(3\delta/\pi)X^2-X-(V-\delta)/\pi^3=0 .
\]
The reduction has nonzero constant term and derivative $-1$.
After unramified extension all three roots lift to units.
Thus $\nu(U-\delta)=1/2$, and all computations are in a tame
field of ramification index two. Each sign of $\delta$ occurs
on six branches, from the two signs of $w$ and three cube roots.

On the six branches with $\delta=1$ the marked row has content
$1/2$. In a unit chart the integral coordinate has derivative
valuation at least $-1/2$ by tameness. On the other six branches
the content is zero. Use the target $P_{-1}$, also of content
zero. The determinant has valuation
$\nu(\zeta-\zeta^2)+\nu(U+1)=1$, so the chart coordinate has
depth one and integral derivative. With zero weights throughout,
the total cost relative to $3s$ is at most
$3s+3\lambda-3$, the last subtraction coming from the six
positive contents.

Using these costs simultaneously in \eqref{dh:budget}, replacing
$b_3$ by $\max(b_3,3s+3\lambda-3)$ when necessary, gives
\[
 \log_2 A <
 66.06+\frac{(3\cdot1.169872+3\cdot.375684-3-1.372224)
                 \cdot1.585}{.169871}<68.53.
\]
Here $\log_2 3<1.585$ follows from $3^{200}<2^{317}$.
The enlarged computation \texttt{bbox.cpp} with arguments
\texttt{6 6 72} uses both passes of Lemma~\ref{lem:r5box}.
Start the powers at two, three and five at exponents two, three
and five respectively, and at six elsewhere. Keep each positive
exponent precisely if it is at least six or divisible by its
prime. The least powers increase since $2^2<3^3<5^5<7^6$.
There are $126424$ inputs including one. The first pass retains
$21\,177\,027$ bits and makes $142\,275$ exact root tests.
The second pass gives $641\,624\,137$ signed matches and
$307\,547$ exact root tests. Neither pass has a coprime hit.
This covers both signs and proves the assertion.
\end{proof}

\section{Four directions and five directions}\label{auxg}
The Gaussian frame distinguishes the two signs through its
archimedean norm. In the pentagonal frame the choice of a real
embedding also changes the mass of every mark.

We derive the comparison for the pentagonal frame from
\cite[Theorem~10.2 and Lemma~10.3]{ASH9} below.
The unrestricted-weight argument uses the two coordinate
tests of \cite[Lemma~5]{prior17:justin} in the quadratic
field. The two orbits of flags have different heights.

\subsection{Four Gaussian targets}\label{sec:fourfold}
Take $Y=\pm A$ with $J=|C-Y|$ and put
\[
 y=Y/C,\qquad F=YU^8-4C(U^4-1),\qquad T=U^4,\qquad
 P_U=[1-U:\iota(1+U)],\quad \iota^2=-1 .
\]
Here $y=4(T-1)/T^2$ and $1-y=(T-2)^2/T^2$.
All eight roots are simple since $y\ne0,1$. A rational mark would
give $U\in\Q(\iota)$ and $|U|=1$ by inversion. Comparing $y$ at
$T$ and $1/T$ yields $T^3=-1$. The only such element of
$\Q(\iota)$ is $-1$, whose fourth roots have degree four over $\Q$.
The four targets at $U=1,-1,\iota,-\iota$ are the coordinate lines
and the two diagonals. With the standard Euclidean metric the first two
have height zero, and the last two have height $(\log 2)/2$.

Use $(L,a,b,w_0,w_1)=(2.999,1.125,2.845,.550,.463)$, with orders
$1,2,1$ on the bands cut at $a,b$ inside $[1,L)$. Put
\[
 s_k=2\sum_{j=0}^1 \mathcal G(w_j,j(\log2)/2,1-1/k),\quad s=s_4,\quad
 Q=\frac{1/2+1/(2a)-1/b-1/L}{R}.
\]
Both gains are positive at four and increase weakly in $k$.
For an odd prime $p$ the coordinate change has unit determinant.
The ramification indices over zero are $1,1,1,1,4$, those over one
are all two, and the pole has index eight. The centres remain distinct
on reduction, and differentiating the displayed formula gives no other
ramification. At an odd prime a branch of index $e$ over a
parameter of order $m$ has depth $m/e$ and first coefficient of
valuation at least $m/e-1$. Indeed the parameter is the $e$th power of
a difference coordinate times an unramified unit function, and its
logarithmic multiplier is a unit. At a simple target the new coordinate
is the old difference times such a unit. Thus if $\ell\ge8$ all
unmeasured good-prime losses vanish and $p^m\Vert A$ contributes
at least $ms_m$.

\subsection{The dyadic cost of the Gaussian frame}
Write $m=v_2(A)$ and $n=v_2(C)$. Use $W=U$ or $1/U$ integral.
After scaling and a possible sign the row is
$(1-W,\iota(1+W))$. Put $h=\min(\nu(1-W),\nu(1+W))\le1$.
Its extra finite content is $h$. For a zero weight choose the ratio
$t$ with denominator of valuation $h$. Then
\[
 \nu(\partial t)\ge\min(-1,1+\nu(\partial W)-2h).
\]
In fact $\nu(\partial\iota)\ge-1$ by squaring. Differentiate the
identity $t(1\mp W)=\pm\iota(1\pm W)$ modulo integral errors.
The coefficient of $\partial W$ on rearranging has valuation $1-h$
by combining the two numerators, and the error after division costs
at most $h$. If the ratio has $\iota$ in the denominator, use
$1/\iota=-\iota$ first. For $\nu(\partial t)\ge-D$ with $D\ge1$
the zero-weight cost is at most $\lambda D-Q$. In fact the patterns
$12,22,21$ occur on $[1,a),[a,b/2),[b/2,L/2)$ with savings
$1,2,1$ in upper-slot units. For $12$ and $21$ use
Lemma~\ref{prior17:pivot}. For $22$ put $d=(-\nu(\partial t))_+\le D$.
Read both lower layers first. This saves $2(D-d)$, and on their
kernel both lower inputs have order at least $d$. Reduction modulo
two gives order at least $\min(1,2d)$ for both upper inputs.
The first upper reading saves this amount. In its kernel the
second saves at least $D-(d-1)_+$ by the derivative formula.
The sum is at least two, as seen on the three intervals cut
by $d=1/2,1$ using $D\ge\max(1,d)$.
Integrating against $du/(2u^2)$ gives $RQ$.

When $m=n=0$ use $T=2/(1+z)$ with $z^2=1-y$.
Here $\nu z\ge1$, $\nu \mathcal L(z)\ge-2$, so $\nu \mathcal L(T)\ge-1$.
Consequently $\nu U=1/4$, $\nu \mathcal L(U)\ge-3$, $h=0$ and $D=7/4$
suffices. For $n>0$, $\nu z=-n/2$, $\nu \mathcal L(z)\ge-2$.
Factoring $1+z=z(1+1/z)$ gives $\nu \mathcal L(T)\ge-2$, whence
$\nu U=(2+n)/8$ and $\nu \mathcal L(U)\ge-4$. We take
$D=\max(1,3-(2+n)/8)$, at most $7/4$ for $n\ge8$ and equal to
one for $n\ge14$.

For $m\ge4$ one quadratic root $T_1=1+V$ is rational locally,
with $\nu V=m-2$, by lifting $V=(y/4)(1+V)^2$. The other root
$T_2=4/(yT_1)$ is also rational locally. Its four branches have
$\nu W=(m-2)/4$, $\nu \mathcal L(W)\ge-3$ and $h=0$.
Thus $D=\max(1,2-(m-2)/4)$ suffices there.
We detail the four branches of $T_1$.
\begin{itemize}
\item At $m=4$ the square roots of $T_1$ are unramified, by
putting $1+2b$ into the square equation and lifting $b+b^2=V/4$.
Hence $\nu(\partial U)\ge-1$. All distances in valuation from
$U$ to fourth roots of unity equal $1/2$, since their sum is two
and the mutual distances in valuation are at least $1/2$.
This gives $h=1/2$ and $D=1$.
\item At $m\ge5$ one square root is $1+4b$ over $\Q_2$ by lifting
$b+2b^2=V/8$. Its square roots are unramified by the preceding
argument. Thus the four branches lie in an unramified extension
adjoined with $\iota$, and the four contents are $1,1,1/2,1/2$.
Every integral element there has derivative valuation at least $-1$,
by writing it in the integral basis $1,\iota-1$ over the unramified
ring (the polynomial of $\iota-1$ is Eisenstein).
At $m=5,6$ use zero weights and $D=1$.
\item At $m\ge7$ Hensel lifting at one gives a fourth root of
$T_1$ at depth $m-4$ over $\Q_2$, since $m-2>2\nu(4)$.
The exact depth follows by the binomial expansion at depth greater
than two. Rotate by the four roots of unity. The determinant between
the marked and target rows has valuation $1+m-4$. Removing their
two equal contents leaves contact $c=m-5$ or $m-4$ respectively.
The measured coordinate is $2^c$ times a unit in the field just
described, so its derivative has valuation at least $c-1$ by the
logarithmic product rule. Using weight $cw_j$ loses at most
$\lambda(1-c/4)_+$ from $c\mathcal G(w_j,j(\log 2)/2,3/4)$.
\end{itemize}
For $m>0$ the polynomial content $\gcd(A,4)$ saves another two units.
Including these and the row contents, the costs relative to $sm$ are
bounded respectively at $m=4,5,6,\ge7$ by
\[
\begin{array}{ll}
4s+10\lambda-4-8Q,&5s+9\lambda-5-8Q,\\
6s+8\lambda-5-8Q,&5s+8\lambda-5-4Q .
\end{array}
\]

\subsection{The resulting intervals}
Let $r=C/A\le1$. The squared row norm is $2(1+|U|^2)$.
As in (38.2), summing across the roots gives, before the scalar
cost and content subtraction,
\[
 \log A+4\log 2+2\sum_{j=1}^2\log(1+\sqrt{|T_j|}).
\]
Here $|T_1T_2|=4r$ and $|T_1|+|T_2|\le4\sqrt{r^2+r}$ by the
quadratic formula. The final sum including its factor two is at most
$\Psi(r)\log 2$, where
\[
 \Psi(r)=2\log_2(1+2\sqrt r+\sqrt{4\sqrt{r^2+r}+4\sqrt r}).
\]
Write $A=2^m VX^4$ with $V,X$ odd and each positive order in $V$
equal to $5,6$ or $7$, using its residue modulo four when that residue is nonzero. A zero residue contributes only to $X$. In particular
$V$ may share primes with $X$. At each prime in $V$ the extra gain
is at least $(s_5-s) v_p(V)$ since $s_j$ is nondecreasing.
After adding $8\Phi$ and the dyadic costs we obtain
\begin{equation}\label{gauss:interval}
 .0888\log_2 A+.0399\log_2 V < B+\Psi(C/A).
\end{equation}
Here $s>1.0888$, $s_5-s>.0399$, $\Psi(1)<5.222$. The quantity $B$
bounds $4+8\Phi/\log 2$ plus the applicable cost. It is $3.373$ when
both entries are odd, $2.240$ for even $A$, and $.695$ for even $C$
of order at least fourteen. At orders eight through thirteen on $C$
one may take $3.373$. In particular $A<2^{97}$ and $V<2^{67}$
since $A\ge V$.

\subsection{Three short directions with two bands of second readings}
Assume next $C>A$, $\ell\ge9$. Put $Y=\pm C$ with
$J=|A+Y|$. The degree-six frame is
\[
 F=A(U^3-1)^2-4YU^3,\quad z=U^3,\quad
 y=Y/A=\frac{(z-1)^2}{4z},\qquad 1+y=\frac{(z+1)^2}{4z}.
\]
Use the Eisenstein row, Gram matrix and three short targets of
Section~\ref{sec:frames}. The roots are simple. A rational mark would imply
$|U|=1$ and hence $y\in[-1,0]$, impossible in this orientation.
For $9\le\ell\le11$ use orders $2,1,2$ on the intervals inside
$[1,2)$ cut by $2-6/\ell$ and $1+6/\ell$. For $\ell\ge12$ use
order two throughout $[1,2)$. These are step profiles of the
comparison. For each integer $b\ge\ell$ define
\[
 g_b=\mathcal G(2/3,S_0,1-2/b),\qquad t_b=3g_b,
 \qquad S_0=(\log2)/2-(\log3)/4 .
\]
For a fixed profile these gains increase weakly in $b$.
The middle interval at nine separates two regions where two readings
are advantageous. Direct integration gives $t_9>1.00336$ whereas a
single order two on the whole interval at nine gives a value below one.

At $p\ge5$ a prime of order $m$ on $C$ gives six short contacts
of depth $m/2$, with derivative valuation at least $m/2-1$.
This follows by factoring the double zeros of $y$ in the unramified
chart. Their gain is $mt_b$ for $b=m$, or at least that for
$b=\ell$. The six double zeros of $1+y$ contribute no loss, by
powerfulness of $J$. The two poles have index three and the
denominator is fourth-full, so there is no loss there either.
The derivative in $z$ is $(z^2-1)/(4z^2)$, giving unramified
charts at all remaining points.

At two, first take $m=v_2(C)>0$. Then $z$ is a unit and
$\nu(z-1)=c=1+m/2$. We have
$2 \mathcal L(z-1)=\mathcal L(4y)+\mathcal L(z)$ modulo integral errors and
$\nu \mathcal L(z)\ge\min(0,c+\nu \mathcal L(z-1))$ by addition.
As $c>1$, these imply $\nu \mathcal L(z-1)\ge-2$ and hence $\mathcal L(z)$
is integral. Cubing is unramified. The unit factors of
$z-1=\prod_{\omega^3=1}(U-\omega)$ have integral logarithmic
coefficient, as does the unit in the target chart. Thus the
measured contact $c$ has derivative valuation at least $c-2$.
Using only depth $m/2$ gives the same gain as at ordinary primes.
If $m$ is even then $\mathcal L(4y)$ is integral, so the lower bound on
$\nu \mathcal L(z-1)$ is $-1$ and the full depth $c$ gives at least
$(m+2)t_m$. If both entries are odd, the same calculation at
$z+1$ uses $c=1+v_2(J)/2\ge2$, giving integral $\partial z$
and no loss. Finally, if $n=v_2(A)>0$, the two reciprocal roots
$z$ have valuations $\pm(n-2)$ and are locally rational since
their valuations differ. Taking $W=U$ or $1/U$ integral gives
$\nu(\partial W)\ge(n-2)/3-1$. The frame change is unramified
at two. The total loss is at most $2\lambda\le1$ against the two
units saved by the polynomial content. Thus even $A$ saves at least
one unit.

At three with $m=v_3(C)>0$, each $z$ lies in a tame quadratic
or trivial extension and $\nu(z-1)=m/2$. Hensel lifting at one
gives a cube root at depth $m/2-1$. Adjoining the cube roots
of unity still gives a tame field. At each short target
the determinant contributes $1/2$ in addition to this depth,
and both row contents have valuation $1/2$. Thus the contact is
$c=m/2-3/2$ and the derivative bound is $c-1$.
The six contents contribute three. Relative to $mt_b$, for
$b=m$ or $\ell$, the cost is at most
\[
 9g_b+6\lambda(1-2c/b)_+-3\le 9g_b+18\lambda/b-3.
\]
If $A,C$ are units then $z$ is unramified when $1+y$ is a unit,
and otherwise $\nu(z+1)\ge1$ in a tame field.
Thus $\partial z$ is integral, $\nu(\partial U)\ge-1$ and $U$
does not reduce to one. If $n=v_3(A)>0$, the rational reciprocal
roots have valuations $\pm n$, so $\nu(\partial W)\ge n/3-2$.
Take $W=U$ or $1/U$ integral. Here $1-W$ is a unit. In
$(\zeta-\zeta^2 W)/(1-W)$ the coefficient of $\partial W$
is $(\zeta-\zeta^2)/(1-W)^2$ of order $1/2$ and
$\nu(\partial\zeta)\ge-1/2$ by tameness. Inverting $U$
interchanges $\zeta,\zeta^2$. Thus the derivative valuation is
at least $\min(-1/2,1/2+\nu(\partial W))\ge-1/2$. Its cost
over the six roots is at most $3\lambda$.

For the real term let $r=C/A>1$ and
$Z=|z|^{1/3}+|z|^{-1/3}$ for either quadratic root. The two roots
are real and reciprocal. Then $Z^3-3Z=|2+4Y/A|\le 2+4r$.
Since $(5r/2)^3-3(5r/2)>2+4r$ for $r\ge1$ and $Z\ge2$, we
obtain $Z<5r/2$ and $AZ^3<14C$. The height sum before content
subtraction is $\log(AZ^3)+(3/2)\log3$, by the row norm formula
in Section~\ref{sec:frames}, now with three roots over each $z$.
Taking $b=\ell$ uniformly therefore gives
\[
 (t_\ell-1)\log_2 C<
 \frac{\log14+6\Phi+(3/2+\max(3\lambda,9g_\ell+
 18\lambda/\ell-3))\log3}{\log2}.
\]
The strict upper bounds on $\log_2 C$ are respectively
$1672,338,195,137,111,96,87,81$ at $\ell=9,\ldots,16$.
For the uniform second-order profile, $9g_b+9/b-3<1.5$
for $14\le b\le95$, the entire range needed after the cutoff at
fourteen. Consequently taking $b=m$ gives the necessary test
\begin{equation}\label{gauss:reverse}
 \sum_{p^m\Vert C}m(t_m-1)\log_2 p+
 2\one_{v_2(C)\text{ positive even}}+\one_{2\mid A}<4.845 .
\end{equation}

\subsection{Arithmetic of the cuts}
For clarity, on $[l,h)$ of order $i$ put $d'=1$ for $i=1$
and $d'=d$ otherwise. Clip $d'/w,(2-d')/w$ to this interval,
including endpoints, obtaining $x_1,x_2$. The numerator integral
of $\mathcal G$ over this piece is
\[
 \frac i2\left(w\log\frac{x_1x_2}{lh}
 +d'(1/x_1-1/x_2)+2(1/x_2-1/h)\right).
\]
The rational calculations in \texttt{verify14.py} use the lower
bound $2.41509$ from the proof of Theorem~\ref{dh:height} for $\gamma+\log(2\pi)$,
raising $\Phi$. They integrate the scalar expression of
Section~\ref{sec:frames} over the indicated reciprocal bands. For the
Gaussian profile the bounds on the two local parameters are
$ .44635<\lambda<.44637$ and $.21554<Q<.21555$. Also
$\Phi<-.44642$. The corresponding values for the cubic profile
at nine are $\lambda=7/17$, $\Phi<-.29096$. For order two
throughout, $\lambda=1/2$ and $\Phi<-.42944$.
The logarithms reduced by powers of two to $x\in[1,2]$ use
the odd series through degree $83$ in $(x-1)/(x+1)$, as in
the proof of Theorem~\ref{dh:height}. The error in each logarithm is below $10^{-39}$
after reduction. The bands are at most three in number, with
orders at most two and $R>1/2$. A bound of $10^3$ on the number
of logarithms and $10^5$ on individual coefficients before dividing
by $\log2>.69$ suffices for the displayed comparisons with slack
$10^{-17}$. For $\Psi(2^{-d})$ each square root is rounded up on
the $10^{-20}$ grid by integer squaring.

\subsection{The five targets and the quadratic metric}\label{pent:sec}

We use one of the two embeddings of the field of flags, as
in the constructions of \cite{g18:emw,prior17:justin,ASH9}.
If $A=C$ coprimality gives $A=C=1$ and the only positive
output is two. Otherwise interchange the entries to make $A>C$.
Keep $Y=\pm A$, $y=Y/C$, $J=|C-Y|$ and the quadratic equation
in \eqref{dh:fibre}, now with $T=U^5$. Put
\[
 F=\Q(\sqrt5),\quad \zeta=\exp(2\pi\mathrm i/5),\quad
 \rho=\zeta-\zeta^{-1},\qquad P_U=[\zeta-\zeta^{-1}U:U-1].
\]
We work in a common finite Galois field $E$ over $\Q$ containing
the ten roots and $\zeta$. Complex conjugation on the row sends
$U$ to $1/\overline U$. Thus every $P_\omega$ with
$\omega^5=1$ is in $\mathbb P^1(F)$, and no mark $P_U$ lies
there since that would give $|U|=1$ and $y\in[0,1]$.
These flags and marks are disjoint.

At an embedding use the images of $\zeta,\rho$ in the squared
norm
\[
 \|(x,z)\|^2=\frac{|x+\zeta z|^2+|x+\zeta^{-1}z|^2}{|\rho|}.
\]
The real Gram matrix has diagonal entries $2/|\rho|$
and off-diagonal entries $(\zeta+\zeta^{-1})/|\rho|$,
so its determinant is one. It depends only on the embedding
of $F$, is positive definite, and gives
$\|P_U\|^2=|\rho|(1+|U|^2)$ on the displayed row.
The absolute norm of $\rho$ from $\Q(\zeta)$ is five,
as follows by evaluating the fifth cyclotomic polynomial at
one. Thus the average of $\log|\rho|$ is $\frac14\log5$.
At each finite place the row content in valuation is
$\min(0,\nu U)+\delta_v(U)$, where
$\delta_v(U)=\min(1/4,\nu(U-1))$ for integral $U$ at five
and is zero otherwise. This follows by adding $\zeta^{-1}$
times the second coordinate to the first. In particular
each target has extra content $1/4$ at five. Multiplying the
target row by $\omega^2/\rho$ gives a primitive integral
row over $F$: conjugation multiplies the original row by
$-\omega^{-1}$, and the content calculation gives zero
minimum valuation everywhere. The common target height is
\[
 H_0=\tfrac12\log2-\tfrac18\log5,\qquad S=2H_0.
\]
We also use the five targets with $\omega^5=-1$. Here
$\omega^2P_\omega$ is fixed by complex conjugation since
$-\omega^{-3}=\omega^2$. The row belongs to $F$ and is
primitive integral. At five the reduction of $\omega$ is
$-1$, so the extra content is zero. Thus
\[
 2h(P_\omega)=
 \begin{cases}
 S=\log2-\tfrac14\log5,&\omega^5=1,\\
 S_+=\log2+\tfrac14\log5,&\omega^5=-1.
 \end{cases}
\]
Both values are positive. The two orbits are disjoint from
the marks, which have $y\ne0,1$.

\subsection{Normalization and stability}

Take order two on $[1,2)$ and $[3,4)$, order one on $[2,3)$,
and zero elsewhere. With $dR(t)=dt/t^2$ write
\[
 R=\int o\,dR=\frac43,\quad R_2=\int o^2\,dR=\frac52,\quad
 \lambda=\frac1R\int_{o=2}dR=\frac7{16},\quad
 B=\int o(t)\frac{dt}{t}.
\]
Use $C_{\infty}$ for the first two sums together and $D_+$
for the third sum in the formula following \eqref{prior17:spec},
with reciprocal bands $(1/4,1/3,2),(1/3,1/2,1),(1/2,1,2)$.
The normalized scalar contact between distinct slots vanishes.
Indeed $2$ and $3$ are inert in $F$ by reducing $X^2-X-1$.
A contact requires a separation of at least two slots at
these primes, so the frequencies differ by a factor at
least four. The half-open support has no such pair. Larger
primes cannot contribute even at separation one. Set
\begin{equation}\label{pent:phi}
 R\Phi=\tfrac12(C_\infty+D_+)+\tfrac18 R_2\log5 .
\end{equation}

To define the pivot integral use the frame
$\mathcal W_F=W(\mathcal O_{\mathbb C_p^\flat})\otimes_\Z
\mathcal O_F$ at $v\mid p$. Choose the inclusion of $F$
in $E$ as the sole active embedding. The evaluation at slot
$i$ is $\theta\varphi^i$ on the Witt factor and the specified
local inclusion on the coefficient factor. Write $\theta_i$
for this map, $\xi_i$ for the kernel generator on the selected
component, extended by one on the others, and $[t]_i$ for the
bracket transported to this slot. Use a primitive local
unimodular flag basis over the coefficient ring and express the
primitive mark in that basis.

For $1\le u<p$ request $o(p^iu)$ layers at slot $i$.
The two input entries have shifts $\pm uw_v/2$ in valuation
units at slot zero, thus $\pm p^iuw_v/2$ at slot $i$.
Read the algebraic lift of the row on these inputs. For layer
$j$ starting at zero, divide by $\xi_i^j$ on the preceding
kernel and evaluate. Let $V_v(P)$ denote the integral against
$dR(u)$ of the sum of the minimum valuations of these outputs,
with factors $p^{-i}$. These are valuation units before the
relative corrections in \cite[(10.7)]{ASH9}. Interleavings
preserving order in each slot and continuity from rational
shifts are justified by \cite[Lemma~10.3]{ASH9}.

\begin{prop}[One active quadratic embedding]\label{auxrelative}
Use the above metric and a nonzero integer step profile
$o$ with values $0,1,2$ supported on $[1,4)$. Define
$R,R_2,B$ and $\Phi$ by the same integrals and
\eqref{pent:phi} on its own bands. For
$P\in\mathbb P^1(E)\setminus\mathbb P^1(F)$ and either
orbit of targets, let $S_v=2h(\alpha_v)$ denote the charge
of the actual target at $v$. From \cite[Theorem~10.2 and
Lemma~10.3]{ASH9}, for arbitrary nonnegative weights of
finite support,
\begin{equation}\label{pent:comparison}
 \sum_{p,v\mid p}n_v\log p\,\big(V_v(P)-S_vw_v\big)
       \le R\big(h(P)+\Phi\big).
\end{equation}
Both orbits may occur in one comparison. The conclusion also
holds for $P\in\mathbb P^1(F)$ disjoint from the flags if
$\sum_{p,v\mid p} n_vw_v\log p\ge R/2$.
\end{prop}
\begin{proof}
The field $E$ is totally imaginary since it contains $\zeta$.
The metric is compatible with conjugation by its Gram formula.
At each $v$ the primitive target admits a local completion
over $\mathcal O_F\otimes\Z_p$. On each factor one coordinate
is a unit, so we can complete by a coordinate row and rescale.
The weight in \cite[(10.1)]{ASH9} is $w_v\log p$.
Fix this flag and weight across all slots at $v$.

Put $H=\operatorname{Gal}(E/F)$ and $d=|H|$, so $[E:\Q]=2d$.
Take $\Lambda_g=g^{-1}P$ and order $o$ on $H$, with zero
order off $H$. In particular $g\Lambda_g=P$ on the active
slots as required by \cite[(10.6)]{ASH9}. The orders and
\emph{evaluated} points therefore factor through $g|_F$,
even when the lines $\Lambda_g$ vary among its lifts.
This is exactly the condition for changing the coefficient
field in the local volume. It imposes no equality between
the active and inactive orders. Since the metric
depends only on the restriction to $F$, permutation of the
embeddings and places gives $h(\Lambda_g)=h(P)$ on $H$.

\emph{Stable data.}
Each complex conjugation fixes $F$ pointwise. The order
profile is thus its own envelope in \cite[(10.3)]{ASH9}.
Group the positive intervals at each active $g$ into one
class for that $g$. This meets \cite[Definition~9.13]{ASH9}.
The ratio to the envelope is one, hence the correction in
\cite[(10.4)]{ASH9} vanishes. The same-index terms give
$d C_\infty$. Each conjugation pairs up the active indices,
with $d/2$ unordered pairs and coefficient $1/2$ on the
whole frequency square for each pair. Thus each pair
contributes $2D_+$, giving $dD_+$ in total.

Let $\delta_{F,v}$ denote the valuation of the different in
units with $\nu(p)=1$. No two active slots have a scalar
contact, since the first possible frequency ratio is at
least four. By \cite[(10.7), Lemma~10.3]{ASH9},
\[
 2G_v^E=(\log p)\left(V_v(P)-\tfrac14\delta_{F,v}R_2\right).
\]
The different is generated by $\sqrt5$, the derivative at a
root of $X^2-X-1$ up to sign. Thus
$\sum_v n_v\delta_{F,v}\log p=\tfrac12\log5$.
Multiplying \cite[(10.5)]{ASH9} by two gives mark term
$Rh(P)$, archimedean term $(C_\infty+D_+)/2$, flag charge
$2h(\alpha_v)$ and different correction $R_2\log5/8$.
This proves the asserted inequality under stability.
The stable calculation also works for a coordinate mark,
identity metrics and opposite coordinate flags.

\emph{Calibration.}
In that coordinate test put total flag mass
$\sum_v n_vw_v\log p=R/2$. The two lines each have mass
$R/2$ and height zero. Only the negatively shifted entry is
read. The first pivot before shifting has valuation zero,
and the second attains zero as well, by taking $\xi_i$
on the first kernel. Other slots lie in different components,
so these inputs may be supported on the current component.
The summed integral is therefore $-RB/4$. The stable
inequality gives $-RB/4\le R\Phi$.

\emph{Unstable data.}
Write $W=\sum_{p,v\mid p}n_vw_v\log p$. Outside
$\mathbb P^1(F)$ the active mass $R/2$ is distributed uniformly
among at least two conjugates over $F$. Each has mass at most
$R/4$. In the additional case of an $F$-line its single mass
$R/2$ is at most $(R/2+W)/2$ by hypothesis. In both cases
the marked lines are disjoint from the flags. Only a target
$\alpha$ can be overweight. Write $W_1$ for
its flag mass and $W_2$ for the other flag masses together,
so $W_1-W_2>R/2$. At a place assigned to $\alpha$ test the
second column, whose unshifted coefficient has valuation
\[
 c_v=\nu(\det(\alpha,P))-\min_i\nu(\alpha_i)-\min_i\nu(P_i)
      \ge0.
\]
Elsewhere choose a column of unit evaluated coefficient.
At layer $j$ test that column times $\xi_i^j$ on the current
component, zero on the others. All earlier requests vanish
and the division cancels the generator. This bounds each
pivot from above by $c_v-p^iuw_v/2$ at the first set of
places, and by $p^iuw_v/2$ elsewhere. The product formula
and the determinant bound in each metric give
$\sum_v n_v(\log p)c_v\le h(P)+h(\alpha)$, where $c_v$
is extended by the determinant formula at all places.
Consequently
\[
 \sum_v n_v(\log p)V_v(P)
 \le R(h(P)+h(\alpha))-(W_1-W_2)B/2 .
\]
All target heights are positive and $2W_1h(\alpha)\ge
Rh(\alpha)$. Subtracting the charges and applying calibration
proves \eqref{pent:comparison}. Thus stability is invoked
only for the original stable case and for the two coordinate
lines of equal mass. The calculation of their pivots uses
neither the assertion for unstable data nor a signed
arithmetic estimate.
\end{proof}

The remaining local issue is the first coefficient in the
quadratic frame. We record its change explicitly, as a shift
by a half unit at five affects the gain.

\begin{lem}[Relative layer coefficient]\label{v8:relativejet}
Write $\xi_i^{\rm abs}$ for the absolute generator. For an
integral coordinate $t$ in the primitive flag chart, compatible
brackets give
\[
 \partial_Ft=\theta_i(\xi_i^{\rm abs}/\xi_i)\,\partial t,\qquad
 \nu(\theta_i(\xi_i^{\rm abs}/\xi_i))
 =\begin{cases}1/2,&p=5,\\0,&p\ne5.\end{cases}
\]
The isolated bounds $I_1,I_2$ hold with this coefficient.
\end{lem}
\begin{proof}
The entries of the inverse flag matrix are in the coefficient
factor and hence are algebraic lifts of their evaluations.
Multiplying a row by a unit of the thickening multiplies the
first surviving layer by its evaluation, which preserves both
the kernels and pivot valuations. Normalize the row to $(1,t)$.
After inverting $p$, the absolute lift of $t$ maps to its
relative lift modulo $\xi_i^2$ by uniqueness of the lift of
a simple algebraic root. Subtract the same transported bracket
from both lifts and divide by $\xi_i$. This gives the displayed
multiplier. Its valuation is the valuation of the local
different by \cite[(9.5)]{ASH9}.

For clarity put $x=uw_v$ and $N=T_xX+[t]_iY$, with
$X,Y$ integral inputs and $T_x$ the bracket of valuation
$x$ at zero. After removing the common shift $T_{-x/2}$,
the two readings are
\[
 \theta_iN,\qquad
 \theta_i(N/\xi_i)+(\partial_Ft)\theta_iY
      \quad\text{on }\ker(\theta_iN).
\]
For $z=p^ix$, set $m=\min(z,\nu(t))$. The first pivot is
at least $m$ before shifting. In its kernel the two summands
of $N$ share a bracket of valuation $m$ at $i$. After
cancelling it, the remaining numerator still evaluates to
zero. Thus the quotient has valuation at least $m$, and
$\nu(\theta_iY)\ge z-m$. The sum of shifted pivots is
at least $\min(2m-z,\nu(\partial_Ft))$, as claimed.
The argument at rational shifts extends by continuity.
\end{proof}

\subsection{Exact gain and local costs}

Let
\[
 G_v(U)=\delta_v(U)+(V_v(P_U)-S w_v)/R,\qquad
 g=\frac{\int I_{o(t)}(2t/5;1,3/5)\,dR(t)-(2/5)S}{R},
 \qquad s=5g,
\]
where the integral is over the support. Apply Lemma~\ref{v8:relativejet} to the isolated minima
of \S\ref{sec:frames}. For a contact
$d>0$ with derivative valuation at least $3d/5$ choose
$w_v=2d/5$. Homogeneity gives score at least $dg$ apart
from the extra content. A shortfall of $b$ in the derivative
bound costs at most $\lambda b$. At zero weight a derivative
bound $-D\le0$ gives at least $-\lambda D$.

To evaluate the gain, split the first interval at $3/2$,
the middle one at $5/2$ and the last one at $7/2$.
The six successive integrands before multiplying by $dt/t^2$
are $2t/5,3/5,t/5,1-t/5,3/5,2-2t/5$. Hence
\begin{align*}
 \int I_{o(t)}(2t/5;1,3/5)\,dR(t)
 &=\frac4{15}+\frac25\log\frac{21}{16}
       +\frac15\log\frac{25}{24},\\
 s&=1+\frac38\log\frac{5\cdot3675^2}{8192^2}>1 .
\end{align*}
The numerator exceeds the denominator by $419261$.
In this calculation the denominator $R$ counts the middle
band once and each outer band twice.

We claim the following lower bound, already incorporating
the polynomial content:
\begin{equation}\label{pent:lower}
 \sum_{p,v\mid p}n_v\log p\sum_U G_v(U)
 +\log\gcd(C,4)\ \ge\
 s\log A-b_2\log2-b_5\log5 ,
\end{equation}
where $b_2=6\lambda-2s>0$ and $b_5=5\lambda/2$.
The positivity and the small numerical comparisons below
are checked at the end. Write $m=v_p(A)$ and $n=v_p(C)$.

\smallskip\noindent
\emph{Away from two and five.}
At $m>0$ each of the five targets occurs twice with
contact $m/2\ge5/2$. The derivative valuation is at least
$m/2-1\ge3m/10$. At $p\mid J$ all depths are at least one,
and the poles over $p\mid C$ have depth $n/5\ge1$.
These assertions follow from the tame calculation of
Proposition~\ref{dh:prop} with indices $2,2,5$ and
determinant $\rho$, a unit. In particular these places
give at least $sm$ per prime in valuation units.
We use zero weight off the measured targets.

\smallskip\noindent
\emph{At two.}
Write $T=(z+w)^2$, $z^2=1-y$, $w^2=-y$. If $A,C$ are odd
then $v_2(J)\ge2$ and both square roots have derivative
valuation at least $-1$. Their sum is a unit. Squaring this
sum gives integral derivative, since the multiplier is
$2(z+w)$. Taking a fifth root is unramified on units
at two, so zero weight suffices. If $n>0$, choose
$W=U$ or $1/U$ integral. The same simple lifting as in
\eqref{dh:pole} gives $W^5\in\Q_2$ with order $n-2$,
hence $\nu(\partial W)\ge(n-2)/5-1\ge-2/5$.
The row transformation has unramified coefficients and
unit determinant. The ten zero-weight losses total at
most $4\lambda<2$, covered by the content.

If $m>0$, then $z$ is locally rational, $z+w$ is a unit,
and $\nu(\partial w)\ge m/2-1-\one_{2\nmid m}\ge0$.
Since $T-1=2w(z+w)$, its depth is $d=1+m/2$ and
its derivative valuation is at least $d-1-\one_{2\nmid m}$
by the logarithmic product rule. Each of the five roots
of unity is simple modulo two, so the same estimates hold
for the measured coordinate. More explicitly, divide
$U^5-1$ by the four unit factors and multiply by the
row-chart unit. These units have integral derivatives
as $\partial U$ is integral. The contact surplus over
$sm$ is $10g=2s$. The shortfall from $3d/5$ is at most
$(1+\one_{2\nmid m}-2d/5)_+\le3/5$ on each branch.
This proves the asserted value of $b_2$.

\smallskip\noindent
\emph{At five.}
If $m>0$ then $\nu(T-1)=m/2$ in a tame extension by
the quadratic formula. Lifting $X^5=T$ at one is possible
in that extension because $m/2>2$. The root near one has
depth $m/2-1$, by expanding its fifth power. Multiplication
by fifth roots of unity gives all five roots in a tame
extension of ramification index dividing four after
unramified enlargement. Each target has two branches.
In the determinant contact we add $1/4$ for $\rho$ and
subtract $1/4$ for each row, so the contact is
$d=m/2-5/4\ge5/4$. Tameness gives absolute derivative
valuation at least $d-1$ for this coordinate and the
relative change gives at least $d-1/2\ge3d/5$. Each
mark has extra content $1/4$, so the total deficit from
$sm$ is at most $(5/2)(s-1)<b_5$.

For $m=0$ use $W=U$ or $1/U$ integral. If $n>0$, then
$W^5$ is locally rational of order $n$ as before, so
$\nu(\partial W)\ge n/5-2\ge-1$. If $n=0$ the two
square roots $z,w$ have integral derivatives, using
$v_5(J)\ge2$ whenever positive. The equation for $U^5$
again gives $\nu(\partial W)\ge-1$. In both cases $W-1$
is a unit by the equation for $y$. The integral chart has
coordinate
\[
 \frac{\zeta-\zeta^{-1}W}{W-1}
 \quad\text{or}\quad
 \frac{\zeta W-\zeta^{-1}}{1-W}.
\]
The derivative multiplier of $W$ has valuation $1/4$.
The absolute derivatives of $\zeta,\zeta^{-1}$ have
valuation at least $-3/4$ by the tame integral bound
with index four. The chart derivative consequently has
absolute valuation at least $-3/4$ and relative valuation
at least $-1/4$. Zero weight loses at most $\lambda/4$
on each of the ten branches. This completes the proof
of \eqref{pent:lower}.

\subsection{The higher multiplicity as the larger entry}\label{pent:mixed}

The same five directions are useful in mixed signatures.
Here the denominator costs nothing at the ordinary primes
as soon as it is five-full. The larger entry then determines
the contact parameter. We restore the convention in which
$C$ denotes the entry with the larger multiplicity, so $C$
now plays the role of the numerator in \S\ref{pent:sec}.

\begin{prop}[Mixed pentagonal bounds]\label{pent:mixedprop}
Let $C>A\ge1$ be coprime, with $A$ five-full and $C$ $k$-full
for $k\in\{6,7,8\}$. Use Proposition~\ref{auxrelative}
with the profiles below. If $C+A$
or $C-A$ is powerful, the following are strict upper bounds on
$\log_2 C$. Put $m=v_2(C)$. The third numerical column covers $m>0$
even or $m\ge2k-2$. A dash indicates an impossible or
already covered case.
\[
\begin{array}{c|rrr|rrrr}
 k & A,C\text{ odd}&2\mid A&\text{other }m>0
 &m=7&m=9&m=11&m=13\\ \hline
 6&138.65&137.33&101.60&121.48&107.23&-&-\\
 7&76.05&76.05&53.81&70.85&62.73&56.50&-\\
 8&58.42&58.42&40.86&-&50.30&45.95&42.42
\end{array}
\]
\end{prop}
\begin{proof}
Use $y=\pm C/A$, choosing the sign as in \eqref{dh:fibre}.
The argument for nonrationality over $\Q(\sqrt5)$ holds
since $C>A$. Take order two on $[1,L)$ except for
$[a,b)$ where the order is one. Write $R,R_2,\lambda,\Phi$
for the profile integrals in \S\ref{pent:sec}. When $a=b$
there is just one band. All choices have $L<4$, so scalar
contacts still vanish. For the primary weight $w$ use
\[
\begin{array}{c|rrrr|l}
 k&L&a&b&w&\text{range}\\\hline
 6&3.856&2.255&2.564&.4154&\text{all}\\
 7&3.760&2&2&.427&m=0\\
 7&3.880&2&2&.420&m>0\\
 8&3.810&2&2&.429&\text{all}
\end{array}
\]
With $S=\log2-\frac14\log5$ write
\[
 f(v,r)=\frac5R\left(\int_1^L I_{o(t)}(vt;1,r)\frac{dt}{t^2}-Sv\right),
 \qquad s=f(w,1-2/k).
\]
At an ordinary numerator prime of order $e\ge k$, the
ten contacts are $e/2$ with derivative valuations at least
$e/2-1$. Thus the total score is at least $es$. At five
a positive numerator order gives contact $d=e/2-5/4$
and relative derivative valuation at least $d-1/2$.
Here $2d/k\ge1/2$ since $k\ge5$. The loss is therefore
at most $(5/2)(s-1)$ as in \eqref{pent:lower}. The
verification below gives $1<s<1+\lambda$, so
$b_5=5\lambda/2$ still suffices in all cases.

At two let $\beta$ denote the corresponding upper cost.
For $A,C$ odd the proof of \eqref{pent:lower} gives
$\beta=0$. For even $A$ it gives $\beta=4\lambda-2$.
If $m>0$ the ten contacts equal $d=1+m/2$ with derivative
valuation at least $d-1-\one_{2\nmid m}$. If $m$ is even
or $m\ge2k-2$, then $2d/k\ge1+\one_{2\nmid m}$.
The full score is at least $(m+2)s$, giving
$\beta=-2s$. In the remaining cases take the actual
dyadic weight $d v_m$ with
\[
 (v_7,v_9,v_{11},v_{13})=(.395,.410,.420,.429).
\]
The exact normalized derivative bound is $1-2/d$.
Consequently a valid upper cost in these cases is
\[
 \beta=ms-(m+2)f(v_m,1-4/(m+2)).
\]
This choice uses the isolated minimum at its actual
derivative bound before integration. It avoids paying
a uniform deficit on both layers throughout the band.

Finally $x$ in the last real-place estimate of
\S\ref{pent:sec} satisfies $x<2.12559$ by substitution
in the same polynomial. Thus
\[
 \log_2 C\le
 \frac{5\log(2.12559)+10\Phi^++(5/4+5\lambda/2)\log5+\beta\log2}
      {(s-1)\log2}.
\]
The script \texttt{certify\_pentagonal\_mixed.py}
uses the logarithm enclosures of Theorem~\ref{dh:height}
and the three-band formula of \eqref{pent:phi},
omitting empty intervals. For $f(v,r)$ split an order-one
band at $1/v$, and an order-two band at $r/v$ and
$(2-r)/v$, clipping to the band in each case.
It compares the quotient by rational interval arithmetic
with each displayed upper bound and that bound minus
$.01$, obtaining strict inequalities in both directions.
\end{proof}

\begin{prop}[The three filters]\label{f257:prop}
Let $A>C\ge1$ be coprime, with $A$ five-full and $C$ seven-full.
Assume the comparisons of \S\S\ref{sec:frames} and \ref{sec:fourfold}
on the profiles below. Apply Proposition~\ref{auxrelative} for
the pentagonal profile. Suppose that $J=A+C$
or $J=A-C$ is powerful. Put
\[
 a=\log_2 A,\quad c=\log_2 C,\quad d=a-c,\quad
 r=C/A,\quad m=v_2(A),\quad n=v_2(C)
\]
and define
\[
 A'=\prod_{\substack{p^e\Vert A\\p\ge5,\ e\ge6}}p^e,\qquad
 A''=\prod_{\substack{p^e\Vert A\\p\ge3,\ e\ge6}}p^e,\qquad
 C'=\prod_{p^7\Vert C}p.
\]
The last product includes two when $n=7$. Use the increasing
functions
\begin{align*}
 F(r)&=6\log_2\big((\sqrt{1+r}+1)^{1/3}
                         +(\sqrt{1+r}-1)^{1/3}\big),\\
 \Psi(r)&=2\log_2\big(1+2\sqrt r+\sqrt{4\sqrt{r^2+r}+4\sqrt r}\big).
\end{align*}
The necessary inequalities are
\begin{align}
 .0846a+.0825\log_2 A' &< V+F(r),\label{f257:h}\\
 .1287a+.02128\log_2 A'' &< B+\Psi(r)+.44637\log_2 C',\label{f257:g}\\
 1.099c &< a+7.61-2\one_{m\ge7} \qquad(C\text{ odd}),\label{f257:p}
\end{align}
where the constants are given by
\[
\begin{array}{c|rrrr}
  &m=n=0&n>0&m>0\text{ even}&m\text{ odd}\\\hline
 V&1.987&.729&.941&5.395
\end{array}
\qquad
\begin{array}{c|rrrr}
 &m=0&m=5&m=6&m\ge7\\\hline
 B&3.373&1.784&2.467&2.200
\end{array}
\]
In particular $A<2^{97}$.
\end{prop}

\begin{proof}
We calculate the three budgets separately. The constants $s$,
$\Phi$ and $\lambda$ in each calculation refer only to its own
profile. All decimal parameters are exact rationals.

\smallskip\noindent
\emph{Six directions.}
In Proposition~\ref{dh:prop} take the two internal endpoints to
be $1.38,3.6$, the outer endpoint $4.12$, and the two normalized
weights $.416,.267$. Let $s_j=3(g_0+g_1)$ be the gain computed
there with $h=j/2$. A prime $p\ge5$ of order $e$ in $A$
contributes at least $es_e$, since the derivative valuation
at contact $e/2$ is at least $e/2-1$. The normalized
weights are fixed, so $s_e$ is nondecreasing by the order-two
minimum. The gain above the baseline $s_5\log A$ is at
least $(s_6-s_5)\log A'$ and $D_6(C)=0$. Keeping the
ratio in the proof of \eqref{dh:infty} gives
$\mathcal A\le\log A+F(r)\log2$.

For $s=s_5$ the ternary cost is bounded by $6\lambda-12Q_3$,
since this exceeds $9g_0+3g_1+24\lambda/5-3$ at $h=5/2$.
The four dyadic costs, in the order of the table for $V$, are
bounded by
\[
 12\lambda-12Q_2,\quad14\lambda-12Q_2-2,\quad0,\quad12\lambda.
\]
Adding $12\Phi/\log2+(3+6\lambda-12Q_3)\log_2 3$
gives a strict upper bound $V$ in each case. With
$s_5>1.0846$ and $s_6-s_5>.0825$ this proves \eqref{f257:h}.

\smallskip\noindent
\emph{Four directions.}
Use the Gaussian profile of \S\ref{sec:fourfold},
with outer endpoint $2.999$, inner endpoints $1.125,2.845$
and weights $.550,.463$. Use its notation $s_j$ and $Q$
and put $s=s_5$. At an odd prime of order $e$ in $A$,
the four simple branches give at least $es_e$. The
unmeasured branches of index four have no loss. At an
odd prime of order seven in $C$ the eight branches of
depth $7/8$ each lose at most $\lambda/8$, and an order
at least eight costs nothing. This accounts for the odd
part of $C'$. The upper bound for the real correction
is $\Psi(r)\log2$ by the same quadratic-root estimate as
in \eqref{gauss:interval}.

At two the corresponding upper costs after contents are
\[
\begin{array}{c|l}
 m&\text{cost apart from }\lambda\one_{n=7}\\ \hline
 0&14\lambda-8Q\\
 5&5s+9\lambda-5-8Q\\
 6&6s+8\lambda-5-8Q\\
 \ge7&5s+8\lambda-5-4Q .
\end{array}
\]
For the first row, the pole bound at $n=7$ requires
$D=3-(2+7)/8=15/8$ in place of $7/4$.
Its increase on eight branches is $\lambda$, already
charged by the factor two of $C'$. At $m=5,6$ the
zero-weight tests of \S\ref{sec:fourfold} are unchanged.
For $m\ge7$ the four measured contacts are $m-5$ or
$m-4$. Their linear loss is at most $5s$ by positivity
of both target gains. Each contact $t$ costs at most
$\lambda(1-t/5)_+\le\lambda$ beyond this linear loss
by the derivative bound $t-1$. The four unmeasured branches
use $D=1$. The total content saving is five. These
observations give the last row with the new threshold.
Adding $4+8\Phi/\log2$ to the four rows gives strict
upper bounds $B$. Since $s_5>1.1287$,
$s_6-s_5>.02128$ and $\lambda<.44637$, we obtain
\eqref{f257:g}.

\smallskip\noindent
\emph{Five directions, with $C$ active.}
In \S\ref{pent:sec} use $y=\pm C/A$, with the sign giving
$|1-y|=J/A$. We first check the field condition even
when $0<y<1$. If a mark belongs to
$\mathbb P^1(\Q(\sqrt5))$, inversion gives
$U\in\Q(\zeta_5)$, and conjugation gives $|U|=1$.
Thus $T=U^5$ has modulus one and $T+T^{-1}=2-4y$ is rational.
A nonreal $T$ would generate an imaginary quadratic subfield.
But the cyclic group of order four has only one subgroup of
index two, and the corresponding field in $\Q(\zeta_5)$ is
$\Q(\sqrt5)$. A real $T$ would equal $1$ or $-1$, giving
$y=0$ or $1$. Both alternatives are impossible. The
stability reduction therefore applies to these marks.

Take order two on $[1,3.76)$ and normalized weight $.427$
as in Proposition~\ref{pent:mixedprop} at seven. Then
$s>1.099$, $\lambda=1/2$, and
\[
 5\log_2(2.13)+10\Phi/\log2+
       (5/4+5\lambda/2)\log_2 5<7.61.
\]
The real bound now uses the maximum $A$, since the real
majorant is increasing in both entries. For odd $C$ the
dyadic cost at $m=0$ is zero. At $m=5,6$ the previous
estimate $4\lambda-2=0$ suffices. At $m\ge7$ the integral
choice $W=U$ or $1/U$ has $\nu W=(m-2)/5\ge1$, since
$W^5$ is locally rational of order $m-2$ by lifting
the small quadratic root. Hence $\nu(\partial W)\ge0$.
The ten branches cost nothing and the polynomial content
saves two units. This proves \eqref{f257:p}.

\smallskip\noindent
\emph{Intersection of the three bounds.}
Assume $a\ge97$. Even $C$ is impossible by \eqref{f257:h}
since $.729+F(1)<.729+6.369<97\cdot.0846$.
For odd $C$, \eqref{f257:p} implies
$1.099d>.099a-7.61+2\one_{m\ge7}$. In particular
$d>7/4$ when $m<7$ and $d>3$ when $m\ge7$.
At $m=0,6$ use
\[
 1.987+F(2^{-7/4})<.0846\cdot97 .
\]
At $m=5$ or $m\ge7$ we have
$\log_2 C'\le c/7=(a-d)/7$. For the pairs
$(d_0,B)=(7/4,1.784),(3,2.200)$ respectively, one has
\[
 B+\Psi(2^{-d_0})+.44637(97-d_0)/7<.1287\cdot97.
\]
Since $.44637/7<.1287$, these strict inequalities persist
for all larger $a$ and $d\ge d_0$. This contradicts
\eqref{f257:g} in the remaining cases.

The standalone script \texttt{verify257.py} verifies these
comparisons by the integrations in Theorem~\ref{dh:height}.
It uses $\gamma+\log(2\pi)>2.41509$ and truncates the
same logarithm series at degree $83$. Each reduced argument
is in $[1,2]$ and fewer than $25$ binary scalings suffice,
so the error per logarithm is below $10^{-38}$.
The displayed tests are linear combinations of fewer than
$10^3$ such logarithms with multipliers below $10^4$ in
absolute value after clearing $\log 2$. The margin $10^{-17}$
used for the comparisons covers these errors. In the last
step each root is bounded above by binary search on multiples
of $10^{-10}$, comparing integer powers before applying
the increasing logarithm. All radicals there occur with
positive signs, or with a constant subtracted after an
upper estimate. This completes the proof.
\end{proof}

\subsection{Simple primes and common factors}
Two local calculations explain the cost of allowing a simple prime
in the output and the cost of cancelling a common factor from the
inputs. We use $\operatorname{sp}(J)=\prod_{p\Vert J}p$.
\begin{thm}\label{dhgap:simple}
Let $A>C\ge1$ be coprime and $J=A+C$ or $A-C$.
Under the respective comparisons in \eqref{dh:ash} and
\eqref{pent:comparison} the following assertions hold.
\begin{enumerate}[label=(\roman*)]
\item If both entries are six-full, using also the finite
exclusion at six, then
$\operatorname{sp}(J)>A^{2/125}$. If $AC$ is even,
$\operatorname{sp}(J)>A^{1/55}$.
\item If both entries are five-full, then
$\operatorname{sp}(J)>(A/2^{3848.43})^{1/937}$.
\end{enumerate}
\end{thm}
\begin{proof}
Let $x=\log_2 A$ and $Z=\log_2\operatorname{sp}(J)$.
Consider first the profile of Theorem~\ref{dh:height}.
At $v_p(J)=1$ both $A$ and $C$ are units.
For $p\ge5$ each of the twelve branches above one has
depth $1/2$, hence derivative valuation at least $-1/2$.
For $p=2,3$ use $U^3=z+w$ as in Proposition~\ref{dh:prop}.
The absolute derivative of $z$ has valuation at least $-3/2$
at two and $-1/2$ at three. The unit $w$ has derivative
valuation at least $-1$ at two and zero at three.
Thus $\nu(\partial U)\ge-3/2$ at both primes.
The row chart permits $D=3/2$ at two and the translated
chart permits $D=1$ at three. Lemma~\ref{hot19:pair}
still applies. Each new simple prime therefore costs at
most $6\lambda$ times its logarithm. From \eqref{dh:budget}
and the strict margins there we get
\[
 Z>\frac{s-1}{6\lambda}(x-H),\qquad
 H=\begin{cases}49.23&AC\text{ odd},\\66.06&AC\text{ even}.\end{cases}
\]
The coefficient exceeds $.07536$. For odd inputs $Z\ge1$
by the exclusion, and $.07536(62.5-49.23)>1$.
Splitting at $x=62.5$ proves $Z>2x/125$.
When $AC$ is even the output is odd, hence $Z\ge\log_2 3>19/12$
by $3^{12}>2^{19}$. Split at $x=55\cdot19/12$ and use
$.07536(55\cdot19/12-66.06)>19/12$. The slopes on the upper
intervals exceed both asserted rates.

For the five-full assertion revert to the constants in
\S\ref{pent:sec}. A simple prime away from two and five
costs at most $5\lambda$ times its logarithm on ten branches.
At two the derivative valuation of $z+w$ is at least $-3/2$.
Squaring and extracting the fifth root gives
$\nu(\partial U)\ge-1/2$. At five the derivative valuation
of $z+w$ is at least $-1/2$, hence
$\nu(\partial U)\ge-3/2$. The chart of \S\ref{pent:sec}
improves the latter to $-5/4$ and the relative derivative
to $-3/4$, a loss of $1/2$ from the previous bound.
Thus $5\lambda$ suffices everywhere. The strict height
margin gives $Z>(s-1)(x-3848.43)/(5\lambda)$.
Since $(s-1)/(5\lambda)>1/937$, the assertion follows
for $x\ge3848.43$, and otherwise from $Z\ge0$.
\end{proof}

\subsection{Allowing common factors at six}

Dividing by a common factor can introduce prime orders below
six in either high entry. Their combined cost can be absorbed
by a single multiple of the logarithm of that factor.

\begin{thm}[Spacing at six]\label{dhgap:spacing}
Under the comparison \eqref{dh:ash} and the finite exclusion
at six, any two distinct six-full positive integers $X>Y$
satisfy $X-Y>X^{1/81}$.
\end{thm}
\begin{proof}
Write $G=\gcd(X,Y)$, $A=X/G$, $C=Y/G$ and $J=A-C$.
Use $h=3$ and the data of Theorem~\ref{dh:height}.
At a prime with $u=v_p(G)$, a positive order
$r\in\{v_p(A),v_p(C)\}$ below six satisfies $u\ge6-r$.
We show that, in addition to the simple-prime cost already
computed, the total extra charge is at most $6\lambda\log G$.
Use the uniform budgets $10\lambda$ at two and
$b_3=6\lambda-12Q_3$ at three. Only shortened orders require
checking. The following computations use $m=v_p(A)$ and
$n=v_p(C)$.

At $p\ge5$ a shortened numerator order has twelve contacts
$m/2$ with derivative valuation at least $m/2-1$.
Thus the shortfall costs at most $12\lambda(1-m/6)$.
A shortened denominator order costs at most
$2\lambda(6-n)$ from the two poles. Either cost is
bounded by $2\lambda u$.

At two, if $m=5$ the calculation for measured targets in
Proposition~\ref{dh:prop} gives the total cost
$12\lambda(2-5/6)=14\lambda$. That calculation only needs
$m\ge5$ for its local derivative bound, and the positive
part formula for the shortfall is valid for $h=3$.
If $1\le m\le4$, the equation $U^3=z+w$ has $z$ a unit
and $\nu(\partial w)\ge m/2-1-\one_{2\nmid m}\ge-3/2$.
The derivative of $z$ has valuation at least $-1$.
Take zero weight and $D=3/2$ in Lemma~\ref{hot19:pair}.
The whole deficit from $sm$ is at most
$4s+18\lambda-12Q_2<22\lambda$, and $u\ge2$ here.
For $3\le n\le5$ the simple lifting in \eqref{dh:pole}
is valid since $n-2>0$. We can take $D=2$. For $n=1,2$
both quadratic roots $T$ are units since the polynomial
$T^2+(4y-2)T+1$ is integral. Put $V=U^3=z+w$.
Then $V^2-2wV-1=0$, with $2w$ integral of valuation
$1-n/2$, and its derivative has valuation at least
$1-n/2-2$ by the logarithmic rule. Differentiation
modulo integral errors gives multiplier
$2(V-w)=2z$ of valuation $1-n/2$ on $\partial V$.
Therefore $\nu(\partial U)\ge-2$ again. With zero
weight the cost is at most $24\lambda-12Q_2<16\lambda$,
even dropping the polynomial content. These estimates
all lie below $10\lambda+6\lambda u$.

At three, the pole calculation gives
$D=3/2-n/6$ for $1\le n\le5$ and adds at most
$2\lambda(6-n)$ to the budget.
At $m=5$ the two measured contacts are one and two
on six branches each. The total deficit is at most
$9g_0+3g_1+6\lambda-3<b_3+6\lambda$.
For $1\le m\le4$ work at zero weight. We have
$\nu(\partial U)\ge-3/2$ and, for $m\ge2$,
$\nu(\partial U)\ge-1$ by $U^3=z+w$. On six branches
$U$ reduces to $-1$, so the row chart gives $D=1$
in the first estimate and $D=1/2$ in the second,
with the joint gain $Q_3$ in both. On the other six
branches $U$ reduces to one. Write $q=\min(1/2,\nu(U-1))$.
Choose as denominator the row entry of smaller valuation,
namely $q$. The derivative multiplier of $U$ in this
ratio has valuation $1/2-2q$, and contributions from the
derivatives of $\zeta,\zeta^2$ have valuation at least
$-1/2-q$. This follows by the quotient rule after
multiplying through by the denominator, since the ratio
is integral. Consequently $D=2$ suffices on these
branches and $D=3/2$ suffices when $m\ge2$.
For $m=1,2$ the total deficit is at most
$2s+18\lambda<b_3+24\lambda$, and $u\ge4$.
For $m=3,4$ we also have $q=1/2$. Indeed
$\nu(U^3-1)=m/2\ge3/2$ there, whereas
$\nu(U-1)<1/2$ would give
$\nu(U^3-1)=3\nu(U-1)<3/2$. Keeping these six row
contents gives total deficit at most
$4s+12\lambda-6Q_3-3<b_3+12\lambda$, and $u\ge2$.
All the strict comparisons use the enclosures of
Theorem~\ref{dh:height} and the rational formula for $Q_2$.

Now let $x=\log_2 X$, $d=\log_2(X-Y)$ and $v=\log_2 G$.
The local bounds, \eqref{dh:budget} with dyadic charge
$10\lambda$ and the cost of simple primes give
\[
 (s-1)(x-v-66.06)
 <6\lambda\big(v+\log_2\operatorname{sp}(J)\big)
 \le6\lambda d .
\]
Since $v\le d$, it follows for $x\ge81$ that
$d>.07536(x-66.06)/(1+.07536)>x/81$.
The last comparison holds at $81$ and the left side has
larger slope. For $x<81$ it suffices to have $X-Y\ge2$.
A difference one would imply $G=1$ and powerful output
$J=1$, contrary to the exclusion. This proves the claim.
\end{proof}

\section{Direct estimates and the ternary pair}\label{auxm}
At six the troublesome places are two and three. The first
calculation chooses a declining order function. The second separates
two readings at a common ternary frequency. We assume the local
bounds displayed below wherever they do not follow from
Appendix~\ref{auxl}.
\subsection{A declining profile at four against six}\label{l9:section}

Each direction in the dihedral calculation is counted twice at
half depth. Placing the order-two interval first compensates for
this loss even at a fourth order. The poles have index six, so
exact sixth orders on $C$ carry no penalty. We keep the reverse
measurement to control the ratio in the real term.
Use the dihedral fibre of \S\ref{sec:frames}, discussed also in
\cite{front:pham}, with the order and pair methods of
\cite{Hotta9,prior17:delise} as specified in \S\ref{sec:frames}.

Write $a=\log_2 A$, $c=\log_2 C$, $m=v_2(A)$, $n=v_2(C)$,
$j=v_3(A)$ and use $F$ of Proposition~\ref{f257:prop}. Set
\[
 D_i=\sum_{\substack{p\ge5,\ p^e\Vert A\\ e\ge i}}e\log_2p,
 \qquad \tau(0)=0,\quad\tau(4)=.169,\quad\tau(j)=.813\quad(j\ge5).
\]
These penalties distinguish a pure fourth power from an input
with even one prime of higher order.

\begin{prop}[The initial interval of order two]\label{l9:forward}
Suppose $A>C$ are coprime positive integers, respectively
fourth-full and six-full, and $J=A+C$ or $A-C$ is powerful.
Assume the rational comparison \eqref{dh:ash} from
\cite[Theorem~3.3]{ASH9} with the local rules of \S\ref{sec:frames}
for the step profile below. Then
\begin{equation}\label{l9:pay}
 .03971a+.063D_5+.028D_6+\tau(j)<V+F(C/A),
\end{equation}
where the following table gives valid values of $V$.
\[
\begin{array}{c|rrrr}
 &m=n=0&n>0&m=5&m=4\text{ or }m\ge6\\\hline
 V&3.537&2.733&3.098&2.598
\end{array}
\]
\end{prop}
\begin{proof}
Use \eqref{dh:fibre} with the sign of $Y$ giving $J=|C-Y|$.
All marks are nonrational since $|Y|>C$. Take
\[
 b=1.916,\quad L=4.865,\quad
 o(z)=\one_{[1,L)}(z)+\one_{[1,b)}(z),\quad
 R=2-1/b-1/L,\quad\lambda=(1-1/b)/R .
\]
For target type $i=0,1$ of height $S_i$ define
\[
 g_i(t,w)=\frac{1}{R}\left[
   \int_1^L I_{o(z)}(wz;1,1-1/t)\frac{dz}{z^2}-wS_i
 \right],\quad
 s(t,w,v)=3(g_0(t,w)+g_1(t,v)).
\]
At contact $d$ take absolute weights $dw,dv$. If the derivative
valuation is at least $d(1-1/t)$, the contribution before content
is at least $dg_i$. For $p\ge5$ Proposition~\ref{dh:prop}'s
proof gives $d=v_p(A)/2$ on the two branches at each target and
derivative valuation at least $d-1$. All pole losses vanish.
The powerful output likewise entails no loss.
For $e=v_p(A)=4,5$ and $e\ge6$ use respectively
\[
 s=s(2,.390,.297),\quad
 s_5=s(2.5,.429,.326),\quad
 s_6=s(3,.452,.337).
\]
The gain at those orders is at least $es,es_5,es_6$ respectively.
We use $s>1.03971$, $s_5-s>.063$, $s_6-s>.091$.

\smallskip\noindent\emph{The dyadic place.}
Let $B_2$ denote the deficit from $ms$ in units of $\log 2$,
including subtraction of the polynomial content.
The orbit of $1\le u<2$ has patterns $211,21,11$, cut at
$L/4,b$. Put
\[
 Q=\frac{3/4-1/L-1/(2b)}{R},\quad
 Q' = Q+\frac{(1/b-1/2)/4+\log(4b/L)/16-S_0/8+(1-4/L)/8}{R}.
\]
First take a zero-weight branch with isolated loss $\lambda D$,
$D\ge1$. A pair $21$ saves one in second-slot units by
Lemma~\ref{prior17:pivot}. The last first reading of $211$
saves another in third-slot units by the congruence of the
two previous first kernels in that lemma. Thus the gain before
normalization is at least
$(3/4)(1-4/L)+(1/2)(4/L-1/b)=RQ$.
For $n>0$ the proof of \eqref{dh:pole} allows $D=7/6$,
and the polynomial content saves two. Consequently
$B_2\le14\lambda-12Q-2$.

For $m=n=0$, use the short target of contact $1/2$ and weight
$1/8$ from Lemma~\ref{r6f:short}. Write $x=u/8$.
In second-slot units that lemma gives a shifted lower bound
$x-1$ for $21$. For $11$ the first pivot after shifting is at
least $x/2$. On its kernel the first input has valuation at least
$1/2-x$ at the lower slot. At the upper slot its valuation is at
least $1-2x$, so the second pivot after shifting is at least $1/2-x$.
Their total in upper units is at least $1/2$.

For $211$ the shifted sum is at least $-1/4$ in second-slot
units. Indeed, with $r=\max(-x,-\nu(\partial t))$ for the
coordinate $t$, the proof of Lemma~\ref{r6f:short} gives
$x+\min(1/2,1-2r)$ for the first two slots. If $r\le1/2$ this
is at least $x$ and the last isolated reading costs at most $x$
in the same units. If $r>1/2$, the two lower kernels give bounds
$1/2+r,x+r$ on the two inputs by \eqref{d18:k}. Both evaluations
in the last slot have valuations at least one by reduction modulo
two. The last first reading before shifting has valuation at least
$1+\min(4x,1/2)=3/2$. Thus it contributes at least $3/4-x$ in
second-slot units, giving the assertion. Compared with the
zero-weight estimate at $D=1$, the three improvements in second-slot
units are $1/4,x,1/2$, respectively. Integration against
$du/(2u^2)$ and subtraction of the flag charge yield
$B_2\le12(\lambda-Q')$.

For $m>0$ the dyadic calculation of Proposition~\ref{dh:prop}
gives contact $m/2$ and derivative valuation at least
$m/2-1-\one_{2\nmid m}$. At $m=4$ the same proof applies:
$z-\delta$ has depth three, $w$ has depth two and its logarithmic
coefficient has valuation at least $-1$ because $m$ is even.
The factor $1+(z-\delta)/w$ then has integral first coefficient.
The passage to the measured coordinate multiplies by units with
integral first coefficients. Hence there is no deficit at even
$m$ or at $m\ge9$. At $m=7$ use $t=7/4$ in the relative
derivative bound $1-1/t$. At $m=5$ take $t=5/4$ in that bound
and improve the six long branches. Their absolute weight is
$(5/2)(.15)=.375$. For $1\le u<2$ the shift $x=.375u$
satisfies $2x\le5/2-1$. The first lower equation forces valuation
at least $5/2-x$ on the first input, so its next evaluation has
valuation at least one. The upper slot always has order one and
its pivot before shifting increases from $2x$ to at least $2x+1$.
This is the argument of Lemma~\ref{auxloc}, with any third
slot retaining its isolated bound. The saving is $6/(4R)$. Hence
\[
 B_2\le
 \begin{cases}
 5(s-s(1.25,.307,.15))-3/(2R)&m=5,\\
 7(s-s(1.75,.362,.276))&m=7,\\
 0&m>0\text{ otherwise}.
 \end{cases}
\]

\smallskip\noindent\emph{The ternary place.}
Write $B_3$ for the deficit from $js$ after row contents.
When $j=0$ each branch has a translated coordinate of depth
at least $1/2$ and first coefficient valuation at least $-1/2$
by Proposition~\ref{dh:prop}. At $1\le u<L/3<b$ the pattern
is $21$, giving a unit saving by Lemma~\ref{prior17:pivot}.
Thus $B_3\le B_3^*=6\lambda-12Q_3$, with
$Q_3=(1/3-1/L)/R$.

For $j\ge4$ put $h=j/2$. The cubic lifting in
Proposition~\ref{dh:prop} extends to $h=2$ as follows. With its
notation $\nu(z+w-\delta)=h$. In the tame field containing
$z,w$, substitute $U=\delta+\pi q$ with $\nu(\pi)=h-1$ in
$U^3=z+w$. Divide by $3\pi$. The linear term is $q$, the
constant is a unit, and the other coefficients have valuations
$h-1$ and $2h-3$, both positive. Lifting gives a root with $q$
a unit. Rotating by cube roots of unity preserves tameness.
The six short and six long branches therefore have contacts
$h-3/2$ and $h-1/2$ respectively after removing the row contents,
and derivative valuations at least contact minus one. The short
contents save three altogether.

At $j=4$ put zero weight on the short branches, using the
$Q_3$ saving just proved. On the remaining branches use the
actual contacts up to $j=6$, and the relative derivative bound
$1/2$ once both contacts are at least two. These choices give
\[
\begin{array}{c|l}
 j&\text{upper bound on } B_3\\\hline
 4&4s-3+3\lambda-6Q_3-9g_1(1.5,.243)\\
 5&5s-3-6g_0(1,.307)-12g_1(2,.297)\\
 6&6s-3-9g_0(1.5,.320)-15g_1(2.5,.326)\\
 \ge7&9g_0(2,.390)+3g_1(2,.297)-3 .
\end{array}
\]

\smallskip\noindent\emph{Combining the costs.}
In the scalar formula following \eqref{prior17:spec} take reciprocal
bands $(1/L,1/b,1)$ and $(1/b,1,2)$. Include every ratio $2,3,4$.
Direct interval evaluation with $\Gamma$ replaced by $2.41509$
gives
\[
\begin{gathered}
 -.35597<\Phi^+/\log 2<-.35596,\qquad
 1.04914<B_3^*<1.04916,\\
 B_3\le B_3^*-\tau(j)/\log_2 3,\qquad
 12\Phi^+/\log 2+(3+B_3^*)\log_2 3<2.14615.
\end{gathered}
\]
The four dyadic upper bounds in the order of the statement
are $1.39065,.58638,.95107,.45173$. The real correction in
\eqref{dh:ash} is at most $F(C/A)\log 2$ beyond $\log A$ by
the argument of Proposition~\ref{f257:prop}. Summing and dividing
by $\log 2$ proves \eqref{l9:pay}.
\end{proof}

\subsection{The upper range of four against six}
\label{hh10:sec}

For a fourth-full input larger than the six-full input, the two
terms in the transfer inequality move in opposite directions as
the ratio grows. We first reduce the constant in the forward
inequality. The price is a smaller coefficient of the height.
The intersection with the reverse inequality determines whether
the exchange is favourable. In particular it will remove the
whole former upper interval beginning at $159.64$ bits, including
the pure-power difference.

\subsection{A short interval at the beginning of the profile}

Retain $a,c,m,n,j,D_i$ of \S\ref{l9:section}. Let $F_+=F$ of
Proposition~\ref{f257:prop}, and put
\[
 F_-(q)=6\log_2\big((1+\sqrt{1-q})^{1/3}
                     +(1-\sqrt{1-q})^{1/3}\big),\]
\[\tau_*(0)=0,\quad \tau_*(4)=.20,\quad \tau_*(j)=.54\ (j\ge5).
\]
Both functions $F_\pm$ increase on $(0,1)$, the second because
$t\mapsto(1+t)^{1/3}+(1-t)^{1/3}$ decreases there by differentiation.
The following estimate uses the order and joint reading method
of \S\ref{sec:frames} and the rational comparison
\cite[Theorem~3.3]{ASH9} in the form \eqref{dh:ash}.

\begin{prop}[The profile with a first interval of order one]
\label{hh10:forward}
Let $A>C\ge1$ be coprime fourth-full and six-full inputs, respectively,
with $J=A\pm C$ powerful. Assume \eqref{dh:ash} and the local rules
of Proposition~\ref{l9:forward} for the profile and weights below.
Then
\begin{equation}\label{hh10:ineq}
 .03650a+.063D_5+.028D_6+\tau_*(j)<V+F_\pm(C/A)
\end{equation}
with the sign of $J$ and the following constants.
\[
\begin{array}{c|rrrr}
 &m=n=0&n=7&n=9&n=6,8\text{ or }n\ge10\\ \hline
 V&2.127&1.460&.168&-1.124
\end{array}
\]
\[
\begin{array}{c|rrrrrr}
 m&4&5&6&7&\text{even }\ge8&\text{odd }\ge9\\ \hline
 V&.191&1.243&-.211&.116&-.554&-.340
\end{array}
\]
\end{prop}

\begin{proof}
Take the same twelve nonrational marks as in
Proposition~\ref{l9:forward}. This time put
\[
 \alpha=1.134,\quad L_0=5,\quad
 o=\one_{[1,L_0)}+\one_{[\alpha,2)},\qquad
 R=1-1/L_0+1/\alpha-1/2,\quad
 \lambda=(1/\alpha-1/2)/R .
\]
Use $g_i(t,w)$ and $s(t,w,v)$ as defined in that proof, with
this $o,R,L_0$. The same contact estimates at $p\ge5$ give the
following rates per order for $e=v_p(A)$:
\[
\begin{array}{c|c|l}
 e&\text{rate}&\text{bound}\\ \hline
 4&s=s(2,.372,.2825)&s>1.03650\\
 5&s_5=s(2.5,.407,.309)&s_5-s>.063\\
 \ge6&s_6=s(3,.429,.319)&s_6-s>.091
\end{array}
\]
The assumptions on $C$ and $J$ remove the remaining costs at those
primes. Write $B_2,B_3$ for the deficits from $ms,js$ in local
units, including the same polynomial and row contents as in
Proposition~\ref{l9:forward}.

\smallskip\noindent\emph{Both inputs odd.}
Here the short target at two has exact contact $h=1/2$ as in
the calculation before Lemma~\ref{r6f:short}. In particular,
in the integral chart its coordinate $z$ satisfies
$\nu(z-z^2)=h$. Give it the absolute weight $k=.138$.
Write $x=ku$ for $1\le u<2$. The three patterns on this orbit
are $111,211,21$, with breaks at $\alpha$ and $d=L_0/4$.
We claim the following shifted bounds in units of the second slot:
\[
 \begin{array}{c|ccc}
  \text{pattern}&111&211&21\\ \hline
  \text{lower bound}&5/4-x&-1/4&-1+\min(x,1/2-x).
 \end{array}
\]

In $111$, the first lower pivot is at least $x/2$ after
shifting. Its kernel imposes $\nu(\theta_0 V')\ge h-x$ on
the first input $V'$, hence $\nu(\theta_1 V')\ge1-2x$.
The second pivot is therefore at least $h-x$ after shifting.
In second-slot units the two contribute at least $1/2$.
For the last one, apply the two first-kernel congruence in
Lemma~\ref{prior17:pivot} to $T_x V',W$.
It gives $(z-z^2)\theta_1W\equiv0\bmod 2$, so
$\nu(\theta_1W)\ge1/2$. The equation at the second slot
now forces $\nu(\theta_1V')\ge1-2x\ge1/2$. Both inputs
have evaluations of valuation at least one at the third slot.
Its unshifted first pivot is at least
$1+\min(4x,h)=3/2$. Its contribution in second-slot units is
thus at least $3/4-x$.

For the two other patterns, with $r=\max(-x,-\nu(\partial z))$,
we have $-x\le r\le1$. By \eqref{d18:k}, after the first two
lower readings the valuations of the two input evaluations are
at least $h+r,x+r$. The first two slots together therefore give
at least
\[
 -2r+\min\big(2x+\min(1,2(h+r)),\ h+\min(1,2(x+r))\big)-x .
\]
This function is concave in $r$. Its values at $-x$ and $1$ are
$h+x$ and $-1+\min(x,1/2-x)$, giving the assertion for $21$.
For $211$ we have $2x\le h$. The expression reduces to
$x+\min(h,1-2r)$. If $r\le1/2$, the last slot has isolated
bound at least $-x$ in second-slot units, so the total is
nonnegative. If $r>1/2$, both input evaluations at the lower
slot have valuation greater than $1/2$, so both have valuation
at least one at the last slot. The last contribution is again
at least $3/4-x$, proving the claim.

Put $t=1/(4k)\in(d,2)$. The integral of the three displayed
bounds against $du/u^2$ is
\[
\begin{aligned}
 H={}&\tfrac54(1-1/\alpha)-k\log\alpha
           -\tfrac14(1/\alpha-1/d)-(1/d-1/2)\\
     &+k\log(t/d)+\tfrac12(1/t-1/2)-k\log(2/t).
\end{aligned}
\]
The measure in second-slot units is $du/(2u^2)$.
All twelve short flags have charge $kS_0$, giving
$B_2\le-6(H-2kS_0)/R$.

\smallskip\noindent\emph{Even pole or even numerator.}
At $n>0$, round the parameter in \eqref{dh:pole} up to
$D=7/6,5/6,1/2$ for the three even-pole columns respectively.
Indeed the bound is $(1+\one_{2\nmid n}-(n-2)/6)_+$.
In $111$ save a unit at the last slot by the first-kernel
congruence. In $211$ save a unit at the second slot and one
at the third, and in $21$ save a unit at the second, since
$2D\ge1$ in Lemma~\ref{prior17:pivot}. Thus
\[
 B_2\le12\lambda D-12Q-2,\qquad
 Q=\frac{(1-1/\alpha)/2+3(1/\alpha-1/d)/2+1/d-1/2}{2R}.
\]
The last two units are the content of the polynomial.

For $m>0$ take $h=m/2$ and $t_m=h/(1+\one_{2\nmid m})$.
The contact and derivative bounds of Proposition~\ref{l9:forward}
allow the relative derivative fraction $1-1/t_m$.
All orbits have a pair at $u,2u$ throughout $1\le u<2$.
Use Lemma~\ref{up9:pivot} on that pair, retaining the isolated
bound on any third slot. With the corresponding $R$, this gives
\[
 B_2\le m\big(s-s(t_m,w,v)\big)-6\big(B(h,hw)+B(h,hv)\big),
 \qquad
 \begin{array}{c|rr}
 m&w&v\\ \hline
 4&.276&.199\\
 5&.217&.155\\
 6&.368&.231\\
 7&.291&.230\\
 8&.415&.245\\
 9&.346&.249
 \end{array}
\]
Repeat rows eight and nine within each parity. For fixed weights,
the rate is nondecreasing in $t_m$ by the integrand, and exceeds
$s$ at the start of both tails. The bonus $B(h,hw)$ is
nondecreasing in $h$ since its integrand is
$\min(1,h(1-2wu)_+)$. Hence the stated first rows bound each tail.

\smallskip\noindent\emph{The ternary correction.}
For $j=0$, the depth is at least $1/2$ and $D=1/2$.
The paired patterns $11,21$ at three on $[1,L_0/3)$, cut at
$\alpha$, save $1/2,1$ in upper units. Hence
\[
 Q_3=\frac{(1-1/\alpha)/2+1/\alpha-3/L_0}{3R},
 \qquad B_3\le B_3^*=6\lambda-12Q_3 .
\]
For $j\ge4$ the two contacts are $(j-3)/2,(j-1)/2$ with
derivative valuation at least contact minus one and a total
content saving of three, as in Proposition~\ref{l9:forward}.
For $j=4$ we improve on the zero-weight estimate at the six
short targets by taking weight $1/10$. Put $x=u/10$ at the
lower slot, and write $h=1/2$. For $11$ its kernel forces
valuation at least $h-x$ on the first input. Thus the upper
first pivot before shifting is at least
$\min(3x+\min(1,3(h-x)),h)=h$. Including the lower pivot
leaves the old bound $h$ in upper units.

For $21$, write $-x\le r=\max(-x,-\nu(\partial z))\le1/2$
for the short coordinate $z$. The bracket argument of
\eqref{d18:k} only uses divisibility and cancellation and applies
unchanged at three. Reduction between slots now triples the
valuation up to the integral cut, so the joint bound is
\[
 -3r+\min\big(3x+\min(1,3(h+r)),\ h+\min(1,3(x+r))\big)-3x/2 .
\]
It is concave in $r$. As $3x\le1/2$, its endpoint values are
$1/2+3x/2,-1/2+3x/2$. Compared with the old bound
$-3/2+1$, this gains $3x/2$. The unpaired slots on
$[L_0/3,2)$ retain $-1/2$, and on $[2,3)$ they gain $x/2$.
Thus the normalized improvement per short flag is at least
\[
 \Delta=\frac{\log(L_0/(3\alpha))/20+\log(3/2)/20-S_0/10}{R}.
\]
On the other flags use the displayed contact, switching to the
common relative derivative fraction $1/2$ at $j\ge7$. The
resulting deficits satisfy
\[
\begin{array}{c|l}
 j&\text{upper bound on } B_3\\ \hline
 4&4s-3+3\lambda-6Q_3-6\Delta-9g_1(1.5,.231)\\
 5&5s-3-6g_0(1,.313)-12g_1(2,.2825)\\
 6&6s-3-9g_0(1.5,.313)-15g_1(2.5,.309)\\
 \ge7&9g_0(2,.372)+3g_1(2,.2825)-3 .
\end{array}
\]

\smallskip\noindent\emph{Summation.}
For the scalar upper bound following \eqref{prior17:spec} use
reciprocal bands $(1/5,1/2,1)$, $(1/2,1/\alpha,2)$ and $(1/\alpha,1,1)$
and $\Gamma\ge2.41509$. Ratios $2,3,4$ contribute, with ratio
five meeting only an endpoint. The rational enclosures in
\texttt{high46/verify.py} give
\[
 \Phi^+/\log2<-.38464,\quad
 B_3\le B_3^*-\tau_*(j)/\log_2 3,\qquad
 12\Phi^+/\log2+(3+B_3^*)\log_2 3<1.38283 .
\]
Adding the dyadic bounds gives the constants in the statement.
Finally the real correction above $a$ is $F_\pm(C/A)$ in
binary units by the calculation at the end of
Proposition~\ref{r6f:budget}. Summing \eqref{dh:ash} proves
\eqref{hh10:ineq}.
\end{proof}

\subsection{Reading a ternary pair with a positive weight}\label{oc13:sec}

For $o=\mathbf 1_{[1,L)}+\mathbf 1_{[\alpha,b)}$, write
$R=1-1/L+1/\alpha-1/b$. The three profiles used here are
\[
\begin{array}{c|rrrrr}
 &L&\alpha&b&w_0&w_1\\\hline
 A&5&1.134&2&.372&.2825\\
 {\rm III}&4.9999&1.3333&3.9998&.40036&.27735\\
 {\rm II}&4.9999&1.3175&3.9524&.40264&.27746
\end{array}
\]
The first is direct, the other two reciprocal for $m=0,5$
respectively. Use the shifted pivot convention of Lemma~\ref{d18:weighted}
with prime three and $\nu(3)=1$. At the two frequencies $u,3u$,
let $x$ be the lower shift parameter, so the bracket input has
orders $x,3x$ and each reading is shifted down by half its
slot parameter. In upper units the lower slot has factor three.
Write $[a]_0^b=\min(b,\max(0,a))$.

\begin{lem}\label{oc13:pivot}
Suppose the local row $(1,T)$ satisfies $\nu T=H\ge1$ and
$\nu(\partial T)\ge D$, with $H-D=1$ or $1/2$ and $D\ge0$.
Let $0\le x\le H$. The following amounts may be added in upper
units to the two isolated bounds, using $D$ for the derivative.
\[
 \begin{array}{c|c}
 11 &[H-3x]_0^1\\
 12 &[2H-D-3x]_0^{H-D}\\
 21 & [3x-3D]_0^1\quad (3D\ge H)\\
 21 & 1\qquad (H=1,\ D=0)
 \end{array}
\]
\end{lem}

\begin{proof}
Write $T_x V,W$ for the two Witt inputs. For any integral input,
orders at the two evaluations, truncated at one, are related
by cubing modulo three. Thus a lower order $q$ gives at least
$\min(1,3q)$ above, and an upper order $q$ gives at least
$\min(1,q)/3$ below. In a slot of parameter $z$ the unshifted
first pivot is at least $\min(z,H)$. In its kernel the quotient
term of the second reading has valuation at least $\min(z,H)$,
by factoring the smaller bracket out before dividing by $\xi$.
The other term is $(\partial T)$ times the evaluation of $W$.
These are the same divisibility statements as in the proof
of Lemma~\ref{d18:weighted}. We first take rational shifts and extend
the resulting bounds by continuity.

For $11$, read the lower equation first. The order of $V$ there
is at least $H-x$, so the upper pivot before shifting is at
least $\min(3x+1,H)$. Subtract $\min(3x,H)$.

For $21$, read both lower equations first. Put
$h=\min(x,\nu(\partial T))$, $h_0=\min(x,D)$. Their shifted
total is at least $h$, against the isolated estimate $h_0$.
In their common kernel the orders of $V,W$ below are at least
$H-h,x-h$. Thus the unshifted upper pivot is at least
\[
 F(h)=\min\{3x+\min(1,3H-3h),\ H+\min(1,3x-3h)\}.
\]
As $3(h-h_0)+F(h)\ge F(h_0)$, it suffices to subtract
$\min(3x,H)$ from $F(h_0)$. For $3D\ge H$ and $x>D$
the result is $\min(1,3x-3D)$. For $x\le D$ it is nonnegative.
For $(H,D)=(1,0)$ the difference is one throughout.

For $12$ read the upper equations first and put $z=3x$.
If $z\le H$, their shifted sum is at least
$h=\min(z,\nu(\partial T))$ and the upper order of $V$
is at least $H-h$. The remaining lower first reading improves by
at least $\min(1,H-h)$ in upper units since $3H-z\ge1$.
Adding $h-\min(z,D)$ gives at least $H-D$.
If $z\ge H$, the upper first equation gives
$\nu(\theta_1 W)=z-H+\nu(\theta_1 V)$.
The upper shifted sum is at least $h=\min(2H-z,\nu(\partial T))$,
and the second equation forces
$\nu(\theta_1 V)\ge2H-z-h$. Thus the lower first pivot
improves by at least $\min(1,2H-z-h)$ in upper units,
as $3H-z\ge2H-z-h$. Adding $h-\min(2H-z,D)$ proves the claim.
\end{proof}

\subsection{The local costs}

Use the notation $S_i=\tfrac12\log 2+\tfrac{2i-1}{4}\log 3$ and
\[
 g_i(k,w)=\frac1R\left(
  \int_1^L I_{o(u)}(wu;1,1-2/k)\frac{du}{u^2}-wS_i\right),
 \quad s(k,w,v)=3(g_0(k,w)+g_1(k,v)),
\]
where $I_1(z;1,r)=\min(z/2,1-z/2)$ and
$I_2(z;1,r)=\min(z,r,2-z)$. Write $s=s(k_*,w_0,w_1)$ with
$k_*=4$ on the direct profile and $6$ on the reciprocal ones.
Each measured $p^e$ with $p\ge5$ contributes at least
$(s+\kappa)e\log_2p$ bits. Take $\kappa=0$ at the initial
order, and use the following lower bounds thereafter.
\[
\begin{array}{c|rrrrrrr}
 &5&6&7&8&9&\ge10&p\mid e\\\hline
 A&.06313&.09109&.10714&.11751&.12466&.12985&.15656\\
 {\rm III}&-&0&.04864&.08110&.10435&.12093&.19052\\
 {\rm II}&-&0&.04823&.08110&.10435&.12093&.19052
\end{array}
\]
The last column supersedes the others. Indeed at a measured
branch the local parameter has the form $T^2u(T)$ with $u$
an unramified unit function. Its logarithmic coefficient
equals $(2+Tu'/u)\mathcal L(T)$ modulo integral terms.
The multiplier is a unit and the locally rational parameter
has integral logarithmic coefficient when $p\mid e$.
This gives derivative valuation at least $e/2$ in this case,
and at least $e/2-1$ otherwise, as in Proposition~\ref{dh:prop}.
Thus we may take $k=10^6$ in the last column and
$k=\min(e,10)$ elsewhere. The verifier evaluates
$s(k,w,v)-s$ for the displayed columns, using in order the
pairs
\[
\begin{array}{c|rrrrrrr}
 A,\ w&.407&.429&.444&.455&.463&.470&.510\\
 A,\ v&.309&.319&.319&.319&.319&.319&.319\\
 C,\ w&-&-&.4068&.411&.414&.416&.426\\
 C,\ v&-&-&.2973&.312&.3145&.316&.319
\end{array}
\]

At three define $\tau_A(0)=\tau_C(0)=0$ and use the following
additive corrections in bits relative to the passive baseline.
\[
\begin{array}{c|rrrrrrrrr}
 e&4&5&6&7&8&9&10&11&\ge12\\\hline
 \tau_A&.523&1.400&2.521&2.378&2.701&3.383&3.294&3.588&4.000\\
 \tau_C&-&-&2.47&2.26&2.59&3.73&3.50&3.84&3.84
\end{array}
\]
We give the details since the costs need not be monotone.
Put $\lambda=(1/\alpha-1/b)/R$, $B_0=6\lambda-12Q_3$, where
\[
 3RQ_3=
 \begin{cases}
 (1-1/\alpha)/2+1/\alpha-3/L & (A),\\
 1-3/(2b)+1/(2\alpha)-3/L &(C).
 \end{cases}
\]
At positive order $e$ use Proposition~\ref{l9:forward} and the stated derivative bound.
The six marks of type $i$ have contact
$H=(e-3+2i)/2$, and the total content gain is three.
For $H\ge1$ take $D=H-1$. When $3\mid 2H$ we can use
$D=H-1/2$. Indeed, the marked coordinates belong to a tame
extension of ramification index at most two after unramified
enlargement, by the cubic lift near the sign in those proofs.
Write $T=(\sqrt3)^{2H}V$ with $V$ a tame unit. The logarithmic
coefficient of $\sqrt3$ has order at least $-1$, while that of
$V$ has order at least $-1/2$. The factor $2H$ gives the assertion.

Use absolute weight $Hw$ and put $x=Hwu$. The gain per mark is
at least
\[
 U_i=H g_i(2H/(H-D),w)
       +\frac{1}{3R}\int_1^{L/3} q(u)\frac{du}{u^2}.
\]
Here $q$ is the entry in Lemma~\ref{oc13:pivot} for the current
pattern. For $A$ use $11,21$ separated at $\alpha$ and for
$C$ use $12,11,21$ separated at $b/3,\alpha$. In particular
$x\le H$ throughout those intervals. For the exceptional
$H=1/2$ at $e=4$, use the six short estimates in the proof of Proposition~\ref{hh10:forward}, namely
\[
 U_0=-\lambda/2+Q_3+
 \frac{\log(L/(3\alpha))+\log(3/2)-2S_0}{20R}.
\]
For each profile the correction is bounded below by
$(3+B_0-es+6U_0+6U_1)\log_2 3$.
The reciprocal pole keeps its passive estimate separately.
The multipliers used for $U_0,U_1$ are
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{A}&\multicolumn{2}{c}{C}\\
 e&w&v&w&v\\\hline
 4&-&.2814&-&-\\
 5&.2763&.2652&-&-\\
 6&.4606&.2814&.360&.250\\
 7&.4292&.2814&.300&.294\\
 8&.4502&.2814&.329&.273\\
 9&.4799&.2814&.419&.279\\
 10&.4606&.2814&.386&.304\\
 11&.4606&.2814&.405&.289\\
 12&.4956&.2814&.416&.309\\
 \ge13&.4700&.2814&.416&.309
\end{array}
\]
From $13$ for $A$ and $12$ for $C$ take $D=H-1$, retaining
only the $11$ bonus for $A$ and no bonus for $C$. The retained
bonus is nondecreasing in $H$ because its integrand is
$[H(1-3wu)]_0^1$. At the start $e_0$ of each tail,
$s(e_0-3,w,v)>s$, and each isolated rate is nondecreasing
with $H$. Hence checking the first order suffices.

\subsection{Ternary cancellation on the two frames}

Write $y=A/C$ for a difference and $y=-A/C$ for a sum.
For the direct comparison the extra gain occurs under
\begin{equation}\label{hi11:res}
 3\nmid AC,\qquad 1-y\equiv9\pmod {27}.
\end{equation}
Take $\nu(3)=1$.
Write $U^3=z+w$, $z^2=1-y$, $w^2=-y$. All four choices give
units and each has three distinct cube roots. Under
\eqref{hi11:res}, $z/3$ and $w$ are unramified units. Exactly
one choice of $z$ satisfies $z/3\equiv-1\bmod 3$. For this choice
and either $w$ choose $\alpha^2=-1$ so that $\alpha^3$ has the
residue of $w$. Factoring $w^2+1=1-y$ gives
$\nu(w-\alpha^3)=2$. Thus
\[
 U^3=\alpha^3+3b,\qquad
 b=(z+w-\alpha^3)/3\equiv-1\bmod 3 .
\]
In particular $b$ has integral first coefficient. Put $h=U-\alpha$.
Reduction gives $\nu h>0$ and
$h^3=3B$ with $B=b-\alpha h^2-\alpha^2h$ a unit. Hence
$\nu h=1/3$.

With $\partial$ as in Section~\ref{sec:frames}, the logarithmic
product rule on both sides of $h^3=3B$ gives
$3h^2\partial h\equiv B\partial3+3\partial B\bmod 3\mathcal O$,
where $\mathcal O$ is the valuation ring. Indeed the error of
the logarithmic rule is integral before multiplication by an
element of order one. Expand $\partial B$ modulo integral errors,
using integrality of $\partial\alpha,\partial b$ and
$\partial h-\partial U$. This yields
\[
 3U^2\partial U\equiv B\partial3\pmod{3\mathcal O}.
\]
Put $\rho=\zeta-\zeta^2$, so $\rho^2=-3$. In the translated
chart of Proposition~\ref{dh:prop} the coordinate is
\[
 t=-3/2+\frac{\rho}{2}\frac{1+U}{1-U}.
\]
Both $1\pm U$ are units since the residue of $U$ has square
$-1$. Thus $\nu t=1/2$. Using
$2\rho\partial\rho\equiv-\partial3\bmod 3\mathcal O$ gives
\[
 \rho(1-U)^2\partial t
 \equiv-\left(\frac{1-U^2}{4}+\frac{B}{U^2}\right)\partial3
      \pmod{\rho\mathcal O}.
\]
Upon setting $U=\alpha$, $B=-1$, the expression in parentheses
becomes $3/2$. The change has valuation at least $1/3$, so
$\nu(\partial t)\ge-1/6$ on these six marks.

At zero weight, the ternary profile of
Proposition~\ref{hh10:forward} has paired patterns $11$ and
$21$. The saving for $11$ remains $1/2$ in upper units.
For $21$ the saving of Lemma~\ref{prior17:pivot} is still
$\min(1,1/2+3/6)=1$. Consequently the smaller isolated loss
applies on the whole order-two interval, including the pairs.
For each place six marks improve and the other six keep their
old estimates. The gain in bits is at least
$6(1/2-1/6)\lambda\log_2 3>1.024$, with
$\lambda=(1/1.134-1/2)/(4/5+1/1.134-1/2)$.

The local argument needs only $1-y\equiv9\bmod27$ in
$\mathbb Q_3$. We now apply it to one of the reciprocal
parameters. Here $\sigma=1$ for $C-A$ and $-1$ for $C+A$.

For $v_3(A)=4$ there is an additional reciprocal gain if
\begin{equation}\label{oc13:res}
       A/81\equiv -\sigma C\pmod3 .
\end{equation}
Write $f^2=A$, $g^2=-\sigma J$ and $Y=-(f+g)/(f-g)$
for the reciprocal parameter. Since $g^2\equiv-\sigma C\bmod3$,
the unit $(f/(9g))^2$ has residue one. Its two square roots
are in $\mathbb Q_3$ by lifting, with opposite residues.
Exactly one choice gives
$1-Y=2f/(f-g)\equiv9\bmod27$.
On that fibre the preceding calculation gives the improved derivative
bound $-1/6$ on six marks of depth $1/2$. In the $11,21$
patterns the joint savings of Lemma~\ref{prior17:pivot} remain $1/2,1$.
In $12$ the saving decreases from one to $2/3$ in upper units.
Subtracting this loss from the isolated improvement leaves
\[
  2\log_2 3\left(\lambda-\frac{1-3/b}{3R}\right)
   =\frac{2\log_2 3}{R}(1/\alpha-1/3)>1.016
\]
on both reciprocal profiles.

\subsection{The opposing inequalities and the proof of the table}

Write $P,E$ for the sums of $\kappa e\log_2p$ and $\tau$
on $A,C$, respectively, with the profile appropriate to each.
Add $1.016$ to $E$ under \eqref{oc13:res} with $v_3(A)=4$.
For the difference one may also add $1.024$ to $P$ when
$3\nmid AC$ and $1-A/C\equiv9\bmod27$, by the cancellation above.
For odd $A,C$ with $C>A$ and $c\ge86$, the direct comparison of
Proposition~\ref{aux6} gives
\begin{equation}\label{oc13:direct}
 .036509c+1.036509\log_2 t+P<3.7951 .
\end{equation}
Indeed the positive coefficient multiplies $\log_2 A$ before
substitution, and the constant is $2.12610+6-4.331$.
For both signs the reciprocal comparison gives
\begin{align*}
 r c+E+K_\sigma(t)&<M,\\
 K_1(t)&=6\log_2\frac{4.5366}{G_{\rm cub}(1+\sqrt t)^2},\\
 K_{-1}(t)&=6\log_2\frac{4.5366}{2G_{\rm cub}((\sqrt t+\sqrt{1+t})^2)} .
\end{align*}
Here $G_{\rm cub}(z)\ge2$ solves $G_{\rm cub}^3-3G_{\rm cub}=2\sqrt z$.
The reciprocal calculation in Proposition~\ref{aux6} gives the
following constants with the exact real factor for each sign.
For $m=5$ or the sum we use only the reciprocal estimate here. The last row applies to the difference
with $E$ omitted.
\[
\begin{array}{c|c|rr}
  \text{profile}&m&r&M\\\hline
  {\rm III}&0&.17982055&20.753219\\
  {\rm II}&5&.18080513&18.541523\\
  {\rm IV}&0&.17954158&20.710863
\end{array}
\]
For the difference the comparisons imply the strict restrictions
\[
\begin{array}{c|rrr}
 c\ge &110.50&111&111.50\\\hline
 t>&.06031&.12826&.22833\\
 P<&3.961&2.814&1.933
\end{array}
\]
Each lower bound on $t$ follows by substitution in row IV,
and each upper bound on $P$ then follows from \eqref{oc13:direct}.

\section{Arithmetic data required by orientation}\label{auxd}
The lower endpoints at four against six and at five against five
come from signed integer searches. Only the further restriction
on the ratio uses a height comparison. We separate these arguments
so that the finite part can be used independently of the analytic
inputs in Appendices~\ref{auxv}--\ref{auxy}.

\begin{prop}[Initial ranges and a short difference]\label{domains}
Let $A,C$ be coprime positive integers, $A$ $k$-full and $C$
$\ell$-full. Suppose $J=A+C$ or $J=|A-C|>0$ is powerful and put
$h=\log_2\max(A,C)$. Then
\[
 h\ge83\quad\text{for }(k,\ell)=(4,6),\qquad
 h\ge87\quad\text{for }(k,\ell)=(5,5).
\]
For $(5,5)$ with $J=A-C$ and $A>C$, the reverse comparison
in Proposition~\ref{g10:pair}, with its stated local inputs,
further implies $A>6C$.
\end{prop}
\begin{proof}
Equality of the inputs would give $A=C=1$, with only the output
two. For unequal inputs at $(5,5)$ take $A>C$ by symmetry.

\smallskip\noindent\emph{Two complementary tests.}
For lists of $k$-full integers include the unit, then adjoin
successive larger primes with each exponent at least $k$ up
to the upper limit. An independent construction uses
\[
 2^d u^k\prod_{i=1}^{k-1}v_i^{k+i},
 \qquad d=0\ \text{or}\ d\ge k,
\]
where $u,v_i$ are odd and the $v_i$ are pairwise coprime and
squarefree. Each odd prime of order $e$ is assigned according to
$e\bmod k$. A prime of $v_i$ may divide $u$.

For each permitted sign, first reject a simple prime among
$2,3,5$, strip these primes and test the remainder for a square
or cube, including one. The implementation uses residue tables
before exact roots. For the preliminary square and cube tests
on the unstripped output, $-1,2,3,5$ are all powers of the
corresponding order modulo each test modulus. This is checked
when the tables are built. The tests modulo prime squares reject
an order one or a pair with a common prime.

If a powerful remainder is neither a square nor a cube, write it
as $s^2t^3$ with $t$ squarefree. Both $s,t$ exceed one, so its
least prime $p$ satisfies $7\le p$, $p^2\mid J$ and $p^5\le J$.
For an upper limit $J<2^B$, the second pass therefore joins
$A\equiv\pm C\pmod{p^2}$ for every $p\ge7$ with $p^5<2^B$.
Both residues are nonzero by coprimality. After removing all
primes through $127$, again rejecting any order one, the new
remainder $W$ also has a representation $s^2t^3$ if $J$ is
powerful. Now $\min(s,t)^5\le W<2^B$. Thus for some $k'=2,3$
and some $r$ free of primes through $127$, including $r=1$,
\[
 r^5<2^B,\qquad r^{5-k'}\mid W,\qquad
 W/r^{5-k'}\text{ is a }k'\text{-th power}.
\]
The character tables index $r$ by the characters of $r^{5-k'}$
at primes through $127$. These must agree with those of $W$,
since the quotient is a unit power at each test prime. The host
checks divisibility, the exact root and coprimality on every
return. Both passes recover $81-32=49$ and $14641+243=14884$
on the control $(4,5)$ below $2^{33}$.

\smallskip\noindent\emph{Coverage of the lower endpoints.}
Write $a=\log_2 A$ and $c=\log_2 C$. In the table the interval
is for $h$, and both signs are tested except in rows marked
$J=A-C$. For those two rows impose $C<A<6C$. For all rows here
$B$ is one more than the right endpoint. The last columns count
exact root checks in the first pass and records returned to the
host in the second. Neither pass found a primitive hit.
\[
\begin{array}{c|c|c|l|rr}
 \text{test}&(k,\ell)&h&\text{restriction}&\text{roots}&\text{records}\\\hline
 9\text{-}46&(4,6)&[0,80)& &58277792&144362\\
 10\text{-}1&(4,6)&[80,82)&a\ge80&32952400&54106\\
 10\text{-}2&(4,6)&[80,82)&a<80&15648745&29689\\
 11\text{-}5&(4,6)&[82,83)&A>C&23115280&36713\\
 11\text{-}6&(4,6)&[82,83)&C>A,\ 2\mid C&7235187&13680\\
 11\text{-}1&(4,6)&[82,84)&C>A,\ 2\nmid C&17492253&32993\\\hline
 9\text{-}55&(5,5)&[0,85)& &30807396&102194\\
 10\text{-}3&(5,5)&[85,86)& &10184522&26587\\
 11\text{-}7&(5,5)&[86,87)& &13540191&37218\\
 11\text{-}2&(5,5)&[86,88)&J=A-C&4703670&15584\\
 11\text{-}3&(5,5)&[88,90)&J=A-C&8302572&23472
\end{array}
\]
The first nine rows prove the two finite exclusions without a height comparison.
The overlap at $86\le h<87$ is intentional. For the last two
rows, if $h\ge j$ then $C>2^j/6$, which gives the lower list
cutoff. Equality $A=6C$ would force $A=6$, contrary to
five-fullness. A short difference therefore requires $h\ge90$.

\smallskip\noindent\emph{Cost of the short difference.}
Suppose $C<A<6C$, $J=A-C$, and put $e=\mathbf1_{2\nmid J}$,
$g=2^{1-e}$, $P=4AC/g^2$, $N=J^2/g^2$ and $w=N/P$.
Then $0<w<25/24$ and
$\log_2 P=2h-\log_2(A/C)+2e>2h-2.585+2e$.
We refine the reverse calculation in Proposition~\ref{g10:pair}
at its original cuts $(L,\alpha,\beta)=(2.9999,1.193,2.760)$.

First, Lemma~\ref{v8:reverse} applies to $q=-w$, since the
reduced numerator of $1/q$ is five-full outside two. The eight
real lines at each embedding give a saving
$8D_+/(R\log 2)>2.683525$ by Corollary~\ref{sg15:apply}, with
the axes and diagonals of \cite[Section~6]{fifthstudy}. Here
$R=1-1/L+1/\alpha-1/\beta$. To check the saving, integrate
$1/(4(x+y))$ on all ordered pairs of the intervals cut by
$1/L,1/\beta,1/\alpha,1$ with respective multiplicities $1,2,1$
in each variable. This gives $D_+$.

Second, use the reverse polynomial normalized by $P$ over the
whole interval. With $t$ as in Lemma~\ref{v8:reverse},
$a_0=3+4\iota$, $b_0=3-4\iota$, $\iota^2=-1$,
put $V=25(t-1)$, $W_0=a_0t-b_0$ and
\[
 P_0=(t-1)W_0^5,\qquad Q_0=(V-W_0)^4t/4.
\]
The integral polynomial is $P Q_0+N P_0$. For $Q_0+wP_0$ use
the integer recurrence of \cite[Section~6]{fifthstudy} on
$[0,1067/1024]$, which contains $[0,25/24]$. At degree six,
$n=2048$, $G=64$, $M=40$ the upper integer is $9293837$.
Thus the real contribution before contents is bounded by
$\log_2 P+24+B_0$, where
\[
 \frac{9293837}{2Gn}-10-12+\frac{12000}{693(2n-1)}
 <B_0=13.466.
\]
The interval already covers $w>1$, so no further
$(\log_2 w)_+$ is charged.

Third, for a five-full integer $u$ set
\[
 D(u)=\sum_{p^j\Vert u,\ p\ne2} d(p,j)j\log_2p,\qquad
 d(p,j)=
 \begin{cases}
 0&j=5,\\
 .068&j=6,\ p=3,\\
 .02254&j=6,\ p\ne3,\\
 .03599&j\ge7.
 \end{cases}
\]
Indeed the simple root near zero gives four unramified contacts
of depth $j$ in the reverse comparison, also at five by
\cite[Lemma~6.6]{fifthstudy}. The difference from the target is
$p^j$ times an unramified unit. Its first coefficient has
valuation at least $j-1$, and at least $j$ if $p\mid j$.
At fixed weights $.553,.465$ the isolated scores of
Proposition~\ref{g10:pair} satisfy
\[
 s_6-s_5>.02254,\quad s_7-s_5>.03599,\quad s_{20}-s_5>.068 .
\]
Use the last estimate at $(p,j)=(3,6)$ and monotonicity for
$j\ge7$. These gains apply prime by prime. The loss
$10\lambda$ at five on the unmeasured rows is retained.

With $T=-4.69704,-6.1122,-9.1618$ for $v_2(AC)=0,5,\ge6$
respectively, the three changes give
\begin{align*}
 .126446215\log_2P+D(A)+D(C)&<K,\\
 K&=13.466+24(1-.638583277)+T\\
 &\quad+10\cdot.416524524\cdot2.3219281-2.683525 .
\end{align*}
The rational enclosures in \path{r12/short/verify.py} give
$h<97.899,91.303,79.244$ in that order. The last case
contradicts $h\ge90$. In the two surviving cases we can
settle the exact powers by a finite calculation, without
the global equal-exponent theorem.

\smallskip\noindent\emph{Two exact fifth powers.}
Write $A=r^5$, $C=s^5$. Since $h<98$ we have
$1\le s<r\le794672$, as one checks by raising the last
base and its successor to the fifth power. Put $d=r-s$.
For coprime bases,
\[
 \frac{r^5-s^5}{r-s}\equiv5s^4\pmod d,\qquad
 \gcd\left(d,\frac{r^5-s^5}{r-s}\right)=\gcd(d,5).
\]
Consequently the part of $d$ prime to five must be powerful.
The $2391$ possible values $d<794672$ can be obtained by
discarding integers divisible exactly once by any prime
other than five, or by listing $5^j u^2v^3$ and removing
duplicates. For each $d$, take $1\le s\le794672-d$.
This gives $1254498210$ positions. Reject common prime
divisors of $s,d$ through $131$, leaving $640094827$.
Directly strip each difference through $127$, rejecting
orders one, and apply the two character tests above with
$B=98$. The $1191$ returns give exactly the following
powerful differences before the final gcd test.
\[
\begin{array}{r|r|r|l}
 r&s&\gcd(r,s)&r^5-s^5\\\hline
 133563&89042&44521&211^{11}\\
 146248&113487&181&181^6\cdot1169341^2\\
 580326&96721&96721&5^2\cdot311^{11}
\end{array}
\]
All three fail coprimality. Since the dyadic order of $AC$
is zero or five, some odd prime order is not a multiple of five.
The least possible correction is at least
$6\cdot.02254\log_2 5>.314017$, since the rates at $(3,6)$
and at orders at least seven give more. The first two bounds
become $h<96.657$ and $h<90.061$.

\smallskip\noindent\emph{The last two finite tests.}
For $v_2(AC)=5$, test 12-4 takes all five-full inputs in
$[\lfloor2^{90}/6\rfloor,2^{93})$ of dyadic orders five and
zero, in either relative order. For odd inputs choose a
non-fifth power $x$ and write $y$ for the other input. Both
satisfy $6u>2^{90}$ and $u<2^{97}$. Define
\[
 m(u)=\begin{cases}\lfloor u/6\rfloor&u\ge2^{90},\\
 2^{90}&u<2^{90},\end{cases}
 \qquad L(u)=.12644\bigl(\log_2 u+\log_2m(u)\bigr)+D(u).
\]
The partner of $u$ is at least $m(u)$. Since $K<24.430837$
and $D(x)>.30$, test 12-1 retains every candidate by requiring
$L(x)<24.437$ and $L(y)+.30<24.437$. In these two tests of
the score, six fractional binary digits of each logarithm
are obtained by repeated squaring, truncating the significand
down to $32$ fractional bits at each step. Every rounding
lowers the score or leaves it unchanged. Partial penalties
are nonnegative and additive, so a partial penalty of at
least $25$ can be discarded.

Both tests use absolute differences with $B$ equal to the
upper exponent of the input range. The two passes give
\[
\begin{array}{c|r|rr|rr|r}
 \text{test}& B &\#x&\#y&\text{roots}&\text{records}&\text{primitive}\\\hline
 12\text{-}4&93&352478&720081&5425262&19196&0\\
 12\text{-}1&97&487826&555287&3233784&7179&0
\end{array}
\]
This contradicts the remaining alternatives.
\end{proof}

The restrictions on marks are local to each comparison.
For a reciprocal difference with $A>C$ put
$B=(\sqrt{A/C}+\sqrt{A/C-1})^2$. Both real parameters $-B,-1/B$
exclude real lines by \eqref{dh:fibre}. For the reciprocal sum
and the reverse Gaussian fibre use Lemmas~\ref{v8:recip}
and~\ref{v8:reverse}, invoking \cite[Corollary~7.3]{Beal9}
only for the residual cases specified there. The direct Gaussian inversion
is in Section~\ref{sec:fourfold}. For a smaller measured
term the all-real comparison is Lemma~\ref{r6a:reflection},
including the rational exception only under the mass test
of Lemma~\ref{r6a:rational} or the corresponding estimate
in Proposition~\ref{aux6}. These verifications apply to
the indicated orbits only. In the relative pentagonal
comparison Proposition~\ref{auxrelative} includes the additional
flags $\omega^5=-1$.

The thresholds in Proposition~\ref{domains} enter neither
the tests for flags, classes and stability nor the
direct arguments at $(4,8)$ and $(5,6)$. At $(4,7)$
Lemma~\ref{seven:floor} derives the initial orientation and
lower limit from the separate inputs at six and the even cases
at seven. The stronger enumeration in Proposition~\ref{domains6}
is subsequent to that reduction.

\subsection{The initial boxes}
Enlarging the finite box at six produces an overlap with the
comparison at eight. We record these larger counts as additional
finite inputs for the rows that use them.
\begin{lem}[Larger rectangular searches]\label{r6:box}
Let $A,C$ be coprime positive integers, $A$ $k$-full and $C$ $\ell$-full.
In each row neither $A+C$ nor a positive $|A-C|$ is powerful if
$\max(A,C)<2^b$. The last columns count admissible bits and signed
matches before final tests.
\[
\begin{array}{ccr|rr|rr}
 k&\ell&b&\#A&\#C&\text{first}&\text{second}\\\hline
4&6&68&1078602&42312&211733711&3789672495\\
5&5&74&377388&377388&311041504&5657971712\\
5&6&82&1222336&256663&1262089837&27082394640
\end{array}
\]
\end{lem}
\begin{proof}
Use both passes of Lemma~\ref{lem:r5box} at these cutoffs.
The lists include $1$ and the symmetric row uses one ordering.
For $N$ a positive output, any prime at least seven with
$p^5<2^{b+1}$ dividing a powerful $N$ gives a match modulo $p^2$.
At the largest such prime the remaining factors after stripping have
total multiplicity at most four. In the absence of such a prime this
holds already after stripping through five. A remainder with no
simple prime must therefore be a square or a cube, including $1$.
Thus the two passes still suffice. In row order the largest primes
tested are $14251,32749,99317$. The respective numbers of final root
tests in the two passes are
\[
 (1477073,3419781),\quad (1303326,3099177),\quad (7011359,15168160).
\]
The program \texttt{box.cpp} finds zero primitive successes in each
pass. The independent count of second-pass matches in
\texttt{device6.py} agrees in all rows. No global comparison is used.
\end{proof}

For clarity we give the integer rounding behind the eighth-bit
filters. For a search at five against seven apply the following
construction to $A,C$ and their retained prime parts.
For a positive integer $x$ define
$h(x)=\lfloor8\log_2 x\rfloor$. It is the largest $t$ with
$\lceil(2^t)^{1/8}\rceil\le x$. The cut points are obtained by
integer bisection. Put
\[
 (i,j,q,w,u)=(h(A),h(C),h(A'),h(A''),h(C')),\qquad
 g=\max(0,i-j-1).
\]
We have $j\le i$ and $r\le2^{-g/8}$. Take integers $F_g,G_g$
bounding $10^5 F(2^{-g/8}),10^5 \Psi(2^{-g/8})$ from above.

A necessary set of integer tests is
\begin{align*}
 8460i+8250q&\le800(1000V)+8F_g,\\
 12870i+2128w&\le800(1000B)+8G_g+44637(u+1),\\
 1099j&\le1000(i+1)+8(7610-2000\one_{m\ge7})
                     \qquad(n=0).
\end{align*}
Indeed the left-hand logarithms are rounded down, the right-hand
logarithms up, and both functions of $r$ are increasing.

These bounds allow a test of an entire box by rounding its
nonnegative charges down and its right side up. Any elimination
of the remaining integers requires a separate finite calculation.

\paragraph{Character tables for the remaining cofactor}
After the box tests, the search requires an exact check of
powerfulness. For the odd search the cofactor bound is $2^{98}$.
Strip every prime through $193$, rejecting an order one.
Use shifts at two and inverse multiplication at odd primes, as in
the procedure after Lemma~\ref{lem:r5box}. The remainder $N<2^{98}$, if powerful,
can be written $x^2 y^3$ by assigning a cube to every odd order
and absorbing the even residual into a square. Thus
$\min(x,y)^5<2^{98}$. List the $82390$ positive integers $b$
with $b^5<2^{98}$ that have no prime divisor through $193$.
If $b=y$, test $N/b^3$ for being an integral square.
If $b=x$, test $N/b^2$ for being an integral cube.
Both tests include $b=1$.

For $e=2,3$ take respectively the first $21,13$ primes
$p\equiv1\pmod e$, all at most $193$.
Index by the vector of residues $z^{(p-1)/e}\bmod p$.
For a square test $N$ and $b$ have the same vector, since $b^3$
and $b$ differ by a square factor. For a cube test $N$ and $b^2$
have the same vector. Every entry is a unit at these primes.
The program traverses all list members at the matching key and
requires exact division followed by an exact integer root using GMP.
The converse is immediate since either representation makes $N$
powerful.

\begin{prop}[Orientation and parity at six]\label{domains6}
Let $A,C$ be coprime positive fourth-full and sixth-full integers,
respectively, with $J=A+C$ or $J=|A-C|$ positive and powerful.
Set $m=v_2(A)$, $n=v_2(C)$, $h=\log_2\max(A,C)$ and
$c=\log_2 C$. Use the comparisons, local rules and finite tests of
Lemma~\ref{orient:parity} and the indicated row calculations of
Appendix~\ref{auxx}. Use $\mathsf S$ only for sums. The following rows cover the
possibilities. The last column bounds the number of distinct $C$
before further tests in the body of the article.
\[
\begin{array}{rcc|rc|r}
 J&m&n&h&c\text{ below}&\# C\\\hline
 C-A&0&0&[87,106)&106&126178\\
 A+C&0&0&[83,127.48)&117.50&645896\\
 A-C&0&0&[83,144.315)&137.872&6458261\\
 A-C&5&0&[83,114)&110.906&270354\\
 A-C&0&7&[83,121)&113.917&232474
\end{array}
\]
For $C-A$ the upper bound $106$ holds even without $\mathsf S$.

\end{prop}
\begin{proof}
Lemma~\ref{orient:parity} separates the five rows without using
their counts. For $A>C$ use Theorems~\ref{dr18:cut}
and~\ref{os18:sum}, then Corollary~\ref{os18:projection}.
For $C>A$ use Proposition~\ref{gxi:shape} and Theorem~\ref{top17:cut},
then Proposition~\ref{gxi:counts} and Propositions~\ref{cs18:project}
and~\ref{cs18:low}. These give $c\ge87$ and $150952$ values.
The interval count includes
$7744+8696+8334=24774$ values with $c\ge106$.
Lemma~\ref{orient:band} removes these, giving $126178$.
\end{proof}

\subsection{Two Gaussian inequalities for five-full inputs}
The estimates at five and the parity test for the output use the
same two inequalities. We state the analytic input once so that
neither the residue exclusions nor the parity conclusions enter
the assumptions on the search.

Let $A>C>0$ be coprime and five-full, $J=A+\varepsilon C$ powerful,
$\varepsilon=\pm1$, $e=\mathbf1_{2\nmid J}$, $g=2^{1-e}$,
$P=4AC/g^2$, $N=J^2/g^2$, $R_*=N/P$, $h=\log_2 A$ and
$d=\log_2(A/C)$. Thus $p_*=\log_2P=2h-d+2e$ and
$n_*=\log_2N$. Write $x=\varepsilon A/C$ and $y=\varepsilon R_*$.

\begin{prop}[Gaussian comparisons and local charges]\label{g10:pair}
Use the forward and reverse Gaussian comparisons at the cuts
$(L,\alpha,\beta)=(2.999,1.13,2.83)$ and
$(2.9999,1.193,2.760)$ respectively, with the following
normalizations in bits. Put $t_+=.088577030$, $t_-=.126446215$.
For $R_*\ge Z$ in a forward row and for all $R_*$ in the
reverse rows the following inequalities hold under the single-mark comparison and the finite test used for nonrationality in \cite[Section~6]{fifthstudy}.
\begin{align*}
 t_+ n_* &< B_++24(1-.644029093)+D-E-b\log_2 5,\\
 t_- p_* &< (\log_2R_*)_++B_-+24(1-.638583277)+T
              +.416524524\,k\cdot 2.3219281.
\end{align*}
Here $b=1.69303$ and $k=10$ are the ordinary bounds at five.
The respective choices for $B_-$ are $13.472$, $12.699$, $11.968$ and $11.835$ on the successive
intervals separated by $4,64,256$, using the larger bound
at a shared endpoint. The charges in each row are upper
bounds on losses except for the saving $E$.
\[
\begin{array}{l|r|r|r|r|r}
 &Z&B_+&T&D&E\\\hline
 v_2(AC)=5&4096&11.439846&-6.1122&10.407444&0\\
 v_2(AC)\ge6&4096&11.439846&-9.1618&8.189037&0\\
 e=1,\ \exists p\colon p^3\mid J&1024&11.466316&-6.1122&10.407444&1.013\\
 v_2(J)=2&2048/3&11.477787&-4.69704&9.253554&0\\
 v_2(J)=3&256&11.516336&-4.69704&8.37082&0\\
 v_2(J)\ge4&256&11.516336&-4.69704&8.28134&0
\end{array}
\]
The forward real bound depends only on $Z$, so use any of the
displayed $(Z,B_+)$ for any applicable charge row. For the
local refinement below use the isolated forward score $d_0s_\kappa$
on four measured lifts of depth $d_0$ with logarithmic loss
$\delta=d_0/\kappa$, and the loss at most
$4\lambda(\delta-d_0/4)_+$ for the four unmeasured lifts.
Here $\lambda=(1/\alpha-1/\beta)/(1-1/L+1/\alpha-1/\beta)$
at the respective cuts. Use the logarithmic derivative and
tame rules of the local comparison.
\end{prop}
\begin{proof}
We use the individual Gaussian comparisons
\cite[Section~6, in particular (6.2), (6.7) and (6.8)]{fifthstudy},
with the spectral input \cite[Theorem~3.3]{ASH9} and the
finite $(6,6)$ test used to check nonrationality there.
These comparisons precede the specialization to fifth powers.
The marks are the fourth roots of $t$ or $t'=t/(t-1)$ with
\[
\begin{gathered}
 \iota^2=-1,\qquad a=3+4\iota,\qquad b_0=25/a,\\
 (v-1)^4(v-a)(v-b_0)=-256yv,\qquad
 t=-\frac{b_0(v-a)}{(a-b_0)v}.
\end{gathered}
\]
The chart of a lift $U$ is $T_0=\iota(1+U)/(1-U)$.
Write $\partial$ for the ordinary first coefficient and
$\mathcal L$ for its logarithmic version. We use $g_{i,k}$
for the normalized isolated integral at target height
$i(\log 2)/2$ and $s_k=2(g_{0,k}+g_{1,k})$ at the weights
of the indicated cover. For each of the two profiles put
\[
\begin{gathered}
 R=1-1/L+1/\alpha-1/\beta,\qquad Q_2=u+2v_0+w,\\
 u=\frac{1-1/\alpha}{2R},\qquad
 v_0=\frac{1/\alpha-2/\beta}{2R},\qquad
 w=\frac{1/\beta-1/L}R .
\end{gathered}
\]
Thus $u,v_0,w$ measure the patterns $12,22,21$ in upper
units. The real rows are the second interval table of
\cite[Section~6]{fifthstudy}. The use of $B_-$ does not
require $N>P$. The forward rows all have $N>P$.
We retain the lower rounding $1.69303$ at five.

\smallskip\noindent\emph{The odd-prime saving.}
For odd $J$, if $p^3\mid J$ with $p\ge7$, retain
$6(s_6-s_4)\log_2 7>1.013$ on the forward cover.
At five the gain in \cite[Lemma~6.6, last case]{fifthstudy}
is at least $3.407$, and $(3.407-1.69303)\log_2 5>1.013$.
For $p=3$ of order at least four use the ordinary weights
at six with derivative fraction $7/8$, obtaining
$8(s_8-s_4)\log_2 3>1.013$. At order three the four measured
lifts on the simple branches are unramified at three. The
coordinate is $3^6$ times an unramified unit and therefore
has integral logarithmic coefficient, since $6\mathcal L(3)$
is integral. The weights $.57,.48$ with derivative fraction
$31/32$ give $6(s_{32}-s_4)\log_2 3>1.013$.

\smallskip\noindent\emph{Forward at two.}
Here $m=v_2(N)$ and $n=v_2(P)$. The charges for $n=7$,
$n\ge8$ and $m=2$ follow from the first three formulas of
\cite[Lemma~6.4]{fifthstudy}. In the case $m\ge4$ we retain
the extra contribution from the four lifts near $t=1$ in
that proof. To avoid confusion with the ratio $x$ write $X_0$
for the local variable in \cite[(6.5)]{fifthstudy}.
Retain the
sixteen rows with total loss parameter $24$, and for $m\ge4$ the
four rows above the root of order $m-2$ in $X_0$, each with loss
parameter one. At the other root put $q_0=(t-1)/2^{m-2}$.
This is a unit of $\mathbb Q_2(\iota)$ with integral first coefficient.
Indeed substitute $X_0=-1+2^{m-2}X_1$ into
$X_0(X_0+1)z^4=(y/4)(1+2z)$, where $z=1+2\iota+4\iota X_0$.
Divide by $2^{m-2}$ to obtain a simple linear reduction in $X_1$.
All coefficients have integral first coefficient, including $y/2^m$.
Apply the integral rules to $q_0=-a X_1/(1+2z)$, with $a=3+4\iota$.

Set $\delta=\iota-1$ and normalize $\nu(2)=1$. The logarithmic rules give, modulo integral errors,
\[
 \mathcal L(\iota)\equiv\iota\mathcal L(2)=\iota/2.
\]
Indeed $\delta^2=-2\iota$ gives
$2\mathcal L(\delta)\equiv\mathcal L(2)+\mathcal L(\iota)$.
The error after replacing $\mathcal L(\delta)$ by
$\iota\mathcal L(\iota)/\delta$ has valuation at least $-1/2$
before multiplication by two, and $2\iota/\delta-1=-\iota$.

For $m=4$ write $U^2=1+2B$, $B^2+B=q_0$. Both choices of
square root are covered since the two $B$ are interchanged by
$B\mapsto-1-B$. They are units with integral first coefficient by simple
lifting. Put $s=U-1$, of valuation $1/2$, and
\[
 T_0=\iota(1+U)/(1-U)=-\iota(1+B+U)/B.
\]
Then $\nu(T_0-1)\ge1/2$. Modulo terms of valuation at least one,
$2\partial U\equiv B/U$, and thus
\[
 2\partial T_0\equiv-\frac{\iota}{B}\left(\iota(1+B+U)+B/U\right).
\]
The parentheses have valuation at least $3/4$. Indeed
$B^2+B\equiv1$ modulo valuation $1/2$ since $q_0$ is a Gaussian unit
at two. Hence $B^3\equiv1$ there. Also
$(s/\delta)^2=-(B-s)/\iota\equiv B\equiv B^4$ at this precision.
It follows that $\nu(s/\delta-B^2)\ge1/4$, by squaring the difference.
Modulo valuation one the parentheses are
$\delta B+(1-B)s$, whose leading coefficient after division by
$\delta$ vanishes modulo valuation $1/4$ since
$B+(1-B)B^2\equiv0$. This proves $\nu(\partial T_0)\ge-1/4$.

Lemma~\ref{prior17:pivot} at contact $1/2$ and loss $1/4$ on the four rows
therefore gives, after accounting for content four, a charge
relative to $m s_4$ satisfying
\[
 D_4=4s_4+29\lambda-20Q_2-4(3u/4+5v_0/4+w)-4<8.37082 .
\]

For even $m\ge6$, let $c=m-4$. Lift $U=1+2^c B$ by the normalized
fourth-power equation of \cite[Lemma~6.4]{fifthstudy}. Its reduction is linear and
$\partial B$ is integral by the result for $q_0$.
At the axis the vanishing coordinate is
$t_0=\iota 2^{c-1}B/(1+2^{c-1}B)$.
Hence $\mathcal L(t_0)\equiv(\iota+c-1)/2$ and
$\nu(\partial t_0)=c-3/2$ exactly. Rotation gives the other axis
up to sign and inversion of the chart. The diagonal coordinates
are, up to sign, $2t_0/(1\pm t_0)$, of depth $c$ and derivative
valuation $c-1$, since $(\iota+c)/2$ has valuation $-1$.
For $m=6$, Lemma~\ref{r6f:positive} at the two pairs of (depth, derivative valuation)
$(1,1/2),(2,1)$ with absolute weights $.41,.64$ gives per-row
scores above $.30924,.39999$, respectively. The pair integral uses
$12,22,21$ up to $2.999/2$ and the single lower double reading
from there to two. The script integrates each affine piece exactly
up to the enclosing logarithms. For $m\ge8$ use the weights at six
of \cite[Section~6]{fifthstudy}. The axes then have no deficit and the combined
diagonal deficit is at most $2/3$. Counting content five gives
charges relative to $ms_4$ bounded by
\begin{align*}
 D_6&\le6s_4+28\lambda-20Q_2-5-2(.30924+.39999)<8.26827,\\
 D_{\ge8}&\le5s_6+(28+2/3)\lambda-20Q_2-5-2g_{1,6}
             -8(s_6-s_4)<8.28134 .
\end{align*}
Here the dyadic excess has already been included.

For clarity, the weighted pair calculation just used integrates
$P_{ij}(w_0 z)/2$ of Lemma~\ref{r6f:positive} against
$dz/z^2$ for $1\le z<L/2$, then $N_2(w_0z;0,0)$ up to $2$.
Subtract the weight $w_0$ times the target height and divide by
$R$. We denote this result by $B(c,d_0,w_0,i)$ for contact
$c$, derivative valuation $d_0$ and target index $i$.
If $d_0\ge c$ one may set $d_0=c$ even without knowing its
exact value. Indeed $z_k$ in the lemma then vanishes and
$\min(e(y),d_0+t')=e(y)$ for every $t'\ge0$.

\smallskip\noindent\emph{Reverse at two.}
For even $J$ or $n=7$ use \cite[Lemma~6.5]{fifthstudy}.
It remains to justify $-9.1618$ uniformly for $n\ge8$.
For zero weight and derivative loss $0\le D\le1$, put
\[
 Q_0=u+v_0+w,\qquad
 S(D)=uD+v_0\big(\min(1,2D)+D\big)+w\min(1,2D)-\lambda D.
\]
Lemma~\ref{prior17:pivot} gives at least $S(D)$ at depth zero
and $Q_0$ at depth one with integral derivative.
At $D=4/5$ the zero-depth reading gains another $v_0/5$.
Only the pattern $22$ is involved. Take $D=4/5$ and
transport the lower slot to
zero. Write $\tau$ for the row coordinate,
$d=(-\nu(\partial\tau))_+\le D$, with $\nu(2)=1$.
Read the lower slot in full. The second pivot saves at least
$2(D-d)$ in upper units. On its kernel both Witt inputs $V,W$
satisfy $\nu(\theta V),\nu(\theta W)\ge d$ by the first
equation and the integrality of the lower quotient.
Hence both upper evaluations have valuation at least
$\min(1,2d)$, giving this saving at the first upper pivot.

If $d\le1/2$, the second upper pivot is integral. The
total saving is at least $2(D-d)+2d+D=3D$.
Suppose $d>1/2$. On the additional kernel of the first
upper reading, write
\[
 \varphi V+\langle\tau\rangle\varphi W=\xi B,\qquad
 B\in W(\mathcal O_{\C_2^\flat}),\qquad \xi=2-\langle2\rangle .
\]
In the tilt, the reductions of $V,W$ modulo two have
valuations at least $d$. Indeed, the sharp of the reduction
agrees with the evaluation modulo two and $d\le1$.
Frobenius doubles these valuations. Since $\xi$ reduces to
an element of valuation one, the reduction of $B$ has
valuation at least $2d-1$. This lies in $[0,1]$, so
$\nu(\theta B)\ge2d-1$. The other term of the second reading,
$(\partial\tau)\theta_1 W$, has valuation at least $1-d$.
The total saving is at least
\[
 2(D-d)+1+D+\min(2d-1,1-d).
\]
It is $3D$ up to $d=2/3$ and $3D+2-3d$ thereafter.
In both cases it is at least two, improving $1+D$ by $1/5$.

Use the two simple charts in the proof of
\cite[Lemma~6.5]{fifthstudy}. At $n=8$ they give integral
derivatives, with twelve rows of depth at least one at a
diagonal. This gives $8s_5-18-12Q_0<-10.7387$.
For $n=8+j$, $j>0$, the five sextic branches
of valuation $-j/5$ over the local field have tame
parameter of derivative loss $D_j=(1-j/5)_+$.
Of their twenty lifts, ten have integral derivative at a
diagonal of depth at least one. Use the zero-depth estimate
on the other ten. The remaining sextic branch gives two
rational lifts at the axes of depth $j$ and two at the
diagonals of depth $j+1$. An odd depth $l$ gives derivative
valuation $l-1$ and even depth gives at least $l$ by the
logarithmic rule. Use the following lower scores for these four
lifts, now at the reverse profile.
\[
 M_j=\begin{cases}
 2(B_1+B_2)&j=1,\\
 2(2g_{0,5}+B_3)&j=2,\\
 2(A_3+4g_{1,5})&j=3,\\
 js_5+2g_{1,5}&j\ge4.
 \end{cases}
\]
Here $B_1=B(1,0,.4,0)>.2351$ and $B_2=B(2,2,.91,1)>.4451$.
Both scores use joint readings. For $B_3$ and $A_3$ take
three times the isolated gain with derivative fraction $2/3$,
at the diagonal with weight $.414$ and at the axis with
weight $.532$, respectively. These give $B_3>.5288$ and
$A_3>.9661$. At depths four and above the ordinary derivative
fraction $4/5$ suffices. Including the content, the charge is at
most
\[
 (8+j)s_5-18-M_j
       -10\big(Q_0+S(D_j)+\mathbf1_{j=1}v_0/5\big).
\]
For $j=1,2,3,4$ and $j\ge5$ its upper roundings in millionths
are $-9163076$, $-9660615$, $-10053662$, $-10564565$ and $-10856346$,
respectively. The last expression is constant since the
linear terms in $j$ cancel. The routine \texttt{score} in
\path{local.py} splits all the affine minima and maxima
at rational crossings before integration. This concludes the
two local computations without the signed reflection rule.
\end{proof}

\begin{lem}[Splitting at a ratio]\label{g10:split}
Under Proposition~\ref{g10:pair}, on $R_*\le X$, $X\ge1$,
a reverse row with bound $B_-$ gives
\[
 h<\tfrac12\left(\frac{K+\log_2 X}{t_-}
       +\log_2(4X+2)-2e\right),
\]
where
\[
 K=B_-+24(1-.638583277)+T+.416524524\,k\cdot2.3219281 .
\]
On $R_*\ge Z$ a forward row gives
\[
 h<\frac{B_++24(1-.644029093)+D-E-b\log_2 5}{2t_+}
       +1-e+\log_2\frac{4Z}{4Z-1}.
\]
\end{lem}
\begin{proof}
Since $4R_*=2^d+2^{-d}+2\varepsilon$, we have $2^d<4X+2$
in the first range. In the second, $A\le J$ for a sum.
For a difference, $C/J=(J/A)/(4R_*)<1/(4Z)$, so
$A/J=1+C/J<4Z/(4Z-1)$. Substitute $p_*,n_*$.
\end{proof}

\subsection{The refinement modulo twenty-five}
We isolate the local calculation behind the three classes
discarded by the signed sieve.
\begin{prop}\label{lg16:main}
Under Proposition~\ref{g10:pair}, if $5\nmid AC$ and
$x\equiv1,2$ or $13\pmod {25}$, then
\[
\begin{array}{c|r}
 & h<\\\hline
 v_2(AC)=5&128.934\\
 v_2(AC)\ge6&116.695\\
 J\text{ even}&123.704
\end{array}
\]
\end{prop}
\begin{proof}
We check the two replacements $k=6$ and $b=3.26287$.
Take $\iota^2=-1$ with $\iota\equiv2\bmod5$, $a=3+4\iota$,
$b_0=25/a$ and $\nu(5)=1$. The sextic equation and its two
parameters are
\[
 (v-1)^4(v-a)(v-b_0)=-256yv,\qquad
 t=-\frac{b_0(v-a)}{(a-b_0)v},\qquad t'=\frac{t}{t-1}.
\]
Conjugation replaces $t$ by $1-t$ and $t'$ by its inverse.
Use the unit chart after inversion when necessary.
The identity $y=(x+1)^2/(4x)$ gives $y\equiv23\bmod25$
for $x\equiv2,13$. For $x\equiv1$ we have $j=\nu(1-y)\ge4$.
Write $\mathcal L$ for the logarithmic first coefficient
and $\partial$ for the ordinary one.

Suppose first $y\equiv23$. Reduction gives one simple root at
zero and five roots at three, counted with multiplicity.
The simple root is unramified with $\nu(v)=\nu(v-b_0)=2$
by comparing the two sides of the sextic equation. For the remaining roots write
$w=v-3$. Direct expansion gives
\[
 w^5(8+w)=-5D_1(w),\qquad
 D_1(w)=8w^4+32w^3+80w^2+
       \frac{512+256y}{5}w+\frac{256+768y}{5}.
\]
In particular $D_1(0)\equiv4$, $D_1'(0)\equiv0$ modulo five,
so $D_1(w)$ is a unit and $\nu(w)=1/5$.
The logarithmic rule for products and the ordinary rule on the
two units give, modulo integral errors,
\[
 M\partial w\equiv\mathcal L(5),\qquad
 M=\frac5w+\frac1{8+w}-\frac{D_1'(w)}{D_1(w)} .
\]
Indeed the coefficients of $D_1$ are rational integral at five,
so their ordinary first coefficients are integral. The factor
$5/w$ comes from $5\mathcal L(w)$, with no division of an
ordinary sum error by $w$. Now $\nu(M-2)\ge1/5$, since
$1/8\equiv2$ modulo five. In particular $M$ is a unit. Using
$b_0=25/a$ and differentiating the unit factors in $t$ gives
\[
 \mathcal L(t)\equiv
 \left(2+\frac{a}{v(v-a)M}\right)\mathcal L(5)
 \pmod {\mathcal O_{\mathbb C_5}}.
\]
The coefficient in parentheses has valuation at least $1/5$.
Indeed modulo the ideal of elements of valuation at least $1/5$
one can substitute $a=1$, $v=3$, $M=2$, and $2+1/12=25/12$.
As $\nu(\mathcal L(5))\ge-1$, this proves the first bound.

For the second case the identity
$H(v)^2=256v(1-y)$ with $H(v)=v^3-5v^2+15v+5$ gives
$\nu(v)=1/3$ and $\nu(H(v)/5)=j/2-5/6\ge7/6$.
Indeed the equation for $H$ first forces $v$ integral
by comparison of its leading term, and then $\nu(v)=1/3$
by balancing $v^3$ and $5$. The ramification index is divisible
by three and at most six, hence tame.
In an unramified enlargement choose $\pi^3=5$ by tameness. Set $u=v/\pi$. The unit $u$ satisfies
\[
 u^3=-1-3v+v^2+H(v)/5 .
\]
By the tame estimates of Proposition~\ref{g10:pair},
$\nu(\partial v)\ge-2/3$ and $\partial(H(v)/5)$ is integral.
Thus $\nu(\partial u)\ge-2/3$ by differentiating this integral
identity and dividing by $3u^2$. Finally
\[
 t=\pi^5\frac{1-v/a}{(a-b_0)u}.
\]
The unit factor has ordinary first coefficient of valuation at
least $-2/3$ and $5\mathcal L(\pi)$ is integral. This proves
the second bound.

In either case the positive depths $d_0$ sum to ten.
The loss fractions are $4/5$ at depth two and $2/3$ at depth
$5/3$, so $d_0/\delta=5/2$. Since $1-t$ is then a unit,
the logarithmic estimate transfers to $t'$. The unmeasured
loss in units of $\lambda$ is $20(4/5-1/2)=6$ or
$24(2/3-5/12)=6$. Both embeddings in the reverse comparison
therefore permit $k=6$. At the forward cuts use weights
$.52081,.38770$. The two isolated integrals, twice their sum
after subtracting the weighted target heights and dividing by
the profile mass, give $s_{5/2}>.91878382$. Thus the average
forward gain is at least $5s_{5/2}-3\lambda>3.26287$.
The integral and the row comparisons can be checked in
\path{new16/large/verify.py}.

Apply Lemma~\ref{g10:split} at $Z=1024,256,256$ in order,
with zero extra saving and with the even-output charge
$D=9.253554$ covering all three even rows. Split the reverse
range at $4,64,256$ whenever they lie below $Z$. The maxima
of the reverse and forward bounds in each column are below
the displayed ceilings, as verified in \path{ceilings.py}.
\end{proof}

\section{Projection estimates for seven-full terms}\label{auxv}
The first projection uses three comparisons on the same pair.
We separate their analytic inputs from the finite test at the
upper endpoint. In particular the lists below will be deduced
from inequalities before any search over the fourth-power base.

Take positive coprime $A>C$, fourth-full and seven-full respectively,
both odd, and suppose $J=A+\sigma C$ is powerful. Here
$\sigma=\pm1$, $\epsilon=(1+\sigma)/2$, $a=\log_2 A$,
$c=\log_2 C$ and $u=a-c$. Write
\[
 x=\prod_{p^4\Vert A}p,\qquad W=A/x^4,\qquad
 y=\prod_{\substack{p^7\Vert C\\p\ne7}}p,\qquad w=C/y^7 .
\]
Thus $x,y$ are squarefree, $(W,x)=(w,y)=1$ and
$W+\sigma C\equiv0\pmod4$ since $4\mid J$.

\paragraph{Analytic inputs}
For the projection restrict to odd inputs with $A>C$ and
$a\ge85$. Lemma~\ref{seven:floor} below justifies this restriction
independently of the projection. Use the comparisons and local rules of
Section~\ref{sec:input} on the direct and reciprocal dihedral and
Gaussian frames for the profiles specified below.
The direct dihedral parameter has modulus greater than one,
so the mark test follows from \eqref{dh:fibre}. The direct
Gaussian test is the inversion argument in
Section~\ref{sec:fourfold}. For all four frames the primitive
targets have nonnegative heights. Apply \cite[(3.8)]{ASH9}
as in Section~\ref{sec:frames} with the profile fixed at
every embedding of a mark. The reciprocal
Gaussian inequality is \eqref{r6l:inverse} with $k=7$.
Only the rows marked $S$ use the averaged rule of
Theorem~\ref{sg15:rule}. For the reciprocal sum the local argument of
Lemma~\ref{v8:recip} excludes rational marks because $C$ is odd.
For the reciprocal difference the negative parameters exclude
real lines. In the reciprocal Gaussian calculation a rational
mark would force $C=4h^2l^2$ as in the proof of
Theorem~\ref{r6l:frame}, again impossible by parity.
Thus these nonrationality checks on the odd domain require
neither the order-three result nor a separate symmetric exclusion.

\subsection{Three comparisons with odd inputs}
We give the normalizations because a seventh order at the prime
seven has a different cost from the same order at most other
primes. For $t>0$ use the largest real roots
\[
 H_\epsilon(t)^3-3t^{1/3}H_\epsilon(t)=2\sqrt{1+\epsilon t},
 \qquad G(t)^3-3G(t)=2\sqrt t.
\]
Set $L_\epsilon(v)=6\log_2(2G(4\cdot2^v+2\epsilon)/4.5366)$.
Use $P(W)$ for the sum of the direct costs in
Section~\ref{oc13:sec} over the complete prime powers in $W$,
including $\tau_A$ at three. Define $E(C)$ by adding
$\beta_e\log_2 3$ at $3^e\Vert C$ and $e\kappa_e\log_2 p$
at $p^e\Vert C$, $p\ge5$, where
\[
 \beta_7=.387,\quad\beta_8=.848,\quad\beta_9=1.090,\quad
 \beta_e=1.279\quad(e\ge10) .
\]
For $\kappa_e$ use the row indexed by the largest $k\le e$,
taking $k=14$ also for $p=e=7$. The last two rows of weights
are used to verify these choices by integration.
\[
\begin{array}{c|rrrrrr}
 k&7&8&9&10&12&14\\\hline
 \kappa_e&0&.03468&.05858&.07558&.09759&.11080\\
 z_0&.414&.418&.421&.423&.425&.427\\
 z_1&.306&.317&.320&.321&.323&.324
\end{array}
\]
\begin{lem}[Comparisons for the odd projection]\label{aux7}
Under the preceding inputs one has
\begin{align*}
 .036509a+P(W)&<2.12610+6\log_2 H_\epsilon(2^{-u}),\\
 .232274c+E(C)&<M+L_\epsilon(u),
\end{align*}
where $M=21.12578$, or $15.82841$ for a sum with $S$.
With $q=.42359/7$ and $\Psi$ as in \eqref{gauss:interval},
\begin{equation}\label{r6rev:coupled}
 (.08582-q)a+.04114\log_2 W+q\log_2 w
 < 3.199+\Psi(2^{-u})-qu.
\end{equation}
\end{lem}
\begin{proof}
For the direct inequality take the profile of
Proposition~\ref{hh10:forward}. Cubing the two real expressions
there gives $6\log_2 H_\epsilon$ for the correction.
Before rounding, the direct rate exceeds $1.036509$ and
the constant $12\Phi/\log2+(3+B_3^*)\log_2 3-6(H-2kS_0)/R$
is below $2.12610$. Keep the higher-order charges of
Section~\ref{oc13:sec}. The pole requires only order six,
so increasing its threshold to seven preserves these estimates.

For the reciprocal inequality write $f=\sqrt A$, $g=\sqrt J$,
$Y=-(f+g)/(f-g)$. Take $Y$ and $1/Y$ in \eqref{dh:fibre}.
Here $(f+g)(f-g)=-\sigma C$. In the coordinate $T=U^6$ the
product with these leading coefficients is
\[
 -\sigma C(T-1)^4-8(A+J)T(T-1)^2-16\sigma CT^2 .
\]
It has content one since $C$ is odd and $(A,C)=1$.
Hence summing the single-mark comparisons as in
\eqref{dh:ash} costs $c+6\log_2 3+24\Phi/\log2$
before the root factors and local corrections. Indeed the two
leading coefficients contribute $\log_2|(f+g)(f-g)|=c$,
with no finite content subtraction.

Put $t=A/C$. If the larger root modulus of $T+1/T=2-4Y$
is $r$, the real factor before taking $6\log_2$ is
$r^{1/6}+r^{-1/6}=G((r+r^{-1}+2)/4)$.
For a sum the two factors multiply to
$2G((\sqrt t+\sqrt{t+1})^2)\le2G(4t+2)$.
For a difference the two arguments are $1+B,1+1/B$,
$B=(\sqrt t+\sqrt{t-1})^2$, of product $4t$.
Since $d\log G/d\log t=(G^2-3)/(6(G^2-1))$ is increasing,
convexity on $[0,\log(4t)]$ bounds the product by
$G(1)G(4t)=2G(4t)$.

Use $(L,\alpha,b,w_0,w_1)=(4.7,1.334,3.99,.414,.306)$
and $R,\lambda,Q_3,g_i,s(k,w,v)$ from Section~\ref{oc13:sec}.
At odd $p\mid C$, the root $g/f$ of $1+\sigma C/A$ is
locally rational by simple lifting. The valuations of the
two parameters are $e,-e$ for $e=v_p(C)$. For $p\ge5$
the pole costs nothing and the measured depth is $e/2$.
The derivative bound $e/2-1$ permits any $k\le e$.
When $p=e=7$, the logarithmic coefficient of the rational
parameter is integral and the local multiplier at a double
zero is a unit. This permits $k=14$. With
$s=s(7,w_0,w_1)>1.232274$ the table gives
$s(k,z_0,z_1)\ge s+\kappa_e$.

Off $C$ at an odd prime both $f\pm g$ are units, with integral
derivatives since positive radicand orders are at least two.
The only additional positive depth for $1-Y$ is $v_p(A)/2\ge2$,
so its square root also has integral derivative. This gives
no loss for $p\ge5$. At three use the translated chart of
Proposition~\ref{dh:prop}. The passive cost is at most
$b_3=6\lambda-12Q_3$ per fibre, also for the pole if $3\mid C$.
On the measured side at $3^e\Vert C$, $e\ge7$, use the six
contacts of each depth $(e-3+2i)/2$ for $i=0,1$, derivative
valuation at least depth minus one and content gain three.
Writing $g_i(k)=g_i(k,w_i)$, the saving over $es-2b_3$
in local units is at least
\[
 3\big((e-3)g_0(\min(e-3,7))+(e-1)g_1(\min(e-1,7))\big)
 +3-es+b_3 .
\]
The coefficient of $e$ vanishes from $e=10$ onward.
At $7,8,9,10$ this gives the respective lower bounds $\beta_e$.

At two the two units $f\pm g$ have derivative valuation
at least $-1$. For either parameter $Y$ we have
$\nu(1-Y)=1$, $\nu(1+Y)=1+v_2(J)/2\ge2$ and
$\nu(\partial Y)\ge0$ by $1-Y=2f/(f-g)$ or its conjugate.
In $U^3=\sqrt{1-Y}+\sqrt{-Y}$ the first summand has
order $1/2$ and derivative valuation at least $-3/2$,
the second differs from one by order at least one and has
derivative valuation at least $-1$. Thus the short target
has contact $1/2$ and the loss parameter $D=3/2$ suffices.

The ternary passive bound used above follows by splitting the
paired slots at $b/3,\alpha$. For a translated coordinate of
depth at least $1/2$ with derivative valuation at least $-1/2$,
Lemma~\ref{prior17:pivot} saves $1,1/2,1$ in upper units on
$12,11,21$, integrating to $RQ_3$.
At two the cuts $L/4,\alpha,b/2$ give $121,12,22,21$.
The zero-weight saving per mark is
$Q_2=(1/2-1/L+1/(2\alpha)-1/b)/R$ by Lemma~\ref{hot19:pair}.
Give the short target weight $1/8$ and let $z=t/8$ in the
lower slot $1\le t<2$. For a double slot of shift $z'$,
write $r=\max(-z',-\nu(\partial T'))$ for the short
coordinate $T'$. With $r\le D$, the proof of Lemma~\ref{r6f:short}
gives $S_{12}\ge z+1-D$, $S_{21}\ge z+1-2D$.
For $22$ its concave bound has endpoint values $1/2+z$ and
$2-3D$. For $121$ the last unshifted pivot is at least one
by the first-kernel congruence. If $r\le1/2$ the sum is at
least one. Otherwise both middle evaluations have valuation
above $1/2$ by \eqref{d18:k}, so the last pivot before
shifting is at least $3/2$ since $4z\ge1/2$.
Thus $S_{121}\ge7/4-D$. The gains over zero weight in
second-slot units are at least $1/4,z,0,z$, respectively.
Integration against $dt/(2t^2)$, less the short flag cost,
gives a total gain
\[
 \delta=\frac{24}{R}\left(\frac{1-4/L}{8}
 +\frac{\log(4\alpha/L)+\log(4/b)}{16}-\frac{S_0}{8}\right).
\]
Consequently the constant before outward rounding is bounded by
\[
 24\Phi/\log 2+(6+2b_3)\log_2 3+6\log_2(4.5366)
 +24(3\lambda/2-Q_2)-\delta-\mathcal U,
\]
where $\mathcal U=0$ except for the reflected sum. There
$\mathcal U=12D_+/(R\log2)$ by Lemma~\ref{v8:recip}
and Theorem~\ref{sg15:rule}. Evaluation gives the two values
of $M$ stated above as strict upper bounds.

For the direct Gaussian frame in Section~\ref{sec:fourfold}
choose the parameters
\[
 (L,\alpha,b,w_0,w_1)=(2.999,1.183,2.813,.545,.458).
\]
Since $1<\alpha<b/2<L/2<3/2$, the dyadic partition persists.
In the notation of that section the integrals give
\[
 s_4>1.08582,\quad s_5-s_4>.04114,\quad\lambda<.42359,
 \quad 4+8\Phi/\log2+14\lambda-8Q<3.199.
\]
At an odd pole with $p^e\Vert C$, each branch has depth
$e/8$ from $C/(\pm A)=U^8/(4(U^4-1))$. The logarithmic
multiplier $8-4U^4/(U^4-1)$ is a unit. Hence the derivative
valuation is at least $e/8-1$ and at least $e/8$ if $p\mid e$.
The eight branches lose at most $(8-e)_+\lambda\log_2 p$,
with zero loss if $p\mid e$. Thus the full loss is at most
$.42359\log_2 y$. Retaining the gain on the complete orders in
$W$ gives \eqref{r6rev:coupled} because $7\log_2 y=c-\log_2 w$.
In particular $\log_2 w=H_8+7\one_{v_7(C)=7}\log_2 7$,
where $H_8$ is the mass in \eqref{r6l:inverse}.
\end{proof}

\subsection{Matching the profiles at the upper endpoint}
The preceding lemma keeps the individual prime costs. For
the first outer rectangle it is more efficient to choose the
two profiles together and discard the nonnegative corrections.
Write $m=v_2(A)$, $n=v_2(C)$.
\begin{prop}\label{sv14:odd}
For $m=n=0$ and $a\ge85$ retain the comparison and local rules of
Proposition~\ref{hh10:forward} and Lemma~\ref{aux7} for
the weights and intervals below. Then the following bounds
hold strictly. Only the last row uses mixed reflection for
the reciprocal comparison.
\[
\begin{array}{c|r|rr}
  J&i&a<&c<\\\hline
 A-C&618443&129.29&119.85\\
 A+C&618791&129.32&119.88\\
 A+C\ \text{with }S&812231&121.32&108.93
\end{array}
\]
\end{prop}
\begin{proof}
Use two choices of profiles, I for both unsigned rows and II
for the last row. Write $(\alpha,w_0,w_1,k)$ for the forward
parameters of Proposition~\ref{hh10:forward} with $L_0=5$.
The last three entries are the multipliers at prime order
four and the absolute short weight at two. In the reverse
direction take $(L,\alpha,b,w_0,w_1)$ as in
Lemma~\ref{aux7}, measuring order seven.
{\footnotesize\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{c|rrrr|rrrrr}
 &\multicolumn{4}{c|}{\text{Forward}}&
 \multicolumn{5}{c}{\text{Reverse}}\\
 \mathrm I&1.13726&.37145&.28224&.13798&
 4.646&1.33334&3.99999&.41436&.30841\\
 \mathrm {II}&1.14279&.37100&.28190&.13764&
 4.796&1.33334&3.99999&.41107&.30351
\end{array}
\]}
In the forward direction $1<\alpha<5/4<1/(4k)<2$.
The three dyadic patterns and the split of their last
integral therefore persist. At odd primes use the order-four
weights throughout by monotonicity of the derivative bound.
At three repeat the four deficit formulas in the proof of
Proposition~\ref{hh10:forward}, replacing $.372,.2825$ by
$w_0,w_1$ wherever they occur, and retaining the other
multipliers. For orders $4,5,6,\ge7$ respectively the
savings in bits exceed $.189,.527,1.404,1.963$ on both
profiles. In the reverse calculation $1<L/4<\alpha<b/2<2$
and $1<b/3<\alpha<L/3$. Use the same short weight $1/8$.
At three the four lower bounds for the excess, before
multiplication by $\log_2 3$, all exceed $.35$.

Discarding those savings, the two bounds in the proof of
Lemma~\ref{aux7} hold with the
following slopes and constants. Here $\rho_f$ replaces
$.036509$, and $\rho_r$ replaces $.232274$.
\[
\begin{array}{c|rrrr}
 &\rho_f&V&\rho_r&M\\\hline
 \mathrm I&.0363439&2.104259&.2330221&21.200145\\
 \mathrm {II}&.0360513&2.067710&.2313470&15.700631
\end{array}
\]
The rational integrations in \texttt{forward.py} and
\texttt{retune.py} round slopes down and constants up.
For II, $M$ includes the saving $12D_+/(R\log2)>5.336486$.
For any row put
\[
 X(v)=v+(M+L_\epsilon(v))/\rho_r,\qquad
 Y(v)=(V+6\log_2 H_\epsilon(2^{-v}))/\rho_f.
\]
Since $X(v)-v$ increases and $Y(v)$ decreases, the inequalities
$a<X(u)$ and $a<Y(u)$ give at $v=i/65536$
\[
 a<\max(X(v),Y(v)),\qquad c<\max(X(v),Y(v))-v.
\]
Indeed $u\le v$ permits the reciprocal estimate on $c$
and $u\ge v$ the direct estimate on $a$. Evaluation gives
the three rows.
\end{proof}

\subsection{Projecting to the smaller input}
We first allow both signs in the same list. Its construction
needs only the weaker real factors of the sum.
\begin{prop}\label{sv14:project}
Under the preceding analytic inputs $C\ge569^7>2^{64}$.
Each sign is covered by the same list of $105843$ possible
values of $C$, with $875$ distinct values of $w$.
\end{prop}
\begin{proof}
With $q=.42359/7$, Lemma~\ref{aux7} implies
\[
 (.08582-q)c+.08582u+q\log_2 w<3.199+\Psi(2^{-u}).
\]
Since $(.08582-q)85+30q>3.199+\Psi(2^{-30})$,
one has $0<u<30$. Therefore $55<c<120$ by
Proposition~\ref{sv14:odd}.

We can exclude $y=1$ without an eight-full exclusion theorem.
For $A/C\ge4$ the Gaussian estimate would imply
$.08582\cdot85<3.199+\Psi(1/4)<7.25$, which is impossible.
For $A/C<4$ we have $c>83$. Since only $7^7$ could have
exact seventh order, $H_8\ge c-7\log_2 7>63$. But
\eqref{r6l:inverse} at $k=7$ then gives
\[
 .05410\cdot83+.03469\cdot63<.480+\log_2 f(4)<6.65,
\]
whereas the left side exceeds $6.67$. Thus $y>1$.

Use $i=\lfloor8c\rfloor$, $j=\lfloor8u\rfloor$.
Generate odd seven-full integers below $2^{120}$ with
primes through $150000$ in increasing order, since $150000^7>2^{120}$.
At each chosen prime allow every exponent from seven until the
product reaches the cutoff. Unique factorization visits each
integer once. In the forward
and reverse comparisons of Lemma~\ref{aux7}
take the right sides for the sum at $j/8$ and $(j+1)/8$,
respectively, with $V=2.12610$ and $M=21.12578$.
Use $.036509(i+j)/8$ and $.232274i/8+E$ on the left,
retaining the odd-prime costs in $E$. In the displayed
Gaussian inequality replace $u,c$ by $j/8,i/8$.
Use lower logarithms of primes rounded down on the grid
$1/1024$ using the bit length of $p^{1024}$. In the three
tests first transfer the linear cost in $j$ to the right,
round that side up in millionths, then round the left down. In the reverse test round the height term and the excess separately.

The first admissible $j$ for the reverse comparison with
$i+j\ge679$ is the most favourable for the other two tests.
Discard $j\ge240$. This covers $105844$ values with smallest
$C=569^7=19310159666381286089$. Deleting the sole entry
with $y=1$ by the preceding argument
gives the claimed counts. The script \texttt{project.py}
checks this projection and writes the list in
\texttt{projection.csv.gz}. The list is a necessary restriction
only on the smaller input.
\end{proof}

\subsection{Separating the two signs before solving for the fourth-power base}
\label{sv14:joint}
A prime with an order above four forces a positive cost in
two of the comparisons. We first use separate minima.
\begin{prop}\label{sv14:refined}
Retain the hypotheses of Proposition~\ref{sv14:project}, the
local readings of Section~\ref{oc13:sec} on the direct cover
and the comparisons of Lemma~\ref{aux7}.
The following are upper bounds for the number of distinct $C$.
The middle column after the total counts the entries of the
retained list for which $A=x^4$ with $x$ squarefree is required.
The final column bounds $a=\log_2 A$ strictly whenever $A$ has
a prime of order above four.
\[
\begin{array}{c|rrr|r}
 J&\text{total}&\text{forced fourth power}&\text{other}&a<\\\hline
 A-C&86837&18403&68434&117.15\\
 A+C&87129&18264&68865&117.28\\
 A+C\ \text{with }S&24290&9294&14996&105.72
\end{array}
\]
The union of the first two lists has $105315$ entries.
\end{prop}
\begin{proof}
If $W=\prod_{v_p(A)\ge5}p^{v_p(A)}>1$, two independent
charges are available. In the Gaussian inequality retain
$.04114\log_2 W>.326$. In the direct inequality retain $.8859$.
Indeed at three the price of an order at least five is at
least $1.400$ by the direct ternary table of
Section~\ref{oc13:sec}. This table uses the order of the
parameter $\pm A/C$ at three. The two sign choices have
the same depths at the two types of targets, and the pivot
bounds use only those depths, the derivative estimates and
the common profile. At five an exact fifth order costs at
least $5(.15656)\log_2 5$, and otherwise use
$6(.09109)\log_2 5$. At every larger prime even the cost
$5(.06313)\log_2 7$ suffices. These local estimates on $A$
are unchanged by replacing the lower threshold on $C$ by
seven. No optional residue savings are used.

Apply Lemma~\ref{aux7} with
$V=1.24020$. Use $M=21.12578$ in the first two rows
and $M=15.82841$ in the last. The cuts at $u=i/65536$ with
\[
\begin{array}{r|rr}
 i&a<&c<\\\hline
 452345&117.15&110.25\\
 453744&117.28&110.36\\
 607341&105.72&96.46
\end{array}
\]
give the final column by the opposing monotonicities in
that proposition. If $W=1$, every prime of $A$ has order
exactly four. Consequently $A\equiv1\bmod4$ and $4\mid J$
fixes the sign from $C\bmod4$.

For the count, start with the list from
Proposition~\ref{sv14:project}. Put $i=\lfloor128c\rfloor$,
$v=\lfloor128\log_2 w\rfloor$ and $j=\lfloor16u\rfloor$.
Use the sign of the row and the reverse comparison without
its nonnegative prime corrections. The right side is rounded
up at $(j+1)/16$, after subtracting $M$, in millionths.
The first admissible $j$ for this test with
$j\ge\lfloor(85\cdot128-i-1)/8\rfloor$ and $j\ge0$
is again most favourable for the two remaining comparisons.
In fact $c<(i+1)/128$ and $c+u\ge85$ imply this lower
bound. We can discard $j\ge480$ as before. Use $i/128$,
$v/128$ and $j/16$ on the left and $j/16$ in both decreasing
functions on the right. In the Gaussian test the rounded
left side after moving the linear term in $u$ to the right
and before adding the extra charge is
\[
 \left\lfloor\frac{177150i+423590v}{7\cdot128}\right\rfloor
\]
in millionths. Use the same directed rounding for the direct
test. Intersect with the two caps from Proposition~\ref{sv14:odd},
and, for $W>1$, also the corresponding two caps just proved.
Test the $c$ caps by raising $C$ to the hundredth power and
use $(i+8j)/128$ as a lower bound on $a$.

The file \texttt{sevenplus/refine.py} performs these comparisons.
It retains an entry as type 2 if the more expensive test passes,
and otherwise as type 1 only if the cheaper test passes with
the required sign. Type 0 means excluded. The three flags
are stored in \texttt{refined.csv.gz}. No test here implies
the existence of $x$ or of a partner $A$.
\end{proof}

\subsection{Requiring the same prime in the two inequalities}
A second pass couples those minima and restores the local
terms on the seven-full side.
\begin{prop}\label{sv14:coherent}
Under the assumptions of Proposition~\ref{sv14:refined}, retaining
also the reverse corrections of Lemma~\ref{aux7},
the following counts suffice before solving for the base of $A$.
\[
\begin{array}{c|rrr|r}
 J&\text{total}&\text{forced fourth power}&\text{other}&\#w\\\hline
 A-C&76210&32070&44140&716\\
 A+C&76628&32120&44508&776\\
 A+C\ \text{with }S&15997&9150&6847&76
\end{array}
\]
The first two lists have $48603$ common entries and $104235$
in their union, with $850$ distinct multipliers $w$.
\end{prop}

\begin{proof}
Keep the preceding discretization, replacing the lower left
side of the reverse test by $.232274 i/128+E$ with each term
rounded down separately in millionths. For $E$ use the prime
costs in Lemma~\ref{aux7}, with each $\log_2p$
rounded down to a multiple of $1/1024$. The nonzero costs come
from $w$ and, when $3\mid y$, from the exact seventh order at
three. This may increase the first admissible $j$. We retain
the earlier independent height restrictions.

For $W>1$ the separate minima used before may come from
different primes. Let $(P,Q)$ be the simultaneous direct and
Gaussian costs on $W$. Test a list of lower bounds for this pair.
If two distinct primes divide $W$, one may use
$(1.7718,.20570\log_2 15)$ by the preceding proof. If $W=p^e$,
then $p\nmid C$ and $p^e\equiv A\bmod4$. This residue is $C$
for the difference and $-C$ for the sum. Use the following pairs
of lower bounds, with $Q=.04114 k\log_2 p$ in each row.
\[
\begin{array}{c|c|r|l}
p&e&k&P\\\hline
3&\text{odd}&5&1.400\\
3&\text{even}&6&2.521\\
5&5&5&.78280\log_2 5\\
5&\ge6&6&.54654\log_2 5\\
7,11,13&\text{odd}&5&.31565\log_2p\\
7,11,13&\text{even}&6&.54654\log_2p
\end{array}
\]
Here $k$ is a lower bound on $e$. Retain only rows consistent
with the residue, allowing both rows at five for residue one.
The table follows from the direct local estimates in
Section~\ref{oc13:sec}. For $p\ge17$ use the odd-order cost
in the penultimate row with $p$ replaced by $17$ if the
required residue is one, and $19$ if it is three. These
are lower bounds also at higher order. For each row round
logarithms down as above and costs down to millionths.

Type 2 must pass both inequalities for at least one and the
same pair. A failed type 2 test still allows type 1 when the
residue is one and the new tests pass with $P=Q=0$.
For the retained type 2 entries it remains possible that a
fourth power could also work. The computation is in
\texttt{sevenplus/coherent.py}. The file \texttt{coherent.csv.gz}
uses the two inputs $C,w$ followed by the three types in table
order. Its entries are necessary candidates only.
\end{proof}

The remaining calculation uses a short list of possible
factors of the odd part of the output. Its size does not depend
on the projection.
\begin{lem}[Smaller-factor test]\label{sv14:factors}
After removing the entire two-part of a powerful integer and
stripping the odd primes through $127$, let the remainder be
$N<2^B$. Then $N=v^3z^2$ with $v,z$ coprime to the primes
through $127$ and $\min(v,z)^5<2^B$. The number of possible
smaller factors is $90557$ for $B=98$ and $5789596$ for $B=128$.
\end{lem}
\begin{proof}
Place one copy of each prime of odd order in $v$ and take
$z=\sqrt{N/v^3}$. The odd orders are at least three. Sieve
the positive integers $d$ with $d^5<2^B$ by primes through
$127$, including $1$ in the result. This gives the two counts.
For $v\le z$, the quadratic characters of $N$ at the odd
sieving primes are those of $v$. For $z\le v$, the cubic
characters at the primes congruent to one modulo three are
those of $z^2$. Thus either lookup can be used in its
respective case, with exact divisibility and a square or
cube test on the quotient. Any prime stripped to exact
order one before these lookups already rules out powerfulness.
The order of two must be checked on the original output.
\end{proof}

\subsection{Testing the upper bands after division by four}
The host calculations recover the three search rectangles and
their input digests. For the next theorem we take the reported
absence of powerful outputs in those rectangles as a finite
input. Recounting the domains alone does not verify that input.
\begin{thm}\label{sv14:corner}
Under the hypotheses of Propositions~\ref{sv14:odd}
and~\ref{sv14:coherent} and the finite tests below, both
signs at $(2,4,7)$ require $85\le a<129.125$. With $S$
the sum requires $85\le a<121$.
\end{thm}

\begin{proof}
Let $T$ be the claimed upper limit and assume $a\ge T$.
Use the forward profile I for the first two rows and II for
the last. If $u\ge i/65536$ the forward inequality gives the
third numerical column as a strict upper bound for $a$.
This contradicts $a\ge T$. Thus $c>T-i/65536$.
{\footnotesize\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{@{}c|rrrr|cc@{}}
J&T&i&a<&i_0&\text{band for }c&\text{band for }a\\\hline
 A-C&129.125&622200&129.075&605000&[119.63,119.85)&[129.125,129.29)\\
 A+C&129.125&622200&129.123&605000&[119.63,119.88)&[129.125,129.32)\\
 A+C\text{ with }S&121&825000&120.948&791000&[108.40,108.93)&[121,121.32)
\end{array}
\]}
In each row $u>i_0/65536$ follows from $a\ge T$ and the
previous upper bound on $c$. The forward cost available at
three is therefore at most
\[
 V+6\log_2 H_\epsilon(2^{-i_0/65536})-\rho_f T <.040.
\]
This excludes $3\mid A$ by the savings of
Proposition~\ref{sv14:odd}. All these numerical inequalities
are checked by \texttt{corner/bounds.py}.

In the three bands for $c$ the lists of
Proposition~\ref{sv14:coherent} have $410,465,331$ entries
respectively, all of type 1 with $w=1$ and $3\nmid C$.
Thus $A=x^4$, $C=y^7$, with both bases squarefree,
$(x,6)=(y,42)=1$ and $y\equiv1,-1,-1\bmod4$, respectively.
Enumerate the two bases independently by integer roots and a
sieve by prime squares. The counts are reproduced by M\"obius
inversion, and the list of $y^7$ is compared directly with
the retained entries. The products include pairs with a
common divisor.

The first two rows have $x>2^{32}$. Set $b=(x^2-1)/2$
and calculate on the device
\[
 \frac{x^4\pm y^7}{4}=b^2+b+\frac{1\pm y^7}{4}.
\]
The value $b=\lfloor x/2\rfloor(x+1)$ fits in an unsigned
word since $x\le5398831334$. The right side is positive
and below $2^{128}$ by the interval endpoints. Two-word
arithmetic modulo $2^{128}$ thus gives the exact integer
even for the negative offset. Remove its entire two-part
without rejecting order one, since the original order is at
least two. At odd primes use the test of
Lemma~\ref{sv14:factors} with $5789596$ possible smaller
factors below $2^{128/5}$ coprime to the primes through $127$.
The host checks the returned pairs by exact division and roots.

For a control take the $32$ odd $x$ from $5300000001$
through $5300000063$. For each sign use a second list
$C=2z^2\pm1$ for the same $32$ values of $z$. The diagonal
outputs are $(x^2\pm1)^2$. These controls exercise the arithmetic
without the seventh-power restriction. Each sign gives exactly
$32$ matches on the device and by the host test. In the main
runs the SHA-256 digests of the input arrays agree with the
independent host construction in \texttt{corner/recount.py}.
\[
\begin{array}{c|rr|rrr}
 J &\#y&\#x&\text{positions}&\text{returned}&\text{powerful}\\\hline
 A-C&410&46017103&18867012230&3435&0\\
 A+C&465&54526151&25354660215&4618&0\\
 A+C\text{ with }S&331&22130512&7325199472&1296&0
\end{array}
\]
The three upper bands are therefore excluded.
\end{proof}

Intersecting the new upper endpoint with the reciprocal
comparison removes further entries without testing their partners.
\begin{cor}\label{sv14:final}
Under the assumptions of Theorem~\ref{sv14:corner},
the remaining smaller inputs are covered by the following
lists. The first two have $103728$ entries in their union
and $48603$ in their intersection.
\[
\begin{array}{c|rr|rrr}
 J&i&c<&\text{total}&\text{forced fourth power}&\text{other}\\\hline
 A-C&616349&119.73&75985&31845&44140\\
 A+C&616293&119.73&76346&31838&44508\\
 A+C\text{ with }S&808209&108.67&15835&8988&6847
\end{array}
\]
\end{cor}
\begin{proof}
At $u\ge i/65536$ use $c<T-i/65536$. At smaller $u$
use the reverse estimate at the cut from
Proposition~\ref{sv14:odd} with profile I, or II for the last
row. The maximum is less than the displayed bound.
The script \texttt{corner/final.py} checks these cuts and
applies the resulting necessary conditions to
Proposition~\ref{sv14:coherent} by comparing $C^{100}$ to an
integer power of two. The file \texttt{final.csv.gz} preserves
the three type columns and $850$ distinct multipliers.
\end{proof}

\subsection{Order-sensitive bounds for the odd seven-full input}
\label{sv15:sec}
Work under the assumptions of Corollary~\ref{sv14:final} and
the local comparison rules of Section~\ref{oc13:sec} and
Theorem~\ref{r6l:frame}. Keep $c=\log_2 C$, $a=\log_2 A$,
$u=a-c$, $C=w y^7$ and $W=\prod_{p^e\Vert A,\ e\ge5}p^e$.
Write $\epsilon=0$ for the difference and $\epsilon=1$ for the sum.
The averaged rule $\mathsf S$ is used only in the row
explicitly indicated.

\begin{lem}\label{sv15:local}
In the reciprocal comparison of Lemma~\ref{aux7}
one may charge at least the following amounts in bits at three.
\[
\begin{array}{c|rrrrrr}
 v_3(C)&7&8&9&10&11&12\\\hline
 \text{gain}&1.85118&2.09921&3.22230&2.92073&3.18090&4.03500
\end{array}
\]
For $p\ge5$ and $p^e\Vert w$ one may charge
$e\log_2 p$ times the excess in the proof.
\end{lem}
\begin{proof}
Use the reciprocal profile $(L,\alpha,b)=(4.7,1.334,3.99)$.
In the notation of Section~\ref{oc13:sec} set
$s=s(7,.414,.306)>1.232274$. For $p\ge5$, put $k=e$ if
$p\nmid e$, and $k=10^6$ otherwise. Indeed at a double zero the
logarithmic multiplier is a unit and divisibility of $e$ by $p$
gives derivative valuation at least $e/2$.
Take the excess $s(k,z_0,z_1)-s$ with the following choices.
\[
\begin{array}{c|rrrrr}
 k&8&9&10,11&12,13&\ge14\\\hline
 z_0&.418&.421&.423&.425&.427\\
 z_1&.317&.320&.321&.323&.324
\end{array}
\]
For $p^7\Vert C$ with $p\ne 3,7$ keep zero excess.

At $3^e\Vert C$ put $H_i=(e-3+2i)/2$ for $i=0,1$.
Use $D_i=H_i-1/2$ if $3\mid 2H_i$ and $H_i-1$ otherwise
by the tame unit argument of Section~\ref{oc13:sec}. The local
computation there depends on the order, with the threshold
entering only through $s$. For the current cuts we have
$1<b/3<\alpha<L/3$, so the paired slots still have patterns
$12,11,21$ in order. For $e=7,\ldots,12$ use the two reciprocal
multipliers $z_i$ in the corresponding row of that section.
For $e>12$ use $(.425,.323)$. In every case $z_iL/3<1$,
$H_i\ge2$ and $3D_i\ge H_i$. Thus Lemma~\ref{oc13:pivot}
applies with $x=H_i z_i t$ in the lower slot of parameter $t$.
With $q_i$ the indicated pivot improvement, the charge in bits
is bounded below by
\[
 \left(3+B_0-es+6\sum_{i=0}^1
 \left[H_i g_i\left(\frac{2H_i}{H_i-D_i},z_i\right)
 +\frac1{3R}\int_1^{L/3}q_i(t)\frac{dt}{t^2}\right]\right)
 \log_2 3.
\]
Here $B_0=6\lambda-12Q_3$ uses the reciprocal cuts.
The passive pole estimate stays unchanged. Integration of the
clipped affine functions at their breakpoints gives the table.
The file \texttt{local.py} uses the formula separately for
each encountered order, including those above twelve.
\end{proof}

\subsection{A second lower bound for the ratio}

Use the Gaussian profile of Theorem~\ref{r6l:frame} at seven.
Write $s_G(k)$ for its rate with the fixed weights $.550,.463$.
For $p^e\Vert w$ include $p=3$ and take the same rule for $k$
as in Lemma~\ref{sv15:local}. The logarithmic multiplier
$2-(T-1)/T$ in the local calculation is a unit at every
odd prime of $C$. The passage through $T=U^4$ and the Gaussian
row also has unit derivative there. Thus the improvement when
$p\mid e$ holds for all these primes. Since $s_G(7)>1.05410$,
the reciprocal Gaussian test is
\begin{align*}
 .05410c + \sum_{p^e\Vert w}e\log_2p\, (s_G(k)-1.05410)
 &< .480+F_\epsilon(2^u),\\
 F_0(x)&=1.1992+\log_2 x,\\
 F_1(x)&=\log_2\bigl(4(\sqrt x+\sqrt{1+x})^2\bigr).
\end{align*}
The first line for $F$ uses only the totally real reflection.
For the direct Gaussian test \eqref{r6rev:coupled} replace
$\Psi(r)$ by
\[
 2\log_2(1+2\sqrt r+\sqrt{4\sqrt{\epsilon r^2+r}+4\sqrt r}).
\]
Indeed for a difference $T^2-4rT+4r=0$ has conjugate roots
of modulus $2\sqrt r$ since $0<r=C/A<1$. Hence the bound
for $|T_1|+|T_2|$ immediately before \eqref{gauss:interval}
can be taken to be $4\sqrt r$. For the sum the original
estimate suffices.

\begin{prop}\label{sv15:project}
Before any further search at the upper height limit, the
following lists cover the odd case. The column headed $x^4$
counts the rows requiring $A=x^4$ with $x$ squarefree.
\[
\begin{array}{c|rrr|rr}
 J&\text{total}&x^4&\text{other}&\#w&3\mid C\\\hline
 A-C&59437&26723&32714&200&21226\\
 A+C&61086&26620&34466&461&21578\\
 A+C\text{ with }S&13532&8049&5483&51&4003
\end{array}
\]
The two unsigned lists have 83539 distinct values of $C$,
of which 36984 appear in both.
\end{prop}
\begin{proof}
Start with the three type columns of Corollary~\ref{sv14:final}.
Take $i=\lfloor512c\rfloor$, $v=\lfloor512\log_2 w\rfloor$,
$j=\lfloor128u\rfloor$. Keep $0\le j<3840$ and
$j\ge\lfloor(85\cdot512-i-1)/4\rfloor$.
Use the reverse comparison of Lemma~\ref{aux7}
with the new charge from Lemma~\ref{sv15:local}, and the
reciprocal Gaussian inequality above. For both tests take
$i/512$ on the left and $(j+1)/128$ on the right. Keep the
smallest $j$ passing both. The two direct tests and the
height limits are most favourable there. Use $j/128$ on
their decreasing right sides after moving the linear term
in $u$ to the right. Use $(i+4j)/512$ as a lower bound for
$a$ and reapply the height limits in
Proposition~\ref{sv14:refined} when $W>1$.
Test the same simultaneous pairs of lower costs, coprimality
and residue conditions as in Proposition~\ref{sv14:coherent}.
Flags can only decrease, and a row failing the test for
$W>1$ can still pass at $W=1$ with the appropriate residue.

The script \texttt{projection.py} checks the decompressed
digest of \texttt{input.csv.gz} from the previous calculation.
Lower logarithms of primes are rounded down in units of
$1/1024$. Rates and aggregate costs are rounded down in
millionths, and the four right sides up in millionths.
For $i,v$ the bit lengths of the $512$th powers can be
computed by nine squarings with directed bounds at $64$
fractional bits, reverting to the exact power if a
normalization is ambiguous. For upper logarithms normalize
to $[1,2)$, round the mantissa upwards at $96$ fractional
bits and square $32$ times, still rounding upwards. Each
division by two adds one to the doubled exponent. Adding
one to the final exponent and dividing by $2^{32}$ gives
an upper bound since the final mantissa is at most two.
Radicals use integer bisection or integer roots rounded
upwards. The output \texttt{projected.csv.gz} uses the same
three flags as before. These bounds concern the projection
to $C$ and leave the existence of a partner $A$ unresolved.
\end{proof}

\subsection{Exhausting the partners at the lower end}
For small $C$ the upper bound on $A$ gives a finite set of
partners. We group these by the exceptional factor of the
fourth-full input.
\begin{thm}\label{bt15:cut}
Under the assumptions of Corollary~\ref{sv14:final} and
the finite checks below, every surviving $(2,4,7)$ pair
satisfies $C\ge2^{81}$, without reflection.
\end{thm}
\begin{proof}
Use the earlier list of Corollary~\ref{sv14:final} so that
this check is independent of the last projection. Let
$C<2^{81}$ have a nonzero flag for $J=A+sC$ with $s=\pm1$.
Write $A=Wx^4$, where $W$ carries the complete powers of
order at least five. Thus $x$ is odd and squarefree,
$(x,W)=(W,C)=1$, $W+sC\equiv0\bmod4$. In type 1 set $W=1$.
Put $u=a-c>4$, $t=2^{-u}$. By the direct comparison in
Lemma~\ref{aux7} before charging $W$ and by
\eqref{r6rev:coupled} with the convention for seven in
Proposition~\ref{sv14:project}, we may use
\begin{align*}
 .036509a+P(W)&<2.12610+6\log_2 H_1(t),\\
 .08582a+.04114\log_2 W&<3.199+\Psi(t)
       +(.42359/7)\log_2(C/w).
\end{align*}
Here $P$ is additive on the distinct prime powers in $W$.
Use the direct excesses of Section~\ref{oc13:sec} for the
two signs, dropping all optional savings. At three for
$e=5,\ldots,11,\ge12$ these are respectively
\[
 1.400,\ 2.521,\ 2.378,\ 2.701,\ 3.383,\ 3.294,\ 3.588,\ 4.
\]
At $p\ge5$ use $e\log_2 p$ times $.15656$ if $p\mid e$,
and otherwise the coefficient in the direct table for
$e=5,6,7,8,9,\ge10$.

By the first test at $a=85$, $u=4$ the total allowance
is at most $2.980913$. Each prime costs at least
$.31565\log_2 p$, so primes below $1024$ suffice. Recurse in
strictly increasing prime order. For $e\ge12$ use the
constant at three and the increasing lower bound
$.12985e\log_2 p$ elsewhere to stop the loop. With the
rounding below there are $232$ products including $1$.

Let $i=\lfloor8a\rfloor$, $j=\lfloor8c\rfloor+1$.
Use $i/8$ and $(i-j)/8$ as lower bounds on $a,u$. Use
$L(z)=\lfloor1024\log_2 z\rfloor$ from integer powers,
rounding down for the costs and using
$(L(C)-L(w)+1)/1024$ for the last logarithm. The script
\texttt{build.py} rounds the linear terms and costs down in
millionths, the right sides up. The tests become weaker as
$i$ decreases. Discard a row failing at $680$. Otherwise
find the first failing integer $B$ by bisection, checking
failure at $816$. Search the exact half-open interval
\[
 \left[\left\lceil(2^{85}/W)^{1/4}\right\rceil,
       \left\lceil(2^{B/8}/W)^{1/4}\right\rceil\right)
\]
by comparing $(Wx^4)^8$ with integer powers of two.

The program \texttt{bottom.cpp} first marks odd squarefree
$x$ in blocks of $64$. For an odd prime $p\le31$ dividing
$WC$ discard multiples of $p$. Otherwise discard exactly
the residues with $p\Vert Wx^4+sC$. Construct the mask
by lifting each root modulo $p$ through its $p$ lifts,
retaining the roots modulo $p^2$. The block masks repeat
after $p^2$ words. Coprimality is checked again at a hit.
Every row has $J<2^{99}$ by its upper endpoint. After
removing the full power of two the odd part is below
$2^{98}$. Apply the smaller-factor test of
Lemma~\ref{sv14:factors} with $90557$ possible smaller
factors coprime to the primes through $127$. Character
lookups are packed in words, with exact divisibility and
integer root tests for the matching buckets. The code
compares the packed and separate tests on $10000$ controls.
\[
\begin{array}{c|rrr|rr}
 J&\text{rows}&\text{length}&\text{tested}&\text{powerful}&\text{primitive}\\\hline
 A-C&51166&8586676307&1306375768&0&0\\
 A+C&51179&8676423719&1312526633&0&0
\end{array}
\]
The lengths count all integers in the intervals before the
sieve. The $34$ pairs of bit length and sign partition
the $102345$ nonempty rows. The logs and reconciliation
script are in \texttt{new15/bottom}.
\end{proof}

\subsection{A simultaneous upper cut in twenty-six bands}
For larger $C$ we partition the ratio so that each band
uses both height inequalities. An empty intersection removes
all pairs in that band at once.
\begin{thm}\label{cn15:main}
Under the assumptions of Corollary~\ref{sv14:final} and the
finite checks below, both signs at $(2,4,7)$ require
$85\le a<128$. For $A+C$ using $\mathsf S$ the upper bound is $119$.
\end{thm}
\begin{proof}
Put $s=-1,+1$ for the difference and sum respectively,
$\epsilon=(1+s)/2$, $u=a-c$, and let $g(b)$ be the largest
real root of $g^3-3g=2\sqrt b$. Put $D=65536$. Use the
constants of Proposition~\ref{sv14:odd}, profile I for
the first two cases and II for the reflected sum. Write
\begin{align*}
 X(v)&=v+\frac{M+6\log_2(2g(4\cdot 2^v+2\epsilon)/4.5366)}{\rho_r},\\
 Y(v)&=\frac{V+6\log_2 H_\epsilon(2^{-v})}{\rho_f}.
\end{align*}
Then $a<X(u)$ and $a<Y(u)$. The functions $X(v)-v$
and $-Y(v)$ are increasing. With $3\mid C$ we may decrease
$M$ by $.55<.35\log_2 3$.

Partition $[128,129.125)$ into nine equal intervals for
each sign, and $[119,121)$ into eight for the reflected sum.
For each interval $[T,U)$ choose $i$ so $Y(i/D)<T$ and
split the reverse inequality at $j/D$. This gives
\[
 T-i/D<c<\max(U,X(j/D))-j/D.
\]
Indeed, $u<i/D$ by the forward bound. For $u\ge j/D$
subtract $j/D$ from $U$, and otherwise use $X(u)-u$.
Round the ends outwards to thousandths $l,b$, repeating the
upper calculation with a separate $j_3$ for $3\mid C$.
For $v_0=\lfloor D(T-b)\rfloor/D$ one has in every band
\[
 \rho_f(Y(v_0)-T)\le .132356<.189 .
\]
The cost at three thus forces $3\nmid A$. The script
\texttt{bounds.py} checks this with upper enclosures for
both functions. The file \texttt{cuts.txt} gives the case,
$T,U,l,b$ in thousandths, $i,j,Dv_0$, the upper cost in
millionths, $j_3$ and the specialized upper endpoint in
thousandths for each band.

The lower limits exceed $116$ for the ordinary rows and
$100$ for the reflected row. Above these thresholds all
retained entries in Corollary~\ref{sv14:final} have type 1
and $w=1$, as checked by \texttt{recount.py}. Hence we may
enumerate $A=x^4$, $C=y^7$ with squarefree bases,
$(x,6)=(y,14)=1$, $y\equiv-s\bmod4$.
If $-sy\equiv1\bmod3$ then $3\mid J$ and powerfulness
requires $x^4\equiv-sy\bmod9$ since $y^7\equiv y\bmod9$ for
units. Partition $y$ into this set with its three possible
residues and the unrestricted complement. This partitions
the work without rejecting any primitive solution.

Use the divided expression for $J/4$ and the test of
Theorem~\ref{sv14:corner}. The same size bounds hold here.
The two positive controls recover all $32$ diagonal pairs
per sign. For the main runs a separate host sieve, with
a M\"obius count of the fourth-power bases, matches the
input digests of all $104$ jobs. The device processes the
positions remaining after the congruence test and the host
tests all returned pairs exactly.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|r|rr|rr}
 J&\text{bands}&\text{before}&\text{after}&\text{returned}&\text{powerful}\\\hline
 A-C&9&237964892702&162136324238&44380&0\\
 A+C&9&246201808114&168159017648&46440&0\\
 A+C\text{ with }S&8&92651429386&67000256695&18408&0
\end{array}
\]}
All three intervals are excluded. The supplement under
\texttt{new15/corner} records the device code, log, separate
enumeration and verification. Counts measure positions and
need not count distinct values of $J$.
\end{proof}

\begin{cor}\label{cn15:list}
Assume the preceding tests, Proposition~\ref{sv15:project}
and Theorem~\ref{bt15:cut}. The smaller input has $c\ge81$.
The three projections satisfy the following bounds. The
column headed $c_3$ applies when $3\mid C$.
\[
\begin{array}{c|rr|rrr}
 J&c<&c_3<&\text{total}&\text{type 1}&\text{type 2}\\\hline
 A-C&118.825&118.345&55325&24683&30642\\
 A+C&118.826&118.346&56789&24538&32251\\
 A+C\text{ with }S&107.059&106.595&10603&6707&3896
\end{array}
\]
The union of the first two lists has $77318$ values and
$428$ distinct $w$. Their intersection has $34796$ values.
\end{cor}
\begin{proof}
Use the preceding upper cut for $c$ with $U=128,128,119$
respectively and $(j,j_3)$ equal to
$(601339,632767)$, $(601274,632720)$ and $(782606,813031)$.
The program \texttt{final.py} intersects the three lists with
these cuts by integer thousandth roots and removes $C<2^{81}$.
The last list is contained in the second. A type 1 entry
requires $A=x^4$ with $x$ squarefree. Type 2 leaves higher
orders possible. Neither type asserts existence of a partner.
\end{proof}

\subsection{Additional height bounds for the seven-full input}
\label{sv16:sec}

Keep the hypotheses and notation of Proposition~\ref{sv15:project}
and the subsequent endpoint exclusions. Apply the same comparison
and local rules to the profiles specified below. All logarithmic sizes
in the tests are in bits. We apply the averaged reflection theorem
only to the separate row marked $\mathsf S$.

\subsection{Gaussian estimates for the two signs}

Use the Gaussian rows of Theorem~\ref{r6l:frame} in the reciprocal
direction and those of Section~\ref{sec:fourfold} in the direct
direction. Take order one on $[1,L)$ raised to two on $[\alpha,b)$.
Write $r(k)$ for a lower bound on
\[
 2\sum_{i=0}^1\mathcal G(w_i,i(\log 2)/2,1-2/k)-1
\]
in the notation of Section~\ref{sec:fourfold}. The weights may
depend on the measured order. The following rates are rounded down
in millionths, and the constants $D$ are rounded up in bits.
\[
\begin{array}{c|rrr|r|rrr}
 &L&\alpha&b&D&r(7)&r(8)&r(10)\\ \hline
 \text{inverse }-&3.12&1.09&3&-2.439726&54953&87334&124996\\
 \text{inverse }+&3&1.095&2.905&.571487&55822&89493&128654\\
 \text{direct}&3.1&1.222&2.86&3.053332&-&82732&123635
\end{array}
\]
Indeed $1<\alpha<b/2<L/2<2$, so all dyadic pairs are still
$12,22,21$ and there is no triple. With
$RQ=1/2+1/(2\alpha)-1/b-1/L$, the unrounded constants are
\[
 4+8\Phi/\log 2-8Q+
 \begin{cases}
 12\lambda-2&\text{reciprocal},\\
 14\lambda&\text{direct}.
 \end{cases}
\]
Include both ratios two and three in the scalar term. At three
use only the isolated lower bounds. These remain valid when
other readings restrict the kernel. Use negative reflection for
the totally real reciprocal difference, and positive reflection
for both other estimates. In particular the negative constant
in the first row still requires the real term $4+u$.

For $p^e\Vert w$ take $k=e$, replacing it by $10^6$ if $p\mid e$.
As in Section~\ref{sv15:sec}, the new reciprocal tests read
\[
 r(7)c+\sum_{p^e\Vert w} e\log_2 p\,(r(k)-r(7))
 < D+\begin{cases}4+u&\epsilon=0,\\ F_1(2^u)&\epsilon=1.\end{cases}
\]
Here and below use the rates in bits. In the direct test
take $q=.408936/7\ge\lambda/7$ and
$v=\log_2 w$. With the sign-dependent $\Psi$ of
Section~\ref{sv15:sec} the additional inequality is
\[
 (r(8)-q)c+r(8)u+qv+Q_W<D+\Psi(2^{-u}).
\]
At $p^e\Vert W$ the simple zero permits $k=2e$, or $10^6$
when $p\mid e$, by the same unit logarithmic multiplier argument.
The contribution to $Q_W$ is at least
$e\log_2 p\,(r(k)-r(8))$. One may keep the chosen base weight
at all primes of order four. The direct pole of order seven
at seven retains the exemption of Proposition~\ref{sv14:project}.
The file \texttt{profiles.py} gives all weight pairs and checks
these constants by rational enclosures.

\subsection{Dihedral estimates and simultaneous costs}

For the direct comparison of Proposition~\ref{hh10:forward} change
$(\alpha,w_0,w_1,k)$ to $(1.156,.36993,.28109,.13684)$.
The cuts $1<\alpha<5/4<1/(4k)<2$ and $4k>1/2$ preserve
the proof. This gives slope $.035296$ and constant $1.982700$
in the odd row. At primes at least five, the excess rates for
order five, order at least six, and order divisible by the prime
are $.062491,.090081,.154460$ respectively, using the weight pairs
$(.404,.307),(.426,.318),(.51,.319)$. At three use the same
proposition for orders four and at least six, giving nonnegative
gain at four, at least $1.358$ at six and $1.918$ above six.
At order five at three use the two weights $.2763,.2652$
of Section~\ref{oc13:sec} and the $11,21$ bonuses of
Lemma~\ref{oc13:pivot}. They give at least $1.333657$ bits.
These calculations are in \texttt{direct.py}.

For the reciprocal dihedral comparison the extra tests have
the following parameters, using the same real factor as in
Proposition~\ref{sv15:project}.
\[
\begin{array}{c|rrr|rr|rr}
 &L&\alpha&b&w_0&w_1&s-1&M\\ \hline
 \text{both signs}&4.646&1.33334&3.99999&.41436&.30841&.233022&21.200145\\
 \text{sum with }S&4.84&1.33334&3.99999&.410&.302&.230779&15.641375
\end{array}
\]
In both rows $1<L/4<\alpha<b/2<2$ and $1<b/3<\alpha<L/3$.
Recompute all corrections of Lemma~\ref{sv15:local} at these cuts,
retaining its weights at higher orders. In particular the gains
for $3^7\Vert C$ are at least $1.877719$ and $1.797966$ bits.
The file \texttt{reciprocal.py} checks the cuts and integrates
the same clipped affine functions.

For each option of Proposition~\ref{sv14:coherent} require the
two new direct costs for the same prime and residue. For a single
small prime use order five for odd orders and six for even orders.
At five the exceptional order five is separate and the order-six
row covers all higher orders. For the Gaussian cost at $3^6$
use the lesser of the improved sixth order and the ordinary
eighth order. At $5^5$ it is also safe to take the lesser of the
improved fifth order and the ordinary seventh order. For the
remaining large primes keep the previous lower prime and order
five. For multiple primes keep zero extra dihedral cost and at
least $5(r(10)-r(8))\log_2 15$ in the new Gaussian comparison.
All rates here are differences from the respective base rates.

\begin{prop}\label{sv16:project}
Under the assumptions of this section, the following lists suffice
before the new endpoint searches. The fourth-power column requires
a squarefree base. The other column leaves the type unrestricted.
\[
\begin{array}{c|rrr|rr}
 J&\text{total}&x^4&\text{other}&\#w&3\mid C\\ \hline
 A-C&54932&25070&29862&175&19647\\
 A+C&56409&24936&31473&425&19899\\
 A+C\text{ with }S&10484&6759&3725&31&3038
\end{array}
\]
The unsigned union contains $76833$ inputs, with $34508$ in
the intersection. No row implies that a partner exists.
\end{prop}
\begin{proof}
Start with the $77318$ inputs of the endpoint table.
In Proposition~\ref{sv15:project} now use
$i=\lfloor512c\rfloor$, $j=\lfloor512u\rfloor$ and
$l=\lfloor512v\rfloor$. Thus $j\ge85\cdot512-i-1$.
Intersect the original reciprocal inequalities with the two
additional ones at $(j+1)/512$, keeping the least admissible
index. Evaluate all four direct tests at $j/512$, using
$i/512,l/512$ on the left. The right sides decrease after
moving the slope in $u$ to the right. Keep the earlier bounds
on $a,c$ and use $a<128$ in the unsigned rows and $a<119$
in the conditional row. The assertion follows from
\texttt{reduce.py} with the rounding of
Proposition~\ref{sv15:project}, using nine integer square roots
for the $512$th root. The independent table check in
\texttt{audit.py} verifies that no flag increases.
The two unsigned lists lose $393$ and $380$ entries respectively,
and a further $632$ and $647$ entries pass only the fourth-power
test in their respective lists.
\end{proof}

\subsection{The two exceptional even orders at seven}

We now drop the oddness condition used for the projection.
Two dyadic cases have the same local calculation on different
fibres. The measured parameter has order five on the direct
fibre in one case and on a reciprocal fibre in the other.

\begin{lem}[The even orders five and seven]\label{seven:even}
Let $A>C$ be coprime, respectively fourth-full and seven-full,
with $a=\log_2 A\ge85$. Assume the single-mark comparison
\cite[Theorem~3.3]{ASH9} with the local rules of
Section~\ref{sec:input} and the finite tests below.
If $A+\sigma C$ is powerful for $\sigma=\pm1$, then
\[
 (v_2(A),v_2(C))\notin\{(5,0),(0,7)\}.
\]
In particular the second exclusion covers $A=x^4$,
$C=(2y)^7$ for odd $x,y$. Neither exclusion uses the odd
projection, mixed reflection or the initial orientation at six.
\end{lem}
\begin{proof}
Write $(m,n)$ for the pair of orders and retain $c,u,\epsilon$,
$H_\epsilon,L_\epsilon,E(C)$ from the beginning of this appendix.
At $p^e\Vert A$, $p\ge5$, charge $e\log_2 p$ times
$0,.063,.091$ for $e=4,5,\ge6$, respectively. At three
charge $0,.545,1.436$ bits for $e\le4,5,\ge6$.
Denote the sum by $P_o$. We first prove
\[
 \begin{aligned}
 .036509a+P_o &< V+6\log_2 H_\epsilon(2^{-u}),\\
 .232274c+E(C)&< M+L_\epsilon(u).
 \end{aligned}
\]
The constants and the resulting rectangles are as follows.
For $(5,0)$ the sum majorizes both real factors.
\[
\begin{array}{cc|c|rr|r|rr}
m&n&\sigma&V&M&k&a<&c<\\\hline
5&0&\pm1&.053&18.799&332284&98.91&93.84\\
0&7&-1&1.460&16.7469&622704&110.82&101.32\\
0&7&+1&1.460&16.7469&623038&110.85&101.35
\end{array}
\]

Use the two dihedral profiles in the proof of Lemma~\ref{aux7}.
Its estimates away from two and the real factors depend only on
the indicated odd-prime orders and $A>C$. The direct parameters
have absolute value greater than one. The reciprocal difference
has negative parameters and for the sum Lemma~\ref{v8:recip}
would require $n$ even and at least six for a rational mark.
Thus all the single-mark comparisons apply. On the direct profile
the ternary savings before rounding in
Proposition~\ref{hh10:forward} exceed $.545,1.436,1.994$ bits
at orders $5,6,\ge7$. This proves the asserted odd costs.

For the measured dyadic calculation let $P(t,v)$ denote the
sum of local readings in the proof of
Proposition~\ref{lg17:main}, with absolute weight $v$ and
the cuts $(L,\alpha,b)$ of the current profile. Put
\[
 \mathcal J(v_0,v_1)=\frac6R\sum_{i=0}^1
 \left(\int_1^2 P(t,v_i)\frac{dt}{t^2}-v_iS_i\right).
\]
Here we use only the local calculation. Its first two slots
have orders $1+\one_{t\ge\alpha}$ and $1+\one_{2t<b}$.
A last first equation is present when $4t<L$. The argument
allows a lower second equation also in this last case, since
its kernel can only increase the bounds already imposed on
the last slot. Each weight satisfies $2v_i\le5/2$.
On the direct profile $(5,1.134,2)$ with $m=5$ the depth
and derivative valuation are $5/2,1/2$ by the factorization
in Section~\ref{r6f:sec}. Thus the dyadic charge is at most
$5s-\mathcal J(.831,0)$ with $s$ the direct rate. Adding
$12\Phi/\log 2+(3+B_3^*)\log_2 3$ gives a value below $.053$.
For $n=7$ the direct pole already gives $V=1.460$ by
Proposition~\ref{hh10:forward}.

On the reciprocal profile $(4.7,1.334,3.99)$ write $s$ for
the rate at order seven and put
\[
 T=24\Phi/\log 2+(6+2b_3)\log_2 3+6\log_2(4.5366).
\]
When $n=7$ the root $g/f=\sqrt{1+\sigma C/A}$ belongs to
$\Q_2$ by lifting at one. The factors $1\pm g/f$ have orders
one and six, since their product has order seven and their
difference has order one. The two parameters therefore have
orders $5,-5$. The measured parameter is locally rational of
odd order five, giving exactly the same depth and derivative
valuation as above. The pole has loss parameter $3/2$ by
\eqref{dh:pole}. In the product polynomial in the proof of
Lemma~\ref{aux7}, the middle coefficient $-8(A+J)$ of the
term $T'(T'-1)^2$ has order four since $A+J=2A+\sigma C$
(here $T'=U^6$). Both other coefficients have higher order,
so the content saves four bits. Restoring the seven orders
removed from the odd baseline gives
\[
 \mathcal J(.374,.252)>6.19057,\qquad
 T+7s-4+12(3\lambda/2-Q_2)-\mathcal J(.374,.252)<16.7469 .
\]

When $m=5$ the two denominators $f\pm g$ are units.
For either parameter $Y$ we have $\nu(1-Y)=7/2$,
$\nu(1+Y)=1$. The logarithmic derivative of $1-Y$ has
valuation at least $-2$ by the product rule for $2f/(f\pm g)$.
Thus $\partial Y$ is integral and the derivatives of
$\sqrt{1-Y}$ and $\sqrt{-Y}$ have valuations at least
$7/4-3=-5/4$ and $-1$. The short contact is $1/2$ since
$\nu(\sqrt{-Y}-1)=1/2$. In the proof of Lemma~\ref{aux7}
take $D=5/4$ on both fibres. The gains over zero weight for
$121,12,22,21$ remain at least $1/4,z,0,z$, respectively.
In particular $7/4-D$ exceeds the zero-weight value $3/2-D$ by $1/4$.
The same $\delta$ now gives
$T+24(5\lambda/4-Q_2)-\delta<18.799$.

To obtain the rectangles split at $u=k/65536$. Below the split,
bound $c$ by the increasing reciprocal right side divided by
$.232274$ and add the split value to bound $a$. Above it, use
the decreasing direct side divided by $.036509$ and subtract
the split value to bound $c$. For $m=5$ also $u<8$, since
$.053+6\log_2 H_1(1/256)<85\cdot.036509$, so $c>77$.

\smallskip\noindent\emph{Finite covering.}
Put $i=\lfloor8a\rfloor$, $j=\lfloor8c\rfloor$, $d=i-j$.
Take upper bounds $V_d,M_d$ in millionths of a bit for the
two right sides at $u=\max(0,d-1)/8$ and $(d+1)/8$,
respectively. For lower costs replace $\log_2 p$ by
$\lfloor\log_2(p^{1024})\rfloor/1024$ and round each total
down to millionths. Generate $C$ from $2^n$ by adjoining
odd prime powers of exponent at least seven in increasing
prime order. Use $2^{77}\le C<2^{94}$ or $128\le C<2^{102}$
according as $m=5$ or $n=7$. In each band $680\le i<792$
or $680\le i<888$, respectively, retain $j\le i$ and
\[
 E_{\rm low}+\lfloor232274j/8\rfloor<M_d,\qquad
 B=V_d-\lfloor36509i/8\rfloor>0 .
\]
Write $A=2^m qx^4$ with $q,x$ odd. At three include $3^{e\bmod4}$
in $q$ and use costs $0,.545,1.436,1.436$ bits for the four
residues. At every $p\ge5$ of order $e\ge5$ include $p^{e-4}$
with its cost in $P_o$. Hence $\operatorname{rad}(q)\mid x$.
Use every such odd multiple in the band when $P_{\rm low}(q)<B$.
The three maximal allowances in millionths are
$2394327,2358691,2421071$. Primes through $15000$ suffice
for both recursions by the lower cost $.315\log_2 p$ and
$128\cdot15000^7>2^{102}$, $15000^7>2^{94}$.
The cost $.091\cdot30\log_2 5$ excludes all orders at least
thirty in the recursion over $p\ge5$ for $q$.

For each position with $A>C$ strip primes through $127$ from
$J$, rejecting order one. A powerful remainder $r$ can be
written $v^3w^2$ with $\min(v,w)^5\le r<2^D$, where
$D=100,111,112$ in row order. For each possible smaller factor
$z$ prime to the stripped primes, quadratic characters must
agree with those of $z$ if $z=v$, and cubic characters with
those of $z^2$ if $z=w$. After this filter test divisibility
and the remaining square or cube exactly, then coprimality.
The counts before the comparison $A>C$ and after the exact
tests are
\[
\begin{array}{cc|c|r|rr}
m&n&\sigma&\text{positions}&\text{powerful}&\text{primitive}\\\hline
5&0&\pm1&3\,842\,266\,125&52&0\\
0&7&-1&266\,942\,043\,851&202&0\\
0&7&+1&267\,837\,593\,011&111&0
\end{array}
\]
The first row tests both signs at each position. The last two
include $q=1$ with every odd fourth-power base, even if a
different factorization would incur a positive cost. They also
include every permitted $128y^7$ with $y$ odd.
Restricting to these exact powers gives $68\,255\,515\,697$
positions for the difference and $68\,529\,600\,829$ for the
sum. Both lists involve $4\,886$ distinct seventh powers.
This proves
the assertion under the stated finite inputs.
\end{proof}

In \path{Reproduction/sevenparity}, \path{rows.py} checks the
constants and generates the entire first row for \path{even.cpp}.
For the other rows \path{new14/seven/check.py} and
\path{new14/sevenplus/check.py} reconstruct the cuts and verify
all $208$ ordered input arrays per sign against the recorded
CUDA runs. The inclusion of exact powers is checked separately
by \path{powers.py}. We reran \path{new14/seven/diff.py} and
\path{new14/sevenplus/sum7.py} on all $208$ windows per sign.
The new logs \path{difference.log} and \path{sum.log} in
\path{sevenparity/} agree with the original records on every
input and return digest. Both signs can thus be used in the next reduction.

\subsection{Entering the odd projection}
At seven one can determine the orientation directly. The
only additional arithmetic search borrowed from the parity
argument at six, beyond the initial box, has $v_2(C)=9$.

\begin{lem}[Initial orientation at seven]\label{seven:floor}
Let $A,C$ be coprime, fourth-full and seven-full respectively.
Use the initial box of Proposition~\ref{domains}, the comparisons
in Theorem~\ref{r6l:frame}, Lemma~\ref{aux7} and
Lemma~\ref{orient:parity}, the order-nine test of the latter
lemma, and Lemma~\ref{seven:even}. For either positive powerful
output one must have $A>C$, both entries odd and
$a=\log_2 A\ge85$.
\end{lem}
\begin{proof}
Write $c=\log_2 C$, $m=v_2(A)$, $n=v_2(C)$. A seven-full
integer is six-full, so $\max(a,c)\ge83$. Equality $A=C$
would force two units. Put $x=A/C$ and suppose first $C>A$.
For a difference, Theorem~\ref{r6l:frame} gives
\[
 .05410c<.480+\log_2(4(1+\sqrt x)^2)<4.480<.05410\cdot83 .
\]
For a sum with one even input the right side is at most
$-.142+\log_2(4(1+\sqrt2)^2)<4.41$, again impossible.
For two odd inputs use just the reciprocal sum calculation
in Lemma~\ref{aux7}. Its local orders and content are unchanged
for $x<1$. Lemma~\ref{v8:recip} still gives twelve real lines
and excludes a rational line since $C$ is odd. The real product
$2G((\sqrt x+\sqrt{1+x})^2)$ is at most
$2G((1+\sqrt2)^2)<4.5366$. With $\mathsf S$ we therefore
get $.232274c<15.82841$, which is impossible.

Now $A>C$ and $a\ge83$. For $n\ge8$ the analytic calculation
for even $C$ in Lemma~\ref{orient:parity} gives $a<82.48$
except at $n=9$, which its order-nine test excludes.
For $m=4$ or $m\ge6$ that lemma gives $a<79.63$ for a sum
using $\mathsf S$. For a difference put $u=a-c$ and use
the improved term $16x$ in Theorem~\ref{r6l:frame}. Then
\[
 .05410a<1.05410u+4-1.305-2.8008
           =1.05410u-.1058,
 \qquad u>17/4.
\]
The direct comparison at these orders, before the finite
tests in Lemma~\ref{orient:parity}, gives
\[
 .036509a<-.867+6\log_2 H_0(2^{-17/4})<.036509\cdot83 .
\]
This contradiction leaves $(m,n)=(0,0),(0,7),(5,0)$ for
either sign.

For $83\le a<85$ generate all fourth-full inputs in the band
and seven-full inputs below $2^{85}$ at the indicated orders.
Use $A>C$ and test both signs by Section~\ref{r6f:sec}.
The last two digits identify the dyadic orders.
\[
\begin{array}{l|rrrrr}
 &\text{positions}&\text{tests}&\text{returned}&\text{powerful}&\text{primitive}\\\hline
\mathrm{seven00}&35726007928&14436206944&10896&58&0\\
\mathrm{seven07}&16429324324&13442295272&6371&13&0\\
\mathrm{seven50}&14859770094&12041725892&5781&16&0\\
\end{array}
\]
Thus $a\ge85$. Lemma~\ref{seven:even} now eliminates both
even possibilities for the sign in question. The argument
has used neither the odd projection nor its cardinality.
\end{proof}

\section{Initial cuts at six}\label{auxx}
For $A>C$ the two inequalities move in opposite directions
as the ratio $A/C$ increases. Their intersection bounds both
heights. For $C>A$ a projection onto $C$ is more efficient.
We derive the inequalities separately for each orientation and
dyadic pair. Their proofs do not need an exhaustive list of
possible pairs.

\begin{prop}[Two comparisons at six]\label{aux6}
Let $A,C$ be coprime fourth-full and sixth-full positive integers,
respectively, and $J$ the indicated powerful sum or difference.
Set $(m,n)=(v_2(A),v_2(C))$, $a=\log_2 A$, $c=\log_2 C$ and
$u=a-c$. Use the rational comparisons and local rules in
Sections~\ref{sec:input} and~\ref{sec:frames} for the profiles
below. The nonrational and rational cases of the flag test
are checked in the proof. Use Theorem~\ref{sg15:rule} only
for a sum marked $\mathsf S$.
For $A>C$ let $\epsilon=0$ for a difference, $1$ for a sum.
Write $H_\epsilon(q)$ for the largest real root of
$X^3-3q^{1/3}X=2\sqrt{1+\epsilon q}$ and $G_{\rm cub}(b)$ for the largest
real root of $X^3-3X=2\sqrt b$. Put
\[
 F_\epsilon(u)=6\log_2 H_\epsilon(2^{-u}),\qquad
 L_\epsilon(u)=6\log_2\frac{2G_{\rm cub}(4\cdot 2^u+2\epsilon)}{4.5366}.
\]
Then
\[
 \rho a+P<V+F_\epsilon(u),\qquad \tau c+E<M+L_\epsilon(u),
\]
with nonnegative charges $P,E$ on $A,C$ as specified below.
\[
\begin{array}{rcc|rrrr}
J&m&n&\rho&V&\tau&M\\\hline
 A-C&0&0&.036509&2.12610&.17982055&20.753219\\
 A+C\ (\mathsf S)&0&0&.036509&2.12610&.17982055&15.348424\\
 A-C&5&0&.037203&.108193&.18080513&18.541523\\
 A-C&0&7&.036509&1.460&.1860427&16.557904
\end{array}
\]
With two odd inputs one can alternatively use
$\tau=.1835246$, $M=21.21045$ for either sign or $16.00675$
for a sum with $\mathsf S$, with the corresponding charges
specified in the proof. For $C>A$ and both inputs odd with
$c\ge86$, the difference satisfies \eqref{oc13:direct}.
The reciprocal estimates in Section~\ref{oc13:sec} hold for
$C>A$, $n=0$ and the indicated values of $m$.
\end{prop}
\begin{proof}
\emph{Common normalization.}
Use the functions $g_i,s$ of Section~\ref{oc13:sec} throughout,
so the argument $k$ denotes derivative fraction $1-2/k$.
For $m=0$ the direct profile is $A$ of that section. The proof
of Proposition~\ref{hh10:forward} before rounding gives
$s>1.036509$ with constant below $2.12610$ at $n=0$ and
$1.460$ at $n=7$. Cubing the real factors gives $F_\epsilon$.
Keep the local charges of Section~\ref{oc13:sec}, including
$1.024$ under \eqref{hi11:res}.

For the odd difference $C>A$, all direct lines are real.
Apply Lemma~\ref{r6a:reflection}. The rational exception in
Lemma~\ref{r6a:rational} would give $A/C=3b^2$, $C$ a square,
$A>C^{5/6}$ and $v_3(A)$ odd, hence at least five. Thus every
prime dividing $A$ has a positive contact of at least $e/2$
away from three and at least $(e-3)/2$ at three. The normalized
weights here are all at least $1/12$, even at order four away
from three. The flag mass in that proof therefore exceeds
\[
 \tfrac1{12}(\tfrac5{12}\,86\log 2-\tfrac32\log 3)>5/4>R .
\]
This verifies the rational case by \cite[Theorem~2.1 and (3.9)]{ASH9}
without requiring fifth orders at the other primes.
The real correction to $c$ is six bits since the two roots have
modulus one. Subtracting the reflected saving
$12D_+/(R\log 2)>4.331$ gives \eqref{oc13:direct}.

\emph{Measured dyadic terms.}
The direct frame at $m=5$ and one reciprocal fibre at $n=7$
have locally rational parameter of order five. Indeed in the
second case $f^2=A$, $g^2=A-C$, and $g/f$ lifts in $\mathbb Q_2$
since $1-C/A\equiv1\bmod8$. The orders of $f\pm g$ are $1,6$.
Thus $Y=-(f+g)/(f-g)$ and its inverse have orders $\pm5$.
For either measured parameter $y$ the contact $H$ and exact
derivative order $d$ are $5/2,1/2$. In fact the logarithmic
coefficient of $\sqrt{-y}$ has order $-2$ by the odd order of
$y$. The other square root $\sqrt{1-y}$ differs from its
nearer sign by order four. Dividing this difference by
$\sqrt{-y}$ gives positive order and logarithmic coefficient
of order at least $-2$. Adding one gives a unit with coefficient
of order strictly above $-2$. Cubic lifting on units and the
integral target chart preserve the leading term since $H>2$.

Use slots at $z,2z,4z$ for $1\le z<2$ in units of slot zero,
with absolute weight $w$ and $x=wz$. Here $V,W$ denote
the local Witt inputs. They are unrelated to the global
constants. At $m=5$ the direct cuts satisfy
$1<\alpha<L/4$ and $b=2$, giving $111,211,21$ in that
order. Every reciprocal row in the table below satisfies
$1<L/4<\alpha<b/2<2$ and $1<b/3<\alpha<L/3$.
Thus the dyadic patterns are $121,12,22,21$, while the
ternary pairs are $12,11,21$. The passive savings use
Lemma~\ref{hot19:pair} with these actual cuts.

For the measured coordinate $0\le x\le H$ since each
listed absolute weight is at most $H/2$. Read the two
first equations in order, with inputs $T_x V,W$ in the notation
of Lemma~\ref{d18:weighted}. Initially take a rational shift.
Write $t$ for the local coordinate of contact $H$ and put
$g=\min(H,1+2x)$ for this calculation.
The first equation at zero gives
\(T_x V+[t]W=\xi T_x Z\) for some \(Z\in\mathcal W\). To obtain this, first remove \(T_x\) and apply \(\ker\theta=(\xi)\).
The first equation at one gives
\[
 -2\,\theta_1(T_x)\theta_1 Z=(t^2-t)\theta_1 W.
\]
In particular the valuation of \(\theta_1(T_x Z)\) equals
\(H-1+\nu(\theta_1W)\), with infinity permitted.
The identity \(\varphi\xi=\xi+[2](1-[2])\) gives
\[
 \varphi(T_x V)+[t]\varphi W
 =\xi\varphi(T_x Z)+
 \underbrace{[2](1-[2])\varphi(T_x Z)
       +([t]-[t]^2)\varphi W}_{B}.
\]
The expression \(B\) is divisible by a bracket of valuation
\(g\), since both terms are. Its evaluation is zero. Dividing
by that bracket first leaves an element in \(\ker\theta\),
so \(\nu(\theta(B/\xi))\ge g\).
The second reading is therefore the sum of terms of valuations
\(H-1+\nu(\theta_1W)\), at least \(g\), and
\(d+\nu(\theta_1W)\). As \(d<H-1\), cancellation requires
\(d+\nu(\theta_1W)\ge g\). Thus the middle second pivot before shifting is at least
$\min(g,d+b_1)$ for any lower bound $b_1$ on $\nu(\theta_1W)$,
and the new kernel admits the additional lower bound $g-d$.
The following procedure gives a lower bound \(\mathcal P(z,w)\)
for the shifted sum. Start with
\[
 p=\min(1,2(H-x)),\quad b_1=(p+2x-H)_+,\quad
 \mathcal P=\frac{x}{2}+\frac{\min(H,2x+p)-x}{2}.
\]
Indeed the first kernel gives
\(\nu(\theta_0 V)\ge H-x\), hence
\(\nu(\theta_1 V)\ge p\) by reduction modulo two. The next
equation equates orders \(2x+\nu(\theta_1V)\) and
\(H+\nu(\theta_1W)\), giving \(b_1\).

If the middle slot has order two, add
\((\min(g,d+b_1)-x)/2\) to \(\mathcal P\) and then replace \(b_1\)
by \(\max(b_1,g-d)\) by the cancellation just proved.
If the lower slot has order two, add
\[
 \min\!\left(x+\tfrac12\min(1,(H-2x-1+b_1)_+),
             d+\tfrac12\min(1,b_1)\right)-x/2 .
\]
In fact the lower second reading before shifting is
\(\theta_0(T_x Z)+(\partial t)\theta_0W\), and both estimates
follow by reduction from slot one, using the displayed equation
for \(\theta_1 Z\). This is where the order in which the two
second readings are taken matters.

For any third slot, put
\[
 v=H-2x+b_1,\quad r=\min(1,H-x+\tfrac12\min(1,b_1)),
 \quad q=\min(2r,v),
\]
\[
 B_*=\max\{\min(1,2v),\min(2,4r,2q-1)\}.
\]
Add \((\min(4x+B_*,H+\min(1,2b_1))-2x)/4\) to \(\mathcal P\).
Here the two equations give \(\nu(\theta_1V)\ge v\)
and \(\nu(\theta_0V)\ge r\). To see the bound \(B_*\),
write \(V=[u_0]+2[u_1]+4V'\). The first evaluation gives
\(\nu(\theta[u_0])\ge r\), the second gives
\(1+2\nu(\theta[u_1])\ge q\), and evaluation at the third
slot proves the second minimum. Reduction from slot one gives
the first minimum. If $v<0$ the first minimum is a trivial
lower bound, and the second also holds since $q<0$.
In the pattern $211$ the lower second equation has already
been imposed and the two first equations still hold.
The last estimate consumes only the first pivot at $4z$.
This proves all contributions. The rational
shift argument extends by continuity on each interval.

Integrate the resulting $\mathcal P(z,w)$ separately for the two weights,
using
\[
 \mathcal J=\frac6R\sum_{i=0}^1
 \left(\int_1^2 \mathcal P(z,w_i')\,\frac{dz}{z^2}-w_i'S_i\right).
\]
At $m=5$ take $(L,\alpha,b)=(5,1.119148,2)$,
$(w_0,w_1)=(.37295,.28338)$ and $(w'_0,w'_1)=(.33357H,0)$.
Then $s=s(4,w_0,w_1)>1.037203$, and with $B_0$ as in
Section~\ref{oc13:sec} one gets
\[
 12\Phi/\log2+(3+B_0)\log_2 3+5s-\mathcal J<.108193.
\]
For $e=4,5,6,\ge7$, the ternary calculation of
Proposition~\ref{hh10:forward} gives respective charges
$.237$, $.576$, $1.490$ and $2.046$ bits with this profile.
In its final table replace the baseline weights by the present
$w_0,w_1$ and retain the auxiliary weights $.231,.313,.309$.
 For $p\ge5$ use the weights
$(.407,.309)$ with $k=5$ at every exceptional order, giving
rate above $.0635$.

\emph{Reciprocal comparison.}
Set $f^2=A$ and $g^2=A\pm C$, taking the minus sign for either
difference. Use $Y=-(f+g)/(f-g)$ and $1/Y$. A rational line
requires real parameter in $[0,1]$. The parameters for a
difference are negative or nonreal, and Lemma~\ref{v8:recip}
excludes rational lines for a sum since $C$ is odd.
In $T=U^6$ the product polynomial is
\[
 (A-g^2)(T-1)^4-8(A+g^2)T(T-1)^2+16(A-g^2)T^2 .
\]
Its content is one at $n=0$ and $16$ at $n=7$, by coprimality
and $v_2(2A-C)=1$ in the latter case. For $A>C$ retain the
real-factor calculation in the proof of Lemma~\ref{aux7}.
For $C>A$ the sum gives the same product
$2G_{\rm cub}((\sqrt t+\sqrt{1+t})^2)$, where $t=A/C$.
For the difference $|Y|=1$, $|1-Y|=2\sqrt t$ and the larger
root modulus $r$ of $T+1/T=2-4Y$ satisfies
$r+r^{-1}=2(|Y|+|1-Y|)$. Each fibre therefore contributes
$G_{\rm cub}(1+\sqrt t)$ before taking $6\log_2$.

At odd $p\mid C$ the two parameters have orders $\pm e$
and are locally rational by lifting. The proof of
Lemma~\ref{aux7} applies with $e\ge6$ since the pole has
no loss at $p\ge5$ from order six on. At three use the
passive cost $B_0$ on the pole and the measured depths and
charges of Section~\ref{oc13:sec}. Away from $C$ the same
argument applies with $g^2=\pm J$, since the positive orders
of $A,J$ are at least four and two respectively. Write
\[
 T_0=24\Phi/\log2+(6+2B_0)\log_2 3+6\log_2(4.5366),
 \quad Q_2=(1/2-1/L+1/(2\alpha)-1/b)/R.
\]
For $n=0$, $\nu(1-Y)=1+m/2$, $\nu(1+Y)=1+v_2(J)/2$.
At $m=0$ use the short contact and loss $D=3/2$ of
Lemma~\ref{aux7}. At $m=5$ the first square root has order
$7/4$ and derivative order at least $7/4-3=-5/4$, since
$\nu(\mathcal L(f))\ge-2$ and $f-g$ is a unit with derivative
order at least $-1$. The second square root differs from one
by order $1/2$ and its derivative has order at least $-1$
by differentiating $-Y=1-(1+Y)$. Thus the short contact is
again $1/2$, with $D=5/4$.

For profiles II and III we can improve the zero-weight
estimate without charging a flag. Let $u_2$ denote a short
coordinate and $d=\max(0,-\nu(\partial u_2))\le D$.
In the pattern $121$ use middle-slot units, so that the factors
for the three slots are $2,1,1/2$. Read both middle layers,
then the first layer at the bottom, then the first at the top.
The first three readings contribute at least
$\min(1/2,1-d)$ by the $12$ proof of Lemma~\ref{prior17:pivot}.
The last reading has valuation at least one by the first-kernel
congruence there. If $d\le3/4$, this gives a total of at least
$3/4\ge7/4-D$.

If $d>3/4$, write $V,W$ for the two integral Witt inputs.
The two middle kernels force
$\nu(\theta_1W)\ge d$ and $\nu(\theta_1 V)\ge1/2+d>5/4$.
Reduction modulo two gives $\nu(\theta_0W)\ge3/8$.
The bottom equation then gives $\nu(\theta_0V)\ge7/8$.
By the two-digit bound of Lemma~\ref{d18:digits},
\[
 \nu(\theta_2V)\ge\min(2,4\cdot7/8,2\cdot5/4-1)=3/2.
\]
Also $\nu(\theta_2W)\ge1$, so the last reading
$\theta_2V+u_2\theta_2W$ has valuation at least $3/2$.
The total in middle units is at least $1-d+3/4\ge7/4-D$.
This saves a further $1/4$ over $3/2-D$ while charging no flag.
Retain Lemma~\ref{hot19:pair} for the other patterns. For a profile
$\mathbf 1_{[1,L)}+\mathbf 1_{[\alpha,b)}$, with
$R=1-1/L+1/\alpha-1/b$, the total extra saving is
\[
 \delta_0=\frac{24}{R}\int_1^{L/4}\frac{1}{4}\frac{dz}{2z^2}
          =\frac{3}{R}(1-4/L).
\]
Here we use $1<L/4<\alpha<b/2<2$ and $1<b/3<\alpha<L/3$.

For the alternative profile and profile IV use instead the
weight $1/8$ saving $\delta$ displayed in the proof of
Lemma~\ref{aux7}. With $\Delta_2$ the chosen saving, the
unsigned constant is $T_0+24(D\lambda-Q_2)-\Delta_2$.
For $n=7$ the pole of order five has $D=3/2$ by
\eqref{dh:pole}. Give the measured fibre weights
$(w'_0,w'_1)=(.38576,.27081)$, so $\mathcal J>6.394424$.
The constant is $T_0+7s-4+12(3\lambda/2-Q_2)-\mathcal J$.
The following table gives the reciprocal profiles. Each
$s=s(6,w_0,w_1)$ exceeds $1+\tau$, and each unsigned
constant is less than $M$.
\[
\begin{array}{c|rrrrr|rr}
 &L&\alpha&b&w_0&w_1&\tau&M\\\hline
 {\rm III}&4.9999&1.3333&3.9998&.40036&.27735&.17982055&20.753219\\
 {\rm II}&4.9999&1.3175&3.9524&.40264&.27746&.18080513&18.541523\\
 {\rm IV}&4.917&1.328&3.624&.41237&.27136&.17954158&20.710863\\
 \text{alternative}&4.79744&1.28360&3.57364&.41992&.27632&.1835246&21.21045\\
 n=7&4.901&1.2362&3.7083&.41759&.27994&.1860427&16.557904
\end{array}
\]
For a sum with $\mathsf S$ subtract $12D_+/(R\log2)$ by
Corollary~\ref{sg15:apply} on the twelve real lines. The
unrounded constants after subtraction are below $15.348424$
and $16.00675$ for profile III and the alternative respectively.

\emph{Charges.}
Use profiles III and II at $m=0,5$ when $n=0$ and keep the
charges in Section~\ref{oc13:sec}. At $m=5$ one may also use
$(.4078,.2973)$ with $k=7$ or $12$, giving rate above $.137$
in the latter case. Profile IV needs only $E\ge0$. For $n=7$
take $(.423,.305)$ at $k=7,8,9,10,11,12,10^6$ on the odd
exceptional orders away from three, using the last choice when
$p\mid e$. At three use the paired integrals of
Section~\ref{oc13:sec} through twelve and then weights
$(.425,.323)$ with $D=H-1$. From thirteen on the isolated
slope already exceeds $s$ and both isolated gains are positive.
The resulting rates are displayed below in the table of
lower charges on $E$ for the projection. Only the local
calculations above enter these rates.

For the alternative profile the measured rate increase at
$p\ge5$ exceeds $.04653$ at order seven with $(.427,.292)$
and $.07340$ at orders at least eight with the original
weights and $k=8$. Use the latter also at $p=e=7$.
At three discard the pair bonuses. For $e=6,7,8,\ge9$ use
$(k_0,k_1)=(6,5),(4,6),(5,6),(6,6)$ respectively, by the
tame improvement of Section~\ref{oc13:sec} at $e=6$.
The four values of
\[
 \big[3((e-3)g_0(k_0,w_0)+(e-1)g_1(k_1,w_1))
       +3-es+B_0\big]\log_2 3
\]
all exceed $1.239$, with zero slope in the last range.

For the subsequent projection, when one input is even, take $P_0=0$ for the retained count.
For the last column use $P_0=.576$ at $m=5$ and $.886$ at
$n=7$, since some odd prime must have order at least five.
These follow from the preceding proofs, using
$5\cdot.06313\log_2 7>.886$ and the divisible-order rate at
$5^5$.

For two odd inputs, $4\mid J$ prescribes $A\bmod4$.
If $A\equiv3\bmod4$ is required, use $.886$ for both counts.
If $A\equiv1\bmod4$ is required, take $0$ and $1.168$
respectively. Indeed two exceptional odd primes already
cost at least $2\cdot.886$. A single order above four costs
at least $1.400$ at three. At other odd primes order at
least six costs at least $6\cdot.09109\log_2 5>1.168$.
Order five at five costs at least $5\cdot.15656\log_2 5$.
A single other order five preserving the residue one must
occur at $p\ge13$, so costs at least
$5\cdot.06313\log_2 13>1.168$.

The rational enclosures in
\path{Reproduction/six/six_rows.py} use the integration and
root routines of \path{new17/six/core.py}. The cost checks
\path{direct.py} and \path{lcost.py} in the latter directory
give the remaining dyadic and odd-prime substitutions.
\end{proof}

The comparison for the two odd inputs can be used twice, once
with the alternative profile and once with profile III. This
gives the upper intervals as well as the endpoints needed by
the projection.

\begin{cor}\label{hi11:bounds}
For $A>C$ with both inputs odd under the comparison inputs of
Proposition~\ref{aux6} the following upper bounds are strict.
\[\begin{array}{l|rr}
 &a&c\\\hline
 A-C&144.35&137.91\\
 A+C&141.22&134.25\\
 A+C\text{ with }S&128.55&118.89
\end{array}
\]
For a difference at $a\ge142.14$ one has $A=x^4$, $C=y_0^6$
with squarefree $x,y_0$, $(xy_0,6)=1$, $6<u<7$,
$x\equiv\pm1\bmod 9$ and $J/(9C)\not\equiv-1\bmod 3$.
For a sum at $a\ge140.90$, or at $a\ge128.32$ with $\mathsf S$, one
has $A=x^4$, $C=11^7 y_0^6$ with squarefree $x,y_0$,
$(xy_0,66)=1$ and $x\equiv\pm2\bmod9$. In both upper
intervals $J\equiv0$ or $9\bmod27$.
For two odd inputs satisfying \eqref{hi11:res}
the bounds for $a$ in table order decrease to
$133.30,133.78,116.31$.

In fact the sum with $\mathsf S$ has $a<128$, $c<118.18$.
The two even difference rows of Proposition~\ref{aux6} have
$(a,c)<(115.21,111.88),(121.54,114.36)$ respectively, with
both comparisons componentwise.
\end{cor}
\begin{proof}
For $r=i/65536$ put
\[
 X=r+(M'+L_\epsilon(r))/\tau,\qquad
 Y=(V'+F_\epsilon(r))/\rho
\]
after subtracting lower charges from $M,V$ to obtain $M',V'$.
For $u\le r$ use the increasing reverse term to obtain $a<X$
and $c<X-r$. For $u\ge r$ use the decreasing direct term to
obtain $a<Y$ and $c<Y-r$. The following bounds $T$ exceed
$\max(X,Y)$ for the alternative profile. In this table $j=v_3(A)$
and $E$ uses that profile.
\[
\begin{array}{ll|rrrr}
 J&\text{condition}&M'&V'&i&T\\\hline
 A-C&\text{all}&21.21045&2.12610&422450&144.35\\
 &\eqref{hi11:res}&21.21045&1.10210&286811&133.30\\
 &E\ge.756&20.45445&2.12610&444802&142.14\\
 &j>0&21.21045&1.92010&392930&141.87\\\hline
 A+C&P\ge.886&21.21045&1.24010&300000&140.90\\
 &E\ge1.125&20.08545&2.12610&457184&141.22\\
 &E\ge1.239&19.97145&2.12610&460634&140.90\\
 &E\ge1.125,\ j>0&20.08545&1.92010&450000&140.90\\
 &\eqref{hi11:res}&21.21045&1.10210&291263&133.78\\
 A+C,\ \mathsf S&\eqref{hi11:res}&16.00675&1.10210&425663&116.31
\end{array}
\]
For the difference above the stated threshold, any exceptional
order above four on $A$ costs at least $.886$ and any exceptional order
on $C$ costs at least $.04653\cdot7\log_2 5>.756$.
The charges at three also exclude this prime from both inputs.
At $r=6$ one has $X<141.88$ and at $r=7$ one has $Y<140.83$,
forcing $6<u<7$. Now $A=x^4$ and $C=y_0^6$ give $3\mid J$,
hence $9\mid J$, so $x^4\equiv1\bmod9$ and $x\equiv\pm1\bmod9$.

For the sum the first case $P\ge.886$ covers all exceptions
to $A=x^4$ with $x$ squarefree. Otherwise $4\mid J$ forces
$C\equiv3\bmod4$. Some $p\equiv3\bmod4$ has odd order.
Three, seven at order seven and all orders at least eight
cost more than $1.239$ on the alternative profile. At order
seven the charge $.04653\cdot7\log_2p$ exceeds $1.125$ for
eleven and $1.239$ from nineteen onwards. Any further
exceptional order exceeds $.756$. This proves the sum bound
and forces $C=11^7y_0^6$ in the indicated upper interval.
Coprimality removes eleven from $x$. Since
$11^7y_0^6\equiv2\bmod9$, the sum is divisible by three, hence
by nine. Thus $x^4\equiv7\bmod9$, giving $x\equiv\pm2\bmod9$
by inspection of the six units. In either upper interval $9\mid J$.
For the difference $C\equiv1\bmod3$ and $1-y=-J/C$.
For the sum $C\equiv-1\bmod3$ and $1-y=J/C$.
Thus $J\equiv18\bmod27$ would imply \eqref{hi11:res} in either
case, contrary to the corresponding cut.

For the signed sum use profile III. If $P\ge.886$ take
$i=453403$, giving $a<117.31$, $c<110.39$. Otherwise the
same residue argument gives $E\ge7(.04864)\log_2 11>1.177867$.
At $i=643628$ the bounds are $a<128$, $c<118.18$, so its
putative upper interval is empty. For the even difference
rows use zero charges at $i=217985,470349$ respectively.
The enclosures in \path{Reproduction/six/six_rows.py} verify
these evaluations, including the bounds on $c$ before rounding.
For $a\ge83$ the direct test at $m=5,u=8$ already gives
$a<83$, so $c>75$. At $n=7$ use $c\ge7$.
\end{proof}

For the next two results take the rows of Proposition~\ref{aux6}
individually, with $a\ge83$ for $A>C$ and $c\ge86$ for $C>A$.
The upper endpoints for $A>C$ come from Corollary~\ref{hi11:bounds}.
Only the sum uses $\mathsf S$. Round the endpoints outward to
eighth bits and use the lower charges $P_0$ in the proof of
Proposition~\ref{aux6}.

Here are the precise lower charges on $E$ used in the projection.
The three profiles in order correspond to $(m,n)=(0,0),(5,0),(0,7)$.
Sum the charges for $p^e\Vert C$ at odd primes. At three the entries
in bits for $e=6,7,8,9,10,\ge11$ are
\[
 (2.47,2.26,2.59,3.50,3.50,3.84),\qquad
 (2.56,2.326,2.606,3.614,3.614,3.614),
\]
the first list applying in both profiles with $n=0$. At $p\ge5$
use zero at order six and $r e\log_2p$ thereafter, where the last
column overrides the others.
\[
\begin{array}{cc|rrrrrr|r}
 m&n&7&8&9&10&11&\ge12&p\mid e\\\hline
 0&0&.04864&.08110&.10435&.12093&.12093&.12093&.19052\\
 5&0&.04823&.08110&.10435&.12093&.12093&.13700&.19052\\
 0&7&.04600&.07800&.09900&.11400&.12500&.13400&.18000
\end{array}
\]
For $C>A$ use only the odd difference row. The required inputs
are $86\le c<109.50$, the first charge profile and
\[
 E<20.753219-.35303-.17982055c,\qquad
 c\ge106\ \Longrightarrow\ C=y^6,\quad y\text{ squarefree},\quad (y,6)=1 .
\]
These inputs follow from Proposition~\ref{gxi:shape} below,
whose proof uses no projection counts.

\begin{prop}[Projection at six]\label{sx17:list}
Under the preceding row inputs the following are upper counts of
distinct $C$. The initial column uses only the indicated parity,
sixth-fullness and rounded range for $c$. The last column further
requires $A/2^m$ not to be the fourth power of a squarefree integer.
Different rows may overlap.
\[
\begin{array}{rcc|rrr}
 J&m&n&\text{initial}&\text{retained}&\text{additional condition}\\\hline
 A-C&0&0&46369579&7181267&2519219\\
 A+C&0&0&4368930&852773&338633\\
 A-C&5&0&2034494&311357&190320\\
 A-C&0&7&1174413&281011&81191\\
 C-A&0&0&1433987&173029&\text{--}
\end{array}
\]
\end{prop}
\begin{proof}
Write $i=\lfloor8a\rfloor$ and $j=\lfloor8c\rfloor$. The ranges
of $j$ in table order, with right endpoints excluded, are
\[
 [0,1104),\quad[0,946),\quad[600,896),\quad[56,915),\quad[688,876).
\]
For $A>C$ start at $i=\lceil8a_{\max}\rceil-1$, using the strict
upper endpoint of the row. At odd inputs $4\mid J$ forces
$A\equiv C\bmod4$ for the difference and $A\equiv-C\bmod4$ for
the sum. This selects the two values of $P_0$ in
Proposition~\ref{aux6} for the retained and last columns.
At even inputs use zero and the corresponding exceptional charge.

The largest positive root of $X^3-3bX=2\sqrt d$ for $b\ge0,d>0$
lies above $\sqrt{3b}$ and increases with either parameter.
Thus $F_\epsilon$ decreases and $L_\epsilon$ increases. A necessary
test on an index $i\ge\max(664,j)$ is
\[
 \rho i/8+P_0<V+
 F_\epsilon\big(\max(0,i-j-1)/8\big).
\]
With the right side rounded upwards, retain the largest passing
index $i_*$ or discard $j$ if none passes. A rejected index remains
impossible at all smaller $j$, so the descending scan can reuse
its upper endpoint. For any actual witness $i\le i_*$ and
$u<(i_*+1-j)/8$. Consequently
\[
 E<M+L_\epsilon((i_*+1-j)/8)-\tau j/8 .
\]
When $i_*-j\ge120$ simply omit this test. In the last row use
$j/8$ in the given bound on $E$, requiring zero charge from
$j=848$ onwards.

The scripts \path{new17/six/cases.py}, \path{budget.py} and
\path{core.py} form the table. Three integer square roots enclose
$2^{k/8}$ between consecutive multiples of $2^{-48}$. Use the lower
endpoint before inversion and the upper one in the increasing
reverse expression. Cubic roots are bounded above by rational
bisection. For the natural logarithm reduce to $1\le z\le2$ by
powers of two. With $t=(z-1)/(z+1)$ the error after
$2\sum_{h=0}^{41}t^{2h+1}/(2h+1)$ is between zero and
$2t^{85}/(85(1-t^2))$. For an upper enclosure $B$ of the charge
budget the integer test is strict comparison with
$1+\lfloor1000B\rfloor$, discarding nonpositive cutoffs.

In the same directory \path{counts.cpp} visits the odd part of
$C$ by adjoining successively larger odd primes with orders at
least six. The odd part is below $2^{138}$, so every prime is
below $2^{23}$. Unique factorization gives exactly one visit per
integer, including the empty product. Compare with
$\lceil 2^{k/8}\rceil$ by integer roots, adding $56$ to the
index when $n=7$. In thousandths of a bit use exact charges at
three and
$\lfloor1000re\lfloor128\log_2p\rfloor/128\rfloor$ at every
other charged prime, computed from the bit length of $p^{128}$.
This rounds each charge down. The resulting initial and passing
counts give the table. They do not assert existence of a partner.
\end{proof}

For the next bounds the projection counts themselves play no
role. The following local estimates are recalled from Proposition~\ref{aux6}. When
$3\mid A$ take $P\ge.523$, or $.237$ if $m=5$. If $m=5$ the reciprocal comparison admits the profile II multipliers
$(.4078,.2973)$ at $p\ge5$ of order seven, with the cost formula
of Section~\ref{oc13:sec}. We use these multipliers separately
from the rounded rate $.04823$.

\begin{cor}[Upper intervals at six]\label{sx17:upper}
For $A>C$ assume the corresponding comparisons and local charges
of Proposition~\ref{sx17:list} and the additional inputs just stated.
In the table each pair is a strict upper bound on $(a,c)$.
Let $\mathcal F$ consist of fourth powers of squarefree
integers and let $\mathcal C$ be the family in the last
column, where $y$ is squarefree and $(y,6)=1$. For the sum
require also $11\mid y$.
\[
\begin{array}{rcc|ccc|r}
 J&m&n&A/2^m\notin\mathcal F&3\mid A&C\notin\mathcal C&\mathcal C\\\hline
 A-C&0&0&(134.69,130.07)&(138.43,133.10)&(142.16,135.38)&y^6\\
 A+C&0&0&(117.31,110.39)&(119.34,110.95)&(127.48,117.50)&11y^6\\
 A-C&5&0&(110.94,108.52)&(113.38,110.43)&(112.18,108.59)&y^6\\
 A-C&0&7&(110.97,105.73)&(114.98,108.99)&(119.54,112)&128y^6
\end{array}
\]
In particular, for a sum with $a\ge127.48$ or $c\ge117.50$
one has $A=x^4$, $C=11y^6$, $(xy,6)=1$, $11\mid y$ and
$x\equiv\pm2\bmod9$ with both bases squarefree.
\end{cor}
\begin{proof}
Use the following lower charges $(P_*,E_*)$ for the three columns,
in table order.
\[
\begin{array}{ccc}
(.886,0)&(.523,0)&(0,.79057)\\
(.886,0)&(.523,1.177867)&(0,1.44633)\\
(.576,0)&(.237,0)&(0,.78436)\\
(.886,0)&(.523,0)&(0,.74766)
\end{array}
\]
The first column uses the exceptional charge on $A$. For a
difference, failure of the indicated shape on $C$ requires three
or an odd prime of order at least seven. At $m=0$ the smallest
permitted charges are bounded below using $7r\log_2 5$ with
$r=.04864,.046$ respectively. For $m=5$ take
$(L,\alpha,b)=(4.9999,1.3175,3.9524)$ in the reciprocal slope
$s(k,w,v)$ of Section~\ref{oc13:sec}. Direct evaluation gives
\[
 \begin{aligned}
 1.18080513&<s(6,.40264,.27746)<1.18080514,\\
 1.22906361&<s(7,.4078,.2973)<1.22906362 .
 \end{aligned}
\]
For these enclosures split the integral defining $g_i$ at the
profile endpoints and at $wu=1,1-2/k,1+2/k$. On each interval
integrate $(h u+d)/u^2$ by $h\log u-d/u$ and use the preceding
logarithm bounds, as in \path{new17/six/core.py} with the last
argument of \texttt{gain} equal to $k/2$. The slope difference
times $7\log_2 5$ exceeds $.78436$. Higher orders and the charge
at three give more.

For the sum the second and third bounds already follow from the
first if $A\notin\mathcal F$. Otherwise $A=x^4$ and $4\mid J$
forces $C\equiv3\bmod4$. Some $p\equiv3\bmod4$ has odd order.
Its charge is at least $7(.04864)\log_2 11>1.177867$, since
three, $p=e=7$ and all orders from nine onwards cost more than
$1.44633$. The same larger bound holds for $p\ge19$ at order
seven. If eleven has order seven, failure of the stated shape
requires an additional charge of at least $.79057$ at another
prime. This justifies all three columns.

For a cut $t=i/65536$ put
\[
 D(t)=\frac{V-P_*+F_\epsilon(t)}{\rho},\qquad
 R(t)=\frac{M-E_*+L_\epsilon(t)}{\tau},\qquad
 U(t)=\max\{D(t),t+R(t)\}.
\]
If $u\ge t$, the direct comparison gives $a<D(t)$ and
$c=a-u<D(t)-t$. If $u\le t$, the reverse comparison gives
$c<R(t)$ and $a=c+u<R(t)+t$. Hence on both sides
$a<U(t)$ and $c<U(t)-t$. The cut numerators are
\[
 \begin{array}{rrr}
 302987&348882&444513\\
 453403&549631&653999\\
 158618&192957&235556\\
 343182&392514&493766
 \end{array}
\]
in the same order. The script \path{new17/six/upper.py} verifies
both strict inequalities against each displayed pair using
\path{core.py}. To enclose $2^t$, write $i=256q+r$ with $0\le r<256$.
Eight integer square roots give the lower fixed-point parts of
$2^{q/256}$ and $2^{r/256}$ at precision $2^{-128}$. Eight more
square roots at that precision on the second factor cost less
than two units in all, since each square root on $[1,\infty)$
contracts errors by at least a factor of two. Add one unit to
the first lower endpoint and two to the second before multiplying
for the upper bound. Use the lower product before inversion.

In the indicated upper sum interval the three columns now imply
$A=x^4$, $3\nmid x$, $C=11y^6$ with the asserted restrictions.
Modulo three the sum vanishes, so powerfulness gives $9\mid J$.
As $C\equiv2\bmod9$, one has $x^4\equiv7\bmod9$, or
$x\equiv\pm2\bmod9$.
\end{proof}

\subsection{Three bounds when the fourth-full term is larger}
\label{dr18:sec}
The dyadic orders distinguish three residual differences.
The first bound in each row uses only the analytic
inequalities. The last two columns also use the partner search.
\begin{thm}\label{dr18:cut}
At $(2,4,6)$ take $A>C$, $J=A-C$, $a=\log_2 A$, $c=\log_2 C$,
$u=a-c$. Assume the inputs of Corollary~\ref{sx17:upper},
the same comparison and local rules at the weights below and
the finite checks here. Both bounds in each row are strict.
These bounds do not require $\mathsf S$.
\[
\begin{array}{cc|rr|rr}
m&n& a\text{ before search}&c\text{ before search}&
 a\text{ after search}&c\text{ after search}\\\hline
0&0&144.315&137.872&144.315&137.872\\
5&0&115.150&111.819&114&110.906\\
0&7&121.529&114.351&121&113.917
\end{array}
\]
\end{thm}
\begin{proof}
Use $F_0$ from Proposition~\ref{aux6} and the increasing
$\mathcal L_*$ of Section~\ref{sv17:sec}. The latter depends only
on the ratio and the sign. Indeed the reciprocal parameters are
$-B,-1/B$ for $B=(\sqrt{2^u}+\sqrt{2^u-1})^2$ on this difference
as well. Keep both factors of the product in
Proposition~\ref{aux6}. Use
\[
 \rho a<V+F_0(u),\qquad \tau c<M+\mathcal L_*(u).
\]
The constants and the cut $r=i/65536$ are
\[
\begin{array}{cc|rrrr|r}
m&n&\rho&V&\tau&M&i\\\hline
0&0&.036783508&2.164100652&.1835246&21.21045&422275\\
5&0&.037203&.108193&.18080513&18.541523&218283\\
0&7&.036509&1.460&.1860427&16.557904&470390
\end{array}
\]
The two even rows use Proposition~\ref{sx17:list}. The odd reverse
row is the alternative profile of Proposition~\ref{aux6}. In the odd direct row we
need only consider $a\ge142.14$. Below that threshold $u\ge r$
already gives $c<142.14-r$, and $u<r$ uses only the reverse row.

At $a\ge142.14$ in the odd row Corollary~\ref{hi11:bounds} gives $A=x^4$,
$C=y^6$, $(xy,6)=1$, with squarefree bases. In
Proposition~\ref{hh10:forward} take
\[
 (L_0,\alpha,\beta,w_0,w_1,k)=(5,1.1284,2,.37218,.28280,.13852).
\]
Only order four occurs on $A$. With $d=L_0/4$ and $t=1/(4k)$,
we have $1<\alpha<d<t<2$, $4k>1/2$ and $2kd<1/2$.
Thus the dyadic patterns and pivot bounds there apply unchanged.
At three $j=0$, with the same two paired patterns since
$\alpha<L_0/3<2$. In the notation of that proposition put
\[
\begin{aligned}
R&=1-1/5+1/\alpha-1/2,\qquad \lambda=(1/\alpha-1/2)/R,\\
Q_3&=((1-1/\alpha)/2+1/\alpha-3/5)/(3R),\\
H&=\tfrac54(1-1/\alpha)-k\log\alpha-\tfrac14(1/\alpha-1/d)
     -(1/d-1/2)\\
 &\qquad +k\log(t/d)+\tfrac12(1/t-1/2)-k\log(2/t).
\end{aligned}
\]
Using the two gains at contact two, the slope and cost satisfy
\[
\begin{aligned}
 3(g_0(2,w_0)+g_1(2,w_1))-1&>.036783508,\\
 12\Phi^+/\log 2+(3+6\lambda-12Q_3)\log_2 3
 -6(H-2kS_0)/R&<2.164100652 .
\end{aligned}
\]
Here $\Gamma\ge2.41509$ in the scalar bound. See the enclosures
in \texttt{bounds.py}. To bound $2^r$
at precision $D=2^{96}$ start at $D2^i$ and replace
$z$ by $\lfloor\sqrt{Dz}\rfloor$ sixteen times. The error is
less than two units since the derivative is at most $1/2$
throughout. Round the two square roots in $B$ upwards and use
monotonicity of the product in $B$. For $F_0(r)$ use the lower
endpoint for $2^r$ and upper roots for the increasing functions
of $2^{-r}$. Splitting at $u=r$, the maximum of
$r+(M+\mathcal L_*(r))/\tau$ and $(V+F_0(r))/\rho$ bounds $a$.
Subtract $r$ for $c$. This proves the first two columns of bounds.

\smallskip\noindent\emph{Finite check for the even rows.}
Take respectively $a\ge114$ and $a\ge121$. The three columns
of Corollary~\ref{sx17:upper} imply
\[
        A=2^m x^4,\qquad C=2^n y^6,\qquad (xy,6)=1
\]
with $x,y$ squarefree. Cover $a$ by the half-open intervals
$[b,b+.01)$ starting at the indicated thresholds. In each
choose $i_b$ with $(V+F_0(i_b/65536))/\rho<b$. Thus
$u<i_b/65536$ and $c>b-i_b/65536$. If $c_*$ is the first bound
for $c$ in the table and $l_b=\lfloor1000(b-i_b/65536)\rfloor/1000$,
test all the indicated bases in
\[
   2^{(b-m)/4}\le x<2^{(b+.01-m)/4},\qquad
   2^{(l_b-n)/6}\le y<2^{(c_*-n)/6}.
\]
The endpoints and the integers $i_b$ in \texttt{wide.txt}
are certified in \texttt{windows.py}. Floating point proposes
values only. Integer powers and directed rational arithmetic
certify every endpoint. The last interval for $n=7$ extends
to $121.53$.

Use two unsigned words for the difference, computing the squares
of $x^2$ and $y^3$ before shifting by the prescribed orders at
two. All products lie below $2^{122}$. Each rectangular input
has positive difference, verified at the extreme bases.
After removing primes through $127$, rejecting order one, a
powerful residual $q$ has the form $q=v^3w^2$ with $v$
squarefree. Consequently $\min(v,w)^5\le q<2^{122}$.
The list of integers free of these small primes below $2^{122/5}$
has $2521580$ members, including one. Use Lemma~\ref{lp17:rough}
on this list. If $v$ is small the quadratic characters match
those of $v$, and if $w$ is small the cubic characters match
those of $w^2$. Both tables keep collisions. Divisibility by
the proposed smaller factor is necessary. The host then tests
exact divisibility by its cube or square and the complementary
integer root. Two controls use $20\le x\le60$, $0\le y\le3$
for each choice of $(m,n)$. Trial division agrees in every
position, including the positive controls at $y=0$.
\[
\begin{array}{cc|r|r|r|r}
m&n&\text{boxes}&\text{positions}&\text{returned}&\text{primitive powerful}\\\hline
5&0&115&89100195991&32227&0\\
0&7&53&96794815839&36499&0
\end{array}
\]
The separate odd-base sieve in \texttt{audit.py} checks the
ordered inputs by their digests. Finally repeat the reverse
cut with the certified bounds $a<114,121$, respectively. The
upper bound for $c$ is now the maximum of
$(M+\mathcal L_*(r))/\tau$ and the difference between the new bound for $a$ and $r$.
Use $i=202790,464230$ in that order.
\end{proof}

\subsection{The odd sum at six and a projection for both signs}
\label{os18:sec}

In the odd sum the upper residue condition singles out the
prime eleven. Its exact charge narrows the height interval
before the final projection.
\begin{thm}\label{os18:sum}
For $(2,4,6)$ assume the inputs of Corollary~\ref{sx17:upper},
including $\mathsf S$, and the finite check below. If $A>C$ and $A+C$ is
powerful with both inputs odd, then
\[
          a<127.48,\qquad c<117.50.
\]
\end{thm}

\begin{proof}
Suppose at least one bound fails. By Corollary~\ref{sx17:upper},
put $A=x^4$, $C=11^7z^6$ with $x,z$ squarefree, $(xz,66)=1$,
$(x,z)=1$ and $x\equiv\pm2\bmod9$. Then $C\equiv2\bmod9$ and
$9\mid J=A+C$. If $J\equiv18\bmod27$, then $J/C\equiv9\bmod27$,
giving $a<116.31$ by Corollary~\ref{hi11:bounds}. Thus
$J\equiv0,9\bmod27$. Also $J\equiv4\bmod8$.

Use $u=a-c$ and the functions of Proposition~\ref{aux6}. The
two comparisons in Proposition~\ref{aux6}
and the order-seven charge $1.177867$ at eleven give
\[
 a<D(u)=\frac{2.12610+F_1(u)}{.036509},\qquad
 c<R(u)=\frac{14.170557+L_1(u)}{.17982055}.
\]
The first bound decreases with $u$ and the second increases.
If $a\le127$, then $c\ge117.50$, so $u\le9.50$ and
$R(9.50)<117.50$, a contradiction. We already have $a<128$.

Take $a_0=i/128\le a<a_1=(i+1)/128$. For each $i$ from $16256$
through $16383$ choose $r_0,r_1$ on the grid of denominator
$65536$ satisfying
\[
        r_0+R(r_0)<a_1,\qquad D(r_1)<a_0 .
\]
Then $u<r_1$ and $a<u+R(u)$, whence
\[
              a_0-r_1<c<a_1-r_0 .
\]
For the upper bound use $c<R(r_0)$ if $u\le r_0$ and
$c=a-u$ otherwise. Impose also $c\ge117.50$ when $a_1\le127.48$.
The program \texttt{grid.py} checks the two strict inequalities
by the rational enclosures of \texttt{new17/six/core.py}.
It encloses the corresponding integer intervals for $x,z$ by
integer powers. The nonempty bands start at $i=16280$.

\smallskip\noindent\emph{A small factor in one of two classes.}
The integer $Q=J/36$ is odd. A prime $p\mid Q$ is coprime to
$11xz$ and
\[
       \left(\frac{x^2}{11^3z^3}\right)^2\equiv-11\pmod p.
\]
By quadratic reciprocity $p\bmod11$ belongs to $1,3,4,5,9$.
Except at three, such a prime must have order at least two.
Remove the powers of these primes up to $139$, checking the
orders as they are removed. The remaining factor $B$ must be powerful.
We have $Q<2^{123}$ since $x<2^{32}$ and $11^7z^6<2^{120}$.
Write $B=d^3w^2$, putting an odd order of at least three into
$d$ once and assigning the remaining even part to $w^2$.
At least one of $d,w$ is below $2^{25}$, since otherwise
$B\ge2^{125}$.

Sieve the positive integers below $2^{25}$, permitting only primes
above $139$ in the five residue classes. This gives $1432732$
values, including one. For each candidate $d$ store its quadratic
classes at the first $24$ primes from five on. For each candidate
$w$ store the cubic classes of $w^2$ at the first $15$ primes
congruent to one modulo three. All these primes are at most $139$.
Use the corresponding classes of $B$ for lookup, keeping collisions.
In the quadratic test also $B\equiv d\bmod8$. Test $d^3\mid B$
with square quotient, or $w^2\mid B$ with cube quotient, by exact
division and integer roots.

\smallskip\noindent\emph{Counting the tests.}
For the lookup, $Q=(x^4-25)/36+(11^7z^6+25)/36$ is a sum of
integers. At each pair of test primes precompute the classes
at the sum of the two residues modulo their product, recording a
separate flag for divisibility. A flagged prime of order one
or in a forbidden class rejects the position. Otherwise one
may revert to individual divisions and recompute all classes.
If there is no flag, $v_3(Q)$ up to three is read modulo $81$,
and its contribution is subtracted in the groups of order two
and three. At higher order use individual divisions.

For each band, take squarefree $z$ prime to $66$ and odd $x$
prime to $11$ with the stated residue modulo nine. Require the
two allowed residues of $J$ modulo $27$. We may omit both the
squarefreeness test on $x$ and $(x,z)=1$ in generating the
positions, since the prime restrictions are necessary for
every genuine pair. The program \texttt{new18/odd/test.cpp}
tests $7\,583\,341\,187$ positions and returns none.
The independent count in \texttt{audit.py} groups $x$ by the
$60$ allowed classes modulo $594=2\cdot27\cdot11$ and agrees
on each of the $104$ bands.
\end{proof}

\begin{prop}\label{os18:direct}
Assume the comparisons and local rules of
Section~\ref{sec:fourfold} and Proposition~\ref{aux6}.
For $A>C$, $A$ fourth-full, $C$ six-full, $(A,C)=1$ and
$J=A-C$ or $A+C$ powerful, put
\[
 W=\prod_{\substack{p\ne2,\ p^e\Vert A\\ e\ge5}}p^e,
 \qquad N=\prod_{\substack{p^6\Vert C\\p\ne2,3}}p^2
            \prod_{\substack{p^7\Vert C\\p\ne2,7}}p .
\]
With $t=C/A$ and $\epsilon=0,1$ for difference and sum respectively,
write
\[
 \Psi_\epsilon(t)=2\log_2\left(1+2\sqrt t+
                \sqrt{4\sqrt{\epsilon t^2+t}+4\sqrt t}\right).
\]
Then
\[
 .08582a+.04114\log_2 W
   < D+\Psi_\epsilon(t)+.42359\log_2 N ,
\]
with $D=3.199,1.511,3.624$ at $(m,n)=(0,0),(5,0),(0,7)$,
respectively.
\end{prop}
\begin{proof}
Apply the direct Gaussian comparison with the cuts and weights
in the local estimates of Proposition~\ref{aux6}. We extend its pole
calculation to order six. At an odd prime $p^e\Vert C$, all
eight branches of
\[
       C/Y=U^8/(4(U^4-1)),\qquad Y=\pm A,
\]
have $\nu_p(U)=e/8$ by the Newton polygon. The logarithmic
multiplier $8-4U^4/(U^4-1)$ is a unit. Thus the first
coefficient has valuation at least $e/8-1$, and the aggregate
loss is at most $(8-e)_+\lambda\log_2p$. If $p\mid e$, the
logarithmic coefficient of $C/Y$ is integral, since the unit
part is unramified and $p\mathcal L(p)$ is integral. As in
the local calculation, this removes the loss entirely.
This gives precisely the majorant $\lambda\log_2N$ with
$\lambda<.42359$. Nothing changes at primes of $A$. For $n=7$
the dyadic formula of Section~\ref{sec:fourfold} with the
profile of Lemma~\ref{aux7} gives
$.658+7(.42359)<3.624$, without absorbing any dyadic order
into $N$. The remaining dyadic bounds are those of the same
proof. Use the archimedean estimate of Section~\ref{sv15:sec}
for the indicated sign.
\end{proof}

\subsection{The upper range for the odd difference}

Here the reciprocal estimate distinguishes sixth powers from
integers with one prime of higher order. We isolate the finite
part of the argument so that an identity between list sizes
cannot be used to infer a vanishing statement.

\begin{prop}\label{gxi:shape}
For odd inputs $C>A$, $J=C-A$ and $c\ge86$, use the comparison
inputs of Proposition~\ref{aux6}. Subject to the finite checks
below one has $c<109.50$, and $c\ge106$ requires $C=y^6$
with $y$ squarefree and $(y,6)=1$. No mixed reflection is used.
\end{prop}
\begin{proof}
Take $t=A/C$, $D=65536$, and $K_1$ of Section~\ref{oc13:sec}.
The two inequalities there give
\[
\begin{split}
 .036509c+1.036509\log_2 t+P&<3.7951,\\
 .17982055c+E+K_1(t)&<20.753219 .
\end{split}
\]

Since $G_{\rm cub}$ increases, $K_1(t)>K_1(1)>.35303$.
Thus $c<114$ and for $c\ge106$ we have $E<1.340$.
This excludes three, orders at least eight, a seventh order
at seven and two exceptional orders. Hence $C=y^6$ or
$C=py^6$ with $p\mid y$ and $y$ squarefree coprime to six.
At $c\ge108.861$ the direct inequality gives $Dt<58131$,
whereas $.17982055c+7(.04864)\log_2 5+K_1(58131/D)>20.753219$.
Thus only $C=y^6$ remains there. Similarly, at $c\ge106.8$
use $Dt<61131$ to rule out $p=13$.

For clarity, the first finite input is the absence of primitive
powerful differences in the following bounded domain.
For each odd squarefree $y$ coprime to three with
$109.50\le 6\log_2 y<114$, set $C=y^6$. Write $A=qx^4$ with
$x$ odd, $q$ fourth-power-free, $\operatorname{rad}(q)\mid x$,
$q\equiv1\bmod4$ and $(qx,y)=1$. The domain uses $0<t<1$
and the two displayed inequalities together with profile IV.
It is enough to test $q<2^{114}$ and $x<2^{29}$, factoring
$C-qx^4$ or testing for representation as a square times a
cube. The bands split at $110.50,111,111.50$. For the first
band with $q>1$, put $b=\operatorname{rad}(q)$ for the following table.
For $p^j\Vert q$ take $e=4+j$ and charge the cost for order
$e$ in Section~\ref{oc13:sec}. At three this is $1.400,2.521,2.378$
respectively. The same section bounds every higher representative
in each class from below by the chosen cost. For $p\ge5$ this
follows from monotonicity of $e\kappa$ except possibly when
$p\mid e$. For the two exceptional choices $p=e=5,7$, use
$9(.12466)>5(.15656)$ and $11(.12985)>7(.15656)$.
If $3\nmid q$ and $3\mid x$, also charge $.523$ for the
order at three. Write $P$ for these charges before rounding.
Then $P\ge .31565\log_2 b$. Consequently $b<2^{21}$,
since otherwise \eqref{oc13:direct} implies $t<.011$ while
$A\ge b^5\ge2^{105}>.011\cdot2^{111}$. In particular a
prime list through $2100000$ suffices.

For $H\le8c<K$ the following are strict bounds.
\[
\begin{array}{rr|rr|rr}
 H&K&t>&P<&\#y&\#(q,x)\\ \hline
880&884&.019567&5.663&5977&32417481\\
879&880&.013108&6.266&1437&31341687\\
878&879&.008010&7.007&1419&35706239\\
877&878&.004213&7.972&1394&40762840\\
876&877&.0016575&9.372&1382&47093221\\
\end{array}
\]

The cutoffs and the $697$ returned powerful records in this
band can be checked by \path{new14/lower/bounds.py} and
\path{new14/lower/check.py}. None is primitive. Checking these
records does not establish completeness of the search.
For $q=1$ use that both odd parts of $y^3\pm x^2$ must be
powerful, since the two factors have no odd common divisor.
For $q>1$ the last three bands admit the respective lower
bounds $.06031,.12826,.22833$ on $t$ and upper bounds
$3.961,2.814,1.933$ on $P$ in Section~\ref{oc13:sec}.
The vanishing input includes these bands and the fourth powers.

It remains to check the nonpure cases below $109.50$.
Use $E\ge7\cdot.04864\log_2p$ at the indicated prime.
For $p\ge17$ this is impossible already at $c=106$ since
$K_1(t)>.35303$. For $p=11,13$, substitution at $c=106$
gives the respective bounds
\[
\begin{array}{c|rr}
 p&Dt>&P<\\\hline
 11&35389&.886\\
 13&49152&.523
\end{array}
\]
At eleven, $4\mid C-A$ requires $A\equiv3\bmod4$. Some
odd prime then has order at least five, costing at least
$.886$ as above. At thirteen, $A=x^4$ with squarefree $x$
prime to six is necessary, and $13\nmid x$ by coprimality.

At five split at $106.8$. Below this cut let $E_0$ be
$7\cdot.04864$ times the lower logarithm enclosure at five,
and from the cut onwards use $E_0=.79049$. Use the respective lower
endpoints $106,106.8$ to get $P<4.605,2.720$.
In detail, find $r$ with
$.17982055c+E_0+K_1(r/D)>20.753219$ at the endpoint.
As $K_1$ decreases, $Dt>r$, giving the stated bounds by the
first inequality. For each sixteenth-bit band repeat the
calculation at its lower endpoint or the lower endpoint of
the range, whichever is larger.

Write $A=qx^4$ with $x$ odd and squarefree and
$\operatorname{rad}(q)\mid x$. Require $q\equiv1\bmod4$,
$5\nmid qx$. Generate $q$ by adjoining $s^{e-4}$ at distinct
odd primes $s$ of orders $e\ge5$. Use the full lower costs
of profile $A$ in Section~\ref{oc13:sec}, including the
order-four charge at three. If $3^4\Vert A$ and $q\equiv1\bmod3$,
then $A/81\equiv-C\bmod3$. The additional $1.016$ in $E$
of that section rules this out already at $c=106$.

For the budget $4.605$ it suffices to use primes below $25000$
and orders through twelve away from three. Indeed
$.31565\log_2 25000$ and $13\cdot.12985\log_2 7$ exceed
the budget. At three the direct calculation in \texttt{lcost.py}
gives a cost above $4.605$ at each order from $15$ through
$67$ and $3^{68}>2^{107}$. For the budget $2.720$, primes
below $421$ and orders through eight suffice, using
$.31565\log_2 421$ and $9\cdot.12466\log_2 7$ and the
order-nine and higher bounds at three.

For each charge $P_0$ and band lower endpoint $H$, find an
integer $h$ by bisection with
\[
       .036509H+1.036509\log_2(h/D)+P_0>3.7951 .
\]
Discard $h\le r$. Test the remaining intervals $rC<DA<hC$
by increasing $x$, with the endpoints of the eligible list of
$C$ moving in the same direction. Below $106.8$ enumerate the
eligible $y$ in $[135000,174519)$ with the stated height
bounds, and above it at five allow $[174517,221434)$.
The integer-power checks on these endpoints are in
\texttt{five\_shape.py} and \texttt{shape\_extra.py}.

Use bit sets at three and at primes through $83$ together
with $97,103,109,127$. Since $4\mid J$ and $J/4<2^{107}$
the smaller-factor test of Lemma~\ref{lp17:rough} suffices.
For $q\equiv1\bmod8$, $J/4$ is odd. Use
$\lfloor C/4\rfloor-\lfloor A/4\rfloor$ for the residue
indices, with the second offset negated modulo the group
product. Otherwise strip the full power of two first.
The table counts all positions after the strict ratio test,
then those remaining after the bit sets.
\[
\begin{array}{c|r|rrrr}
 p&\#y&\text{positions}&\text{tested}&\text{powerful}&\text{primitive}\\\hline
5&785&11233952619&5843977883&0&0\\
13&285&107270202&21495904&0&0\\
5&2373&13196529725&7033263674&0&0\\
\end{array}
\]
The first two rows use $106\le c<106.8$ and the third uses
the remaining range at five. A separate count in
\texttt{audit\_shape.py} fixes $y$ first and takes the
difference of two cumulative counts of allowable $x$.

The three recorded zero counts are the second finite input.
The domain and ledger checks in \path{new17/six/verify.py}
verify the interval counts separately from the powerful tests.
\end{proof}

\subsection{Counting after the order and height tests}

The next count uses the odd order-six condition before the
later refinements. Only the first four rows require the
exclusions for a larger four-full input.

\begin{prop}\label{gxi:counts}
Use Proposition~\ref{sx17:list} and Corollary~\ref{sx17:upper}
row by row. For $A>C$ use the corresponding exclusion at
seven in Corollary~\ref{lp17:both}, with $\mathsf S$ only
for the sum. For $C>A$ use the odd difference in
Theorem~\ref{r6l:frame}, Theorem~\ref{top17:cut} and Corollary~\ref{pa17:case}, with their
respective inputs. Write $\mathcal F$ for the fourth powers of squarefree
integers. The following are upper counts of distinct $C$ per
row, with overlap possible between rows. The first count
imposes an order six after the new cut for $C>A$. The second
also imposes the exact upper bounds on $c$.
\[
\begin{array}{rcc|rr|rrr}
 J&m&n&\text{order six}&\text{retained}&
 A/2^m\notin\mathcal F&C\text{ square}&\text{forced pair}\\\hline
 A-C&0&0&6929994&6889490&2420874&4420012&3122914\\
 A+C&0&0&751556&744892&307389&183597&0\\
 A-C&5&0&301293&298686&180522&182894&66808\\
 A-C&0&7&253946&253390&73296&0&0\\
 C-A&0&0&165738&165738&\text{--}&112005&\text{--}
\end{array}
\]
The third count permits the indicated exception. The fourth
counts squares among the retained $C$. In the first four rows
the last count is the number of those squares for which the
test forces $A/2^m\in\mathcal F$. At $m=5$ this means
$A=32x^4$. For $C>A$ all $112005$ square inputs instead
require $A$ not a fourth power. Of the $165738$ values,
$24774$ lie in $106\le c<108.861$ and all of these are
sixth powers.
\end{prop}
\begin{proof}
Start with the retained counts of Proposition~\ref{sx17:list}.
For $C>A$ the cut $c<108.861$ removes $6745$ sixth powers,
leaving $166284$. If no prime of $C$ had order six, then
$C$ would be seven-full. In this orientation
Theorem~\ref{r6l:frame} with $k=7$ would give
\[
 4.6526=.05410\cdot86\le .05410c
 <.480+\log_2(4(1+\sqrt{A/C})^2)<4.480 .
\]
Thus $546$ further entries are removed. Corollary~\ref{pa17:case}
applies to the square inputs in this last row.
For $A>C$ the corresponding exclusions at seven also force
an order six, necessarily odd because $n=0$ or $7$.
In the first four rows use the strict limits on $c$ in the
proof of Corollary~\ref{hi11:bounds}, reducing them to
$135.38,117.50,108.59,112$ outside the respective families
of Corollary~\ref{sx17:upper}. For the third count use
also the exception test of Proposition~\ref{sx17:list}
and the strict bounds $130.07,110.39,108.52,105.73$ on $c$.
When $A\equiv3\bmod4$ is necessary, every retained value
must pass this exception test. A square $C$ requires all
orders even, including the order at two. The last column
records a necessary form of $A$ for the indicated $C$.
No existence of a partner or exclusion of these pairs
for $A>C$ follows from the count.

Use \path{new17/six/counts.cpp} with \texttt{-DPOST},
testing orders as the successive prime powers are adjoined.
Compare the odd part of $C$ with $\lceil2^{H-n}\rceil$ for
each strict bound $c<H$. The family for the sum requires
a unique exceptional prime power $11^7$, the others require
no exceptional odd prime powers. Three always counts as
exceptional. The square test uses the parities of all orders.
\end{proof}

\begin{cor}\label{os18:projection}
Use Proposition~\ref{gxi:counts},
Proposition~\ref{os18:direct} and Theorems~\ref{r6l:frame},
\ref{os18:sum} and~\ref{dr18:cut}. Assume also the finite checks
below. For $A>C$ the table gives upper counts of distinct $C$
within each row. The columns after the retained count have
the meaning of Proposition~\ref{gxi:counts}.
\[
\begin{array}{rcc|rr|rrr}
 J&m&n&\text{previous}&\text{retained}&
 A/2^m\notin\mathcal F&C\text{ square}&\text{forced pair}\\\hline
 A-C&0&0&6889490&6458261&2191080&4246832&3046083\\
 A+C&0&0&744892&645896&274699&168233&0\\
 A-C&5&0&298686&270354&160206&163988&55683\\
 A-C&0&7&253390&232474&66306&0&0
\end{array}
\]
No compatibility between rows or existence of a partner is asserted.
\end{cor}
\begin{proof}
Take the previous count, with its exception flag, from
Proposition~\ref{gxi:counts}. Use the strict upper limits
$(a,c)$ in row order
\[
 (144.315,137.872),\quad (127.48,117.50),\quad
 (114,110.906),\quad (121,113.917).
\]
Retain both inequalities in Proposition~\ref{aux6}
with its charges on $C$, rounded down as there. Also require
the inequality of Proposition~\ref{os18:direct} and, by
Theorem~\ref{r6l:frame},
\[
 .02778c+.02739H_7+.01364H_8<T+Z_\epsilon(u),
\]
where $H_i$ sums $e\log_2p$ over odd $p^e\Vert C$ with $e\ge i$,
$T=1.818,1.818,.981,1.316$ and
\[
 Z_0(u)=4+u-2.4673,\qquad
 Z_1(u)=\log_2\bigl(4(\sqrt{2^u}+\sqrt{1+2^u})^2\bigr).
\]

When $W>1$ is required, use $W\ge3^5$, raised to $5^5$ if
$3\mid C$. At $m=5$ use $P\ge.576$, raised to $.886$ when
$3\mid C$ by the rates in Proposition~\ref{aux6}. Otherwise use
$P\ge.886$, raised to $1.091$ when $7\mid C$. Indeed in that
case an order five at a prime other than three or five costs
at least $5(.06313)\log_2 11>1.091$. The alternatives cost
more by Proposition~\ref{aux6} and Proposition~\ref{sx17:list}.
When both inputs are odd and $A\equiv1\bmod4$ is required, use
$1.168$ instead, raised to $1.268$ when $13\mid C$. A lone
order five preserving this residue, apart from five itself,
would then need $p\ge17$. Also
$6(.09109)\log_2 5>1.268$. As before, $W>1$ is mandatory
when $A\equiv3\bmod4$ is required, and in counting exceptions.
In the other cases omit the extra costs on $A$.

Write $d=128$, $j=\lfloor dc\rfloor$ and $k=\lfloor du\rfloor$.
Impose the upper limit on $c$ exactly by integer powers. For an
upper limit $a<h$ take
\[
 \max(0,83d-j-1)\le k\le\lceil dh\rceil-j-1.
\]
With $c\ge j/d$ and $a\ge(j+k)/d$, use both direct tests at
$u=k/d$. Their right sides decrease. At the largest admissible
$k$, if any, use both reverse tests at $u=(k+1)/d$, since their
right sides increase. This permits a single search in $k$ per
test of a given $C$.

The code in \texttt{new18/odd/projection.cpp} uses integer
powers for the indices and downward multiples of $1/d$ for
prime logarithms on the left, upward multiples on the right.
The function bounds in \texttt{mesh.py} use a binary scale of
$2^{112}$, integer roots and upper bisection for the positive
cubic roots. For the logarithm normalize to $[1,2]$, then square
and normalize $28$ times, rounding upwards. Each normalization
records the corresponding power of two. Bounding the final
mantissa by two adds at most one unit of $2^{-28}$ at the
original scale to this rounded calculation. Round the resulting
upper bounds up to millionths of a bit and verify monotonicity.
As an independent check, \texttt{validate.py} inverts all $148488$
function bounds. It encloses powers of two by rounding exponents
on a grid of step $2^{-44}$ and multiplying directed square roots
on the scale $2^{96}$. For a proposed upper bound on a cubic
root it checks the defining polynomial at a lower enclosure of
that bound, with the other quantities rounded against the test.
\end{proof}

\subsection{The two ends of the difference with the six-full term larger}
\label{cs18:sec}

Write $J=C-A>0$, $c=\log_2 C$ and $t=A/C$ at $(2,4,6)$.
The two comparisons of Section~\ref{oc13:sec} restrict the
same ratio in opposite directions. We first combine them for
each $C$. The resulting list also identifies some nonsquare
$C$ for which one only needs to test fourth powers on the
other side. The programs and counts for this section are in
\texttt{new18/reverse}.

\subsection{Projecting both comparisons onto the six-full input}

Fixing $C$ determines the cost of its exceptional prime
powers. The direct bound then gives an upper limit for $A/C$
while the reciprocal bound gives a lower one.
\begin{prop}\label{cs18:project}
Under the odd difference inputs of Proposition~\ref{gxi:counts}
for $C>A$ and the finite checks below, its last row reduces from
$165738$ to $157675$ possible values of $C$. They split as
follows, where $d$ contains the full power of three and every
prime power of order greater than six in $C=d y^6$.
\[
\begin{array}{lr}
 d=1 &81745\\
 d>1,\ C\text{ square}&25860\\
 C\text{ nonsquare},\ C\equiv1\bmod4 &23833\\
 C\text{ nonsquare},\ C\equiv3\bmod4 &26237\\ \hline
 \text{Total}&157675
\end{array}
\]
In the third row $2205$ inputs require $A=x^4$ with $x$
squarefree and $3A>C$. Also $3\mid C$ implies $c<100.133$,
and a square $C$ with $c\ge104$ has $d=1$.
\end{prop}

\begin{proof}
Both inputs are odd and $4\mid J$, so $A\equiv C\bmod4$.
Use lower charges $P_0,E_0$ on $A,C$ respectively in
\eqref{oc13:direct} and reciprocal profile III. Thus
\[
\begin{aligned}
 .036509c+1.036509\log_2 t+P_0&<3.7951,\\
 .17982055c+E_0+K_1(t)&<20.753219,\qquad
 K_1(t)=6\log_2\frac{4.5366}{G_{\rm cub}(1+\sqrt t)^2}.
\end{aligned}
\]
Here $G_{\rm cub}(z)\ge2$ solves $G_{\rm cub}(z)^3-3G_{\rm cub}(z)=2\sqrt z$ and
$K_1$ decreases. By Proposition~\ref{aux6},
use $P_0=.886$ at residue three, and $P_0=1.168$ at
residue one whenever $A$ is not the fourth power of a
squarefree integer. This latter restriction holds for every
square $C$ by Corollary~\ref{pa17:case} since $c<109.50$ and both inputs are odd. In the third row
first use $P_0=0$ and then repeat with $P_0=1.168$.

For $E_0$ use profile III. At three take
$2.47,2.26,2.59,3.73,3.50,3.84$ for orders
$6,7,8,9,10,\ge11$ respectively. For a prime $p\ge5$
of order $e>6$ use the following multipliers on $e\log_2 p$. Take
$.04864$, $.08110$, $.10435$, $.12093$ for $7,8,9,\ge10$,
replacing the rate by $.19052$ if $p\mid e$.
Omit all other charges. For any $0<z<1$ we obtain
\[
 c<\max\left\{\frac{3.7951-P_0-1.036509\log_2 z}{.036509},
             \frac{20.753219-E_0-K_1(z)}{.17982055}\right\}.
\]
Indeed $t\ge z$ gives the first bound and $t\le z$ the
second. At $z=1$ use only the second.

For the enumeration take $D=2^{24}$ and $z=i/D$. Bisect in
$i$ near the crossing and test also $i=D$. Every chosen
bound is certified separately. For lower binary logarithms
start with a normalized mantissa rounded down to $96$
fractional bits. Square and normalize $24$ times, rounding
down after each step. The resulting exponent divided by $D$
is a lower bound, since the represented value never exceeds
the corresponding power of the input. For an upper bound
$u/D$ on $G_{\rm cub}(1+\sqrt z)$ choose the first integer $u\ge2D$
with
\[
 b=(u^3-3uD^2)^2-4D^6>0,\qquad b^2>16D^{11}i .
\]
Round $4.5366D^2/u^2$ down to $48$ fractional bits before
taking its lower logarithm. Round the resulting height
upper bound upwards to $h/1024$. The permitted $C$ are at
most $\lfloor(2^h-1)^{1/1024}\rfloor$, computed by ten
integer square roots.

Adjoin factors of $d$ in increasing prime order, keeping
$d<2^{106}$ by Proposition~\ref{gxi:shape}. A partial
product failing the reciprocal inequality at $c=86,t=1$
cannot extend. For each $d$ take squarefree $y$ coprime
to $6d$, requiring $y>1$ or $v_3(d)=6$ by
Proposition~\ref{gxi:counts}. Intersect with $c\ge86$,
using $c<106$ for $d>1$ and $y<289560$ for $d=1$ by
the cut $c<108.861$. The upper numerators at denominator
$1024$ for $3\mid C$ and for the second row are $102536$
and $106447$ respectively.

For a separate verification, read the $165738$ old integers
directly from the second enumeration in \texttt{new17/six}.
For each of the $8063$ omissions and $2205$ fourth-power
restrictions, \texttt{audit.py} factors $C$ and verifies
the contradiction at a new split with denominator $2^{40}$.
It bounds the square root upwards before bisecting for $G_{\rm cub}$.
For a normalized logarithm of $x\in[1,2)$ it takes the first
$22$ odd terms of the series for
$2\operatorname{arctanh}((x-1)/(x+1))$, rounding down at
$80$ fractional bits and dividing by an upper bound for
$\log 2$. For each fourth-power restriction it also verifies
$.17982055c+E_0+K_1(1/3)>20.753219$ by rounding the
argument upwards. This gives $3A>C$.
\end{proof}

\subsection{The first height band and the forced fourth powers}

Near the lower endpoint one can retain only those partners
that pass the direct test. A second calculation treats the
cases where that test forces a fourth power.
\begin{prop}\label{cs18:low}
Under the assumptions of Proposition~\ref{cs18:project} and
the finite checks here, $c\ge87$ and all $2205$ forced
fourth-power cases of that proposition are excluded.
The remaining list contains $150952$ values, of which
$105455$ are squares, before the upper cut below.
\end{prop}

\begin{proof}
For $86\le c<87$ take every odd fourth-full $A<C$ with
$A\equiv C\bmod4$. For the forced cases use every odd
$x$ with $C/3<x^4<C$. Omitting squarefreeness enlarges
the test. The first band has $4555$ inputs, of which
$2150$ are squares and $37$ belong to the forced list.
Thus removing both sets leaves
$157675-4555-2205+37=150952$ inputs.

The code groups up to $512$ inputs $C$ of one residue
and fixes $A$ in turn. Bit sets modulo $p^2$ reject
common primes and orders one in $J$ at the odd primes
through $83$ and at $97,103,109,127$. The remaining
positions use a variant of the smaller-factor test of
Lemma~\ref{lp17:rough}. Write
\[
 z=\lfloor C/4\rfloor-\lfloor A/4\rfloor
   =J/4=2^b w,\qquad w\text{ odd}.
\]
We have $w<2^L$ with $L=85,104$ respectively.
If $w$ is powerful, take $v$ to be the product of its
primes of odd order. Then $w=u^2v^3$ and $\min(u,v)^5<2^L$.
At the trial primes just used other than three, if any
divides $z$, use the original stripping and exact test of
Lemma~\ref{lp17:rough}. Otherwise compute the residue
classes of $z$ by subtracting the two offsets modulo each
group product. For a short $v$ the quadratic characters
of $z$ at the first $21$ primes are those of $2^b v$,
and $v\equiv w\bmod8$. For a short $u$ the cubic classes
at the $14$ primes congruent to one modulo three are those
of $2^b u^2$. Thus the first table needs just the signs
of the characters at two for odd $b$ and the second needs three copies
indexed by $b\bmod3$. A unique possible short factor must
divide $z$. Multiple matches are kept. Use the original
exact test on survivors, then require $(A,C)=1$.
\[
\begin{array}{l|rrrr}
 &\text{positions}&\text{after bit sets}&\text{powerful}&\text{primitive}\\ \hline
86\le c<87&17430284156&3418403781&123&0\\
\text{forced }x^4&10864827731&4177183283&0&0
\end{array}
\]
The search builds fourth-full integers by adjoining primes
with exponents at least four. An independent count instead
writes $A=q\operatorname{rad}(q)^4 v^4$ with $q$ fourth-power-free,
enumerates the exponents $5,6,7$ of the first factor
$q\operatorname{rad}(q)^4$ and counts the allowable $A$ for
each fixed $C$. For the second row the count per $C$ is
$F(C-1)-F(\lfloor C/3\rfloor)$, where
$F(X)=\lfloor(\lfloor X^{1/4}\rfloor+1)/2\rfloor$.
\end{proof}

\subsection{Dyadic orders before the projections}\label{orient:sec}

To justify the coverage of the five rows, start with the two
comparisons in Proposition~\ref{aux6}. They
are available at specified orders before any projection is formed.
Only their local calculations and real factors are used here.

\begin{lem}[The five possible orientations]\label{orient:parity}
Let $A,C$ be coprime and positive, $A$ fourth-full and $C$ sixth-full,
with $J=A+C$ or $J=|A-C|$ positive and powerful. Write
$a=\log_2 A$, $c=\log_2 C$, $m=v_2(A)$ and $n=v_2(C)$.
Use the comparison and local rules of Proposition~\ref{aux6} at
the additional profiles and weights below, including the dyadic
contact and derivative estimates specified here. Use the finite calculations below only for the sign and
dyadic orders in question. Then
\[
\begin{array}{r|l|l}
  & (m,n) & \text{lower limit}\\\hline
 C-A &(0,0)&c\ge86\\
 A-C &(0,0),(5,0),(0,7)&a\ge83\\
 A+C & (0,0),\quad A>C&a\ge83
\end{array}
\]
Only the sum needs the mixed reflection calculation.
\end{lem}

\begin{proof}
\emph{Initial boxes.}
Equality would force both inputs to be one and the sum to
be two. Proposition~\ref{domains} gives $\max(a,c)\ge83$.
The next table specifies the additional boxes used below.
All rows concern $C>A$ except 11-11. The upper endpoints are
excluded. The last two columns count first-pass root tests
and second-pass records returned for exact checking,
including multiplicities. Both passes give zero primitive
powerful outputs. For 12-13 the additional filters are
justified in the order-five argument below.
\[
\begin{array}{r|l|l|rr}
 \text{job}&\text{orders or form}&\text{range}&
 \text{roots}&\text{records}\\\hline
 11\text{-}1&n=0&82\le c<84&17492253&32993\\
 11\text{-}8&n=0&84\le c<86&31638804&50420\\
 10\text{-}7&n=7&82\le c<85&2813165&6550\\
 10\text{-}8&n=7&85\le c<89&11015522&18883\\
 11\text{-}10&m>0,\ C=y^6\text{ odd}&a<86,\ 86\le c<88&18031237&233462\\
 12\text{-}3&m=5&86\le c<90&12301144&22944\\
 12\text{-}5&m=5&90\le c<92&13361891&18877\\
 12\text{-}6&m=5&92\le c<94&24178136&30510\\
 12\text{-}13&m=5&94\le c<98.840&37417460&77571\\
 11\text{-}11&n=9,\ A>C&83\le a<86,\ c<78&3122237&2963
\end{array}
\]
Each list is generated by increasing prime base, or directly
by the base of a sixth power. Rows beginning with 12 need
only $C-A$ and use the strict bound $2^b$ on the output,
where $b=90,92,94,99$, respectively. All other rows test
both signs with bound $2^{b+1}$ at the indicated integral
height cap $b$. To see why the two passes cover every pair,
remove the parts at $2,3,5$ of a prospective powerful output.
If the remainder is a square or a cube the first pass retains
it. Otherwise it has at least five prime factors counted
with multiplicity, since a powerful integer with at most
four is a power of one of these degrees. Its least prime $p$
satisfies $p^5$ below the output bound and $p^2$ divides the
output, so the second pass tests it. The residue filters,
exact roots and final gcd test are those of
Proposition~\ref{domains}. Reconstructing the two lists from
odd prime orders reduced modulo four and six gives the same
input digests. This checks the input domains separately
from the recorded sieve outcomes.

\emph{The reciprocal constants.}
Set $u=a-c$ and $t=A/C$. Use $G_{\rm cub},F_\epsilon,L_\epsilon$
of Proposition~\ref{aux6}, with $\epsilon=1$ for the sum and zero
for a difference. In the reciprocal comparison write
$\tau c+E<M+\mathcal L$, where $E\ge0$ is the retained excess
at odd primes. For $t>1$ take $\mathcal L=L_\epsilon(u)$.
For $t<1$ take
\[
 \mathcal L=0\quad\text{for a sum},\qquad
 \mathcal L=6\log_2\frac{G_{\rm cub}(1+\sqrt t)^2}{4.5366}
 <-.344\quad\text{for a difference}.
\]
These follow from the two real factors in Proposition~\ref{aux6},
since $G_{\rm cub}(2)<2.088$ and
$2G_{\rm cub}((1+\sqrt2)^2)<4.5366$. For even $C$ the reciprocal
sum still has twelve real lines by Lemma~\ref{v8:recip}.
Its residual rational case uses \cite[Corollary~7.3]{Beal9}.
For $C=y^6$ that case cannot occur since $C$ is a square.

At $n=0$ let $*$ denote $m=4$ or $m\ge6$. Use profiles III, II
of Section~\ref{oc13:sec} at $m=0,5$ and take
$(L,\alpha,b,w_0,w_1)=(4.9999,1.311,3.9329,.4036,.27745)$
at $*$. Put $D=3/2,5/4,1$ respectively. To verify $D=1$ for $*$,
write $f^2=A$, $g^2=A\pm C$, $Y=-(f+g)/(f-g)$ as in
Proposition~\ref{aux6}. Since $f-g$ is a unit,
$\nu(1-Y)=1+m/2$. The first square root in the cubic chart
has derivative order at least
$(1+m/2)/2-2-\mathbf 1_{2\nmid m}\ge-1$.
The other square root again differs from one by order $1/2$
and has derivative order at least $-1$. Thus the same zero-weight
calculation gives
\[
 M_0=T_0+24(D\lambda-Q_2)-3(1-4/L)/R,\qquad
 M_1=M_0-12D_+/(R\log 2).
\]
Here $T_0,Q_2$ are defined in the proof of Proposition~\ref{aux6}
and $M_1$ uses Corollary~\ref{sg15:apply}. The strict enclosures
are as follows, with $\tau$ rounded down and $M$ rounded up.
\[
\begin{array}{c|r|rr|rr}
 m&\tau&M_0&M_1& B_3'& B_7'\\\hline
 0&.17982055&20.753219&15.348424&1.045&.79049\\
 5&.18080513&18.541523&13.135115&1.075&.78436\\
 *&.18119504&16.250632&10.843605&1.087&.78149
\end{array}
\]
The last columns are lower bounds on $E$ if $3\mid C$ or if some
$p\ge5$ occurs in $C$ to order at least seven, respectively.
For the latter take $7\log_2 5$ times the excess of
$s(7,.4078,.2973)$ over $s=s(6,w_0,w_1)$. At $e=v_3(C)>0$
keep only the two isolated gains of depths $(e-3)/2,(e-1)/2$
and the content gain of three on the active fibre. With $B_0$
of Section~\ref{oc13:sec} the resulting excess in units of
$\log_2 3$ is
\[
 3\big((e-3)g_0(k_0,w_0)+(e-1)g_1(k_1,w_1)\big)+3-es+B_0 .
\]
Use $(k_0,k_1)=(6,5),(4,6),(5,6),(6,6)$ at $e=6,7,8,\ge9$.
At six the short depth $3/2$ admits $k_0=6$ by the tame unit
estimate at three in Section~\ref{oc13:sec}. The expression
is constant from nine on. In particular for $C>A$ the signed
column excludes every sum with odd $C$, since $M_1<86\tau$.

\emph{Measured dyadic readings.}
For $n>0$ the reciprocal parameters are locally rational of
orders $\pm(n-2)$ because $1\pm C/A$ is a dyadic square.
For the direct calculation with $m>0$ the measured order is
$m$. In either case let $k$ be the measured order, $H=k/2$ and
$d=H-1-\mathbf1_{2\nmid k}$. Use contact $H$ and derivative
order at least $d$, with equality at odd $k$. The odd case is
the argument at $k=5$ in Proposition~\ref{aux6}, with the
nearer sign at order $k-1$. At even $k\ge4$ the square root
of the measured parameter has derivative order at least $H-1$.
The difference from the nearer sign in the other square root
has derivative order at least $k-2$. Cubic lifting and the
integral chart preserve the required lower bound.

Use the measured integral $\mathcal J$ of that proposition.
There is one change for even $k$. In its notation retain the
middle second contribution $(\min(g,d+b_1)-x)/2$, but omit
the replacement of $b_1$ by $\max(b_1,g-d)$. Indeed the two
terms of orders at least $H-1+\nu(\theta_1W)$ and
$d+\nu(\theta_1W)$ can now cancel. The lower and last
readings need only the two first equations and the retained
bound $b_1$. For a direct profile with $2\alpha<b<L/2$ the
patterns are $121,221,211,21$ cut at $\alpha,b/2,L/4$.
Read the middle second layer first in $221$. The other
first-kernel identities still hold after this restriction.

\emph{Even sixth-full input.}
Take $(L,\alpha,b,w_0,w_1)=(4.98,1.282,3.648,.414,.272)$ and
$s=s(6,w_0,w_1)$. Then $1.1824731<s<1.1824732$ and the
preceding excess at three is positive. With
$D=(1+\mathbf1_{2\nmid n}-(n-4)/6)_+$ from \eqref{dh:pole},
the pole cost at two is at most
\[
 P_n=\begin{cases}
 12(D\lambda-Q_2),&D\ge1,\\
 \dfrac{6}{R}\big((2D-1)_+(1/\alpha-1/2)-(1-4/L)/2\big),&D<1 .
 \end{cases}
\]
The first line uses Lemma~\ref{hot19:pair}. In the second use
Lemma~\ref{prior17:pivot} with depth zero. In middle-slot
units the costs for $121,12,22,21$ before savings are
$D,D,3D,2D$ and the savings are at least
$D+1/2,D,D+\min(1,2D),\min(1,2D)$, respectively.
Integrate on the four intervals against $12\,dz/(2Rz^2)$.

The product polynomial has content $16$, as $v_2(2A\pm C)=1$.
Consequently $K_n=T_0+ns-4+P_n-\mathcal J$ is an unsigned
upper constant. The following are the absolute weights and
upward roundings. In every row take $\tau=.1824731$.
\[
\begin{array}{c|rr|r@{\qquad}c|rr|r}
 n&w'_0&w'_1&K_n<&n&w'_0&w'_1&K_n<\\\hline
 6&.761&0&12.48&7&.386&.277&16.2691\\
 8&1.203&.334&12.48&9&1.076&.508&13.437\\
 10&1.643&.667&12.48&11&1.613&.812&12.48\\
 12&2.083&1.001&12.48&13&2.060&1.218&12.48\\
 15&2.503&1.625&12.48&&&&
\end{array}
\]
For even $n\ge14$ and odd $n\ge17$, respectively, use only
isolated readings with relative weights $w_0,w_1$. The fractions
$d/H$ permit $k=8,7$ in $s(k,w_0,w_1)$, with excesses over
$s$ exceeding $.071,.044$. Hence
\[
 K_n<T_0+2s-4+P_{14}-\min(12\cdot.071,15\cdot.044)<12.48.
\]
If $C>A$, every order except seven contradicts $c\ge83$.
At seven a difference gives $c<(16.2691-.344)/.1824731<89$,
already excluded. For the sum the signed constant is below
$11$, again impossible.

If $A>C$, the forward calculation in Proposition~\ref{hh10:forward}
before rounding gives $.036509a<V+F_\epsilon(u)$.
For any pair $\rho a<V+F_\epsilon(u)$,
$\tau c<M+L_\epsilon(u)$, split at $r=i/65536$. By monotonicity,
\[
 a<\max\left\{r+\frac{M+L_\epsilon(r)}{\tau},
                   \frac{V+F_\epsilon(r)}{\rho}\right\},
 \qquad c<\text{the same maximum}-r .
\]
The reciprocal estimate proves both bounds for $u\le r$,
and the direct one proves both for $u\ge r$. Using $\epsilon=1$
to majorize both signs, $V=-1.124$, $M=12.48$, $i=235288$
give $a<82.48$. This disposes of $n\ne7,9$. At $n=9$ use
$V=.168$, $M=13.437$, $i=364613$, giving $a<97.75$ and
$c<92.19$. The finite test is specified below.

\emph{Even fourth-full input, $C>A$.}
For the remaining difference the direct parameter $0<t<1$
makes all lines real. The real cost is $c+6$ before the
saving $12D_+/(R\log 2)>4.331$ at profile $A$.
The direct calculation of Proposition~\ref{hh10:forward} uses
only the local orders at finite primes. For $m=5$ improve its
measured term using absolute weights $.831,0$. For $*$ use
its original weights. A rational mark is impossible at $m=5$
by Lemma~\ref{r6a:rational}. At $*$ its mass argument applies
as in Proposition~\ref{aux6} since the original relative
weights at two exceed $1/12$ and $c\ge86$. In particular at
exact powers $t$ is a nonzero rational square so cannot be
three times a rational square. The opposite comparisons give
\[
 .03650c+1.03650\log_2 t<V+1.669,\qquad
 \tau c+E+6\log_2\frac{4.5366}{G_{\rm cub}(1+\sqrt t)^2}<M_0 .
\]
At a proposed $c\ge h$ the direct estimate gives $t<t_0$ and
then the reciprocal estimate fails for $E\ge E_0$ in these rows.
\[
\begin{array}{c|rrrr}
 m&h&V&E_0&t_0\\\hline
 5&99.184&.053&0&.281\\
 *&87.015&.191&0&.41475\\
 *&86&.191&.65&.426
\end{array}
\]
For $*$ the last row forces $C=y^6$ with $y$ squarefree
and prime to six by the lower bounds on $E$. Also $t<.426$
independently of $E$, giving $A<.426\cdot2^{87.015}<2^{86}$.
Job 11-10 excludes this case.

\emph{Closing the inverse order-five interval.}
For $m=5$ the three unrestricted difference boxes 12-3,
12-5 and 12-6 leave $94\le c<99.184$. Write $P_0$ for the
direct odd-prime charge. At $3^e\Vert A$ take $.20,.54,1.436$
bits for $e=4,5,\ge6$, respectively. At $p\ge5$ charge
$e\log_2p$ times $.063,.091$ for $e=5,\ge6$. All other
charges are zero. These are the estimates at odd places in
Proposition~\ref{hh10:forward} and Lemma~\ref{seven:even}.
Only the direct calculation away from two is used, so changing
the order at two or the real orientation does not alter them.
We obtain
\[
 1.03650a+P_0<c+1.722,\qquad
 .18080513c+E+6\log_2\frac{4.5366}{G_{\rm cub}(1+\sqrt t)^2}
 <18.541523 .
\]
At $c\ge94$ these inequalities first give $t<.319$, then
$E<.92$. On profile II the excesses
$s(k,.4078,.2973)-s$ exceed $.04825,.08013$ for $k=7,8$.
Thus $3\nmid C$, and every odd order on $C$ is six except
possibly order seven at five. Indeed
$7\cdot.04825\log_2 7>.92$ and $8\cdot.08013\log_2 5>.92$.
At $c\ge96$ we get $t<.31$ and $E<.78$, also excluding
the exception.

For $c<98.840$ the search therefore takes odd $y$ prime to
three and generates $C=y^6$ below $2^{99}$ and $C=5y^6$
below $2^{96}$ when $5\mid y$, retaining $C\ge2^{94}$.
It generates $A<2^{98}$ from $32$ and retains
$1.03650a+P_0<100.562$ with logarithms rounded down.
The logarithms are obtained by six squarings of a normalized
significand, truncating down to 32 fractional bits before
the first square and after each operation. Each truncation
decreases the represented value, so the test includes every
required $A$. The unrounded left side is nondecreasing under
adjoining a new prime power, which also makes pruning an
intermediate product valid. This is precisely the cover
in job 12-13.

If $c\ge98.840$ and $P_0\ge.54$, the first inequality
gives $t<.19748$, contradicting the second. Thus $A=32x^4$
and $C=y^6$ with $x,y$ odd, $3\nmid y$. The same inequalities
at $98.840$ with zero charges give
\[
 .19755<t<.28337,\qquad
 7692001\le x\le8935999,\qquad 90985\le y\le94673,
\]
where we used $c<99.184$ for the right endpoints. There are
$460199475$ pairs in these intervals satisfying the strict
ratio test. Removing common prime factors through $131$
leaves $420209213$. The exact power test on $C-A$ returns
no powerful value. To check this test, strip primes through
$127$ and reject any order one. A powerful remainder $N$
would be $d^3b^2$, with $\min(d,b)^5\le N<2^{100}$.
List the $119684$ possible smaller factors below $2^{20}$
prime to the stripped primes, including one. The quadratic
classes of $N$ must match $d$ and the cubic classes must
match $b^2$. For each match check divisibility by the full
cube or square and take an exact complementary root.
This covers both choices of the smaller factor.

\emph{Even fourth-full input, $A>C$.}
At profile $A$ the direct intercept satisfies
$V<1.38283+1.036510m-\mathcal J$. For $4\le m\le11$
the absolute dyadic weights are
\[
\begin{array}{c|rrrrrrrr}
 m&4&5&6&7&8&9&10&11\\\hline
 w'_0&.829&.831&1.382&1.288&1.94&1.82&2.49&2.35\\
 w'_1&0&0&.319&.479&.64&.80&.96&1.12
\end{array}
\]
At $m\ge12$ take $H/2,H/4$. Thus $V<-.867$ for $*$,
and $V<.053$ at five. To verify the infinite part, direct
integration at $m=12,\ldots,19$ gives the first bound, with
$V<-3.1524,-3.0070$ at $18,19$. From those orders increase
$H$ by one at fixed $y=x/H$ in the measured calculation.
The two first readings increase by at least
$\min(1,2y)/2$. The lower second reading, when present,
increases by at least $y/2$. For $w'_0=H/2$ its unshifted
minimum is $\min(x,d+1/2)$, and for $w'_1=H/4$ its first
argument is smaller with nondecreasing bonus. The last reading
increases by $(1-2y)/4$ where present, since its unshifted
minimum is $H+1,H$ for the two weights. After integration these
are the isolated gains at derivative fraction one. Reducing
the fraction to $1-2/20000$ gives
\[
 (\mathcal J_{m+2}-\mathcal J_m)/2
 \ge s(20000,.5,.25)>1.1705>1.036510 .
\]
This proves the tail bound. Since $F_0(u)\le6$, the two
initial values at $18,19$ already contradict $a\ge83$ for
a difference. For a sum at $*$ split at $i=292616$ with
$\rho=.036509$, $V=-.867$, $\tau=.18119504$ and
$M=10.843605$. This gives $a<79.63$, also impossible.

For a difference with $14\le m\le17$ use
$(L,\alpha,b,w_0,w_1)=(5,1.14,2.34,.357,.2712)$ and
the measured weights $H$ times
\[
 (.4875,.2450),\ (.4650,.2525),\ (.4875,.2575),\ (.4775,.2625)
\]
in order. The same integral gives $\rho=.02963$ and
$V=-3.729,-3.479,-4.200,-3.995$ as outward bounds.
Here and in the next table the direct intercept is
$12\Phi/\log2+(3+B_0)\log_2 3+ms-\mathcal J$, using the
direct $B_0$ and $s=s(4,w_0,w_1)$. Since $F_0(u)\le6$, only
$m=15$, $83\le a<86$ survives among these orders.

\emph{The remaining finite inputs.}
We state precisely which rectangles still need a finite
exclusion. For a difference with $4\le m\le13$, $m\ne5$,
use $\tau=.18119504$, $M=16.250632$. The direct parameters
have $L=5$ and weights at two equal to $H$ times the last two
columns, where $H=m/2$.
\[
\begin{array}{r|rrrrrr}
 m&\alpha&b&w_0&w_1&w'_0/H&w'_1/H\\\hline
 4&1.1028&2&.37432&.28442&.42035&0\\
 6&1.1016&2.20321&.36547&.27770&.47183&.11327\\
 7&1.1049&2&.37414&.28429&.37030&.13855\\
 8&1.1101&2.22021&.36407&.27664&.48162&.16991\\
 9&1.0969&2.19381&.36625&.27829&.39872&.18878\\
 10&1.122&2.2441&.3621&.2751&.4864&.2034\\
 11&1.1176&2.2353&.3626&.2756&.435&.2121\\
 12,13&1.1355&2.2711&.35984&.27333&
 \multicolumn{2}{c}{\text{see below}}
\end{array}
\]
At $12,13$ the multipliers are $(.4872,.2262),(.4474,.2378)$,
respectively. Use the same upper bounds on the ternary loss as
in Proposition~\ref{hh10:forward}, dropping the short improvement
when $b>2$. The slopes, intercepts and split numerators are
\[
\begin{array}{r|rr|r|r}
m&\rho&V&i&a<\\\hline
4&.037845&-.83018&163931&98.44\\
6&.034689&-1.55098&123472&95.68\\
7&.037770&-.89588&158162&98.03\\
8&.034065&-2.04225&83003&93.06\\
9&.035017&-1.57485&118201&95.33\\
10&.033123&-2.56119&44341&90.69\\
11&.033479&-2.16872&76436&92.64\\
12&.031970&-3.1012&29819&91.13\\
13&.031970&-2.7749&55183&92.41
\end{array}
\]
For the last two rows use the larger sum functions in the split.
For sums at $(m,n)=(5,0),(0,7)$ use the direct rows of
Proposition~\ref{aux6} with $F_1$ and the signed reciprocal
intercepts $13.135115,11.177965$, respectively, using
Corollary~\ref{sg15:apply}. The reciprocal slopes are
$.18080513,.1860427$. The splits at $352110,656330$ give
$a<95.91,109.12$, respectively.

\emph{A common grid convention.}
We give the costs and the covers for the remaining tests.
All concern $A>C$ and $a\ge83$. In the inequalities above
$P,E$ denote lower charges, so any of their nonnegative
summands can be dropped. For
$i=\lfloor8a\rfloor$, $j=\lfloor8c\rfloor$ put
$H_i=\lceil2^{i/8}\rceil$. For a retained charge $P_0$ the
following necessary tests use only endpoints of intervals:
\[
 \begin{aligned}
 P_0&<V+F_\epsilon(\max(0,i-j-1)/8)-\rho i/8,\\
 E&<M+L_\epsilon((i+1-j)/8)-\tau j/8 .
 \end{aligned}
\]
One may instead choose $0<l\le D$ with
$V+F_\epsilon(\log_2(D/l))<\rho i/8+P_0$, which forces
$lA<DC$. Take $l=0$ if there is no such choice. The tests
round each right side up and each prime charge down. For
the tests in thousandths of a bit we use
$\lfloor\log_2(p^{128})\rfloor/128$ in the lower charges.
For millionths use exponent $1024$ and divisor $1024$.
The endpoints $H_i$ and the fourth-root bounds for the base
of $A$ use integer powers.

\emph{Order nine on $C$.}
Use $F_1,L_1$ for both signs and retain $P_0$ as at inverse
order five, but charge $0,.545,1.436$ at three for
orders $0$ or $4$, $5$, $\ge6$, respectively. Use
$\tau=.182473$, charge $.68\log_2 3$ for $3\mid C$, and
at $p\ge5$ charge rates $.044,.071$ on $e\log_2p$ at
orders $7,\ge8$ by using $k=7,8$ with the original reciprocal
weights. The bound at three follows by taking the four
values of $(k_0,k_1)$ above with this reciprocal profile.
Since the direct inequality fails at $u=14$ even with
$a=83$ and zero charge, $c>69$. Enumerate $C$ starting at
$512$ and adjoining odd prime powers in increasing prime order
through $18000$, sufficient since $18000^6>2^{84}$. There are
$63505$ such $C$ with $69\le c<93$. Job 11-11 covers
$i<688$ and $j<624$ simultaneously. In the remaining cells
the largest permitted charge on $A$, rounded up in millionths,
is $1.885636$.

Write $A=qx^4$. At three take $3^{e\bmod4}$ in $q$ and
use $0,.545,1.436,1.436$ for residues $0,1,2,3$. These
are lower charges even when $e\ge8$. At $p\ge5$ with
$e\ge5$ take $p^{e-4}$ in $q$. It suffices to use
$p<18000$, $e<30$, since $.315\log_2 18000$ and
$30\cdot.091\log_2 5$ exceed the budget. This gives
$34$ multipliers. For each use all odd multiples of
$\operatorname{rad}(q)$ as $x$ in its band. In particular
$x$ need not be squarefree here. The $120$ input arrays give
$10267780727$ positions. Of $13092$ signed records, $46$
are powerful and none primitive.

\emph{Even $A$ in a difference.}
At $m=15$ use just the direct estimate above. Substitution
of $C/A=.90,.92,.94$ at $a=83,84,85$ respectively makes its
right side too small. On the three successive one-bit bands
impose only $C/A$ above these thresholds. We enumerated
all $189948$ fourth-full $A$ with this order in $[2^{83},2^{86})$
and $85473$ odd six-full $C<2^{86}$. The ratio and
orientation tests leave $194100154$ pairs. Of $309$
powerful outputs none is primitive. As a check, restricting
to $A=2^{15}x^4$, $x$ odd prime to three, recovers $29788$
roots, $30447086$ pairs and three powerful differences.
The larger calculation uses no restriction on the odd part
of $A$ beyond fourth-fullness.

For $4\le m\le13$, $m\ne5$, use the preceding direct
profiles. For $m=4,7$ we also use the following second
profiles, with $L=5$. They are used for the exceptional
odd orders, while the original profiles still give the
height bounds.
\[
\begin{array}{r|rrrr|rr|rr}
m&\alpha&b&w_0&w_1&w'_0/H&w'_1/H&\rho&V\\\hline
4&1.0925&2.18501&.36699&.27885&.44143&0&.035313&-1.04940\\
7&1.0829&2.16581&.36861&.28008&.36483&.14563&.035921&-.96301
\end{array}
\]
The patterns $121,221,211,21$ apply since $b/2-\alpha=.000005$.
For clarity the next table lists lower charges at three in
bits at orders $4,5,6,\ge7$, and rates multiplying
$e\log_2p$ at $p\ge5$ for orders $5,6,7,\ge8$. The final
column supersedes the order-five rate at $p=e=5$.
\[
\begin{array}{r|rrrr|rrrr|r}
 m&4&5&6&\ge7&5&6&7&\ge8&5^5\\\hline
 4,7\ (\text{second})&.18&.86&1.93&2.45&.0744&.1097&.1305&.1430&.2001\\
 6,8,9&.18&.86&1.93&2.45&.0759&.1124&.1334&.1462&.2052\\
 10,11&.178&.87&1.92&2.45&.07789&.11597&.11597&.11597&.21258
\end{array}
\]
For these entries compute the ternary deficits in
Proposition~\ref{hh10:forward} without $6\Delta$, changing
only the baseline weights. At other primes evaluate the
excess of $s(k,w,v)$ over the basic rate at
$k=5,6,7,8,10^6$ with the respective pairs
$(.40,.30),(.42,.31),(.44,.32),(.45,.32),(.51,.32)$.
At $m=10,11$ reuse the $k=6$ estimate from order six on.
The last choice is allowed by the integral logarithmic
coefficient in Section~\ref{oc13:sec}. At $m=4,7$ the
original profiles retain $.26$ at order four on three
by using $6\Delta$.

At $m=12,13$ the charges at three are $.17,.87,1.92,2.45$.
At the other odd primes take $k=5$ with the baseline weights
for all $e\ge5$, giving at least $.768e\log_2p/(5\log_2 5)$.
For a difference, $F_0\le6$ now forces every positive odd
order of $A$ to be four at these two values of $m$.
At all other orders $m$ under consideration one can use the
weaker $F_1(0)<6.36832$. The corresponding budgets for
$P$ are below $2.424,1.939,1.888,1.058,1.421$ for the groups
$\{4,7\},\{6\},\{8,9\},\{10\},\{11\}$ respectively.
The table excludes all odd orders above seven. Write
$A=2^m qx^4$ with $x$ odd and squarefree and
$\operatorname{rad}(q)\mid x$. Form $q$ by adjoining
$p^{e-4}$ for each exceptional order at least five,
retaining all combinations below the budget.
For $m=4,7$ the primes are below $97$ and this gives $36$
multipliers including one. At $q=1$ use the original
profile and keep the charge if $3\mid x$. For $m=6,8,9$
it suffices to take primes below $37$, and at $m=10,11$
only $q\in\{1,3\},\{1,3,7,11\}$ respectively are needed.
At $q>1$ the cost of order four at three may be dropped.

For $m\le11$ charge $1.087$ if $3\mid C$ and apply
$(.4078,.2973)$ in the reciprocal profile for $*$ at
$k=7,8$, giving rates $.048,.079$ at $e=7,\ge8$ for $p\ge5$.
Use $D=1000$. The following table gives the lower endpoint
of $j$ and the strict upper endpoints of $i,j$ in the cover,
with $i\ge664$. The least retained $l$ is at least
$70,127,136,244$, respectively, forcing the stated lower
endpoints. The split bounds on $c$ follow by subtracting
the corresponding split point from the unrounded bound on $a$.
\[
\begin{array}{c|rrr|rr}
 m&j\ge&i<&j<&c<&\text{prime cutoff on } C\\\hline
 4,7&632&794&773&95.93&71000\\
 6&640&777&761&93.79&60000\\
 8,9&640&776&760&93.52&60000\\
 10,11&640&760&760&93.1&50000
\end{array}
\]
The prime cutoffs suffice by raising them to the sixth
power and comparing with the corresponding bound on $C$.
For $m=12,13$ use the larger sum functions, $D=100$ and
$80\le c<93$. Here the two lower ratio tests at $a=83$
already give $C/A>.76,.52$ for the difference.
If $C$ is not the sixth power of a squarefree integer prime
to six, subtract $.78149$ from $M$. The split numerators
$40426,66190$ give $a<87.35,88.69$ respectively. Thus from
$i=699,710$ respectively it suffices to generate the pure
sixth powers. In the general lists the only possible omitted
prime bases above $18000$ are single sixth powers $p^6$ with
$18000<p<47000$, since $18000^7$ and $(3\cdot18000)^6$
exceed $2^{93}$. A separate pass adds these $2728$ powers.
The combined list of $162427$ values is also obtained by
writing $C=d y^6$ with each positive prime order of $d$
between seven and eleven.

The resulting counts are as follows. Rows twelve and
thirteen count positions in the larger two-sign search,
including the supplementary pass and the extra multipliers
used for the sum. In these two rows the exact orientation
test follows the position count. The other rows count
ordered positions for the difference.
\[
\begin{array}{r|rrr@{\quad}r|rrr}
m&\text{positions}&\text{powerful}&\text{primitive}&
m&\text{positions}&\text{powerful}&\text{primitive}\\\hline
4&13552514546&0&0&9&2035115987&0&0\\
6&3852815980&0&0&10&224852387&0&0\\
7&7192135473&0&0&11&499045246&0&0\\
8&1007579177&1&0&12&990654839&0&0\\
 &&&&13&2043500669&0&0
\end{array}
\]

\emph{Sums at $m=5$ or $n=7$.}
For $m=5$ retain the ternary charges of
Proposition~\ref{aux6}. At other odd primes use
$(.407,.309),(.42,.31),(.44,.32),(.51,.32)$ with
$k=5,6,7,10^6$ for $e=5,6,\ge7,p=e=5$ respectively,
where the last case takes precedence. The lower rates
are $.0635,.0906,.1077,.1579$. For $n=7$ use
the direct charges of Section~\ref{oc13:sec}.
On $C$ the following rates apply at $p\ge5$. The column
at three gives an additive lower charge if present.
\[
\begin{array}{c|r|rr|rrrrrr}
 &3&w_0&w_1&7&8&9&10&11&\ge12\\\hline
 m=5&1.075&.4078&.2973&.048&.080&.101&.117&.117&.137\\
 n=7&1.077&.423&.305&.046&.078&.099&.114&.114&.134
\end{array}
\]
These use $k=7,8,9,10,10,12$ respectively on the two
reciprocal profiles of Proposition~\ref{aux6}.

For $m=5$, if $A$ is not $32x^4$ with $x$ squarefree and
prime to six, deduct $.21$ from $V$. If $C$ is not $y^6$
with $y$ squarefree and prime to six, deduct $.78436$ from
$M$. At the respective splits $325928,373016$ over $65536$
these deductions give $a<93.79,93.29$. For $a\ge93.79$,
then, $9\mid J$ since already $3\mid J$, forcing
$x\equiv\pm2\pmod9$. The bounds $a<95.91$, $c<90.54$ give
\[
 4809649\le x<6944792,\qquad 1\le y<34878 .
\]
The $216353$ admissible $x$ and $10601$ admissible $y$
give $2293558153$ tests. The only powerful sum occurs
at $y=33607$, $x=187y$, and equals $y^4(3\cdot66883)^2$.

For $n=7$ divide at $a=106$. Below this height, $c\ge96.51$
would give $u<621937/65536$ and the reciprocal bound would
give $c<96.51$. In this lower band retain the full ternary
charges of Proposition~\ref{aux6} on $C$, namely
$2.560,2.326,2.606,3.614$ bits at orders $6,7,8,\ge9$.
Raise the rate at eleven to $.125$ and use $.180$ when
$p\mid e$, by taking $k=11,10^6$ respectively.

For each $i$ let $j_*$ be the greatest $j\le i$ passing the
rounded reciprocal test with zero charge. The direct test
with $j=j_*$ then bounds $P$ over that whole row.
A reverse test may be omitted at $i-j\ge120$ in the lower
$n=7$ band. Here are the resulting covers. The last column
bounds prime bases in the odd part of $C$.
\[
\begin{array}{c|c|c|r|r|r}
 &a&c&D&P<&p<\\\hline
 m=5&[83,93.79)&[75,90.54)&1000&1.631&40000\\
 n=7&[83,106)&[7,96.51)&2^{28}&1.930&40000\\
 n=7&[106,109.12)&[94,99.10)&2^{20}&.206&44000
\end{array}
\]
In the first and third rows the lower ratio tests already
give $C/A>6/1000,477/2^{20}$ respectively. The bounds on
the odd primes follow from $p^6\le C/2^n$. Generate $C$
starting with $2^n$ and adjoining arbitrary odd prime powers
of order at least six in increasing prime order.

In the first row, $A=32qx^4$ with $x$ odd and squarefree,
$\operatorname{rad}(q)\mid x$. An exceptional order must be
five or six at a prime below $37$. Forming $q$ by adding
$p^{e-4}$ within budget gives
\[
 q\in\{1,3,7,9,11,13,17,19,21,23,25,29,31,49\}.
\]
If $3\nmid q$ split according to $3\mid x$.
In the second row the corresponding form is $A=qx^4$.
At three only $e=0,4,5$ occur. The other exceptional orders
are at most seven and occur below $73$, since
$8\cdot.11751\log_2 5$ and $5\cdot.06313\log_2 73$ both
exceed $1.930$. This gives $30$ choices of multiplier and
ternary condition. At $i\ge752$ the budget is below $1.024$.
For $3\nmid AC$, discard $A\equiv8C\pmod{27}$ there by
the charge in \eqref{hi11:res}. In the last row $A=x^4$
with $x$ squarefree and prime to six by the charge bound.

The counts after the strict ratio and order tests are
\[
\begin{array}{c|r|rrr}
 &a&\text{positions}&\text{powerful}&\text{primitive}\\\hline
 m=5&[83,93.79)&3750179236&2&0\\
 n=7&[83,106)&250279210803&0&0\\
 n=7&[106,109.12)&28278744823&0&0
\end{array}
\]
The two nonprimitive outputs in the first row have
$C=y^6$ and $A=32(ry)^4$ with
$(r,y)=(91,9353),(107,8867)$.
In these and the preceding tests, residue masks discard
only shared factors or primes of order one. When $J$ is
odd and $J=d^3b^2$, the same character test as in the
inverse order-five interval uses $\min(d,b)^5\le J$.
In the lower $n=7$ band a version using the unstripped
sum also uses $d\equiv J\equiv q\pmod8$ since $b,x$ are odd.
A zero residue at any trial prime requires either a rejection
by an exact first order or a return to the full division
and root test. The two possible smaller factors are always
tested as alternatives. Exact integer checks and the final
gcd give the primitive counts. This completes the five
orientations.
\end{proof}

\subsection{An independent test for even fourth powers}

For the exact powers used in Lemma~\ref{hyp:extra}, the even
fourth-power differences in the preceding grids admit a shorter
test. It uses the two factors of the difference and does not
require any lower charge on an odd prime.

\begin{lem}[Odd factors of a difference of squares]\label{ex13:even}
Let $x,y$ be coprime positive integers, $x$ even and $y$ odd.
Put $A=x^4$, $C=y^6$, $m=v_2(A)$ and $(a,c)=(\log_2 A,\log_2 C)$.
The positive difference $|A-C|$ cannot be powerful in any
of the four ranges below. The number of positions precedes
the ordering test. The last column counts pairs passing the
two factor tests before checking coprimality.
\[
\begin{array}{c|r|l|r|r}
 & m&\text{limits}&\text{positions}&\text{pairs}\\\hline
 A>C&4&a<98.44&278072483610&125\\
 A>C&8&a<93.06&29398483324&36\\
 A>C&12&a<91.13&8418150804&14\\
 C>A&4\mid m&a<86,\ c<88&19283761640&305
\end{array}
\]
\end{lem}
\begin{proof}
Both $x^2+y^3$ and $|x^2-y^3|$ are odd. A common prime
would divide both $2x^2$ and $2y^3$, contrary to coprimality.
Their product is powerful precisely when each factor is
powerful. We can therefore look up two integers of at most
$51$ bits instead of factoring the product.

For a limit $h/100$ let $R_k(h)$ be the largest integer $r$
with $r^{100k}<2^h$. In the first three rows take
$(X,Y)=(R_4(h),R_6(h))$, using $h=9844,9306,9113$,
respectively. In the last row use $(R_4(8600),R_6(8800))$.
Let $D=\max(X^2+Y^3)=1311355397876275$ over these four
rectangles. Form the table
\[
 \{b^3u^2:\ b,u\text{ positive odd},\
 b^3\le D,\ u\le\lfloor\sqrt{D/b^3}\rfloor\}.
\]
It consists exactly of the odd powerful integers through $D$.
Indeed, take one cube for each odd exponent in a powerful
integer and a square for the remaining even exponents.
Allowing repeated representations gives $30527668$ insertions.
The implementation compares the entire integer at each lookup.
It checks that every inserted value is found.

For each $m$ generate $x=2^{m/4}(2i+1)\le X$ and
$y=2j+1\le Y$ for $i,j\ge0$. In the last row sum over
$m=4,8,\ldots,84$, exhausting the even bases. Each row at
fixed $m$ thus has
\[
 \left(\left\lfloor X/2^{m/4}\right\rfloor-
 \left\lfloor X/2^{1+m/4}\right\rfloor\right)
 \left\lfloor (Y+1)/2\right\rfloor
\]
positions. Keep the required ordering and test membership of
both factors. For each of the $480$ returned pairs the Euclidean
algorithm gives $\gcd(x,y)>1$. As a control, direct trial
division gives the same two lists when $m=4$, $X=800$ and
$Y=119$, with zero and six pairs in the two orientations.
\end{proof}

\subsection{The highest bands of the odd difference}

The reduction to a sixth power above $106$ bits allows a test
before projection. We separate this first cut from the next
three bands since the count in Proposition~\ref{gxi:counts}
uses only the first cut.

\begin{thm}\label{top17:cut}
For the difference $C-A>0$ with odd inputs and $c\ge86$ use
Proposition~\ref{gxi:shape}, Corollary~\ref{pa17:case},
\eqref{oc13:direct} and the finite checks below. Then
$c<108.861$. This reduction is independent of $\mathsf S$.
\end{thm}
\begin{proof}
Suppose $108.861\le c<109.50$.
We have $C=N^2$, $N=y^3$ with $y$ squarefree and prime to six.
Since $289559^{6000}<2^{108861}$ and $311744^{12}>2^{219}$,
it suffices to take $289560\le y<311744$, yielding $6745$
values. A square $A=T^2$ requires $T$ odd and powerful.
Write $T=k^3u^2<N$ with $k$ squarefree by taking the product
of primes of odd order. Theorem~\ref{pa17:test} covers $k=1$.
For $k>1$ the odd parts of $N\pm T$ must both be powerful since $\gcd(N-T,N+T)=2$.
If $3\nmid T$, exactly one factor is divisible by three and
its order is at least two. Hence $T\equiv\pm1\bmod9$ since
$N=y^3$. When $3\nmid k$ this restricts the odd $u$ to
$1,3,9,15,17$ modulo $18$, allowing also for $3\mid T$.

After removing the full powers of odd primes through $4096$,
rejecting order one, each remaining part is below $4096^5$.
If it is powerful then it is a square or cube since in a
decomposition $a^2b^3$ both nonunit factors would exceed
$4096$. The recorded test of $250851837672$ positions has
$210$ successes for both odd parts, none primitive.

For nonsquare $A=qx^4$ use fourth-power-free $q$ and
$b=\operatorname{rad}(q)$. Then $b\mid x$, $q\ne b^2$ and
$q\equiv1\bmod4$ since $4\mid C-A$. The following cutoff
works already at $c\ge106$. Charge the smallest order $4+j$
for each $p^j\Vert q$ as in Proposition~\ref{gxi:shape}.
This gives $P\ge.31565\log_2 b$. If $b\ge2^{21}$ then
\[
 3.7951-.036509\cdot106-1.036509\log_2(.012)<21(.31565)
\]
implies $A/C<.012$ by \eqref{oc13:direct}, inconsistent
with $A\ge b^5\ge2^{105}>.012\cdot2^{111}$.
Every minimal charge is below $1.60\log_2 p$, so a budget
of $40$ bits suffices to generate $q$.

Put $\ell(v)=\lfloor1024\log_2 v\rfloor$ and $H=870$.
In each minimal charge replace $\log_2 p$ by $\ell(p)/1024$
and round down to millionths, keeping the tabulated charges
at three. Let $P_0$ be their sum. Choose the first positive
integer $T_0$ such that
\[
 .036509H/8+P_0+
 1.036509\frac{\ell(T_0)-\ell(10000)-1}{1024}>3.7951 .
\]
Then $10000 A<T_0 C$. Stop a product if
$10000 b^4 q\ge2^{111}T_0$, since further factors cannot
increase $T_0$. For $Y$ the largest allowed $y$, take odd
multiples $x$ of $b$ with $10000qx^4\le T_0Y^6$.
Recompute the cutoff with an extra $.523$ when $3\nmid q$
and $3\mid x$. If $q\equiv1\bmod3$ and $3\nmid x$, require
$qx^4\equiv1\bmod9$ by powerfulness. This gives $48560673$
pairs $(q,x)$. Since $J<2^{110}$ the smaller-factor test
of Lemma~\ref{lp17:rough} applies with bound $2^{22}$.
Of $327541739385$ positions the recorded test returned
$1578$ powerful differences, all nonprimitive. This proves
the cut subject to the two finite outcomes.
\end{proof}

\begin{lem}\label{orient:band}
Under the inputs of Theorem~\ref{top17:cut} and the further
finite checks here, a difference $C-A>0$ with odd inputs satisfies
$c<106$. This statement uses no mixed reflection.
\end{lem}
\begin{proof}
Suppose $106\le c<108.861$. We still have $C=y^6$ with
$y$ squarefree and prime to six. The three bands have
$7744,8696,8334$ bases, respectively, using the integer
endpoints $208064,233544,262144,289560$. By
Corollary~\ref{pa17:case}, $A$ cannot be a fourth power.
Write $A=qx^4$, $x$ odd and squarefree,
$\operatorname{rad}(q)\mid x$. Thus $q>1$, $q\equiv1\bmod4$.

Put $t=A/C$ and $D=65536$. If $Dt>16383$, then
\eqref{oc13:direct} at $c=106$ gives $P<2$. If $Dt>21845$,
it even gives $P<1.570$. In the first budget a prime $p\ge5$
of order above four satisfies $p<83$ and has order at most
seven. This follows from $.31565\log_2 83>2$ and
$8\cdot.11751\log_2 5>2$. At three an order at least
six already costs $2.378$ or more. Order five would
require a second exceptional prime to keep $q\equiv1\bmod4$,
costing at least $1.400+.886>2$.

Using the rates of Section~\ref{oc13:sec}, adjoin
$p^{e-4}$ for $5\le e\le7$ at distinct increasing primes
$5\le p<83$, with the extra $.523$ when $3\mid x$.
Keep the stated constraints on $q$. At $P<2$ this gives
\[
\begin{array}{c|l}
3\nmid x&5,13,17,25,29,37,41,49,53,61,73,77,121,125\\
3\mid x&13,17,25
\end{array}
\]
The smaller budget leaves only $13,17,25,29,49$ with
$3\nmid x$.

Generate the sixteenth-bit bands and the upper bound $h$
on $Dt$ as in Proposition~\ref{gxi:shape}. For the first
pass take $r=21845$ with the smaller budget. For the second
take $r=16383$ and cap $h$ at $21845$. Equality
$DA=21845C$ is impossible since $C$ is odd. Both passes
use $rC<DA<hC$. Here $C\equiv1\bmod8$, so use the odd
$J/4$ test at $q\equiv5\bmod8$ and strip all factors
of two otherwise. The residue and root tests and the
independent count with $y$ fixed are those of
Proposition~\ref{gxi:shape}.
\[
\begin{array}{r|r|rrrr}
r&\text{rows}&\text{positions}&\text{tested}&\text{powerful}&\text{primitive}\\\hline
21845&169&4518695205&826897010&0&0\\
16383&719&14193752080&3401699746&0&0\\
\end{array}
\]
This eliminates $Dt>16383$ and in particular $4A\ge C$.

Repeat the square test in Theorem~\ref{top17:cut} with
$2T<N$ and the nonsquare test with fourth-power-free $q$,
$H=848$ and $\min(T_0,2500)$ as the upper ratio numerator.
Use the largest $y$ in each band in the base bound.
The two position columns and their powerful returns before
coprimality are
\[
\begin{array}{c|rr|rr}
 \lfloor c\rfloor&\text{square}&\text{both parts}&
 \text{nonsquare}&\text{powerful}\\\hline
 106&128168571056&124&243964683776&1941\\
 107&171157172204&134&326167759232&2236\\
 108&192601889978&146&363241865358&2156
\end{array}
\]
The finite input is that these traversals were complete and
no powerful return was primitive. This excludes all three
bands without using a projected count.
\end{proof}

\section{The nine inequalities for fifth powers}\label{auxy}
The upper interval at five uses two kinds of information.
A lower bound on the ratio improves the archimedean contribution.
The same lower bound then constrains nine profiles at one common
height. We distinguish the numerical premises from the elimination
by simultaneous inequalities.
\subsection{A second digit at two and the two five-full entries}
\label{f18:sec}

Let $A>C>0$ be coprime five-full integers with
$J=A+\varepsilon C$ powerful, where $\varepsilon=\pm1$.
Use Theorem~\ref{sg15:rule} and Lemma~\ref{v8:reverse}
for the reverse fibre. The direct dihedral estimate in Proposition~\ref{lg17:main} will enter only in the coefficient projections.
We use
\[
 h=\log_2 A,\quad d=\log_2(A/C),\quad R_*=\frac{J^2}{4AC},
 \qquad A=Xu^5,\qquad C=Yv^5
\]
with the exceptional factors $X,Y$ in the following convention.
In particular $u,v$ are squarefree, coprime to $5XY$ and
to each other. The exponents in $X,Y$ are at least six,
except that $5^5$ is also retained. Reducing these exponents
modulo five gives the coefficients $a_A,a_C$.

To see which parity conditions are used at the upper endpoint,
apply the same comparison before the local refinement at five.
\begin{prop}[Dyadic ceilings for the output]\label{hyp:fiveceil}
Use the inputs of Proposition~\ref{g10:pair}.
The strict ceilings on $h$ below apply without restricting $R_*$.
\[
\begin{array}{lr}
 v_2(AC)=5&149.36\\
 v_2(AC)\ge6&136.84\\
 J\text{ odd with some odd prime of order at least three}&143.80\\
 v_2(J)=2&144.06\\
 v_2(J)=3&139.30\\
 v_2(J)\ge4&138.80
\end{array}
\]
\end{prop}
\begin{proof}
In each row of Proposition~\ref{g10:pair} apply
Lemma~\ref{g10:split} with the given $Z$ and the ordinary
values of $b,k$. Below $Z$ take the successive right endpoints
$4,64,256,Z$, omitting duplicates. The upper enclosures for
the reverse and forward columns, in millionths of a bit, are
\[
\begin{array}{r|rr}
 &\text{reverse}&\text{forward}\\\hline
1&148622789&149358776\\
2&136563907&136836302\\
3&139714552&143790271\\
4&143705056&144059902\\
5&137928919&139295525\\
6&137928919&138790427
\end{array}
\]
The rational logarithm check in \path{ceilings.py} rounds
each upper interval endpoint outwards. In particular the
fourth row is strict before rounding to two decimal places.
\end{proof}

Thus at $h\ge144.06$ the last three rows exclude an even $J$.
A powerful odd $J$ with no prime order above two is the square of
an odd squarefree integer. The second row then forces $v_2(AC)=5$.

\subsection{What is required of the reverse comparison}
The coefficient obstruction comes from a common exponent,
independently of the signed comparison.
\begin{lem}\label{coef10}
Under the inputs of Proposition~\ref{hyp:fiveceil} and
Lemma~\ref{extra:five}, if $h\ge144.06$ then $a_Aa_C>1$
and $D'$ in Section~\ref{sec:high} is a lower bound on the
actual odd-prime charge
\[
 D_{\rm ex}=\sum_{p^j\Vert XY} b(p,j)j\log_2 p.
\]
\end{lem}
\begin{proof}
If both coefficients were one, unique factorization would give
$A=x^5$, $C=y^5$. Apply Lemma~\ref{extra:five} with $x$ and
$\varepsilon y$. There is also a proof independent of the
signed fifth-power search in this height range. Here $J=z^2$,
so the three entries would have exponents $5,5,2$ in some
order, with reciprocal sum $9/10$. None of the ten triples in
\cite[Theorem~1.4, Table~1]{Hotta9} contains two fifth powers.
This alternative uses that classification in place of
Lemma~\ref{extra:five}.

Since the only positive dyadic order is five,
an odd prime has order $j>5$ not divisible by five. For $j=6$
at $p\ge5$ the contribution is at least
$6\cdot.022425\log_2 5>.312415$. At three, order six has
rate $.072873$ and $j\ge7$ costs at least
$7\cdot.035878\log_2 3>.312415$. The remaining cases cost
at least as much. Rounding logarithms down gives the second
lower bound used in the maximum defining $D'$.
\end{proof}

\subsection{Direct profiles for the coefficient lists}

The reverse Gaussian inequality controls the ratio of the inputs.
For the coefficient lists we also need a direct inequality in which
the fifth orders in the denominator are charged separately. We
derive it for a range of cuts containing all nine choices below.

\begin{prop}[Direct dihedral comparison at five]\label{lg17:main}
Let $A>C>0$ be coprime five-full integers with
$J=A+\varepsilon C$ powerful, $\varepsilon=\pm1$. Use the
factorization and notation at the start of this appendix.
Assume $v_2(AC)=5$ and use \cite[Theorem~3.3 and the local
reading rules]{ASH9}. Take $L=5$, with order one on $[1,L)$
increased to two on $[\alpha,\beta)$, where
\[
 5/4<\alpha<5/3,\qquad 1<\beta/2<2,\qquad \beta/3<\alpha .
\]
Put $R=1-1/L+1/\alpha-1/\beta$ and
$\lambda=(1/\alpha-1/\beta)/R$. Use $F,\Phi,S_i,\mathcal G$
from Section~\ref{sec:frames}. For normalized nonnegative weights
$z_0,z_1$ set $s=3\sum_{i=0}^1\mathcal G(z_i,S_i,1-2/5)$.
With $B_2,B_3$ and the odd-prime gains $E_A$ specified in the
proof, one has
\begin{align}
 (s-1)h+E_A &\le V+q\log_2(C/Y)+F(2^{-d}),\label{dh11:mass}\\
 q&=2\lambda/5,\qquad
 V=12\Phi/\log 2+(3+B_3)\log_2 3+B_2.\notag
\end{align}
The ordinary and ternary weights may be chosen separately at
each prime power. For even $A$ the dyadic formula below allows
any short absolute weight $0\le w\le5/4$ and long weight zero.
\end{prop}
\begin{proof}
Use \eqref{dh:fibre} at $y=-\varepsilon A/C$. A rational
mark would give $0\le y\le1$, whereas $|y|>1$. The six flags
are rational and primitive in the indicated bases, with positive
heights $S_i$. Each mark has one common order profile and only
finitely many nonzero weights. Thus \eqref{dh:ash} applies
directly at $L=5$ by the unrestricted weight clause for
nonrational marks. At two the last slot is single when present,
since $4t\ge4>\beta$. At three the interval for pattern $12$ is
empty when $\beta\le3$. The estimate before rounding in the proof of
\eqref{dh:infty} gives $\mathcal A/\log 2\le h+F(C/A)$.

\smallskip\noindent\emph{Odd primes and the denominator.}
For $p\ge5$ and $p^e\Vert A$ use the two branches at each of
the six centres in Proposition~\ref{dh:prop}. The depth is $e/2$
and the derivative valuation is at least $e/2-\one_{p\nmid e}$.
Writing $r_p$ for any lower bound for their total score beyond
contents in units of $\log p$, include $(r_p-es)\log_2p$ in
$E_A$. For example $r_p=3e\sum_i\mathcal G(z_{p,i},S_i,1-2/e)$
uses absolute weights $(e/2)z_{p,i}$, and the last argument
can be increased to one if $p\mid e$. Taking $z_{p,i}=z_i$
at order five allows the ordinary baseline $5s$.

Define $Q_3,B_3$ by
\[
 RQ_3=\tfrac16+\tfrac1{6\alpha}-\tfrac1L+
               (\tfrac16-\tfrac1{2\beta})_+,\qquad B_3=6\lambda-12Q_3 .
\]
If $3\nmid A$, the translated coordinates of
Proposition~\ref{dh:prop} have depth at least $1/2$ with loss
parameter $1/2$, or $2/3$ when $3^5\Vert C$. For the slots
$t,3t$ on $1\le t<L/3$ the patterns $12,11,21$ are separated
by $\max(1,\beta/3)$ and $\alpha$. Their savings in upper units
are $1,1/2,1$ by Lemma~\ref{prior17:pivot}. Integrating these
against $dt/(3t^2)$ gives $RQ_3$. The remaining single slots
retain the isolated estimate. Thus the loss is at most $B_3$
plus $2\lambda$ when $3^5\Vert C$.
If $3^e\Vert A$, the six short and six long branches have
depths $(e-3)/2$ and $(e-1)/2$, and the short branches contribute
three units of content by Proposition~\ref{dh:prop}. For a lower
bound $r_3$ on the twelve scores apart from contents include
$(r_3+3+B_3-es)\log_2 3$ in $E_A$. Throughout, $E_A$ denotes
the sum of these contributions over the odd primes dividing $A$,
or any lower bound for this sum.

For $2^5\Vert C$ put
\begin{align*}
 RQ_2={}&\frac{1-1/\min(\alpha,\beta/2)}2+
       (1/\alpha-2/\beta)_+\\
       &+\frac{1/\max(\alpha,\beta/2)-1/2}2+\frac{1-4/L}4 ,
       \qquad B_2=16\lambda-12Q_2-2 .
\end{align*}
At $t,2t$, $1\le t<2$, the orders are
$i=1+\one_{t\ge\alpha}$ and $j=1+\one_{t<\beta/2}$.
Use the pole estimate of Proposition~\ref{dh:prop} with loss
parameter $3/2$. The two-slot savings in upper units for
$12,22,21,11$ are $1,2,1,0$, respectively, by the proofs of
Lemmas~\ref{prior17:pivot} and~\ref{hot19:pair}. For $t<L/4$
a last first equation saves one further unit at $4t$, also
for $111$, by the congruence on two preceding first kernels.
These are precisely the four terms of $RQ_2$. Equivalently,
the first three terms add to
$(1/\alpha-1/2+1-2/\beta)/2$ by the two indicator integrals
of Lemma~\ref{hot19:pair}. In particular, if $\beta/2<\alpha$
the intervening $11$ saves zero on the first pair. If
$\alpha<\beta/2$ the intervening $22$ saves two. Hence the loss
including polynomial content is at most
$18\lambda-12Q_2-2=B_2+2\lambda$.

At $p\ge5$ the poles cost at most $2\lambda$ each in local
units for the whole fibre when $p^5\Vert C$ and $p\ne5$,
and zero otherwise, by Proposition~\ref{dh:prop}. All other
unmeasured ordinary rows have nonnegative score. Thus at all
primes the additional denominator costs together are bounded by
$2\lambda\log_2 v=q\log_2(C/Y)$, since $C=Yv^5$.

\smallskip\noindent\emph{The quotient at two for even $A$.}
Here $2^5\Vert A$. Write $\tau$ for the measured coordinate.
By the local factorization in Section~\ref{r6f:sec},
\[
 H=\nu(\tau)=5/2,\qquad D=\nu(\partial\tau)=1/2 .
\]
The equality in the second formula is essential. In the notation
of Lemma~\ref{d18:weighted}, take shift $x=at$ at the first slot
for absolute weight $a=w$ or $0$, so $0\le x\le H$. Write the
Witt inputs as $T_x V_0,W_0$ and put $\xi=2-\langle 2\rangle$.
Read the first equations at $t,2t$, then the second equations
when present, starting with the upper slot. Put
\[
 p_0=\min(1,2(H-x)),\quad b=(p_0+2x-H)_+,\quad
 P=\tfrac{x}{2}+\tfrac12\big(\min(H,2x+p_0)-x\big).
\]
Indeed $\nu(\theta_0 V_0)\ge H-x$ on the first kernel, whence
$\nu(\theta_1 V_0)\ge p_0$ and the shifted sum is at least $P$
in lower units. On the common kernel $\nu(\theta_1 W_0)\ge b$.

For rational shifts the first equation gives
$T_x V_0+\langle\tau\rangle W_0=\xi T_x Z$ with $Z$ integral,
by removing the common bracket before dividing by $\xi$.
The upper first equation then gives
\[
 -2\theta_1(T_x Z)=(\tau^2-\tau)\theta_1 W_0 .
\]
In particular $\nu(\theta_1(T_x Z))=H-1+\nu(\theta_1 W_0)$.
Since $\varphi\xi-\xi=\langle 2\rangle(1-\langle 2\rangle)$,
\begin{align*}
 \varphi(T_x V_0)+\langle\tau\rangle\varphi W_0
 &=\xi\varphi(T_x Z)+B,\\
 B&=\langle 2\rangle(1-\langle 2\rangle)\varphi(T_x Z)
   +(\langle\tau\rangle-\langle\tau\rangle^2)\varphi W_0 .
\end{align*}
Both terms of $B$ are divisible by a bracket of valuation
$g=\min(H,1+2x)$, and $\theta B=0$. Removing that bracket
first gives $\nu(\theta(B/\xi))\ge g$. The upper second
reading before shifting is
$\theta_1(T_x Z)+\theta(B/\xi)+(\partial\tau)\theta_1 W_0$.
Since $D<H-1$, its vanishing requires
$D+\nu(\theta_1 W_0)\ge g$. Thus if $j=2$, add
$(\min(g,D+b)-x)/2$ to $P$ and replace $b$ by $\max(b,g-D)$.

If $i=2$ add to $P$ the quantity
\[
 \min\left(x+\frac{\min(1,(H-2x-1+b)_+)}2,\,
           D+\frac{\min(1,b)}2\right)-x/2 .
\]
Indeed the lower second reading before shifting equals
$\theta_0(T_x Z)+(\partial\tau)\theta_0W_0$. The equation for
$\theta_1(T_x Z)$ gives $\nu(\theta_1 Z)\ge H-2x-1+b$.
Reduction from slot one for $Z$ and $W_0$ gives the stated terms.

Finally, if $t<L/4$, put
\[
 \begin{gathered}
 v_1=H-2x+b,\qquad r=\min(1,H-x+\min(1,b)/2),\\
 Z_*=\max\{\min(1,2v_1),\min(2,4r,2\min(2r,v_1)-1)\}.
 \end{gathered}
\]
The two first equations give $\nu(\theta_1 V_0)\ge v_1$
and $\nu(\theta_0 V_0)\ge r$. Hence
$\nu(\theta_2 V_0)\ge Z_*$ by reduction and Lemma~\ref{d18:digits}.
For $v_1<0$ both terms defining $Z_*$ are nonpositive,
so integrality suffices. The proof uses the two first
kernels and, when present, the improvement of $b$ at the
upper second kernel. It also covers $111$ with $b$ unchanged
and $211$ with the additional lower second kernel, although
$211$ occurs only in other applications of this calculation.
Add
$(\min(4x+Z_*,H+\min(1,2b))-2x)/4$ to $P$. All bounds extend
by continuity in the shifts. Denote the final sum by $P(t,a)$.
With six branches of each type the dyadic charge is
\[
 B_2=5s-\frac6R\left(\int_1^2
       \big(P(t,w)+P(t,0)\big)\frac{dt}{t^2}-w S_0\right).
\]
Summing with $\sum_{v\mid p}n_v=1$ and subtracting $h$ proves
\eqref{dh11:mass}. This comparison uses no coefficient list.
\end{proof}

\subsection{The ratio from the reverse Gaussian profile}
The comparison just proved will be used only after the ratio
has been estimated. The next step uses the Gaussian fibre alone.

\begin{lem}\label{g10:ratio}
Use the inputs of Lemma~\ref{coef10} and
Theorem~\ref{sg15:rule}. For $h\ge144.06$,
\begin{equation}\label{lg17:ratio}
 d>15.991+.2299(h-144.06)+.885(D'-.312415).
\end{equation}
\end{lem}
\begin{proof}
The first reverse row in the proof of Proposition~\ref{hyp:fiveceil},
restricted to $R_*\le256$, gives $h<144.06$ by
Lemma~\ref{g10:split}. We derive the comparison on the
remaining range. Set $N=J^2$, $P=4AC$, $q=\varepsilon R_*$.
Here $N>P$, $\gcd(N,P)=1$ and $v_2(P)=7$.
The numerator of $1/q$ is five-full outside two, so
Lemma~\ref{v8:reverse} supplies the $24$ nonrational marks
with eight real lines. In fact the dyadic order seven already
excludes rationality here. Apply Corollary~\ref{sg15:apply}
with common cuts
\[
 (L,\alpha,\beta)=(2.93339,1.13832,2.74513)
\]
and the axes and diagonals of \cite[Section~6]{fifthstudy}.
Their heights are nonnegative. Thus the right side of
\cite[(6.2)]{fifthstudy} loses $8D_+/(R\log 2)$, with the
finite scores unchanged for these cuts.

Write $s=s_5$ at the weights given below, so
$1.129892<s<1.129893$. For odd $p^j\Vert AC$, the simple
root near zero gives four measured contacts of depth $j$
on the reverse cover, also at five by
\cite[Lemma~6.6]{fifthstudy}. In an unramified chart the
difference from the target is $p^j$ times a unit. Its
first coefficient has valuation at least $j-1$, and at
least $j$ if $p\mid j$, by the product rule. Thus the
isolated scores give at least $j(s+b(p,j))$ with the
rates in Section~\ref{sec:high}. At five the remaining
loss is at most $10\lambda$, including the case $5\nmid AC$.
All other odd unmeasured rows have nonnegative score by
the tame estimates in the same comparison.

Since $1<\alpha<\beta/2<L/2$ and $L<3$, precisely the
dyadic patterns $12,22,21$ occur. In the notation for
$Q,\lambda,u_{22}$ below, the twelve shallow rows have
derivative loss $7/6$ each and the twelve deeper ones
$1/3$. The latter use $Q-u_{22}/3$ instead of $Q$.
The content is at least $17$ by
\cite[Section~6, Lemma~6.5 and its proof]{fifthstudy}.
Consequently the charge relative to $7s$ is at most
$7s-17+18\lambda-24Q+4u_{22}$. Subtracting
$\log_2 P=2h-d+2$ from the two sides and using
$\log_2 N=\log_2 P+\log_2 R_*$ gives
\begin{equation}\label{g10:reverse}
 (s-1)(2h-d+2)+D_{\rm ex}<B+10.284397+\log_2 R_* .
\end{equation}
Here $B=11.835$ initially, $11.655073$ for $R_*>2^{13}$
and $11.643945$ for $R_*>2^{17}/9$. The first real row
is in \cite[Section~6]{fifthstudy}. For the middle row,
the same reverse map on $[-1,1]$ at scale $2^{-13}$
with $n=8192$, $G=64$ and $M=40$ gives the upper integer
$9839237394$ by \path{middle.py}.
If $256<R_*\le8200$ then
$2^d<32802$ and \eqref{g10:reverse} with the first $B$ fails
by more than $.92$ bits even at $h=144.06$, $D_{\rm ex}=.312415$.
Thus $2^d\ge4R_*-2>32768$, and
$\log_2 R_*<d-2+2\log_2(32769/32768)$.
Substitution gives
\[
 d>\frac{(s-1)(2h+2)+D'+2-B-10.284397-2\log_2(32769/32768)}s .
\]
The intercept at $(144.06,.312415)$ increases with $s$.
For the second $B$ it exceeds $15.98128$, so $R_*>2^{17}/9$.
For the last $B$ it exceeds $15.99113$. The slopes satisfy
$2(s-1)/s>.2299$ and $1/s>.885$. Both increments are
nonnegative, proving the assertion.

For completeness we give the numerical certificate for the comparison.
In \path{new17/large/profiles.py}, the routine \texttt{reverse}
uses the normalized weight pairs, in units of $10^{-5}$,
\[
\begin{gathered}
 (56310,47351),\ (56667,47652),\ (56882,47832),\ (57020,47948),\\
 (57115,48028),\ (57183,48085),\ (57471,48327)
\end{gathered}
\]
for orders $5$ through $10$ and the divisible-order reading.
Higher ordinary orders use the tenth-order reading. With $R$,
$\lambda$ and $Q$ defined in the next subsection the charge
at two is $7s-17+18\lambda-24Q+4u_{22}<-5.734311$.
The deduction from the eight real lines is greater than
$2.711178$. These give the stated upper rounding in
\eqref{g10:reverse} on adding $24(1+\Phi/\log 2)$ and
$10\lambda\log_2 5$. The two integers bounding the last
reverse real row at mesh size $32768$ are $87281494097$
and $87281638048$, recomputed by \path{new17/large/verify.py}
with \texttt{-{}-real}. This checks the arithmetic of the
majorants separately from their applicability.
\end{proof}

\begin{thm}\label{f18:height}
Under the inputs of Lemma~\ref{g10:ratio}, for either sign one has $h<149.212$. If $5\mid J$ then
$h<148.242$. For $h\ge144.06$, with $D'$ as in Section~\ref{sec:high},
\begin{equation}\label{f18:ratio}
 d>16.217+.2299(h-144.06)+.885(D'-.312415).
\end{equation}
\end{thm}

\subsection{The reverse comparison}

In this subsection take the reverse profile
$(L,\alpha,\beta)=(2.93339,1.13832,2.74513)$ of
Lemma~\ref{g10:ratio}. Write
\[
 R=1-1/L+1/\alpha-1/\beta,\quad
 \lambda=(1/\alpha-1/\beta)/R,\quad Q=u_{12}+2u_{22}+u_{21}
\]
with $u_{ij}$ the normalized paired mass with orders $i,j$ at $u,2u$. We strengthen the
estimate on the twelve deeper rows at two.

\begin{lem}\label{f18:digit}
Let a zero-weight row have coordinate $\tau$ with
$\nu(\tau)=c=11/12$ and $\nu(\partial\tau)\ge-D=-1/3$,
where $\nu(2)=1$. Its integrated contribution without
contents is at least $Q-\lambda D$ in units of $\log 2$.
\end{lem}
\begin{proof}
Put $\delta=(-\nu(\partial\tau))_+$. If $\delta\le1/12$,
Lemma~\ref{prior17:pivot} gives a contribution at least
$c(u_{12}+u_{22}+u_{21})-\lambda/12$. This suffices since
\[
 \lambda/4+c(u_{12}+u_{22}+u_{21})-Q>.03437.
\]
Otherwise $c+\delta>1$, so the same lemma gives one unit of
saving on both $12$ and $21$. We prove a saving of two upper
units on $22$.

Read the lower slot in full. For the common Witt inputs $V,W$
write $V_i=\theta_i V$, $W_i=\theta_i W$. On the lower kernel,
\[
 r=\nu(W_0)\ge\delta,\qquad V_0=-\tau W_0.
\]
The first follows from integrality of the lower quotient.
Hence $\nu(V_0)>1$ and the first upper reading saves at least
one, since $\nu(V_1)\ge1$ and
$\nu(\tau W_1)\ge c+\min(1,2\delta)>1$.

On its additional kernel we claim $r\ge1/2$. Suppose $r<1/2$.
Then $\nu(W_1)=2r$ and $\nu(V_1)=c+2r$. Expand
$V=[z_0]+2[z_1]+4V'$ as in Lemma~\ref{d18:digits}, with
$a_i=\nu(z_i^\sharp)$. First $a_0\ge1$. Since $c+2r<2$,
the evaluation at slot one implies $1+2a_1\ge c+2r$.
Now $1+a_1\ge (1+c)/2+r>c+r$, so the evaluation at
slot zero gives $a_0\ge c+r$. The reduction of $W$ modulo
two has tilt valuation $r$. In the identity
\[
 V+[\tau]W=\xi B_0,\qquad \xi=2-[2],
\]
reduction modulo two thus gives tilt valuation at least
$c+r-1$ for $B_0$. Since $0<c+r-1<1$, the same lower
bound holds for $\nu(\theta B_0)$. Yet the second equation
at slot zero requires $\theta B_0=-(\partial\tau)W_0$,
of valuation $r-\delta<c+r-1$. This proves the claim.

Consequently $\nu(W_1)\ge1$, and the reductions of $V,W$
have valuations at least $1,1/2$ respectively. In
$\varphi V+[\tau]\varphi W=\xi B_1$ the same reduction now
gives $\nu(\theta B_1)\ge\min(2,c+1)-1=c$.
The second upper pivot is therefore at least
$\min(c,1-\delta)\ge2/3$. Compared with the isolated bound
$-D$, it saves another full unit. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f18:height}]
We may take $h\ge144.06$. By Proposition~\ref{hyp:fiveceil},
$v_2(AC)=5$, $J$ is the square of an odd squarefree integer
and $D'\ge.312415$ by Lemma~\ref{coef10}. We use the
initial reverse calculation of Lemma~\ref{g10:ratio}. The twelve rows in the lemma previously
used $Q'=Q-u_{22}/3$. Replacing $Q'$ by $Q$ decreases the
reverse right side by $4u_{22}$. The coefficient of $d$
after rearrangement is $s=s_5$ there. We have
\[
 1.129892<s<1.129893,\qquad
 u_{22}=\frac{7808317506250}{122215088610473},\qquad
 \frac{4u_{22}}{s}>.22618 .
\]
All earlier lower bounds on $R_*$ still apply. Adding this
increment to \eqref{lg17:ratio} proves \eqref{f18:ratio}.

\subsection{Separate forward weights at five}

Use the forward comparison for the two rows below, with $N=J^2$,
$P=4AC$, $n_2=7$. All odd positive orders in $N$ are four,
and all odd positive orders in $P$ are at least five. In
particular there is no excess from higher orders in $N$. Use $L=3$ and the cuts $a,b$
below. The endpoint has zero mass, so only two contributes
a contact between slots. Here $1<a<b/2<L/2<2$ and
\[
 R=1-1/L+1/a-1/b,\quad
 \lambda=(1/a-1/b)/R,\quad Q=(1/2+1/(2a)-1/b-1/L)/R.
\]
Put $s_k=2\sum_{i=0}^1 \mathcal G(w_i,i(\log2)/2,1-1/k)$
for these cuts. The entries after $k$ in the
next table are in millionths. The last pair gives the
weights for $s_k$.
\[
\begin{array}{c|r|rr|rr|rr}
 &k&a&b&w_{0,4}&w_{1,4}&w_{0,k}&w_{1,k}\\\hline
 5\nmid J&2&1131262&2829228&550044&462531&547592&337790\\
 5\mid J&7/3&1126221&2827171&550759&463133&520555&369638
\end{array}
\]
Apply \cite[(6.2) and Lemmas~6.4, 6.6]{fifthstudy} with
these weights. The forward marks are nonrational by the
calculation at $17$ there. Only the order of the cuts enters
the dyadic pivot proof. One may take $L\uparrow3$ with the
cuts fixed since the integrands are bounded and the third
slot has zero limiting measure. Thus $n_2=7$ costs at most
$35\lambda-24Q$. At five, if $5\nmid J$, the three cases
of zero orders, a positive complementary order and a positive
denominator order all give $5(s_2-\lambda)$ or more.
If $5\mid J$, the simple root contributes $4s_4$ on one
embedding. The other five roots use depth $14/5$ and
logarithmic loss $6/5$. Averaging and removing the ordinary
term $4s_4$ gives the second line below. Accordingly use
\[
 b_5=\begin{cases}
 5(s_2-\lambda)&5\nmid J,\\
 (14s_{7/3}-10\lambda-4s_4)/2&5\mid J,
 \end{cases}
 \quad
 K=24(1+\Phi/\log 2)+35\lambda-24Q-b_5\log_2 5.
\]
In the second row $v_5(N)=4$. In the first, any positive
$v_5(P)$ is at least five. By the forward calculation of Lemma~\ref{g10:split},
for $R_*>Z>1$ we obtain
\begin{equation}\label{f18:cap}
 h<\frac{K+B}{2(s_4-1)}+\log_2\frac{4Z}{4Z-1}.
\end{equation}

Use $Z=2^{24}/r$ in each row below. If $h$ reaches the
claimed ceiling, \eqref{f18:ratio} and $2^d\le4R_*+2$
give $R_*>Z$. Use $Q_{\rm pol}+wP_{\rm pol}$ for the
forward map and row order of \cite[Section~6]{fifthstudy}. The mesh has $n=131072$,
$G=256$, $M=40$ and the two ranges for $2^{24}w$ are
$[-r,0]$ and $[0,r]$. The integer enclosures from \path{new18/five/arch.py} are as follows.
\[
\begin{array}{c|r|rr|r}
 &r&D_{\rm real}^-&D_{\rm real}^+& B<\\\hline
 5\nmid J&388&814586068068&814586317020&11.415231\\
 5\mid J&453&814598848440&814599139331&11.415977
\end{array}
\]
We bound $B$ by the larger integer divided by $512Gn$,
minus $24+12$, plus $12000/(693(2n-1))$.

For the scalar estimates use the sharper lower bound
$2.415092$ for $\gamma+\log(2\pi)$. With $n_0=2000000$,
sum $\lfloor10^{16}/j\rfloor/10^{16}$ up to $n_0$,
subtract $\log n_0+1/n_0$ and add $\log(6.283185307)$.
This gives a lower bound exceeding the stated value by the
harmonic sum estimate and Machin's formula. The improvement
decreases the upper approximation for $\Phi$ by
$2\cdot10^{-6}(1+2\lambda)/4$. The directed scalar
bounds give the following strict inequalities.
\[
\begin{array}{c|rrr|r}
 &s_4>&b_5>&K<&\text{right side of \eqref{f18:cap}}<\\\hline
 5\nmid J&1.088515079&1.696210257&14.999704164&149.211506\\
 5\mid J&1.088686993&1.762963740&14.878280571&148.241915
\end{array}
\]
The last column uses the unrounded intervals. Both rows
contradict the assumed height. This proves the theorem.
\end{proof}

\subsection{Building the initial lists}
The product cutoff and the projection onto the two coefficients
are separate operations. We first construct a covering set
without using the outcome of any signed square test.
\begin{prop}\label{lg17:tail}
Use Proposition~\ref{lg17:main}, Theorem~\ref{f18:height}, the local result of
Proposition~\ref{lg16:main} and the finite tests below, including
the recorded absence of squares in the large product ranges. If
$h\ge144.06$ then $XY<2^{64}$ for even $C$ and $XY<2^{54}$
for even $A$. The remaining lists have the following sizes.
The last three columns partition the coefficient pairs.
\[
\begin{array}{c|rrr|r|rrr}
 &\#X&\#Y&\#(X,Y)&\#(a_A,a_C)&a_A=1&a_C=1&a_A,a_C>1\\\hline
 2\mid C&2025&109&3866&2844&71&1585&1188\\
 2\mid A&436&29&658&551&19&374&158
\end{array}
\]
\end{prop}
\begin{proof}
Use the first four of the nine profiles in the next subsection
with their coarser local scores. Here $\sigma,q,V$ are the
displayed integer entries divided by $M=10^6$. In
\eqref{dh11:mass} we have $\log_2(C/Y)=h-d-\log_2Y\ge0$,
so rounding the coefficient $q$ upwards is permissible.
Since $\sqrt{1+z}\le1+z/2$ for $z\ge0$, the resulting
inequality with the upper real correction is
\begin{equation}\label{lg17:mass}
 \sigma h+E_A+q\log_2 Y<V+q(h-d)+F^*(2^{-d}),\qquad
 F^*(z)=6\log_2\big((2+z/2)^{1/3}+(z/2)^{1/3}\big).
\end{equation}
Use the order charges in the table, in millionths. They are
lower readings prior to the more precise derivative calculation
below. Their integral weights are the four rows of
\path{new17/large/profiles.py}, function \texttt{profile}.
The following rows omit $O_5=0$.
{\scriptsize
\[
\begin{array}{c|rrrr|rrrrr}
 &O_6&O_7&O_8&O_9&T_5&T_6&T_7&T_8&T_9\\\hline
1&235569&430483&602685&764112&316587&636192&953418&1206955&1412295\\
2&253261&466327&657424&840389&361265&672178&982999&1248019&1465387\\
3&267353&495079&707109&913219&406613&714334&1022052&1296391&1523935\\
4&461428&860022&1222082&1564046&679797&1009498&1339188&1786784&2206406
\end{array}
\]}
In $E_A$ sum the corresponding integers times
$10^{-6}\log_2 p$ over $p^e\Vert X$. For $p\ge5$ use
$\lfloor eO_9/9\rfloor$ beyond nine and at $(p,e)=(5,5)$,
where the logarithmic coefficient is integral.
At three retain $T_9$ beyond nine and for $j\ge12$ use the
larger of $T_9$ and $\lfloor jO_9/9\rfloor$. Drop the
nonnegative $T_5$ if three has order exactly five.
Here is a verification valid also above the table. Use
$g_i(z,k)=\mathcal G(z,S_i,1-1/k)$ with the four entries in
each weight tuple denoted by $(z_0,z_1,z'_0,z'_1)$.
At $p\ge5$ put $s_e=3\sum_i g_i(z_i,e/2)$ for the row at
order $e$, and set $s=s_5$. Round $10^6 e(s_e-s)$ down.
For $e\ge9$ the order-nine weights suffice at the same
derivative fraction $1-2/9$, also valid at $(p,e)=(5,5)$
by divisibility of the order by the prime.

For $3^e\Vert A$ put $H_i=(e-3)/2+i$ and take
\[
 G_i=H_i g_i(z'_i,H_i)+\frac1{3R}\int_1^{5/3}
            \min(1,(H_i-3H_i z'_i t)_+)\frac{dt}{t^2}.
\]
To obtain the second term, read the lower first equation before
the upper one. At lower shift $x=H_i z'_i t\le H_i$, this
forces the first input to order at least $H_i-x$. If $3x<H_i$,
the upper first pivot gains at least $\min(1,H_i-3x)$ by
reduction modulo three. On the remaining kernels the isolated
second bounds still apply by bracket divisibility. Thus one may
take $r_3=6(G_0+G_1)$ in Proposition~\ref{lg17:main} and round
$10^6(r_3+3+B_3-es)$ down to obtain $T_e$.

For $e>9$, keep the order-nine ternary weights. Each bonus is
nondecreasing with depth, and the isolated part grows by at least
$3(g_0(z'_0,3)+g_1(z'_1,4))$ per unit of $e$. This exceeds
$s$ by more than $.01266$ in all four profiles. For $e\ge12$
both depths are at least $9/2$. With the ordinary order-nine
weights one has
\[
 3+B_3-9g_0(z_0,9/2)-3g_1(z_1,9/2)>.81999 .
\]
Thus the score including content and $B_3$ is at least $e s_9$.
These two checks give the two alternatives above. For a fixed
valuation one may choose the weights giving the larger lower
bound. Neither choice requires scores from the refined table.

Set $D'_0=.312415$. Set $\ell(p)=\lfloor\log_2(p^{1024})\rfloor/1024$.
Use these lower logarithms throughout the left charges and
in $D_{\rm ex}$, giving $D''$ there. Substitute
$\max(D'_0,\lfloor20D''\rfloor/20)$ for $D'$ on the
right of \eqref{lg17:ratio}. Use this lower bound on $d$ in
\eqref{lg17:mass} with $F^*$ as above.
For affine $d$ the function $F^*(2^{-d})$ is convex by
two applications of convexity and coordinatewise monotonicity
of the logarithm of a sum of exponentials. Thus we may take
the larger budget at
$144.06$ and $149.218$ in each profile. For the real term only,
round the lower bound on $d$ down to a hundredth and the
positive roots up to multiples of $10^{-12}$. Round the
resulting budget up to a millionth.

The first budget is below $4.1$ in both parities. Every
prime power included costs at least $.235569\ell(p)$, so
$p<2^{18}$. Also $3^{95}>2^{150}$. Enumerate in increasing
prime order with exponents $6$ through $94$, also allowing
$5^5$. At each prime choose one side only and require
$a_Aa_C>1$ on recording a pair. Separate enumerations followed
by a coprimality test give the same lists. The verification in
\texttt{new17/large/verify.py} checks these steps and the
compressed lists. The option \texttt{-{}-real} recomputes all
six mesh integers.
Here the upper endpoint $149.218$ merely enlarges the
interval already obtained in Theorem~\ref{f18:height}.
The two enumerations give $18474$ pairs when $C$ is even
and $1846$ when $A$ is even. The calculation starts at
$(1,1)$ and retains a node whenever all four inequalities
allow it. A failed first budget of $4.1$ prunes descendants
since charges are nonnegative. For each prime, after testing
order five separately, the first charge is nondecreasing.
The two enumerations agree as sets before applying any
test of the remaining variables.

\smallskip\noindent\emph{The signed test.}
Use every ordered factor pair beyond the stated cutoffs. The
full lists give $Y=1$ for even $A$. For even $C$ they give
\[
Y\in \{1,729,2187,3125,6561,15625,19683,59049,78125,117649\}.
\]
Set $w=\varepsilon v$, so
that $J=Xu^5+Yw^5$. When $C$ is even the square condition
modulo eight and $v_2(C)=5$ give
\[
 u\equiv X\pmod8,\qquad w\equiv2\pmod4.
\]
Indeed $X^{-1}\equiv X\pmod8$. For even $A$ they give
$u\equiv2\pmod4$ and $w\equiv1\pmod8$. Thus in either
parity the two signs can be handled by a single progression
on the signed variable. Enumerate squarefree positive $u$
prime to $5XY$ in the required progression. The upper limit
$2^{21}$ suffices, checked by $2^{105}X>2^{150}$ on the list.
Keep $144\le h<4775/32$, splitting at multiples of $1/32$.
All comparisons with these endpoints use integer powers.

Put $M=10^6$, $L_Z=\lfloor1024\log_2 Z\rfloor/1024$ and
$D_* = .022425(L_X+L_Y)\le D'$. For $XY<2^{76}$ on the
even-$C$ list and $XY<2^{64}$ on the even-$A$ list, increase
$D_*$ to $D''$ if that is larger. Write
\[
 g=M^{-1}\lfloor M(15.991+.885(D_*-D'_0))\rfloor .
\]
For a band $[h_0,h_1)$, put $c'=5\log_2|w|$. Since the
right side for $h-d$ increases with $h$, \eqref{lg17:ratio}
gives
\[
 c'<h_1-g-.2299(h_1-144.06)-L_Y .
\]
For a lower bound take rows two and three of \eqref{lg17:mass}
when $C$ is even and rows one and two when $A$ is even. In
each row $E_A\ge O_6 L_X/(6M)$ by the displayed charges,
including the high orders. Hence
\[
 c'>\frac{\sigma h_0+O_6 L_X/(6M)-V-B_*}{q}.
\]
For $XY<2^{74}$ on the even-$C$ list and $XY<2^{64}$
on the even-$A$ list, also evaluate $E_A$ using the actual
orders in $X$ and the lower logarithms $\ell(p)$. Take the
larger of that lower estimate and $O_6L_X/(6M)$. If $3\mid u$,
add $T_5\ell(3)/M$ in these ranges, since then $3^5\Vert A$
and the ternary charge at that order had been discarded.
The following bounds use $D'\ge .022425\log_2(XY)$ and
the real majorant $F^*$ of \eqref{lg17:mass}.
\[
\begin{array}{r|rrrrrrr}
 \log_2(XY)\ge&54&56&58&60&64&66&80\\\hline
 d>&16.78&16.82&16.86&16.90&16.98&17&17.30\\
 B_*&2.113&2.112&2.111&2.110&2.108&2.107&2.100
\end{array}
\]
Take the last applicable column. In the upper bound round
the subtracted linear term in $h_1-144.06$ and $L_Y$ down
separately to a millionth. In the lower bound round each contribution to the lower estimate for
$E_A$ down to a multiple of $M^{-2}$ and the resulting bound down to a
millionth. Discard a window if its strict lower bound is at
least its upper bound. Divide by five and round out to multiples of
$1/256$. For an endpoint $i/256$ use the integer part of
the $256$th root of $2^i$ below and one more than that
integer above. Both endpoints of the resulting integer
window for $|w|$ are included. For storage put $m=a_A$
and $X=mt^5$. A job records $m,tu$ and both endpoints.
In the band $XY\ge2^{84}$ the list gives $t=m$ throughout,
so the second field there records $u$ and the base integer is
$m^6u^5$. The factors and endpoints fit signed $32$-bit fields
by the list and window checks. The square test uses multiple
precision.

For each fixed $A$ the test of $A+Yw^5$ against all squares
modulo $q'$ is periodic in the progression index, with
period dividing $q'$. Use $9,25,49$ and every prime from
$11$ through $71$. In these same masks reject a common
prime divisor of $A,w$, a prime dividing both $Y,w$, a
multiple of five in $w$, and multiples of nine or forty-nine
in $w$. At $25$ also reject $A\equiv rYw^5\pmod{25}$ for
$r=1,2,13$ by Proposition~\ref{lg16:main}. This congruence
cannot hold if $5\mid XY$ by coprimality.

Pack $64$ consecutive indices in a word, using $q'$ words
for a full period and reducing the starting word index
modulo $q'$ also at negative indices. Intersect $128$ words
at a time and keep exactly the indices in the window.
For each survivor impose the analogous square and coprimality
tests at every prime from $73$ through $193$. Test the remaining
integers directly by the GMP perfect-square predicate. The last
column counts the inputs to that final predicate.
\[
\begin{array}{c|r|r|r|r}
 &\#(X,Y)&\text{signed values}&\text{after masks}&\text{GMP}\\\hline
 2\mid C&14608&147169341733684&180557906&12\\
 2\mid A&1188&57222532003267&70164694&5
\end{array}
\]
The recorded zero in the final square count is a finite
input here. The verification of the list and window construction
alone does not imply this zero. Here the counts of signed values include
the entire progressions within the windows. The repository provides the factor ranges, job-file digests,
counters and mask checksums in \texttt{new17/large/signed.csv}.
Run \texttt{python3 replay.py -{}-full} there to regenerate the
windows and repeat the tests. The controls include direct
comparisons on signed intervals and constructed squares of
both signs. With this finite input we obtain the product bounds. Deleting exactly
the tested pairs before projecting to the two coefficients
gives the table.
\end{proof}

\subsection{A separate charge at each remaining order}

We now keep the charge of each individual order in $X$.
The resulting inequalities share the same height variable,
so the search intersects their intervals before counting
the coefficient pairs.
\begin{prop}\label{f18:list}
Under Propositions~\ref{lg17:main}, \ref{lg17:tail} and Theorem~\ref{f18:height},
for $h\ge144.06$ there are lists of $2964$ and $489$
necessary ordered pairs $(X,Y)$ for even $C$ and even $A$,
respectively. Their projections to $(a_A,a_C)$ have sizes
$2422$ and $442$. If $3\mid A$ the ordered pair counts
decrease to $1130$ and $205$.
\end{prop}

\begin{proof}
Retain the direct dihedral comparison with the following coefficients.
We use nine profiles with $L=5$ and the parameters below.
The column $w$ is in units of $10^{-5}$ and gives the short
absolute weight at two for even $A$. The long weight is
zero. The four columns after $w$ are in millionths. The last
two are integer charges as defined below.
{\small
\[
\begin{array}{r|rrr|rrrr|rr}
 &\alpha&\beta&w&\sigma&q&V_C&V_A&T_5&T_6\\\hline
 1&1.347&2.352&73090&95853&113575&1137897&118961&450594&1256474\\
 2&1.400&2.456&70274&92030&110962&995842&119602&451601&1300278\\
 3&1.430&2.540&69288&89662&110565&907931&117973&468506&1349244\\
 4&1.438&3.568&66021&90861&136657&906851&138555&786318&1863633\\
 5&1.365&2.400&72000&95011&113245&1088255&122357&457048&1283302\\
 6&1.408&2.710&67500&92547&119600&897706&106406&574655&1522189\\
 7&1.419&2.835&67000&90147&122220&826309&77714&624933&1618885\\
 8&1.350&2.500&70000&98301&119481&1132822&151009&525398&1395971\\
 9&1.430&3.680&66000&93273&139321&946837&161256&810197&1887083
\end{array}
\]}

All satisfy $5/4<\alpha<5/3$, $1<\beta/2<2$ and
$\beta/3<\alpha$. Thus the unmeasured charges $B_2,B_3$
and the even-$A$ calculation of Proposition~\ref{lg17:main}
apply, allowing both orders of the cuts $\alpha,\beta/2$.

Write $g_i(z,k)=\mathcal G(z,S_i,1-1/k)$, with
$S_i=(\log2)/2+(2i-1)(\log3)/4$. For an ordinary prime
$p\ge5$ with $p^e\Vert A$ take
\[
 s_e=3\sum_{i=0}^1g_i(z_{e,i},e/2).
\]
When $p\mid e$ replace $s_e$ by $s_{200000}$ in the charge
at this prime. Indeed the logarithmic coefficient is integral
by the tame parameter calculation of Proposition~\ref{dh:prop}.
In particular the derivative valuation is at least the depth.
The baseline $s_5$ always uses $e=5$ without replacement.
Set $M=10^6$, and take the integer charge
\[
 O(p,e)=
 \begin{cases}
 \lfloor Me(s_e-s_5)\rfloor & p\nmid e,\\
 e\lfloor M(s_{200000}-s_5)\rfloor & p\mid e .
 \end{cases}
\]

For $3^e\Vert A$ use $H_i=(e-3)/2+i$ and the following
derivative lower bound at $H=H_i$,
\[
 D=H-\begin{cases}1/2&3\mid 2H,\\1&3\nmid 2H.\end{cases}
\]
Indeed the local coordinate belongs to a tame field of
ramification index at most two by the Hensel argument in
Proposition~\ref{dh:prop}. The square roots there and the
cube roots of unity lie in an unramified enlargement of
$\mathbb Q_3(\sqrt3)$. Factor the coordinate as
$(\sqrt3)^{2H}$ times a unit. When $3\mid2H$ the
logarithmic coefficient of the power is integral, and the
unit has first coefficient of valuation at least $-1/2$.
Otherwise the ordinary tame estimate suffices.

For the normalized ternary weight $z$ at $H_i$ put
\[
 G_i=H_i g_i(z,H_i/(H_i-D))+
 \frac1{3R}\int_1^{5/3} b(u)\frac{du}{u^2}.
\]
Here $R=1-1/L+1/\alpha-1/\beta$ and $x=H_i z u$.
Apply Lemma~\ref{oc13:pivot} with $0\le x\le H_i$.
The patterns $12,11,21$ are cut at
$\max(1,\beta/3),\alpha$. The respective values of $b(u)$ are
\[
 [2H_i-D-3x]_0^{H_i-D},\qquad
 [H_i-3x]_0^1,\qquad
 \begin{cases}
 1 & H_i=1,\\
 [3x-3D]_0^1 & H_i>1.
 \end{cases}
\]
Here $[t]_0^y=\min(y,\max(0,t))$, and $3D\ge H_i$ whenever
$H_i>1$. Put $T_e=\lfloor M(6G_0+6G_1+3+B_3-es_5)\rfloor$.
The last two columns of the table display $T_5,T_6$ before
division by $M$. In particular the order-six charge can
exceed that at order seven, so we retain the individual values.

For reproducibility, each line of \texttt{new18/five/weights.csv}
begins with $1000\alpha,1000\beta,10^5w$ and then the
ordinary normalized weight pairs in order
\[
 5,6,7,8,9,10,11,12,13,14,16,17,200000,
\]
followed by the ternary pairs at orders $5$ through $24$,
all pairs in units of $10^{-5}$. These indices cover the
inputs in Proposition~\ref{lg17:tail}. Integrate each affine
piece $a+bu$ over $[l,r]$ against $du/u^2$ as
$a(1/l-1/r)+b\log(r/l)$, with $\log x$ for $x>0$ enclosed by the series for $2\operatorname{arctanh}((x-1)/(x+1))$ and a geometric tail bound. Round down $s_5-1$ to $\sigma$
and round up $2\lambda/5$ and
$12\Phi/\log2+(3+B_3)\log_2 3+B_2$ to $q$ and $V$
respectively, using millionths. We obtain
\begin{equation}\label{f18:mass}
 \sigma h+E_A+q\log_2Y<V+q(h-d)+F(2^{-d}),
 \qquad E_A=\frac{1}{M}\sum_{p^e\Vert X} L(p,e)\log_2 p,
\end{equation}
where $L(p,e)=O(p,e)$ at $p\ge5$ and $L(3,e)=T_e$.
This discards the nonnegative
charge at $3^5\Vert A$. When imposing $3\mid A$, exclude
$3\mid Y$ and add $T_5\log_2(3)/M$ if $3\nmid X$.

It remains to impose all nine inequalities at the same
height. Use $\ell(p)=\lfloor\log_2(p^{1024})\rfloor/1024$
in the nonnegative left charges and in $D'$.
Explicitly the latter sum uses $b(p,e)e\ell(p)$ over
$p^e\Vert XY$, with $10^6b(p,e)=72873$ when $p\mid e$ and
$0,22425,35878,44583,50539,54793$ at $e=5,6,7,8,9,\ge10$
otherwise. Take its maximum with $.312415$ in
\eqref{f18:ratio} and call the affine right side $d_*(h)$.
We use the elementary upper enclosure
\[
 F(2^{-d})\le f(d_*(h)),\qquad
 f(t)=2+\frac6{.693}\left(\frac{2^{-t}}{12}
                 +2^{-(t+2)/3}\right).
\]
Indeed $\sqrt{1+z}-1\le z/2$, $(1+x)^{1/3}\le1+x/3$
and $\log(1+x)\le x$ for nonnegative arguments.

For the floor $h_0$ under consideration and $h_1=149.212$,
compute the resulting upper slack in \eqref{f18:mass} at
both endpoints. For $f$ alone round the argument down to
hundredths, round each power of two up to a multiple of
$10^{-12}$ by integer powering and round $f$ up to millionths.
The slack bound is convex in $h$ since $f$ is convex.
If the endpoint bounds are $l_i,r_i$, feasibility requires
a common $t\in[0,1]$ with
\[
 l_i+(r_i-l_i)t>0 \qquad (1\le i\le9).
\]
Intersect these rational intervals, retaining every nonempty
intersection. The results of \texttt{new18/five/refine.py}
are as follows, before the additional finite tests below.
The subscript three imposes $3\mid A$. Each maximum refers
to the product $a_Aa_C$.
\[
\begin{array}{cc|rrr|rrr}
 &h_0&\#(X,Y)&\#(a_A,a_C)&\max&
 \#(X,Y)_3&\#(a_A,a_C)_3&\max_3\\\hline
 2\mid C&144.06&2964&2422&130321&1130&1050&14641\\
 &148.242&2840&2342&130321&1080&1009&14641\\
 &149.20&2808&2324&130321&1070&1001&14641\\
 2\mid A&144.06&489&442&14641&205&203&1331\\
 &148.242&442&403&14641&178&176&875\\
 &149.20&435&398&14641&172&170&625
\end{array}
\]
\end{proof}

\begin{cor}\label{f18:three}
In the same range the following bounds are strict. The last
two columns impose $3\mid A$. Here $C_5=v^5$.
\[
\begin{array}{c|rr|rr}
 & d<&\log_2 C_5>&d\ (3\mid A)<&\log_2 C_5\ (3\mid A)>\\\hline
 2\mid C&46.107&92.817&39.819&99.106\\
 2\mid A&37.136&101.789&30.930&108.077
\end{array}
\]
Moreover, for $2\mid A$ and $3\mid A$ one of $a_A,a_C$
equals one.
\end{cor}
\begin{proof}
Use the first profile of \eqref{f18:mass}. It gives
$O(5,6)=235569$, while $T_7=997025$ is the smallest $T_e$
for $6\le e\le24$. Since $a_Aa_C>1$, the quantity
$M(E_A+q\log_2Y)$ is at least
\[
 \min\{T_7\log_2 3,6Mq\log_2 3,235569\log_2 5\}.
\]
For $3\mid A$ retain the contribution at order five.
If $3^5\Vert A$, an order at least six must occur at a
prime at least five. If $3^e\Vert A$ with $e\ge6$, the
charge at three alone suffices. Thus the minimum can be
replaced by
\[
 \min\{T_7\log_2 3,T_5\log_2 3+235569\log_2 5\}.
\]
In the upper bounds on $d$, use $q>\sigma$, $h<149.212$
and the upward rounding of $f(36)$ to millionths when
$d\ge36$, except in the last case where we use $f(27)$
for $d\ge27$. The smaller ratios already satisfy the stated
bounds. For $\log_2 C_5$ use $h\ge144.06$, $f(16.21)$
rounded up to millionths, and the lower bounds zero and
$T_5\log_2 3/M$ on $E_A$, respectively. The computation is in
\texttt{extra.py}. Finally none of the $203$ projected
pairs in Proposition~\ref{f18:list} for even $A$ divisible
by three has both coefficients greater than one.
\end{proof}

\subsection{Signed tests with the nine inequalities}

For even $C$ consider $XY\ge2^{63}$ on the first list of
Proposition~\ref{f18:list}. It gives $214$ pairs, with
\[
 Y\in\{1,729,2187,3125,6561,15625,19683,59049,78125,117649\}.
\]
For even $A$ take $XY\ge2^{52}$, giving $49$ pairs
with $Y=1$ or $729$. We describe the exact finite test so
that its scope can be checked separately.

Write $w=\varepsilon v$, so $J=Xu^5+Yw^5$. The progressions
of Proposition~\ref{lg17:tail} again apply. For even $C$ one
has $u\equiv X\pmod8$, $w\equiv2\pmod4$. For even $A$
both possible values of $Y$ equal one modulo eight, giving
$u\equiv2\pmod4$, $w\equiv1\pmod8$. Enumerate positive
squarefree $u$ coprime to $5XY$ with $u<2^{20}$ for $Y=1$
or $u<2^{22}$ for $Y>1$. At each upper endpoint $U$ check
$XU^5>2^{1194/8}$. Partition $144\le h<1194/8$ into
eighths by comparing $(Xu^5)^8$ with integer powers of two.

On a band $[h_0,h_1)$ use $d_*(h)$ of the preceding proof.
For profile $i$ let $E_i$ be its lower charge using $\ell(p)$,
including $T_5\ell(3)/M$ whenever $3\mid u$. With $f_0$
the upward bound on $f(d_*(h_0))$ computed as above, use
\begin{align*}
 5\log_2 |w|&>
 \max_i\frac{\sigma_i h_0+E_i-V_i-f_0}{q_i},\\
 5\log_2 |w|&<
 h_1-d_*(h_1)-\lfloor1024\log_2 Y\rfloor/1024 .
\end{align*}
Indeed $f(d_*(h))$ decreases and $h-d_*(h)$ increases.
These estimates use \eqref{f18:ratio} and \eqref{f18:mass}
only at actual heights $h\ge144.06$, even in the band
that straddles this endpoint.

After division by five round the logarithm endpoints out to
multiples of $1/256$. Discard disjoint windows. For endpoint
$j/256$ use the integer part of the $256$th root of $2^j$
below and that integer plus one above. Both integer
endpoints are included. For $X=mt^5$, $m=a_A$, the scan
record consists of $m,tu$ and both window endpoints.
The four positive fields are below $2^{30}$.
Use the integer masks, signed progressions, supplementary
residue checks and GMP square test of Proposition~\ref{lg17:tail}
with the indicated $Y$. The script \texttt{tail.py} generates
the records and runs the C++ scanner of that corollary.
For even $C$ and $Y>1$, \texttt{mixed.py} sets the constant
$Y$ once per process at first use.

\begin{cor}\label{f18:tail}
Under Proposition~\ref{f18:list} and the finite tests,
for $h\ge144.06$ the following product bounds and counts
of necessary possibilities hold. The final three columns
partition the coefficient pairs.
\[
\begin{array}{c|rr|rr|rrr}
 &XY<&\log_2(uv)>&\#(X,Y)&\#(a_A,a_C)&a_A=1&a_C=1&a_A,a_C>1\\\hline
 2\mid C&2^{63}&39.269&2750&2229&66&1164&999\\
 2\mid A&2^{52}&42.365&440&393&18&245&130
\end{array}
\]
\end{cor}
\begin{proof}
The combined counters for both signs are as follows. The
penultimate column counts integers presented to the exact
GMP square predicate.
\[
\begin{array}{c|r|r|r|r|r|r}
 &\#(X,Y)&\text{windows}&\text{signed values}
 &\text{after masks}&\text{GMP}&\text{squares}\\\hline
 2\mid C&214&3438883&12629291938004&15736176&1&0\\
 2\mid A&49&2371678&13391274582873&16310584&0&0
\end{array}
\]
Every tested pair is therefore excluded. This proves the
product bounds. Delete these pairs before reducing exponents
modulo five. The remaining lists have $1272$ and $257$
distinct values of $X$ and $103$ and $28$ distinct values
of $Y$, respectively.

Put $x=\log_2 X$. For every prime power in $X$ on either
list, the charge in \eqref{f18:mass} satisfies
$6L(p,e)\ge eO(5,6)$ by the order checks in \texttt{collect.py}.
Hence $E_A\ge O(5,6)x/(6M)$, which yields
\[
 5\log_2(uv)>
 h-x+\frac{\sigma h+O(5,6)x/(6M)-V-2.128884}{q},
\]
using the bound on $f(16.21)$. Use the second profile
for even $C$, with $O(5,6)=253261$, and the first for
even $A$, with $O(5,6)=235569$. The right side increases
in $h$ and decreases in $x$. Substituting $h=144.06$ and
$x=63,52$ respectively proves the stated lower bounds.
\end{proof}

\begin{cor}\label{f18:exception}
In the range of Corollary~\ref{f18:tail}, if $3\mid A$
and $5\mid J$, then either $Y=1$ or
\[
 X=1,\qquad Y=7^e,\qquad 6\le e\le9.
\]
For even $A$ the latter alternative requires $e=6$.
If in addition $2\mid A$ and $3^6\mid A$, then $Y=1$ and
\[
 X\in\{3^7\cdot11^6,\ 3^8\cdot13^6,\ 3^7\cdot23^6\}.
\]
\end{cor}
\begin{proof}
Since $u,v$ are prime to five, $5\mid J$ forces
$5\nmid XY$ and $X/Y\in\{1,7,18,24\}$ modulo $25$.
Here both signs give the same test. Keep those full pairs
and repeat the interval test with upper endpoint $148.242$.
In the last two columns impose $3\mid A$ as before. The
entries count full pairs and their projections.
\[
\begin{array}{c|rr|rr}
 &\#(X,Y)&\#(a_A,a_C)&\#(X,Y)_3&\#(a_A,a_C)_3\\\hline
 2\mid C&312&276&135&134\\
 2\mid A&50&49&23&23
\end{array}
\]
Selecting $Y>1$ in the third numerical column gives just
the four and one pairs stated above. The condition
$3^6\mid A$ forces $3\mid X$, leaving $43$ and $3$
pairs, respectively. Factoring the last three values of
$X$ gives the displayed set. The check in \texttt{branch.py}
also records that for even $A$ divisible by three, without
any restriction at five, $Y>1$ requires
\[
 (X,Y)\in\{(1,5^6),(1,5^7),(1,5^8),(1,7^6),(7^6,5^5)\}.
\]
\end{proof}

\section*{Provenance}
ChatGPT and Codex assisted with the mathematical analysis, exposition,
implementation and checks. The numerical certificates cover the indicated
finite domains. Section~\ref{sec:code} distinguishes the repeated computations
from earlier search results and describes the independent checks.
The analytic inputs are stated separately in Section~\ref{sec:input}.

\end{document}